\documentclass[11pt,letterpaper,twoside]{article}
\usepackage[inner=1.08in,outer=1.08in,top=1.01in,bottom=1.04in,
 headheight=14pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype,booktabs,array,enumitem,fancyhdr}
\usepackage[dvipsnames]{xcolor}
\usepackage[pdftex]{graphicx}

\usepackage{tabularx,longtable,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{deep}{HTML}{103E51}

\usepackage[unicode,bookmarksnumbered,colorlinks,linkcolor=blue,citecolor=blue,urlcolor=blue,
 pdftitle={Studies in Arithmetic Tensor Prices, Frobenius Distributions and Complex Power Towers},
 pdfauthor={Nick Scott},pdfsubject={Demystifying OpenAI's Tensor Pricing and Further Investigations in Complex and Quaternionic Analysis},
 pdfkeywords={tensor prices, Frobenius, prime cylinder, short intervals, quaternion integration, complex power towers},
 bookmarksopen=true,bookmarksopenlevel=0]{hyperref}
\definecolor{ink}{HTML}{182B35}
\definecolor{sea}{HTML}{005A62}
\definecolor{rust}{HTML}{913B09}
\graphicspath{{figures/}}
\setlist[enumerate]{label={\rmfamily(\roman*)},nosep,leftmargin=2.3em,topsep=4pt}
\newcommand{\OrbHeading}{\leavevmode\MakeLinkTarget*{orb.\thetheorem}}

\newtheoremstyle{liu}{8pt plus 2pt minus 1pt}{8pt plus 2pt minus 1pt}{\normalfont}{}{\bfseries}{.}{.55em}{\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}
\theoremstyle{liu}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{liu}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{inputthm}[theorem]{Input}
\newtheorem{example}[theorem]{Example}
\theoremstyle{liu}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{hypothesis}[theorem]{Hypothesis}

\newtheorem{conjecture}[theorem]{Conjecture}

\newcommand{\continuecontents}{\clearpage\fontsize{10}{11.2}\selectfont\section*{Contents \normalfont\large (continued)}}
\newcommand{\continuingrows}{\continuecontents\fontsize{9.65}{10.05}\selectfont
\noindent\textbf{VI\hspace{1em}Ordered products and sums over split primes} \emph{(continued)}\par\smallskip}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\spn}{\operatorname{span}_{\R}}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cU}{\mathcal U}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Sep}{\mathsf{Sep}}
\newcommand{\Flat}{\mathsf{Flat}}
\newcommand{\Loose}{\mathsf{Loose}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\gitref}[2]{\href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/#1}{#2}}
\newcommand{\phase}[2]{\gitref{verification/prime-orb-phase2/work/orb-phase2-29/#1}{#2}}
\newcommand{\orb}[2]{\gitref{verification/liu-cylinder/research/prime-orb/#1}{#2}}
\newcommand{\oai}[2]{\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/#1}{#2}}
\newcommand{\pp}[2]{\oai{ExtendedRiemannHypothesis/Primes/#1.lean}{#2}}
\newcommand{\pc}[2]{\oai{Transcendence/Tensor/Diagonal/#1.lean}{#2}}
\newcommand{\sref}[1]{Section~\ref{#1}}
\newcommand{\Th}[1]{Theorem~\ref{#1}}
\newcommand{\Prop}[1]{Proposition~\ref{#1}}
\newcommand{\Lem}[1]{Lemma~\ref{#1}}
\newcommand{\Inp}[1]{Input~\ref{#1}}
\newcommand{\pfstep}[1]{\par\smallskip\noindent\emph{#1.}\ }

\newcommand{\recordlink}[2]{\href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/37339006c5313a5409f67c9778902947df572698/archive/2026-12-31-prime-orb/#1}{#2}}
\newcommand{\growthlink}[2]{\recordlink{ellipse-research31/review-session/growing/#1}{#2}}
\newcommand{\mixlink}[2]{\recordlink{orb-lean31/Mixed31/#1}{#2}}
\title{{\LARGE Studies in Arithmetic Tensor Prices,\\[3pt]
Frobenius Distributions and Complex Power Towers\par}
\vspace{8pt}
{\large\itshape Demystifying OpenAI's Tensor Pricing and Further\\[2pt]
Investigations in Complex and Quaternionic Analysis\par}}
\author{Nick Scott}
\date{}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begingroup\centering
\makeatletter
{\@title\par}
\vspace{11pt}
{\large\@author\par}
\makeatother
\endgroup
\vspace{4pt}
\begin{abstract}
I give equivalent conditions for separating a crossing from signed
cyclic contractions by an integer linear form. I use integer walks,
real spans, polynomial vanishing and polygon expansions. At width $w$
I construct a form of height at most $2^{22775w}$ for every list of
length $r$ satisfying $11r+451\le18w$. For exponential lists I use
the earlier separation theorem in the four-site comparison of OpenAI.

I apply the two compatible prices to the splitting field $K$ of
$X^3-X-1$. For integers $2\le a<d$ I recover
the Frobenius class of every contributing prime from a single
unsigned volume on the prime cylinder over $(\log a,\log d]$. Put
$F=\Q(\sqrt{-23})$. Fix an integer $J\ge100000$ and put $M=b^J$.
Fix one integer base $q>1$. I require that for each fixed $c>0$,
at every sufficiently large regular scale and for every admissible
choice of bands, some dilation has turn sum less than $\log q+6b/M$.
I prove that this condition is equivalent to the absence of poles of
$(\zeta_K'/\zeta_K-3\zeta_F'/\zeta_F)/2$ in
$1/2+50/(2J+98)<\Re s<1$. It is also equivalent to the same bound
for the average over the first interval of length $c$ in $\log H$
at every integer base greater than one.

I recover multiplicative functions normalized at one from the
prime-power coefficients of their formal negative logarithmic
derivatives. For a fixed finite Galois field I give a one-sided
prime sum that detects the orders at common zeros. In the sextic
field I estimate all three Frobenius sums at fourth powers, compare
ordered quaternion integrals on the split primes and determine the
square weight that cancels the logarithmic drift of a composite sum.
For reciprocal and ordinary power towers I prove that the two
normalized denominators at order $m$ have the same $2$-adic valuation
$2m-1-s_2(m)$, where $s_2(m)$ is the binary digit sum.

I recover all upper quadrant roots of $\cos^2 z=z^2$ by taking
successive differences of circle means of one meromorphic function.
Two surviving roots determine an unknown nonconstant affine filter
and recover the root it erases. For the ordered quaternion products
at displacements $1/\pi$ and $1/e$ I determine the first prefix
on which a convex combination vanishes.
\end{abstract}

\section{Introduction}\label{start}

The polynomial $X^3-X-1$ has one root modulo $5$, no root modulo
$13$ and three roots modulo $59$. Squaring the Frobenius
permutation makes $5$ and $59$ agree. Counting representations of
their squares by $x^2+xy+6y^2$ separates them again.

For $p\ne23$ let $g_p$ be the Frobenius permutation and put
$m_p=1-\#\Fix(g_p)$. I count both signs in the number $r_0(n)$
of integral representations by this form.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$p$ & $\#\Fix(g_p)$ & $m_p$ & $\#\Fix(g_p^2)$ &
 $3(m_p)_+$ & $r_0(p^2)$\\
\midrule
 5 & 1 &  0 & 3 & 0 & 2\\
13 & 0 &  1 & 0 & 3 & 2\\
59 & 3 & $-2$ & 3 & 0 & 6\\
\bottomrule
\end{tabular}
\end{center}
From $4(x^2+xy+6y^2)=(2x+y)^2+23y^2$ I find the six representations
of $59^2$, namely $\pm(59,0),\pm(1,24)$ and $\pm(-25,24)$.

\subsection{The two prime sums}

Let $K$ be the splitting field of $X^3-X-1$ and let
$F=\Q(\sqrt{-23})$. I use the same $m_p$ in
\begin{equation}\label{start:two}
 G(\log x)=\frac1{\sqrt x}\sum_{x/2\le p<x}m_p\log p,\qquad
 \Theta(S)=3\sum_{p\in S}(m_p)_+\,\frac{p-1}{p^2}\log p .
\end{equation}
I omit $23$ in both sums. In \sref{fourthprime} I include it by
counting distinct roots. Already for $23<x\le26$ this changes the
sign of the first sum and increases the second on the same primes.
I take positive and negative parts after summation in
$G$, and the positive part at each prime in $\Theta$. If $13\in S$,
it contributes $36\log(13)/169$ whether or not $169\in S$.

Let $\Lambda_L(n)$ denote the coefficient of $n^{-s}$ in
$-\zeta_L'/\zeta_L$ for a number field $L$. For $p\ne23$ and $j\ge1$
put
\[
 e_j(p)=\frac{\Lambda_K(p^j)}{6\log p},\qquad
 a_j(p)=\frac{\Lambda_F(p^j)}{2\log p}.
\]
The regular action gives $e_j(p)=[g_p^j=1]$ and the quadratic
action gives $a_j(p)=[g_p^j\in A_3]$. Indeed each cycle of length
$f$ contributes $f\log p$ precisely when $f\mid j$. Thus
\begin{equation}\label{start:forms}
 m_p=a_1(p)-3e_1(p),\qquad
 3(m_p)_+=3(a_1(p)-e_1(p)).
\end{equation}
In particular the coefficient at $p$ of the logarithmic derivative
in the abstract is $3(m_p)_+\log p$. At $p^j$ the coefficient is
$3(a_j(p)-e_j(p))\log p$. I use the first formula for a sum over
primes and the second for a sum over powers. The cancellation at
$23$ is proved in Section~\ref{tworows}.

\subsection{Integer separation and the price comparison}

I take the four sites $(1,0),(0,1),(-1,0),(0,-1)$. The two diagonals
have total length $4$. Two opposite sides have total length $2\sqrt2$.
I look for one integer linear form which detects the crossing and
vanishes on an entire list of possible replacements. I fix $C,D$ before choosing the width $w$. The height
is at most $2^{Cw}$ and the list has length at most
$2^{\lfloor w/D\rfloor}$. I choose the form after receiving the list.

I first pass from a failure of separation to a short integer walk.
More precisely, failure of every test of height at most $(4w+3)m$
gives a sum of $m$ integer arrays equal to the crossing. Each array
is within $3/m$ in every coordinate of a real combination of the
columns. The coefficient vectors sum to zero. In Theorem~\ref{cofinal}
I give the equivalence with integer walks at a fixed divisor.
Corollary~\ref{polycof} permits polynomials of growing degree.

The induction in Proposition~\ref{ascend} uses the crossing energy of a
polygon. I apply it at one width at a time. In \sref{patch}
I show how an interval of failures in the compression argument
supplies an interval of widths with the same two constants.

It costs little to test the crossing in some instances where
testing a specified member of the list costs much more.
For every $w\ge3$ I give $w+2$ columns with a test of height one
for the crossing. To detect any one of the columns while annihilating
the others requires height $2^{2(w^2-1)}$ (\Prop{pivotcost}).
This is the extra condition in the ordered area calculation
\eqref{areareading}.

Theorem~\ref{price} supplies both prices with the same embedding.
For a sextic digit datum at a prime $q_0\ge10^6$, one Frobenius
direction suffices in Theorem~\ref{cap}. I obtain the strict bound
$4L_0$ for the exceptional length in \eqref{strict}. I also prove
an inverse result for the first sum of \eqref{start:two}. For
integers $2\le a<d$, the single number
\[
             \int_{\log a}^{\log d}|G(u)|\,du
\]
determines every mark with $a/2<p<d$, $p\ne23$. I allow arbitrary
assignments of the three marks in Theorem~\ref{identify}.
Theorem~\ref{twosharp} gives the sharp discrepancy for errors in
the two ordinary volumes under the common parity condition.

\subsection{Dilation intervals}

Let $q>1$ be an integer. On a regular scale put $M=b^J=q^u$ and
\[
 S(v)=\Theta\{p\mid e^vp/(M^2 b^{100})\in T\},
\]
where $T$ is the trimmed core of a fundamental band for multiplication
by $q$. For each fixed $c>0$ I require the strict inequality
$S(v)<\log q+6b/M$ at every sufficiently large scale and for every
regular choice of the bands. I choose $v\in\log H$ last, where $H$ is the set of allowed dilations.

Theorem~\ref{main} gives the equivalence in the abstract and
allows a general exponent in the error. If this
condition holds at one base for every fixed $J\ge100000$,
then at every integer base $q'>1$ the first interval of length $c$
has average less than $\log q'+\epsilon/(Mb^{49})$ for each
fixed $\epsilon>0$ and all sufficiently large scales.
For fixed $0\le s<50$ the bound $\log q'+6b^{1-s}/M$ holds
for the average and at an interior point of each interval in
$[-\log b,\log b]$ of length at least $C_{K,s}b^{-100+2s}\log^2 b$.
An interval in $\log H$ gives an admissible point.
Corollary~\ref{onebaseprice} obtains these estimates from the
price comparison at one eligible datum.

Section~\ref{withoutpoles} gives an unconditional average estimate
down to length $(M^2b^{98})^{-\delta}$, $0<\delta<4/5$. For several
intervals with different errors and one common band, I give a finite
linear program at each scale and an eventual criterion
(Theorem~\ref{pointmin} and Corollary~\ref{gridiff}).

I also ask how large the minimum of the sum can be if the width
$c$ decreases with the scale. In \sref{widthrow} I take $q$ prime,
$q\ge10^6$ and $b=q^n$. Write $Z=M^2b^{98}$, $B=\log b$ and
$P(x)=\min(2B,\max(0,x))$. For the turn row divided by six, under
the interval and explicit formula hypotheses of
\Th{widthtransition}, the supremum of the minimum over feasible
bands satisfies
\[
 \frac16 P\!\left(\log\frac{B}{cZ}\right)-O(1)
 \le F_b(c)\le
 \frac16 P\!\left(\log\frac{B}{cZ}\right)+O(1+\log\log B).
\]
In particular the term $\log B$ inside the truncation already
matters at $c=1/Z$.

\subsection{Prime powers and completely split primes}

For a normalized multiplicative function the coefficients of its
formal negative logarithmic derivative at the prime powers through
$X$ determine every value through $X$. Thus $a(12)=a(4)a(3)$.
Under the analytic hypotheses of Section~\ref{Automorphic-finite},
a sequence of Laguerre blocks gives the least disk modulus of a zero
in $1/2<\Re s<1$, with value one when there is no such zero.

\subsection{A coefficient at a common zero}
I give a different choice of weights for an arbitrary fixed finite
Galois extension $L/\Q$. Let $0<\delta<1$ satisfy $\cos\delta=\delta$.
Give an unramified prime weight $1-\delta$ if it splits completely
and weight one otherwise. Omit the ramified primes. At a common
zero of $\zeta_L$ and $\zeta_{\Q}$ the coefficient I obtain is
\[
                  \delta\,\frac{m_L}{[L:\Q]}-m_\Q ,
\]
where $m_L,m_\Q$ are the respective orders. Irrationality prevents
cancellation. I fix the dilation at four in Liu's smooth increment
$Y(X)$ of \eqref{eq:Y}. For $s>0$ put
\[
 D(X)=\sqrt X\{Y(X)-Y(4X)\},\qquad
 S_m=\sum_{k=1}^m s\log(1+1/k)D(k^s).
\]
If $\alpha$ is the supremum of $0$ and the real parts of the
nontrivial zeros of either zeta function less $1/2$, I prove
\[
 \limsup_{\substack{M\to\infty\\M\text{ dyadic}}}
 \frac{\log\bigl(1+M^{-1}\sum_{M\le m<2M}(S_m)_+\bigr)}{\log M}
     =s\alpha .
\]
Here the positive part is taken after the signed sum up to $m$.
For one starting square at a time, \Th{thm:class} passes from
one choice of dilation to a bound for every class and every
dilation.

\subsection{Fourth powers and fitted slopes}

With a new size parameter $M$ I put $X=M^4$ and take intervals
beginning at $\lambda m^4$ for
$M\le m<2M$ and a fixed finite set of positive $\lambda$.
The exponent for the length in Theorem~\ref{Intervals-main} is
$(167-\sqrt{1489})/240+\epsilon$. At length $X^{7/13}$ the same
$O(M^{59/60})$ exceptional indices suffice for all three classes.
For the completely split primes I then use the tent sum
\eqref{Rows-tent} with $r=15/16$. Interchanging two lists of
closed quaternion paths first affects the fourth coefficient.
At the midpoint of the fitted slopes its normalized coordinate
gives the sign of their difference. For the integrals between
consecutive powers I remove the common slope by subtraction.
In Theorem~\ref{Cells-main} the exponents involve all nontrivial
zeros of $\zeta_K$. In Theorem~\ref{rates} only the poles surviving
in \eqref{primary} occur.

The length of the row changes the conclusion. For instance, let
$U$ be the split-prime tent of \eqref{Rows-tent} and take the
cubic grid. For $M\le m\le M(\log M)^{4/3}$ put
\[
 V_M=\min_{t\in\R}\sum_m\frac{(U(m^3)-tm^3)^2}{m^4}.
\]
Theorem~\ref{pairgrowth} gives an actual limit
$\log(1+V_M)/\log M\to6\alpha_K$, where
$\alpha_K=\sup_\rho(\Re\rho-1/2)$ over the nontrivial zeros of
$\zeta_K$. I prove the result on each fixed progression. In
\Th{slicegrowth} I obtain both signs on the same long row for a
compact sum over seven successive prime intervals.

\subsection{The composite weight and reciprocal iteration}

Let $d\in(0,1)$ satisfy $d=\cos d$. In the composite sum
\eqref{eq:last} I write $\delta=d$ and assign the
weight $1-\delta r_0(n)/4$ to every composite, with a further
factor $1/2$ on prime squares. For $25$ and $169$ the first
weight is $1-d/2$, whereas for $3481$ it is $1-3d/2<0$.
Indeed $\cos(2/3)\ge7/9>2/3$. The factor $1/2$ is forced by
the coefficient of $\log(m+1)$ in \eqref{eq:tau}. With square
weight $\tau$ that coefficient is
$(1/2-\tau)\Gamma_J(1-2d/3)s$ under the zero-location condition
of \Th{thm:half}. I apply the two-position
inequality over $K(i)$ in Theorem~\ref{Composite-th:main}.
Theorem~\ref{Composite-th:second} gives a criterion using products
$pk$ with $p$ prime and $k$ a small cofactor.

In \cite[Theorems~2.4 and 2.5]{Cylinder} I obtained the same $d$
from a neutral fixed pair of reciprocal power towers.
At $L_*=i e^{-\sin d}$ put $P_*=\exp(\sin d+id)$.
Since $e^{id}=d+i\sin d$, I have
\[
       L_*\overline{P_*}=\sin d+id,\qquad
       e^{L_*\overline{P_*}}=P_*,\qquad
       \frac{\Re P_*}{|P_*|}=d .
\]
I study this iteration in Part~\ref{partHidden}. I first compare
the logarithms $-i\pi/2$ and $3i\pi/2$ of $-i$. Starting at
$1$, the ratio of the second retained value to the second principal
value is $e^{-2\pi}$. I compute the seventh retained angle and
the number of digits in the eighth turn count.

For reciprocal bases $e^L,e^{-L}$ two fixed points of the second
iterate coalesce at $L_*$. The normalized coefficients are polynomials
in $s$ evaluated at $\sin d$. At $s=1$ I recover the ordinary tower.
Its reduced denominator divides the polynomial denominator. For
$m\ge1$ both have $2$-adic valuation $2m-1-s_2(m)$, where $s_2(m)$
is the binary digit sum (Theorem~\ref{Quantization-main}).

\subsection{Recovery from one sequence of circles}

For the roots $u_j$ of $\cos^2z=z^2$ in the first quadrant I first
use $2j+2$ consecutive readings of one Mellin transform. The initial
height tends to infinity with $j$ fixed. I then keep the origin
fixed and increase the radius. The second root, for example, is
\[
  u_1=\big(M_{2/5}(H)-M_{1/2}(H)\big)^{-2}
      =5.8695603773\ldots+2.5448857668\ldots i .
\]
Here $H$ continues the generating series of the integer readings,
and $M_r$ denotes the angular mean on the circle of radius $r$.
In \Th{allcircles} one increasing sequence of radii works for all
$j$. Changing any finite set of coefficients adds a polynomial,
which has the same mean on both circles.

Multiplication by an affine function can remove a pole altogether.
I use the changes of the means of $Y$ and $qY$ to find two surviving
sites. These determine the affine function. Its zero gives a
candidate for the lost site. The candidate and its negative have
the same radius. The phase condition in \Th{lostroot} decides
between them.

Finally I put the two displacements $1/\pi$ and $1/e$ on different
quaternion axes. For nonnegative weights of sum one the two signed
coordinates can first vanish together at length
$22\,882\,223\,698\,192$. The full sum can first vanish at length
$382\,168\,939\,937\,894$. I give both sets of extremal weights in
\sref{qcancel}. In \sref{primechannels} I return to the primes,
where the phases are logarithms of primes and the two signs come
from the Gaussian factors of a quartic.

\clearpage
\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0.32em}{2.08em}}
\renewcommand*\l@part[2]{\addpenalty{-100}\vskip.52em
  {\normalfont\bfseries\noindent #1\hfill #2\par}\nobreak}
\makeatother
\fontsize{10.5}{13.35}\selectfont
\hypersetup{linkcolor=black}
\tableofcontents
\endgroup

\clearpage
\part{Integer separation and compatible prices}\label{partTests}
\section{The integer separation problem}\label{intro}

Let $w\in\N$, $N=2^w$ and $[N]=\{0,\ldots,N-1\}$. The crossing on
four letters is the integer array
\begin{equation}\label{crossing}
 X_w(a,b,c,d)=[a=c][b=d]\qquad (a,b,c,d\in[N]).
\end{equation}
Here and below $[E]$ is the indicator of a statement $E$, and $0\in\N$.
I separate \eqref{crossing} from a list of arrays
\begin{equation}\label{legal}
 W(a,b,c,d)=\sum_{i,j\in[2^u]}\ \sum_{s,t\in[2^v]}
 A(a,i,t)B(b,i,s)C(c,j,s)D(d,j,t).
\end{equation}
The tables take values in $\{-1,0,1\}$ and $u,v\in\N$ satisfy $u+v\le w$.
I call \eqref{legal} a legal column. The tables and the two widths can
vary with the column. The two opposite edges of each width are important
in this definition. The bound $\|W\|_\infty\le N^2$ alone does not express
the required factorization.

For a finite set $I$ let $W$ also denote a matrix with columns
$W_1,\ldots,W_r\in\Z^I$. I write $Wc=\sum_{j=1}^r c_jW_j$ and use
the unnormalized pairing $\ip fY=\sum_{i\in I}f_iY_i$. An integer test
for $X\in\Z^I$ of height at most $B$ is a vector $f\in\Z^I$ satisfying
\begin{equation}\label{test}
 \|f\|_\infty\le B,\qquad W^{\mathsf T}f=0,\qquad \ip fX\ne0 .
\end{equation}
I first give a consequence of the failure of \eqref{test}. It holds
without any restriction on the entries of the integer matrix $W$.

\begin{theorem}[Integer steps]\OrbHeading\label{walk}\ignorespaces
Let $m\ge1$ and $p\ge0$ be integers, $|I|<4^p$ and
$\|X\|_\infty\le1$. If there is no test of height at most $(2p+1)m$,
there are $Y_h\in\Z^I$ and $c_h\in[-1,1]^r$, $1\le h\le m$, such that
\begin{equation}\label{steps}
 \sum_{h=1}^mY_h=X,\qquad \sum_{h=1}^mc_h=0,\qquad
 \|Y_h-Wc_h\|_\infty\le3/m\quad(1\le h\le m).
\end{equation}
Conversely, if $f\in\Z^I$, $W^{\mathsf T}f=0$ and $3\|f\|_1<m$, then
$f$ vanishes on the real vector space
\begin{equation}\label{near}
 \cU_m(W)=\spn\{Y\in\Z^I\mid \exists c\in\R^r,\ 
                  \|Y-Wc\|_\infty\le3/m\}.
\end{equation}
\end{theorem}

I call \eqref{steps} a walk of length $m$. The same matrix occurs at
every step. The second equality is a condition on the coefficients
themselves, including when the columns are linearly dependent. In
\eqref{near} there is no restriction on the size of $c$. Lemma~\ref{bounded} shows that
imposing $\|c\|_\infty\le1$ leaves the space unchanged for each $m$.

\subsection{Separation at arbitrarily large widths}\label{normalization}
I now take $I=[N]^4$, $X=X_w$ and $p=2w+1$. Then $|I|=N^4<4^p$.
For a positive integer $D$ write
\[
   R_D(w)=2^{\floor{w/D}} .
\]
Let $\Sep(C,D,w)$ mean that every list of $r\le R_D(w)$ legal columns
has a test \eqref{test} with $B=N^C$. The order of the quantifiers in
the separation assertion is
\begin{equation}\label{sep}
 \exists C,D\in\N,\quad D>0,\qquad
 \forall w_0\in\N\quad\exists w\ge w_0\quad \Sep(C,D,w).
\end{equation}
In particular the width precedes the list and the test follows the list.

\begin{theorem}[Separation at a fixed divisor]\OrbHeading\label{cofinal}\ignorespaces
Fix $D\ge1$. Each of the following assertions is equivalent to the other
two. In each assertion the exponent is a natural number independent of
$w$ and of the list.
\begin{enumerate}
\item\label{equiv1} For some $C$, $\Sep(C,D,w)$ holds at arbitrarily large $w$.
\item\label{equiv2} For some $A$, at arbitrarily large $w$, every legal list of
length at most $R_D(w)$ satisfies $X_w\notin\cU_{N^A}(W)$.
\item\label{equiv3} For some $A$, at arbitrarily large $w$, no legal list of
length at most $R_D(w)$ admits a walk \eqref{steps} to $X_w$ of length $N^A$.
\end{enumerate}
In passing from \textup{(i)} to \textup{(ii)} I may take $A=C+5$.
In passing from \textup{(iii)} to \textup{(i)} I may take $C=A+1$.
\end{theorem}

The distinction between $W\R^r$ and $\cU_m(W)$ is already present for
one column in two coordinates. With $W_1=(1,32)$ and $X=(1,0)$,
linear independence holds, whereas the least height of a test is $32$.
At $m=99$ the space \eqref{near} is all of $\R^2$. At $m=100$ it is
the line through $W_1$. The calculation in \sref{walk-proof} also gives
a walk with eight steps for this example.

\subsection{Relation with the price comparison}
The comparison in \cite{OAI} gives the unrestricted exponential
range in \eqref{sep} by an obstruction to expansion. I use the
construction in \cite{OrbSources,Archive} for this input. The finite
equivalences below make precise which part of the proof would have
to be replaced to dispense with that construction.

\pfstep{Finite Fourier approximation}
I use a finite Fourier average to approximate $hX/m$ simultaneously
in all coordinates, modulo $\Z^I+W\R^r$. Taking differences proves
\Th{walk}. The loss of four powers of $N$ in using an integer test
comes from the number of coordinates. One more power makes the
inequality in \Th{walk} strict. The proof is given in \sref{walk-proof}.

\pfstep{The polynomial and polygon criteria}
In \sref{poly} I replace the linear form by a polynomial of degree $d$
which vanishes to order at least $\delta d$ along $W\R^r$.
Sections~\ref{onecut} and~\ref{strips} give direct constructions.
In \sref{matching} I give a lower bound for the number of errors
one can choose in distinct rows and distinct columns.
In \sref{polygon} I relate \eqref{sep} to expansions of polygons.
The forward implication treats all reciprocal widths on the same
square. The converse uses a bound on the number of replacements.
The divisor may change in this last comparison.

\pfstep{Arithmetic application}
Section~\ref{prices} specifies the price pair used in the application.
For the splitting field of $x^3-x-1$, let $g_p$ be a Frobenius
permutation at $p\ne23$, and let $\nu(g)$ count the letters moved by
$g$. In \sref{turn} I express both $\nu(g_p)-2$ and $\nu(g_p^2)$
in terms of the same matrix commutator sum. Section~\ref{estimate}
bounds the logarithmic measure of dilations on which the sum with
weight $(p-1)p^{-2}\log p\,\nu(g_p^2)$ is large. Only one Frobenius
direction is needed. Theorem~\ref{read} recovers the contribution of
each prime from two consecutive cells of the prime cylinder.
Corollary~\ref{volumeprice} uses the two volumes over a single interval
and a parity sum to bound the price of a function of the observations.
If I allow the minimum length of the dilation intervals to decrease,
I can arrange that each dilation selects every prime of
$[X_0/b,bX_0)$. In \Prop{moving} I evaluate the resulting sum by
the fixed-field Chebotarev theorem.

\section{Integer steps and real spans}\label{walk-proof}

I use finite averaging. I give the
details since the same choice of coefficients in all the coordinates
is needed for \eqref{steps}. Put $e(t)=\exp(2\pi\mathrm i t)$ and
$\|t\|_{\R/\Z}=\min_{a\in\Z}|t-a|$.

\begin{lemma}[Simultaneous approximation]
Under\OrbHeading\label{grid} the hypotheses of the first assertion of \Th{walk}, for every
$0\le h\le m$ there are $a_h\in[0,1)^r$ and $Z_h\in\Z^I$ satisfying
\begin{equation}\label{chain}
 \left\|\frac hm X-Wa_h-Z_h\right\|_\infty\le\frac1m .
\end{equation}
I may take $a_0=a_m=0$, $Z_0=0$ and $Z_m=X$.
\end{lemma}

\begin{proof}
Put $H=(2p+1)m$. Choose a positive multiple $L$ of $m$ such that
$L>H\|W_j\|_1$ for each $j$. For fixed $h$ put
\[
   G=\{0,1/L,\ldots,(L-1)/L\}^{r},\qquad
   \theta(a)=hX/m-Wa .
\]
Write $\mathbb E$ for the uniform average over $G$. For $n\in\Z^I$
with $\|n\|_\infty\le H$, summing geometric progressions gives
\begin{equation}\label{fourier}
 \mathbb E\,e(\ip n{\theta(a)})
   =e(h\ip nX/m)\prod_{j=1}^r [L\mid\ip n{W_j}]
   =[W^{\mathsf T}n=0].
\end{equation}
Indeed $|\ip n{W_j}|<L$. If all these integers vanish, then
$\ip nX=0$ by the failure of \eqref{test}. Thus each average in
\eqref{fourier} is nonnegative, and the one at frequency zero is $1$.

\pfstep{The coefficient comparison}
For an integer $b\ge1$ write
\[
 K_b(t)=\left|\sum_{a=0}^{b-1}e(at)\right|^2
       =\sum_{n\in\Z}\kappa_b(n)e(nt),\qquad
 \kappa_b(n)=\max(0,b-|n|).
\]
For $|u|<m$ the triangle inequality gives
$\kappa_{2m}(n-u)\ge\kappa_m(n)$. Hence
\[
 (\kappa_{2m}*\kappa_m)(n)
 \ge\kappa_m(n)\sum_{|u|<m}\kappa_m(u)=m^2\kappa_m(n).
\]
Convolution with a nonnegative sequence preserves the inequality.
Iterating, the coefficients of $K_{2m}^pK_m$ dominate those of
$m^{2p}K_m$.

Put $F=\prod_{i\in I}K_{2m}(\theta_i)^pK_m(\theta_i)$, and let $F_i$ be
the product with only $K_{2m}(\theta_i)^p$ omitted. Each coordinate
frequency has modulus at most $p(2m-1)+m-1\le H$. By \eqref{fourier} and
the positive constant coefficient of $F$ I have
\begin{equation}\label{comparison}
 \mathbb EF>0,\qquad \mathbb EF\ge m^{2p}\mathbb EF_i .
\end{equation}

\pfstep{Exclusion of the exceptional coordinates}
If $\delta_i=\|\theta_i\|_{\R/\Z}>1/m$, the geometric sum defining
$K_{2m}$ has modulus at most $|\sin(\pi\theta_i)|^{-1}\le(2\delta_i)^{-1}$.
It follows from \eqref{comparison} that
\[
 \mathbb E\bigl(F[\delta_i>1/m]\bigr)
       \le(m^2/4)^p\mathbb E F_i\le 4^{-p}\mathbb EF .
\]
Summing over $i$ gives strictly less than $\mathbb EF$.
There is therefore an $a_h\in G$ with all distances at most $1/m$.
Choosing a nearest integer in each coordinate gives \eqref{chain}.
For the two endpoints the stated choices give equality with error zero.
\end{proof}

\begin{proof}[Proof of \Th{walk}]
Use the choices in \Lem{grid}, and put
\[
 E_h=hX/m-Wa_h-Z_h,\qquad
 Y_h=Z_h-Z_{h-1},\qquad c_h=a_{h-1}-a_h\quad(1\le h\le m),
\]
where $E_0=0$. Both sums in \eqref{steps} telescope.
Since $a_h\in[0,1)^r$, the coefficients have absolute value at most $1$.
Finally $Y_h-Wc_h=X/m+E_{h-1}-E_h$, which proves the bound $3/m$.

For the converse take a generator $Y$ in \eqref{near}. The number
$\ip fY=\ip f{Y-Wc}$ is an integer of absolute value at most
$3\|f\|_1/m<1$. It is zero. By linearity $f$ vanishes on $\cU_m(W)$.
\end{proof}

\begin{proof}[Proof of \Th{cofinal}]
Assume (i). Take $m=N^{C+5}$. At each of the given widths $w\ge2$,
\[
   3\|f\|_1\le3N^4\|f\|_\infty\le3N^{C+4}<m .
\]
The second part of \Th{walk} gives (ii). Each step in \eqref{steps}
belongs to $\cU_m(W)$, so that (ii) gives (iii). Assume (iii) and take
$m=N^A$, $p=2w+1$. By the first part of \Th{walk}, every list under
consideration has a test of height at most $(4w+3)N^A\le N^{A+1}$
for $w\ge5$. This gives (i) with the same $D$.
\end{proof}

\subsection{A finite set of generators}
Write $\cY_m(W)$ for the set in braces in \eqref{near} with the additional
condition $\|c\|_\infty\le1$.

\begin{lemma}\OrbHeading\label{bounded}\ignorespaces
For every integer matrix $W$ and every $m\ge1$ I have
$\cU_m(W)=\spn\cY_m(W)$. If $I\ne\varnothing$ and
$S=\max_{i\in I}\sum_j|W_j(i)|$, then every $Y\in\cY_m(W)$ satisfies
$\|Y\|_\infty\le S+3/m$.
\end{lemma}
\begin{proof}
Given $Y,c$ in \eqref{near}, put $b_j=\floor{c_j}$. Then
$Y-Wb$ is integral and $(Y-Wb)-W(c-b)=Y-Wc$ with $c-b\in[0,1)^r$.
Also $W_j\in\cY_m(W)$, by using the $j$th unit vector. Thus
$Y=(Y-Wb)+Wb$ belongs to the indicated span. The reverse inclusion
is immediate. The bound follows from the triangle inequality.
\end{proof}

Only the spans are equal. Subtracting integer parts separately at the
steps of a walk can change both sums in \eqref{steps}.

\begin{example}\OrbHeading\label{eight}\ignorespaces
Let $W_1=(1,32)$ and $X=(1,0)$. All detecting integer forms are
$(32t,-t)$ with $t\in\Z\setminus\{0\}$. For $p=1$ and $m=8$ the
height in \Th{walk} is $24$. I may take $a_h=h/8$,
$Z_h=(0,-4h)$ for $0\le h<8$, and $a_8=0$, $Z_8=X$.
The error in \eqref{chain} vanishes at every step. Taking differences gives
\[
\begin{array}{c|rrr}
 h &Y_h&c_h&Y_h-Wc_h\\ \hline
 1,\ldots,7 &(0,-4)&-1/8&(1/8,0)\\
 8 &(1,28)&7/8&(1/8,0)\\ \hline
 \text{sum}&(1,0)&0&(1,0).
\end{array}
\]
For $f=(32,-1)$ I have $3\|f\|_1=99$. At $m=99$, the vector $(0,1)$
differs from $W_1/33$ by $(-1/33,1/33)$, so that $\cU_{99}(W)=\R^2$.
By \Th{walk}, $\cU_{100}(W)=\R W_1$. In particular the strict
inequality on $3\|f\|_1$ cannot in general be weakened to equality.
\end{example}

\section{The polynomial criterion}\label{poly}

Let $M=|I|\ge1$, $U=W\R^r$ and $S=\max_i\sum_j|W_j(i)|$.
For a polynomial $P$ in the coordinates indexed by $I$, let $L(P)$
be the sum of the absolute values of its coefficients. I say that
$P$ vanishes to order at least $k$ along $U$ if
\begin{equation}\label{ord}
  [z^j]P(u+zv)=0\qquad(u\in U,\ v\in\R^I,\ 0\le j<k).
\end{equation}
The direction $v$ is arbitrary. A high degree is permissible if the
order in \eqref{ord} grows in proportion to the degree.

\begin{proposition}\OrbHeading\label{polynomial}\ignorespaces
Let $m,p,k\in\N$. Let $P\in\Z[(x_i)_{i\in I}]$ have degree $d\ge1$ and satisfy
\eqref{ord} with $1\le k\le d$. Suppose $m\ge3$ and
\begin{equation}\label{polybound}
             L(P)[M(S+1)]^d(3/m)^k<1.
\end{equation}
Then $P$ vanishes on $\cU_m(W)$. In particular, if $P(X)\ne0$,
$\|X\|_\infty\le1$, $X\in\Z^I$ and $4^p>M$, there is a test of height
at most $(2p+1)m$.
\end{proposition}
\begin{proof}
Take a basis $Y_1,\ldots,Y_s$ of $\cU_m(W)$ from $\cY_m(W)$, using
\Lem{bounded}. If $s=0$ use $P(0)=0$. Otherwise write $Y_i=A_i+E_i$,
with $A_i\in U$, $\|A_i\|_\infty\le S$ and $\|E_i\|_\infty\le3/m$.
Consider
\[
          P\left(\sum_{i=1}^s t_i(A_i+zE_i)\right).
\]
By \eqref{ord} the coefficients of $z^j$ for $j<k$ vanish for every
real $t$ and hence identically as polynomials in $t$. I retain the
remaining terms and put $z=1$. A monomial of degree $b\le d$ with
coefficient $1$ contributes to the absolute coefficient sum in $t$ at most
\[
 s^b\sum_{j=k}^{b}\binom bj S^{b-j}(3/m)^j
 \le [s(S+1)]^d(3/m)^k.
\]
Indeed the two coordinate forms have absolute coefficient sums at most
$sS$ and $3s/m$, respectively. Since $s\le M$, \eqref{polybound} bounds
the absolute coefficient sum of $P(\sum_i t_iY_i)$ by a number less than
$1$. This polynomial has integer coefficients. They are all zero.
If $P(X)\ne0$, no sum of generators can equal $X$, and \Th{walk} applies.
\end{proof}

\begin{corollary}\OrbHeading\label{polycof}\ignorespaces
For a fixed $D\ge1$ the assertions of \Th{cofinal} are equivalent
to the following assertion. There exist $B\ge0$ and $0<\delta\le1$
such that at arbitrarily large $w$, for every legal list of length at
most $R_D(w)$ there is an integer polynomial $P$ of degree $d\ge1$
with $P(X_w)\ne0$, $L(P)\le N^{Bd}$ and order $k\ge\delta d$
along $W\R^r$.
\end{corollary}
\begin{proof}
An integer test gives $P(Z)=\ip fZ$ with $B=C+4$ and $\delta=1$.
Conversely, by \eqref{legal} each entry is a sum of at most
$2^{2(u+v)}\le N^2$ signed terms. Since $r\le N$, I have $S\le N^3$.
Take
\[
 A=1+\ceil{(B+8)/\delta},\qquad m=N^A .
\]
For $w\ge5$, $M(S+1)\le N^8$ and $3/m<N^{1-A}$. Thus
\[
 L(P)[M(S+1)]^d(3/m)^k<N^{(B+8)d-(A-1)k}\le1 .
\]
By \Prop{polynomial} I may take $C=A+1$.
\end{proof}

The polynomial can vary with the list, as can its degree.
The constants $B,\delta$ precede the choice of width. The implication
from separation uses only linear polynomials. The reverse implication
allows one to use ordinary determinants and other polynomials of growing
degree.

\begin{remark}\OrbHeading\label{ordersupport}\ignorespaces
Here is one way to obtain a high order of vanishing. Suppose $P$ vanishes
on every sum of $R$ scalar multiples of legal columns, where $R\ge r$.
Take $Y$ in the span of the $r$ given columns. Every individual coordinate
vector is legal. In \eqref{legal} take $u=v=0$ and use four indicators.
Consequently $P(Y+Z)=0$ whenever $Z$ has at most $R-r$ nonzero entries.
Each monomial of degree at most $R-r$ is supported on such a set of
entries. Restriction to that set shows that its coefficient vanishes.
This gives order at least $R-r+1$. One must still control the degree
and coefficient sum and have $P(X_w)\ne0$.
\end{remark}

\section{Separation using one matrix decomposition}\label{onecut}

Use rows $(a,b)$ and columns $(c,d)$. The matrix of $X_w$ is the
identity of order $n=N^2$. For fixed $s,t$ in \eqref{legal} put
\[
 U_{st}(a,b)=\sum_i A(a,i,t)B(b,i,s),\qquad
 V_{st}(c,d)=\sum_j C(c,j,s)D(d,j,t).
\]
Then $W=\sum_{s,t}U_{st}V_{st}^{\mathsf T}$. The entries of both
factors have absolute value at most $N$. For a list with widths
$(u_j,v_j)$ let $R=\sum_j4^{v_j}$. Every real combination of the
listed matrices has rank at most $R$.

\pfstep{The determinant}
Suppose $R\le(1-\delta)n$ with $0<\delta\le1$. Take $P(Z)=\det Z$.
Then $P(X_w)=1$, $d=n$ and $L(P)=n!\le N^{2n}$.
A term of degree $j$ in $\det(Y+zZ)$ uses $n-j$ columns of $Y$.
If $Y$ is in the span, such a term vanishes for $n-j>R$, by
multilinearity in the columns. Hence $k=n-R\ge\delta n$ is permissible
in \eqref{ord}. For $w\ge5$ and $r\le N$, the proof of
Corollary~\ref{polycof} gives $C=2+\ceil{10/\delta}$.

\pfstep{A direct count}
Here a smaller exponent follows by counting the possible values of
integer linear forms. I record the endpoint, since I use it a second
time in \sref{strips}.

\begin{lemma}\OrbHeading\label{box}\ignorespaces
Let $N\ge2$, $C\ge1$ and $a\ge1$ be integers. For $R$ integer
linear forms in $n\ge1$ variables, each with coefficient sum in absolute
value $\sum_i|b_i|\le N^a$, suppose $(C+a)R\le Cn$. They have a common
nonzero integer zero of sup norm at most $N^C$.
\end{lemma}
\begin{proof}
On $\{0,\ldots,N^C\}^n$ the values of each form lie in an integer
interval of length at most $N^{C+a}$. Also
\[
 (N^{C+a}+1)^R\le(N^{C+a}+1)^{Cn/(C+a)}<(N^C+1)^n .
\]
The strict inequality follows from $(x+1)^t>x^t+1$ for $x>0$, $t>1$,
with $x=N^C$ and $t=(C+a)/C$. Two points give the same values.
Take their difference.
\end{proof}

\begin{proposition}\OrbHeading\label{direct}\ignorespaces
For $w\ge1$ and $C\ge1$ a test of height at most $N^C$ exists
whenever $(C+3)R\le Cn$.
\end{proposition}
\begin{proof}
Apply \Lem{box} with $a=3$ to the $R$ linear forms with coefficient
vectors $U_{st}$. Let $g$ be a common nonzero integer zero. Choose
$x\in[N]^2$ with $g(x)\ne0$ and put $f(a,b,c,d)=g(a,b)[(c,d)=x]$.
It annihilates each column and gives $g(x)$ on $X_w$.
\end{proof}

At $R\le n/2$, \Prop{direct} gives $C=3$. In the range of the determinant
calculation the latter gave $C=22$. The factors can also be obtained
using rows $(a,d)$ and columns $(b,c)$, with $4^{u_j}$ in place of
$4^{v_j}$. The following pair explains why it is useful to make this
choice separately for different members of the list.

\begin{example}\OrbHeading\label{twocol}\ignorespaces
For $w\ge1$ put
\[
           W_1=[a=d][b=c],\qquad W_2=[a=b][c=d].
\]
The first column uses $(u,v)=(0,w)$, copying the letters on $t,s$.
The second uses $(w,0)$, copying on $i,j$. On the first matrix
decomposition $W_1$ is a permutation matrix. On the second $W_2$
is a permutation matrix. Thus neither decomposition gives a rank
deficit for the span. Evaluation at $(0,1,0,1)$ nevertheless vanishes
on both columns and takes the value $1$ on $X_w$.
\end{example}

\section{Two intersecting strips}\label{strips}

Partition the list, and decompose each member of the first part
using the first matrix decomposition of \sref{onecut}, each member
of the second using the other one. It suffices to annihilate the
individual products
\begin{equation}\label{channels}
 U_i(a,b)V_i(c,d)\quad(1\le i\le q),\qquad
 A_i(a,d)B_i(b,c)\quad(1\le i\le p).
\end{equation}
All factors are integral and have entries bounded by $N$ in absolute
value. The two successive flags in Bulgaru \cite[\S11.1]{Bulgaru}
suggest the choice of the two families of equations below. I need
integer solutions with a prescribed height. I count in two boxes,
with different side lengths in the second box.

\begin{proposition}[Unequal side lengths]\OrbHeading\label{twostrips}\ignorespaces
Let $w,\beta,h,m$ be positive integers and $2m\le N=2^w$. Suppose
\begin{align}
 (\beta+2)(pm+m)&\le\beta N,\label{firstbox}\\
 2(h+\beta+4)q+(2h+\beta+5)pm(m+1)+2hm^2
 &<2(2h+\beta+1)Nm .\label{secondbox}
\end{align}
There is an integer test for $X_w$ against all products \eqref{channels}
of height at most $N^{h+\beta+1}$.
\end{proposition}

\begin{proof}
Choose distinct $d_1,\ldots,d_m\in[N]$. I choose integer vectors
$x_l$ and letters $c_l$ in the order $l=m,m-1,\ldots,1$ such that
\begin{equation}\label{frame}
 \|x_l\|_\infty\le N^\beta,\quad x_l(c_l)\ne0,\quad
 x_l(c_j)=0\ (l<j),\quad
 \ip{x_l}{A_i(\,\cdot\,,d_k)}=0\quad(\text{all }i,k).
\end{equation}
In fact there are at most $pm+m$ homogeneous equations at each step,
of coefficient sum at most $N^2$. Apply \Lem{box} and
\eqref{firstbox}, and choose any nonzero coordinate of the resulting
vector. In particular the $c_l$ are distinct.

For vectors $Y_j,G_j$ with $N$ coordinates each, put
\begin{equation}\label{stripsum}
 F(a,b)=\sum_{j=1}^m Y_j(a)[b=d_j]+\sum_{j=1}^m x_j(a)G_j(b).
\end{equation}
I impose the following equations, with $i$ ranging through the
corresponding family in \eqref{channels},
\begin{align}
 \ip F{U_i}&=0,\qquad G_j(d_k)=0\quad(1\le j,k\le m),\label{ordinary}\\
 \ip{Y_j}{A_i(\,\cdot\,,d_k)}&=0,\qquad
 \ip{G_j}{B_i(\,\cdot\,,c_k)}=0\quad(1\le j\le k\le m).\label{triangular}
\end{align}

\pfstep{Count in the second box}
Take the $Y$ entries in $[N^{h+\beta+1}]$ and the $G$ entries in
$[N^h]$. This gives $N^{(2h+\beta+1)Nm}$ choices. In $\ip F{U_i}$,
the coefficient of each $Y$ entry has modulus at most $N$ and that of
each $G$ entry at most $N^{\beta+2}$. The number of possible values
is at most $2mN^{h+\beta+3}\le N^{h+\beta+4}$. Indeed a form
$\sum a_j z_j$ with $z_j\in[L_j]$ takes at most
$1+\sum|a_j|(L_j-1)$ integer values. The other three counts are
\[
\begin{array}{lcc}
\text{forms}&\text{number}&\text{values per form, at most}\\ \hline
 Y\text{ in }\eqref{triangular}&pm(m+1)/2&N^{h+\beta+3}\\
 G\text{ in }\eqref{triangular}&pm(m+1)/2&N^{h+2}\\
 G_j(d_k)&m^2&N^h .
\end{array}
\]
Condition \eqref{secondbox} makes the product of the bounds strictly
smaller than the number of choices. Taking a difference gives a nonzero
solution. At $b=d_k$ only $Y_k$ contributes to \eqref{stripsum}.
Elsewhere only the second sum contributes. Thus
$\|F\|_\infty\le N^{h+\beta+1}$.

\pfstep{Selection of the output column}
If some $Y_k$ is nonzero, take the largest such $k$ and a letter $c$
with $Y_k(c)\ne0$. Use the output column $(c,d_k)$.
The first sum in \eqref{stripsum} pairs to zero against
$A_i(a,d_k)B_i(b,c)$ by \eqref{triangular}, and the second by
\eqref{frame}. Moreover $F(c,d_k)=Y_k(c)$.

If all $Y_j$ vanish, take the largest $l$ with $G_l\ne0$ and choose
$d$ such that $G_l(d)\ne0$. At $(c_l,d)$ the second family of
\eqref{triangular} gives the required zero pairings, and
$F(c_l,d)=x_l(c_l)G_l(d)\ne0$ by \eqref{frame}. In either case,
writing $z$ for the chosen output, $f(a,b,c,d)=F(a,b)[(c,d)=z]$
has the desired properties by \eqref{ordinary}.
\end{proof}
\begin{proposition}[Equal side lengths]\OrbHeading\label{equalbox}\ignorespaces
Let $w,\beta,h,m$ be positive integers, $m\le N=2^w$. Assume
\eqref{firstbox} and
\[
 (h+\beta+5)\big(q+p\,m(m+1)+m^2\big)\le 2hNm.
\]
There is an integer test against \eqref{channels} of height at most
$N^{h+\beta+2}$.
\end{proposition}
\begin{proof}
Keep \eqref{frame} and use the same side length $N^h$ for all the
$Y_j,G_j$. The $q+p\,m(m+1)+m^2$ equations in
\eqref{ordinary} and \eqref{triangular} have $2Nm$ unknowns.
In a row coming from $U_i$, the coefficient of $G_j(b)$ has
absolute value at most $N^{\beta+2}$, by summation over $a$.
The other coefficients are bounded by $N$. Since $2Nm\le N^3$,
each row has coefficient sum at most $N^{\beta+5}$. Apply
\Lem{box}. The same choice of the output column gives a nonzero
reading. In \eqref{stripsum} the height is at most
$N^h+mN^{\beta+h}\le N^{h+\beta+2}$.
\end{proof}

\subsection{Ranges of list lengths}
For instance, if I use the first decomposition for $v_j\le i$ and
the second for $v_j>i$, the counts satisfy
\[
       q=\sum_{v_j\le i}4^{v_j},\qquad
       p=\sum_{v_j>i}4^{u_j}\le\sum_{v_j>i}4^{w-v_j}.
\]
One may also interchange the two decompositions. To apply
\Prop{twostrips} to an arbitrary list I have to choose the partition
and $m$. I state the numerical input from \cite{Archive} separately.

\begin{inputthm}[Choice of the two families]\OrbHeading\label{choice}\ignorespaces
For each row of the following table and every legal list satisfying
its first column one can choose the orientation, the two families and
$m\ge1$ with $2m\le N$ so that \eqref{firstbox} and \eqref{secondbox}
hold with the indicated $\beta,h$.
\[
\begin{array}{lrrr}
\text{condition}&\beta&h&C=h+\beta+1\\ \hline
 2r+25\le3w       &5&31&37\\
 2r+52\le3w       &4&22&27\\
 5r+97\le8w       &38&7247&7286\\
 5r+161\le8w      &19&729&749\\
 11r+361\le18w    &96&65035&65132\\
 11r+451\le18w    &66&22708&22775
\end{array}
\]
\end{inputthm}

At $w=1000$ the largest permitted list lengths in the six rows are,
respectively, $1487,1474,1580,1567,1603,1595$. For example the last
row costs less in height than the fifth and gives up eight columns.

\noindent
The choices are made in the
\phase{simultaneous/unequal/PrimeOrbUnequalFit29.lean}{width estimates}
and the \phase{simultaneous/unequal/PrimeOrbUnequalHeight29.lean}{assembly argument}.
For the particular interval choices and their integer margins see
\phase{simultaneous/flags/Unequal.md}{the count with two side lengths}.

\begin{corollary}\OrbHeading\label{ranges}\ignorespaces
In each row of \Inp{choice}, the corresponding lists admit tests of
height at most $N^C$.
\end{corollary}
\begin{proof}
Apply \Prop{twostrips}, interchanging $b$ and $d$ when required.
This preserves $X_w$. Sum the zero pairings over the products in each
member of the list.
\end{proof}

There is also a test with $C=33$ for $w\ge3$ and $r\le w+2$ by
\gitref{verification/prime-orb-phase2/work/orb-det-main29/PrimeOrbTwoExtra29.lean}{the two extra columns argument}
in \cite{Archive}. None of the linear ranges suffices for \eqref{sep}.

\subsection{Rank after choosing the vectors}
I record a variant for a prescribed choice of \eqref{frame}.
Take $1\le m\le N$, $w,h>0$ and allow $\beta=0$. Suppose that for each
$k$ both families $A_i(\,\cdot\,,d_k)$ and $B_i(\,\cdot\,,c_k)$ have
rational rank at most $n_0$. Let $\rho$ be the rational rank of the
ordinary forms $\ip F{U_i}$ in the $2Nm$ variables after substitution
of \eqref{stripsum}. Then the condition
\begin{equation}\label{rankafter}
 (h+\beta+5)\bigl(\rho+n_0m(m+1)+m^2\bigr)\le 2hNm
\end{equation}
gives a test of height at most $N^{h+\beta+2}$.

Indeed choose bases from the original rows, separately for each
family and each $k$. The retained equations have integer coefficients
and imply all the others. Their coefficient sums are at most
$N^{\beta+5}$, since $2Nm\le N^3$. Apply \Lem{box} with $C=h$.
The selection of the output column is unchanged. In this variant
the rank is measured after the vectors are fixed. Condition
\eqref{rankafter} gives no rule for choosing them.

\section{The ordered integral at a pivot}\label{pivot}
\begingroup

\newcommand{\src}[2]{\href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/33109f93cfcc88a13c5d8e797a1ceb4c0ddc4609/verification/prime-orb-phase2/work/#1}{#2}}

Let the successive increments of a planar path be
$q_i=u_i\mathbf j+v_i\mathbf k$. In $\prod_i(1+tq_i)$ I put
earlier factors on the left. The coefficient of $t^2$ is
$I=\sum_{i<j}q_iq_j$. Since $\mathbf j\mathbf k=\mathbf i$ and
$\mathbf k\mathbf j=-\mathbf i$,
\begin{equation}\label{areareading}
 [\mathbf i]I=\sum_{i<j}(u_iv_j-v_iu_j)=2\,\mathrm{Area}.
\end{equation}
Indeed, add the signed areas of the triangles from the origin to
successive vertices, starting the walk at the origin. For an open
path I add the chord $-S$, $S=\sum_iq_i$. The change in $I$ is
$S(-S)=|S|^2$. Thus the chord makes no change in \eqref{areareading}.
The \phase{area/Quaternion.md}{mixed coefficient} used in the price
calculation is twice \eqref{areareading}. For a horizontal unit step
followed by a vertical unit step the area, the integral coordinate
and the mixed coefficient are $1/2,1,2$. Interchanging the steps
changes the three signs.

Fix a column $p$. For an integer test vector $f$ annihilating
$W_j$ for $j\ne p$, put
\[
 a_f=\ip f{W_p},\qquad b_f=\ip f{X_w}.
\]
Apply \eqref{areareading} to $(a_f,b_f)$ followed by $(a_g,b_g)$.
The result is $a_f b_g-a_g b_f$. If $g$ separates the entire list,
the result is $a_f b_g$. In this use of the integral I must also
detect the pivot. The following example gives the exact cost.

\begin{proposition}\OrbHeading\label{pivotcost}\ignorespaces
For each $w\ge3$ there is a list of $w+2$ legal columns with a
test of height one for $X_w$. For every $p$ the least height of an
integer vector annihilating the other columns and detecting $W_p$
is $2^{2(w-1)(w+1)}$.
\end{proposition}
\begin{proof}
Index the list cyclically by $0,\ldots,w+1$. Put
$P_l=(l,0,0,0)$, $B_0=2^{2(w-1)}$, and let
\[
 W_l=\mathbf 1_{P_l}-B_0\mathbf 1_{P_{l-1}}.
\]
These columns have widths $(w-1,1)$. In \eqref{legal} take
\[
\begin{aligned}
 A(a,i,t)&=[t=0][i=0][a=l]-[t=1][a=l-1],\\
 B(b,i,s)&=[b=0][s=0],\qquad C(c,j,s)=[c=0],\\
 D(d,j,t)&=[d=0]\big([t=0][j=0]+[t=1]\big).
\end{aligned}
\]
Here $l-1$ denotes the preceding cyclic index. The summand with
$t=0$ uses just $i=j=0$. For $t=1$ there are $B_0$ choices.
The indicator of $(1,0,1,0)$ separates $X_w$ from this entire list.

If $f$ annihilates all but $W_p$, then
$f(P_{p+t})=B_0^tf(P_p)$ for $0\le t\le w+1$. The remaining
pairing is $(1-B_0^{w+2})f(P_p)$. Its nonvanishing forces
$|f(P_p)|\ge1$. Take $f(P_p)=1$, use the recurrence on the list
and put zero elsewhere. This attains the stated height.
\end{proof}

The least integral exponent $C$ in $2^{Cw}$ is therefore $2w$.
At $w=17$ I obtain $2^{576}$ at every pivot, against $2^{561}$ in
the $C=33$ bound for $w+2$ columns. See the
\src{orb-det-main29/README.md}{determinant criterion} and the
\src{orb-det-main29/PrimeOrbCycleArea29.lean}{cyclic example}.
I use the chord identity in two other places, in routing and in
grafting exact expansions. I give the dependence of the resulting
price proof in \sref{audit}. In Part~\ref{partRows} I use a
closed path itself and compare two orders of multiplication.

\endgroup

\section{Modular approximation of the crossing}\label{matching}

Write $W$ for a contraction \eqref{legal} with integer tables, still
with $u+v\le w$. I call it signed when the entries of the four tables
belong to $\{-1,0,1\}$. An approximation of order $A$ to $X_w$ means
that
\begin{equation}\label{fitdef}
 \forall x\in[N]^4\quad\exists z_x\in\Z\qquad
 \left|X_w(x)-\sum_j b_jW_j(x)-N^A z_x\right|\le N^{-A}.
\end{equation}
I first allow arbitrary real $b_j$. The parity of the diagonal gives
the endpoint of the following estimate.

\begin{lemma}\OrbHeading\label{parityend}\ignorespaces
Let $w>0$, $C\in\N$ and $Q=N^{C+4}$. If \eqref{fitdef} holds at order
$C+4$, every integer $f$ with $\|f\|_\infty\le N^C$ and $W^{\mathsf T}f=0$
satisfies $\ip f{X_w}=0$.
\end{lemma}
\begin{proof}
Put $z=\sum_x f(x)z_x$. Then
\[
 |\ip f{X_w}-Qz|\le Q^{-1}\|f\|_1\le 1,\qquad
 |\ip f{X_w}|\le N^{C+2}<Q .
\]
If the first absolute value is less than one, integrality gives the
assertion. Otherwise $|f(x)|=N^C$ at every entry. The $N^2$ entries
on the diagonal then have an even sum, including when $C=0$. Since
$Q$ is even, the distance cannot be one.
\end{proof}

\subsection{The two approximation rules}
Let $F(A,D,w)$ assert that \eqref{fitdef} holds with at most $R_D(w)$
signed columns and
\[
             b_j=c_j/N^{A+9},\quad c_j\in\Z,\quad |c_j|\le N^{2A+9}.
\]
The injective coding in \orb{comparison/OrbSeparation.lean}{the earlier
formulation} gives the same condition. It preserves equality of letters,
and the identity code in $w$ bits is allowed. For the other rule I use
OpenAI's \pc{PatchCrossing}{crossing rule}.
It requires that for all $A,D\in\N$, $D>0$, there exist $B\in\N$ and a
threshold such that at every subsequent width \eqref{fitdef} holds with
at most $R_D(w)$ integer columns, face entries of modulus at most $N^B$
and $b_j=2^{e_j}$ with $e_j\in\Z$, $|e_j|\le Bw$.

\begin{proposition}\OrbHeading\label{rule}\ignorespaces
For $D\ge1$ and $w>0$,
\[
 \neg F(A,D,w)\ \Longrightarrow\ \Sep(2A+3,D,w),\qquad
 \Sep(C,D,w)\ \Longrightarrow\ \neg F(C+4,D,w).
\]
Consequently \eqref{sep} is equivalent both to failure of $F(A,D,w)$
at arbitrarily large widths for some fixed $A,D$, $D>0$, and to the
negation of the crossing rule.
\end{proposition}
\begin{proof}
If $\Sep(2A+3,D,w)$ fails, choose a list witnessing failure. In
\Lem{grid} take $p=2w+1$, $Q=N^A$, $m=Q^2$, $h=Q$ and
$L=Q^2N^9$. Indeed $4w+3<N^3$ and $\|W_j\|_1\le N^6$.
Write $a_h=c/L$. Multiplication of \eqref{chain} by $Q$ proves
$F(A,D,w)$. The second implication follows from \Lem{parityend}.

If \eqref{sep} fails, this same construction gives $F(A,D,w)$
eventually for each $A,D$. Multiply one table in column $j$ by $c_j$
and put $e_j=-(A+9)w$. This gives the crossing rule with $B=2A+9$.

Conversely suppose \eqref{sep} holds with $C,D$. Apply the proposed
crossing rule at $A=C+4$ and $D+1$, and now fix its $B$. Write each
table entry as a signed binary sum with $Bw+1$ digits. Expanding the
four factors in \eqref{legal} gives at most
\[
 R_{D+1}(w)(Bw+1)^4\le R_D(w)
\]
signed columns for all sufficiently large $w$. The inequality follows
since $w/D-w/(D+1)=w/(D(D+1))$. At a width supplied by \eqref{sep}
a test annihilating the expanded list detects $X_w$, contrary to
\Lem{parityend}.
\end{proof}

\subsection{Errors in distinct rows and columns}
With $Q=N^{C+4}$ I call $x$ an error if
\[
 \min_{z\in\Z}\left|X_w(x)-\sum_{j=1}^r b_jW_j(x)-Qz\right|>1/Q.
\]
The row of $x=(a,b,c,d)$ is $(a,b)$ and its column is $(c,d)$.

\begin{theorem}[Matching of errors, \cite{OrbSources}]\OrbHeading\label{match}\ignorespaces
Suppose $w>0$ and $\Sep(C,D,w)$ holds. Let $k$ be a positive divisor
of $N$. Take $r$ integer contractions with face entries of modulus
at most $N^B$, $B\in\N$, and arbitrary real coefficients. If
\[
                   2kr(Bw+1)^4\le R_D(w),
\]
then more than $kN/2$ errors can be chosen with distinct rows and
distinct columns.
\end{theorem}
\begin{proof}
Suppose at most $kN/2$ row and column labels cover all errors.
Identify both label sets with $[N]^2$ and take the union $U$ of the
chosen labels. Partition the first alphabet into $k$ equal parts.
Some part $A$ satisfies $|U\cap(A\times[N])|\le N/2$. Delete from
$[N]$ the second coordinates of these labels to obtain $F$.
Thus $|A|=N/k$, $|F|\ge N/2$, and $(A\times F)^2$ has no error.

Choose injections $[N]\to[k]\times A$ and $[N]\to[2]\times F$.
Together they take a pair $y$ to $(\eta(y),v(y))$, where
$\eta(y)\in[k]\times[2]$ and $v(y)\in A\times F$. For each tag $e$
pull a column $W_j$ back to
\[
  [\eta(y)=\eta(y')=e]W_j(v(y),v(y')).
\]
The indicator is a product of four one-letter conditions. Each factor
can therefore be inserted in its own table. The internal widths are
unchanged. After binary expansion, separation gives one test $f$
annihilating all these columns for every $e$ and detecting $X_w$.

The corresponding pullbacks of $X_w$ sum to $X_w$, since $v$ is
injective on each fixed tag. Choose a tag on which the pairing is
nonzero. Restrict $f$ to the two copies of that tag and transfer it
by $v$, extending by zero. The resulting integer form has the same
height bound, annihilates every $W_j$, and detects $X_w$. Its support
is contained in the error-free rectangle, so the proof of
\Lem{parityend} applies. This is a contradiction.

For any set $I$ of rows, its complement and its set of neighbors in
the error graph form a cover. Hence $N^2-|I|+|\Gamma(I)|\ge kN/2+1$.
Add $N^2-(kN/2+1)$ columns adjacent to every row. Hall's theorem
gives a matching of all the rows. Removing the added columns leaves
at least $kN/2+1$ errors.
\end{proof}

In particular let $E=2(D+1)$. For each fixed $B$, at every sufficiently
large width in \eqref{sep}, take $k=R_E(w)$ and $r\le R_E(w)$. The
hypothesis holds since $R_E(w)^2\le R_{D+1}(w)$ and the remaining
factor $2(Bw+1)^4$ is absorbed by $R_D(w)/R_{D+1}(w)$. The matching
then has more than $NR_E(w)/2$ entries. This is the
\orb{comparison/OrbMatching.lean}{frequent matching} of \cite{OrbSources}.

In particular the assertion allows dyadic tags $2^{e_j}$ with
$|e_j|\le Bw$. When $2k\mid N$, doubling $k$ doubles the matching bound, at the
cost of halving the available bound on $r$ at fixed $B,w,D$.

\subsection{Two restrictions on the widths}\label{widthrestriction}
For fixed $u,v$ without a restriction on their sum, the maximum
modulus of an entry of a signed contraction is $2^{2(u+v)}$. Constant tables with all entries equal to one attain the bound. Thus a bound of $N^2$ for
\emph{all} signed tables is equivalent to $u+v\le w$.

For one exact contraction the two rank bounds give different information.
In the grouping $12|34$, summation over $i,j$ leaves a factorization
through the $2^{2v}$ pairs $(s,t)$. In the grouping $14|32$ it factors
through $2^{2u}$ pairs $(i,j)$. In each grouping the target has rank
$N^2$ over $\Q$. Consequently an exact integer contraction requires
$u,v\ge w$, independently of the entry bound.

For example, take $u=2w,\ v=w$, identify $i,j$ with ordered pairs
and fix one pair $o$. Use the four tables
\[
 [i=(a,t)],\qquad [i=(s,b)],\qquad [j=o][s=c],\qquad [j=o][t=d].
\]
The only possible term has $i=(a,d)$, $s=c$, $t=d$ and $j=o$.
The remaining equality $(a,d)=(c,b)$ gives $X_w$. This is the
\orb{width/PrimeOrbRawWitness29.lean}{exact column} of \cite{OrbSources}.

\section{Expansions of polygons}\label{polygon}

I use the polygons of \cite{OAI}. I give the definitions because
the conditions on the output, and the order in which the parameters
are chosen, differ in the two assertions below.

\subsection{The two expansions}
Fix $\ell,w,s\in\N$. The sites are $0,\ldots,\ell-1$, in cyclic
order. A terminal word $x$ consists of $s$ pairs of $w$-bit letters.
A polygon $P$ has a finite set $\Omega$ of states. For every
$S\subset\N$ it has an operation $m_S$ on two states, with
\[
 m_S(m_S(y,y'),m_S(y',y))=y .
\]
On terminal words $m_S$ takes the coordinate of the first word at
indices in $S$ and that of the second elsewhere. On pairs $z=(x,y)$
use the product operation. A function at $i$ is local if its value on
$m_S(z,z')$ is its value on $z$ when $i\in S$ and on $z'$ otherwise.

For every edge $e=(i,j)$, $0\le i\le j<\ell$, take a width $d_e\ge0$
and two local maps $\alpha_e,\gamma_e$ at $i,j$, respectively, with
values in $[2^{d_e}]$. An integer weight $g$ on the pairs satisfies
\[
 g(m_S(z,z'))g(m_S(z',z))=g(z)g(z')\qquad(S,z,z'\ \text{arbitrary}).
\]
The value and the cost on a function $a$ on the edges are
\[
 P(x)=\sum_{y\in\Omega}g(x,y)
      \prod_e[\alpha_e(x,y)=\gamma_e(x,y)],\qquad
 D_P(a)=\sum_e d_e a(e).
\]
The load at a site is the cost of incidence, counting a loop twice.
I call $P$ small of height $C$ if $|\Omega|,\|g\|_\infty\le 2^{Cw}$
and every load is at most $32w$.

For $k,n,d,H\in\N$, both expansions use at most $2^d$ polygons $P_i$
with the same $\ell,w,s$, small of height $H$. No two crossing edges
of any $P_i$ may both have width at least $k$. The approximation with
coefficients $b_i$ means
\begin{equation}\label{almost}
 \forall x\quad\exists z\in\Z\qquad
 \left|P(x)-\sum_i b_iP_i(x)-2^nz\right|\le2^{-n}.
\end{equation}
The integer $z$ may vary with the terminal word.

\begin{definition}\OrbHeading\label{defs}\ignorespaces
Write $\Loose(P;k,n,d,H)$ if \eqref{almost} holds with arbitrary real
$b_i$ and with every load of $P_i$ at most the corresponding load of
$P$. Write $\Flat(P;k,n,d,H)$ if $b_i=2^{e_i}$, $e_i\in\Z$,
$|e_i|\le Hw$, and the widths of each $P_i$ are obtained from those
of $P$ by a finite sequence of the following moves. At four sites in
cyclic order remove $k$ from each diagonal and add $u$ to each edge
of one pair of opposite sides and $v$ to each edge of the other pair,
where $u,v\in\N$ and $u+v\le k$. All widths remain nonnegative.
\end{definition}

Each move weakly decreases every load. Thus $\Flat$ implies $\Loose$.
A square input has $\ell=s=4$, is small of height $0$, has width $w$
on each diagonal and zero elsewhere, and satisfies
\[
 P((a,a),(b,b),(c,c),(d,d))=X_w(a,b,c,d).
\]
One such input uses a single state of weight one and compares the
first letters on the two diagonals.

\subsection{The uniform assertion}
For either $\mathcal E=\Flat$ or $\Loose$ let $\mathcal P(\mathcal E)$
denote the following assertion,
\begin{equation}\label{web}
\begin{gathered}
 \exists\,\ell,C,A,D,J\in\N,\quad D,J>0,\quad
 \forall H\in\N\quad\forall w_0\quad\exists w\ge w_0\quad\exists s,P,\\
 P\text{ small of height }C,\qquad
 \neg\mathcal E(P;\floor{w/J},Aw,\floor{w/D},H).
\end{gathered}
\end{equation}
Here $P$ has parameters $\ell,w,s$. In particular no bound $1\le s\le\ell$
is imposed in \eqref{web}.

\begin{theorem}[The square and the general polygon]\OrbHeading\label{square}\ignorespaces
Assertion \eqref{sep}, $\mathcal P(\Flat)$, $\mathcal P(\Loose)$ and
the following assertion are equivalent. There are $A,D\in\N$, $D>0$,
such that, for arbitrarily large $w$, every square input $P$ and every
$H\le2^{\floor{w/(8T)}}$ satisfy
\begin{align}
 \neg\Loose(P;k,Aw,d,H)&\qquad(0\le k\le\floor{w/T}),\label{lo}\\
 \neg\Flat(P;\floor{w/J},Aw,d,H)&\qquad(J\ge1),\label{fl}
\end{align}
where $T=2D(D+1)$ and $d=\floor{w/(D+1)}$.
In the implication from \eqref{sep} one can use its $D$ and take
$A=C+4$.
\end{theorem}

\begin{inputthm}[Four-terminal decomposition, \cite{Archive}]\OrbHeading\label{four}\ignorespaces
On the duplicated terminal words of the square, any expansion
$\Loose(P;k,n,d,H)$ yields \eqref{almost} for $X_w$ with at most
$2^{d+k}$ contractions of the form \eqref{legal}, with real scalars
and integer face entries of absolute value at most $2^{2Hw}$.
The internal widths still satisfy $u+v\le w$.
\end{inputthm}
\noindent
This is the \phase{PrimeOrbWebList29.lean}{four-terminal reading}
of a polygon. I use its width conclusion as well as its entry bound.

\begin{proof}[Proof of \Th{square}, forward implication]
Let $\Sep(C,D,w)$ hold at $w>0$ and suppose a loose
expansion exists. By \Inp{four} and expansion of each of the four
integer tables in signed binary digits I obtain at most
\begin{equation}\label{digit}
                  2^{d+k}(2Hw+1)^4
\end{equation}
legal columns. The extra digit includes the endpoint $2^{2Hw}$.
For $t=\floor{w/(8T)}$, I may require $2w+1\le2^t$. Then
$2Hw+1\le 2^{2t}$ and
\[
 d+\floor{w/T}+8t
 \le\floor{w/(D+1)}+\floor{w/(D(D+1))}\le\floor{w/D}.
\]
Hence \eqref{digit} is at most $R_D(w)$ in the range of \eqref{lo}.

Choose the test given by separation for the expanded list.
Apply \Lem{parityend} at $Q=N^{C+4}$. Its conclusion contradicts
$\ip f{X_w}\ne0$. This proves \eqref{lo}, including $C=0$.

For \eqref{fl}, put $k=\floor{w/J}$. If $J\ge T$, use \eqref{lo}.
Otherwise require $w\ge T^2$. The square has only one pair of
crossing diagonals. At each move both lose $k$ and neither gains
width. In each final polygon both widths are therefore $w\bmod k$,
since they are equal and cannot both reach $k$. As $w\ge J^2$,
$w\bmod k=w\bmod J$. The same expansion is loose at threshold
$(w\bmod J)+1\le J\le\floor{w/T}$, a contradiction.
All lower bounds on $w$ used here are independent of $J$.
\end{proof}

Taking the one-state square and $k=\floor{w/T}$ for each fixed $H$
gives $\mathcal P(\Loose)$ with parameters $(4,0,A,D+1,T)$.
This implies $\mathcal P(\Flat)$. I prove the converse next.
\subsection{Descent in the crossing energy}
I use the same grid as in \Lem{grid}, now with an intermediate point
of the walk chosen to give the modulus in \eqref{almost}.

\begin{lemma}[Dyadic approximation]\OrbHeading\label{dyadic}\ignorespaces
Let $k\ge5$, $R\in\N$, $D'\ge1$ and suppose $\Sep(2R+1,D',k)$ fails.
Put $Q=2^{Rk}$. There is an approximation \eqref{almost} of $X_k$
with $n=Rk$ by at most $2^{\floor{k/D'}}$ contractions. Their internal
widths sum to at most $k$, their integer face entries have absolute
value at most $2^{(2R+7)k}$ and each scalar is $2^{-(R+7)k}$.
\end{lemma}

\begin{proof}
Take a list witnessing the failure. In the proof of \Lem{grid} take
\[
 m=Q^2,\quad p=2k+1,\quad h=Q,\quad L=Q\,2^{(R+7)k}.
\]
Indeed $(4k+3)Q^2<2^{(2R+1)k}$, so the required tests fail.
Also $m\mid L$ and $\|W_j\|_1\le 2^{6k}$, whence
$(4k+3)Q^2\|W_j\|_1<L$. Write $a_h=c/L$ with $c_j\in[L]$.
Multiplication of \eqref{chain} by $Q$ gives
\[
 \left\|X_k-2^{-(R+7)k}Wc-QZ_h\right\|_\infty\le Q^{-1}.
\]
In each summand multiply one face by $c_j<L=2^{(2R+7)k}$.
\end{proof}

For an edge $e=(i,j)$ put $\varphi(e)=(j-i)(\ell-j+i)$.
The energy of $P$ is $D_P(\varphi)$. The sum of all widths is at most
$16\ell w$ by the load bound. Consequently
\begin{equation}\label{polygonenergy}
 D_P(\varphi)\le M_\ell w,\qquad M_\ell=16\ell\floor{\ell^2/4}.
\end{equation}

\begin{proposition}[The decrease in energy]\OrbHeading\label{ascend}\ignorespaces
Let $k>0$. The decrease in one move is at least $2k$, and equality
is attained. Conversely, for fixed $k$, nonincrease at one specified
placement, with successive gaps $1,1,2k+1,2k+1$, is equivalent
to $u+v\le k$.
\end{proposition}
\begin{proof}
For four sites with successive positive gaps $a,b,c,d$, write $X,H,V$
for the costs per bit of the diagonals and the two pairs of opposite
sides. Expanding the quadratic costs gives
\[
 X-H=2bd,\qquad X-V=2ac,\qquad H+V-X=(a+c)(b+d).
\]
Thus $kX-uH-vV\ge2k$ for $u+v\le k$. On the four-site square
$X=8$, $H=V=6$, with equality in the bound at $u+v=k$.

For the converse put $L=2k+1$ and take gaps $1,1,L,L$ on $4k+4$
sites. Then $H=V=L^2+4L+1$, $X=H+2L$. If $u+v\ge k+1$, the
increase is at least
\[
                H-2kL=5L+1>0 .
\]
Test each proposed column separately at this same placement.
\end{proof}

For example at $k=6$, a total width of seven saves six on the square
and costs an extra $66$ at the specified placement. The two rank
bounds in \sref{matching} also show that an exact single column for
$X_k$ increases the energy at \emph{every} placement. Indeed
$u,v\ge k$, so the increase is at least $k(H+V-X)>0$.

\begin{inputthm}[Local replacement, \cite{OAI,Archive}]\OrbHeading\label{child}\ignorespaces
At a crossing of two edges of width at least $k$, split off $k$ bits
of each. For a polygon small of height $C$, substitution of one
contraction of widths $u+v\le k\le w$ and integer face entries of
modulus at most $2^{Bk}$ gives a polygon small of height $C+4B+4$.
Its costs are obtained by the move in Definition~\ref{defs}. For each
terminal word the substitution is a sum over at most $2^{Cw}$ old
states. Before collecting repeated coordinates, each term is a value
of the contraction times an integer of modulus at most $2^{Cw}$.
Substitution of $X_k$ restores the original value.
\end{inputthm}

\noindent
For the construction see the \phase{PrimeOrbFlow29.lean}{local replacement lemma}.
The integer coefficients here are the weights of the old states
multiplied by the indicators for the remaining comparisons.

\begin{lemma}\OrbHeading\label{descend}\ignorespaces
Fix $\ell,C,A,t\in\N$ and $J,D'\ge1$. There are $c,H\in\N$ such that
for all sufficiently large $w$, if $k=\floor{w/J}$ and $\Sep(c,D',k)$
fails, every $P$ small of height $C$ with $D_P(\varphi)<2kt$ satisfies
\[
                 \Flat(P;k,Aw,t\floor{k/D'},H).
\]
This holds for every number of terminals.
\end{lemma}

\begin{proof}
I induct on $t$, with all $C,A$ permitted. For $t=0$ the energy
condition is empty. At the induction step from $t$ to $t+1$, put
\begin{equation}\label{depthrates}
 R=(2C+A)J+1,\qquad B=2R+7,\qquad
 A'=\floor{B/J}+1+A+2.
\end{equation}
Apply the induction hypothesis at height $C+4B+4$ and precision
coefficient $A'$, obtaining $c',H'$. Take
$c=\max(c',2R+1)$ and $H=\max(C,B+H')$. Failure with the larger
exponent implies both required failures. I may take $k\ge\max(5,R)$.

If the edges of width at least $k$ have no crossing, retain $P$ with
coefficient $1$. Otherwise apply \Lem{dyadic} at a crossing and use
\Inp{child} for each term. The precision of the first substitution
is at least $Aw+1$ since
\[
          Rk\ge(2C+A)w+1 .
\]
Indeed $w=Jk+r$ with $r<J$ and $k\ge R$. In \eqref{almost} the
integer multiples remain divisible by $2^{Aw+1}$, and summing the
errors costs at most $2^{2Cw}$.

Each new polygon has energy less than $2kt$. Expand it by induction.
There are at most $2^{\floor{k/D'}}$ such polygons and the exponents
of their scalars have absolute value at most $Bk$. The inequality
\[
 Bk+\floor{k/D'}+Aw+1\le A'w
\]
shows that summing these scaled errors costs at most another
$2^{-(Aw+1)}$, with the modulus still divisible by $2^{Aw+1}$.
Adding the two errors gives \eqref{almost}. The two list lengths
multiply, the exponents add and the width moves concatenate.
\end{proof}

\begin{proof}[Conclusion of the proof of \Th{square}]
Assume $\mathcal P(\Flat)$ with the parameters in \eqref{web}. Take
\[
 t=\floor{M_\ell J/2}+1,\qquad D'=\ceil{tD/J}.
\]
For all sufficiently large $w$ I have $M_\ell w<2t\floor{w/J}$ and
$t\floor{\floor{w/J}/D'}\le\floor{w/D}$. Choose $c,H$ by
\Lem{descend} before using \eqref{web}. At every sufficiently late
width supplied for this $H$, failure of $\Sep(c,D',\floor{w/J})$
would give the excluded expansion by \eqref{polygonenergy}. The quotients
$\floor{w/J}$ are unbounded. This proves \eqref{sep}.
\end{proof}
The two integers used above are the least ones for these two eventual
inequalities, in the order chosen. Taking $w$ through the multiples
of $J$ in the first inequality gives $2t>M_\ell J$. In the second,
taking $w$ through the multiples of $JD'$ gives $JD'\ge tD$.
These observations concern the two estimates in this argument.

For comparison, the \pc{PatchStraighten}{earlier straightening
argument} used the bound $M_\ell^{\rm old}=32\ell^4$ and the decrease
$k$. In \eqref{polygonenergy} each strand is counted at both ends,
including when both ends are at the same site. This gives the factor
$16\ell$ in place of the previous count. At $\ell=4$, $J=17$ the
three sufficient depths are
\[
\begin{array}{lr}
 2M_\ell^{\rm old}J+1 &278\,529\\
 \floor{M_\ell^{\rm old}J/2}+1 &69\,633\\
 \floor{M_\ell J/2}+1 &2\,177 .
\end{array}
\]
The last two bounds use the decrease $2k$. The minimum proved here
concerns the strict ceiling inequality. In the
\pc{PatchFinish}{decoding argument} $\ell=4K$ and the separate factor
$2J$ in the precision is retained.
\subsection{The exact expansion used in the earlier construction}\label{patch}

I recall a sufficient input to \eqref{sep}. For the precise map and
boundary conventions see \pc{PatchSpec}{the patch specification} in
\cite{OAI}. A width-$w$ local rule has at most $2^w$ states, two messages
in $[2^w]$ at each port and an integer weight of absolute value at most
one. The partition function sums the products of the weights over
compatible states with given boundary signals.

Write $\mathcal C(K,M,L,H,w)$ for the following assertion. For every
patch on at most $K$ vertices, with rules of width $w$ and $s>0$
distinct ordered legs fixed by the edge involution, its partition
function is exactly a sum of at most $2^{2w}$ terms $2^eZ$ on all
boundary signals. Here $Z$ is the partition function of a connected
disk piece with the given leg order and at most $3s$ vertices, and
\begin{equation}\label{patchbounds}
 -Lw\le e\le(H+M)w,\qquad e\in\Z .
\end{equation}
The rules have width at most $1000(K+1)w$ and must have width at most
$1000w$ when $(-L+M)w<e<Hw$.

\begin{inputthm}[Decoding, \cite{Archive}]\OrbHeading\label{decoder}\ignorespaces
Fix $K,L,H$ and let $J=(4K)^2+1$. There are $c,d\in\N$, $d>0$, such
that for every sufficiently large $w$,
\[
 \neg\mathcal C(K,12000K+3,L,H,w)\ \Longrightarrow\
             \Sep(c,d,\floor{w/J}).
\]
\end{inputthm}
\noindent
The \orb{width/PrimeOrbEnergy29.lean}{energy argument for patches}
combines the polygon descent with decoding. The restriction
$1\le s\le\ell$ used by the
\phase{PrimeOrbWebControl29.lean}{decoder} applies at this step.

\begin{corollary}\OrbHeading\label{fail}\ignorespaces
It suffices for \eqref{sep} that at arbitrarily large $w$ there be
a triple $(K,L,H)$ in a fixed finite set for which
$\mathcal C(K,12000K+3,L,H,w)$ fails.
\end{corollary}
\begin{proof}
One triple recurs at arbitrarily large widths. Apply \Inp{decoder}
for that triple and use the unboundedness of $\floor{w/J}$.
\end{proof}

\pfstep{The phase and the cut}
The \phase{schedules/alternate/Fixed.lean}{single-phase construction}
in \cite{Archive} uses the earlier compression argument. At each
scale at least one of the two requests, for the enlarged first family
or for the recut family, fails. One can therefore fix a recurring
phase before choosing the rate, the separator and the patch budgets.
This does not identify which phase recurs. The construction supplies
fixed $K,L,H$ as in Corollary~\ref{fail}. In its more precise form,
for arbitrarily large grammar widths $g$ there is a failing patch of
width $W=2g$ with a fixed number $s$ of legs, a fixed number $v$ of
vertices and a fixed suffix cut of the leg order for which
\[
 s\ge1330,\qquad 3991\le v\le K,\qquad
          \operatorname{rank}_{\Q} Z_{\rm cut}>2^{664g}=2^{332W}.
\]
The table and the map can vary. The rank is a consequence of the
failure for these instances. The construction still uses the historical
compression results.

A terminal-free patch at zero temperature can be kept when $v\le3s$,
and the transition rules already treat positive temperature and
terminals. Thus a failing patch at this stage has $v>3s$.
On each side of the cut, $b$ incident vertices give at most $2^{bg}$
states at grammar width $g$. The strict rank inequality requires
at least $665$ vertices on each side. The vertex sets can intersect.
The leg sets are disjoint, which gives $s\ge1330$. See also the
\phase{depth/fixedleg/FixedLeg.md}{fixed-leg estimate} $10K^3w$
for the energy.

\pfstep{A lower restriction on failure}
The \phase{depth/fixedleg/broadcast/Broadcast.md}{transmission argument}
gives $\mathcal C(K,M,L,H,w)$ for $K\le1002$.
There are at most $2^{Kw}$ states. One can use $2w$ bits to choose a
summand and $1000w$ bits to transmit its remaining index along the
legs. The same construction with the wider rules works for any $K$
if $L\le M$, $H=0$ or $w=0$, since the narrow condition then excludes
$e=0$. The number of states alone cannot certify a failing
expansion. The actual values after summing equal boundary words matter.

Suppose $w\ge\max(4,K+1)$ and $K\le H+M$. A
\phase{depth/fixedleg/broadcast/PrimeOrbBroadcastWitness29.lean}{failing patch}
with $v$ vertices has more than $2^{1002w}$ compatible states of
nonzero weight. It also has more than $2^{1000w+d}$ boundary words
of nonzero net weight whenever $d\in\N$ and
\[
                    (wv+1)2^d\le 2^{2w}.
\]
Indeed, group the states with the same boundary word. The absolute
net weight is at most $2^{wv}$, so its signed binary expansion uses
at most $wv+1$ places. If the word bound failed, the $1000w$ bits
on the disk and $d$ bits of the index would transmit each group,
with one list for each binary place. All exponents lie between $0$
and $wv\le(H+M)w$. This gives an expansion, a contradiction.
Taking $d=w$ is permitted since $wv+1\le w^2\le2^w$. Thus more
than $2^{1001w}$ words occur. With $b$ incident vertices there are at most $2^{wb}$
boundary words, so at least $1002$ vertices are incident. The
independent bound of $2^{wv}$ on the number of states gives
$v\ge1003$.

\subsection{Intervals of widths with a common height bound}
In the \orb{comparison/OrbSlots.lean}{two schedules} of \cite{OrbSources},
a slot is an interval of widths from which one usable patch is required.
If every slot in both schedules could be filled, the two compressions
would approximate a function $F_0$ first by $A$, and then $A$ by $B$,
both to within $1/4$ modulo two. The
\orb{comparison/OrbMissing.lean}{choice of the input} gives an $x$
at which $F_0(x)=1+B(x)$. Consequently
$|1-2z|\le1/2$ for an integer $z$. This forces failure on a whole slot.
In passing from width $2W$ to $\floor{2W/J}$ in \Inp{decoder} no
intermediate width is lost for $J\ge2$. Given $t$, take
$W=\ceil{tJ/2}$. Then $tJ\le2W\le tJ+1<(t+1)J$.

I use two consequences of the
\orb{comparison/OrbDense.lean}{interval estimates} in \cite{OrbSources}.
\begin{inputthm}\OrbHeading\label{dense}\ignorespaces
There are $C,D\in\N$, $D>0$, such that for every sufficiently large
integer $Y$ there is an integer $v\ge Y$ with $(100v)^{100}\le Y^{101}$
and $\Sep(C,D,w)$ for every integer $v\le w\le100v$.
For each integer $h>0$ there exist $D',K\in\N$, $D'>0$, such that
for every $w>0$ there exists $B$ with
\[
             (Bw)^h\le K w^{h+1},\qquad \Sep(B,D',w).
\]
\end{inputthm}

In the first assertion both rates are fixed before $Y$. In the
second, even for $h=100$, the height exponent may grow with $w$.
The first assertion supplies \eqref{sep} directly.

\begin{inputthm}[Simultaneous intervals, \cite{Archive}]\OrbHeading\label{grids}\ignorespaces
Let $A$ be a finite set of positive integers and let $n\in\N$.
There exist $C,D\in\N$, $D>0$, and arbitrarily large $k\in\N$
such that for every $a\in A$ and every integer $t$ with
$2^{ak}\le t\le 2^{ak+n}$, $\Sep(C,D,t)$ holds.
\end{inputthm}
The \phase{schedules/Grids.lean}{simultaneous construction}
uses the historical schedules. Taking $A=\{1,2,3\}$ and $n=7$ gives
the same constants on the three intervals
$[B,128B]$, $[B^2,128B^2]$ and $[B^3,128B^3]$ for arbitrarily
large $B=2^k$. In \eqref{sep} one width from each such family suffices.

\section{Compatible prices}\label{prices}

The separation assertion supplies both price inequalities. I use
natural logarithms here and in the prime sums below.

\subsection{Normalization of the prices}
For convenience I recall the
\oai{Transcendence/Tensor/Layout.lean}{layout} and
\oai{ExtendedRiemannHypothesis/Price/Defs.lean}{price} conventions of
\cite{OAI}. A layout $\mathcal L$ on a finite set $I$ assigns to each
site $a$ of the Euclidean plane an equivalence relation $\sim_a$ on $I$.
These relations separate points, and if $I$ is nonempty one can
prescribe a class at each site simultaneously. The support consists of
the sites at which the relation has more than one class. A pure tensor
is a scalar times a finite product of functions, each depending only on
the class at one site. For a nonempty finite set $S$ in the plane put
\begin{equation}\label{width}
  \omega(S)=\sqrt{2\pi}\,\mathbb E\max_{a\in S}\ip Ga,\qquad
              G\sim\mathcal N(0,I_2).
\end{equation}
I put $\omega(\varnothing)=0$.

For a field $F$ with nonarchimedean absolute value $v$, a plane price
assigns $P_{\mathcal L}(T)\in\R\cup\{-\infty\}$ to $T:I\to F$.
Its value is $-\infty$ exactly at zero. It is additive under tensor
products and satisfies $P_{\mathcal L}(cT)=\log v(c)+P_{\mathcal L}(T)$,
where $\log 0=-\infty$. If $U(y)=\sum_xT(x)f(x,y)$ with $f$ pure on
the product layout and $v(f(x,y))\le1$, the price of $U$ is at most
the price of $T$. Finally suppose $S$ is nonempty and contains the
support. A finite family $(T_j)$ is in separate blocks if, at each
$a\in S$, $x\sim_a y$ and $T_j(x)T_k(y)\ne0$ imply $j=k$. Writing
$w_0=\omega(S)$ and $p_j=P_{\mathcal L}(T_j)$, one requires
\[
 P_{\mathcal L}\Big(\sum_j T_j\Big)=
 \begin{cases}
 w_0\log\sum_j\exp(p_j/w_0),&w_0>0,\\
 \max_j p_j,&w_0=0 .
 \end{cases}
\]
Here $\exp(-\infty)=0$ and the empty maximum is $-\infty$.
A \emph{cold price} uses the trivial absolute value and satisfies
$P_{a\mathcal L}(T)=aP_{\mathcal L}(T)$ for each dilation $a>0$ of
the sites.

\subsection{The two inequalities}
Let $F$ be a number field of degree $d_F$. Digit data $Q$ consist of
a rational prime $q$, a nonzero prime ideal $\mathfrak p$ of
$\mathcal O_F$, a constant $C_Q>0$, and, for $j\ge0$, generators
$(\beta_j)=\mathfrak p^j$ with $\beta_0=1$, maps and sections
\[
 \rho_j:\mathcal O_F\longrightarrow\Z/q^j\Z,\qquad
 \ker\rho_j=\mathfrak p^j,\qquad \rho_j r_j=\mathrm{id},
\]
where $\rho_j$ are unital ring homomorphisms. For every embedding
$\sigma:F\to\mathbb C$ and every residue $x$ the bounds are
\[
 e^{-C_Q}q^{j/d_F}\le|\sigma\beta_j|\le e^{C_Q}q^{j/d_F},
 \qquad |\sigma r_j(x)|\le e^{C_Q}q^{j/d_F}.
\]
There is no requirement that $\beta_j=\beta_1^j$. Write $\rho=\rho_1$.
I use the weights $\omega_v=[F_v:\Q_{v|_{\Q}}]/d_F$, with multiplicity
two at a complex place, and the absolute values extending the usual
ones on $\Q$.

\begin{definition}\OrbHeading\label{pair}\ignorespaces
The compatible pair assertion is that for every $F,Q$ as above there
are a cold price $\mathcal H$ over $\overline{\Q}$, an embedding
$i:F\hookrightarrow\overline{\Q}$ and a cold price $\mathcal J$ over
$\F_q$ with the following two properties.
\begin{enumerate}
\item For every finite planar layout $\mathcal L$, every nonzero
integral tensor $T$, every finite set $V$ of finite places and every
$t>0$, there are samples $(v',P_v)_{v\in V}$ satisfying
\begin{equation}\label{product}
 0\le\sum_{v\in V}\omega_v
 \big(P_{v,\mathcal L}(i\circ T)-\mathcal H_{\mathcal L}(i\circ T)\big)
 +t\sum_{v\mid\infty}\omega_v\log
       \left(\sum_x |T(x)|_v^2\right)^{1/2}.
\end{equation}
Here $v'$ is an absolute value on $\overline{\Q}$ with
$v'(i(a))=|a|_v^t$, and $P_v$ is a plane price for $v'$. On every
finite layout and every tensor with entries of $v'$-absolute value
at most $1$ it is bounded above by $\mathcal H$.
\item For every finite planar layout $\mathcal L$ and every
$T:I\to\mathcal O_F$, including zero,
\begin{equation}\label{reduction}
       \mathcal J_{\mathcal L}(\rho\circ T)
           \le\mathcal H_{\mathcal L}(i\circ T).
\end{equation}
\end{enumerate}
\end{definition}

Only the samples in (i) are chosen after $T,V,t$. The same
$\mathcal H,i,\mathcal J$ work throughout. In particular the right
side of \eqref{reduction} uses the global inclusion of the integers
of $F$ by $i$. No lower bound on the rational prime $q$ occurs here.

\subsection{The comparison at four sites}
Consider the following assertion $\mathcal D$. For every $C,D\in\N$
with $D>0$, at all sufficiently large $w$ there is a list of at most
$2^{w/(2D)}$ legal columns such that every integer form of height
at most $2^{(C+1)w}$ annihilating this list also annihilates $X_w$.

The crossing pairs $13,24$. The other choices pair $12,34$ or
$14,23$. It is the simultaneous comparison with these two choices
that is used here.
\begin{center}
\begin{tikzpicture}[scale=1.12]
\coordinate (A) at (-3.6,0);\coordinate (B) at (-4.7,1.1);
\coordinate (C) at (-5.8,0);\coordinate (D) at (-4.7,-1.1);
\draw[very thick,sea] (A)--(B)--(C)--(D)--cycle;
\draw[very thick,rust] (A)--(C) (B)--(D);
\foreach \p/\z in {A/1,B/2,C/3,D/4} \fill[deep] (\p) circle(.042);
\node[right] at (A) {\small $1$};\node[above] at (B) {\small $2$};
\node[left] at (C) {\small $3$};\node[below] at (D) {\small $4$};
\node[anchor=west,text width=9.3cm,align=left] at (-2.7,0)
{\small Put the sites at $(1,0),(0,1),(-1,0),(0,-1)$.
The \mbox{\textcolor{rust}{diagonals}} cost $4$ together. Either available
pair of \textcolor{sea}{sides} costs $2\sqrt2$. The full order at this price
would require $4\le2\sqrt2$.};
\end{tikzpicture}
\end{center}

\begin{inputthm}[Four-site price comparison, \cite{OAI,OrbSources}]\OrbHeading\label{dualprice}\ignorespaces
If $\mathcal D$ fails, the compatible pair of Definition~\ref{pair}
exists.
\end{inputthm}

\noindent
I recall how this input follows from the earlier comparison.
The asymptotic order of the unit crossing relative to the two
uncrossed pairings implies the corresponding asymptotic span.
Its \orb{comparison/OrbDirectPair.lean}{dual bound}, with rates
$C+1$ and $1/(2D)$, implies $\mathcal D$. The words for the bound
give the tables in \eqref{legal} after interchanging the two middle
coordinates of the fourfold product. An integer entry of modulus at
most $2^{(C+1)w}$ is admissible in the rational test of this bound.
Failure of the order gives a
\orb{comparison/OrbFour.lean}{rational price violating the tree inequality}.
More precisely, the
\orb{comparison/OrbFour.lean}{separation and geometry theorems}
give the equivalence of failure of the full order, existence of a
real-valued price over $\Q$ for which one pairing sum strictly exceeds
the other two, and existence of a price with the three sums in the
diagram. Full order allows powers, restrictions and a spectator.
The identity map, one copy and the trivial spectator give the
particular comparison used in the dual bound.
The \orb{comparison/OrbFourSupply.lean}{geometric extension, local product formula, global descent and
reduction} in \cite{OrbSources} give \eqref{product} and \eqref{reduction}.

\begin{theorem}\OrbHeading\label{price}\ignorespaces
Each assertion of \Th{cofinal} for some $D\ge1$, and each of the
polygon obstructions of \Th{square}, implies the compatible pair
assertion.
\end{theorem}
\begin{proof}
By Theorems~\ref{cofinal} and~\ref{square} it suffices to assume
\eqref{sep}. Take the $C,D$ of that assertion. If $\mathcal D$ held,
I could choose a good width $w\ge2D$ large enough for its conclusion.
Since $w/(2D)\le\floor{w/D}$, the list has a test of height at most
$2^{Cw}$ detecting $X_w$. This contradicts $\mathcal D$. Apply
\Inp{dualprice}.
\end{proof}

The pair in \Th{price} has the quantifiers of the original
\orb{orb-arithmetic27/OrbInput.lean}{price-pair theorem}. In fact
\orb{comparison/OrbFourSupply.lean}{the universal construction}
first gives a single $\mathcal H$ with the product formula for
every number field and embedding. For each $F,Q,i$ it then gives
$\mathcal J$ satisfying \eqref{reduction}. Applying \Inp{dense}
recovers the pair without assuming a new separation result. I have
no converse from the two price inequalities to \eqref{sep}.

\clearpage
\part{Frobenius classes on the prime cylinder}\label{partMarks}
\section{The prime cylinder and the two Frobenius weights}\label{turn}

Let $K$ be the splitting field of $f(X)=X^3-X-1$. The polynomial has
no rational root and its discriminant is $-23$. Thus $[K:\Q]=6$
and $\Gal(K/\Q)$ acts on the three roots as $S_3$. I call the
transpositions \emph{swaps} and the three-cycles \emph{turns}. Write
$g_p$ for a Frobenius permutation at $p\ne23$. Only its conjugacy
class will occur. For $g\in S_3$ put
\[
 \nu(g)=3-\#\Fix(g),\qquad \mu(g)=\nu(g)-2.
\]
Reduction at a prime above $p$ identifies the three distinct roots
with those over $\overline{\F}_p$. The roots fixed by $x\mapsto x^p$
are exactly the roots in $\F_p$. In particular
\begin{equation}\label{roots}
 \mu(g_p)=1-\#\{x\in\F_p\mid f(x)=0\}.
\end{equation}
At $p=5$ the only root is $2$. The mark in \eqref{roots} is zero
although Frobenius interchanges the two remaining roots.

\subsection{Commutators with the three transpositions}
Let $h_i$ be the transposition fixing $i$, and let $P(g)e_i=e_{g(i)}$.
The matrix commutators of Helminen
\cite[Proposition 6.3(2), (26)]{Helminen} suggest considering the sum
\[
 \mathcal E(g)=\sum_{i=1}^3
    \norm{P(g)P(h_i)-P(h_i)P(g)}_F^2.
\]
Here the square of the Frobenius norm is the sum of the squares of
the entries. The following calculation is specific to the action on three letters.

\begin{lemma}\OrbHeading\label{energy}\ignorespaces
For every $g\in S_3$ I have
\begin{align}
  \mathcal E(g)&=6\nu(g),\label{energyeq}\\
  \nu(g^2)&=\nu(g)(\nu(g)-2)=3\max(\mu(g),0)
                       =1+\mu(g)+\sgn(g).\label{squared}
\end{align}
\end{lemma}
\begin{proof}
As $gh_ig^{-1}=h_{g(i)}$, the $i$th difference is nonzero precisely
when $g(i)\ne i$. In this case $(h_i g)^{-1}g h_i$ is a nonidentity
even permutation and has no fixed letter. The matrices differ in
all three columns. Each such column contributes two to the squared
norm. This gives \eqref{energyeq}. The three possibilities in
\eqref{squared} are given in the table.
\end{proof}
\begin{center}
\begin{tabular}{@{}llrrrrr@{}}
\toprule
Class & $p$ and roots & $\nu(g)$ & $\mathcal E(g)$ & $\mu(g)$
& $\nu(g^2)$ & $\mathcal E(g^2)/36$\\
\midrule
Identity & $59\quad\{4,13,42\}$ & $0$ & $0$ & $-2$ & $0$ & $0$\\
Swap & $5\quad\{2\}$ & $2$ & $12$ & $0$ & $0$ & $0$\\
Turn & $13\quad\varnothing$ & $3$ & $18$ & $1$ & $3$ & $1/2$\\
\bottomrule
\end{tabular}
\end{center}

Put $\lambda_p=(p-1)p^{-2}\log p$. For $\sigma\in\Gal(K/\Q)$ let
$w_\sigma(p)$ be $\lambda_p$ times the sum of the normalized place
weights above $p$ with Frobenius $\sigma$, as in
\pp{Frob}{the place sum} and \pp{Dirichlet}{the numerical weight}
of \cite{OAI}. Write $\overline w$
for the average over the nonidentity elements of the commutator
subgroup.

\begin{proposition}\OrbHeading\label{one}\ignorespaces
I may choose one turn $\sigma$ before the prime $p$ is specified.
For all $p\ne23$ I then have
\begin{equation}\label{twoweights}
 \mu(g_p)=\frac{\mathcal E(g_p)}6-2,\qquad
 w_\sigma(p)=\overline w(p)
 =\frac{\lambda_p}{36}\mathcal E(g_p^2)
 =\frac{\lambda_p}2\max(\mu(g_p),0).
\end{equation}
\end{proposition}
\begin{proof}
The two nonidentity elements of the commutator subgroup $A_3$ are
conjugate. Conjugation gives a weight-preserving bijection of their
sets of places. The sum of their two weights is $\lambda_p$ if
Frobenius is a turn and zero otherwise, as the place weights above
$p$ sum to one. Now apply \Lem{energy}.
\end{proof}

I use here the fixed choice in
\gitref{verification/liu-cylinder/research/ordered23/comparison/SexticPrice.lean}{the sextic comparison},
the \orb{orb-reinforce28/OrbSextic.lean}{identification of the classes}
and \orb{orb-reinforce28/OrbLink.lean}{conjugacy of the two weights}.
For example the contribution of $13$ to the average is
$\lambda_{13}/2$. The test for membership in an interval is still
made at $13$, even when $169$ lies outside the interval.

\subsection{Two volumes and cancellation within a section}
Write $u=\log x$. In the prime cylinder of \cite{Cylinder} the
signed cross-section and the two volumes over a bounded interval $I$
on the $u$-axis are
\begin{align}
 G(u)&=x^{-1/2}\!\!\sum_{\substack{x/2\le p<x\\p\ne23}}\!\!\mu(g_p)\log p,
                         \label{cyl}\\
 P(I)&=\int_I G(u)_+\,du,\qquad N(I)=\int_I(-G(u))_+\,du,\qquad
                       a_+=\max(a,0).\label{vols}
\end{align}
Each disk has area equal to the corresponding integrand. For example
its radius on the positive side is $\sqrt{G(u)_+/\pi}$. The factor
$\pi$ has already been accounted for in \eqref{vols}.

Let $R(u)$ be the sum with the same support and factor $x^{-1/2}$
of $\log p$ over the turns. Let $B(u)$ be twice the corresponding sum
over the completely split primes. By \eqref{roots}, $G=R-B$. I obtain
\begin{equation}\label{overlap}
 \int_I R=P(I)+O(I),\qquad \int_I B=N(I)+O(I),\qquad
 O(I)=\int_I\min(R,B).
\end{equation}
Indeed $R=(R-B)_++\min(R,B)$ and similarly for $B$. The term $O(I)$
records cancellation at a single height, integrated over the interval.
There is also cancellation when intervals are joined. If $I$ is
partitioned into $I_j$ and $d_j=P(I_j)-N(I_j)$, then
\begin{equation}\label{join}
 \min(P(I),N(I))=\sum_j\min(P(I_j),N(I_j))+
 \frac12\left(\sum_j|d_j|-\Big|\sum_j d_j\Big|\right).
\end{equation}
This follows by writing $2\min(a,b)=a+b-|a-b|$ on each interval
and on their union. Compare the
\gitref{validation/dottie-score/dedekind-mixed-theta/PrimeHornOutsideIn.lean}{joining formula}
in \cite{Cylinder}. Even if the smaller volume is zero on every
piece, it can be positive on their union.

\subsection{Recovery from the volumes on successive cells}
The order of summation and taking a positive part matters. Formula
\eqref{twoweights} takes a positive part at each prime. Formula
\eqref{vols} first sums all prime contributions at a height. I give
a way of recovering the former quantity from the latter.

For $k\ge1$ put $I_k=(\log k,\log(k+1)]$, $P_k=P(I_k)$, $N_k=N(I_k)$,
and
\[
 D_k=2\left(\frac1{\sqrt k}-\frac1{\sqrt{k+1}}\right),\qquad
                 Z_k=\frac{P_k-N_k}{D_k}.
\]
Let $b_p=\mu(g_p)\log p$ for primes $p\ne23$ and put $b_n=0$ for
all remaining nonnegative integers.

\begin{theorem}[Recovery of a prime weight]\OrbHeading\label{read}\ignorespaces
On every cell $I_k$ I have
\begin{equation}\label{cell}
 Z_k=\sum_{k/2<n\le k} b_n,\qquad
       P_k=D_k(Z_k)_+,\qquad N_k=D_k(-Z_k)_+ .
\end{equation}
For every prime $p\ne23$ it follows that
\begin{equation}\label{recover}
 Z_p-Z_{p-1}=\mu(g_p)\log p,\qquad
          6\overline w(p)=\frac{3(p-1)}{p^2}(Z_p-Z_{p-1})_+ .
\end{equation}
\end{theorem}
\begin{proof}
On $k<x\le k+1$, the condition $x/2\le n<x$ for an integer $n$
is equivalent to $k/2<n\le k$. Thus $G(u)$ on $I_k$ is a constant
times $e^{-u/2}$. Integrating the latter function gives $D_k$.
This proves \eqref{cell}, including the endpoint convention. See also
the \gitref{validation/dottie-score/dedekind-mixed-theta/SexticTraceArea.lean}{prefix formula}
and the \gitref{verification/cylinder-painting-research/CylinderPlanimeter.lean}{cell integral}.
Subtracting the two sums gives, for $k\ge2$,
\begin{equation}\label{exit}
 Z_k-Z_{k-1}=b_k-[2\mid k]\,b_{\floor{k/2}} .
\end{equation}
At an odd prime there is no exit. At $2$ the only exit is $b_1=0$.
I conclude by \eqref{twoweights}.
\end{proof}

\begin{remark}\OrbHeading\label{odd}\ignorespaces
At an odd integer $k\ge3$ the jump in \eqref{exit} vanishes unless
$k$ is a good prime with nonzero mark. Consequently I can sum the
right hand side of \eqref{recover} over all odd integers of any
bounded interval above $23$, in place of the sum over primes.
An even index would give a false positive when a completely split
prime leaves the window. For instance the jump at $118$ is $2\log59$.
This argument uses the prime-only sum \eqref{cyl}.
\end{remark}

\begin{corollary}\OrbHeading\label{noise}\ignorespaces
Suppose measurements of $P_k,N_k$ have absolute errors with sum
at most $\epsilon_k$. At a good prime $p$ the class of $g_p$ is
recovered by rounding the measured difference $Z_p-Z_{p-1}$ to the
nearest of $-2\log p,0,\log p$ whenever
\begin{equation}\label{tolerance}
 \frac{\epsilon_p}{D_p}+\frac{\epsilon_{p-1}}{D_{p-1}}
                                     <\frac12\log p .
\end{equation}
\end{corollary}
\begin{proof}
The left hand side bounds the error in the difference. The least
spacing of the three possible answers is $\log p$.
\end{proof}

There is a second recovery in exact arithmetic. Take only $P_k+N_k$
on a single cell. By \eqref{cell},
\[
 \exp((P_k+N_k)/D_k)=\exp|Z_k|=\max(r_k,r_k^{-1}),\qquad
 r_k=\prod_{\substack{k/2<p\le k\\p\ne23}}p^{\mu(g_p)}.
\]
For each known good prime in the shell, the absolute value of its
exponent in this rational number is $1$ for a turn, $2$ for a
completely split prime and $0$ for a swap. This follows from unique
factorization. The shells with $k=2^{j+1}-1$, $j\ge1$, already cover
all primes. This observation requires exact real data and comes with
no uniform error tolerance. In contrast, the smaller of the two volumes
on a single cell is always zero by \eqref{cell}.

\subsection{A change of sign at 829}
I return to the
\gitref{validation/dottie-score/dedekind-mixed-theta/PrimeHornFlip829.lean}{example at $829$}
of \cite{Cylinder}. On the shell $821/2<p\le821$ let $a$ be the
product of turn primes and $b$ the product of completely split primes.
Counting roots in \eqref{roots} gives $19$ turns and $9$ completely
split primes. Integer comparison gives $132b^2<a<133b^2$. Put
$z=\log(a/b^2)$. The only changes in the score on the next $31$
cells are the entry of a turn and that of a completely split prime.
In fact
\[
 Z_k=\begin{cases}
   z&821\le k<823,\\
   z+\log823&823\le k<829,\\
   z+\log823-2\log829&829\le k<853.
 \end{cases}
\]
The last number is negative since $133\cdot823<829^2$.
At $x=829$ the prime $829$ is still excluded. The cross-section drops
from approximately $0.402946$ to $-0.063860$ immediately to its right.
By \eqref{recover}, the two changes contribute respectively
$3\lambda_{823}$ and zero to the sum of the squared-permutation weights.

\begin{figure}[htb]
 \centering
 \includegraphics[width=.97\linewidth]{figures/Window829.pdf}
 \caption{The upper panel gives $G(\log x)$ on $821<x\le853$.
 The two shaded areas are measured against $d\log x$. The lower
 panel gives $\sum_{x/2\le p<x}\lambda_p\nu(g_p^2)$ on the same
 prime support. Open and closed circles indicate excluded and
 included endpoints. The regular bands of \sref{estimate} use a
 different support.}\label{plot}
\end{figure}

For $I=(\log821,\log853]$, integration of the three expressions
gives, to seven places,
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c}
 \displaystyle\int_I R&\displaystyle\int_I B&O(I)&P(I)&N(I)\\
 0.1679763&0.1664387&0.1646291&0.0033472&0.0018096 .
\end{array}
\]
On the two intervals separated at $\log829$ the smaller volumes
are both zero. Their joining term in \eqref{join} is the entire
$0.0018096$ to the precision shown. This is quite different in size
from the $0.1646291$ already cancelled within the sections.

\subsection{Sharp bounds from the first moment of the moved-letter count}
For nonnegative masses $a_i$ on permutations $g_i$ put
$A=\sum_i a_i$, $B=\sum_i a_i\nu(g_i)$, $C=\sum_i a_i\nu(g_i^2)$.
Then
\begin{equation}\label{triangle}
                       \max(0,3B-6A)\le C\le B .
\end{equation}
Indeed for $A>0$ the pairs $(B/A,C/A)$ are the convex combinations
of $(0,0),(2,0),(3,3)$. Each such combination occurs for abstract
class masses. The assertion for $A=0$ is immediate. When $B=2A$,
mass on swaps alone gives $C=0$, uniform mass on $S_3$ gives $C=A$,
and a third on the identity and two thirds on the turns give $C=2A$.
No assertion about the realization of these mixtures by prime
intervals is needed. For arbitrary real weights I still have the
identity
\begin{equation}\label{parity}
 C=A+\sum_i a_i\mu(g_i)+\sum_i a_i\sgn(g_i)
\end{equation}
by \eqref{squared}. Thus one more sum, the parity sum with the same
weights and support, suffices when I keep only the signed first
moment. Neither \eqref{triangle} nor the exact recovery in
\Th{read} gives an estimate of parity cancellation.

\subsection{The projection on the twenty-four labels}
I record the normalization in the separate degree-$24$ comparison
used in \gitref{verification/liu-cylinder/LiuTriangles.lean}{\textup{LiuTriangles}}.
On $\Gamma=S_3\times(\Z/12\Z)^\times$ put
\[
 a_k(g,r)=8[r^k=1]\mu(g^k).
\]
For this coefficient the prime labels have $p\nmid276$ and $r=p\bmod12$.
For example $59$ splits in $K$ but $12\nmid58$. The coefficient $a_1$
therefore vanishes at $59$, while $12\mid828$ and $a_1=-16$ at $829$.
There is no such congruence condition in \eqref{recover}.

Let $\Pi$ subtract from a function its mean on each fibre of
$(g,r)\mapsto(\sgn(g),r)$. Then
\begin{equation}\label{projection}
                   (a_1(x^{-1}y))_{x,y\in\Gamma}=-24\Pi .
\end{equation}
Indeed different residues give zero, and at equal residues opposite
signs give a swap. Within any one of the eight fibres, the diagonal
entry is $-16$ and the other two entries of each row are $8$.
The block is $8J_3-24I_3$, where $J_3$ is the all-ones matrix.
The rank is $16$ and the nullity is $8$. The sextic sum below
uses every residue class.

\subsection{The contribution of 23}\label{fourthprime}

The prime 23 is ramified. The place sum defining $w_\sigma$
requires ramification index one, so it gives zero at 23 for every
$\sigma$. I now count distinct roots at every prime. This extends
both readings of \eqref{start:two} by one rule.

\begin{proposition}\OrbHeading\label{fourthweight}\ignorespaces
Write $r_p$ and $r_{p,2}$ for the numbers of distinct roots of
$f$ over $\F_p$ and $\F_{p^2}$, respectively. Put
\[
 m_p^*=1-r_p,\qquad
 t_p^*=(m_p^*+2)(m_p^*)^2=(3-r_p)(r_p-1)^2 .
\]
Then $t_p^*=3-r_{p,2}$ for every prime. For a finite set $S$ of primes,
\begin{equation*}\tag{11a}\label{newatom}
 \sum_{p\in S} t_p^*\lambda_p
 =\Theta(S)+[23\in S]\,\frac{22\log23}{529}.
\end{equation*}
The corresponding signed section is
\[
 G^*(\log x)=G(\log x)-[23<x\le46]\,\frac{\log23}{\sqrt x}.
\]
\end{proposition}
\begin{proof}
For $p\ne23$ the possible pairs $(r_p,r_{p,2})$ are $(3,3)$,
$(1,3)$ and $(0,0)$ by the action of Frobenius and its square.
Modulo 23 I have
\[
 f(X)=(X-10)^2(X-3).
\]
The pair is $(2,2)$, so $m_{23}^*=-1$ and $t_{23}^*=1$.
The first formula follows on inserting $\lambda_{23}$.
The condition $x/2\le23<x$ gives precisely the stated interval.
\end{proof}

For $23<x\le26$ the primes are $13,17,19,23$. At 17 and 19
there is one root apiece. Thus the two numerators are $\log13$
and $\log(13/23)$. The sign reverses, while the turn sum increases
by $22\log(23)/529$. The change in the signed integral over the
whole interval of residence is
$-2\log23\,(23^{-1/2}-46^{-1/2})$. In the regular cores below
the prime 23 is absent and \eqref{newatom} gives the original sum.

\subsection{The two eigenvalues}

Let $W$ be the plane $x_1+x_2+x_3=0$. At an unramified prime
take $B_p=-P(g_p)|_W$. At 23 take the negative of the average
over inertia on $W$. The simple root 3 lifts to $\Z_{23}$.
The other two roots have ramified quadratic splitting field,
since the discriminant has valuation one. The nonidentity
inertia element therefore interchanges precisely these two roots.
The average is a projection of rank one. Put $j=e^{i\pi/3}$.
\begin{center}
\begin{tabular}{@{}lcrr@{}}
\toprule
Class & Eigenvalues of $B_p$ & $\operatorname{tr} B_p$ &
 $2-\operatorname{tr}(B_p^2)$\\
\midrule
Split & $-1,-1$ & $-2$ & 0\\
Swap & $1,-1$ & 0 & 0\\
Turn & $j,\bar j$ & 1 & 3\\
Ramified at 23 & $-1,0$ & $-1$ & 1\\
\bottomrule
\end{tabular}
\end{center}
The last two columns are $m_p^*,t_p^*$. The two nonreal cube
roots of $-1$ occur on the turn. The real cube root occurs on
the invariant line at 23. The other line is killed by averaging.

There is a second way to see the collision. Take $U,V$ with
$3UV=1$ and $U^3+V^3=1$. In Cardano's formula the three roots are
\[
 U+V,\qquad j^2U+j^4V,\qquad j^4U+j^2V .
\]
Their ordered product of differences is
$3(2j-1)(U^3-V^3)$. Its square is $-23$ since $(2j-1)^2=-3$ and
$(U^3-V^3)^2=1-4/27$. Modulo 23 I can take $U=V=13$.
The three expressions give $3,10,10$.

\subsection{Three rings of order 529}\label{rings529}

In $\F_{529}$ take $j^2-j+1=0$. Since $7^2=3$ in $\F_{23}$,
\[
 i=(2j-1)/7=20j-10,\qquad i^2=-1,\qquad j=12+15i .
\]
In $\mathcal O_F/(23)$ take $\varepsilon=\sqrt{-23}\bmod(23)$.
Here $\varepsilon\ne0$ and $\varepsilon^2=0$, since
$\mathcal O_F=\Z[(1+\sqrt{-23})/2]$ and 2 is a unit modulo 23.
For comparison I use the quartic $P=A^2+B^2$ with
\[
 A=310X^2-579X+277,\qquad B=930X^2-366X-1318 .
\]
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Ring & Roots of $f$ & Roots of $P$ & Roots of $X^2-X+1$\\
\midrule
$\Z/529\Z$ & 1 & 23 & 0\\
$\F_{529}$ & 2 & 3 & 2\\
$\F_{23}[\varepsilon]/(\varepsilon^2)$ & 24 & 23 & 0\\
\bottomrule
\end{tabular}
\end{center}
Indeed $f(10)=989=23\cdot43$ and $23\mid f'(10)$, so no integer
lift of 10 is a root modulo 529. The simple root lifts to 348.
In the last ring the roots are $3$ and all $10+c\varepsilon$.
Among the latter, choose the conjugate pair $10\pm4\varepsilon$.
The product of differences of the ordered triple starting at 3
is $49\cdot8\varepsilon=\varepsilon$. Conjugation interchanges
the two lifts. Taking the 23rd power sends both to 10.

In characteristic 23 direct multiplication gives
\[
 P=14(X-4)^2(X^2-2X+7),\qquad
 A+iB=(11+10i)(X-4)(X-1-12i).
\]
The distinct field roots are $4,1\pm12i$. Both quadratic
discriminants are nonzero squares, namely $(8\pm10i)^2$.
Every $4+c\varepsilon$ is a root over the dual numbers.
In the integer ring $A(4)$ and $B(4)$ are divisible by 23, so
every $4+23c$ is a root modulo 529. Finally $-3$ is a nonsquare
in $\F_{23}$, since 3 is a square and $-1$ is a nonsquare.
Reduction proves the last column for the two local rings.
I give the \recordlink{orb-lean31/Compare31/LocalQuartic31.lean}
{factorizations} and the \recordlink{orb-lean31/Compare31/Check529.py}
{finite ring calculation} with the paper.

\section{Recovery from a finite set of cylinder readings}\label{finiteobservations}
\begingroup

\newcommand{\cyl}[2]{\href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/33109f93cfcc88a13c5d8e797a1ceb4c0ddc4609/verification/orb-cylinder/proofs/#1.lean}{#2}}

A reading of a class function can identify a permutation only up to
the symmetries of the function. I give two finite calculations where
I can specify exactly the ambiguity or the number of readings.

\subsection{Centered triples}
\begin{proposition}\OrbHeading\label{triples}\ignorespaces
Let eight labelled triples in $\R^3$ have coordinate sum zero.
Choose one nonzero triple $a=(x,y,z)$ as reference. Let
$R(x,y,z)=(y,z,x)$. The two numbers
\[
 C=\sum_i a_i^3,\qquad T=\sum_i a_i^2a_{i+1}
\]
and the two numbers $\ip pa,\ip p{Ra}$ for each of the other
seven triples $p$ determine all eight up to a common cyclic rotation.
\end{proposition}
\begin{proof}
The product $xyz=C/3$. The oppositely ordered sum is $-C-T$,
since $x+y+z=0$. Subtracting the two ordered sums gives
\[
  2T+C=(x-y)(x-z)(y-z).
\]
Put $e_2=xy+yz+zx$. The discriminant identity
\[
             (2T+C)^2=-4e_2^3-3C^2
\]
determines $e_2$. Thus $x,y,z$ are the roots of
$u^3+e_2u-C/3$. The sign of $2T+C$ selects the cyclic order
when the roots are distinct. With a repeated root there is only
one cyclic order. Now $\ip a{Ra}=-\|a\|^2/2$. The Gram determinant
of $a,Ra$ is $3\|a\|^4/4>0$. They span the plane of coordinate
sum zero. The two scalar products determine $p$ in that plane,
including $p=0$. Rotating the reference rotates every answer by
the same amount.
\end{proof}
If every centered triple vanishes, there is nothing to recover.
The sixteen readings suffice for the centered data. One more scalar
that separates $a,Ra,R^2a$ fixes the rotation. For uncentered data
I also need the eight means. See the
\cyl{CornerCube}{quaternion calculation} of the common rotation.

\subsection{Signed weights and the number of frequencies}
\begin{proposition}\OrbHeading\label{masks}\ignorespaces
Fix integers $1\le r\le k$ and a finite set of primes $2^{k-r}<p\le2^k$ with
real weights $x_p$. Let $t_p$ be the number of ones in the binary expansion
of $\lfloor2^k/p\rfloor$. Then $1\le t_p\le r$. The transverse quaternion
probe gives a squared sine. For each frequency put
\[
    F_j=\sum_p x_p\sin^2\!\left(\frac{j\pi t_p}{r+1}\right),
       \qquad 1\le j\le r.
\]

Put $h=\lceil r/2\rceil$. The first $h$ readings determine
$\sum_p x_p$. Errors at most $\epsilon>0$ in each reading
change the answer by less than $2\epsilon$. Furthermore, if
$\sum_{j=1}^m w_j\sin^2(a_jt)$ with real $w_j,a_j$ differs from one by at most $e\ge0$
for all $t=1,\ldots,r$, with $re<1$, then $m\ge h$.
\end{proposition}
\begin{proof}
Sum the geometric progression of the $(r+1)$st roots of unity
with exponents $jt_p$, $0\le j\le r$. Taking real parts gives
$\sum_{j=1}^r\sin^2(j\pi t_p/(r+1))=(r+1)/2$. Hence
\[
 \sum_p x_p=\frac2{r+1}\sum_{j=1}^r F_j,\qquad F_j=F_{r+1-j}.
\]
The error is at most $2r\epsilon/(r+1)$.

For the converse form the matrix on $0\le u,v\le r$ with entries
$1-\sum_jw_j\sin^2(a_j(u-v))$. The diagonal is one and the sum
of absolute values off the diagonal in each row is at most $re<1$.
The matrix is invertible. On writing the sine squares as differences
of cosines from one, I obtain a constant matrix and at most two
rank-one matrices for each $j$. Thus $r+1\le1+2m$.
\end{proof}
See \cyl{PrimeOrbRotation29}{the rotations} and
\cyl{PrimeOrbRotationLimits29}{the rank bound}.

Reading bit $j$ from the central binomial valuation additionally requires
$2^k<p^2$ and $0\le j<k$. The mask identity alone makes no estimate
of prime mass.

\subsection{Equality and recovery of an ellipse trace}
I record two further results with their measurement conventions.
For the first take the twelve rows of
\[
 \begin{pmatrix}
  1&1&1&-1\\1&-1&1&1\\1&1&-1&1\\1&-1&-1&-1
 \end{pmatrix}
 \otimes
 \begin{pmatrix}1&1&-2\\1&-1&0\\1&1&1\end{pmatrix}.
\]
For a word I take the tensor product of the rows of its letters.
For two independently selected words I use all products of a
coordinate of the first row vector and a coordinate of the second.
The \cyl{TracePrice29}{calculation with integer-coefficient polynomials} gives the
least positive multiple of the equality indicator obtainable
from these coordinates. At length $w$ it is $72^w$. If I use only
the two letters formed from the first two rows of the first factor
and the last row of the second, it is $2^w$.

For the second result let $r_0,r_1$ count representations by
$x^2+xy+6y^2$ and $2x^2+xy+3y^2$, respectively, with both signs.
Take distinct prime axes $p_i$ satisfying the balance identities
\[
\begin{aligned}
 r_0(p_i n)+r_0(n/p_i)&=2r_1(n),\\
 r_1(p_i n)+r_1(n/p_i)&=r_0(n)+r_1(n).
\end{aligned}
\]
These identities are required for every positive integer $n$.
A count at a noninteger argument is zero. The initial integer
$n>0$ satisfies $r_0(n)+2r_1(n)=12$. A trace is the function
$k\mapsto r_j(n\prod_i p_i^{k_i})$ on nonnegative exponent vectors
for one fixed, unknown $j\in\{0,1\}$. A visit gives one scalar value at a chosen vector $k$. In a forward
visit each exponent may stay fixed or increase by one. With at least two axes,
\cyl{LibrarianHelixSteiner29}{twelve fixed visits} recover every
trace after one erasure if and only if there are at most $132$ axes.
For \cyl{LibrarianHelixExact29}{adaptive forward visits} with at most
$e$ errors and $s$ recognized erasures the exact minimum is $2e+s+2$.
In both statements the object determined is the entire scalar trace.

\subsection{An estimate for two moment functionals}

For the signed pair recurrence, \cyl{OrbPairResponse29}{the perturbation bound}
is $2MEK^n+E^2B^n$. Here $M,E$ bound the reference and error moment
functionals on their respective sets, and $K,B$ bound the kernel on mixed
and error pairs. Indeed, for the reference functional $A$ and the error $D$, expand
$(A+D)\otimes(A+D)-A\otimes A$. The two mixed terms give the first
bound and $D\otimes D$ gives the second. Applying
\cyl{OrbPairEnvelope29}{the disk criterion} still requires its moment
approximation. The \phase{review/strip/Handoff.md}{marked strip} also has
two remaining boundary inequalities.

\endgroup

\subsection{Multiplication of the represented integer by 23}\label{qr23}

Let $A(n),B(n)$ count all the ordered integer pairs representing $n$ by
\[
 Q_0(x,y)=x^2+xy+6y^2,\qquad Q_1(x,y)=2x^2+xy+3y^2
\]
respectively. I keep both signs. For $\xi=i\sqrt{23}$ use the coordinates
$z_0=2x+y+\xi y$ and $z_1=4x+y+\xi y$. Their squared moduli are
$4Q_0$ and $8Q_1$. Consider the maps
\[
 T_0(x,y)=(-x-12y,2x+y),\qquad
 T_1(x,y)=(-x-6y,4x+y).
\]
Direct substitution gives $z_r(T_r v)=\xi z_r(v)$ and $T_r^2=-23I$.
If $23\mid Q_r(v)$, the real part of $z_r(v)$ is divisible by 23.
Both coordinates of $T_r v$ are then divisible by 23, so
$-T_r v/23$ gives the inverse on the shell of norm $23n$. Thus for
$n>0$ and every integer $k\ge0$,
\[
 \sum_{Q_r(v)=23n}\left(\frac{z_r(v)}{|z_r(v)|}\right)^k
 =i^k\sum_{Q_r(v)=n}\left(\frac{z_r(v)}{|z_r(v)|}\right)^k .
\]
The count is unchanged. The second moment changes sign and the
fourth moment is unchanged. For example $Q_1(2,1)=13$ and
$T_1(2,1)=(-8,9)$ gives $Q_1(-8,9)=299$. In terms of the preceding
sixth root, $\xi=\sqrt{23/3}\,(j-j^{-1})$ over $\mathbb C$.

\subsection{A periodic sum on the two ellipses}\label{ellipseperiod}

Put $a(n)=(A(n)-B(n))/2$ and $m(n)=(A(n)+2B(n))/2$ for $n\ge1$.
I obtain cancellation before any averaging over the modulus.

\begin{theorem}\OrbHeading\label{sharpellipse}\ignorespaces
Let $c$ be a positive integer and $h$ a complex $c$-periodic
function on the integers with $|h|\le1$. Put
$R=\sqrt{24X/23}$, $M=\floor{(R+1)/2}$ and $P=\floor{(2M+1)/3}$.
For real $X\ge0$,
\[
 \left|\sum_{1\le n\le X}a(n)h(n)\right|
 \le \sum_{r\bmod c}\left|\sum_{\substack{1\le n\le X\\ n\equiv r\bmod c}}
       a(n)\right|\le cP\le c(R+2)/3 .
\]
For $0<K\le5$ and $X\ge K$ the middle quantity is at most
$c\sqrt{X/K}$. For each $K=1,2,3,4,5$ the constant one is attained.
\end{theorem}

\begin{proof}
On the pairs with even $x+y$ the map
$(x,y)\mapsto((x-3y)/2,(x+y)/2)$ takes the second form to the first.
Its inverse sends $(u,v)$ to $((u+3v)/2,(v-u)/2)$. These terms cancel.
For odd $x+y$ take
\[
 (s,k)=
 \begin{cases}
 (2y,(x-y-1)/2)&\text{on the first form},\\
 (x+y,-y)&\text{on the second form}.
 \end{cases}
\]
These are bijections onto the even and odd rows, respectively.
In both cases $16n=(3s+4[2\mid s]+8k)^2+23s^2$. Substitute
$k=t-\floor{s/2}$ and $j=2t+1$. I obtain
\[
 n_j(s)=j^2+(3s^2-js)/2,\qquad 24n_j(s)=(6s-j)^2+23j^2 .
\]
Consequently twice the original sum is the sum of
$(-1)^s h(n_j(s))$ on the closed intervals $n_j(s)\le X$, over
all odd $j$ with $|j|\le R$. For $3\mid j$, reflection in the
midpoint, $s\mapsto j/3-s$, cancels the entire interval.

Choose an odd $D$ with $2c\mid D(3D-1)$. To do so take $D=0$
modulo the power of 3 in $2c$ and $3D=1$ modulo the complementary
factor. The map $s\mapsto s+D(j-6s)$ is an involution modulo $2c$,
reverses parity and changes $n_j(s)$ by
$D(3D-1)(j-6s)^2/2$. A complete period therefore contributes zero.
Bounding a remainder or its complement costs at most $c$. Exactly
$2P$ diagonals remain. This proves the bound for every $h$.
Choosing the phase of $h$ separately on each residue gives the
middle quantity in the theorem.

For $P=2$ one has $R\ge5$ and $24X\ge575$. For $P\ge3$ one has
$R\ge3P-2$ and $23(3P-2)^2\ge120P^2$. Thus $5P^2\le X$ whenever
$P\ge2$. For $P\le1$ use $X\ge K$. The first five coefficients
are $1,-1,-1,0,0$. At $X=K$ take $c=1$, $h=1$ for
$K=1,3,4,5$. At $K=2$ take $c=2$ and $h(n)=(-1)^{n+1}$.
\end{proof}

\subsection{The second logarithmic moment at a cube}\label{momentcube}

Write $a_0=m$, $a_1=a$, let $\mu_b$ denote the Dirichlet inverse
of $a_b$, and put $Df(n)=f(n)\log n$. Define
\[
 \Lambda_b=\mu_b*Da_b,\quad \Delta=\Lambda_0-\Lambda_1,\qquad
 M_k=\mu_0*D^k a_0-\mu_1*D^k a_1 .
\]
The multiplication here is Dirichlet convolution. At $n>1$ I get
$M_0(n)=0$, so the determinant $M_0M_2-M_1^2$ at $n$ reduces to
$-\Delta(n)^2$. The second moment still distinguishes turn powers
on cubes, where that determinant is zero.

\begin{proposition}\OrbHeading\label{cubeprime}\ignorespaces
Put $P(1)=0$ and $P(n)=M_2(n^3)/(2\log n)$ for $n>1$. Then
$P(p^j)=3\log p$ for every turn prime $p$ and $j\ge1$.
At all other integers $P$ vanishes. For every finitely supported
real function $W$ on the positive integers,
\[
 \sum_n\Delta(n)W(n)=\sum_n P(n)\{W(n)-W(n^3)\}.
\]
\end{proposition}
\begin{proof}
The ideal class calculation for discriminant $-23$
\cite{Zagier,SerreLectures} gives the trivial and a nontrivial
class character for $m$ and $a$, respectively. Indeed the two
nonprincipal ideal classes are inverse and have the same counts.
Their two nontrivial character values sum to $-1$. At a split
rational prime with nonprincipal factors the two Euler denominators
are $(1-T)^2$ and $1+T+T^2$. At every other prime the two factors
agree, including the ramified prime. Thus both logarithmic rows
are supported on prime powers. At the turn prime $p$ their values
divided by $\log p$ are $2$ and $2-3[3\nmid j]$ at $p^j$.

Apply $D$ to $a_b*\Lambda_b=Da_b$, then convolve with $\mu_b$
and subtract. This gives
\[
 M_2=D\Delta+\Delta*(\Lambda_0+\Lambda_1).
\]
At a cube the first term is zero. Two different prime bases in
the convolution would require both exponents divisible by three,
killing the first factor. At $p^{3j}$ for a turn prime exactly
$2j$ exponents $1\le l<3j$ have $3\nmid l$, and each term gives
$3\log^2p$. This proves the formula for $P$. Finally
$\Delta(n)=P(n)-[n\text{ is a cube}]P(n^{1/3})$, with the last
term interpreted as zero off cubes. Reindexing gives the assertion.
\end{proof}
For instance $M_2(31^3)=6\log^2 31$. The
\recordlink{ellipse-research31/tools/area-all/CubeRead31.lean}
{finite sum identity} keeps the weight at both $n$ and $n^3$.

\section{The joint gain and the measure of exceptional dilations}\label{estimate}

\subsection{The regular scale}
Use the digit data $Q$ of \sref{prices} for $K$.
I give the \pp{Scale}{scale hypotheses of \cite{OAI}} explicitly.
Take $J\ge100000$, $b\ge2$, $u\ge0$ integers and $c>0$, and put
\[
              M=b^J=q^u,\qquad X_0=M^2b^{100}.
\]
A band is a finite family of closed intervals of positive endpoints
and positive length, with disjoint interiors. Membership is in the
union. Write $\ell$ for logarithmic length, the sum of the logarithms
of the endpoint ratios.
\begin{enumerate}
\item The fundamental band $L\subset[1/b,b]$ has at most $M^{100}$
intervals and $\ell(L)=\log q$. For every $x>0$ some integer $k$
satisfies $xq^k\in L$.
\item The core $T\subset L$ has $\ell(T)\ge\log q-M^{-3}$.
If $x\in T$ and $|y-x|\le M^{-100}$, then $y$ lies in the interior of $L$.
\item The dilation band $H\subset[1/b,b]$ has between $c\log M$ and
$c^{-1}\log M$ intervals, each of logarithmic length at least $c$.
\end{enumerate}
In particular the core may have many short components.

For $t\in H$ put $S_t=\{p\text{ prime}\mid tp/X_0\in T\}$. I have
$M^2 b^{98}\le p\le M^2 b^{102}$ for each such $p$. The lower bound
exceeds $23$. By \Prop{one} and \Th{read}, for one fixed turn $\sigma$,
\begin{align}
 \mathcal T(t)
 &=\sum_{p\in S_t}\lambda_p\nu(g_p^2)
 =\frac16\sum_{p\in S_t}\lambda_p\mathcal E(g_p^2)
 =6\sum_{p\in S_t} w_\sigma(p) \label{turnsum}\\
 &=\sum_{p\in S_t}\frac{3(p-1)}{p^2}(Z_p-Z_{p-1})_+ .\label{volsum}
\end{align}
The last line uses the volumes on successive cells. A common endpoint
of two core intervals is counted once. In \Th{identify} I prove that one
exact unsigned volume on a longer interval also determines all these
sums. For estimates I use the two volumes separately.

\subsection{The price of a function of the observations}
I recall the part of the finite comparison needed below. I use
the \oai{ExtendedRiemannHypothesis/Price/View/Defs.lean}{views},
\oai{ExtendedRiemannHypothesis/Comparison/LowSignal.lean}{low signals}
and \oai{ExtendedRiemannHypothesis/Comparison/Gain.lean}{admissibility}
of \cite{OAI} with their original normalizations.

Let $D$ be a finite nonempty set of labels. A view $V$ assigns a
partition of $D$ to each site of the plane. Only finitely many sites
carry a nontrivial partition. A copy of $f$ at $a$ is the partition
by its values at that site. The join $\vee$ refines the partitions
by recording both values. The centered view adds the full label at
the origin. I write $P^\circ(V)$ for the price of its label tensor,
obtained by putting coefficient one on the tuples prescribed by
the labels and zero elsewhere in the product layout.

For a compatible pair put $\mathcal H_i=\mathcal H|_i$. There are
$n\ge1$ output maps $y_j:D\to\mathcal O_K$ and a finite list
$\mathfrak a$ of low signals. The latter include maps $x_i$ into
$\mathcal O_K$, holding polytopes $B_i$, width bounds $h_i\ge0$,
fundamental frequency bands $S_i$ with lower bounds $s_i>0$ and
destination depths $v_i>0$. With $e_1=(1,0)$ the enlarged view
$V_{\mathfrak a}$ includes the copies of $\rho x_i$ at $v_i e_1$.
For $h_{B_i}$ the support function and $d\gamma$ half arc length on
the unit circle, put
\[
 \operatorname{ch}(\mathfrak a)
  =(\log q)\sum_i\int(v_i z_1-h_{B_i}(z))_+\,d\gamma(z).
\]
For $f$ on $D$ define the \orb{orb-arithmetic27/OrbJoint.lean}{joint gain}
\begin{equation}\label{gain}
 \mathfrak g(f)=
 \frac{\mathcal J^\circ(V_{\mathfrak a}\vee
          \operatorname{copy}_{e_1/100} f)
       -\mathcal H_i^\circ(V)-\operatorname{ch}(\mathfrak a)}{n}.
\end{equation}
Thus a bound on $\mathfrak g(f)$ is a comparison of two specified
price evaluations.

I retain the full admissibility hypothesis with size parameter $C$.
This requires the centered view to hold $x_i$ on $B_i$ in the sense of
\oai{ExtendedRiemannHypothesis/Label/Holds.lean}{the holding relation}.
I require $| \mathfrak a |\le nM^C$, $v_i,s_i^{-1},\# S_i\le M^C$
(where $\#S_i$ counts intervals), and
\[
 \sum_i\frac{1+h_i}{s_i v_i}
    \int(2v_i z_1-h_{B_i}(z))_+\,d\gamma(z)
                         \le n M^2 b^{50}.
\]
Each $x_i$ has log width at most $h_i$. Every output has log width
at most $M\log q/6+C\sqrt{\log M}$, meaning this bound holds for
the logarithm of the modulus under every embedding, with zero allowed.
The \oai{ExtendedRiemannHypothesis/Comparison/TagTest.lean}{tag test}
in the definition of admissibility is imposed for every auxiliary
field, spectral algebra, good test, output and momentum of scale one.
I refer to the cited definition for this universal condition, which
is independent of the numerical width check. I also require
\begin{equation}\label{narrow}
 |\iota(y_j(l))|\le \exp(M\log q/6+E)\quad(\text{all }\iota,j,l),
 \qquad y(l)=y(l')\ \Longrightarrow\ f(l)=f(l').
\end{equation}
Here $y(l)$ denotes the entire tuple and the codomain of $f$ is arbitrary.

\subsection{Interpolation and the digit estimate}\label{digits}
For the next two comparisons I use the same definitions over a finite
Galois extension $F/\Q$ of degree $d$. Replace $6$ in the output
width by $d$. Fix the digit datum $Q$ and put $\lambda=(\log q)/d$.
I write $g_F(y)$ for \eqref{gain} with the whole tuple as the last
observation. If $f$ is determined by $y$, its partition is coarser.
Price monotonicity gives
\[
                    \mathfrak g(f)\le g_F(y).
\]
Here the prices, number of lanes, initial view and low signals are the
same on both sides. Taking $f=y$ gives equality.

Liu \cite[\S10.5, Lemma 10.5]{Liu} uses interpolation in characteristic
zero at fixed totals. In the \orb{orb-arithmetic27/OrbJet.lean}{following
version} I group the nodes by the value of the answer. For a finite set
$S$ in a field, write $L_x$ for the Lagrange polynomial at $x\in S$.
Let $\psi$ be a function on $S$. For each answer $j$ and $h\ge0$ put
\[
 R_j(Z)=\sum_{\substack{x\in S\\ \psi(x)=j}}
                  (x-Z)^hL_x(Z)^{h+1}.
\]
For $y\in S$ and $0\le r\le h$,
\begin{equation}\label{jetread}
            [z^r]R_j(y-z)=[r=h][\psi(y)=j].
\end{equation}
Indeed every term with $x\ne y$ is divisible by $z^{h+1}$,
and $L_y(y-z)$ has constant coefficient one. This calculation works
over any field. In the \orb{orb-arithmetic27/OrbFace.lean}{application
in characteristic zero} it dispenses with an auxiliary reduction in
the interpolation. The digit reduction \eqref{reduction} still enters.

In the \oai{ExtendedRiemannHypothesis/Activation/Theorem.lean}{original
estimate} of \cite{OAI}, fix the scale parameters, a direction and a
compatible pair. Assume the stated Chebotarev, low and high signal, and
extraction hypotheses. At all sufficiently large regular scales with
the prime excess \eqref{fullexcess} below, the gain of an admissible
tuple of fixed complexity is at most five. The low signals contribute
at most one after their nominal charge, since at most $nM^C$ terms are
charged $M^{-C}$ each. I first use the centers of the high intervals,
then a larger pool and finally all $M^3$ phases. Each of these stages
costs at most one. Spreading the interpolation choice over $M^2$
copies gives an extraction cost $O(1/M)$ per lane, eventually at
most one.
The \orb{comparison/OrbBudget.lean}{last addition} uses exactly these
three estimates.

For comparison take a batch of new signals of log width at most $h\ge0$,
with tent windows of common peak bound $P>0$, left cutoffs $a_j>0$
and gains at least $h+r$, $r>0$. Under the thermal and product formula
hypotheses, if the old system is charged with allowance $U\ge0$, the
\orb{comparison/OrbReserveShift.lean}{reserve estimate} gives, for
$0\le R\le r$, the following bound on the increase $\Delta$ in price,
\[
 (r-R)\Delta\le P\left(U+4e^{-R}\sum_j a_j^{-1}\right).
\]
The logarithm of the radius increases by at most $\log(1+e^{-R})$
when the radius is $e^{h+R}$. For $R=r/2$ the margin is $r/2$ and the
second term acquires the factor $e^{-r/2}$. In the first
high stage $P\le b/X_0$ and $U/n\le M^2 b^{60}$. Their product
$PU/n\le b^{-39}$ accounts for the old system in this stage.

For $q\ge10^6$ the \oai{ExtendedRiemannHypothesis/DigitSum/Diagonal.lean}{initial
output} contains $M$ ordinary digits and $\floor{\sqrt{\log M}}$ further
digits per lane. The accumulator starts equal to this output. In the
\oai{ExtendedRiemannHypothesis/DigitSum/Successor.lean}{successor step}
the output is pulled back unchanged and a fresh signal advances the
accumulator at each depth $M\le j<M_*=Mb^2$. Three lifted shares
and a \oai{ExtendedRiemannHypothesis/DigitSum/Carry.lean}{carry}
multiplied by $\beta_{M_*}$ recover it at depth $M_*$.

For digit complexity $D$ put $v=(\log M)^{1/4}$ and
\begin{align*}
 a&=\frac{\log q}{100}\int_{z_1>0,\ 2z_1\le z_2\le3z_1}z_1\,d\gamma(z)>0,\\
 B&=2(2D+\log q)+\log q+d(2+2C_Q+2\log3+\log2).
\end{align*}
After cancellation of the $M_*$-digit term the numerical lower bound
is $a\floor{v^2}-dv-B$. For $T_0\ge0$ it strictly exceeds $T_0$ if
\[
 v\ge\frac{d+\sqrt{d^2+4a(B+T_0+a)}}{2a},
\]
since $\floor{v^2}>v^2-1$. This is the scalar part of the argument.
The good frame, attainability through the last depth, $D+3\le C$
and the output width are required in the construction.
For two fixed cold prices the
\orb{comparison/OrbCompareGain.lean}{simultaneous result} supplies one
$C$ before the choice of $T_0,J,c$. For each such choice it supplies
an admissible example of gain at least $T_0$ at every sufficiently
large regular scale.

\subsection{The exponent at fixed regularity}\label{endpt}
Keep $F,Q,J,c,C$ fixed, with $J\ge100000$ and $c>0$. In the following
comparison there is no lower cutoff of $10^6$ on $q$. For $g\in\Gal(F/\Q)$
the \pp{Excess}{excess condition} is
\begin{equation}\label{fullexcess}
 \sum_{p\in S_t}w_{g^{-1}}(p)\ge\lambda+b/M\qquad(t\in H).
\end{equation}
Here $w$ denotes the \pp{Frob}{prime weight} of \cite{OAI} for $F$.
In particular the inverse in \eqref{fullexcess} is part of the definition.

\begin{inputthm}[Estimate by logarithmic length, \cite{OrbSources}]\OrbHeading\label{meas}\ignorespaces
At every sufficiently large regular scale, for every $g$ satisfying
\eqref{fullexcess}, every compatible pair and every admissible output
of parameter $C$, put
\[
                s=\ell(H)/d-E-4d-13 .
\]
For every $E\ge0$ with $s\ge0$ and log width at most $M\lambda+E$
at all embeddings, one has
\[
              g_F(y)\le M^{-1}+b^{-39}+\tfrac32 e^{-s}.
\]
\end{inputthm}

This is the \orb{comparison/OrbEndpoint.lean}{measured estimate}.
The \orb{orb-arithmetic27/RateBudget.lean}{choice of $s$} spends exactly
$\ell(H)$ in the length condition. The estimate before taking the
limit contains the additional term $(5+1/50)e^{-t'}$ for every
$t'\ge1$. Hold the tuple and the prices fixed and let $t'\to\infty$.

\begin{corollary}\OrbHeading\label{endpoint}\ignorespaces
For fixed $E\ge0$ the preceding hypotheses on the direction, prices
and output give, at every sufficiently large regular scale,
\begin{equation}\label{endgain}
             g_F(y)\le(\tfrac32+2b^{-37})e^{E+4d+13} M^{-c^2/d}.
\end{equation}
For the ordinary allowance $E=C\sqrt{\log M}$ the gain is eventually
at most $M^{-\alpha}$ for every fixed $0<\alpha<c^2/d$.
\end{corollary}
\begin{proof}
Since $c^2\log M\le\ell(H)\le2\log b$, in either case $s\ge0$
eventually and $e^{-s}\ge b^{-2}$. Also $M\ge b^{39}$. Thus
\[
    M^{-1}+b^{-39}\le2b^{-37}e^{-s},\qquad
    e^{-s}\le e^{E+4d+13}M^{-c^2/d}.
\]
This gives \eqref{endgain}. In the second case
$\exp(C\sqrt{\log M})=M^{o(1)}$.
\end{proof}

In particular suppose that for one fixed $C$, at every sufficiently
large regular scale there are a compatible pair and an admissible
tuple with gain at least $M^{-\beta}$, $0\le\beta<c^2/d$. Choose
$\beta<\alpha<c^2/d$. Then \eqref{fullexcess} fails for every
direction at all sufficiently large scales. The pair and tuple may
depend on the scale. For the rest of the paper I return to the
sextic field $K$. I now use a large subset of the band in place of
the hypothesis at every dilation.

\subsection{A bound for the joint gain from the cylinder volumes}
Let $C,j\in\N$, $E,\tau\ge0$ and define
\begin{align}
 D_j&=(3(C+j)+1)\log M,\qquad L_\tau=6(E+70+2\tau),\label{masslen}\\
 F_\tau&=E+1+\tau+\log(8000(L_\tau+1))+2D_j,\label{offset}\\
 B_{j,\tau}&=M^{-j}+b^{-39}+\tfrac32 e^{-\tau}.\label{boundg}
\end{align}
For $F\in\R$ put
\[
  Y=\log H,\qquad
  \mathcal B(F)=\{y\in Y\mid
       \mathcal T(e^y)\ge\log q+6F/M\}.
\]
Here and below $|\,\cdot\,|$ on sets of real numbers is Lebesgue measure.

\begin{theorem}\OrbHeading\label{pricefromvolume}\ignorespaces
Let $q\ge10^6$. Suppose that
\begin{equation}\label{ready}
 M\ge100,\quad M\ge16\log q+100,\quad
 b\ge12(\log q+8),\quad D_j\le b.
\end{equation}
Take $F\ge F_\tau$. If $|\mathcal B(F)|\ge4L_\tau$, then for every
compatible pair, every admissible configuration with parameter $C$
and every $f$ satisfying \eqref{narrow},
\begin{equation}\label{bound}
 \mathcal J^\circ(V_{\mathfrak a}\vee\operatorname{copy}_{e_1/100} f)
  \le\mathcal H_i^\circ(V)+\operatorname{ch}(\mathfrak a)+nB_{j,\tau}.
\end{equation}
In particular the hypothesis on the prime sum can be tested using
\eqref{volsum}.
\end{theorem}

I specify the arithmetic input in the proof. In the notation of
\orb{orb-arithmetic27/ArcSupply.lean}{the point supply argument}, put
$\varrho=e^{-2D_j}/1000$, $N_0=L_\tau/\varrho$. For
$g\in\Gal(K/\Q)$ define
\[
 \mathcal A_g(F)=\left\{z\in\R\ \middle|\
 e^z\le b/X_0,\quad
 \sum_{e^zp\in T}w_g(p)\ge\frac{\log q}{6}+\frac FM\right\}.
\]

\begin{inputthm}[Point estimates of the arithmetic comparison]\OrbHeading\label{point}\ignorespaces
Under \eqref{ready} and the field and price hypotheses of
\Th{pricefromvolume}, suppose $\mathcal A_g(F)$ contains at least
$N_0$ points at pairwise distances at least $2\varrho$ and $F\ge F_\tau$.
For every admissible configuration and $f$ as in that theorem, and every
$v\ge1$, the comparison gives
\begin{equation}\label{beforelim}
 \mathfrak g(f)\le B_{j,\tau}+5e^{-v}+\tfrac1{50}e^{-v}.
\end{equation}
\end{inputthm}

\noindent
For clarity I describe the use of the earlier results in this input.
The \orb{orb-arithmetic27/ArcMass.lean}{allowance for the separated points}
uses $8\cdot6+20+2\tau$ before adding $E+2$ and multiplying by $6$.
The cost of replacing the required height at those points is at most
$F_\tau$ by the same calculation. For the lower estimate required in
\orb{orb-arithmetic27/ArcReceiver.lean}{the installation at $g^{-1}$},
form the digit circuits with $\mathcal H_i$ and $\mathcal J$.
The \orb{orb-arithmetic27/OrbCore.lean}{blocking argument} uses
\eqref{product} and \eqref{reduction} for these witnesses.
The \orb{orb-arithmetic27/OrbRecovery.lean}{recovery argument}
then gives the required estimate at $(g^{-1})^{-1}=g$.
It is important here that the prices in the circuits are the ones in
\eqref{gain}. The \orb{orb-arithmetic27/OrbCluster.lean}{resulting bound}
is $B_{j,\tau}+5e^{-v}$ before the last observation. The
\orb{orb-arithmetic27/OrbJoint.lean}{joint observation} adds
$e^{-v}/50$, since equality of the output tuple implies equality of $f$.

\begin{proof}[Proof of \Th{pricefromvolume}]
Choose the turn $\sigma$ of \Prop{one}. By \eqref{turnsum} I have
\[
                   \mathcal B(F)-\log X_0\subseteq\mathcal A_\sigma(F).
\]
In fact $t=e^y\in H$ implies $e^{y-\log X_0}=t/X_0\le b/X_0$.
Translation preserves measure. If there were no separated set of
the required size in $\mathcal A_\sigma(F)$, a maximal such packing
would have fewer than $N_0$ points. The intervals of radius
$2\varrho$ about them cover the set and have total length less than
$4\varrho N_0=4L_\tau$. This contradicts the measure hypothesis.
Apply \Inp{point} and let $v$ tend to infinity in \eqref{beforelim}.
The left member is independent of $v$. Since $n>0$, \eqref{gain}
gives \eqref{bound}.
\end{proof}

The price comparison in \eqref{bound} is one-sided. In particular a
lower bound for the final price and the volume hypothesis give a
lower bound for the initial price. They do not specify the values of
the two prices on arbitrary tensors.

\subsection{A sufficient condition using the two total volumes}\label{twototals}
There is a quantitative use of the volumes which does not require
recovering the individual jumps. It uses a second sum available from
the parity of Frobenius. Put
\[
 a=\log(X_0/b^2),\quad d=\log(X_0 b^2),\quad I=[\log 2,d],\quad
 P_+=P(I),\quad P_-=N(I),
\]
and let $r$ be the number of components of $\log T$ after joining
touching intervals. Write $l=\min(\ell(T),\ell(H))$ and
\[
 \mathcal R(y)=2\!\sum_{\substack{p\in S_{e^y}\\\sgn(g_p)=1}}\lambda_p,
 \qquad S(y)=\mathcal T(e^y)-\mathcal R(y).
\]
By \eqref{squared}, $S(y)=\sum_{p\in S_{e^y}}\mu(g_p)\lambda_p$.
The parity test asks only whether $-23$ is a square modulo $p$.
Indeed the product of the three root differences is a square root of
$-23$, on which Frobenius acts by the sign of the permutation. All
primes here exceed $23$.

\begin{proposition}\OrbHeading\label{transfer}\ignorespaces
For either sign, with $S_+=\max(S,0)$ and $S_-=\max(-S,0)$, I have
\begin{equation}\label{pricevol}
  \int_Y S_\pm(y)\,dy
  \le \frac{2}{M b^{49}}\big((r+l)P_\pm+rP_\mp\big).
\end{equation}
For $\pm\int_Y S$ in place of the left side one may replace $r$
on the right by the smaller of $r$ and the number of components of $Y$.
\end{proposition}
\begin{proof}
Put
\[
 A(v)=e^{-v}\sum_{p<e^v} b_p,\qquad h(v)=e^{-v/2}G(v).
\]
The half-open endpoints in \eqref{cyl} give
$h(v)=A(v)-\tfrac12A(v-\log2)$. Hence
\[
 A(v)=\sum_{j\ge0}2^{-j}h(v-j\log2).
\]
The sum stops when the cutoff is at most $2$. For $a\le v\le d$
integrate the two parts separately, using subadditivity of the
positive part. After translation, the coefficient of $h_\pm(u)$
is at most
\[
 \sum_{\substack{j\ge0\\a\le u+j\log2\le d}}2^{-j}
        \le2\min(1,e^{u-a}).
\]
Multiplication by $e^{-u/2}$ gives $2e^{-a/2}e^{-|u-a|/2}$.
Consequently
\begin{equation}\label{local}
 U_\pm=\int_a^d A_\pm(v)\,dv
 \le\frac{2}{Mb^{49}}\int_I e^{-|u-a|/2}G_\pm(u)\,du
 \le\frac{2P_\pm}{Mb^{49}} .
\end{equation}

Write $C_0=\log(X_0T)=\bigcup_i[\alpha_i,\beta_i]$ in disjoint
components. Partial summation of $(x^{-1}-x^{-2})b_p$ at $x=p$
gives for almost every $y\in Y$
\begin{align}
 S(y)&=\sum_i\big[(1-e^{-v})A(v)\big]_{\alpha_i-y}^{\beta_i-y}
            +\int_{C_0-y}(1-2e^{-v})A(v)\,dv. \label{partials}
\end{align}
Only finitely many $y$ place a prime at an endpoint. The two factors
of $A$ in \eqref{partials} are between zero and one on $[a,d]$.
The upper endpoints therefore cost at most $rU_+$ for the integral
of $S_+$ and the lower ones at most $rU_-$. For fixed $v$ the
measure of $\{y\in Y\mid v+y\in C_0\}$ is at most $l$. The integral
term costs at most $lU_+$ by Fubini. Interchanging signs proves both
inequalities by \eqref{local}.

For the signed integral, the endpoint coefficient of $(1-e^{-v})A(v)$ is
\[
        \sum_i\big([\,\beta_i\in Y+v\,]-[\,\alpha_i\in Y+v\,]\big).
\]
Its absolute value is at most $r$. Since left and right endpoints
alternate, each component of $Y+v$ contributes at most one in
absolute value. This gives the last assertion.
\end{proof}

\begin{corollary}\OrbHeading\label{volumeprice}\ignorespaces
Use the hypotheses of \Th{pricefromvolume} up to the condition on
$|\mathcal B(F)|$. For any $\eta>0$ put
\[
 Y_\eta=\{y\in Y\mid\mathcal R(y)\ge\log q+(6F+\eta)/M\}.
\]
A sufficient condition for \eqref{bound} is
\begin{equation}\label{certificate}
 |Y_\eta|\ge4L_\tau+\frac{2}{\eta b^{49}}
                  \big((r+l)N(I)+rP(I)\big).
\end{equation}
Conversely, an admissible observation as in \eqref{narrow} with
$\mathfrak g(f)>B_{j,\tau}$ forces
\begin{equation}\label{debit}
 (r+l)N(I)+rP(I)>\tfrac12\eta b^{49}(|Y_\eta|-4L_\tau).
\end{equation}
\end{corollary}
\begin{proof}
On $Y_\eta\setminus\mathcal B(F)$ I have $S_->\eta/M$.
Apply \eqref{pricevol} with the minus sign and then
\Th{pricefromvolume}. Taking the contrapositive gives \eqref{debit}.
\end{proof}

The extra coefficient of $N(I)$ in \eqref{certificate} comes from the
integral in \eqref{partials}. The two sorts of endpoints use both
volumes. In particular the smaller volume alone cannot be substituted
in this proof. The bound \eqref{debit} is informative when
$|Y_\eta|>4L_\tau$. I have made no assumption that this inequality
holds on a given scale.

For the mean I can remove the component count of the core. Indeed
$|Y|\ge c$ times the number of components of $Y$, and $l\le|Y|$.
The last part of \Prop{transfer} gives some $t\in H$ with
\begin{equation}\label{mean}
 \mathcal T(t)\le\frac1{|Y|}\int_Y\mathcal R(y)\,dy+
       \frac{2}{M b^{49}}\left(P(I)+\frac{P(I)+N(I)}{c}\right).
\end{equation}
Estimating the parity sum on these scales is a further arithmetic
question. The signed-mean calculation does not control arbitrary
subsets of $Y$ with the same component bound.

\subsection{A strict bound uniform in the scale parameters}
I return to the implication from integer separation. I use the
following earlier lower estimate for \eqref{gain}.

\begin{inputthm}[Signed observations, \cite{OrbSources,Archive}]\OrbHeading\label{signed}\ignorespaces
Fix $Q$ as above with $q\ge10^6$, and fix the two cold prices.
There exist $C\in\N$, $E>0$ and $B,d_0\in\N$ such that at every
regular scale with $b\ge B$ and $(\log M)^{d_0}\le b$ there is an
admissible configuration of parameter $C$ and a function $f$ as
in \eqref{narrow} with $\mathfrak g(f)\ge10$.
\end{inputthm}

\noindent
This is the \orb{orb-arithmetic27/ArcWord.lean}{fixed word estimate}
with requested lower bound $10$, followed by a packing with parameter
$3$. Its report is a function of the words and therefore of the
output tuple. The uniformity is that of the
\orb{orb-arithmetic27/ArcHorizon.lean}{varying-parameter estimate}.
In particular $C,E$ are fixed before $J,c$.

\begin{theorem}\OrbHeading\label{cap}\ignorespaces
Suppose \eqref{sep} holds. For every sextic digit datum $Q$ as above
with $q\ge10^6$ there are $C,B,d_0\in\N$ and $E>0$ such that, with
\[
 L_0=6(E+70),\quad
 A_0=E+1+\log(8000(L_0+1))+2(3C+1),
\]
every regular scale satisfying $b\ge B$ and $(\log M)^{d_0}\le b$
has
\begin{equation}\label{strict}
 \left|\left\{y\in\log H\ \middle|\ 
 \mathcal T(e^y)\ge\log q+\frac{6A_0\log M}{M}\right\}\right|<4L_0 .
\end{equation}
\end{theorem}
\begin{proof}
Take the compatible pair furnished by \Th{price} and apply
\Inp{signed}. Increase $B,d_0$ if necessary so that \eqref{ready}
holds with $j=0$. For instance $d_0\ge2$ and $\log M\ge3C+1$
suffice for the last inequality. Take $j=\tau=0$. Since $\log M\ge1$,
$A_0\log M\ge F_0$ in \eqref{offset}. If the left side of
\eqref{strict} were at least $4L_0$, \Th{pricefromvolume} would give
\[
             10\le\mathfrak g(f)\le1+b^{-39}+3/2<10 .
\]
\end{proof}

Taking the union of six sets of high points yields the earlier
allowance $24L_0$. The identity with a single direction in
\eqref{turnsum} gives the strict bound $4L_0$ directly. Since
$|Y|\ge c^2\log M$, the exceptional proportion is strictly less
than $4L_0/(c^2\log M)$. Equality $c^2\log M=4L_0$ already suffices
to give a $t$ below the displayed threshold.

\subsection{Fixed and varying regularity}\label{varying}

For fixed $J,c$ the family of regular scales is unbounded precisely
when $q>1$ and $c^2J<2$, by the
\orb{orb-reinforce28/ScaleRange.lean}{range theorem}.
For the $q$ of \Th{cap}, the proportion in that theorem tends to zero
at fixed $J,c$. I give an example in which every dilation is exceptional
when I let $c$ decrease. The calculation of the prime sum in this example
uses only the ordinary fixed-field Chebotarev estimate. In this
construction I use the scale conditions for an arbitrary integer
base without imposing the digit conditions of \sref{prices}.

\begin{proposition}\OrbHeading\label{moving}\ignorespaces
Fix integers $q\ge2$, $J\ge100000$ and a real number $R\ge0$.
For all sufficiently large $n$ and then every $\delta>0$ there is a
regular scale with $b=q^n$, $0<c<\delta$ and
\[
       H=[1,1+d],\qquad d=\frac1{4bX_0}.
\]
For every $t\in H$ the primes selected by $T$ and by $L$ coincide.
They are precisely the primes in $[X_0/b,bX_0)$. For some $a>0$,
uniformly in $t$ and $\delta$,
\[
 \mathcal T(t)=2\log b+O_K\!\left(\exp(-a\sqrt{\log(X_0/b)})\right)
       >\log q+6(b/M+R).
\]
\end{proposition}

\begin{proof}
Write $U=X_0/b$, $V=bX_0$. I give the interval construction for
this case of the \orb{orb-arithmetic27/WidthRealize.lean}{realization
lemma}. Both endpoints are composite. For each prime $U<p<V$
write $z_p=q^{k_p}p/X_0\in[1,q)$. These points are distinct and none
is $1$. In fact $X_0$ is a power of $q$ and $p>q$. Two distinct
primes in this range cannot have ratio an integral power of $q$.

In the increasing list consisting of the $z_p$ and the two endpoints
$1,q$, every consecutive ratio is at least $1+1/V$. In fact the
ratio of two of the $z_p$ in increasing order has the form
$q^ip'/p$ or $p'/(q^ip)$ with $i\ge0$. Its denominator is at most
$V$ in either case. The same proof applies at the ends, where the
two integers in the quotient are a prime and a power of $q$.

Cut out the disjoint intervals $z_p[1-d/2,1+3d/2]$ in $[1,q]$.
Their disjointness follows from $(1+4d)(1-d/2)>1+3d/2$.
Multiply each of these intervals by $q^{-k_p}$, keeping the closures
of the remaining intervals in place. The result is a fundamental
band $L$. Indeed each interval still represents the same classes
modulo powers of $q$. Their interiors are disjoint, and their total
logarithmic length is $\log q$. The moved intervals stay in
$[1/b,b]$ since $p$ has distance at least one from $U,V$ and
$3dV/2=3/8$.

There are at most $2V+1\le M^3$ intervals. Their lengths exceed
$d/(2b)$ by the same spacing estimate. Remove $2M^{-100}$ at
each end of each interval to form $T$. The loss in logarithmic
length is at most $4bM^3M^{-100}<M^{-3}$, and $T$ has the required
buffer. For $1\le t\le1+d$, the point $tp/X_0$ has distance at
least $d/(2b)$ from the ends of its moved interval before trimming.
Conversely $U\le tp\le V$ implies $p\le V$ and
$p\ge U-dV>U-1$. This proves the assertion about the prime sets.
In particular, no band in $[1/b,b]$ can give a larger sum at any
$t\in H$ for any nonnegative weights. Set
\[
 c=\min\{\delta/2,\log M,1/\log M,\log(1+d)\}.
\]
Then $c\log M\le1\le c^{-1}\log M$ and $\ell(H)\ge c$.

Let $\pi_3(x)$ count unramified primes at most $x$ with a three-cycle
as Frobenius. The class has two elements in a group of order six.
By \cite[Theorem~1.1]{TZ}, for some $\eta>0$,
\[
  \pi_3(x)=\tfrac13\operatorname{Li}(x)+D(x),\qquad
  D(x)\ll_K\frac{x}{\log x}\exp(-\eta\sqrt{\log x}).
\]
The field is fixed, so any exceptional real zero in that estimate
is fixed and strictly less than one. Its contribution satisfies
the displayed bound after decreasing $\eta$.

Put $f(x)=(x^{-1}-x^{-2})\log x$. By \eqref{turnsum} and partial summation,
\[
 \mathcal T(t)=\log(V/U)+V^{-1}-U^{-1}
       +3\left(f(V)D(V)-f(U)D(U)-\int_U^V f'(x)D(x)\,dx\right).
\]
Since $|f'(x)|\ll x^{-2}\log x$ for $x\ge3$, the last integral is
$O_K((1+\sqrt{\log U})\exp(-\eta\sqrt{\log U}))$. Take $a=\eta/2$.
Finally $\log(V/U)=2n\log q$ and $b/M\le1$. This fixes the threshold
for $n$ before $\delta$ is chosen.
\end{proof}

\begin{remark}\OrbHeading\label{lastband}\ignorespaces
The location of $H$ changes the length of time over which one can
keep all the primes. Put $X'=X_0/b$, $U'=X_0/b^2$ and $d'=1/(4X_0)$.
Repeat the construction with $X'$ in place of $X_0$, using the cuts
$z_p[1-3d'/2,1+3d'/2]$ and $1-d'\le t/b\le1$. They are disjoint,
since $(1+4d')(1-3d'/2)>1+3d'/2$ for large $b$.
The selected primes are precisely those of $[U',X_0)$, since
$tp/X_0=(t/b)p/X'$ and $X_0/(1-d')<X_0+1$.
The sum still has main term $2\log b$. The logarithmic length
of $H$ is now asymptotic to $1/(4X_0)$, a factor $b$ longer.

For the strict inequality alone choose a fixed integer $k$ with
$k\log q>\log q+6(R+1)$. Retain only the cuts for
$U'<p<q^k U'$ and use $d''=1/(4q^k U')$ in place of $d'$.
Every denominator in the spacing argument is at most $q^k U'$.
For large $b$ this last endpoint lies below $X_0$. These primes
remain selected for $1-d''\le t/b\le1$, and their sum tends to
$k\log q$. Further primes can only increase the sum. This gives
logarithmic length asymptotic to $b^2/(4q^k X_0)$. In both
constructions the minimum interval length still tends to zero.
\end{remark}

\section{Determination of the classes by one volume}\label{classes}

I return to the volumes $P(I),N(I)$ of \eqref{vols}. Write
$m_p=\mu(g_p)$, so that $m_p$ takes the values $-2,0,1$ at
split primes, swaps and turns, respectively. Here a split prime
means one at which the cubic splits completely. I continue to omit
$23$. A prime contributes to \eqref{cyl} precisely at the heights
$\log p<u\le\log(2p)$.

I consider the two numbers
\begin{align}
 U(I)&=P(I)+N(I)=\int_I|G(u)|\,du,\label{volabs}\\
 U_W(I)&=\int_I W(u)|G(u)|\,du,\qquad
 W(u)=2e^{-u/2}-\frac83e^{-3u/2}.\label{weighted}
\end{align}
I have $W(u)>0$ for $u\ge\log2$. Within the span of $e^{-u/2}$ and $e^{-3u/2}$ the two coefficients
are determined by the arithmetic weight. In fact, putting
$\Phi(x)=2/x-4/(3x^2)$, I have
\begin{align}
 \int_{\log a}^{\log d} W(u)e^{-u/2}\,du&=\Phi(a)-\Phi(d),\label{kernel}\\
 \log p\int_{\log p}^{\log(2p)} W(u)e^{-u/2}\,du
 &=\frac{p-1}{p^2}\log p=\lambda_p.\label{pulse}
\end{align}
For the first formula integrate $2e^{-u}-(8/3)e^{-2u}$. For the
second subtract $\Phi(2p)$ from $\Phi(p)$.

I allow the marks to vary independently in $\{-2,0,1\}$. The
classes in \eqref{roots} give one such choice. This formulation
makes the assertion of uniqueness precise.

\begin{theorem}[Determination by one volume]\OrbHeading\label{identify}\ignorespaces
Let $2\le a<d$ be integers and $I=(\log a,\log d]$. For any two
assignments of the marks the following statements are equivalent.
\begin{enumerate}
\item Their values of $U(I)$ agree.
\item Their values of $U_W(I)$ agree.
\item The two assignments agree at every prime $p\ne23$ with
$a/2<p<d$.
\end{enumerate}
\end{theorem}

The endpoints in (iii) are strict. A prime $p=a/2$ has just left
the section, and $p=d$ has yet to enter. A prime with
$p<a<d<2p$ is present on the whole interval. I recover it even
though neither of its endpoints occurs in the interval. For example,
on $11<x\le14$ the primes $7,11,13$ are present for at least one
cell and the two volumes in \eqref{volabs}--\eqref{weighted}
each distinguish all $27$ assignments. On $11<x\le13$ the prime
$7$ is present throughout with both endpoints outside.

For a finite set of primes $S$ in (iii) define
\begin{equation}\label{volturn}
 \Theta(S)=3\sum_{\substack{p\in S\\ m_p=1}}\lambda_p
          =\sum_{p\in S}\lambda_p\nu(g_p^2).
\end{equation}
For arbitrary marks the second expression uses any permutations with
the given marks. Either number in \Th{identify} determines
\eqref{volturn} for all such $S$ simultaneously. In \sref{close} I
show how small the difference between two volumes can be when the
corresponding sums \eqref{volturn} differ by a fixed amount.

\section{The coefficient of each prime logarithm}\label{coeff}

On $I_k$ put $\sigma_k=\sgn Z_k$, with $\sgn 0=0$. Formula
\eqref{cell} gives $G(u)=e^{-u/2}Z_k$, also for the formal
assignments. I use two consequences.
\begin{enumerate}
\item If $m_p\ne0$ and $p\le k<2p$ then $\sigma_k=\pm1$.
Indeed $Z_k=0$ would imply $\prod_{k/2<q\le k}q^{m_q}=1$,
contrary to unique factorization.
\item A change from $\sigma_{j-1}$ to $\sigma_j$ can occur only at
a prime or at twice a prime, by \eqref{exit}.
\end{enumerate}
With $\Psi(x)=2/\sqrt{x}$, either volume in \Th{identify} can be
written
\begin{equation}\label{expansion}
 V_f=\sum_{a/2<p<d} c_p(f)\log p,\qquad
 c_p(f)=m_p\sum_{k=l}^{r-1}\sigma_k\big(f(k)-f(k+1)\big),
\end{equation}
where $l=\max(a,p)$, $r=\min(d,2p)$, and $f=\Psi$ for $U$ or
$f=\Phi$ for $U_W$. This follows by integrating on each cell and
interchanging two finite sums. The coefficients for $\Phi$ are
rational. Consequently they are uniquely determined by $V_\Phi$,
since clearing denominators in a rational relation among prime
logarithms gives an equality of prime products.

For $\Psi$ the coefficients are algebraic. The logarithms of distinct
primes together with $2\pi i$ are linearly independent over $\Q$,
by taking imaginary parts and then using the same product argument.
Baker's theorem \cite{Baker,BakerII} gives the linear independence of
the prime logarithms over the algebraic numbers. Thus the coefficients
in \eqref{expansion} are uniquely determined also in this case.

\subsection{The residue calculation for a complete prime interval}
Suppose $p>23$ and $a\le p<2p\le d$. The endpoints $p,2p$ are
the only multiples of $p$ in $[p,2p]$. Multiplying the coefficient
for $\Phi$ by $3p^2$ leaves a rational number with denominator
prime to $p$. In the residue field it satisfies
\begin{equation}\label{residue}
                 3p^2c_p(\Phi)\equiv
                   m_p(-4\sigma_p+\sigma_{2p-1})\pmod p.
\end{equation}
Indeed $3p^2\Phi(p)=6p-4$ and $3p^2\Phi(2p)=3p-1$.
The possibilities for $m_p=0,1,-2$ are respectively
\[
                  \{0\},\qquad \{\pm3,\pm5\},\qquad
                  \{\pm6,\pm10\}.
\]
They are disjoint. For $\Psi$ the only term with squarefree part $p$
in $[p,2p]$ occurs at $p$ itself. Thus the coefficient of $\sqrt p$
in $c_p(\Psi)$ is $2m_p\sigma_p/p$. Its absolute value gives the mark.

The argument in \eqref{residue} uses both endpoints of the prime
interval. I next treat intervals containing only part of the contribution.

\section{Intervals containing only part of a prime contribution}\label{clip}

\begin{lemma}\OrbHeading\label{jump}\ignorespaces
Let $2\le l<r\le2l$ be integers. Suppose
$h_l,\ldots,h_{r-1}\in\{-3,-1,1,3\}$ and that $h_j\ne h_{j-1}$
only if $j$ is a prime or twice a prime. For each of $\Psi,\Phi$,
\begin{equation}\label{nonzero}
              \sum_{k=l}^{r-1}h_k\big(f(k)-f(k+1)\big)\ne0 .
\end{equation}
\end{lemma}
\begin{proof}
The sum is
\begin{equation}\label{difference}
 h_l f(l)+\sum_{l<j<r}(h_j-h_{j-1})f(j)-h_{r-1}f(r).
\end{equation}
A constant sequence gives $h_l(f(l)-f(r))\ne0$ since both functions
are strictly decreasing for $x\ge2$. Suppose the sum vanishes and
there is a nonzero interior difference $\delta_j=h_j-h_{j-1}$.
Then $|\delta_j|$ is $2,4$ or $6$.

\pfstep{The ordinary volume}
Every possible $j$ is squarefree with the exception of $4$. If $j$
is squarefree, no other integer in $[l,r]$ has its squarefree part,
since the next one is $4j>r$. If $j=4$, then $l=3$ and $r\le6$,
and $4$ is the only square. In either case the term
$\delta_j\Psi(j)$ is the only term with its squarefree part.
Square roots of distinct squarefree positive integers are linearly
independent over $\Q$ \cite[Theorem 1.1]{Carr}. This contradicts the
vanishing of \eqref{difference}.

\pfstep{The weighted volume}
Multiply \eqref{difference} by $3$, so that
$3\Phi(j)=(6j-4)/j^2$. Suppose first that $j=q$ or $2q$,
where $q$ is an odd prime. Its reduced denominator contains exactly
$q^2$ at $q$. If no other nonzero term of \eqref{difference} has
index divisible by $q$, clearing denominators forces
$q^2\mid\delta_j$. This is impossible even for $q=3$.

If $j=q$ then $r\le2l<2q$, and there is no other such index.
If $j=2q$ then $q<l$ and $r<4q$. The only other possible multiple
is $3q$. An interior $3q$ is neither prime nor twice a prime, so
it has coefficient zero. The sole case left for odd $q$ is
\begin{equation}\label{exception}
                     j=2q,\qquad r=3q .
\end{equation}
For $j=4$ I have $l=3$ and $r=5$ or $6$. The number $3\Phi(4)=5/4$
multiplied by $\delta_4$ has, after reduction, odd numerator.
At every other index in $[3,6]$ the number $3\Phi(k)$ is even
over an odd denominator. These terms cannot cancel the term at $4$.

At most one difference of the form \eqref{exception} can occur
since $r$ is fixed. In that case $l\ge3q/2$ and
\[
           2\Phi(2q)-\Phi(3q/2)-\Phi(3q)=\frac{2}{27q^2}>0 .
\]
Consequently $\Phi(l)-\Phi(2q)<\Phi(2q)-\Phi(3q)$.
Cancellation would require the two constant values of $h$ to be
$3,-1$ up to a common sign. Hence
\[
                   3\Phi(l)-4\Phi(2q)+\Phi(3q)=0.
\]
Multiply by $27q^2$. As $q<l<2q$, reduction modulo $q$ gives
$36-4=0$ in $\F_q$, which is impossible for an odd prime.
\end{proof}

\begin{proof}[Proof of \Th{identify}]
Agreement on the primes in (iii) gives the same function $G$ on $I$.
Conversely suppose one of the volumes agrees but the marks at some
such $p$ differ. Denote the second assignment by $m'$ and its signs by $\sigma'$.
The uniqueness of the coefficients in \eqref{expansion} gives
\[
 \sum_{k=l}^{r-1}(m_p\sigma_k-m'_p\sigma'_k)
                          \big(f(k)-f(k+1)\big)=0 .
\]
If one mark is zero, divide by the other mark. The resulting
multipliers are $\pm1$. If both marks are nonzero, one is $1$
and the other $-2$, and the multipliers are $\pm1$ or $\pm3$.
By \eqref{exit} they change only at primes or twice primes.
Since $l<r\le2l$, \Lem{jump} gives a contradiction.
\end{proof}

\begin{remark}
The proof uses the prime support in \eqref{cyl} twice, first
to separate logarithms and then to restrict the indices in
\eqref{difference}. It gives no assertion for a sum with additional
terms at prime powers. The arithmetic of the endpoints also enters
the proof. The theorem is stated for integer $a,d$.
\end{remark}

\section{The accuracy required for recovery}\label{accuracy}

\subsection{A finite lower bound for the spacing of weighted volumes}
Let $D=3\operatorname{lcm}(a,a+1,\ldots,d)^2$. Put
\[
 L_p=D\big(\Phi(\max(a,p))-\Phi(\min(d,2p))\big),\qquad
 H=\prod_{a/2<p<d} p^{4L_p}.
\]
All $L_p$ are positive integers. Distinct values of $U_W(I)$ differ
by at least $1/(DH)$. Indeed, $D c_p(\Phi)$ is integral and has
absolute value at most $2L_p$. By \eqref{expansion}, $D$ times the
positive difference of two values is $\log(A/B)$ for positive
integers $B<A\le H$. This is at least $(A-B)/A\ge1/H$.
Thus error less than $1/(2DH)$ suffices in principle if one compares
the finitely many possible values. This bound can be extremely small.

For measurements on two successive cells one can instead use
\eqref{tolerance}. This bound uses the size of the jump at one prime.

\subsection{Two assignments on nine primes}
Let $a=29$, $d=122$. Change the marks at the nine primes of
$S=[29,61]\cap\{\text{primes}\}$ and use \eqref{roots} elsewhere.
The table gives two of the $3^9$ assignments.
\begin{center}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
$p$ &29&31&37&41&43&47&53&59&61\\
\midrule
$m_p$ &1&$-2$&$-2$&0&0&0&0&0&$-2$\\
$m'_p$ &0&1&1&1&1&1&$-2$&0&0\\
\bottomrule
\end{tabular}
\end{center}
The corresponding values, rounded to sixteen places, are
\[
\begin{array}{lrr}
 &U_W(I)&\Theta(S)\\
 m  &0.3932291345483450&0.3363291911044754\\
 m' &0.3932291348016829&1.3683949431917752 .
\end{array}
\]
In particular $0<U'_W-U_W<2.54\cdot10^{-10}$ while
$\Theta'(S)-\Theta(S)>1.032$. I used rational enclosures for these
two inequalities. For $1\le t\le2$ put $z=(t-1)/(t+1)$. After
reducing each argument by a power of two, use
\[
 0\le\log t-2\sum_{j=0}^{37}\frac{z^{2j+1}}{2j+1}
       \le\frac{2z^{77}}{77(1-z^2)} .
\]
The right side follows by summing a geometric series. The calculation
uses the absolute value after adding all terms on each cell. The
assignments serve to test recovery. They do not represent two
different splittings of the fixed cubic.

\section{Estimates for the turn sum from the two volumes}\label{bounds}

Let $D$ now denote a bounded measurable set of heights in
$[\log2,\infty)$. Define
\begin{align}
 P_W(D)&=\int_D W G_+,\qquad N_W(D)=\int_D W G_-,
                 \qquad M_W=P_W(D)-N_W(D),\label{weightedparts}\\
 \omega_p&=\log p\int_{D\cap(\log p,\log(2p)]} W(u)e^{-u/2}\,du,
 \qquad \Lambda_D=\sum_p\omega_p,\qquad
 E_D=\sum_{m_p\ne0}\omega_p.\label{observed}
\end{align}
By \eqref{pulse}, $0\le\omega_p\le\lambda_p$. The condition $m_p\ne0$
means that the permutation is even. For an odd prime $p\ne23$ in
\eqref{roots} this is equivalent to $-23$ being a square modulo $p$.
Indeed the product of the three pairwise root differences is a square
root of $-23$ and Frobenius acts on it by the sign of the permutation.

For a finite set $S$ put $\Lambda(S)=\sum_{p\in S}\lambda_p$ and
$E(S)=\sum_{p\in S,\,m_p\ne0}\lambda_p$. The following estimate
keeps track of the primes with only part of their interval in $D$.

\begin{proposition}\OrbHeading\label{mass}\ignorespaces
I have
\begin{equation}\label{exactmass}
                 3\sum_{m_p=1}\omega_p=2E_D+M_W .
\end{equation}
If every prime with $\omega_p>0$ belongs to $S$, then
\begin{align}
 3P_W(D)&\le\Theta(S)\le 3\Lambda(S)-\Lambda_D+M_W,\label{noper}\\
 2E_D+M_W&\le\Theta(S)\le 2E_D+M_W+3\big(E(S)-E_D\big).\label{withper}
\end{align}
If the intervals of all primes in $S$ are included in $D$ up to
sets of measure zero, under the same support assumption,
$\Theta(S)=2E(S)+P_W(D)-N_W(D)$.
\end{proposition}
\begin{proof}
Interchanging summation and integration gives
$M_W=\sum_p m_p\omega_p$. Now $3[m_p=1]=2[m_p\ne0]+m_p$ gives
\eqref{exactmass}. The positive part of a sum is at most the sum of
its positive parts, so $P_W(D)\le\sum_{m_p=1}\omega_p$.
The unobserved turn contribution is nonnegative and at most
$3(E(S)-E_D)\le3(\Lambda(S)-\Lambda_D)$. Using $E_D\le\Lambda_D$
in the latter estimate with \eqref{exactmass} gives \eqref{noper}.
The former estimate gives \eqref{withper}.
\end{proof}

The lower bound in \eqref{noper} uses the positive volume alone. The
upper bound uses both and implies $\Theta(S)\le3\Lambda(S)-3N_W(D)/2$,
since $P_W(D)+N_W(D)/2\le\Lambda_D$ by summing the positive and
negative parts of the prime contributions separately. If some of the
observed primes are outside $S$, without a support assumption I obtain
\begin{align*}
 2E_D+M_W-3\sum_{\substack{p\notin S\\m_p\ne0}}\omega_p
 \ \le\ \Theta(S)
 \ \le\ 2E_D+M_W+
   3\sum_{\substack{p\in S\\m_p\ne0}}(\lambda_p-\omega_p).
\end{align*}
In fact I can first remove the observed turns outside $S$, and
then add the unobserved part of the turns in $S$. In applications to
short intervals both corrections can matter. The entire dyadic
window $[x/2,x)$ lies in $[A,B]$ for $2A\le x\le B$, a set of
positive logarithmic length only when $B>2A$.

The case of complete intervals in \Prop{mass} has a useful stability
property. When the parity is given, errors $\epsilon_+,\epsilon_-$
in the two weighted volumes give error at most
$|\epsilon_+|+|\epsilon_-|$ in the turn sum. I next compare this
with using just their sum.

\section{Failure of uniform recovery at fixed parity}\label{close}

Take integers $X>23$ and put $S_X=\{p\mid X<p\le2X\}$ and
$I_X=(\log X,\log(4X)]$. Set $m_p=0$ outside $S_X$. The intervals
of every prime in $S_X$ are covered, so
\[
       \Theta(S_X)=2E(S_X)+P_W(I_X)-N_W(I_X).
\]
I use $\Delta$ for the first assignment minus the second one,
and suppress the interval $I_X$ in the notation.

\begin{theorem}\OrbHeading\label{largegap}\ignorespaces
Prescribe any subset of $S_X$ on which the permutations are to be
even. Put $E=E(S_X)$ for this choice. For every two assignments
with that parity,
\begin{equation}\label{limitation}
                |\Delta\Theta|\le 2E+|\Delta U_W|.
\end{equation}
There are assignments with that parity for which
\begin{align}
 |\Delta U|&\le\frac{2\log(2X)}{\sqrt X},\qquad
 |\Delta U_W|\le2\log(2X)\left(\frac3{2X}-\frac5{4X^2}\right),
                                                        \label{small}\\
 \Delta\Theta&=2E+O(\log X/X).\label{large}
\end{align}
The implied constant is absolute. Taking all the permutations in
$S_X$ even gives $\Delta\Theta\to2\log2$.
\end{theorem}

\begin{proof}
I have $0\le P_W\le E$ and
$\Theta=2E+2P_W-U_W$. This proves \eqref{limitation}.
List the even positions in increasing order of their primes. Give
each mark $1$ in the first assignment and repeat $1,-2,-2$ in the
second. Put $0$ at every odd position in both assignments.

The sum of corresponding marks repeats $2,-1,-1$. Its sum on
any consecutive sublist has absolute value at most two. The primes
in the window at $u$ form such a sublist of the even positions after
discarding the odd ones. Partial summation with the increasing
weights $\log p$, using the sums on terminal sublists, gives
\begin{equation}\label{pointwise}
       \big|\,|G(u)|-|G'(u)|\,\big|
          \le|G(u)+G'(u)|\le2\log(2X)e^{-u/2}.
\end{equation}
Integrating with weights $1,W$ proves \eqref{small} by \eqref{kernel}.
The difference of the turn weights in units of $\lambda_p$ repeats
$0,3,3$. After subtraction of $2$ the partial sums are bounded
by two. As $(t-1)t^{-2}\log t$ decreases for $t\ge23$, partial
summation gives $|\Delta\Theta-2E|\le2\log(2X)/X$.
Finally the prime number theorem $\sum_{p\le x}\log p\sim x$
and partial summation give $\sum_{p\in S_X}\lambda_p\to\log2$.
\end{proof}

Here the choice of the even positions may be the one specified
by the discriminant. I vary only the class within the even
permutations. I make no assertion that the two assignments can
both arise from the cubic.

\subsection{The two ordinary volumes}
The difference of the two ordinary volumes has a different weight
at each prime from the one in \eqref{pulse}. In fact
\begin{equation}\label{ordinarymass}
          P-N=(2-\sqrt2)\sum_{p\in S_X}m_p\frac{\log p}{\sqrt p}.
\end{equation}
The following construction shows that even separate estimates of
$P$ and $N$ need not determine $\Theta$ with an error tending to zero.

\begin{proposition}\OrbHeading\label{median}\ignorespaces
Let $\alpha=((1+\sqrt2)/2)^2$. With all positions in $S_X$ even,
there are two assignments satisfying \eqref{pointwise} such that
\begin{align}
 \max(|\Delta P|,|\Delta N|)
   &\le \left(1+\tfrac32(2-\sqrt2)\right)
                              \frac{\log(2X)}{\sqrt X},\label{separate}\\
 \lim_{X\to\infty}\Delta\Theta
   &=2\log(\alpha^2/2)>0 .\label{medianlimit}
\end{align}
\end{proposition}
\begin{proof}
Number the primes in order from $1$. At indices $1\bmod3$ put
$(m_p,m'_p)=(1,1)$. On the remaining list $D_X$, cut at the prefix
whose mass for $h_p=(\log p)/\sqrt p$ is nearest half the total
mass of $D_X$. Put $(1,-2)$ before and including the cut and
$(-2,1)$ after it. The sum of marks is unchanged from the proof
of \Th{largegap}, giving \eqref{pointwise}. The difference of the
two $h$-masses is at most $\max h_p$. Hence \eqref{ordinarymass}
gives $|\Delta(P-N)|\le3(2-\sqrt2)\log(2X)/\sqrt X$.
Together with the first bound in \eqref{small} this proves
\eqref{separate}.

For $1\le t\le2$, partial summation and the prime number theorem give
\[
 \frac1{\sqrt X}\sum_{\substack{p\in D_X\\p\le tX}} h_p
       \longrightarrow\frac23\int_1^t s^{-1/2}\,ds,\qquad
 \sum_{\substack{p\in D_X\\p\le tX}}\lambda_p
       \longrightarrow\frac23\log t .
\]
Indeed replacing the indicator of $D_X$ by $2/3$ gives a sequence
of differences with bounded partial sums, and both weights decrease.
The limits are continuous and the sums increasing in $t$, so the
convergence is uniform. The cut divided by $X$ therefore tends to
the solution of $\sqrt\alpha-1=(\sqrt2-1)/2$. Subtracting the
two $\lambda$-masses and multiplying by $3$ gives \eqref{medianlimit}.
\end{proof}

\begin{proposition}\OrbHeading\label{medianoptimal}\ignorespaces
The constant in \eqref{medianlimit} is best possible if the two
assignments agree in parity, $\Delta(P-N)=o(\sqrt X)$ and
\begin{equation}\label{profilecondition}
 \sup_{\log X<u\le\log(2X)}
       \big|\,|G(u)|-|G'(u)|\,\big|=o(\sqrt X).
\end{equation}
More precisely, $\limsup|\Delta\Theta|\le2\log(\alpha^2/2)$
under these hypotheses.
\end{proposition}
\begin{proof}
Choose a subsequence along which $|\Delta\Theta|$ tends to its
upper limit. On $[1,2]$ put
\[
 F_X(t)=X^{-1}\sum_{X<p\le tX}m_p\log p
\]
and write $\widetilde F_X$ for the second assignment. By the prime
number theorem the increments of either function over $[s,t]$
are between $-2(t-s)+o(1)$ and $t-s+o(1)$ uniformly in $s,t$.
A diagonal subsequence on the rationals and these bounds give
uniform limits $F,\widetilde F$. They vanish at $1$, are Lipschitz
and have derivatives in $[-2,1]$ almost everywhere.

For $X<x\le2X$ the lower endpoint of the prime window removes
no term in $S_X$. Using $p<x$ in place of $p\le x$ changes the
normalized sum by at most $2\log(2X)/X$. Consequently
\eqref{profilecondition} gives $|F|=|\widetilde F|$ everywhere.
Put $h=F'-\widetilde F'$. On the open set where the two functions
differ I have $F=-\widetilde F$, so $|h|\le2$ almost everywhere
there. At any nonisolated point of their equality set at which
both derivatives exist these derivatives agree. Thus $|h|\le2$
almost everywhere on $[1,2]$.

By \eqref{ordinarymass}, the assumed signed difference, and equality
of the parities, partial summation gives
\[
 \int_1^2\frac{h(t)}{\sqrt t}\,dt=0,\qquad
 \lim\Delta\Theta=\int_1^2\frac{h(t)}{t}\,dt .
\]
For the second identity the $p^{-2}\log p$ terms contribute $O(1/X)$.
Both passages to the limit follow by integration by parts with the
uniformly convergent primitives. Subtracting $1/\sqrt\alpha$ times
the first integral now gives
\[
 \lim|\Delta\Theta|\le
  2\int_1^2\left|\frac1t-\frac1{\sqrt{\alpha t}}\right|\,dt
                  =2\log(\alpha^2/2),
\]
where the integral is split at $\alpha$.
\end{proof}

Condition \eqref{profilecondition} concerns the first dyadic interval
$X<x\le2X$. The optimality assertion uses
that condition in addition to the signed integral.

\section{The sharp bound from the two ordinary volumes}\label{optimal}

I now assume only that the two ordinary volumes agree up to errors
$o(\sqrt X)$. I retain the support and the common parity in
\sref{close}. The best constant increases when I remove
\eqref{profilecondition}.

\begin{theorem}\OrbHeading\label{twosharp}\ignorespaces
For two assignments on $S_X$ of the same parity at each prime, suppose
\[
             \Delta P=o(\sqrt X),\qquad \Delta N=o(\sqrt X).
\]
Then
\[
       \limsup_{X\to\infty}|\Delta\Theta|\le C_*,
       \qquad 0.1727968<C_*<0.1727969,
\]
where $C_*$ is given by \eqref{cstar}. There are assignments, even
at every prime of $S_X$, with
\[
       |\Delta P|+|\Delta N|=O(\log X/\sqrt X),\qquad
       \Delta\Theta\longrightarrow C_* .
\]
\end{theorem}

The ordinary volumes themselves can have order $\sqrt X$. The same
sharp bound therefore holds if I require both errors to tend to zero.
I use first a continuous comparison and then a choice at the primes.
In the last step the prime number theorem alone would only give
$o(\sqrt X)$ for the two errors.

\subsection{Passage to an integral on $[1,2]$}

Write $k=1/\sqrt2$. For a measurable function $-2\le f\le1$ put
\[
 F(t)=\int_1^t f(s)\,ds,\quad M=F(2),\quad
 L(f)=\int_1^2\frac{f(t)}{\sqrt t}\,dt,\quad
 B(f)=\int_1^2\frac{f(t)}t\,dt .
\]
Define
\begin{equation}\label{positivefunctional}
 A(f)=\int_1^2\{F(t)_++k(M-F(t))_+\}\,\frac{dt}{t^{3/2}}.
\end{equation}
For one assignment let $F_X$ be the function in the proof of
Proposition~\ref{medianoptimal}. If $F_X$ converges uniformly to $F$,
then
\begin{equation}\label{limitform}
 \frac{P}{\sqrt X}\to A(f),\qquad
 \frac{P-N}{\sqrt X}\to(2-\sqrt2)L(f),\qquad
 \sum_{p\in S_X}m_p\lambda_p\to B(f).
\end{equation}
Indeed the sums on $X<x\le2X$ and $2X<x\le4X$, divided by $X$,
are respectively $F_X(t)$ for $x=Xt$ and $F_X(2)-F_X(t)$ for
$x=2Xt$, except at finitely many endpoints. Changing variables
gives the first assertion. The other two follow by partial summation
as before.

Take simultaneous limits for the two assignments along a subsequence
as in Proposition~\ref{medianoptimal}. The two limiting derivatives
$f,g$ then satisfy $A(f)=A(g)$ and $L(f)=L(g)$. By common parity
the limit of $\Delta\Theta$ is $B(f)-B(g)$. This last use of parity
is essential.

\subsection{The two distributions of marks}

Choose parameters $1<x<u<d<2$ and $4/3<y<2$. In this section $x$
and $d$ are real numbers. Put
\[
 u=(3x-1)/2,\qquad v=(3y-2)/2,\qquad
 f_0(t)=
 \begin{cases}
 1&1<t<x,\\
 -2&x<t<u,\\
 0&u<t<d,\\
 -2&d<t<2,
 \end{cases}
 \qquad
 g_b(t)=
 \begin{cases}
 -2&1<t<b,\\
 1&b<t<2 .
 \end{cases}
\]
Endpoint values are immaterial. The primitive of $f_0$ first
returns to zero at $u$ and remains zero until $d$. The primitive
of $g_b$ is the least one with final value $4-3b$, for $1\le b\le2$.

For $v_b=(3b-2)/2$ direct integration gives
\begin{equation}\label{positivevalues}
 A(f_0)=4(3\sqrt x-1-2\sqrt u),\qquad
 A(g_b)=4k(3\sqrt b-\sqrt2-2\sqrt{v_b}).
\end{equation}
For the first formula only the positive triangle on $[1,u]$
contributes. For the second the primitive is
$\max(-2(t-1),t-2v_b)$. Substitute $t=2s$ in the first term of
\eqref{positivefunctional}. The two positive parts then give
\[
 k\int_{v_b}^b(2s-2v_b)\frac{ds}{s^{3/2}}
       +k\int_b^2(2-s)\frac{ds}{s^{3/2}}.
\]
In particular the formula holds also when $v_b<1$.

To make $A(f_0)=A(g_y)$ and $L(f_0)=L(g_y)$ I take
\begin{align}
 H&=1+k(3\sqrt y-\sqrt2-2\sqrt v),&
 \sqrt x&=H+\sqrt{2(H^2-1)/3},\label{foldx}\\
 2\sqrt d&=3(1+\sqrt2)-H-3\sqrt y .&&\label{foldd}
\end{align}
In fact $3\sqrt x-2\sqrt u=H$ and
\[
 (L(f_0)-L(g_y))/2=H+2\sqrt d+3\sqrt y-3(1+\sqrt2).
\]
For the choice of $y$ put
\begin{align}
 c&=1/\sqrt d,\qquad a=(1/\sqrt x+1/\sqrt u-c)/2,\label{multipliers}\\
 R(b)&=1/\sqrt b-c-2ka\big(\sqrt{b/v_b}-1\big).\label{R}
\end{align}
Choose $y$ in $[1.442759622,1.442759623]$ with $R(y)=0$, using
\eqref{foldx}--\eqref{multipliers} to set $x,u,d,c,a$ as functions
of $y$. After making this choice I keep all five fixed when varying $b$.
Figure~\ref{fig:extreme} gives the two signed sections.
The proposed constant is
\begin{equation}\label{cstar}
 C_*=B(f_0)-B(g_y)=3\log(xy/2)+2\log(d/u).
\end{equation}

\begin{figure}[htbp]
 \centering
 \includegraphics[width=.99\linewidth]{figures/Ordinary.pdf}
 \caption{The limiting signed sections for $f_0$ and $g_y$, divided
 by $\sqrt X$. The horizontal scale is logarithmic. In both cases
 the area above the axis is $0.08861\ldots$ and the area below is
 $0.31031\ldots$. The limiting turn sums differ by $C_*$.}
 \label{fig:extreme}
\end{figure}

Here are bounds to verify existence and the inequalities used below.
At the left and right endpoints of the interval for $y$, respectively,
$10^{11}R(y)$ lies in $(4,6)$ and $(-43,-39)$. All the functions in
the construction are continuous there and throughout the interval.
Over the interval one has
\[
 \begin{array}{ccc}
 1.4279<x<1.4280,&1.6419<u<1.6420,&1.7122<d<1.7123,\\
 1.1641<v<1.1642,&0.764<c<0.765,&0.426<a<0.427 .
 \end{array}
\]
For reproducibility, bisect the interval once and use interval
arithmetic on each half, using \eqref{foldx} and \eqref{foldd}
directly for the square roots of $x,d$. Enclose each remaining square
root between consecutive multiples of $10^{-15}$ by squaring.
For the decimals in \eqref{cstar} the logarithm estimate of
\sref{accuracy} with $12$ terms and first omitted power $25$
suffices. Existence is enough here. The extremal property will give
the same $C_*$ for any such choice.

\subsection{The upper bound}

Put
\[
 w(t)=t^{-1}-ct^{-1/2},\qquad q(t)=t^{-1/2}-c/2,\qquad
 J(f)=B(f)-cL(f)-aA(f).
\]
Thus $w'(t)=-q(t)t^{-3/2}$. I prove the two inequalities
\begin{equation}\label{double}
                 J(g_y)\le J(f)\le J(f_0)\qquad(-2\le f\le1).
\end{equation}
This will prove the upper bound in \Th{twosharp}, since the two
subtracted terms agree for the two limiting functions.

\pfstep{The maximum}
Use $z_+\ge\theta z$ for $0\le\theta\le1$ in the first term of
\eqref{positivefunctional}, with
\[
 \theta(t)=
 \begin{cases}
 1&1<t<u,\\ q(t)/a&u<t<d,\\0&d<t<2 .
 \end{cases}
\]
Indeed $0<q(d)\le q(t)\le q(u)<a$ on $[u,d]$ by \eqref{multipliers}.
Dropping the second positive part gives
\[
 J(f)\le\int_1^2 f(t)K(t)\,dt,\qquad
 K(t)=w(t)-a\int_t^2\theta(s)s^{-3/2}\,ds .
\]
Both inequalities are equalities at $f_0$, since its primitive
achieves its minimum at $2$ and vanishes on $[u,d]$. Now $w(d)=0$
and integration gives
\[
 K(t)=
 \begin{cases}
 (t^{-1/2}-x^{-1/2})(t^{-1/2}-u^{-1/2})&t\le u,\\
 0&u\le t\le d,\\
 w(t)&d\le t\le2 .
 \end{cases}
\]
At almost every point $f_0$ maximizes $fK$ on the allowed interval.

\pfstep{Reduction of the minimum to one parameter}
Fix $M=F(2)$ and put $b=(4-M)/3$. Write $G$ for the primitive of
$g_b$. The bounds on $f$ at the two ends give
\[
     G(t)=\max\{-2(t-1),M-(2-t)\}\le F(t)
                         \le\min\{t-1,M+2(2-t)\}.
\]
Integration by parts gives
\[
 J(f)=w(2)M+\int_1^2 j_t(F(t))\frac{dt}{t^{3/2}},\qquad
 j_t(z)=q(t)z-az_+-ka(M-z)_+ .
\]
Set $h=F(t)-G(t)\ge0$. If $t\le b$, then
$F(t)_+-G(t)_+\le h/3$, since $G(t)=-2(t-1)$ and $F(t)\le t-1$.
The last term of $j_t$ is nondecreasing in $z$.
Thus $j_t(F(t))\ge j_t(G(t))$ since $q(2)>2a/3$.
If $t\ge b$ and $M\le0$, I have $G(t)\le-(2-t)$ and $h\le3(2-t)$.
It follows that $F(t)_+-G(t)_+\le2h/3$, which gives the same conclusion.

Suppose $t\ge b$ and $M>0$. Here $M-G(t)=2-t$ and $h\le3(2-t)$.
Consequently
\[
 j_t(F(t))-j_t(G(t))
       \ge (q(t)-a)h+ka\min(h,2-t)
       \ge \{q(t)-(1-k/3)a\}h .
\]
The last coefficient is positive for $t\le1.97$ and exceeds $-0.002$
everywhere. Integrating the possible loss gives at most
$0.006\int_{1.97}^2(2-t)\,dt<3\cdot10^{-6}$. I have proved
\begin{equation}\label{minimumerror}
 J(f)\ge J(g_b)-3\cdot10^{-6}[1\le b<4/3] .
\end{equation}

\pfstep{Choice of the minimum}
By \eqref{positivevalues},
\begin{align*}
 J(g_b)&=\log2-3\log b-2c(\sqrt2+2-3\sqrt b)-aA(g_b),\\
 \frac{d}{db}J(g_b)&=-3R(b)/\sqrt b .
\end{align*}
Writing $r=\sqrt b$, the derivative of $R(r^2)$ is
$-1/r^2+2ka/v_b^{3/2}$. Since $b/v_b^{3/2}$ decreases strictly,
$R$ increases and then decreases. In fact \eqref{R} gives
\[
 R(1)<0,\qquad R(4/3)>0.004,\qquad
 R(1.38)>0.004,\qquad R(2)<0.
\]
The second zero is $y$. Thus $J(g_b)$ attains its minimum on
$[4/3,2]$ at $y$ and its minimum on $[1,4/3]$ at an endpoint.
The displayed formula for $J(g_b)$ gives
$J(g_1)-J(g_{4/3})>0.005$, using the same bounds as for
\eqref{cstar}. Moreover
\[
 J(g_{4/3})-J(g_y)\ge
        \int_{4/3}^{1.38}\frac{3R(b)}{\sqrt b}\,db>0.0003 .
\]
This absorbs the loss in \eqref{minimumerror} and proves
\eqref{double}.

\subsection{Attainment at the primes}

I first use real marks in $[-2,1]$ to match the two ordinary volumes
exactly, then replace every mark by $1$ or $-2$. When moving a cut
through a list of primes I interpolate linearly between its successive
positions, changing just one mark at a time. This makes every cell
sum and hence each volume continuous in the cut.

On $X<p\le uX$ put $1$ first and $-2$ last, choosing the cut so
that the sum of the marks times $\log p$ is zero. The initial segment
then carries two thirds of the total log weight, counting the
fractional prime in proportion. By the prime number theorem the cut
divided by $X$ tends to $x$, since $x-1=2(u-1)/3$. Between $uX$
and a second cut near $dX$ use zero, and thereafter $-2$.
The first part has nonnegative partial sums and ends at zero.
All suffix sums on the whole list are nonpositive. Thus the positive
volume for this assignment is independent of the second cut.

For the other assignment use $-2$ and then $1$, with a cut near
$yX$. Choose this cut to give precisely the positive volume of
the first assignment. To see that this is possible, let the cut
divided by $X$ range over a fixed small neighborhood of $y$.
The normalized positive volume converges uniformly there to
$A(g_b)$ by the prime number theorem and \eqref{limitform}.
Indeed the prime number theorem gives uniform convergence of the
normalized partial sums for all subintervals of $[X,2X]$ and the
fractional term costs at most $3\log(2X)/X$. Formula
\eqref{positivevalues} is strictly decreasing in $b$ near $y$,
and $A(g_y)=A(f_0)$. The intermediate value theorem now gives
a cut for all large $X$, and its ratio to $X$ tends to $y$.

Finally vary the second cut of the first assignment near $dX$ to
match the signed volumes. The same argument applies by
\eqref{limitform}, since $L(f_0)$ is strictly increasing in $d$ with
$x,u$ fixed, and $u<d$. This cut divided by $X$ tends to $d$.
Both volumes now agree separately. By partial summation the difference
of the two sums of the real marks times $\lambda_p$ tends to $C_*$.

For each list separately, write its real marks in order as
$3z_i-2$, $0\le z_i\le1$. Replace $z_i$ by
\[
        \floor{\sum_{j\le i}z_j}-\floor{\sum_{j<i}z_j}.
\]
The new marks are $1$ and $-2$. On every consecutive sublist the
sum of the changes in the marks has absolute value at most $3$.
Partial summation therefore bounds the change of the log sum in
every section by $3\log(2X)$. Taking a positive or negative part
cannot increase this error, so each volume changes by at most
$3\log(2X)/\sqrt X$. Since $\lambda_p$ is decreasing, the change
in each sum with weights $\lambda_p$ is at most $3\log(2X)/X$.
The rounded assignments have common even parity. Their difference
of weighted sums is now exactly $\Delta\Theta$. This proves attainment
and completes the proof of \Th{twosharp}.

\subsection{Application to the whole prime range}\label{volumeuse}

In the notation of \sref{estimate}, take
integers $b\ge2$, $J\ge100000$, $M=b^J$, $X_0=M^2b^{100}$.
Let the dilation $t$ range over a band $H\subset[1/b,b]$ and
let $T\subset[1/b,b]$ be the core. I need the sum \eqref{volturn}
on the set $S_t=\{p\mid tp/X_0\in T\}$. Since
\[
                  M^2b^{98}\le p\le M^2b^{102}\qquad(p\in S_t),
\]
one may take $a=M^2b^{98}$ and $d=M^2b^{102}+1$ in \Th{identify}
for all the dilations at once. The upper endpoint need only exceed
the largest possible prime, since \Th{identify} applies also to
partial contributions. Either exact volume on this interval
determines the entire function $t\mapsto\Theta(S_t)$ for the
specified core and hence the logarithmic measure of each set
\[
   \{t\in H\mid \Theta(S_t)\ge \log q+6F/M\}.
\]
Here $q$ and $F$ are the parameters of the price comparison. There
is no regularity requirement for this identification apart from
measurability of the sets in the last assertion.

The volume estimate in Corollary~\ref{volumeprice} uses the
parity sum and partial summation over the moving bands. For
\Th{cap} I used \Inp{signed} directly. In the next part I give
an equivalent test for the existence of a dilation $t$ for which
$\Theta(S_t)<\log q+6b/M$.

\clearpage
\part{Prime sums on regular bands of dilations}\label{partBands}
\section{An interval criterion for the turn sum}\label{bandtest}

I keep the field $K$ of \sref{turn} and put $F=\Q(\sqrt{-23})$,
its quadratic subfield. In this part $q$ is any integer greater
than one. I use $Q$ for $\log q$ and require no digit data at $q$.
The sum $\Theta$ of \eqref{volturn} is
\begin{equation}\label{bandturn}
 \Theta(S)=\sum_{p\in S,\ p\ne23}
       \frac{p-1}{p^2}\log p\,\nu(g_p^2).
\end{equation}
The terms with nonzero coefficient are precisely the primes at
which the cubic has no root.

I use the \pp{Scale}{regular scales of OpenAI} \cite{OAI}.
Let $q\ge2$, $J\ge100000$ be integers and $c>0$ real.
Write $M=b^J=q^u$, $X_0=M^2b^{100}$, where $b\ge2$ and $u\ge0$
are integers. The three bands $L,T,H$ lie in $[1/b,b]$.
The first is a fundamental band for multiplication by $q$, the second
is its trimmed core and the third consists of allowed dilations.
I use the three conditions of \sref{estimate}. Put
\[
  R=\log b,\qquad Q=\log q,\qquad
  S_t=\{p\text{ prime}\mid tp/X_0\in T\},\qquad S(v)=\Theta(S_{e^v}).
\]
The endpoints of the prime range are
\begin{equation}\label{ends}
 Z_0=X_0/b^2=b^{2J+98},\qquad Z_1=X_0b^2=b^{2J+102}.
\end{equation}
They follow by allowing $t$ and the point $tp/X_0$ to vary
independently in $[1/b,b]$.

For $\Delta(b)>0$ let $\mathcal A_J(q,\Delta)$ mean that for each
fixed $c>0$, at every sufficiently large $b$ and for every choice of
regular data at that scale, there is a $v\in\log H$ with
\begin{equation}\label{variable}
                     S(v)<Q+\Delta(b).
\end{equation}
The threshold for $b$ may depend on $q,J,c,\Delta$. The point $v$ is
chosen last. I take $\Delta(b)=6b/M$ in the aggregate comparison
of \cite{Single} and \sref{estimate}. The factor six comes from the degree of $K$.

The function which occurs in the criterion is
\begin{equation}\label{primary}
 \mathcal P(s)=\frac12\frac{\zeta_K'}{\zeta_K}(s)
                  -\frac32\frac{\zeta_F'}{\zeta_F}(s).
\end{equation}
If the orders of the two zeta functions at $\omega$ stand in the
ratio $3:1$, their contributions cancel. In Appendix~\ref{thetacheck}
I give a pole of $\mathcal P$ on the line $\Re s=1/2$.

\begin{theorem}\OrbHeading\label{main}\ignorespaces
Fix $J\ge100000$, $0<\theta\le J+49$ and a positive function
$\Delta(b)=b^{-\theta+o(1)}$. Put
\[
      \lambda_0=2J+98,\qquad \beta=1-\theta/\lambda_0 .
\]
The following assertions are equivalent.
\begin{enumerate}
\item $\mathcal A_J(q,\Delta)$ holds for some integer $q>1$.
\item $\mathcal P$ has no pole in $\beta<\Re s<1$.
\item For every integer $q>1$ and each fixed $c>0$, on all
sufficiently large regular scales, with $l=\min\log H$,
\[
               \frac1c\int_l^{l+c} S(v)\,dv<Q+\Delta(b).
\]
\item For every integer $q>1$, $\mathcal A_J(q,\Delta)$ holds.
\end{enumerate}
If (ii) fails, there is a fixed $c>0$ such that for every integer
$q>1$ and all sufficiently large admissible $b$ there are regular
data on which $S(v)\ge Q+\Delta(b)$ throughout $\log H$.
\end{theorem}

Here and below an admissible $b$ satisfies $b^J=q^u$ for some $u$.
In particular $b=q^n$ always gives such a scale parameter.

\begin{corollary}\OrbHeading\label{allJ}\ignorespaces
Suppose $\mathcal A_J(q,6b/M)$ holds at one fixed $q$ for
every fixed $J\ge100000$. Then for every integer base $q'>1$ and
each fixed $J,c$ as above, with $l=\min\log H$,
\begin{equation}\label{reduced}
 \frac1c\int_l^{l+c}S(v)\,dv
              <\log q'+\frac{6}{Mb^{49}}
\end{equation}
on all sufficiently large regular scales at $q'$. The constant six
on the right can be replaced by any fixed positive number. Conversely
\eqref{reduced} at a single base for every such $J,c$ implies the
original assertion there.
\end{corollary}

Here is the difference between the two choices of exponent. At
$\theta=J-1$ the boundary in \Th{main} is
\[
        \beta_J=\frac12+\frac{50}{2J+98}.
\]
At $\theta=J+49$ it is $1/2$. In passing to \eqref{reduced} I use
the hypothesis at larger fixed integers $J'$. The band $[1/b,b]$
is unchanged at the scale of the conclusion. In particular $b$
still tends to infinity. I give the calculation for $J=100000$
in \sref{numerator}. An unbounded set of fixed integers $J$
suffices in the hypothesis of Corollary~\ref{allJ}. Indeed the
corresponding boundaries $\beta_J$ decrease to $1/2$ along an
increasing sequence. The base may even be chosen separately
for each of these $J$ by \Th{main}.

\begin{theorem}\OrbHeading\label{runbound}\ignorespaces
Under the hypothesis of Corollary~\ref{allJ}, fix an integer
$q>1$ and $J\ge100000$. For any admissible $L,T$ put
\[
    \mathcal B(\delta)=\{v\in[-R,R]\mid S(v)\ge Q+\delta\}.
\]
Then
\begin{align}
 |\mathcal B(6b/M)|&\ll_{q,J} b^{-100}\log^2 b,\label{totals}\\
 |\mathcal B(6/M)|&\ll_{q,J} b^{-98}\log^2 b,\\
 |\mathcal B(6/(Mb^{49}))|&\ll_q 1+\log\log M .
\end{align}
Every interval of length at least a fixed $a>0$ in the last set is
contained in $[R-O_{q,a}(1),R]$.
\end{theorem}

\subsection{Averages over intervals}

For $I=[l,r]\subset[-R,R]$ of length $h>0$ put
\[
   A=|\log T|,\qquad
   \overline S_I=\frac1h\int_I S(v)\,dv,\qquad
   Z(r)=X_0 e^{-r}/b .
\]
Thus $Z(r)$ is the least possible prime coordinate at the right
endpoint, and $Z(R)=Z_0$. The earlier bound \eqref{totals}
concerns the measure of the points where the comparison fails.
I also ask how small the allowance can be if the interval is
prescribed and the fundamental band is allowed to vary.

Under the hypothesis of Corollary~\ref{allJ}, I obtain
\[
    |\overline S_I-A|\ll_K \frac1{\sqrt{Z(r)}}
      \begin{cases}
       h^{-1/2}\log(2/h)&(0<h\le1),\\
       h^{-1}&(h>1).
      \end{cases}
\]
In particular the ratio of the error to the allowance $6b/(MU)$
is $\ll_K U b^{-50}h^{-1/2}\log(2/h)$ for $h\le1$. The number
$M=b^J$ has cancelled. In \sref{simultaneous} I use different
allowances on different intervals, with one bound for their sum
of squares. I also show how to pass from one fixed $J'$ to a
smaller $J$.

I give two unconditional results. In \sref{withoutpoles}, I use
Cossaboom's density theorem \cite{Coss} to obtain a mean estimate
for intervals of lengths down to $Z(r)^{-\delta}$ for each
$\delta<4/5$, $\delta>0$. The error tends to zero but is larger
than $6b/M$. In \sref{rate}, I prove that, for each fixed $q,J$
and all large admissible $b$, at every prescribed $r$ one can
choose $L,T$ so that
\[
       \overline S_{[r-h,r]}-Q
                  \gg_{q,J} \frac1{(1+h)\sqrt{Z(r)}}
                      \qquad (0<h\le r+R).
\]
This is a lower bound for every length with the same right
endpoint and the same core. There is also a pointwise lower
bound in a neighborhood of $r$. The calculation in
\sref{sharpend} uses the powers of the turn primes up to $47$.
In \sref{finitecalc} I give a finite procedure for a specified
range of primes. In \sref{mix} I require one core for a whole
family of intervals. I give a finite linear program for a prescribed
$H$ and estimate the error on passing from averages to every
point of $\log H$, including the endpoints.

\subsection{The earlier comparison}

The comparison in \sref{estimate} starts with a compatible pair of
tensor prices and bounds the logarithmic measure of the set of high
values. In \Th{main} I ask only for one point of strict inequality.
Theorem~\ref{packing} gives an equivalent counting condition.

For the reverse direction I use the method of selecting a dominant
term and rounding one choice of representatives for all dilations
in \pp{Select/Dominance}{OpenAI's selection argument} and
\pp{Round/Sampling}{simultaneous rounding} \cite{OAI}.
The earlier \orb{orb-reinforce28/OrbSingle.lean}{one-weight
comparison} in \cite{Single} uses a Gaussian and detects a pole
with real part greater than $1/2+51/(2J+100)$ under its analytic
and sign hypotheses. The \pp{Round/Statement}{smoothed inequality}
there counts only the central half of the logarithmic band.
The difference between the two boundaries at the original allowance is
\[
 \frac{51}{2J+100}-\frac{50}{2J+98}
       =\frac{2J-2}{(2J+100)(2J+98)}>0.
\]
For a fixed $J$ I need the range down to $Z_0$. I put the core
near $1/b$ and the dilations near $b$. I round a convolution of
intervals on a rational partition, retaining this part of the band.
The argument applies to composite $q$ as well. The proof of
\Th{main} is in \sref{lower}.

In \eqref{row:old8} I obtain the rate in \eqref{totals}
from a stronger prime interval estimate at prime bases $q\ge10^6$.
Here I use only the hypothesis of Corollary~\ref{allJ}. In
\sref{short} I give a common estimate for a short interval and
an arbitrary fundamental band. The number of components of its core
does not occur in the bound.

\section{Representation by the second form of discriminant \texorpdfstring{$-23$}{-23}}\label{ellipseturn}

I first describe the Frobenius classes of the cubic. For $n>0$
write $r_i(n)$ for the number of representations of $n$ by $Q_i$,
where
\[
 Q_0(a,b)=a^2+ab+6b^2,\qquad Q_1(a,b)=2a^2+ab+3b^2.
\]
I count both signs. For $p>23$ I have
\begin{equation}\label{rp}
 \begin{array}{c|ccc}
     g_p & 1 & (12)& (123)\\ \hline
     (r_0(p),r_1(p)) & (4,0)&(0,0)&(0,2).
 \end{array}
\end{equation}
Here and below the permutation in the table denotes its conjugacy
class. The representation criterion for this cubic is classical.
See Serre \cite[\S5.3]{SerreJordan} and the calculation of the two theta
series in \cite[pp.~42--43]{Zagier}.

For completeness, let $F=\Q(\sqrt{-23})$. There are three ideal
classes. The principal form is $Q_0$ and the other two reduced forms
are $Q_1$ and $Q_1(a,-b)$. Their last two representation numbers
agree by changing the sign of $b$. For one fixed form the
representations of $p$ up to simultaneous change of sign correspond
to the ideals of norm $p$ in the associated inverse class. Indeed
if $\mathfrak a$ is an ideal giving the form, divide $(\alpha)$ by
$\mathfrak a$ for each $\alpha\in\mathfrak a$ with
$N(\alpha)=pN\mathfrak a$. Conversely an ideal in the inverse class
of norm $p$ gives a generator of its product with $\mathfrak a$.
The units are $\pm1$. An inert prime has no such ideals. For a split
prime the two ideals are either both principal or in the two
different nonprincipal classes. Serre's criterion gives
\eqref{rp}.

Put
\[
 w(23)=0,\qquad w(p)=\nu(g_p^2)\lambda_p\quad(p\ne23),\qquad
 \lambda_p=(p-1)p^{-2}\log p .
\]
Consequently
\begin{equation}\label{paintmass}
 w(p)=\tfrac32 r_1(p)\lambda_p\qquad(p>23).
\end{equation}
By \eqref{turnsum} the sextic average has weight $w(p)/6$.
In particular one representation and its negative supply a single
term $\lambda_p/2$ in that average.

\subsection{The parity condition on the winding}

For the integral coordinates used in \cite{TurnProofs} put
$2\mathcal H(u,v)=2u^2+3uv+4v^2$. The substitution
\[
      (u,v)=(-2b,a+b),\qquad (a,b)=(v+u/2,-u/2)
\]
is a bijection from $\Z^2$ to the pairs with $u$ even, and
$\mathcal H(-2b,a+b)=Q_1(a,b)$. Thus the condition on the first
coordinate is necessary in the winding test. For example
$Q_1(-2,3)=\mathcal H(-6,1)=29$. On the other hand
$\mathcal H(3,4)=59=Q_0(5,2)$. The cubic splits completely at $59$.
Omitting the parity condition would count this prime in \eqref{bandturn}.

\section{The signed integral over a dilation interval}\label{testinterval}

Use the regular scales of \sref{estimate}, with $q$ any integer
greater than one. In particular $L,T,H$ are closed bands in
$[1/b,b]$, with $L$ fundamental and $T$ its core. Write
\[
      Q=\log q,\qquad C=\log T,\qquad A=|C|,\qquad D=\log H .
\]
Thus $Q-M^{-3}\le A\le Q$ and $D$ has between $c\log M$ and
$c^{-1}\log M$ listed intervals, each of length at least $c$.

Put $S(u)=\Theta(S_{e^u})$ in the notation of \sref{bandtest},
and $P=\log q+6b/M$. The point sought in the comparison satisfies
$u\in D$ and $S(u)<P$. For $l<r$, $[l,r]\subset D$, put $h=r-l$,
\begin{align}
 E(v)&=\sum_{X_0e^{v-r}\le p<X_0e^{v-l}}w(p)-h,\label{sharpbox}\\
 m&=\int_C E(v)\,dv,\qquad B=h(P-A).\label{signedtarget}
\end{align}
In particular $B>0$. I retain $Q-A$, although it is at most $M^{-3}$.

\begin{proposition}\OrbHeading\label{signedeq}\ignorespaces
For each scale and each $\delta>0$ the following conditions are
equivalent.
\begin{enumerate}
\item There is $u\in D$ with $S(u)<P$.
\item There is $[l,r]\subset D$ with $0<r-l<\delta$ and $m<B$.
\end{enumerate}
In (ii) there is such a point in $(l,r)$.
\end{proposition}
\begin{proof}
For a fixed prime $p$, the condition in \eqref{sharpbox} on $v$ is
$\log(p/X_0)+l<v\le\log(p/X_0)+r$. Translating and integrating gives
\begin{equation}\label{signedswap}
     m=\int_l^r (S(u)-A)\,du .
\end{equation}
The sum is finite on the indicated range. If $S\ge P$ throughout
$(l,r)$ the right hand side is at least $B$. Conversely $S$ is
upper semicontinuous as a finite sum of nonnegative multiples of
indicators of closed sets. A strict inequality therefore holds
on a relative neighborhood of the point in (i). Each interval of
$D$ has positive length, so even at an endpoint I can choose
$[l,r]$ as in (ii).
\end{proof}

Here the maximum length $\delta$ can depend on the scale. In the
arithmetic application I must choose a single $q$ before $J,c$.
For each fixed $J,c$ I then require the comparison on every
sufficiently large regular scale. The interval is chosen last.

\subsection{A fixed error}

For each fixed $\epsilon,h_0>0$, uniformly for $r-l\ge h_0$ in
\Prop{signedeq}, I have, for all sufficiently large $b$,
\begin{equation}\label{fixedmean}
          \left|\frac1h\int_l^r S(u)\,du-A\right|
                  \le\epsilon A .
\end{equation}
In fact, by partial summation from \cite[Theorem~1.1]{TZ}, uniformly
in $Z'\ge Z\ge 24$,
\begin{equation}\label{PNT3}
  \sum_{Z\le p<Z'}w(p)=\log(Z'/Z)+O_K(\exp(-a\sqrt{\log Z}))
\end{equation}
for some $a>0$. The factor $3$ in $w$ cancels the density $1/3$.
The term from $p^{-2}\log p$ is $O(1/Z)$ by Chebyshev's estimate,
and the two endpoints cost $O((\log Z)/Z)$. In the partial summation
of the error the integral is bounded by a constant times
$\int_Z^\infty \exp(-2a\sqrt{\log t})\,dt/t$, after choosing $a$
small enough. This gives \eqref{PNT3}. Apply it to \eqref{sharpbox}
with $Z\ge M^2b^{98}$ and integrate over $C$. The constant in
\eqref{fixedmean} requires no bound on the number of intervals of $T$.

For example, take $\eta>0$, fix $q$ and use $\epsilon=\eta/(2Q)$.
Since $S\ge0$ and $A\le Q$, the set in $(l,r)$ where $S<Q+\eta$
has measure at least $h\eta/(2(Q+\eta))$. This calculation leaves
open the estimate with $\eta=6b/M$.

\section{Positive quadratic integrals and the signed prime sum}\label{shiftedtest}

Let $E,m,B$ be as in \eqref{sharpbox} and \eqref{signedtarget}. Put
\begin{equation}\label{reciprocalcost}
 \mathcal R=\int_C e^{-v}\,dv,\qquad
 I_n=\int_C e^v\big(E(v)+ne^{-v}\big)_+^2\,dv,\quad n\ge0.
\end{equation}
These are finite integrals. On $C$ only finitely many primes can
occur in \eqref{sharpbox}, and $E$ takes finitely many values.
Also $\mathcal R>0$ since $A\ge\log 2-M^{-3}>0$.

\begin{theorem}\OrbHeading\label{shiftcomparison}\ignorespaces
For a fixed interval the following conditions are equivalent.
\begin{enumerate}
\item $m<B$.
\item $\mathcal R I_n\le (B+n\mathcal R)^2$ for some integer $n\ge0$.
\item The inequality in (ii) holds for every sufficiently large integer $n$.
\end{enumerate}
Moreover, if $n\ge bh$, then
\begin{equation}\label{tworead}
      I_{n+1}-I_n=(2n+1)\mathcal R+2m .
\end{equation}
Consequently the condition in \Prop{signedeq} is equivalent to the
existence of $[l,r]\subset D$ with
\begin{equation}\label{twotest}
  0<h<1/b,\qquad I_2-I_1<3\mathcal R+2B .
\end{equation}
\end{theorem}

\begin{proof}
Cauchy's inequality gives
\[
 m+n\mathcal R
 \le\int_C (E(v)+ne^{-v})_+\,dv
 \le(\mathcal R I_n)^{1/2}.
\]
If (ii) holds and $m\ge B$, both inequalities are equalities.
Thus $E(v)=(B/\mathcal R)e^{-v}$ almost everywhere on $C$.
This is impossible since $B>0$, the right hand side takes each
value at most once and $E$ takes only finitely many values.
This proves (i), including the case of equality in (ii).

Put $U=\int_C e^v E(v)^2\,dv$. As $E\ge-h$ and $e^v\le b$ on $C$,
for every $n\ge bh$ we have
\begin{equation}\label{shiftpower}
 I_n=U+2nm+n^2\mathcal R,\qquad
 \mathcal R I_n-(B+n\mathcal R)^2
       =\mathcal R U-B^2-2n\mathcal R(B-m).
\end{equation}
For $m<B$ the right hand side is eventually negative, proving (iii).
Clearly (iii) gives (ii). Subtract the first identities in
\eqref{shiftpower} for $n+1$ and $n$ to obtain \eqref{tworead}.
Now take $\delta=1/b$ in \Prop{signedeq}.
\end{proof}

In \eqref{tworead} the same term $U$ occurs twice. In particular
the products of the weights of two distinct primes cancel before
I estimate either integral. Error bounds on the two integrals
separately would have to respect the size of $B$. The equivalence
makes no estimate of their difference.

\begin{example}
To see the limitation of any prescribed single shift in the
integral inequality, take $C=[0,\log 2]$ and the constant function
$E=1$. Then $\mathcal R=1/2$, $m=\log2$, $U=1$ and
\[
 \sqrt{\mathcal R I_n}-n\mathcal R
   =\sqrt{1/2+n\log2+n^2/4}-n/2>\log2.
\]
At $n=1$ this quantity exceeds $0.695$, although $m<0.695$.
Thus a strict signed inequality can hold while the corresponding
single quadratic inequality fails. The example concerns the
comparison for integrals of step functions.
\end{example}

\subsection{Location of the core}

Taking $n=0$ gives a sufficient test at every width,
\begin{equation}\label{actualcost}
          I_0\mathcal R\le h^2(Q-A+6b/M)^2 .
\end{equation}
The integral $\mathcal R$ is the sum of $x^{-1}-y^{-1}$ over the
intervals $[x,y]$ of $T$. For $T\subset[a,d]$ rearrangement gives
\begin{equation}\label{endcost}
       \frac{e^A-1}{d}\le\mathcal R\le\frac{1-e^{-A}}{a}.
\end{equation}
Indeed $e^{-v}$ decreases, so among sets of length $A$ between
$\log a$ and $\log d$ the integral is largest on the initial
interval and smallest on the final one. For the upper bound,
the part outside the initial interval has the same measure as
the missing part within it, and the integrand is no larger there.
The lower bound follows from the other endpoint.

If $L\subset[a,\infty)$ the buffer gives $\min T>a$, and hence
$\mathcal R<(1-1/q)/a$. Using only $B\ge6hb/M$, I obtain the
following sufficient bounds on $I_0$.
\[
\begin{array}{c|c|c}
  \text{lower bound on }L & \text{upper bound on }\mathcal R&
      \text{sufficient upper bound on } I_0\\ \hline
  1/b & b(1-1/q)& 36h^2 b/(M^2(1-1/q))\\
  1 & 1-1/q & 36h^2 b^2/(M^2(1-1/q))\\
  b/q & (q-1)/b & 36h^2 b^3/(M^2(q-1)).
\end{array}
\]
The last bound is $b^2/q$ times the first.
For example, if $q=2$ and $b=1024$ this factor is $524288$.
Here it is the reciprocal integral that can be small. The scale
itself satisfies $b\ge2$.

Both extremes occur. Fix $q,J,c$ with $\rho=c^2J<2$ and take
$b=q^k$, $k$ sufficiently large. Let $L=[a,qa]$ with
$a=1/b$ or $a=b/q$, and remove $2M^{-100}$ from each end to form
$T$. The loss of logarithmic length is at most $4bM^{-100}<M^{-3}$.
For $N=\lceil c\log M\rceil$ take $D$ to consist of $N$ consecutive
intervals of length $c$ ending at $\log b$. Indeed $Nc\le2\log b$
eventually, and $c<1$ gives $N\le c^{-1}\log M$ eventually.
The definition permits shared endpoints. For these cores
$\mathcal R\sim b(1-1/q)$ and $\mathcal R\sim(q-1)/b$, respectively.
The same $H$ works in both cases.

If I multiply $L,T,H$ by the same positive number $\alpha$, the
primes selected at $\alpha t$ are unchanged. For the corresponding
translated interval in $D$, $I_0$ is multiplied by $\alpha$ and
$\mathcal R$ by $\alpha^{-1}$. Their product is unchanged whenever
both sets of data are admissible. Thus the relative positions of
the two bands enter the estimate.

\subsection{An estimate with logarithmic measure}

One can also put
\[
        V=\int_C E(v)_+^2\,dv .
\]
I then have a bound which is independent of the position of the core.

\begin{proposition}\OrbHeading\label{flatbound}\ignorespaces
For $T\ne\varnothing$,
\begin{equation}\label{buffergap}
          A+\frac{1}{bM^{100}}\le Q .
\end{equation}
The inequality $QV\le B^2$ implies $m<B$. In particular, for $q=2$
the bound
\begin{equation}\label{flattwo}
            V\le 36h^2 b^2/M^2
\end{equation}
suffices on every core and gives a point in $(l,r)$ with $S(u)<P$.
\end{proposition}

\begin{proof}
Take $x=\min T$ and $d=M^{-100}$. Then $[x-d,x)$ is contained in
$L$ and misses $T$. Its logarithmic length is
$-\log(1-d/x)\ge d/x\ge d/b$. This proves \eqref{buffergap}.
For an empty core $A=0<Q$ as well. Cauchy's inequality gives
\[
 m\le \int_C E(v)_+\,dv\le\sqrt{AV}\le B\sqrt{A/Q}<B.
\]
For $q=2$ we have $Q=\log 2<1$ and $B\ge 6hb/M$, which proves the
last assertion by \Prop{signedeq}.
\end{proof}

There is a difference between \eqref{actualcost} and \eqref{flattwo}.
I have replaced the measure $e^v\,dv$ by $dv$. For instance,
on a core with $1/b\le e^v\le 2/b$ we have
$V/b\le I_0\le 2V/b$, whereas for $b/2\le e^v\le b$ we have
$bV/2\le I_0\le bV$. There is no gain by a change of units.
The use of $V$ permits estimates on successive intervals $[Z,2Z]$
with a different normalization on each interval.

\subsection{The first interval and the exponent of $b$}

Choose $l=\min D$, $r=l+c$. The interval $[l,r]$ lies in $D$,
and $|D|\ge c^2\log M$ gives
\begin{equation}\label{earliest}
  r\le (1-\rho)\log b+c,\qquad \rho=c^2J.
\end{equation}
Put $Y=\log X_0-r+C$ and
\[
 D_c(y)=e^{y/2}\left(\sum_{e^y\le p<e^{y+c}}w(p)-c\right).
\]
Since $X_0=M^2 b^{100}$, the change of variables gives
\[
   \int_Y D_c(y)_+^2\,dy=X_0 e^{-r} I_0.
\]
Thus either of the following bounds suffices, the second implying
the first by \eqref{earliest},
\begin{equation}\label{squareprice}
 \int_Y D_c(y)_+^2\,dy\le\frac{36c^2 b^{101}e^{-r}}{1-1/q},
 \qquad
 \int_Y D_c(y)_+^2\,dy\le\frac{36c^2 e^{-c} b^{100+\rho}}{1-1/q}.
\end{equation}
For each fixed $J,c$ any estimate $O(b^{100+o(1)})$ for the integral
suffices, since $\rho>0$.
The exponent $101$ in the first comes from multiplying the raw
bound by $X_0 e^{-r}$. The factor $b/M^2$ in the raw bound equals
$b^{-199999}$ at $J=100000$.

\section{An upper estimate in terms of a difference of prime sums}\label{tworows}

For the same quadratic field $F$ and either nonprincipal ideal
class character $\psi$, put $D_3(s)=L_F(s,\psi)$. The two characters
give the same series, by conjugation. The coefficients of $\zeta_F$
and $D_3$ at $n$ are, respectively,
\[
 a_0(n)=\tfrac12(r_0(n)+2r_1(n)),\qquad
 a_1(n)=\tfrac12(r_0(n)-r_1(n)).
\]
This follows from the ideal count above, since the two nontrivial
cube roots of unity add to $-1$. For $\Re s>1$ define $d(n)$ by
\begin{equation}\label{orderrow}
 -\frac{\zeta_F'}{\zeta_F}(s)+\frac{D_3'}{D_3}(s)
     =\sum_{n\ge2}\frac{d(n)}{n^s}.
\end{equation}
The discriminant $-23$ factorization
$\zeta_K=\zeta_F D_3^2$ also gives this difference as
$-\tfrac32\zeta_F'/\zeta_F+\tfrac12\zeta_K'/\zeta_K$.
See \cite[\S5.3]{SerreJordan} and \cite[\S3.3]{Signed}.

\begin{lemma}\OrbHeading\label{positivecoeff}\ignorespaces
The coefficient $d(n)$ vanishes off the prime powers. For $j\ge1$,
\[
 d(p^j)=
 \begin{cases}
  3\log p&\text{if $p\ne23$, $g_p$ is a turn and $3\nmid j$,}\\
  0&\text{otherwise.}
 \end{cases}
\]
\end{lemma}
\begin{proof}
At an inert prime the prime ideal is $(p)$ and the two logarithmic
derivatives cancel. At $23$ the ramified ideal has square $(23)$,
so its class is trivial in a group of order three. It cancels as
well. In the principal split case both ideals have character $1$.
Otherwise their characters are $\omega,\bar\omega$, where
$\omega$ is a primitive cube root of unity. The difference at
$p^j$ is $(2-\omega^j-\bar\omega^j)\log p$, as asserted.
\end{proof}

For $I=(l,r]$ put
\[
 \phi(y)=|I\cap(C-y)|,\quad
 D_*(x)=\sum_{n\le x}d(n)-x,\quad Z_-=X_0 e^{-r}/b .
\]
I obtain a one-sided estimate before taking absolute values.
\begin{proposition}\OrbHeading\label{bandoverlap}\ignorespaces
For every such interval,
\begin{align}
 m&\le -\int_\R \frac{D_*(X_0e^y)}{X_0e^y}
              \big(\phi'(y)-\phi(y)\big)\,dy,\label{overlapeq}\\
 \int_\R |\phi'(y)-\phi(y)|\,dy&\le(2+h)A .\label{variation}
\end{align}
The difference between the right and left sides of \eqref{overlapeq}
is $O(h Z_-^{-1/2})$.
\end{proposition}
\begin{proof}
I have $\phi(y)=\int_{y+l}^{y+r}1_C(v)\,dv$. This function is
absolutely continuous, $0\le\phi\le h$, $\int\phi=hA$ and
\[
      \phi'(y)=1_C(y+r)-1_C(y+l)
\]
almost everywhere. Integration of the absolute value of the last
difference gives $|(C-r)\mathbin{\triangle}(C-l)|\le2A$. This proves
\eqref{variation} with no factor for the number of intervals of $C$.

By \eqref{signedswap},
\[
 m=\sum_p w(p)\phi(\log(p/X_0))-hA
    \le\sum_{n\ge2}\frac{d(n)}n\phi(\log(n/X_0))-hA.
\]
I used \Lem{positivecoeff} and dropped the negative correction
$-d(p)/p^2$ in the prime weight. The right side is the integral
of $\phi(\log(t/X_0))/t$ against $dD_*(t)$. Partial summation gives
\eqref{overlapeq}, since the test function has compact support
in $t>0$.

On this support $t\ge Z_-$. Chebyshev's bound gives
$\sum_{p\ge z}(\log p)/p^k\ll_k z^{1-k}$ for fixed $k>1$.
Thus the correction at primes costs $O(h/Z_-)$ and the squares
cost $O(h/\sqrt{Z_-})$. There are no cubes. For $p\le Z_-^{1/4}$
the sum of $p^{-j}$ over $j\ge4$ with $p^j\ge Z_-$ is at most
$2/Z_-$. For the remaining primes it is at most $2/p^4$.
These two estimates give $O(hZ_-^{-3/4})$ for all higher powers.
\end{proof}

\subsection{The term from prime squares}

For $z\to\infty$, uniformly for $h\ge0$, I have
\begin{equation}\label{squarelimit}
 \sqrt z\left(
   \sum_{z\le n<ze^h}d(n)(n^{-1}-n^{-2})
            -\sum_{z\le p<ze^h}w(p)\right)
       =1-e^{-h/2}+o(1).
\end{equation}
Indeed the primes cancel, and the preceding estimate for powers
of degree at least four applies without a factor $h$ to the entire
tail. By the same Chebotarev theorem as in \eqref{PNT3},
\[
 3\sum_{\substack{p\ge y\\g_p\ {\rm a\ turn}}}
      (\log p)(p^{-2}-p^{-4})
 =y^{-1}-\tfrac13 y^{-3}
    +O_K\big(y^{-1}\exp(-a\sqrt{\log y})\big).
\]
This follows by partial summation, decreasing $a$ if necessary.
Subtract at $y=\sqrt z$ and $y=\sqrt z\,e^{h/2}$ and multiply by
$\sqrt z$. The error is uniform because the second argument is at
least the first. The error in \eqref{squarelimit} is absolute.
This does not give a relative estimate for arbitrarily small $h$.

\subsection{A sufficient exponent for the first interval}

Suppose, for fixed $\beta<1$ and $B_0\ge0$, that
\begin{equation}\label{suppliedpower}
       |D_*(x)|\ll x^\beta(\log x)^{B_0}\qquad(x\ge 2).
\end{equation}
Take $h=c$ and the first interval in \eqref{earliest}. On the
support of $\phi$,
\[
  e^{-c}b^{2J+98+\rho}\le Z_-\le X_0 e^y\le b^{2J+102}.
\]
Thus \eqref{overlapeq} and \eqref{variation} give
\begin{equation}\label{conditionalpower}
 \frac{m}{cb/M}
 \le C_{q,J,c} b^{J-1-(2J+98+\rho)(1-\beta)}(\log b)^{B_0}
\end{equation}
where the constant also depends on \eqref{suppliedpower}. For these fixed parameters it suffices to have
\[
      \beta<1-\frac{J-1}{2J+98+\rho}.
\]
In particular at $\beta=\tfrac12+50/(2J+98)$ the exponent of $b$
in \eqref{conditionalpower} equals $-\rho(1-\beta)<0$.
The gain comes from the position of the first interval and absorbs
every fixed power of the logarithm.

I have used \eqref{suppliedpower} as a hypothesis. As $J$ increases
with $0<\rho<2$, the sufficient exponent tends to $1/2$.
An estimate with a single fixed $\beta>1/2$ would therefore leave
out arbitrarily large $J$. The fixed-field estimate in
\eqref{PNT3} gives \eqref{fixedmean}. It does not give the
shrinking error required in \eqref{signedtarget}.

\section{The choice of the dilation interval}\label{mesh}

In \Prop{signedeq} I can choose the interval after seeing $H$.
I first give a version of the criterion in which $H$ does not occur.
Then I require the first interval of length $c$ to give the desired
average. At a single scale this prescribes more. Theorem~\ref{main}
compares the conditions when all fixed widths are tested.

For fixed $q>1$ write $\mathcal A(q)$ for the assertion that,
for every fixed $J\ge100000$ and $c>0$, on all sufficiently large
regular scales there is a point $u\in D$ with $S(u)<P$.
For $b,M,L,T$ as in \sref{testinterval}, put
\[
   \mathcal B=\{u\in[-\log b,\log b]\mid S(u)\ge P\}.
\]
This is a finite union of closed intervals, possibly including
singletons. For $a>0$ let $K_a$ be the largest number of closed
intervals of length $a$ in $\mathcal B$ with disjoint interiors.
If the connected components of $\mathcal B$ have lengths $t_j$,
\begin{equation}\label{runs}
        K_a=\sum_j\lfloor t_j/a\rfloor.
\end{equation}
Intervals may have a common endpoint. I use the partition of a band
when counting its intervals.

\begin{theorem}\OrbHeading\label{packing}\ignorespaces
For fixed $q>1$ the following assertions are equivalent.
\begin{enumerate}
\item $\mathcal A(q)$ holds.
\item For each fixed $J\ge100000$ and $a>0$ we have $K_a=o(\log M)$.
\item For each fixed $J\ge100000$ and $a>0$,
\[
      |\{u\mid [u,u+a]\subset\mathcal B\}|=o(\log M).
\]
\item For each fixed $J\ge100000$ and $d=2^{-k}$, $k=1,2,\ldots$,
the number of integers $j$ with $[jd,(j+1)d]\subset\mathcal B$
is $o(\log M)$.
\item For every fixed $J\ge100000$ and $c>0$, all but $o(\log M)$
of the intervals listed in $\log H$ contain an interior point
$u$ with $S(u)<P$.
\end{enumerate}
All the estimates are uniform over the remaining admissible data
as $b\to\infty$. In (ii)--(iv) only $b,M,L,T$ are prescribed.
\end{theorem}

\begin{proof}
Suppose (ii) fails. There are fixed $J,a,\eta$ with $a,\eta>0$
and arbitrarily large admissible data with $K_a\ge\eta\log M$.
Use all the intervals in \eqref{runs}, taking consecutive intervals
of length $a$ in each component. Put $c'=\min(\eta,a/2)$.
Their number satisfies
\[
       c'\log M\le K_a\le 2\log b/a\le (c')^{-1}\log M .
\]
Exponentiating the intervals gives an admissible $H$ at $c'$.
Every point is exceptional, contradicting (i). This argument
also works if the packed intervals have length at least $a$.

Condition (ii) bounds the number of wholly exceptional intervals
listed in $\log H$ by $K_c$. Upper semicontinuity gives an interior
point of strict inequality as soon as there is one anywhere on
an interval of positive length. This gives (v), and (v) gives (i)
by the lower bound $c\log M$ on the number of intervals.

Write $U_a=\{u\mid [u,u+a]\subset\mathcal B\}$. Then for $0<d<a$,
\[
     |U_a|=\sum_j(t_j-a)_+\le aK_a,\qquad
     (a-d)K_a\le |U_d|.
\]
For the second inequality use the first $a-d$ units of each packed
interval as starting positions. This proves the equivalence with
(iii). The number $N_d$ in (iv) satisfies $K_{2d}\le N_d\le K_d$,
since every interval of length $2d$ contains a whole cell of the
given grid. For any fixed $a$ take $2d\le a$ and use $K_a\le K_{2d}$.
\end{proof}

Thus it is enough, on all but $o(\log M)$ complete cells of each
fixed mesh, to find some subinterval satisfying \eqref{signedtarget}
with $m<B$. There is no prescribed minimum length for this
subinterval. The total length of the wholly exceptional intervals
in (v) is also $o(\log M)$, since an interval of length $t\ge c$
has $t\le2c\lfloor t/c\rfloor$. The theorem does not require
$|\mathcal B|=o(\log M)$. For example, as a statement about closed
sets, divide $[-\log b,\log b]$ into intervals of length at most
$1/\log b$ and keep the middle half of each. The retained length
is $\log b$ and $K_a=0$ eventually for every fixed $a>0$.
This example is not an assertion about the locations of the primes.

\subsection{Dyadic estimates with the correct weight}

Put
\[
  E_c(t)=\sum_{e^t\le p<e^{t+c}} w(p)-c .
\]
On the first interval of length $c$, the integral $V$ in
\Prop{flatbound} is $\int_Y E_c(t)_+^2\,dt$. For $j=1$ or $2$
consider the estimate, for all sufficiently large $Z$,
\begin{equation}\label{blockcondition}
   \int_Z^{2Z} E_c(\log x)_+^j\,\frac{dx}{x}
        \ll Z^{-j(1-\beta)}(\log Z)^k,\quad \beta<1,\quad k\ge0 .
\end{equation}
For fixed $J,c$ with $\rho=c^2J<2$ put
\[
   \lambda=2J+98+\rho,\qquad
   \beta_{J,c}=1-\frac{J-1}{\lambda}.
\]
Either estimate with $\beta<\beta_{J,c}$ suffices for $m<B$ on
the first interval. Indeed $e^t\ge Z_-\ge e^{-c}b^\lambda$ on $Y$.
Sum \eqref{blockcondition} over the successive blocks starting at
$Z_-$, using
\[
       \sum_{n\ge0}2^{-nj(1-\beta)}(1+n)^k<\infty.
\]
The resulting upper bound on the integral over $Y$, divided by
$(b/M)^j$, is
\[
      O_{J,c}\big(b^{j(J-1)-j\lambda(1-\beta)}(\log b)^k\big)=o(1)
\]
with the constants in \eqref{blockcondition} understood. For $j=1$
use $m\le\int_Y E_c(t)_+\,dt$. For $j=2$ apply \Prop{flatbound}.
On a single block the square of $D_c(t)$ differs from the square
of $E_c(t)$ by a factor in $[Z,2Z]$. It is important to divide by
$Z$ on each block before summing.

For clarity the full square, which dominates the positive square,
has the following expression. Put
$J_p=[\log Z,\log(2Z)]\cap(\log p-c,\log p]$. Then
\[
  \int_Z^{2Z} E_c(\log x)^2\,\frac{dx}{x}
   =\sum_{p,t} w(p)w(t)|J_p\cap J_t|
       -2c\sum_p w(p)|J_p|+c^2\log 2.
\]
All sums are finite. The terms with $p=t$ contribute
$O_c((\log Z)/Z)$ by Chebyshev's estimate. The estimate of the
other terms together with the last two terms is a separate problem.

\subsection{A necessary condition for the first interval}

Write
\[
   \mathcal P(s)=-\frac{\zeta_F'}{\zeta_F}(s)
                   +\frac{D_3'}{D_3}(s)
            =-\frac32\frac{\zeta_F'}{\zeta_F}(s)
                 +\frac12\frac{\zeta_K'}{\zeta_K}(s).
\]
Orders in this expression are subtracted at the same point.
In particular a common zero of $\zeta_F$ and $D_3$ of equal order
does not give a pole of $\mathcal P$.

\begin{theorem}\OrbHeading\label{forcedwindow}\ignorespaces
Fix $q>1$, $J\ge100000$ and $c>0$ with $\rho=c^2J<2$.
Take $b=q^n$, $M=b^J$ and
\[
 L=[1/b,q/b],\qquad
 T=[1/b+2M^{-100},q/b-2M^{-100}].
\]
Let $D$ consist of $N=\lceil c\log M\rceil$ consecutive intervals
of length $c$, placed anywhere in $[-\log b,\log b]$.
If, for all sufficiently large $n$ and for every such placement,
the first interval satisfies
\begin{equation}\label{firstupper}
               m\le C_{q,J,c}\,b/M ,
\end{equation}
then $\mathcal P$ has no pole in $\beta_{J,c}<\Re s<1$.

Independently of $q,J$, for every fixed $c>0$, either bound
in \eqref{blockcondition} with $1/2\le\beta<1$ excludes poles in
$\beta<\Re s<1$. This assertion has no restriction on $c^2J$.
\end{theorem}

\begin{proof}
\pfstep{Coverage by the first intervals}
Put $R=\log b$. These data are admissible for large $n$ by the
calculation following \eqref{endcost}. The right endpoint $r$ of
the first interval ranges over
\[
    -R+c\le r\le R-(N-1)c .
\]
The untrimmed integral is $G(t)=\int_0^Q E_c(t+v)\,dv$ with
$t=\log X_0-r-R$. Thus the available values of $t$ fill
\[
  [(2J+98)R+(N-1)c,\ (2J+100)R-c].
\]
The left endpoint is at most $\lambda R$. For a large prescribed $t$
take $n=\lfloor t/(\lambda Q)\rfloor$. Then
$\lambda R\le t<\lambda R+\lambda Q$. Since
$2J+100-\lambda=2-\rho>0$, this $t$ lies in the required interval
for all sufficiently large $t$.

Put $\delta=b/M^{100}$. The translated core runs from
$\log(1+2\delta)$ to $\log(q-2\delta)$. For $4\delta\le q-1$
the total length removed from $[0,Q]$ is at most
\[
 \log(1+2\delta)+\log\left(1+\frac{2\delta}{q-2\delta}\right)
 \le4\delta .
\]
On every translate Chebyshev's bound
$\sum_{p\le x}\log p\le x\log4$ and $0\le w(p)\le6\log(p)/p$
give $|E_c|\le c+6e^c\log4$. Hence the
\recordlink{orb-lean31/Landau31/OrbTrim31.lean}{cost of trimming}
is at most $4(c+6e^c\log4)\delta$, uniformly in the placement.
Consequently \eqref{firstupper}
gives
\begin{equation}\label{Gpos}
      G(t)_+\ll_{q,J,c}\exp((\beta_{J,c}-1)t).
\end{equation}
Here $R>t/\lambda-Q$. A bound on a subsequence of the integers $n$
would require a further coverage argument.

\pfstep{The two logarithmic intervals}
For $a>0$ put $H_a(z)=(e^{az}-1)/z$, with $H_a(0)=a$.
Write $\widehat f(z)=\int_0^\infty f(t)e^{-zt}\,dt$.
For $\Re z>0$, summing over $\log p-c<t\le\log p$ gives
\begin{equation}\label{Mellinsharp}
  \widehat E_c(z)=H_c(z)\{\mathcal P(1+z)-R_0(1+z)\}
                         -c/z+F_0(z),
\end{equation}
where $F_0$ is entire and
\[
 R_0(s)=\sum_p\frac{d(p)}{p^{s+1}}
           +\sum_p\sum_{j\ge2}\frac{d(p^j)}{p^{js}} .
\]
Here I put $w(23)=0$. Only finitely many prime intervals meet
$t<0$. Their truncation gives $F_0$. Both series for $R_0$
converge absolutely in $\Re s>1/2$. The residue of $\mathcal P$
at $1$ is $1$, so the singularity at $z=0$ is removable.
A second integration gives
\[
               \widehat G(z)=H_Q(z)\widehat E_c(z)+F_1(z)
\]
with $F_1$ entire from the initial segment $0\le t\le Q$.
Neither multiplier vanishes for $\Re z<0$, and both are positive
on the real axis.

\pfstep{Sign at a real pole}
For the Legendre symbol $\chi(n)=\left(\frac n{23}\right)$ the partial sums through a period are
\[
  1,2,3,4,3,4,3,4,5,4,3,4,5,4,3,4,3,4,3,2,1,0,0 .
\]
Hence $L(\sigma,\chi)>0$ for $\sigma>0$ by summation by parts.
Also $\zeta(\sigma)<0$ for $0<\sigma<1$ by the alternating series.
Therefore $\zeta_F(\sigma)=\zeta(\sigma)L(\sigma,\chi)$ has no
zero there. At a real pole in this interval $\mathcal P$ would
have residue $\frac12\operatorname{ord}_\sigma\zeta_K>0$.

\pfstep{The one-sided estimate}
Apply Landau's argument \cite{Landau} to $f=G$ in \eqref{Gpos}
with $\beta=\beta_{J,c}$, or to $f=E_c$ in \eqref{blockcondition}.
In either case $\widehat{f_+}(z)$ is holomorphic for
$\Re z>\beta-1$. For the dyadic estimate this follows by summing
over $Z=2^n$, using Cauchy's inequality on each block if $j=2$.

Now $\widehat{f_-}=\widehat{f_+}-\widehat f$ continues meromorphically
to the same half-plane, where $f_-=\max(-f,0)$. Its abscissa of
convergence $\alpha$ is at most zero, as $f$ is bounded. Suppose
$\alpha>\beta-1$. There must be a singularity at $\alpha$.
Indeed, regularity there would give a Taylor expansion about a
real $\sigma>\alpha$ close enough to $\alpha$ to reach $\sigma-u<\alpha$
with $u>0$. Its terms at that point are
\[
      \frac{u^j}{j!}\int_0^\infty t^j f_-(t)e^{-\sigma t}\,dt.
\]
Summing by monotone convergence would give convergence to the left
of $\alpha$. At $0$ the continuation is regular. At a real pole
$\alpha<0$ its residue would be negative by the preceding calculation.
This contradicts nonnegativity of the integral at real points
approaching $\alpha$ from the right. It follows that both parts
are integrable against $e^{-zt}$ for $\Re z>\beta-1$.
The assertion now follows from \eqref{Mellinsharp} and the two
multipliers.
\end{proof}

\begin{theorem}\OrbHeading\label{twoboxes}\ignorespaces
With the parameters and the bands of \Th{forcedwindow}, the
following three assertions are equivalent.
\begin{enumerate}
\item Estimate \eqref{firstupper} holds on all the indicated placements.
\item On those placements $|m|\ll_{q,J,c} b/M$.
\item The function $\mathcal P$ has no pole in $\beta_{J,c}<\Re s<1$.
\end{enumerate}
\end{theorem}

\begin{proof}
I have proved (i) implies (iii), and (ii) gives (i). For the
remaining implication write
\[
 a_\omega=\tfrac12\operatorname{ord}_\omega\zeta_K
                    -\tfrac32\operatorname{ord}_\omega\zeta_F
\]
for each distinct nontrivial zero of either zeta function. I use
order zero for a factor which is regular and nonzero there.

Apply the explicit formula of Lagarias and Odlyzko
\cite[Theorem~7.1, (7.4)--(7.5)]{LO} to the trivial extensions
$F/F$ and $K/K$ at the same height $T_0=e^t$. For
$e^t\le x\le e^{t+c+Q}$ it gives
\begin{equation}\label{jointexplicit}
 D_*(x)=
   \sum_{|\Im\omega|<T_0}a_\omega\frac{x^\omega}{\omega}
                   +O_{K,c,q}((1+t)^2).
\end{equation}
Indeed the main terms cancel against $x$ in $D_*$. The sums over
$|\omega|<1/2$ without the factor $x^\omega$ are constants for these
fixed fields, and $x/T_0$ is bounded. The log derivative of the
Dedekind zeta function counts powers of prime ideals, so the
combination here includes all prime powers in \Lem{positivecoeff}.

Put $\phi=1_{[0,c]}*1_{[0,Q]}$ on the real line. By the two
interval integrations,
\[
    G(t)=\int_0^\infty
       \frac{\phi(\log x-t)}x\,dD_*(x)+O_{c,q}(e^{-t/2}).
\]
The error comes from the squares, higher powers and the $p^{-2}$
term as in \Prop{bandoverlap}. The test function is continuous, has
compact support and has total variation $O_{c,q}(e^{-t})$.
Thus the error of \eqref{jointexplicit} costs $O_{K,c,q}((1+t)^2e^{-t})$
by partial summation.

Integrating the finite sum gives the following formula for every
fixed $c,Q>0$ and all sufficiently large real $t$. This calculation
does not require (iii) or any placement of the bands.
\begin{equation}\label{twotransforms}
  G(t)=\sum_{\omega}a_\omega e^{(\omega-1)t}
         H_c(\omega-1)H_Q(\omega-1)+O_{K,c,q}(e^{-t/2}).
\end{equation}
To extend the sum to all ordinates I used
$|H_c(\omega-1)H_Q(\omega-1)|\ll_{c,q}(1+|\Im\omega|)^{-2}$.
The number of zeros, counted with multiplicities, in a unit interval
of height $V$ is $O_K(\log(2+|V|))$ by \cite[Lemma~5.4]{LO}.
The omitted tail is $O_{K,c,q}((1+t)e^{-t})$.

By (iii), $a_\omega\ne0$ implies $\Re\omega\le\beta_{J,c}$.
Absolute convergence and the inequality $t\ge\lambda R-c$ now give
\[
              |G(t)|\ll_{K,c,q} e^{(\beta_{J,c}-1)t}
                         \ll_{K,c,q} b/M .
\]
Restoring the trimmed endpoints costs $O_c(bM^{-100})$.
This proves (ii).
\end{proof}

The constant in (ii) is unspecified. At the boundary the comparison
$m<B$ requires the particular allowance $c(Q-A+6b/M)$.
Theorem~\ref{twoboxes} concerns the prescribed first interval
with a contiguous core. In \Th{packing} one chooses an interval
within the given band. A single successful interval of my choice does not give the
hypothesis of \Th{forcedwindow}. I use different cores to prove
the converse in \sref{lower}.

\begin{corollary}\OrbHeading\label{littleborder}\ignorespaces
In \Th{twoboxes} replace (i) by $m_+=o(b/M)$ and (ii) by
$|m|=o(b/M)$, uniformly over the placements. Replace (iii) by
absence of poles for $\beta_{J,c}\le\Re s<1$. The three resulting
assertions are equivalent.
\end{corollary}
\begin{proof}
Write $\beta=\beta_{J,c}$. The big $O$ result applies. Multiply
\eqref{twotransforms} by $e^{(1-\beta)t}$. The terms with
$\Re\omega<\beta$ give $o(1)$ by dominated convergence and
$\beta>1/2$ absorbs the remainder. In the absence of boundary
poles this proves $|m|=o(b/M)$ by $t\ge\lambda R-c$.
Conversely the coverage argument in \Th{forcedwindow} shows that
$m_+=o(b/M)$ implies $e^{(1-\beta)t}G(t)_+=o(1)$ on the whole ray.

The remaining sum is a real absolutely convergent trigonometric series
\[
  U(t)=\sum_{\Re\omega=\beta}a_\omega
     H_c(\omega-1)H_Q(\omega-1)e^{it\Im\omega}.
\]
Its positive part tends to zero. Its mean on $[0,X]$ tends as
$X\to\infty$ to the constant coefficient, which is nonnegative
by the real-pole calculation. Thus the means of $U_+$, $U_-$ and
$|U|$ all tend to zero. Multiplying by $e^{-it\Im\omega}$ and
averaging now gives zero for each coefficient. The two factors
$H_c,H_Q$ do not vanish there, as required.
\end{proof}

\pfstep{A direct estimate for all boundary frequencies}
I give a second proof of the necessity in Corollary~\ref{littleborder}.
It requires only the positive part of the integral. Write
$\alpha=\beta-1$ and let $\sigma>0$. The preceding big $O$
argument gives absolute convergence to the right of $\alpha$.
Since $|G|=2G_+-G$, for every $\tau\in\R$,
\[
 \sigma|\widehat G(\alpha+\sigma+i\tau)|
 \le 2\sigma\widehat{G_+}(\alpha+\sigma)
           -\sigma\widehat G(\alpha+\sigma).
\]
The first term tends to zero by $e^{-\alpha t}G_+(t)=o(1)$,
splitting at a fixed large $t$. The limit of the subtracted
term is nonnegative by the sign at a real pole. Thus the
left side tends to zero uniformly in $\tau$. Any pole on this
line would have a nonzero residue, since the two interval
multipliers do not vanish. This proves necessity. The argument
with $U$ also identifies the oscillations when a boundary
coefficient survives.

\begin{corollary}\OrbHeading\label{fixedJ}\ignorespaces
Fix $q>1$ and $J\ge100000$. Put
$\beta_J=1-(J-1)/(2J+98)$. The following are equivalent.
\begin{enumerate}
\item For every fixed $c>0$ with $c^2J<2$, estimate
\eqref{firstupper} holds on the bands of \Th{forcedwindow}.
\item $\mathcal P$ has no pole in $\beta_J<\Re s<1$.
\item For every fixed $c>0$ with $c^2J<2$, the first interval
$[\min D,\min D+c]$ gives $m<B$ on all sufficiently large
regular scales, allowing every admissible core.
\end{enumerate}
\end{corollary}
\begin{proof}
For (i) implies (ii), use $\beta_{J,c}\downarrow\beta_J$ as
$c\downarrow0$. This applies \Th{forcedwindow} separately at
each fixed $c$. Assuming (ii), take $T_0=x$ in
\eqref{jointexplicit}. Summing $1/|\omega|$ by the same unit-height
count gives $D_*(x)=O_K(x^{\beta_J}\log^2 x)$.
Now $\beta_J<\beta_{J,c}$, so \eqref{conditionalpower} gives (iii).
Finally $Q-A\le M^{-3}$ proves (i) from (iii).
\end{proof}

This corollary explains the use of the first interval in the
sufficient estimate. Requiring that choice uniformly imposes a
condition on the combined logarithmic derivative. I use no
assumption on individual zeros in the packing equivalence.

\section{The lower end of the prime range}\label{lower}

I prove \Th{main}. I first give a construction of the fundamental
band. It will allow the whole support of a continuous weight to
approach $1/b$. Throughout this section $q,J$ are fixed, and
$R=\log b$, $Q=\log q$. The letters $Z_0,Z_1$ have the values in
\eqref{ends}.

\begin{lemma}\OrbHeading\label{rational}\ignorespaces
Let $f$ be nonnegative, supported in $[0,R-Q]$, with Lipschitz
constant at most $C_0$, and suppose
\[
             \sum_{k\in\Z}f(x+kQ)=1\qquad(x\in\R).
\]
For all sufficiently large $b$ there is an admissible fundamental
band $L\subset[1/b,1]$ of at most $M^3$ intervals and a core $T$
such that, simultaneously for $-R\le u\le R$,
\begin{equation}\label{round}
 \left|S(u)-\sum_{p}w(p)f(\log p-\log X_0+R+u)\right|
       \ll_{q,C_0}\frac{\log M}{\sqrt {Z(u)}},\qquad
 Z(u)=X_0 e^{-u}/b\ge Z_0.
\end{equation}
The weight $f$ can depend on $b$.
\end{lemma}

\begin{proof}
Only primes in $[Z_0,Z_1]$ can occur. They all exceed $q$.
Put $D_0=4bZ_1$, $N=(q-1)D_0$ and take the partition of $[1,q]$
given by
\[
 y_0=1,\qquad y_j=1+\frac j{D_0}+\frac1{D_0^2}\quad(0<j<N),
 \qquad y_N=q .
\]
The displacement $D_0^{-2}$ will be used when I trim the intervals.

Independently for each $j=0,\ldots,N-1$ take the interval
\[
       \frac{q^k}{b}[y_j,y_{j+1}]
       \quad\text{with probability}\quad f(\log y_j+kQ),
       \qquad 0\le k<\lfloor R/Q\rfloor.
\]
The displayed probabilities sum to one by the support condition.
Every choice gives a fundamental band in $[1/b,1]$. Indeed the
original cells cover one period, the new interiors are disjoint,
and the sum of the logarithms of the endpoint ratios is $Q$.
Moreover $N=4(q-1)M^2b^{103}\le M^3$ eventually.

\pfstep{One choice for all dilations}
Count the chosen intervals as closed on the left and open on the
right for now. Write $S^*(u)$ for the resulting sum. For fixed $u$
a prime in the available range of lifts has
\[
              pe^u b/X_0=q^k y,\qquad 1\le y<q
\]
with $k$ in the displayed range. Two distinct primes $p,p'$ cannot
use the same cell $[y_j,y_{j+1})$ even in different lifts. Otherwise,
writing the second lift as $q^{k'}y'$, we would have
\[
       |p'q^k-pq^{k'}|\le bZ_1 |y-y'|\le 2bZ_1/D_0<1 .
\]
The two integers are distinct since $p,p'>q$. This also proves
the required independence of the contributions at each fixed $u$.

A prime in such a cell is counted with probability differing from
$f(\log p-\log X_0+R+u)$ by at most $2C_0/D_0$.
Outside the lifts both quantities are zero. Chebyshev's estimate
and partial summation give
\begin{equation}\label{sqrange}
 \sum_{Z_0\le p\le Z_1} w(p)\ll\log M,\qquad
 \sum_{Z(u)\le p\le Z_1} w(p)^2\ll\frac{\log M}{Z(u)}.
\end{equation}
The first bound controls the error in the expectation of $S^*(u)$.

For completeness, if $0\le Y\le d$ and $Y'$ is an independent
copy, Jensen's inequality and symmetry give
\[
 \mathbb E e^{t(Y-\mathbb EY)}
       \le\mathbb E e^{t(Y-Y')}=\mathbb E\cosh(t(Y-Y'))
       \le e^{t^2d^2/2}.
\]
Multiply this estimate for the occupied cells with $d=w(p)$.
Exponential Markov bounds in the two directions, optimized in $t$,
give for $z>0$,
\[
 \Pr\big(|S^*(u)-\mathbb ES^*(u)|\ge z\big)
     \le 2\exp\left(-\frac{z^2}{2\sum_{Z(u)\le p\le Z_1} w(p)^2}\right).
\]
Only primes at least $Z(u)$ can occur at $u$.
The case of a zero denominator is immediate.

Take all the points $u$ where a prime meets any endpoint of any
possible lift. Include the two ends of the dilation range and one
right limit at the start of each intervening open interval. There
are $O_q(1+NZ_1(1+R))$ tests. For a right limit at $u$, a contributing
prime still satisfies $p\ge Z(u)$, and the same independence
argument applies. Between successive endpoints both $S^*$ and its
expectation are constant and $Z(u)$ is decreasing. Thus by
\eqref{sqrange} and the union bound one choice works at all $u$
with $z=C\log M/\sqrt{Z(u)}$ for a sufficiently large constant $C$.
Independence between different values of $u$ is unnecessary.

\pfstep{The buffer}
Remove $2M^{-100}$ from both ends of every chosen closed interval.
The original widths are at least $1/(2bD_0)$, and the total loss
of logarithmic length is at most $4bNM^{-100}<M^{-3}$.
The remaining intervals give the required buffer.

At a given $u$ at most one prime can be affected. Otherwise two
distinct primes would be within $2M^{-100}$, in the physical
coordinate $pe^u/X_0$, of two lifted cuts. This gives
\[
         |p'q^k y_i-pq^{k'}y_j|\le 4bZ_1M^{-100}<D_0^{-2}.
\]
After multiplication by $D_0^2$ the difference is an integer, hence
zero. For two interior cuts reduce modulo $D_0$. The result would
be $p'q^k\equiv pq^{k'}\pmod{D_0}$, impossible since the two numbers
are distinct and lie between $1$ and $D_0/4$. For exactly one
interior cut one of the same numbers would be divisible by $D_0$.
For two outer cuts the ratio $p'/p$ would be an integral power
of $q$. These contradictions prove the assertion. The loss from a
single prime is $O((\log M)/Z(u))$, which proves \eqref{round}.
\end{proof}

\subsection{Repeated intervals}

Write $z_\omega=\omega-1$ for the distinct nontrivial zeros of the
two zeta functions, using the coefficients $a_\omega$ of
\Th{twoboxes}. I retain only the points for which $a_\omega\ne0$.
I can choose $0<\tau<1/\sqrt J$ so that
\[
        L_\tau(z)=\frac{H_\tau(z)}{\tau}
\]
has distinct absolute values at any two of the $z_\omega$ with
the same real part and distinct absolute imaginary parts.
In fact, for $z=x+iy$,
\[
  |L_\tau(z)|^2=1+x\tau+
             \left(\frac{7x^2}{12}-\frac{y^2}{12}\right)\tau^2
             +O_z(\tau^3).
\]
Thus the equality for each such pair holds only on a discrete
set of positive $\tau$. There are countably many pairs. Also
$0<|L_\tau(z_\omega)|\le1$, since $\Re z_\omega<0$.

Let $k\ge1$ and put
\[
  f_k=1_{[0,Q]}*\big(\tau^{-1}1_{[0,\tau]}\big)^{*k},\qquad
  F_k(t)=\sum_p w(p) f_k(\log p-t).
\]
The function $f_k$ is supported on $[0,Q+k\tau]$, has integral $Q$
and has Lipschitz constant at most $1/\tau$. Its translates by
multiples of $Q$ sum to one everywhere. This follows by integrating
the corresponding almost everywhere identity for $1_{[0,Q]}$.

I have, uniformly in $k$ for large $t$,
\begin{equation}\label{boxes}
    F_k(t)-Q=\sum_\omega a_\omega H_Q(z_\omega)
         L_\tau(z_\omega)^k e^{z_\omega t}
                +O_{q,\tau}(e^{-t/2}).
\end{equation}
For $k=1$ this is \eqref{twotransforms} divided by $\tau$, with
$c=\tau$. In passing from $k$ to $k+1$ I average on $t+[0,\tau]$.
The sum is absolutely convergent by the two factors $H_Q,L_\tau$.
The average of $e^{-t/2}$ over this interval is at most $e^{-t/2}$.
This proves \eqref{boxes} with the same error constant at every step.

\begin{proof}[Proof of Theorem~\ref{main}]
Assume (ii). The common-height explicit formula \eqref{jointexplicit},
with $T_0=x$, gives $D_*(x)\ll_K x^\beta\log^2 x$. Indeed every
term left after combining orders has $\Re\omega\le\beta$, and
the unit-height estimate gives $\sum_{|\Im\omega|<x}
|a_\omega|/|\omega|\ll_K \log^2 x$. Put $\rho=c^2J$.
On the first interval \Prop{bandoverlap} and \eqref{earliest} give
\[
 \frac1c\int_l^{l+c} S(v)\,dv
 \le A+O_{q,J,c}\left(b^{-(\lambda_0+\rho)(1-\beta)}\log^2 b\right)
 = A+o(\Delta(b))\quad\text{as an upper estimate}.
\]
Here $(\lambda_0+\rho)(1-\beta)=\theta+\rho(1-\beta)>\theta$.
Since $A\le Q$, (iii) follows. Clearly (iii) implies (iv), which
implies (i).

\pfstep{An interval of dominance}
Suppose now that $\mathcal P$ has a pole $\omega_0$ with
$\beta<\Re\omega_0<1$. Take
\[
         t=\log X_0-R-u,\qquad y=t/R,\qquad k=\lfloor\delta R\rfloor .
\]
As $u$ increases from $-R$ to $R$, $y$ decreases from
$\lambda_0+2$ to $\lambda_0$. For each retained zero consider the
real affine function
\[
     s_\omega(y)=(\Re\omega-1)y+\delta\log|L_\tau(z_\omega)|.
\]
At $\delta=0$, $y=\lambda_0$ we have $s_{\omega_0}>-\theta$.
Choose $\epsilon,\delta,\eta>0$ with $2\epsilon<1$, $\delta\tau<1/2$,
$\eta<\theta/4$, so that
\[
    s_{\omega_0}(y)>-\theta+3\eta
       \quad(\lambda_0+\epsilon\le y\le\lambda_0+2\epsilon).
\]

Only finitely many terms of \eqref{boxes} need to be compared.
For $|\Im\omega|>T$ the absolute sum is at most
\[
 \left(\frac2{\tau T}\right)^{k-1}
      \sum_\omega |a_\omega H_Q(z_\omega)L_\tau(z_\omega)| .
\]
Choose $T>|\Im\omega_0|$ so large that
$\delta\log(\tau T/2)>\theta+1$. Since $k-1\ge\delta R-2$,
the tail is $O_{q,\tau,T}(b^{-\theta-1})$.
Also $e^{-t/2}\le b^{-(\lambda_0+\epsilon)/2}=o(b^{-\theta})$.
This last inequality includes $\theta=J+49$.

Among the remaining terms the affine functions are distinct except
for conjugate pairs, by the choice of $\tau$. Take a closed
subinterval of positive length avoiding the finitely many crossings
of distinct functions. On it a single real zero or a conjugate pair
has the largest value, separated from the other values by a fixed
positive amount. Replacing $\delta R$ by its integer part changes
the moduli on this finite list by factors bounded above and below
by positive constants. The largest exponential factor, including
$|L_\tau|^k$, is at least $b^{-\theta+3\eta}$.

\pfstep{The choice of dilations}
For a real leading term $a_\omega>0$ by the real-axis calculation
in \Th{forcedwindow}, and $H_Q(z_\omega),L_\tau(z_\omega)>0$.
For a conjugate pair the two terms together are
\[
 2|a_\omega H_Q(z_\omega)|\,e^{(\Re\omega-1)t}
       |L_\tau(z_\omega)|^k\cos(t\Im\omega+\gamma_{q,k})
\]
for a real $\gamma_{q,k}$. In either case there are constants
$d,a>0$, independent of $q$, giving at least $dR$ intervals of
$t$ of length $a$ with disjoint interiors where, for large $b$,
\[
                    F_k(t)>Q+b^{-\theta+2\eta}.
\]
I have chosen $\tau,\delta,\epsilon,\eta,T$ and the subinterval
avoiding the crossings independently of $q$. The available
$t$-interval has length a fixed positive multiple of $R$.
In the nonreal case take one third of each complete period, on
which the cosine is at least $1/2$. At most two partial periods are
lost, whatever the phase. The factor
$H_Q(z_\omega)$ is nonzero for every $Q>0$. The threshold for $b$
may depend on $q$.

For large $b$ the support of $f_k$ lies in $[0,R-Q]$. Apply
\Lem{rational} once. Since
\[
   \frac{\log M}{\sqrt{Z_0}}=(\log M)b^{-J-49}
                 =o(b^{-\theta+2\eta}),
\]
the corresponding $u$-intervals all have $S(u)\ge Q+\Delta(b)$.
Choose $0<c<\min(a,d/(2J),1/2)$ and exponentiate
$\lceil c\log M\rceil$ of these intervals to form $H$. There are
enough intervals and $\lceil c\log M\rceil\le c^{-1}\log M$
eventually. This gives the last assertion of \Th{main} and
contradicts (i) at any proposed base.
\end{proof}

\subsection{The numerator in the error term}\label{numerator}

\begin{proof}[Proof of Corollary~\ref{allJ}]
For each fixed $J'$ the hypothesis and \Th{main} give the condition
on the poles with
\[
              \beta_{J'}=\frac12+\frac{50}{2J'+98}.
\]
As $J'$ increases, these open strips exhaust $1/2<\Re s<1$.
For any fixed $J$ I can therefore apply \Th{main} with
$\theta=J+49$. This gives \eqref{reduced} with any fixed positive
coefficient. The converse follows by taking an interior point where
the sum is less than the larger threshold.
\end{proof}

There is also a comparison using just one other exponent. For
$-1\le \alpha<49$ it suffices to have the original assertion for
one base and one fixed $J'$ satisfying
\begin{equation}\label{jumpJ}
       J'\ge \frac{50J+49(1+\alpha)}{49-\alpha}.
\end{equation}
Indeed this says exactly that
$\beta_{J'}\le 1-(J+\alpha)/(2J+98)$. Apply \Th{main} twice.
At the target exponent $J$ every base then admits the allowance
$6b^{-\alpha}/M$, including for the first average.

\begin{example}
Take $J=100000$. The following choices in \eqref{jumpJ} suffice.
The hypothesis in each row concerns every fixed $c>0$ at the
indicated $J'$.
\[
\begin{array}{c|r|c}
  \alpha & J' & \text{allowance at } J\\ \hline
    -1&100000&6b/M\\
     0&102042&6/M\\
     1&104169&6/(Mb)\\
    48&5002401&6/(Mb^{48})
\end{array}
\]
For $\alpha=49$ and a specified $c>0$, one may instead use
$J'>50(\lambda_0+\rho)/\rho-49$ with $\rho=c^2J$.
Then $(\lambda_0+\rho)(1-\beta_{J'})>J+49$, and the first
interval estimate in the proof of \Th{main} applies directly.
The quantifier over the auxiliary exponent is essential in this
calculation. No inequality at a single finite value of $b$ has
been transferred to a different scale.
\end{example}

\section{Mean square estimates for prime sums}\label{short}

I return to the quadratic integral in \sref{shiftedtest}. A bound
for a fixed length $h$ suffices there. I now allow $h$ to be
arbitrarily small. I also estimate the measure of all exceptional
dilations for one core. For mean squares of primes and of prime
ideals in short intervals see \cite{CD} and
\cite[Proposition~1]{GMP}. Here the hypothesis concerns the
difference \eqref{primary}. I keep cancellations of orders in this
difference before applying a mean square estimate.

Use the signed measure and the Fourier convention
\[
       d\mu(y)=\sum_p w(p)\delta_{\log p}-dy,\qquad
       \widehat g(\xi)=\int_\R g(y)e^{-i\xi y}\,dy .
\]
The atom at $23$ has mass zero. In this section assume that
$\mathcal P$ has no pole in $\beta<\Re s<1$ with
$1/2\le\beta<1$. Write $\kappa=1-\beta$.

\begin{lemma}\OrbHeading\label{localfourier}\ignorespaces
Let $\psi$ be smooth with support in $[-1,3]$. For $Y\ge2$ and
$\xi\in\R$,
\begin{equation}\label{localestimate}
 \left|\int_\R \psi(y-Y)e^{-i\xi y}\,d\mu(y)\right|
              \ll_{\psi,K} e^{-\kappa Y}\log(2+|\xi|).
\end{equation}
\end{lemma}
\begin{proof}
First replace the prime atoms by $\sum_{n\ge2}d(n)n^{-1}\delta_{\log n}$
with $d(n)$ from \eqref{orderrow}. On the indicated support the
change costs $O_{\psi,K}(e^{-Y/2})$ by the estimates for prime
powers in \Prop{bandoverlap}. Put
\[
                 B_\psi(z)=\int_\R\psi(v)e^{zv}\,dv .
\]
By Mellin inversion the sum over the new atoms is
\[
 \frac1{2\pi i}\int_{\Re s=2}
         \mathcal P(s)e^{(s-1-i\xi)Y}B_\psi(s-1-i\xi)\,ds .
\]
Indeed the Dirichlet series is absolutely convergent there. On
$-5/4\le\Re z\le1$, three integrations by parts give
$|B_\psi(z)|\ll_\psi(1+|\Im z|)^{-3}$.

Move the line to $\Re s=-1/4$. I give the estimates for the
translation by $\xi$. By \cite[Lemmas~5.4 and 5.6]{LO}, applied
to both fields, on the new line
$\mathcal P(s)\ll_K\log(2+|\Im s|)$. In each sufficiently high
unit interval choose a height $T$ at distance at least
$c_K/\log T$ from the ordinates for both fields. Such a height
exists by the unit-interval count, taking $c_K>0$ sufficiently small
and including the adjacent intervals. At heights $\pm T$ the same
lemmas bound $\mathcal P$ on the horizontal segments by
$O_K(\log^2 T)$. First take the height limit for fixed $Y,\xi$.
The remaining vertical integral is
$O_{\psi,K}(e^{-5Y/4}\log(2+|\xi|))$ by the bound for $B_\psi$.

The pole at one contributes exactly the integral against $dy$.
Neither zeta function vanishes elsewhere on $\Re s=1$. Their
functional equations exclude zeros on $-1/4\le\Re s\le0$ except
at zero. The orders at zero for $K$ and $F$ are $2$ and $0$,
respectively, so the residue of $\mathcal P$ is $1$ and the
contribution is $O_\psi(e^{-Y})$. In the open strip
use $a_\omega$ from \Th{twoboxes}. The absolute sum of the
remaining terms is bounded by a constant times
\[
    e^{-\kappa Y}\sum_\omega
       \frac{|a_\omega|}{(1+|\Im\omega-\xi|)^3}
       \ll_K e^{-\kappa Y}\log(2+|\xi|).
\]
In the first bound I used $\Re\omega\le\beta$ only when
$a_\omega\ne0$. The second follows by summing over unit intervals
about $\xi$. This proves \eqref{localestimate}.
\end{proof}

\begin{theorem}\OrbHeading\label{uniformsquare}\ignorespaces
For $Z\ge24$, $0<h\le1$, the full signed error satisfies
\begin{equation}\label{smallwindow}
 \int_{\log Z}^{\log Z+1}
       \left|\sum_{e^t\le p<e^{t+h}} w(p)-h\right|^2\,dt
      \ll_K Z^{-2\kappa} h\log^2(2/h).
\end{equation}
In particular, if $\beta=1/2$ then
\[
       \int_{\log Z}^{\log Z+1}|D_h(t)|^2\,dt
                      \ll_K h\log^2(2/h)
\]
in the normalization of \eqref{squareprice}.
\end{theorem}
\begin{proof}
Take $Y=\log Z$ and $\psi=1$ on $[0,2]$ in \Lem{localfourier},
using one fixed smooth cutoff supported on $[-1,3]$.
The integrand before squaring is the convolution of
$\psi(\,\cdot-Y)\mu$ with $1_{(-h,0]}$ on the interval of
integration. Its squared norm on the line is at most a constant times
\[
     Z^{-2\kappa}\int_\R \log^2(2+|\xi|)
                  \min(h,2/|\xi|)^2\,d\xi
          \ll Z^{-2\kappa}h\log^2(2/h)
\]
by Plancherel's formula and a division at $|\xi|=1/h$. The
endpoint convention does not affect the integral. For the last
assertion multiply by the bound $e^t\le e Z$.
\end{proof}

For example, \eqref{smallwindow} with the positive part in place of
the absolute value at a single fixed $0<h\le1$ is itself equivalent
to the pole condition at $\beta$. One direction is the theorem.
The other follows from \Th{forcedwindow} by restricting to
$[\log Z,\log(2Z)]$. Thus even this one-sided estimate at all large
$Z$ already imposes the restriction on the combined orders.

\subsection{Localization of the core}

Write $I=[l,r]$, $h=r-l>0$ and
\[
  \overline S_I=\frac1h\int_I S(v)\,dv,\quad
  Z(r)=X_0 e^{-r}/b=Z_0 e^{R-r},\quad L_h=\log(2/h)\quad(0<h\le1).
\]
The dependence on $q$ can be removed. The reason is that the part
of the core at a distance $j$ from the lower end of the band uses
primes at least $e^j$ times as large.

\begin{lemma}\OrbHeading\label{teststep}\ignorespaces
If $g$ is a real step function supported on $[-R,r]$, then
\begin{equation}\label{dualeq}
 \left|\int_\R g(v)(S(v)-A)\,dv\right|^2
  \ll_{\kappa,K} Z(r)^{-2\kappa}
        \int_\R\log^2(2+|\xi|)|\widehat g(\xi)|^2\,d\xi .
\end{equation}
The constant is independent of $q,J,b$ and of the number of
intervals in the core.
\end{lemma}

\begin{proof}
Let $C_j=C\cap[-R+j,-R+j+1)$ for integers $j\ge0$ and put
$f_j=1_{C_j}$. A point at the right endpoint which this convention
omits would change the sum at only finitely many dilations.
The contribution of this piece to $S(v)-A$ is
\[
          \int_\R f_j(v+y-\log X_0)\,d\mu(y).
\]
For $-R\le v\le r$ we need only $y\in[\log Z(r)+j,\log Z_1]$.
Take a smooth partition of unity given by the integer translates
of one function with support in $[-1,1]$. It is obtained by
dividing a nonnegative smooth function positive on $(-1,1)$ by
the sum of its integer translates. Multiply $\mu$ by the sum of
the members whose supports meet the required interval. Call the
resulting finite measure $\mu_j$. By \Lem{localfourier} and a
geometric progression,
\begin{equation}\label{localpieces}
   |\widehat\mu_j(\xi)|\ll_{\kappa,K}
            Z(r)^{-\kappa} e^{-\kappa j}\log(2+|\xi|).
\end{equation}
In taking Fourier transforms, reflection of the measure and the
translation by $\log X_0$ leave the absolute value unchanged.
Plancherel's formula and Cauchy's inequality give a bound for
the integral against $g$ on the $j$th piece of
\[
 \ll_{\kappa,K} Z(r)^{-\kappa} e^{-\kappa j}\|f_j\|_2
          \left(\int_\R \log^2(2+|\xi|)|\widehat g(\xi)|^2\,d\xi\right)^{1/2}.
\]
Here $\|f_j\|_2\le1$. Sum over $j$ and square.
\end{proof}

\subsection{The measure of the exceptional set}

\begin{proposition}\OrbHeading\label{longmeasure}\ignorespaces
Let $n$ be the number of listed intervals of $L$. For $-R\le r\le R$,
\begin{equation}\label{totalpower}
  \int_{-R}^r |S(v)-Q|^2\,dv
    \ll_{\kappa,K} Z(r)^{-2\kappa}\log^2(2+n).
\end{equation}
The same estimate holds with $A$ in place of $Q$.
\end{proposition}
\begin{proof}
First use the full band $L$, writing $S_L$ for the corresponding sum.
Its center is $Q$. On each piece of $\log L$ as in \Lem{teststep},
\[
        \int_\R \log^2(2+|\xi|)|\widehat f_j(\xi)|^2\,d\xi
                  \ll\log^2(2+n).
\]
Indeed, up to $|\xi|=(2+n)^2$ use $\|f_j\|_2\le1$. Above that
frequency use $|\widehat f_j(\xi)|\le 2n/|\xi|$. By Plancherel's
formula and \eqref{localpieces}, the $L^2$ norm of this centered
piece on $[-R,r]$ is
$\ll_{\kappa,K}Z(r)^{-\kappa}e^{-\kappa j}\log(2+n)$.
The sum proves \eqref{totalpower} for $S_L$.

For the positive excess above $Q$ this suffices, since $S\le S_L$.
To get both signs put $W=\sum_{Z_0\le p\le Z_1}w(p)\ll\log M$
by \eqref{sqrange}. Each prime occurs in $S_L-S$ for at most
$Q-A$ units of logarithmic time. Thus
\[
     0\le S_L-S\le W,\qquad
     \int_{-R}^r(S_L-S)^2\,dv\le (Q-A)W^2
            \ll M^{-3}\log^2 M\ll Z(r)^{-1}.
\]
The last step uses $Z(r)\le M^2 b^{100}$ and $J\ge100000$.
Similarly $2R(Q-A)^2\ll Z(r)^{-1}$. This proves both assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{runbound}]
By the proof of Corollary~\ref{allJ} I may take $\beta=1/2$.
By \eqref{totalpower} and $n\le M^{100}$, for $\delta>0$,
\begin{equation}\label{stair}
  |\mathcal B(\delta)\cap[-R,r]|
    \ll_K \frac{e^{r-R}\log^2 M}{M^2b^{98}\delta^2}.
\end{equation}
For the first two estimates take $r=R$, and recall that
$\log M=J\log b$. For $\delta=6/(Mb^{49})$ take
$r=R-2\log\log M$ and add the length of the remaining interval.
If $r<-R$ use $2R<2\log\log M$ directly.

For the assertion on intervals take $h=\min(a,1)$.
On any $[l,r]\subset[-R,R]$ of length $h$, the identity
\eqref{signedswap} and the definition of $E$ still apply.
Since $Y=\log X_0-r+C$ lies above $\log Z_-$, where $Z_-=Z(r)$, summing
\eqref{smallwindow} over successive unit intervals gives
\begin{align}
 \int_C E(v)^2\,dv&\ll_K Z_-^{-1}h\log^2(2/h),\label{compareV}\\
 |m|&\ll_{q,K} Z_-^{-1/2}\sqrt h\log(2/h).\label{comparem}
\end{align}
The second bound follows from the first by $A\le Q$. If the
interval is wholly exceptional at $6/(Mb^{49})$, then
$m\ge6h/(Mb^{49})$. Substitution gives
\[
                h\ll_{q,K} e^{r-R}\log^2(2/h).
\]
Consequently $r\ge R-O_{q,a}(1)$. Apply this to the first $h$
units of any exceptional interval of length at least $a$.
\end{proof}

Continue to assume $\beta=1/2$. The bound \eqref{comparem} also applies to a first interval
whose average fails the strict test, whether or not every point is
exceptional. In particular at $6/(Mb^{49})$ all but $O_{q,c}(1)$
of the listed intervals in $\log H$ pass the test on their own
first $c$ units. Indeed $c\le\sqrt{2/J}<1$ for admissible data
and these initial segments have disjoint interiors.

For comparison with the positive square in \eqref{flattwo}, on any
interval of length $0<h\le1$ I have under the same hypothesis
\[
       \frac{V}{(6hb/M)^2}
          \ll_K \frac{e^{r-R}\log^2(2/h)}{h\,b^{100}} .
\]
For each fixed $h$ the ratio tends to zero uniformly in the core
and the position of the interval. The denominator $b^{100}$ in this
ratio and the factor $b^{101}$ in \eqref{squareprice} refer to
different integrals. The former uses the assumption in
Corollary~\ref{allJ}. The latter comes from a change of variables.

\section{Simultaneous estimates for dilation intervals}\label{simultaneous}

I allow a different error on each interval. Write the error as
$6b/(MU)$, where $U>0$ is the factor by which I divide the original
allowance. In particular, $U=b$ gives $6/M$ and $U=b^{50}$ gives
$6/(Mb^{49})$. The estimates in this section apply to intervals
anywhere in $[-R,R]$, including intervals chosen after the primes
have been specified.

\begin{theorem}\OrbHeading\label{windows}\ignorespaces
Assume that $\mathcal P$ has no pole for $\beta<\Re s<1$, where
$1/2\le\beta<1$ and $\kappa=1-\beta$. Fix a core and a right
endpoint $r\le R$. Let $I_i\subset[-R,r]$ be finitely many intervals
of lengths $0<h_i\le1$, with weights $w_i\ge0$ satisfying
$\sum_i w_i 1_{I_i}\le1$ almost everywhere. Then
\begin{equation}\label{allwindows}
    \sum_i \frac{w_i h_i}{L_{h_i}^2}
       |\overline S_{I_i}-A|^2\ll_{\kappa,K}Z(r)^{-2\kappa}.
\end{equation}
In particular, on any interval $I$ with right endpoint $r$,
\begin{equation}\label{eachwindow}
 |\overline S_I-A|\ll_{\kappa,K} Z(r)^{-\kappa}
 \begin{cases}
    h^{-1/2}\log(2/h)& (0<h\le1),\\
    h^{-1}&(h>1).
 \end{cases}
\end{equation}
Neither estimate involves a constant depending on $q$ or $J$.
\end{theorem}

\begin{proof}
Take $g=\sum_i w_i a_i1_{I_i}$ with real $a_i$. By Cauchy's
inequality $\|g\|_2^2\le\sum_i w_i a_i^2 h_i$. In the difference
$g(v+t)-g(v)$ the total weight of terms which occur is at most
two. The measure of the symmetric difference of $I_i$ and
$I_i-t$ is $2\min(t,h_i)$ for $t>0$. Hence
\begin{equation}\label{differences}
 \|g(\,\cdot+t)-g\|_2^2\le4\sum_i w_i a_i^2\min(t,h_i).
\end{equation}

I use
\[
 \int_\R \log^2(2+|\xi|)|\widehat g(\xi)|^2\,d\xi
 \ll \|g\|_2^2+\int_0^1\|g(\,\cdot+t)-g\|_2^2\log(2/t)\frac{dt}{t}.
\]
To check this, apply Plancherel's formula on the right. At large
$V=|\xi|$, restrict the $t$ integral to $[1/V,1/\sqrt V]$. On
this interval $\log(2/t)\ge\frac12\log V$ and
\[
       \int_1^{\sqrt V}(1-\cos u)\frac{du}{u}
              =\tfrac12\log V+O(1)
\]
by integration by parts. The norm of $g$ accounts for bounded
frequencies. On inserting \eqref{differences} and dividing the
integral at $h_i$, I obtain
\[
 \int_\R \log^2(2+|\xi|)|\widehat g(\xi)|^2\,d\xi
                    \ll\sum_i w_i a_i^2 h_i L_{h_i}^2 .
\]
Use \eqref{dualeq} with $a_i=(\overline S_{I_i}-A)/L_{h_i}^2$.
The integral on its left before squaring is the sum on the left of
\eqref{allwindows}. Dividing by this sum if it is positive proves
the assertion.

For $0<h\le1$ use one interval. For $h>1$ divide into unit
intervals starting at the right endpoint, with a possible
remainder on the left. The integrals are bounded by a geometric
progression with ratio $e^{-\kappa}$. For the remainder use
$\sup_{0<a\le1}\sqrt a\log(2/a)<\infty$. Divide by $h$.
\end{proof}

\subsection{The allowed error and the length of the interval}

Take $\beta=1/2$, as in Corollary~\ref{allJ}. For $0<h\le1$ put
$d=R-r$. Since $Z(r)=M^2 b^{98}e^d$, \eqref{eachwindow} gives
\begin{equation}\label{bandgain}
 \frac{|\overline S_I-A|}{6b/(MU)}
   \ll_K\frac{U}{b^{50}}e^{-d/2}\frac{\log(2/h)}{\sqrt h}.
\end{equation}
Thus for a sufficiently small constant $c_K>0$ the condition
\begin{equation}\label{factorU}
           U\le c_K b^{50}e^{d/2}
                              \frac{\sqrt h}{\log(2/h)}
\end{equation}
gives $\overline S_I<Q+6b/(MU)$ and an interior point of strict
inequality. For an interval in $\log H$ this point is admissible.
In particular the dependence on $M$ has cancelled in the ratio.
The estimate remains uniform if $J$ varies with $b$.

Fix $0<a\le1$. Since $\sqrt h/\log(2/h)$ increases on $(0,1]$,
taking $h=a$, $d=0$ in \eqref{factorU} gives one test for every
length at least $a$, reducing $c_K$ if necessary for $h>1$.
For example, for a fixed $0\le s<50$ take $U=b^s$. There is a
constant $C_{K,s}$ such that for large $b$ every window of length
\begin{equation}\label{widthsweep}
                  h\ge C_{K,s} b^{-100+2s}\log^2 b
\end{equation}
satisfies the strict comparison. Indeed the logarithm in
\eqref{factorU} at this lower endpoint is $O_s(\log b)$.
Here are the powers in \eqref{widthsweep}.
\[
\begin{array}{c|c|c}
 U & \text{allowance} & \text{sufficient length, up to a constant}\\ \hline
 1&6b/M&b^{-100}\log^2 b\\
 b&6/M&b^{-98}\log^2 b\\
 b^2&6/(Mb)&b^{-96}\log^2 b\\
 b^{49}&6/(Mb^{48})&b^{-2}\log^2 b
\end{array}
\]
At $U=b^{50}$, \eqref{factorU} holds for each fixed $h$ outside
a terminal interval of bounded length. The implied bound can
depend on $h$. The constant in \eqref{bandgain} has not been evaluated.

\subsection{A test with an explicit constant}

Here is a version of \eqref{factorU} in which the constant comes
from just one estimate on unit intervals. Suppose $B>0$ and, for
all $0<h\le1$ and $t\ge T_0$,
\begin{equation}\label{constantsquare}
  \int_t^{t+1} E_h(y)_+^2\,dy
        \le B^2 h L_h^2 e^{-t}.
\end{equation}
In \Th{uniformsquare} take $\beta=1/2$ for the existence of such
a pair $B,T_0$ under the pole condition. I do not know an
independent proof of \eqref{constantsquare} for the primes in
\eqref{bandturn}.

\begin{proposition}\OrbHeading\label{arbitrarygain}\ignorespaces
Let $\log b\ge T_0$. For each $0<h\le1$ and $I$ with right
endpoint $r\le R$ it suffices for the strict average and the
interior point at $Q+6b/(MU)$ that
\begin{equation}\label{explicitu}
       B L_h e^{(r-R)/2}U\le2\sqrt h\,b^{50}.
\end{equation}
A second sufficient test is
\begin{equation}\label{explicitq}
       2B^2 Q L_h^2 e^{r-R}U^2\le36h b^{100}.
\end{equation}
Either test made with $r=R$ and $h=a$ suffices simultaneously
for every such interval with $a\le h\le1$.
\end{proposition}
\begin{proof}
Put $s=\log Z(r)\ge\log b$. The translated core lies above $s$.
For \eqref{explicitu} take the square root of \eqref{constantsquare}
on each successive unit interval starting at $s$, using Cauchy's
inequality. This gives
\[
 m\le\int_s^\infty E_h(y)_+\,dy
       \le3B\sqrt h L_h e^{-s/2}
       \le h\,\frac{6b}{MU}.
\]
Here $(1-e^{-1/2})^{-1}<3$. For \eqref{explicitq} sum the
squares first. Since $(1-e^{-1})^{-1}<2$,
$V\le 2B^2 h L_h^2 e^{-s}$, and $m\le\sqrt{QV}$ gives the
same conclusion. The strict inequality $A<Q$ gives the desired
comparison in both cases. The final assertion follows from
monotonicity.
\end{proof}

The second test allows the larger $U$ at $Q<9/2$. In the first
test a change of base costs nothing. In particular, if the
allowance is specified first, the least sufficient length given
by \eqref{explicitu} at the right end is obtained by solving
$\sqrt h/L_h=BU/(2b^{50})$ on $(0,1]$, when a solution exists.

For $0<a\le1/2$ either test at $h=a$ and $r=R$ also covers
all lengths larger than one. Divide a longer interval into
$\lceil h\rceil$ equal parts. Each length lies in $[1/2,1]$, and
the average on the whole interval is the mean of the averages
on its parts. For a point alone it is enough to use the leftmost
$a$ units. This replaces $r$ by $r-h+a$ in the two tests.

In fact one can determine the best coefficient obtainable from
the sliding unit inequalities if one retains only the length
restriction on the set of integration.

\begin{proposition}\OrbHeading\label{slidingbest}\ignorespaces
Let $D>0$ and let $f\ge0$ be measurable on $[Y,\infty)$. Suppose
\[
           \int_t^{t+1} f(y)^2\,dy\le D^2 e^{-t}
                     \qquad(t\ge Y).
\]
Among such $f$ and all measurable $C'\subset[Y,\infty)$ of measure
at most $Q>0$, the supremum of $\int_{C'} f$ is
\begin{equation}\label{bestconstant}
   \frac{D e^{-Y/2}}{\sqrt{1-e^{-1}}}\,\Phi(Q),\qquad
   \Phi(Q)=
   \begin{cases}
      \sqrt Q& (0<Q\le1),\\
      2-e^{-(Q-1)/2}&(Q\ge1).
   \end{cases}
\end{equation}
\end{proposition}

\begin{proof}
Write $g(x)=(1-e^{-1})e^Y f(Y+x)^2/D^2$ for $x\ge0$.
The unit inequalities give $T(z)=\int_z^\infty g\le e^{-z}$ by
summation. For $Q\le1$ Cauchy's inequality gives the upper bound.
For $Q>1$ put $u=Q-1$ and $w(x)=\exp(\min(x,u)/2)$. I have
\[
    \int_0^\infty wg=T(0)+\tfrac12\int_0^u e^{z/2}T(z)\,dz
                \le 2-e^{-u/2}.
\]
Since $1/w$ is nonincreasing, its integral over $C'-Y$ is at most
its integral from $0$ to $Q$, also $2-e^{-u/2}$. Apply Cauchy's
inequality to $\sqrt{wg}$ and $1/\sqrt w$.

For the lower bound put $u=\max(Q-1,0)$ and $a=Q-u$. Take
$g(x)=e^{-x}$ on $[0,u)$ and include this interval in $C'-Y$.
Divide $[u,\infty)$ into cells $[v,v+\epsilon)$ of length
$\epsilon>0$. In each cell include the initial interval of length
\[
                    a e^u\int_v^{v+\epsilon} e^{-x}\,dx
\]
in $C'-Y$. Set $g=e^{-u}/a$ on that interval and zero on the rest
of the cell. Each cell now has the same integral as $e^{-x}$.
The set has length $Q$ and the integral of $\sqrt g$ on it is
$2(1-e^{-u/2})+\sqrt a\,e^{-u/2}=\Phi(Q)$.

For each $z\ge0$ the integral of $g$ on $[z,z+1]$ is at most
the integral of $e^{-x}$ from $\max(0,z-\epsilon)$ to
$z+1+\epsilon$. Consequently multiplying $g$ by
\[
             \frac{1-e^{-1}}{e^\epsilon-e^{-1-\epsilon}}
\]
enforces every sliding unit inequality. The multiplier tends to
one as $\epsilon\downarrow0$. This proves the lower bound.
\end{proof}

Taking $D=B\sqrt h L_h$ and $Y=\log Z(r)$ in \Prop{slidingbest}
gives the sufficient condition
\[
       B\,\Phi(Q)L_h e^{(r-R)/2} U
           \le 6\sqrt{1-e^{-1}}\,\sqrt h\, b^{50}.
\]
The universal coefficient for the first moment in
\eqref{bestconstant} is $2/\sqrt{1-e^{-1}}$. The example proving
sharpness uses arbitrary measurable functions and sets. A prime
reading and the logarithm of a core satisfy additional conditions.

\subsection{Intervals on which the comparison fails}

\begin{corollary}\OrbHeading\label{jointbad}\ignorespaces
For the family of \Th{windows} let $U_i>0$ and let $\mathcal F$
consist of the indices for which
$\overline S_{I_i}\ge Q+6b/(MU_i)$. Then at $\beta=1/2$,
\begin{equation}\label{jointcharge}
       \sum_{i\in\mathcal F}\frac{w_i h_i}{U_i^2 L_{h_i}^2}
                    \ll_K b^{-100}e^{r-R}.
\end{equation}
If $U$ is a positive measurable function on $[-R,r]$ and
$B=\{v\in[-R,r]\mid S(v)\ge Q+6b/(MU(v))\}$, then
\begin{equation}\label{pointcharge}
           \int_B\frac{dv}{U(v)^2}
               \ll_K b^{-100} e^{r-R}\log^2(2+n)
\end{equation}
where $n$ is the number of intervals in $L$.
\end{corollary}

\begin{proof}
Use $A\le Q$ and
$|\overline S_{I_i}-A|\ge Q-A+6b/(MU_i)$ on $\mathcal F$
in \eqref{allwindows}. For the second assertion apply
\eqref{totalpower} directly to the points of $B$.
\end{proof}

Disjoint interiors allow $w_i=1$. If the intervals cover any one
point at most $m_0$ times outside a null set, take $w_i=1/m_0$.
For instance the total length of a union of failed intervals of
one length $h$ at one allowance $6b/(MU)$ is
$\ll_K U^2 L_h^2 b^{-100}e^{r-R}$. For any finite subfamily,
take a maximal family with disjoint interiors and triple their
lengths about their centers. The enlarged intervals cover that
subfamily. This bound extends to their full union by applying
second countability to the interiors. Each remaining point is an
endpoint of a component of the union of the interiors.

There is also a bound for moving averages. Apply \eqref{allwindows}
to consecutive full intervals of length $h$ lying in $[-R,r]$,
then integrate the starting offset over $[0,h]$. This gives
\[
        \int_{-R}^{r-h}|\overline S_{[v,v+h]}-A|^2\,dv
                      \ll_K Z(r)^{-1} L_h^2\qquad(0<h\le \min(1,r+R)).
\]

\subsection{A comparison using one other exponent}

Suppose only that $\mathcal A_{J'}(q',6b/M')$ holds at some fixed
integer $J'\ge100000$ and one integer base $q'>1$, with $M'=b^{J'}$.
By \Th{main} take
\[
 \kappa'=\frac{J'-1}{2J'+98},\qquad
 G=(2J+98)\kappa'-(J-1)=50\,\frac{J'-J}{J'+49}.
\]
For any target $J$ and any $0<h\le1$,
\begin{equation}\label{finitejump}
  \frac{|\overline S_I-A|}{6b/(MU)}
         \ll_{\kappa',K} U b^{-G}e^{-\kappa'd}\frac{\log(2/h)}{\sqrt h}.
\end{equation}
For $U=b^s$ and $h\ge b^{-t}$, where $s,t\ge0$, a sufficient
condition for the ratio to tend to zero uniformly is
\begin{equation}\label{choosejump}
    s+t/2<50,\qquad
    J'>\frac{50J+49(s+t/2)}{50-s-t/2}.
\end{equation}
This follows by solving $G>s+t/2$. The additional factor
$\exp(-\kappa'd)$ permits equality in some applications, including
the first interval in \eqref{jumpJ} when the width is fixed.
For $J=100000$, $U=b$, $h\ge b^{-2}$, the choice $J'=104169$
works. This gives the allowance $6/M$ at every position for all
such lengths, including $h>1$ by \eqref{eachwindow}.

\subsection{A test at one width and one exponent}

\begin{corollary}\OrbHeading\label{onewindow}\ignorespaces
Fix any one base $q>1$ and any one $J\ge100000$. Take $b=q^m$
and the contiguous $L,T$ of \Th{forcedwindow}. Then
\begin{equation}\label{singlefixed}
   \sup_{1-R\le r\le R}(\overline S_{[r-1,r]}-Q)_+
                                   \ll_{q,J} 1/(Mb^{49})
\end{equation}
for all sufficiently large $m$ if and only if $\mathcal P$ has
no pole in $1/2<\Re s<1$.
\end{corollary}
\begin{proof}
Sufficiency follows from \eqref{eachwindow}. Conversely let
$t=\log X_0-r-R$. Its range is
$[\lambda_0R,(\lambda_0+2)R-1]$. Given any sufficiently large $t$,
choose $m=\lfloor t/(\lambda_0Q)\rfloor$. Then
$0\le t-\lambda_0R<\lambda_0 Q$ and the indicated range contains $t$.
On restoring the ends of $L$ the average changes by
$O(bM^{-100})$ by Chebyshev's bound for the window of length one.
Thus $G(t)=\int_0^Q E_1(t+v)\,dv$ has $G(t)_+\ll_{q,J} e^{-t/2}$.
The two multipliers $H_1,H_Q$ and the last two steps of
\Th{forcedwindow} give the desired conclusion.
\end{proof}

In this test one is the length of a window, independently of the
parameter $c$. The test uses every position. If a regular $H$ is
wanted, choose any fixed $c>0$ with $Jc^2<2$ and divide the whole
logarithmic band into $\lceil c\log M\rceil$ equal intervals. This
is admissible for all sufficiently large $b$.

\section{An unconditional estimate for all sufficiently long intervals}\label{withoutpoles}

For each sufficiently large $t$ and $0<a\le1$ write
\begin{equation}\label{dengauge}
 D(t)=\frac{t^{3/5}}{(\log t)^{1/5}},\qquad
 U(t,a)=D(t)+\log(1/a),\qquad
 P(t,a)=\frac{t}{U(t,a)^{2/3}(\log t)^{1/3}} .
\end{equation}
Here $P(t,a)$ is an exponent. I shall use the bounds
\[
     (t/\log t)^{1/3}\le P(t,a)\le D(t)
                \qquad(U(t,a)\le t).
\]
As the permitted error decreases one can increase $a$ in
\eqref{dengauge}. The following estimate applies with no assumption
on the poles of $\mathcal P$.

\begin{theorem}\OrbHeading\label{unconditional}\ignorespaces
Fix $0<\delta<4/5$. There are constants $C,c_1,t_0>0$ depending
only on $\delta$ and the two fields with the following property.
Take $t=\log Z(r)\ge t_0$, $e^{-\delta t}\le a\le1$.
For every core and every $I\subset[-R,r]$ of length $h>0$,
\begin{equation}\label{univden}
 \left|\int_I(S(v)-A)\,dv\right|
       \le C\min(1,\max(h,a))\exp(-c_1 P(t,a)).
\end{equation}
More precisely, put
\[
  \mathcal M_a(y)=
    \sup_{\substack{0<z-x\le1\\ |x-y|\le\max(z-x,a)}}
      \frac{|E_{z-x}(x)|}{\max(z-x,a)} .
\]
In particular the interval may contain $y$ or start within its
own length of $y$. Then
\begin{equation}\label{localmaxden}
   \int_t^{t+1}\mathcal M_a(y)^2\,dy
         \le C\exp(-2c_1 P(t,a)).
\end{equation}
If $0<\delta<2/5$, one also has
$\sup_{[t,t+1]}\mathcal M_a\ll_{\delta,K}\exp(-c_1P(t,a))$.
\end{theorem}

I use the same degree-two factors and zero density estimates as
in Section~\ref{Intervals-inputs}. The averaging here is over log intervals
in the prime coordinate. I subsequently integrate over the given
core. There are no exceptional choices of core or dilation interval.
For comparison, Cossaboom \cite[Corollary~10.1]{Coss} treats the
unsmoothed prime count at every start for lengths
$X^{3/5+\epsilon}$ and greater in this field. I use a maximal
mean square over starts to pass to the smaller lengths in
\Th{unconditional}.

\begin{proof}
\pfstep{Density estimates}
Count the nontrivial zeros of $\zeta_F$ and $D_3$ with
multiplicity, putting $N(\sigma,T)$ for the number with
$\Re\omega\ge\sigma$, $|\Im\omega|\le T$. I use
\begin{align}
 N(\sigma,T)&\ll T^{(5/2)(1-\sigma)+o(1)}
                       &&(1/2\le\sigma\le1),\label{denmid}\\
 N(\sigma,T)&\ll_\xi T^{2(1+\xi)(1-\sigma)}\log^{C_\xi}T
                       &&(9/10\le\sigma\le1,\ \xi>0).\label{denone}
\end{align}
For \eqref{denmid} apply \cite[\S4.1 and Theorem~4.2]{Coss}.
Both Euler products have degree two with parameters of modulus
at most one, both nonzero away from $23$. At inert primes the
factor in the denominator is $1-p^{-2s}$, at split primes the
two parameters are values of the corresponding class character,
and at the ramified prime the factor is $1-23^{-s}$.
The conductor is $23$ and the two real gamma parameters are $0,1$
by the Hecke functional equation over $F$ and duplication.
The series have finite order after removal of the possible pole at
one. Each coefficient is bounded in modulus by the divisor function,
so the fourth moments through $X$ are $O(X^{1+o(1)})$.
The exponent in \cite[(15)]{Coss} is at most $5/2$. For any
fixed positive power loss, monotonicity and a sufficiently fine
fixed mesh make the bound uniform in $\sigma$.

For \eqref{denone} see \cite[Lemma~9.1]{Coss}. In this particular
case one can also use Heath-Brown \cite[Theorem~3 and \S5]{HB}
for $F$ and the cubic field $E$ generated by one root. The
threshold $111/124$ is below $9/10$ and $\zeta_E=\zeta D_3$.
The zero-free region of \cite[Lemma~3.3]{BO} for $K$, together
with $\zeta_K=\zeta_F D_3^2$, gives
\begin{equation}\label{edgegap}
   1-\Re\omega\gg_K
       (\log T)^{-2/3}(\log\log T)^{-1/3}
              \qquad(|\Im\omega|\le T)
\end{equation}
for large $T$. The finitely many low zeros stay a fixed distance
from one.

\pfstep{One height for all subintervals}
Put $U=U(t,a)$ and $T=e^U$. For a fixed $\delta'$ with
$\delta<\delta'<4/5$ we have $D(t)\le U\le\delta't$ eventually.
On $[t-1,t+3]$ use the finite sum
\[
             B_T(v)=\sum_{|\Im\omega|<T} a_\omega e^{(\omega-1)v}.
\]
By \cite[Theorem~7.1]{LO}, as in \eqref{jointexplicit}, for
$e^{t-1}\le X\le e^{t+3}$ the error in the explicit formula
for $D_*(X)$ at this height is $O_K(Xt^2/T)$.
Integrate against $1/X$ by partial summation. For
$t-1\le x<z\le t+3$ with $h=z-x\le1$ this gives
\begin{equation}\label{localprime}
 E_h(x)=\int_x^z B_T(v)\,dv
       +O_K\big(t^2(T^{-1}+e^{-t}+he^{-t/2})\big).
\end{equation}
Changing either endpoint costs $O(te^{-t})$.
The correction at primes is $O(e^{-t})$. For exponent $j\ge2$
there are $O(1+he^{t/2})$ possible integer bases by taking
$j$th roots of the endpoints, and $O(t)$ possible exponents.
This proves the error estimate including the higher powers.
Divided by $\max(h,a)$ the error is $O_K(t^2 e^{-D(t)})$.

\pfstep{The square of the sum}
I claim
\begin{equation}\label{densq}
        \int_{t-1}^{t+3}|B_T(v)|^2\,dv
                      \ll_{\delta,K} \exp(-c_2 P(t,a))
\end{equation}
for some $c_2>0$. Count each zero of $D_3$ with sign $+1$ and
each zero of $\zeta_F$ with sign $-1$. This counts $a_\omega$
with its full multiplicity, allowing cancellation. Divide the
range $1/2\le\Re\omega<1$ at $9/10$ and then into strips of
width at most $1/t$. For lower edge $\sigma$ put $w=1-\sigma$.
The squared integral of the part in one strip is
\[
      \ll e^{-2wt}N(\sigma,T)\log^2(2T).
\]
Indeed expanding the square costs at most
$O(e^{-2wt}/(1+|\gamma-\gamma'|))$ for each pair of ordinates.
Sum first over $\gamma'$ by the unit-interval count. For the
zeros to the left of $1/2$ the same bound holds with $w=1/2$
and $O(T\log T)$ in place of $N$.

For $\sigma<9/10$, \eqref{denmid} gives the exponent
\[
                 -w(2t-\tfrac52 U)+o(t).
\]
Since $w\ge1/10$ and $\delta'<4/5$, this gives exponential
decay in $t$. For the other strips take $\xi>0$ with
$(1+\xi)\delta'<1$. The exponent in \eqref{denone} now gives
\[
     -2w(t-(1+\xi)U)+O_\xi(\log t).
\]
On a nonempty strip $wt\gg P(t,a)$ by \eqref{edgegap}.
Since $P(t,a)/\log t\to\infty$ uniformly, the sum over $O(t)$
strips proves \eqref{densq} after decreasing $c_2$.

\pfstep{The maximum over intervals}
The supremum defining $\mathcal M_a$ is measurable. Indeed,
on a compact range with $y$ in a unit interval only finitely
many prime logarithms occur. For any fixed threshold, the
condition that the quotient exceed it is a finite union of
systems of linear inequalities in $x,z,y$, strict or weak, after
specifying the primes included, the sign and the larger length.
Eliminating $x,z$ gives a measurable set of $y$.

For $H=2^j a$ with $0\le j\le\lceil\log_2(1/a)\rceil$ define
\[
     M_H(y)=\frac2H\int_{[y-2H,y+2H]\cap[t-1,t+3]} |B_T(v)|\,dv .
\]
Choose the first $H\ge h$. The absolute integral in
\eqref{localprime}, divided by $\max(h,a)$, is at most $M_H(y)$
for the indicated $x,y,z$. Cauchy's inequality and integration
in $y$ give $\int_t^{t+1} M_H^2\le64\int_{t-1}^{t+3}|B_T|^2$.
Sum the squares over the $O(1+t)$ possible values of $H$, and
use \eqref{localprime} and \eqref{densq}. This proves
\eqref{localmaxden} with a smaller positive constant in the
exponent.

For $\delta<2/5$ take $\delta'<2/5$ and $2(1+\xi)\delta'<1$.
Sum the moduli of the terms of $B_T$ directly. This replaces
$2t$ in the two strip estimates by $t$, leaving a strictly
negative exponent of the required size. The terms left of
$1/2$ cost $O_K(e^{-t/2}T\log T)$. Use \eqref{localprime}
to get the pointwise assertion.

\pfstep{Integration over the core}
Write $I=[l',r']$, $h=r'-l'$. For $h\le1$,
\eqref{signedswap} bounds the left side of \eqref{univden} by
\[
    \max(h,a)\int_{\log X_0-r'+C}\mathcal M_a(y)\,dy .
\]
The domain lies in $[t,\infty)$ and has measure at most
$Q\le2R\le t$. Split it into the unit intervals starting at $t$.
In fact it can be replaced by their full union. The condition
$a\ge e^{-\delta t}$ remains valid at every later start.
The function $P(t,a)$ is increasing in $t$ for $t$ large, since
$U(t,a)=D(t)+\log(1/a)$ and $tD'(t)/D(t)\le3/5$.
Cauchy's inequality and \eqref{localmaxden} give the required
result. To sum the infinite tail use half the exponent for the
factor at $t$ and the other half for the convergent series with
terms $\exp(-c_1((t+j)/\log(t+j))^{1/3}/2)$.
Decrease $c_1$ if necessary. For $h>1$ divide $I$ into
$\lceil h\rceil$ equal pieces. The sum of their lengths after
each is increased to at least $a$ is at most $2h\le4R\le2t$.
Absorb this polynomial factor by decreasing $c_1$ once more.
In fact for $h>1$ one may take $a=1$ throughout, giving
$O_{\delta,K}(e^{-c_1D(t)}/h)$ for the error in the average.
\end{proof}

\subsection{Choosing the length from the error}

For example fix $\delta<4/5$ positive, and let $C,c_1$ be as
in \Th{unconditional}. Given an allowance $\Delta>0$ put
$B=\log(C/\Delta)$. If $0<B\le c_1D(t)$, put
\[
       a=\exp\left(-\min\left\{\delta t,\
        \frac{(c_1t/B)^{3/2}}{\sqrt{\log t}}-D(t)\right\}\right).
\]
Then $P(t,a)\ge B/c_1$. If $B\le0$ take $a=e^{-\delta t}$.
In either case every interval of length at least $a$ in
$[-R,r]$ gives an average less than $Q+\Delta$, since $A<Q$.
In particular for any fixed $0<\delta<4/5$ one can take
\[
         a=Z_0^{-\delta},\qquad
         \Delta=\exp\left(-c_3
            \left(\frac{\log Z_0}{\log\log Z_0}\right)^{1/3}\right)
\]
for some $c_3>0$ and all sufficiently large $Z_0$. This applies
to the entire slab, even when $J$ varies. The constants have
not been evaluated.

These estimates leave a difference of orders at the allowance
$6b/M$. At $r=R$, $t=(2J+98)\log b$ and
$\log(CM/(6b))=(J-1)\log b+O(1)$. This exceeds $c_1D(t)$
eventually. I do not obtain the original comparison by this
argument.

\section{A lower estimate at a prescribed endpoint}\label{sharpend}

I now fix the right endpoint before choosing the fundamental band.
The same band will give a lower estimate for every interval ending
at this endpoint. In particular the upper estimate in
\eqref{eachwindow} has the right order for every fixed length.

\begin{theorem}\OrbHeading\label{alltails}\ignorespaces
Fix $q>1$. Suppose that $\mathcal P$ has no pole in
$1/2<\Re s<1$. There are constants $b_0(q)$ and $c_q>0$ with
the following property. For every $J\ge100000$, every admissible
$b\ge b_0(q)$ and every $-R<r\le R$ there is a fundamental
band $L$ of two intervals and a core $T$ such that
\begin{equation}\label{samecore}
   \int_{r-h}^r(S(v)-Q)\,dv
       \ge c_q Z(r)^{-1/2}(1-e^{-h/2})
                       \qquad(0<h\le r+R).
\end{equation}
The choice of $L,T$ may depend on $r$. It is independent of $h$.
\end{theorem}

I first make a calculation with the prime powers up to $47$.
Next I estimate a primitive of the signed sum, uniformly in the
length of integration. Finally I maximize the actual primitive.
An error term uniform in $h$, by itself, would be insufficient
when $h$ tends to zero.

\subsection{A calculation at small prime powers}

Write $a_\gamma=a_{1/2+i\gamma}$ for the nonzero coefficients
in \Th{twoboxes}. By the functional equations and the hypothesis
of \Th{alltails} all the nonzero coefficients occur on this line.
Put $z_\gamma=-1/2+i\gamma$. For $x>0$ define
\begin{equation}\label{fulltail}
    F_x(t)=\sum_\gamma
       \frac{a_\gamma H_x(z_\gamma)}{-z_\gamma}e^{i\gamma t}
                         -H_x(-1/2).
\end{equation}
This real series is absolutely and uniformly convergent by the
unit-interval count used in \eqref{twotransforms}.

\begin{lemma}\OrbHeading\label{fortyseven}\ignorespaces
For $d=1/250$ we have $\sup_{t\in\R}F_d(t)>0$.
\end{lemma}
\begin{proof}
For $E=K,F$ write $m_K=3$, $m_F=1$ for the number of complex
places. Both fields are totally imaginary and
$|\operatorname{disc}E|=23^{m_E}$. Indeed only $23$ can ramify.
Its inertia in $K$ is cyclic by tameness and maps onto the
quadratic inertia. Hence it has order two. The extension $K/F$
is unramified at all finite places. This proves the discriminant
formula by transitivity.

Use the entire functions
\[
    \xi_E(s)=s(s-1)\left((\sqrt {23}/(2\pi))^s
                  \Gamma(s)\right)^{m_E}\zeta_E(s)
\]
and put $B_0=(\xi'_K/\xi_K-3\xi'_F/\xi_F)(1)/2$.
For real $s\ge1$ the Hadamard product and the functional equation
give
\[
  \frac{\xi'_E}{\xi_E}(s)
       =\sum_{\omega}\Re\frac1{s-\omega}\ge0 ,
\]
with nontrivial zeros counted with multiplicity. To see the
cancellation of the constant in the logarithmic derivative,
subtract its value at $1-s$ from its value at $s$ and divide by
two. Use reflection and conjugation in the sum
\cite[(5.5)--(5.8)]{LO}. In the indicated combination the
conductor and gamma terms cancel. Consequently, for $u>1/2$,
\begin{equation}\label{realpart}
 \sum_\gamma\frac{a_\gamma}{u+i\gamma}
   =\mathcal P(u+1/2)-\frac1{u+1/2}-\frac1{u-1/2},
 \qquad
 B_0=\sum_\gamma\frac{a_\gamma}{1/2-i\gamma}.
\end{equation}
The sums here are paired by conjugation.

I use the series
\[
              B(t)=\sum_\gamma
                    \frac{a_\gamma}{1/2-i\gamma}e^{i\gamma t}
\]
only after integration. Its primitive from zero converges absolutely
and uniformly after the possible linear term is removed. For $v>0$,
in this integrated sense,
\begin{equation}\label{reflection}
 B(-v)=e^{-v/2}\left(B_0+\sum_{n\le e^v}d(n)-e^v+1-v\right).
\end{equation}
In fact the Laplace transform of the primitive
$\int_0^w B(-v)\,dv$, multiplied by $u>1/2$, is
\[
 \sum_\gamma\frac{a_\gamma}{(1/2-i\gamma)(u+i\gamma)}
  =\frac1{u+1/2}\left(B_0+\mathcal P(u+1/2)
                   -\frac1{u+1/2}-\frac1{u-1/2}\right).
\]
Here I used partial fractions and \eqref{realpart}. The last
expression is the ordinary Laplace transform of the right side
of \eqref{reflection}, by \eqref{orderrow}. Uniqueness of the
transform for continuous primitives proves \eqref{reflection}.
For instance, after multiplication by a sufficiently decreasing
exponential, equality at consecutive integral arguments gives
equality of all moments on $[0,1]$ by $x=e^{-w}$. Use polynomial
approximation. No value at a prime power is required.

At one the logarithmic derivative for $F$ is
\[
    1+\tfrac12\log 23-\log(2\pi)+L'(1,\chi)/L(1,\chi).
\]
The constants in the Laurent expansion of $\zeta$ and the
logarithmic derivative of $\Gamma$ cancel. The character sum
$A_0(x)=\sum_{n\le x}\chi(n)$ lies between zero and five by
\Th{forcedwindow}. It equals one on $[1,2)$. Hence
\[
 L(1,\chi)\ge\tfrac12,\qquad
 L'(1,\chi)=\int_1^\infty A_0(x)(1-\log x)x^{-2}\,dx
                       \le5/e.
\]
It follows that $B_0>-15/2$.

The turn primes through $47$, by reduction of the cubic, are
$2,3,13,29,31,41,47$. For $2$ the exponents which occur through
$47$ are $1,2,4,5$, and for $3$ they are $1,2$. Thus by
\Lem{positivecoeff}
\[
  \sum_{n\le47}d(n)=3\log(2^4\cdot3^2\cdot13\cdot29\cdot31
                               \cdot41\cdot47)>65.69 .
\]
For $47<e^v<48$ the parenthesis in \eqref{reflection} is greater
than $65.69-7.5-47-\log48>\sqrt{48}$. On this interval
$B(-v)>1$ in the sense of integrals. By integration against the
continuous primitive,
\[
           F_d(t)=\int_0^d e^{-w/2}(B(t+w)-1)\,dw .
\]
Since $d<\log(48/47)$, we can put $[t,t+d]$ inside
$(-\log48,-\log47)$. This proves the lemma.
\end{proof}

\subsection{The primitive and the choice of a translate}

For $x>0$ fixed and $h\ge0$ put
\[
       G_{x,h}(t)=\int_0^x E_h(t+v)\,dv,\qquad
       J_x(t)=\sum_{j=0}^\infty G_{x,1}(t+j).
\]
Here $E_0=0$. I claim that
\begin{equation}\label{primit}
   J_x(t)=e^{-t/2}\big(F_x(t)+o(1)\big),\qquad
   G_{x,h}(t)=J_x(t)-J_x(t+h).
\end{equation}
Use the proof of \eqref{twotransforms} with lengths $x,1$, keeping
the term in \eqref{squarelimit}. Relative to the weights $d(n)/n$,
the additional $d(n)/n^2$ costs $O_x(e^{-t})$.
The prime squares subtract
\[
     e^{-t/2}(1-e^{-1/2})H_x(-1/2)+o_x(e^{-t/2}).
\]
Since $H_1(z)=(1-e^z)/(-z)$, the result is
\[
   G_{x,1}(t)=e^{-t/2}\big(F_x(t)-e^{-1/2}F_x(t+1)+o(1)\big).
\]
Sum by telescoping, bounding the normalized remainders by their
supremum on $[t,\infty)$ times a geometric series. This proves
the first formula. The difference of the two sums through $j=N-1$
is $G_{x,h}(t)-G_{x,h}(t+N)$ by addition of adjacent intervals.
The second term tends to zero for each $h$ by \eqref{PNT3}.
This proves the identity for every length. In using the first
formula at $t$ and $t+h$ the normalized error is now uniform for
all $h\ge0$.

\begin{proof}[Proof of Theorem~\ref{alltails}]
Take $d=1/250$ and choose an integer $n\ge1$ so large that, with
$w_0=nQ+d$,
\[
      F(t)=F_d(t)+e^{-w_0/2}F_{Q-d}(t+w_0),
      \qquad m_0=\sup_\R F>0 .
\]
This is possible by \Lem{fortyseven} and boundedness of $F_{Q-d}$.
There is $L_0>0$ such that for every real $t$,
\begin{equation}\label{return}
       F(t+u)>3m_0/4\qquad\text{for some }0\le u\le L_0 .
\end{equation}
Indeed take a finite trigonometric sum approximating $F$ uniformly
to within $m_0/32$ and a point where $F>7m_0/8$. The closure of
the vector of phases of this sum is compact. Cover it by finitely
many translates of a sufficiently small neighborhood of the
identity, centered at phases attained at real times $t_j$.
For any $s$ one of $s-t_j$ changes the sum by less than $m_0/32$
uniformly in its argument. If the given point is $t_0$ take
$s=t-t_0+\max_j t_j$. Then $t_0+s-t_j$ lies between $t$ and
$t+\max_j t_j-\min_j t_j$. This proves \eqref{return}.

In logarithmic coordinates start with
\[
  \log L(0)=-R+\big([0,d]\cup[w_0,(n+1)Q]\big).
\]
Trim a logarithmic length $\eta=2bM^{-100}$ at each of the four
ends to obtain $T(0)$. Write $L(u),T(u)$ for the bands after a
common logarithmic translation by $u$. For $u$ in any fixed bounded
nonnegative interval these bands are admissible for large $b$.
The two pieces cover one period modulo $Q$, the four margins
in physical coordinates are at least $\eta/b$, and $Q-A=4\eta$.

Put $t=\log Z(r)$, $\alpha=m_0/4$ and
$c_0=(m_0/2)e^{-L_0/2}$. Fix $L_*>L_0$ with
$m_0 e^{-L_*/2}<c_0/4$. On $[0,D_0]$, $D_0=2R+L_*+1$, define
\[
   f(w)=S_{T(0)}(r-w)-Q,\qquad
   K(u)=\int_u^{D_0}f(w)\,dw-\alpha e^{-(t+u)/2}.
\]
The subscript specifies the core. Values outside the band are
used only for the auxiliary integral. For $0\le u\le D_0$,
\begin{equation}\label{actualmax}
             e^{t/2}K(u)=e^{-u/2}(F(t+u)-\alpha)+o(1)
\end{equation}
uniformly. In fact before trimming the integral is
\[
     G_{d,D_0-u}(t+u)+G_{Q-d,D_0-u}(t+u+w_0).
\]
Use \eqref{primit} and $D_0\to\infty$. Trimming costs
$O(\eta(1+D_0))$ by \eqref{PNT3} on the four deleted pieces.
This is $o(e^{-t/2})$ since $e^{-t/2}\ge1/(Mb^{50})$. The estimates
are uniform over $J\ge100000$.

By \eqref{return} and \eqref{actualmax} the maximum of $e^{t/2}K$
on $[0,L_0]$ is at least $3c_0/4$, whereas its supremum on
$[L_*,D_0]$ is at most $c_0/2$ for large $b$. Take a point $u$
of maximum of the continuous function $K$ on $[0,D_0]$. Then
$u<L_*$ and $L(u),T(u)$ are admissible. For every $0<h\le2R$
use $K(u)\ge K(u+h)$ to obtain the exact inequality
\begin{equation}\label{difftail}
   \int_0^h f(u+w)\,dw
       \ge\alpha e^{-(t+u)/2}(1-e^{-h/2}).
\end{equation}
The function on the left before integration is
$S_{T(u)}(r-w)-Q$. This proves \eqref{samecore} with
$c_q=\alpha e^{-L_*/2}$.
\end{proof}

For the same choice of core and any nonnegative nonincreasing
integrable function $g$ on $[0,r+R]$ we have
\begin{equation}\label{weightedtail}
 \int_0^{r+R}g(w)(S(r-w)-Q)\,dw
       \ge\frac{c_q}{2\sqrt{Z(r)}}\int_0^{r+R}g(w)e^{-w/2}\,dw.
\end{equation}
Integrate \eqref{samecore} over the superlevel intervals of $g$.
The estimate permits an additional atom at $w=0$, since taking
$h\downarrow0$ gives $S(r)-Q\ge c_q/(2\sqrt{Z(r)})$ by upper
semicontinuity. A comparison of integrals over all intervals
ending at $r$ alone does not give a pointwise comparison away
from $r$.

\subsection{Intervals of pointwise excess}

There is a pointwise consequence of the choice of translate. It
uses the mean square estimate at a sequence of decreasing lengths.

\begin{theorem}\OrbHeading\label{persistence}\ignorespaces
Under the hypotheses of \Th{alltails} there is a constant
$\epsilon_q>0$ such that the same core may be chosen to satisfy
both \eqref{samecore} and
\begin{equation}\label{highrun}
     S(v)-Q\ge\epsilon_q Z(r)^{-1/2}
       \quad\left(|v-r|\le
        \frac{\epsilon_q}{(1+\log Z(r))^4},\quad -R\le v\le R\right).
\end{equation}
Moreover, for one fixed core on each scale, the set of endpoints
$r$ for which both assertions hold has measure $\gg_q R$.
\end{theorem}

\begin{proof}
Use the notation in the proof of \Th{alltails}. Consider
\[
     H_0(u)=\max_{u\le v\le D_0}K(v),\qquad
     E=\{u\in[0,L_*]\mid K(u)=H_0(u)\}.
\]
Every $u\in E$ satisfies \eqref{difftail}. The function $H_0$ is
Lipschitz since $K$ is Lipschitz. It is locally constant off the
contact set, and its derivative equals $K'$ almost everywhere on
that set. At points of differentiability there, $H_0-K$ is
nonnegative and has a minimum. By the bounds on the two maxima,
\[
   (c_0/4)e^{-t/2}\le H_0(0)-H_0(L_*)
       =\int_E\left(f(u)-\tfrac12\alpha e^{-(t+u)/2}\right)du
       \le\int_E |f(u)|\,du .
\]
On $[0,L_*]$ one has $\int |f|^2\ll_q e^{-t}$. Indeed, up to
endpoints the two trimmed components give two terms
$E_x(t+u+z)$, with $z\ge0$ bounded in terms of $q$ and with $x$
the corresponding logarithmic length, together with the constant
$-4\eta$. Split $x>1$ into lengths at most one, and apply
\eqref{smallwindow} on successive unit intervals. The factor
$x\log^2(2/x)$ is bounded on $(0,1]$. Cauchy's inequality now gives
\begin{equation}\label{contact}
    |E|\gg_q1,\qquad f(u)\ge
       \tfrac12\alpha e^{-(t+u)/2}\quad(u\in E).
\end{equation}
For the second assertion take the right average at zero as in
\eqref{weightedtail}.

For $0<s\le1$ and $-1\le a\le1$, the change of each term on
passing from $u+a$ to $u+a+s$ is almost everywhere the difference
of the two discrepancies of length $s$ at its ends. By
\eqref{smallwindow} this gives
\begin{equation}\label{modulusstep}
  \int_0^{L_*}|f(u+a+s)-f(u+a)|^2\,du
              \ll_q e^{-t}s\log^2(2/s).
\end{equation}
Extend $f$ by its prime sum to the extra unit at each end.
Let $0<H\le1$, $k=\lceil t/\log 2\rceil$. On the grid of spacing
$s_j=2^{-j}H$ in $[-H,H]$ take $M_j(u)$ to be the largest absolute
increment of $f$ at adjacent grid points translated by $u$.
The maximum squared is bounded by the sum of the squares, whence
\[
        \|M_j\|_{L^2[0,L_*]}
           \ll_q e^{-t/2}\sqrt H\,(\log(2/H)+j).
\]
A grid point at level $k$ is reached from zero using at most one
increment at each level $0,\ldots,k$. Between grid points of the
last level each of the four prime cutoffs changes by $O_q(1)$ in
the prime coordinate, since each cutoff is $O_q(e^t)$ and
$s_k\le e^{-t}$. This costs $O_q((1+t)e^{-t})$, even at endpoints.
The supremum of the increments is measurable since $f$ is a finite
step function on this compact range. The triangle inequality gives
\begin{align}
 \left\|\sup_{|v|\le H}|f(\,\cdot+v)-f(\,\cdot)|\right\|_{L^2[0,L_*]}
 &\ll_q e^{-t/2}\sqrt H\,(1+t)(1+t+\log(2/H))\notag\\
 &\hspace{12mm}+(1+t)e^{-t}.\label{modulusmax}
\end{align}

Take $H=\delta_q(1+t)^{-4}$ with $\delta_q>0$ sufficiently small.
For all large $t$ the supremum in \eqref{modulusmax} is at most
$\tfrac14\alpha e^{-(t+L_*)/2}$ on a subset of $E$ of measure
$\gg_q1$, by \eqref{contact} and Chebyshev's inequality. This
proves \eqref{highrun} for every corresponding translate $T(u)$.

Finally keep $T(0)$ fixed. In each block $[r-L_*,r]\subset[-R,R]$
the same subset gives endpoints $r'=r-u$ of total measure
$\gg_q1$. At these endpoints $Z(r')=e^{t+u}$ and
$S_{T(0)}(r'-w)=f(u+w)+Q$. The two conclusions therefore hold
with the same constants. Sum over disjoint full blocks.
\end{proof}

This estimate locates intervals of high values. Their guaranteed
length tends to zero. The intervals prescribed by a fixed $c>0$
in $\log H$ have length at least $c$.

\section{The exponent of the largest average}\label{rate}

I now remove the hypothesis of \Th{alltails} from the lower
estimate, keeping $q,J$ fixed. Define
\begin{equation}\label{suporder}
   \sigma_*=\sup\left(\{1/2\}\cup
    \{\Re\omega\mid 1/2<\Re\omega<1,\ a_\omega\ne0\}\right),
       \qquad \kappa_*=1-\sigma_* .
\end{equation}
I do not assume a value for $\sigma_*$. For $-R<r\le R$ let
\begin{align*}
   V_b(r,h)&=\sup_{L,T}(\overline S_{[r-h,r]}-Q),\\
   W_b(r)&=\sup_{L,T}\ \inf_{0<h\le r+R}
        \frac{\int_{r-h}^r(S(v)-Q)\,dv}{1-e^{-h/2}} .
\end{align*}
For $W_b$ the same pair of bands has to give a lower estimate
for every length ending at $r$.

\begin{theorem}\OrbHeading\label{rates}\ignorespaces
Fix integers $q>1$ and $J\ge100000$. As $b$ tends to infinity
through the admissible integers,
\begin{equation}\label{rateboth}
       V_b(r,h)=Z(r)^{-\kappa_*+o(1)},\qquad
       W_b(r)=Z(r)^{-\kappa_*+o(1)}
\end{equation}
uniformly for $a\le h\le r+R$ in the first estimate and $r+R\ge a$
in the second, for each fixed $a>0$. Both quantities are eventually
positive. The same exponents hold if $a$ is replaced by any
$a_b\in(0,1]$ with $\log(1/a_b)=o(\log b)$.

For all sufficiently large admissible $b$ and every prescribed
$-R<r\le R$ there is a single pair $L,T$, with at most $M^3$
intervals in $L$, satisfying both \eqref{samecore} and
\eqref{highrun} with positive constants depending on $q,J$.
These conclusions also hold for that pair at a set of endpoints
of measure $\gg_{q,J}R$.

If $\sigma_*=1/2$, then for each fixed $a>0$, in the respective
ranges above,
\begin{equation}\label{rateend}
     V_b(r,h)\asymp_{a,q} \frac{Z(r)^{-1/2}}{1+h},
       \qquad W_b(r)\asymp_{a,q} Z(r)^{-1/2}.
\end{equation}
In this case the estimates hold uniformly over $J\ge100000$.
\end{theorem}

\begin{proof}
If $\kappa_*>0$, \eqref{eachwindow} gives the upper bound for
$V_b$ with $\kappa=\kappa_*$. For $W_b$ use just $h=a$.
For $a=a_b$ the additional factor
$a_b^{-1/2}\log(2/a_b)$ is $Z(r)^{o(1)}$.
If $\kappa_*=0$, \eqref{PNT3} gives the upper bounds since
$Q$ is fixed. For $\sigma_*=1/2$ the lower estimates follow from
\Th{alltails} and \Th{persistence}. The bounded translate $T(u)$
chosen for $r$ retains the second assertion of \Th{persistence}.
Indeed in the proof using $T(0)$ the comparison \eqref{difftail}
holds up to length $2R$ and the pointwise estimate holds on the
full neighborhood before intersection with the slab. Translate
the successful endpoints by $u$ and discard the part outside
$[-R,R]$. This loses at most $L_*$ in measure. The factor $Z(r)^{-1/2}$
changes by a factor at most $e^{L_*/2}$ in either direction,
and the two logarithms are asymptotic. Decreasing the constants
in the lower bound and the neighborhood radius permits the
same translation in \eqref{highrun}.

Suppose $\sigma_*>1/2$. Put $\lambda_0=2J+98$, $t=\log Z(r)$,
so $\lambda_0 R\le t\le(\lambda_0+2)R$. Take an arbitrarily
small $\epsilon>0$ with $\kappa_*+2\epsilon<1/2$. Choose a retained
$\omega_0$ with $\Re\omega_0>\sigma_*-\epsilon/2$.
I use $f_k,L_\tau$ and \eqref{boxes} in the proof of \Th{main}.
Fix $\delta>0$ so small that $\delta\tau<1/2$ and
$\delta\log|L_\tau(z_{\omega_0})|>-\epsilon\lambda_0/2$.
Take $k=\lfloor\delta R\rfloor$. Choose $T_1>|\Im\omega_0|$ so large
that $\delta\log(\tau T_1/2)>\lambda_0+4$. In \eqref{boxes} the
tail above $T_1$ is $O_{q,J,\epsilon}(b^{-\lambda_0-4})$ for every
argument at least $t-1$, as in the proof of \Th{main}.

\pfstep{The leading term}
Pair conjugate terms on the remaining finite list. They have
the form
\[
        \Re(C_i e^{z_i x}),\qquad z_i=-p_i+i\gamma_i,\quad
        p_i>0,\quad\gamma_i\ge0 .
\]
Here $C_i=a_{\omega_i}H_Q(z_i)L_\tau(z_i)^k$ for real terms and
twice this expression for nonreal terms. Every $C_i$ is nonzero
and the real terms have positive coefficients. For $x=t+u$ with
$u$ in a fixed bounded interval $[0,L_1]$, the largest amplitude
$A_1=\max_i |C_i e^{z_i x}|$ satisfies
\begin{equation}\label{heightroom}
             A_1\gg_{q,J,\epsilon,L_1} e^{-(\kappa_*+\epsilon)t}
\end{equation}
by the choice of $\omega_0$.

Fix a large constant $B_1$. The logarithms of the amplitudes are
$\log|C_i|-p_i x$. For each pair with distinct slopes the set
where the two values differ by at most $B_1$ has length at most
$2B_1/|p_i-p_j|$. Equal slopes have gaps tending to infinity by
the choice of $\tau$. Thus, outside a bounded number of intervals
of bounded total length, a single term exceeds every other term
in amplitude by a factor at least $e^{B_1}$.

\pfstep{Simultaneous lengths}
For the leading term put $\varphi=\arg(C_i e^{z_i x}/(-z_i))$.
Its integral on $[x,x+h]$ is
\[
      \frac{A_1}{|z_i|}
             \Re\big(e^{i\varphi}(1-e^{z_i h})\big).
\]
At $\varphi=0$ the real part is at least
$(1-e^{-p_i})\min(h,1)$. Changing the phase costs at most
$|\varphi|\min(|z_i|h,2)$. Since the list is finite there is a
fixed arc about zero on which the integral is
$\gg A_1\min(h,1)$ for every $h>0$. This includes each real leading
term. The sum of the other integrals is bounded in absolute value by
\[
         A_1 e^{-B_1}\min(h,1)\sum_j\max(1,1/p_j).
\]
This uses only their sizes at the initial point, since each
modulus decreases. There is no restriction on subsequent
crossings. Choose $B_1$ large enough to absorb this bound.

Every interval of $x$ of a sufficiently large fixed length $L_1$
contains a subinterval of fixed positive length where the leading
term and phase satisfy the preceding requirements. In fact,
discarding the exceptional intervals above leaves a subinterval
longer than twice the largest period among the nonreal terms.
The case of only real terms needs no period. We can take a
point in the middle of the resulting subinterval so that the
requirements persist on a fixed neighborhood of radius at most one.

\pfstep{One choice of the core}
Given the prescribed $r$, take $0\le u\le L_1$ so that $x=t+u$
is such a point. Apply \Lem{rational} to $f_k(\,\cdot-u)$,
whose support is in $[0,R-Q]$ eventually. For $0\le w\le r+R$
use the simultaneous result
\[
     S(r-w)=F_k(x+w)
           +O_{q,\tau}\big((\log M)e^{-(t+w)/2}\big).
\]
Both this error and the remainder in \eqref{boxes} integrate
to $O_{q,\tau}((1+\log M)e^{-t/2}\min(h,1))$. The tail above
$T_1$ costs $O_{q,J,\epsilon}(b^{-\lambda_0-4}h)$.
By \eqref{heightroom} these errors are $o(A_1\min(h,1))$ uniformly
for $0<h\le r+R\le 2R$. Consequently
\begin{equation}\label{allbandslower}
 \int_{r-h}^r(S(v)-Q)\,dv
       \gg_{q,J,\epsilon} e^{-(\kappa_*+\epsilon)t}\min(h,1)
               \qquad (0<h\le r+R).
\end{equation}
The phase estimate, on division by $h$ and passage to zero for
the finite sum, also gives a pointwise lower bound of order $A_1$
for the excess over $Q$. It holds on a fixed neighborhood inside
the slab by the choice of $x$, with the same estimates on the
pointwise errors there.

For this same $u$ and this one rounding, as the endpoint ranges
over the slab the argument ranges over
$[\lambda_0R+u,(\lambda_0+2)R+u]$. Every full block of length
$L_1$ contains a subinterval as above. Taking their middle halves
gives a set of endpoints of measure $\gg_{q,J,\epsilon}R$.
Fixing one such $\epsilon$ proves the two lower comparisons, since
$\kappa_*+\epsilon<1/2$. Finally $\log(1+2R)=o(t)$ and $\epsilon$
is arbitrarily small. In \eqref{allbandslower}, division by $h$
or $1-e^{-h/2}$ gives the same lower exponent even when
$h$ tends to zero. This proves \eqref{rateboth}.
\end{proof}

\subsection{The exact exponent for the first interval}

Fix $q,J,c$ and let $\rho=c^2J<2$, $\lambda=2J+98+\rho$.
For admissible $b$ sufficiently large put
\[
   P_b(c)=\sup_{L,T,H}
     \left(\frac1c\int_{\min D}^{\min D+c} S(v)\,dv-Q\right).
\]
At fixed $q,J,c$, the condition $\rho<2$ is exact for eventual
nonemptiness. In fact,
if $N$ is the number of listed intervals, then
$cJ\log b\le N\le2\log b/c$. Equality of the outer expressions
would imply $N=\sqrt{2J}\log b$, impossible by the transcendence
of $\log b$ for integral $b>1$. See also the
\orb{orb-reinforce28/ScaleRange.lean}{scale calculation}
in \cite{Single}.

\begin{corollary}\OrbHeading\label{firstexact}\ignorespaces
One has
\[
      P_b(c)=b^{-\lambda\kappa_*+o(1)}.
\]
If $\sigma_*=1/2$, then
\begin{equation}\label{actualfirst}
             P_b(c)\asymp_{q,c} \frac{1}{Mb^{49+\rho/2}} .
\end{equation}
For $0<\theta\le\lambda/2$, $P_b(c)=O(b^{-\theta})$ holds if
and only if $\mathcal P$ has no pole in $1-\theta/\lambda<\Re s<1$.
For $0<\theta<\lambda/2$, $P_b(c)=o(b^{-\theta})$ holds if and
only if $\mathcal P$ has no pole in $1-\theta/\lambda\le\Re s<1$.
At $\theta=\lambda/2$ the little $o$ estimate always fails.
\end{corollary}
\begin{proof}
The rightmost possible endpoint of the first $c$ units is
\[
      r_b=R-(\lceil cJR\rceil-1)c.
\]
It is attained by placing $\lceil cJR\rceil$ consecutive intervals
of length $c$ against the right edge. They fit for all sufficiently
large $b$ since $\rho<2$, and their number meets the upper
bound. Thus $e^{-c}b^\lambda\le Z(r_b)\le b^\lambda$.
Apply \Th{rates} at this placement for the lower estimate and
uniformly over all earlier placements for the upper estimate.
The same argument using \eqref{eachwindow} for the upper bound
gives the big $O$ equivalence, including equality of the exponents.
At $\lambda/2$ use \eqref{actualfirst} or the larger order when
$\sigma_*>1/2$.

For the remaining assertion put $\beta=1-\theta/\lambda>1/2$.
If no retained zero has real part at least $\beta$, the left side
of \eqref{localestimate} is $o(e^{-(1-\beta)Y})$ for each fixed
$\xi$. Indeed apply dominated convergence to the absolutely
convergent zero sum there. The other terms have smaller order.
Apply dominated convergence again in the proof of
\Th{uniformsquare} with length $c$ fixed. Thus the bound for
the square is $o(Z^{-2(1-\beta)})$. Summation on unit intervals
and Cauchy's inequality give $P_b(c)=o(b^{-\theta})$.

Conversely use the contiguous core of \Th{forcedwindow}. The
trimming error in the untrimmed comparison with $Q$ is
$O_c(bM^{-100})=o(b^{-\theta})$. The same coverage of the
$t$ ray gives $G(t)_+=o(e^{(\beta-1)t})$. The big $O$
equivalence has already excluded poles to the right of $\beta$.
The proof of Corollary~\ref{littleborder} eliminates all terms
on $\Re s=\beta$ as well.
\end{proof}

For every fixed $J$ and $\epsilon>0$ take $c$ with
$0<\rho<\min(2,2\epsilon)$. Even the unconditional lower bound
in \Th{rates} at $r_b$ then exceeds any fixed multiple of
$1/(Mb^{49+\epsilon})$ for all sufficiently large $b$. Thus no
fixed gain in the exponent beyond $49$ can hold for the first
average for every fixed $c>0$. This conclusion concerns that
average. The point selected in \eqref{variable} may occur elsewhere.

\section{A finite calculation for all widths}\label{finitecalc}

In this section I make no assumption about poles. I give two
calculations on one scale. The first reuses the readings at dyadic
lengths. The second determines the largest integral among all
untrimmed fundamental bands.

\subsection{Dyadic lengths}

Put $Y_0=\log Z_0$, $Y_1=\log Z_1$. For $d_j=2^{-j}$ define
\begin{align}
 D_j^*&=\max_{Y_0\le y\le Y_1-d_j} e^{y/2}
                   \int_y^{Y_1-d_j} E_{d_j}(v)_+\,dv,\label{dycalc}\\
 W^*&=\max_{Z_0\le p\le Z_1}
              \sqrt p\sum_{p\le p'\le Z_1}w(p').\label{tailcalc}
\end{align}
The variables $p,p'$ in \eqref{tailcalc} are prime. An empty maximum
in that formula is zero. These numbers depend on the prime
range alone.

\begin{proposition}\OrbHeading\label{finitebound}\ignorespaces
Let $I=[l,r]\subset[-R,R]$ have length $0<h\le1$ and choose
an integer $k\ge0$. Write the terminating binary
expansion of $2^{-k}\lfloor 2^k h\rfloor$, including the units
place, and append the remainder $\delta=h-2^{-k}\lfloor 2^k h\rfloor$
if positive. List the positive summands in any order as
$a_1,\ldots,a_m$ and put $t_i=\sum_{j<i}a_j$. Give a binary
summand $d_j$ the value $\mathfrak c(d_j)=D_j^*$, and give the remainder
the value $\mathfrak c(\delta)=\delta W^*$. Then
\begin{equation}\label{finiteU}
   h(\overline S_I-A)\le\frac{e^{(r-R)/2}}{Mb^{49}}\,
               \sum_{i=1}^m e^{-t_i/2} \mathfrak c(a_i) .
\end{equation}
Among these orders the one with increasing
$\mathfrak c(a_i)/(1-e^{-a_i/2})$ gives the smallest upper bound.
\end{proposition}
\begin{proof}
Let $y=\log Z(r)$, so $Y_0\le y$ and $y+2R+h\le Y_1$.
By \eqref{signedswap} and the half-open prime intervals,
\[
     h(\overline S_I-A)
       =\int_{C+R} E_h(y+x)\,dx,\qquad
     E_h(z)=\sum_i E_{a_i}(z+t_i).
\]
For the binary summands,
enlarge the domain after taking the positive part. For the
remainder each prime occurs over at most $\delta$ units of length,
and $p\ge\exp(y+t_i)$. Thus this contribution is bounded by
$\delta W^*\exp(-(y+t_i)/2)$ by considering the first prime in
that range. This proves \eqref{finiteU}. For two adjacent lengths
$u,v$ compare $\mathfrak c(u)+e^{-u/2}\mathfrak c(v)$ with $\mathfrak c(v)+e^{-v/2}\mathfrak c(u)$.
The rest of the sum is unchanged under the interchange.
\end{proof}

In particular the right side of \eqref{finiteU} can be compared
directly with $h(Q-A+6b/(MU))$. A simpler sufficient test, using
the strict buffer $A<Q$, is
\begin{equation}\label{binarygain}
  U\sum_i e^{-t_i/2} \mathfrak c(a_i)\le 6h b^{50}e^{(R-r)/2}.
\end{equation}
One may always replace $D_j^*$ by the lesser of $D_j^*$ and
$d_j W^*$. One may also divide $d_j$ into two equal parts at
cost $(1+e^{-d_j/4})D_{j+1}^*$, or use the better estimate already
obtained for each half.

To compute \eqref{dycalc}, sort the changes at $\log p-d_j$
and $\log p$, clipping to $[Y_0,Y_1-d_j]$. On a cell $[a,b']$
between changes let $g$ be the constant value of $(E_{d_j})_+$ in
its interior. Writing $F(y)=\int_y^{Y_1-d_j}(E_{d_j})_+$ gives
\[
     F(y)=F(b')+g(b'-y),\quad
     \frac{d}{dy}\{e^{y/2}F(y)\}=e^{y/2}\big(\tfrac12 F(y)-g\big).
\]
In addition to the endpoints one must check
$y=b'+F(b')/g-2$ if $g>0$ and this point is in the cell.
The calculation takes one pass from right to left at each length
after the primes have been sorted. These are finite expressions
in real numbers. A numerical certificate of strict inequality
requires bounds on the rounding errors.

\begin{example}
For $h=13/16$ and $k=3$, the summands are $1/2,1/4,1/16$.
Using them in this order gives the sum on the left of
\eqref{binarygain}, before multiplication by $U$, as
\[
        D_1^*+e^{-1/4}D_2^*+\tfrac1{16}e^{-3/8}W^* .
\]
Increasing $k$ to $4$ allows $D_4^*$ in place of $W^*/16$.
\end{example}

For comparison over arbitrarily large scales, under the hypothesis
of Corollary~\ref{allJ} one has
\begin{equation}\label{firstcost}
                 D_j^*\ll_K\sqrt{d_j}\log(2/d_j)
                          \qquad(j\ge0).
\end{equation}
This follows from \eqref{smallwindow} by Cauchy's inequality on
each successive unit interval and summation of $e^{-n/2}$.
The sum of \eqref{firstcost} over $j$ with $2^{-j}\le h$ is
$O_K(\sqrt h\log(2/h))$. Taking $k\to\infty$ for each fixed scale
gives the upper side of \eqref{eachwindow} at $\kappa=1/2$
for $0<h\le1$. For $h>1$ use the subdivision at the end of
the proof of \Th{windows}.

Conversely, a uniform bound for $D_0^*$ alone along $b=q^m$ at
one $q,J$ implies \eqref{singlefixed}, by \eqref{finiteU} with
$h=1$. Thus this one boundedness assertion is equivalent to the
pole condition of Corollary~\ref{onewindow}. Computing a finite
number of the maxima in \eqref{dycalc} leaves the uniform bound
to be established.

\subsection{The largest average over fundamental bands}

There is a second calculation which retains the signs. Assume
$Q\le2R$, as is necessary for a fundamental band. The realization of
a choice of lifts on a prescribed mesh occurs in the
\gitref{verification/cylinder-channels/comparison/source/OrbitPair.lean}{orbit construction}
of \cite{Single}. Here I put the cuts at the discontinuities of
the prime reading. The resulting mesh may have very short cells.

For $I=[l,r]\subset[-R,R]$ set
\[
  f_I(x)=\sum_{\log p-\log X_0+l<x\le\log p-\log X_0+r}w(p),
  \qquad
  \mathcal V(I)=
   \int_0^Q\max_{\substack{j\in\Z\\-R\le x+jQ\le R}}
                  f_I(x+jQ)\,dx .
\]
The endpoints in $f_I$ agree with \eqref{sharpbox}.
Let $S_L$ denote the untrimmed sum.

\begin{theorem}\OrbHeading\label{envelope}\ignorespaces
The maximum of $\int_I S_L(v)\,dv$ among fundamental bands is
$\mathcal V(I)$. It is attained using at most
$N=2\pi(Z_1)+4$ intervals, where $\pi(x)$ counts primes up to $x$.
For every sufficiently large scale,
\begin{equation}\label{trimineq}
 0\le\mathcal V(I)-\sup_{L,T}\int_I S(v)\,dv
      \le W\min(h,4bNM^{-100}),\qquad
 W=\sum_{Z_0\le p\le Z_1}w(p).
\end{equation}
For any prescribed $0<a\le 2R$, the largest value of
$\mathcal V(I)/h$ for $h\ge a$ is the maximum of finitely many
explicit readings.
\end{theorem}
\begin{proof}
An orbit in logarithmic coordinates is a residue class modulo
$Q$. It meets $\log L$ at least once, and the integral over a
period of the multiplicity is $Q$. Hence it meets $\log L$
exactly once almost everywhere. Integrating $f_I$ over $\log L$
gives the first upper bound.

Partition $[0,Q]$ at the residues of $-R,R$ and the endpoints
of the intervals in $f_I$ for $Z_0\le p\le Z_1$. On each open
cell the set of available lifts and their readings are constant.
Take one maximizing lift and close the lifted cell. The intervals
so obtained have disjoint interiors. They cover every residue
and their lengths add to $Q$. Exponentiating gives $L$. All
endpoint ties are on a null set, so the maximum is attained.
Since $Z_1=M^2 b^{102}$ we have $N\le M^{100}$.

In physical coordinates shorten each chosen interval at both
ends by $2M^{-100}$, omitting from $T$ any interval of width at
most $4M^{-100}$. The core has the required buffer. The omitted
logarithmic length is at most $4bNM^{-100}<M^{-3}$. Each prime
can lose no more than this length or the length of $I$, which
proves \eqref{trimineq}.

Finally consider the triangle $-R\le l\le r\le R$, $r-l\ge a$.
Use the finitely many endpoints
\[
   \log p-\log X_0+l-jQ,\quad
   \log p-\log X_0+r-jQ,\quad -R-jQ,\quad R-jQ
\]
which can affect $[0,Q]$, together with $0,Q$. Omit identical functions. Their coincidences
give finitely many lines. On each region of their arrangement
the ordering is fixed. Every cell length is affine in $l,r$ and
its maximal reading is constant. Thus $\mathcal V$ is affine
there. It is continuous on the boundaries, since an integral
over any fixed $L$ changes by at most $W(|\Delta l|+|\Delta r|)$
and the same holds for the maximum. On a line segment the ratio
of an affine function to a positive affine function lies between
the endpoint ratios. It suffices to take the vertices, including
those on the boundary of the triangle.
\end{proof}

For a strict upper test use $\mathcal V(I)<h(Q+6b/(MU))$. This works
for every admissible core at once. If different intervals have
different maximizing lifts, the corresponding maxima need not
be attained on the same core. For a nonnegative linear combination
of untrimmed integrals the same argument maximizes the combined
reading on each cell, provided the resulting partition fits the
interval count. The number of primes in these finite calculations
can be very large.

\subsection{Very short intervals}

For comparison with \Th{unconditional}, at sufficiently small
lengths a core can retain nearly the entire available prime sum.
I use the separation of prime addresses in
\orb{orb-arithmetic27/WidthSubset.lean}{the earlier sampling argument}
and the multiple layers in
\orb{orb-reinforce28/LongerRoute.md}{the width calculation}
of \cite{Single}. The following elementary version is at an arbitrary
position and uses the log interval itself.

\begin{proposition}\OrbHeading\label{tiny}\ignorespaces
Assume $Q\le2R$. Write $Z=Z(r)$ and take $0<d\le2R$. Let $I=[r-h,r]\subset[-R,R]$,
where
\[
                   0<h\le \frac1{4Ze^d}.
\]
For all sufficiently large scales there is a single admissible
pair $L,T$ such that
\[
           S(v)\ge d-h-O_K(\exp(-c_2\sqrt{\log Z}))
                    \qquad (v\in I)
\]
with some $c_2>0$. In particular, for fixed $q$ and $s>0$, taking
$d=Q+s$ gives an excess of at least $s/2$ everywhere on $I$
for large $b$. At $d=2R$ the trivial upper bound from the full
visible range is attained to within $o(1)$.
\end{proposition}
\begin{proof}
Put $P_0=Ze^d$ and $\lambda=4bM^{-100}$. Retain all primes
\[
                  Ze^{h+\lambda}\le p\le P_0 e^{-\lambda}.
\]
For each, use the interval
\[
          -R+\log(p/Z)+[-h,0]
\]
in $\log L$, extending it at each end by $3bM^{-100}$.
It lies in the slab. Its projection modulo $Q$ is disjoint from
all the other extended projections. Indeed, for $p'\ge p$
distinct, compare $\log(p'/p)$ with a nearest multiple $kQ$,
$k\ge0$. The integers $p'$ and $pq^k$ are distinct, since
$p,p'>q$. Their logarithms differ by at least
$\log(1+1/p')\ge 1/(P_0+1)$. This exceeds $h+6bM^{-100}$
since $P_0\le Z_1$.

Complete these intervals by lifting the complementary residues
into $[-R,-R+Q]$, cutting at its seam and closing the pieces.
There are at most $2\pi(Z_1)+2$ intervals. Trim as in
\Th{envelope}. Every retained interval still contains the original
prime segment, since its two added margins in the physical
coordinate are at least $3M^{-100}$. Thus all the retained primes
contribute for every $v\in I$. Their total weight is at least
$d-h-2\lambda-O_K(\exp(-c_2\sqrt{\log Z}))$ by \eqref{PNT3}.
An empty indicated range gives the same lower bound.
For $d=2R$ the sum of all visible primes at any position in $I$
is $2R+o(1)$, by that estimate again.
\end{proof}

The construction also gives a uniform form of the trimming error
in \eqref{trimineq}. For all lengths,
\begin{equation}\label{uniformtrim}
 0\le \frac{\mathcal V(I)}h-\sup_{L,T}\overline S_I
                     \ll \frac{\log M}{Z_0}.
\end{equation}
For $h\ge1/(4Z_1)$ use \eqref{trimineq} with
$W\ll\log M$, $N\ll Z_1$ and $bZ_1^2 M^{-100}\ll 1/Z_0$.
For smaller $h$ take $d=2R$ in the construction above.
A prime visible at any point in $I$ lies in $[Z,Zb^2e^h]$.
At most one prime near either end can be omitted, since the two
omitted ranges have lengths in the prime coordinate less than
one. Each costs $O((\log M)/Z_0)$ in the average. This proves
\eqref{uniformtrim}.

This example explains the lower cutoff in \Th{rates}. At fixed
$q,J$, for $0<h\le 1/(4Z(r)b^2)$ in the slab one has
$V_b(r,h)=2R-Q+o(1)$. If $0<r+R\le 1/(4Z(r)b^2)$, use the
construction on the whole interval $[-R,r]$. Every suffix now
gives the same pointwise lower bound. Since
$h/(1-e^{-h/2})=2+O(h)$ at zero, it follows that
$W_b(r)=2(2R-Q)+o(1)$.

\section{Closed intervals and the coefficient majorant}\label{coefficienttest}

I give another equivalent condition which permits the same
sequence of coefficients to be used at all scales. At a prime
$p>23$ represented by $2x^2+xy+3y^2$ put
\[
              u(p)=\frac{\log p}{2p},\qquad
              u^+(p)=\frac{\log p}{2(p-1)} .
\]
Set both weights to zero at the other primes. By \eqref{paintmass},
for $p>23$,
\begin{equation}\label{threeweights}
 \frac{w(p)}6=(1-1/p)u(p),\qquad
 u(p)=\frac{d(p)}{6p}=(1-1/p)u^+(p).
\end{equation}
Thus the three weights have the same support above $23$.

For the first two arithmetic tests below take $q=2$ and put
\[
     L_*=\floor{e^{-c}X_0/b^2},\qquad V=\floor{X_0b^2}.
\]
I call a sequence $d_0(n)$ admissible on this integer interval
if it is nonnegative there and $u(p)\le d_0(p)/(6p)$ for all
primes in it. Write $D_0(k)=\sum_{n=1}^k d_0(n)-k$.
In each of (ii) and (iii) one sequence $d_0$ and one constant
$C\ge1$ must work for every fixed $J,c$, on all sufficiently
large regular scales, with $d_0$ admissible on $[L_*,V]$.

\begin{theorem}\OrbHeading\label{majorant}\ignorespaces
The following conditions are equivalent.
\begin{enumerate}
\item The function $\mathcal P$ has no pole in $1/2<\Re s<1$.
\item For $L_*-1\le k\le V$ one has
\[
             |D_0(k)|\le C\sqrt k(1+\log k)^2.
\]
\item For all integers $L_*\le m\le n\le V$ one has
\begin{equation}\label{closedestimate}
   \sum_{j=m}^n \frac{d_0(j)}{6j}
      \le \frac{\log n-\log m}{6}
                    +\frac{C(1+\log V)^3}{\sqrt{L_*}} .
\end{equation}
\item At some integer base $q>1$, for each fixed $J,c$ on all
sufficiently large regular scales, there is a $v\in\log H$ with
\begin{equation}\label{plusthreshold}
                 \sum_{p\in S_{e^v}} u^+(p)
                       < \frac{\log q}6+\frac bM .
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Assume (i). Take $d_0=d$ from \eqref{orderrow}, with $d(1)=0$.
Lemma~\ref{positivecoeff} and \eqref{threeweights} prove
admissibility. In \eqref{jointexplicit} take the truncation
height equal to $k$. Every term with nonzero coefficient has
real part at most $1/2$ in its exponent. The unit-height count
gives $\sum_{|\Im\omega|<k}|a_\omega/\omega|\ll_K(1+\log k)^2$.
This proves (ii) with a constant depending only on the fields.

Assume (ii). Subtraction of consecutive partial sums gives
\[
 \sum_{j=m}^n\frac{d_0(j)}j
  =\sum_{j=m}^n\frac1j
    +\frac{D_0(n)}n-\frac{D_0(m-1)}m
    +\sum_{j=m}^{n-1}\frac{D_0(j)}{j(j+1)} .
\]
The harmonic sum is at most $\log(n/m)+1/m$.
The other three terms have sum of absolute values at most
$5C(1+\log V)^2/\sqrt m$, by summing $j^{-3/2}$ from $m$
onwards. This proves (iii), even with exponent two in place
of three. The case $n=m$ accounts for the individual endpoints.

Assume (iii). On any closed subinterval of $[L_*,V]$ of
logarithmic length at most $c$, the sum of $u(p)$ is at most
\[
       c/6+E,\qquad E=C(1+\log V)^3/\sqrt{L_*}.
\]
Use the first and last integer of the interval in
\eqref{closedestimate} if it contains any integers. The change
from $u$ to $u^+$ adds at most
\[
  \sum_{j\ge L_*}\frac{\log j}{2j(j-1)}
            \ll (1+\log L_*)/L_* .
\]
For $q=2$ use $l=\min\log H$ and integrate the sum in
\eqref{plusthreshold} on $[l,l+c]$. For each $x\in\log T$ the
corresponding prime interval has endpoints $X_0 e^{x-l-c}$
and $X_0 e^{x-l}$, both in $[L_*,V]$. Thus \eqref{signedswap}
with these weights gives an average at most
\[
         \frac A6+\frac A c\left(E+
            O\big((1+\log L_*)/L_*\big)\right).
\]
Here $A\le\log2$ and $L_*\ge e^{-c} M^2 b^{98}/2$ eventually.
In particular $EM/b\ll_{J,c,C}b^{-50}\log^3 b$. This proves
(iv) at the base two.

Finally (iv) and \eqref{threeweights} give
$\mathcal A_J(q,6b/M)$ at the same base for every fixed $J$.
All the contributing primes exceed $23$ eventually.
By \Th{main} the open strips with left edges
$1/2+50/(2J+98)$ contain no pole of $\mathcal P$. Their union
gives (i).
\end{proof}

The prime powers in \Lem{positivecoeff} enter the summatory
estimate with their full coefficients. Only the primes occur
in \eqref{plusthreshold}. The factor six enters on passage to
the sextic average in \eqref{threeweights}.

\section{Passage from the compatible prices to the interval estimates}\label{priceintervals}

I give the implication in a form which uses the prices at only
one datum. Here $Q$ denotes $\log q$ as in \sref{bandtest}. I
write $\mathcal Q_0$ for the digit datum of \sref{prices}.

\begin{corollary}\OrbHeading\label{onebaseprice}\ignorespaces
Assume \eqref{sep} and the inputs to Theorems~\ref{price}
and~\ref{cap}. Suppose $\mathcal Q_0$ is a sextic digit datum
with prime $q_0\ge10^6$. Let $q>1$ be any integer, $J\ge100000$
an integer and $c,\epsilon>0$. On every sufficiently large regular
scale at this $q,J,c$ one has, with $l=\min\log H$,
\begin{equation}\label{onebasebound}
        \frac1c\int_l^{l+c}S(v)\,dv
                <\log q+\frac{\epsilon}{Mb^{49}} .
\end{equation}
For each fixed $0\le s<50$ every interval in $[-R,R]$ of length at least
$C_{K,s} b^{-100+2s}\log^2 b$ contains an interior point satisfying
\[
               S(v)<\log q+\frac{6b^{1-s}}M .
\]
The same inequality holds for the average on each such interval.
An interval contained in $\log H$ gives an admissible dilation.
\end{corollary}

\begin{proof}
Use \Th{price} and \Th{cap} at $\mathcal Q_0$. First work at
$q_0$, fixing any $J,c$ in the indicated ranges. Since
$\log M=J\log b$, for all sufficiently large $b$ one has
\[
 b\ge B,\qquad (\log M)^{d_0}\le b,\qquad
 c^2\log M\ge4L_0,\qquad A_0\log M\le b .
\]
The set $\log H$ has measure at least $c^2\log M$. By
\eqref{strict} it contains a point $v$ with
\[
   S(v)=\mathcal T(e^v)<\log q_0+\frac{6A_0\log M}{M}
                           \le\log q_0+\frac{6b}M .
\]
Thus $\mathcal A_J(q_0,6b/M)$ holds for every fixed $J$.
Corollary~\ref{allJ} gives \eqref{onebasebound}. Apply
\eqref{widthsweep} for the remaining assertions.
\end{proof}

The first assertion of \Inp{dense} is the separation input I used
in the construction of the pair. The arithmetic implication above
uses the resulting estimate \eqref{strict} at $q_0$ alone. All
subsequent bases enter through the prime sums.

\section{Several intervals with one fundamental band}\label{mix}

I now require the same core to give large readings on every
interval of a family. The individual maxima in \Th{envelope}
may use different lifts of the same residue. I first take a
weighted sum of the readings, and only then choose the lift.

Let $\mathcal I$ be a nonempty family of intervals $I_i\subset[-R,R]$
of lengths $h_i>0$. Assign to each interval a real number $t_i$ and
a divisor $d_i>0$. Suppose that the $t_i$ are bounded and
$g=\inf_i h_i d_i>0$. Put
\[
 V=\sup_{L,T}\inf_i\frac{\overline S_{I_i}-t_i}{d_i}.
\]
For instance, take $t_i=Q$, $d_i=6b/(MU_i)$. A value $V>1$
then means that a single core exceeds all the prescribed
thresholds by a common positive fraction of the allowances.
For a probability vector $\pi$ of finite support on the family put
\begin{align}
 B(\pi)&=\int_0^Q\max_{k:\, -R\le x+kQ\le R}
       \sum_i\frac{\pi_i f_{I_i}(x+kQ)}{h_i d_i}\,dx
                   -\sum_i\frac{\pi_i t_i}{d_i},\label{dualread}\\
 B&=\inf_\pi B(\pi).\notag
\end{align}
The maximum is over integers. I use $f_I$ and $W$ of
\sref{finitecalc}, restricting the prime list to $[Z_0,Z_1]$.

\begin{theorem}\OrbHeading\label{mixtures}\ignorespaces
Suppose $Q\le2R$. For all sufficiently large scales,
\begin{equation}\label{manyerror}
      0\le B-V\ll \frac{W\sqrt{bR}}{gM^{50}} .
\end{equation}
For a finite family of $n$ intervals form the common partition of
$[0,Q]$ at the residues of all the jumps and of $\pm R$, and let
$m$ be its number of open cells. If
$m+n\le M^{100}$ and $4b(m+n)M^{-100}< M^{-3}$, then
\begin{equation}\label{manyfinite}
     0\le B-V\le\frac{4b(m+n)W}{gM^{100}}.
\end{equation}
In this case the corresponding untrimmed maximum is $B$.
\end{theorem}

\begin{proof}
By positivity one may enlarge $T$ to $L$ for an upper bound.
Average the resulting inequalities with $\pi$. At almost every
residue $L$ uses just one lift. This gives $V\le B$.

\pfstep{The finite problem}
On each open cell allow a vector of nonnegative fractions summing to
one on the legal lifts. Integrate the readings on the whole cell,
using these fractions as weights. The vector of normalized
readings lies in a compact convex subset $P$ of $\R^n$. Its largest
minimum coordinate equals the infimum over probability vectors of
the corresponding maximum weighted sum. Indeed, if $a$ is larger
than this minimum at every point of $P$, the closed orthant
$[a,\infty)^n$ is disjoint from $P$. The line between a nearest
pair of points gives a strictly separating linear functional.
Its coefficients are nonnegative, since the functional is bounded
below on the orthant. Normalize their sum to one and let $a$
decrease to the largest minimum. The reverse inequality follows
by taking a weighted average.

On the common partition each reading is constant on each lifted
open cell. The maximum weighted sum is therefore $B(\pi)$.
Within each cell cut consecutive subintervals in the fractions
just obtained and use the corresponding lifts. This preserves
every integral exactly. One can do this with at most $m+n$ pieces.
Indeed keep the $m$ sums of the fractions and the $n$ readings
fixed. If more than $m+n$ fractions are positive, a nonzero
linear dependence of their columns permits a displacement until
at least one becomes zero with the rest nonnegative. Repeat.
Closing the lifted pieces gives a fundamental band. Trimming as in
\Th{envelope} costs at most $4b(m+n)M^{-100}$ in logarithmic
length. Multiplying by $W/g$ proves \eqref{manyfinite}.

\pfstep{Arbitrary families}
Use $\lceil Q/s\rceil$ equal cells of one period and insert the
residues of $\pm R$, where $s=\sqrt{bR}\,M^{-50}$. The legal lifts
are constant on each open cell. For a given finite mixture choose
a maximizing lift in \eqref{dualread} and average its proportions
on each cell. For a fixed prime and interval the set of addresses
in the slab is an interval. Only its first and last cells can be
cut partially, even if it goes several times round the period.
The change in its unnormalized integral is at most $2s w(p)$.
The maximum weighted sum for the grid thus falls short of $B(\pi)$
by at most $2sW/g$.

Every finite list of tests can consequently be met at the common
level $B-2sW/g$. The product of the finitely many simplices is
compact. Each test gives a closed set in this product. The finite
intersection property gives one choice meeting all the tests.
Subdivide each cell according to that choice. The same argument
with the two partial cells costs at most $2sW/g$ once more.
The number $N$ of pieces satisfies
\[
 N\le(\lceil Q/s\rceil+2)(1+2R/Q)\ll R/s.
\]
Thus $N\le M^{100}$ and $4bNM^{-100}<M^{-3}$ for sufficiently
large $M$. Including the trim, the total cost is at most
$(4s+4bNM^{-100})W/g$, as required.
\end{proof}

\subsection{Individual dilations, including the endpoints}

For the comparison on $D=\log H$ I give a finite test. The cost
of passing from averages to points for a constant allowance
is $o(6b/M)$ at each fixed $J$. I also allow the comparison
value to vary with the point. The argument keeps the original
closed intervals of $D$.

Let $q,c$ be fixed, and let $\Delta$ be a continuous function on
$D$ with $\sup\Delta-\inf\Delta\le Q/12$. A constant is allowed.
Write
\[
 P_D=\sup_{L,T}\inf_{v\in D}\{S(v)-Q-\Delta(v)\},\quad
 a=M^{-10},\qquad \eta=M^{-15}.
\]
Put $\omega_a=\sup\{|\Delta(v)-\Delta(v')|\mid v,v'\in D,\
|v-v'|\le a\}$. For each listed interval $[l,r]$ in $D$ take
the intervals of length $a$ starting at $l+j\eta$ for integers
$j\ge0$ with $l+j\eta\le r-a$, and also the one starting at $r-a$.
In \eqref{dualread} take just this finite family with
\[
      d_i=1,\qquad t_i=Q+\frac1a\int_{I_i}\Delta(v)\,dv .
\]
Denote the minimum of \eqref{dualread} by $B_D$.

\begin{theorem}\OrbHeading\label{pointmin}\ignorespaces
For all sufficiently large regular scales,
\begin{equation}\label{pmerror}
          0\le B_D-P_D
             \le\omega_a+O_{q,c}\left(\frac{\log M}{\sqrt{Z_0}}\right).
\end{equation}
For constant $\Delta$, division of the last error by $6b/(MU)$
gives $O_{q,c}(U b^{-50}\log M)$.
\end{theorem}

\begin{proof}
The upper bound for $P_D$ follows by averaging and
\eqref{dualread}. The number of tests is $O_c(RM^{15}+\log M)$
and $m\le 2n\pi(Z_1)+3$ in \Th{mixtures}. The two size conditions
hold. Hence a single untrimmed $L^*$ attains $B_D$ for the
minimum over this list.

\pfstep{Interior points}
Write $z_p=\log(p/X_0)$ and
\[
       f(x)=\frac1a\int_{-a/2}^{a/2}1_{\log L^*}(x+w)\,dw .
\]
The translates by multiples of $Q$ sum to one, $0\le f\le1$,
and $f$ is $2/a$-Lipschitz. If the centered interval of length
$a$ at $v$ lies inside a listed interval, it differs by a
translation of at most $\eta$ from one of the tests in that
interval. Hence
\begin{equation}\label{pmcent}
    \sum_{Z_0\le p\le Z_1} w(p) f(z_p+v)
       \ge Q+\Delta(v)+B_D-\omega_a-2W\eta/a .
\end{equation}
Every point of the nearby test is within $a$ of $v$.
Also $B_D+\inf\Delta\le o(1)$ uniformly. To see this, take the
first $\lfloor c/a\rfloor$ adjacent tests in a listed interval.
They occur in the grid since $a/\eta$ is an integer. Their union
has length at least $c/2$, so \eqref{PNT3} integrated on
$\log L^*$ gives average $Q+o(1)$. In particular,
\begin{equation}\label{needslack}
        Q+B_D+\Delta(v)\le 13Q/12+o(1).
\end{equation}

\pfstep{A distribution for the endpoints}
At an endpoint the centered average may go outside $D$. I use
a different choice of lifts there. For a prime $p$ and residue $x$
choose uniformly among its lifts $x'$ in $[-R,R]$ with
\[
                       |x'-z_p|\le R+1.
\]
If there is none use any legal lift. The number in the indicated
intersection is at most $1+(2R+1-|z_p|)/Q$, by intersecting the
two intervals and using $|z_p|\le 2R$. When $v\in[-R,R]$ and
$-R\le z_p+v\le R$, the lift $z_p+v$ is eligible at its own
residue. The total visible weight is $2R+o(1)$, and the part with
$|z_p|\ge R/2$ has weight at least $R-o(1)$, by \eqref{PNT3}.
If each visible prime could use its own distribution, the
expected score would consequently be at least
\begin{equation}\label{endpointmargin}
 (2R+o(1))\frac{Q}{2R+1+Q}
 +(R-o(1))\left(\frac{Q}{3R/2+1+Q}-\frac{Q}{2R+1+Q}\right)
                =\frac{7Q}{6}+o(1).
\end{equation}
This exceeds \eqref{needslack}. The choice works at either end
of an interval, even when a left end and a right end have the
same residue.

\pfstep{One distribution on each cell}
Use the rational partition in \Lem{rational} with $D_0=M^{20}$.
Allow all lifts of a whole cell into $[1/b,b]$. There is always
at least the lift with $k=0$. I use residues $x=\log y-R$ modulo
$Q$ for $1\le y<q$, with the left end as cell representative.
The logarithmic mesh width is at most $s_0=2M^{-20}$.
At a given $v$, discarding the primes whose address $z_p+v$
lies within $2s_0$ of either edge of the slab costs
$O((\log M)/Z(v))$. There are at most two such primes for large
$M$, since $s_0 Z_1=o(1)$. For every remaining visible prime
the whole addressed cell fits in the slab.

At the representative $x$, give each legal lift $x'$ the mass
$f(x')$ and give any remaining probability to one legal lift.
Call this the interior distribution. Let $\mathcal E$ be the set
of listed endpoints of $D$. For each $p$ put
\[
   \chi_p(x)=\psi\big(\operatorname{dist}
                 (x-z_p,\mathcal E+Q\Z)/a\big),\qquad
   \psi(t)=\min(1,\max(0,2-t)).
\]
If any $\chi_p(x)>0$, take the least such prime from the list
$[Z_0,Z_1]$. Mix its endpoint distribution, restricted at the
outset to lifts of whole cells, with the interior distribution
in proportions $\chi_p(x)$ and $1-\chi_p(x)$. Otherwise
use the interior distribution alone.

Fix $v\in D$. A visible prime $p$ may use the endpoint
distribution of a different prime $p'$. This requires
\[
       \operatorname{dist}(\log(p/p')+v-e,Q\Z)\le 3a
                    \quad\text{for some }e\in\mathcal E.
\]
For fixed $e$ at most one ordered pair of distinct primes can do
this. Indeed two pairs give, after reversal if necessary,
\[
   \left|\log\frac{p_1p'_2}{p'_1p_2}-kQ\right|\le 6a
                       \qquad(k\ge0).
\]
The integers $p_1p'_2$ and $p'_1p_2 q^k$ must be equal, since
otherwise their logarithms differ by at least $1/(Z_1^2+1)>6a$.
All these primes exceed $q$, so $k=0$ and unique factorization
identifies the two pairs. The total weight lost at $v$ by
discarding these exceptions is $O_c(\log^2 M/Z(v))$.

For all the remaining visible primes the proportion of the
endpoint distribution differs by at most $s_0/a$ from the
common number
\[
            \chi(v)=\psi(\operatorname{dist}(v,\mathcal E+Q\Z)/a).
\]
For the intended prime the current lift is eligible at the cell
representative since $s_0<1$. The interior probability is at
least $f(z_p+v)-2s_0/a$. If $\chi(v)<1$, the centered interval
is contained in the listed interval through $v$, so
\eqref{pmcent} applies. Only primes within $a$ of the edges
in the address coordinate can contribute there without being
visible. They cost $O((\log M)/Z(v))$ since $aZ_1=o(1)$.
If $\chi(v)=1$ no interior estimate is needed.

By \eqref{pmcent}, \eqref{needslack} and \eqref{endpointmargin},
the expected untrimmed reading with half-open cells is at least
\[
    Q+\Delta(v)+B_D-\omega_a
       -O_c\left(W\frac{\eta+s_0}{a}+\frac{\log^2 M}{Z(v)}\right).
\]

\pfstep{Simultaneous choice}
Choose the lifts independently according to these distributions.
Apply the argument of \Lem{rational} with $q^k\le b^2$ in
place of $q^k\le b$. Indeed $b^2 Z_1<D_0/4$, so the same cell
cannot serve two primes at one position, and the congruences for
two trimmed endpoints again force a contradiction. We have
$4bZ_1 M^{-100}<D_0^{-2}$, and the number of cells is
$(q-1)M^{20}$. The total trimming cost in length is less than
$M^{-3}$. The number of tests including right limits remains
polynomial in $M$. Thus one choice realizes the expectation at
every $v$ to within $O_q((\log M)/\sqrt{Z(v)})$ after trimming.
Since $W\ll\log M$ and $Z(v)\le Z_1=M^2 b^{102}$, this also
absorbs the two errors in the preceding display. Taking the
infimum proves \eqref{pmerror}.
\end{proof}

For example use the constant $\Delta(v)=6b/M$. A negative
$B_D$ gives a strict inequality at some point of $D$ for every
admissible core. More concretely a minimizing mixture of the finite
windows gives an average below $Q+6b/M$ for every core, so one of
its windows works. If $B_D$ exceeds the error in \eqref{pmerror},
one core has $S(v)>Q+6b/M$ throughout $D$. Equality in either of
these tests needs separate care.

\begin{corollary}\OrbHeading\label{gridiff}\ignorespaces
At fixed $q,J$ and $\Delta(b)$ as in \Th{main}, the assertion
$\mathcal A_J(q,\Delta)$ is equivalent to the following finite
test at each prescribed $H$. For every fixed $c>0$, eventually
for every admissible $b,H$ one has $B_D<0$ with the constant
allowance $\Delta(b)$.
\end{corollary}
\begin{proof}
The reverse implication follows from the upper test. In the forward
direction take $\kappa=\theta/(2J+98)$ by \Th{main}. Use the
uniform mixture on the $\lfloor c/a\rfloor$ adjacent tests at
the beginning of the leftmost listed interval. Their union has
length at least $c/2$ and ends at $r\le R-c^2J R+c$. For this
mixture the maximum is the untrimmed maximum for that union,
less $Q+\Delta(b)$. By \eqref{eachwindow} and \eqref{uniformtrim},
the excess of the untrimmed maximum over $Q$ is at most
\[
        O_{q,c,J,\theta}\big(b^{-\theta-\kappa c^2J}
                          +(\log M)/Z_0\big)=o(\Delta(b)).
\]
This proves the strict test even at $\theta=J+49$.
\end{proof}

\section{The width of the interval for a fixed prime row}\label{widthrow}
I now let $c$ vary with $b$. I take a prime base and restrict the
scales to $b=q^n$. In this section $m,X,Z,B,W$ denote the preceding
$M,X_0,Z_0,\log b,\log q$, respectively. I write $\mathrm{core}$
for the trimmed band $T$. I allow a second choice of field and of
weight. For the turn row with $D=6$ the normalization is
\[
                   R(e^v)=S(v)/6.
\]
In particular the error $b/m$ in this row is $6b/M$ in the turn sum.

I fix a row of prime weights and let the width of the dilation interval vary with the scale. I estimate the largest minimum over the admissible bands. For the two rows below the sharp interval estimate also gives a bound for the measure of the set on which the sum exceeds its mean by \(F/m\).

\subsection{The two rows}

Fix a finite Galois field \(K/\mathbb Q\) of degree \(d\), a prime \(q\ge10^6\) and an integer \(J\ge100000\). Let \(b=q^n\) tend to infinity, \(m=b^J,\ X=m^2b^{100},\ Z=X/b^2\). Write
\[
 B=\log b,\qquad W=\log q,\qquad U=\log(1/(cZ)),\qquad
 P(x)=\min(2B,\max(0,x)).
\]
Use natural logarithms. Let \(F_b(c)\) be the supremum over \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ExtendedRiemannHypothesis/Primes/Scale.lean\#L36}{regular \(L,\mathrm{core},H\)} of
\[
 \min_{u\in H} R(u),\qquad
 R(u)=\sum_{up/X\in\mathrm{core}}w(p).
\]
The minimum exists since only finitely many primes are in range. Require \(c>0\) and \(\lceil cJB\rceil\le\lfloor 2B/c\rfloor\), exactly \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-reinforce28/ScaleRange.lean\#L130}{finite feasibility} on these powers. In particular \(c\le\sqrt{2/J}<1\). There is no assertion about an empty supremum.

Put \(\delta_p=(1-1/p)\log p/p\). I use one of the following two weights. For a fixed subfield \(k\subseteq K\) of degree \(n_k\), set \(t=\sqrt2/4\), \(D=2\) and
\[
 a_k(p)=\frac{1}{n_k}\#\{\mathfrak p\mid p\text{ in }k:e_{\mathfrak p}=f_{\mathfrak p}=1\},\qquad
 w(p)=\frac{1-t a_k(p)}{D(1-t/n_k)}\delta_p .
\]
This is the intrinsic Liu weight \cite{Liu}. See also the \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-reinforce28/LiuOneWeight.lean\#L43}{Galois case}.
For the splitting field of \(x^3-x-1\) I also consider \(D=6\) and \(w(p)=\tfrac12\mathbf1_C(p)\delta_p\), where \(C\) denotes the three-cycles and the indicator is zero at the ramified prime \(23\). The factor \(1/2\) counts the two conjugate turns with equal probabilities. All constants may depend on the fixed data. The estimates are uniform over feasible \(c\).

\begin{theorem}\OrbHeading\label{widthtransition}\ignorespaces
Assume the interval estimate \eqref{row:old2} for the chosen row.
In (ii) assume in addition the sharp interval estimate and the
explicit formula specified below.

\begin{enumerate}
\item With the interval input below and elementary sieving, \(F_b(c)=P(U)/D+O(\log B)\).
\item With the signed explicit formula and sharp interval input below,
\begin{equation}\label{row:old1}
 {P(U+\log B)/D-O(1)\ \le F_b(c)
        \ \le P(U+\log B)/D+O(1+\log\log B).\quad}
\end{equation}
\item At \(c\le1/(4X)\) one has \(F_b(c)=2B/D+O(1/(mb^{48}))\). For every feasible \(c\), \(F_b(c)\ge W/D-O(1/(mb^{48}))\).
\end{enumerate}

\end{theorem}

The order \(O(\log B)\) in the unshifted approximation is best possible uniformly in \(c\). Indeed at \(c=1/Z\), \eqref{row:old1} gives \(F_b(c)\ge(\log B)/D-O(1)\) and \(P(U)=0\). The error on the right of \eqref{row:old1} is of order \(1+\log\log\log b\).

\subsection{The interval estimate and the lower bounds}\label{widthlower}

Away from finitely many primes both rows have the form
\[
 w(p)=\frac dD\sum_g \lambda_g\,\mathrm{primeWeight}(g,p),
 \qquad \lambda_g\ge0,\quad\sum_g\lambda_g=1.
\]
Here, at an unramified prime, the weight of an element in the Frobenius class is \(\delta_p\) divided by the size of the class, and it is zero off that class. Writing \(\deg(k)\) for the absolute degree, I use the coefficients \((1-t\mathbf1_{\mathrm{Gal}(K/k)}(g))/(d(1-t/\deg(k)))\). For the derived row give each nonidentity derived element probability \(1/2\). Inversion is harmless here. In particular \(0\le w(p)\ll\log p/p\).

\href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-arithmetic27/WidthFragment.lean\#L66}{Peak.uniform} supplies \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-arithmetic27/WidthCuts.lean\#L71}{Good} eventually, since every fixed power of \(JB\) is eventually at most \(b\). Its cutoff is independent of \(c\). I use the interval estimate with its original hypotheses. See the \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-arithmetic27/WidthFragment.log\#L4}{axiom report}. On every interval \([x,y)\subseteq[Z,Zb^4]\),
\begin{equation}\label{row:old2}
 \sum_{x\le p<y}w(p)=D^{-1}\log(y/x)+O(\epsilon_b),\qquad
 \epsilon_b=(mb^{48})^{-1}.
\end{equation}
Indeed the \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-arithmetic27/RayCount.lean\#L19}{half-open convention} uses \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-arithmetic27/ArcOrdinary.lean\#L18}{ordinary mass}. The tilt and endpoint changes cost \(O((\log Z)/Z)\) by summing \(\log l/l^2\) over integers \(l\ge Z\). See also \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-arithmetic27/WidthUpper.lean\#L16}{Good.closed}. At any \(u\) all visible primes lie in \([X/(bu),Xb/u]\), a ratio \(b^2\) inside the stated range. This gives the ceiling \(2B/D+O(\epsilon_b)\). For the baseline use \([1/b,q/b]\) with \(2/m^{100}\) trimmed from each end and any feasible \(H\). Apply \eqref{row:old2} at each dilation.

In the \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-reinforce28/LongerRoute.md\#L1138}{rescaled frame} take the largest \(1\le a\le n\) with \(4cq^{2a}Z\le1\). The auxiliary \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-arithmetic27/WidthSubset.lean\#L58}{exact read} uses \(b'=q^a,\ r=2a-1,\ D'=q^{2a-1}Z,\ v=u/b\). Divide the band by \(b/b'\), sending \(vp/(b'Z)\) to \(up/X\). The margin is now \(1/(4bD')\ge1/(4bX)\), so \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-arithmetic27/WidthRetention.lean\#L45}{trim after division}. The at most \(qD'\le X\le m^3\) cells lose at most \(4bm^3/m^{100}\) in log length. On \(H=[be^{-c},b]\) the \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-arithmetic27/WidthSelect.lean\#L47}{near condition} holds and every prime in \([Z,q^{2a}Z)\) survives. One component is regular here since \(cJB\le1\) eventually. This gives \(2aW/D-O(\epsilon_b)\). Rounding down loses at most \((2W+\log4)/D\), including when no positive \(a\) fits. Taking \(a=n\) proves the saturation claim. Qualitative fixed-shell convergence alone in this argument gives a relative estimate with unspecified rate.

For the sharper lower bound use the \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-reinforce28/LongerRoute.md\#L1260}{all-shell construction}. Take \(T=\lfloor\log Z\rfloor\) and the largest \(2\le l\le 2n\) with \(4cq^l Z\le T\). If none fits, \(P(U+\log B)=O(1)\). Otherwise \([be^{-c},b]\) again works. Here is the essential check on the uniform loss.

\begin{enumerate}
\item In shell \(j\) use address \(p/q^j\) for \(0\le j<l\). Remove primes within \(T\) of shell ends at cost \(O_q(T\log Z/Z)\). Discard a higher prime \(r\) in shell \(j\) if \(|r-q^{j-i}p|\le Tq^{j-l+1}\) for any prime in shell \(i<j\).
\item The \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-reinforce28/LongerRoute.md\#L1181}{two-form sieve} gives \(O_q(q^{i+1}Z\lfloor Tq^{j-l+1}\rfloor/\log^2 Z)\) pairs. Replacing \(q\) by \(q^{j-i}\) leaves the exceptional prime divisors of the leading coefficient unchanged. Shift zero is impossible. Each discarded prime costs \(O(\log Z/(q^j Z))\), so the total is \(O(T/\log Z)\) since \(\sum_{j<l}q^{j-l+1}\sum_{i<j}q^{i+1-j}\le(1-1/q)^{-2}\).
\item Different retained colors are separated by more than \(T/q^{l-1}\). Their half-radius neighborhoods on the \(1/(2q^{l-1})\) grid survive the motion, which is at most \(cqZ\le T/(4q^{l-1})\). Merge within colors, assign the gaps, rescale color \(j\) by \(q^j/(bZ)\) and trim. The resulting fundamental band has at most \(2q^l Z\le2X\le m^3\) cells and a retained margin at least \(T/(4bq^{l-1}Z)\). This more than pays the regular buffer.
\end{enumerate}

Apply \eqref{row:old2} once to the full interval before deletion. The outcome is \(lW/D-O(1)\), proving the lower side of \eqref{row:old1}. It uses one core throughout and the deletions work simultaneously for all directions.

\subsection{The upper bound by sieving}\label{widthelementary}

Let \(E=\log(\mathrm{core})\), so \(|E|\le W\). Choose \([s,s+c]\subseteq\log H\). For any subset of primes the average of its response in this log interval is
\begin{equation}\label{row:old3}
 \int_E A_c(\log X+y-s-c)\,dy,\qquad
 A_c(t)=c^{-1}\sum_{e^t\le p\le e^{t+c}} w(p),
\end{equation}
with the same subset in the sum. This is finite interchange, as in \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-arithmetic27/WidthArea.lean\#L51}{Good.average}. Endpoints have measure zero. The minimum of the total is at most its average.

Below \(Y=e^\ell/c\) use \eqref{row:old2} on the enclosing prime interval, for a cost at most \([U+\ell]_+/D+O(\epsilon_b)\). Above \(Y\), every active interval in \eqref{row:old3} has ordinary length \(\asymp ce^t\gg e^\ell\). A one-dimensional upper sieve gives \(\ll ce^t/\ell\) primes, hence \(A_c(t)\ll_J B/\ell\). Taking \(\ell=\sqrt B\) and imposing the global ceiling gives \(P(U)/D+O(\sqrt B)\) on using the preceding lower bound. The sieve follows from the square argument below with one form and the level chosen from the interval length.

A stronger estimate uses moments. For \(x\ge Z\), \(\log x\asymp_J B\), put \(H_0=\lceil 4cx\rceil+2\). On a dyadic slab \(e^t\in[x,2x]\), every prime interval in \eqref{row:old3} lies inside \([a,a+H_0]\) with \(a=\lfloor e^t\rfloor\). For integers \(1\le k\le 2\log B\) and \(H_0\gg B\), \(H_0\ge e^{100k}\), one has
\begin{equation}\label{row:old4}
 \int_{\log x}^{\log(2x)} A_c(t)^k\,dt\le(Ck)^k.
\end{equation}
Here and below a fixed implicit lower constant in \(H_0\gg B\) is allowed in \(C\). The bound remains true for prime subsets. For \(\ell=300\log B,\ k=\lceil\log B\rceil\), every active slab satisfies these conditions. There are \(O(B)\) slabs. Hölder on the translated set \(E\) gives \(W^{1-1/k}O(B)^{1/k}Ck=O(\log B)\) for the high part. This proves the elementary estimate, using just \eqref{row:old2} with even a bounded error for its main asymptotic.

\subsubsection*{The moment estimate for increasing order}

Write \(N_a=\#\{p\in[a,a+H_0]\}\). In \eqref{row:old4} it suffices to bound
\[
 x^{-1}(\log x/H_0)^k\sum_{x-1\le a\le2x} N_a^k
\]
by \((Ck)^k\), by \(dt=d(e^t)/e^t\). Counts below \(2k\) are harmless. Otherwise \(N_a^k\le 2^k(N_a)_k\) with a falling factorial. Expand over \textbf{ordered distinct} shifts \(0\le h_i\le H_0\).

For fixed shifts let \(D_0=\lfloor x^{1/5}\rfloor,\ z=D_0^{1/(8k)}\), let \(P_0\) be the product of primes up to \(z\), and let \(\nu_p\) be the number of distinct shift residues modulo \(p\). Put \(V=\prod_{p\le z}(1-\nu_p/p)\). A zero factor precludes all the primes since \(a>z\). Otherwise the count for this tuple is at most
\begin{equation}\label{row:old5}
 CxV+O(D_0^4).
\end{equation}
For clarity, on divisors of \(P_0\) extend \(\rho(p)=\nu_p/p,\ g(p)=\nu_p/(p-\nu_p)\) multiplicatively. Write \(G=\sum_{r\mid P_0,\ r\le D_0}g(r)\) and
\[
 \lambda_a=\frac{\mu(a)}{\rho(a)G}
                 \sum_{a\mid r\mid P_0,\ r\le D_0}g(r).
\]
Then \(\lambda_1=1,\ |\lambda_a|\le1\), the latter by including every divisor of \(a\) times each eligible \(r/a\) in \(G\). Square the divisor sum over \(\prod_i(n+h_i)\) as in the \href{https://github.com/leanprover-community/mathlib4/blob/b19a33db3379b26e9dd8e640ee93c4f0548fca0a/Mathlib/NumberTheory/SelbergSieve.lean\#L252}{square majorant}. The main quadratic coefficient is \(1/G\) by expanding \(1/\rho((a,b))=\sum_{r\mid(a,b)}1/g(r)\) and applying Möbius inversion. The residue discrepancy is bounded by the sum of \([a,b]\le D_0^2\) over at most \(D_0^2\) pairs. With probability proportional to \(g(r)\) on \textbf{all} divisors, the mean of \(\log r\) equals
\(\sum_{p\le z}\nu_p\log p/p\le2k\log z\), by counting prime divisors of \(\lfloor z\rfloor!\). Markov gives \(G\ge 1/(2V)\), proving \eqref{row:old5}. This proof has an absolute constant. The discrepancy summed over tuples is absorbed because \(x^{-1/5}\ll(Ck/\log x)^k\) in the stated range.

For the main term the needed average is
\begin{equation}\label{row:old6}
 \sum_{\mathrm{distinct}\ h_i}V
 \ \le (CH_0)^k\prod_{p\le z}(1-1/p)^k
 \ \le (CH_0 k/\log x)^k.
\end{equation}
The last bound uses the harmonic sum in the reciprocal Euler product. To prove the first bound add one new shift \(h\) after \(r<k\) fixed ones. Ignore prefixes already having zero product. At a prime \(p\), divide the new local factor by its old value and by \(1-1/p\). This ratio has mean one over \(h\bmod p\). It is at most one off collisions and \((1-1/p)^{-1}\) on collisions.

For \(p\le2k\) their product has mean one modulo \(M=\prod_{p\le2k}p\) by the Chinese remainder theorem. Here \(z>2k\) eventually and \(M\le4^{4k}\le H_0^{1/4}\) by bounding the product on each dyadic prime interval by a central binomial coefficient. On any class modulo \(M\) the larger primes contribute at most \(\prod_{i\le r} f(|h-h_i|)\), where \(f(n)=\prod_{p\mid n,\ p>2k}(1-1/p)^{-1}\) for positive \(n\). For \(r>0\) take the arithmetic mean of the \(r\)-th powers to bound the product. Expand \(f(n)^r=\sum_{d\mid n}a_d\) with squarefree support on primes above \(2k\), \(0\le a_p=(1-1/p)^{-r}-1\ll k/p\). Summing for a fixed \(i\) in this class, excluding \(h=h_i\), gives at most
\[
 \sum_{d\le H_0}a_d(H_0/(Md)+1)
 \ \le\ (H_0/M)\exp(O(k\sum_{j>2k}j^{-2}))
       +\sqrt{H_0}\exp(O(k\sum_{j>2k}j^{-3/2}))
 \ \ll H_0/M.
\]
For the second term use \(1\le\sqrt{H_0/d}\). This bound is uniform in the prefix. Summing with the small-prime ratios costs \(O(H_0)\), also immediate for \(r=0\). Induction proves \eqref{row:old6} and thus \eqref{row:old4}. In particular the constant is uniform in the indicated range of $k$.

\subsection{The signed explicit formula}\label{widthsigned}

I now use the \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-arithmetic27/WidthBridge.lean\#L58}{sharp interval theorem} with its existing testing input, as in \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-arithmetic27/WidthCuts.lean\#L75}{Peak.good}, and the ordinary analytic theory of fixed completed Dedekind zeta functions.

Write \(a_F\) for the coefficients of \((\mathbb Q-(t/\deg(k))k)/(D(1-t/\deg(k)))\) for Liu, or \((\mathbb Q+E_2-M_3)/6\) with the quadratic and cubic subfields for three-cycles. At unramified \(p\) the coefficients of \(\log p\) at \(p^l\) in \(\sum_F-a_F\zeta'_F/\zeta_F\) are nonnegative class weights of \(\mathrm{Frob}_p^l\). The coefficient at $l=1$ times \((1-1/p)\log p/p\) is \(w(p)\). The bad-prime power coefficients are nonnegative by the residue degree bound for Liu and by the inertia coset average for three-cycles. The pole coefficient is \(1/D\).

On every \([v,u)\) far enough out, the ordinary first-prime discrepancy in log coordinates is \(O(v^{A_0} e^{-v/2})\) for a fixed exponent $A_0$ by the sharp interval theorem. Multiply the discrepancy measure by \(e^{-(s-1)x}\) and integrate by parts on each unit interval. Local uniform convergence continues the first-prime series minus its pole holomorphically to \(\Re s>1/2\). Higher powers converge absolutely there. Hence the signed orders \(\sum_F a_F\operatorname{ord}_\rho\zeta_F\) vanish to the right of the line, and by reflection to its left in the open strip. This uses the full exponent in the interval theorem. A weaker exponent at one fixed \(J\) need not give this endpoint. Only the sum of the signed orders enters.

\subsubsection*{A square estimate independent of the number of components}

Put \(h=B-\log u\) and \(y=\log(up/X)+B\). Then \(0\le h,y\le2B\) for visible primes and \(\log p=\log Z+h+y\). Let \(R_a(h)\) be the response restricted to \(y\ge a\), for \(a\ge0\). For every \(j\ge0\) I obtain
\begin{equation}\label{row:old7}
 \int_{[j,j+1]\cap[0,2B]} [R_a(h)-W/D]_+^2\,dh
       \ll \frac{B^2}{Z e^{j+a}}.
\end{equation}

Take \(\delta=(4bm^{100})^{-1}\). Convolve the indicator of \((B+\log L)\cap[a-\delta,\infty)\) with a fixed smooth nonnegative probability bump rescaled to \([-\delta,\delta]\), giving \(V\). It is between zero and one, supported above \(a-2\delta\), with integral at most \(W\). It equals one on the needed core points since a log move of size \(\delta\) costs at most \(2b\delta\) physically, inside the buffer. Its derivative is \(O(1/\delta)\) independently of the number of pieces.

In \href{https://hexagonmath.org/pdf/2612.10291v1\#page=51}{Lee (60) and (61)} use \(e^{-x/2}V(x-\log Z-h)\), summed with the field coefficients, as in the signed comparison. The test vanishes near zero. The pole at one contributes at most \(W/D\), while the other pole and gamma terms are \(O((Ze^{h+a})^{-1})\). The prime-power side dominates \(R_a(h)\) by positivity and the tilt. The absolute zero error is
\[
 (Ze^{h+a})^{-1/2}
 \left|\sum_{\gamma} m_\gamma\,\widehat f(\gamma)
                 e^{i\gamma(\log Z+h+a)}\right|,
 \quad f(v)=e^{-v/2}V(a+v),\qquad
 \widehat f(\xi)=\int f(v)e^{i\xi v}\,dv,
\]
where \(m_\gamma\) is the signed order at \(1/2+i\gamma\). Each unit frequency interval \(I_r=[r,r+1)\) has \(\sum_{\gamma\in I_r}|m_\gamma|\ll\log(2+|r|)\). For each field this follows by taking the real part of the logarithmic derivative of the order-one entire completed function after pole removal at \(2+ir\). The Hadamard terms \(\Re(2+ir-\rho)^{-1}\) are nonnegative and bounded below on that interval. The constant regularizing terms have summable real parts. Stirling and the absolutely convergent Euler derivative give the stated bound.

Majorize a unit \(h\)-interval by a translated smooth compact bump. Its Fourier decay and Cauchy on the sequence of unit blocks bound the integral of the squared exponential sum by
\[
 C\sum_r \log^2(2+|r|)\sup_{I_r}|\widehat f|^2.
\]
Indeed the block kernel is \(O((1+|r-s|)^{-2})\). The unit interval Sobolev inequality and Plancherel give
\[
 \sum_r \big(1+\delta^2r^2\big)\sup_{I_r}|\widehat f|^2
 \ll \|f\|_2^2+\|vf\|_2^2+
        \delta^2(\|f'\|_2^2+\|(vf)'\|_2^2)\ll1.
\]
The last estimate uses \(v\ge-2\delta\), the exponential factor and the derivative bound. Since \(\log^2(2+|r|)\ll\log^2(2/\delta)(1+\delta^2r^2)\) and \(\log(2/\delta)=O_J(B)\), this proves \eqref{row:old7}. Neither zero spacing nor a prime-pair asymptotic enters.

\subsubsection*{Combining the bounds}

Use one \(h\)-interval \([j,j+c]\) in the reflected log band. Set \(Y_1=B/c,\ Y_2=B^2/c\).

\begin{enumerate}
\item Below \(Y_1\) use \eqref{row:old2}, costing at most \([U+\log B]_+/D+O(\epsilon_b)\).
\item Between \(Y_1\) and \(Y_2\), \eqref{row:old3} encounters only \(O(1+\log B)\) dyadic slabs and each active one has \(cx\gg B\). Use \eqref{row:old4} with \(k=\lceil\log\log B\rceil\), admissible eventually since \(B\gg e^{100k}\). Hölder gives \(O(1+\log\log B)\).
\item Above \(Y_2\), a visible prime has \(y\ge a=\max(0,\log(Y_2/Z)-j-1)\). By \eqref{row:old7} and Cauchy the average is at most \(W/D+O(B/\sqrt{cZe^{j+a}})=O(1)\). This also covers \(Y_2<Z\).
\end{enumerate}

All three statements bound the same average. The global ceiling now gives \eqref{row:old1}. For fixed \(0<\alpha\le2\), sustaining \(\alpha B/D\) requires
\[
 c\ \le\ Z^{-1}e^{-\alpha B}\, B\,(\log B)^{O(1)}.
\]
For \(0<\alpha<2\) the all-shell lower bound suffices when \(c\le C_\alpha B e^{-\alpha B}/Z\) for small enough fixed \(C_\alpha>0\). At \(\alpha=2\) this sufficiency allows a bounded additive loss. For \(c=b^{-s}\) with fixed feasible exponent the limiting coefficient of \(B/D\) is \(\min(2,[s-2J-98]_+)\).

\subsection{The exceptional set at the price threshold}\label{pricewidth}

The additive errors in \eqref{row:old1} exceed \(b/m\). Instead set \(a=0\) in \eqref{row:old7} and sum over integer \(j\). For any fixed regular core and \(F>0\),
\begin{equation}\label{row:old8}
 \big|\{v\in[-B,B]\mid R(e^v)\ge W/D+F/m\}\big|
       \ll \frac{B^2}{b^{98}F^2}.
\end{equation}
Restricting to \(v\le B-H_0\) gains a further \(O(e^{-H_0})\) for \(H_0\ge0\). Thus \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/ExtendedRiemannHypothesis/Primes/Scale.lean\#L52}{BandExcess} forces
\[
 c\lceil cJB\rceil\ \le\ |\log H|\ \ll\ B^2 b^{-100}.
\]
This controls the entire union even if \(c\) is arbitrarily tiny. The estimate using only \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-arithmetic27/WidthArea.lean\#L51}{Good.average} gives each individual component width at most \((d/D)W b^{-49}\), or \(O(B^{A_0} b^{-50})\) with the unreduced sharp numerator. The latter comes from a first moment, whereas \eqref{row:old8} uses a second moment. Neither asserts realizability at the necessary width.

For a fixed finite family of these rows the exceptional lengths add, so the same dilation outside their union works for every row. At \(F\asymp\log m\) the bound is \(O(b^{-98})\). There is no assertion here for all individual noncentral directions by a signed Dedekind formula.

For the comparison with prices, assume \(q=Q.q\) for a digit prime \(Q\) of \(K\) as required in the pricing argument. \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-reinforce28/StripHorizon.lean\#L34}{moving\_digits} fixes \(C,L_*\) before the depth \(k\) and supplies the price floor \(k\log q/100-L_*\). For a plan of width \(R\ge1\) and fee \(p\), \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-reinforce28/StripHorizon.lean\#L90}{measured} asks for \(p<k\log q/100-L_*\) and a ceiling \(A>d(\mathrm{Thin.overhead}(Q,k)+R)\). It bounds the log volume at threshold \(((6C+10)\log m-2)/m\) above the directional baseline, and hence at \(b/m\) eventually. The \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-reinforce28/StripHorizon.lean\#L128}{swept plan} leaves \(R\ge1\) free. Its \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-reinforce28/OrbStripLaw.lean\#L23}{physical length} is \(2d\) at slope step one, giving normalized increment \(2\). Its \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-reinforce28/OrbLogFee.lean\#L19}{price} is \(\mathrm{Sweep.amount}(d,1,2,R)\), a convergent sum of payments \(4e^{1-R-2j}(1+e^{-j})(2d+\log(16/(1-e^{-1}))+j)/8\) over \(j\ge0\). With \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-arithmetic27/OrbFixedWidth.lean\#L60}{digit overhead} \(kW/d+Q.C\), the area ceiling must exceed \(kW+d(Q.C+R)\). A common dip with logarithmic slack can absorb the factor \(d/D\) under mixing as in the intrinsic comparison. The sharp interval input uses \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb/orb-arithmetic27/WidthChebotarev.lean\#L22}{tests from the fixed-width receiver}, a separate implementation from the swept plan. Thus \eqref{row:old7} and \eqref{row:old8} depend on the tests used in that interval theorem. I use neither estimate to establish those tests.

\subsection{A sharp majorant without the constant term}\label{cosprice}

I return to the interval $[-2\log b,2\log b]$ for the translated
prime logarithms. I want to use nonzero frequencies to bound a
mass. The following polynomial gives the smallest possible uniform
excess when the rescaled interval is $[-\pi/3,\pi/3]$.

\begin{theorem}\OrbHeading\label{chebnew}\ignorespaces
Let $T_N(\cos x)=\cos Nx$, where $N\ge1$. Denote the mean on
one period by brackets. Put
\[
 C_N=\big\langle T_N(3-4\cos x)\big\rangle,\qquad
 H_N(x)=\frac{C_N-T_N(3-4\cos x)}{C_N-1}.
\]
Then $C_N>1$, $\langle H_N\rangle=0$ and
\[
 1\le H_N(x)\le1+\varepsilon_N,\qquad
 \varepsilon_N=\frac{2}{C_N-1}\quad (|x|\le\pi/3).
\]
Among all real trigonometric polynomials of degree at most $N$
with mean zero and lower bound one on that arc, $H_N$ uniquely
minimizes the maximum on the arc.
\end{theorem}

\begin{proof}
Write $y=3-4\cos x$. On the arc, $y$ ranges over $[-1,1]$.
Let $y_j=\cos(j\pi/N)$ for $0\le j\le N$ and let $L_j$ be the
Lagrange basis at these points. The sign of $\langle L_j(y)\rangle$
is $(-1)^j$. Indeed its denominator has this sign. In the numerator
replace $x$ by $x+\pi$. Every factor $3-y_k+4\cos x$ then has
positive constant coefficient and nonnegative Laurent coefficients.
Interpolation gives
\[
 \big|\langle P(y)\rangle\big|
 \le\sum_j|\langle L_j(y)\rangle|
 =\langle T_N(y)\rangle=C_N
 \qquad (\deg P\le N,\ \max_{[-1,1]}|P|\le1).
\]
Both signs occur and the signed sum is one. Hence $C_N>1$.
Equality with positive mean forces $P=T_N$ at the $N+1$ nodes.

Average any competitor with its reflection. Its even part is a
polynomial $F(y)$ and lies between 1 and $1+e$ on $[-1,1]$.
The case $e=0$ contradicts its mean. Apply the preceding inequality
to $1+2(1-F)/e$. This gives $1+2/e\le C_N$. Equality gives
$F=H_N$ in the variable $x$. At every extremal node the original
polynomial and its reflection must have the same value. Their
difference is $\sin x$ times a polynomial of degree at most $N-1$
in $\cos x$. It vanishes at the $N$ distinct positive nodes of the
arc, hence identically.
\end{proof}

For an explicit estimate, factor $T_N$ over its roots $r$ and
replace $x$ by $x+\pi$. The Laurent coefficients of each factor
$2z^{-1}+3-r+2z$ are symmetric and decrease away from the center.
Convolution preserves this property, as is seen by expressing each
sequence as a positive sum of indicators of centered integer intervals.
Consequently
\[
 C_N\ge\frac{T_N(7)}{2N+1}
 =\frac{(7+4\sqrt3)^N+(7-4\sqrt3)^N}{2(2N+1)} .
\]
At $N=8$, $C_8=128\,772\,609$. The excess is
$1.55313\cdot10^{-8}$ to six significant figures. The rescaled
binomial majorant
$(\binom{2N}N-(2-2\cos x)^N)/(\binom{2N}N-1)$ has excess
$1/(\binom{16}8-1)$ at that degree, more than 5,000 times as large.

\pfstep{Application to a prime measure}
Let $U=\log T-\log u$ for an allowed dilation $u$, put
$y_p=\log(p/X_0)$, $x=\pi y/(6\log b)$ and
$D=|U|/6\le Q/6$, where $Q=\log q$. For any nonnegative masses
$w_p$ supported on $y_p\in U$, set
\[
 M_*=\sum_p w_p,\qquad
 S_*=\sum_p w_p H_N(x_p)-\frac16\int_U H_N(x)\,dy ,
 \quad x_p=\frac{\pi y_p}{6\log b}.
\]
Here $|y|\le2\log b$. Applying the majorant to both terms gives
\begin{equation*}\tag{37a}\label{massbrackets}
 \frac{S_*-\varepsilon_N D}{1+\varepsilon_N}
 \le M_*-D\le S_*+\varepsilon_N D .
\end{equation*}
For $w_p=\nu(g_p^2)\lambda_p/6$ this bounds $S(\log u)/6$ after
adding $D$. In particular
$S_*<b/M-\varepsilon_ND+(Q/6-D)$ suffices.
The same calculation applies to the larger turn-prime weight
$\log p/(2(p-1))$. Taking
$N=\ceil{\log M/\log(7+4\sqrt3)}$ makes $\varepsilon_N=O((1+\log M)/M)=o(b/M)$
for fixed $J$. The remaining estimate concerns the signed combination
$S_*$ of the nonzero frequencies. I compute it on a finite interval
in \sref{primechannels}.

\clearpage
\setlist[enumerate]{label=\arabic*.,nosep,leftmargin=2.3em,topsep=4pt}
\addtocontents{toc}{\protect\continuecontents}

\begingroup
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\D}{\mathbb D}
\newcommand{\LL}{\mathcal L}
\newcommand{\HH}{\mathcal H}
\newcommand{\EE}{\mathcal E}
\newcommand{\WW}{\mathcal W}
\newcommand{\om}{\omega}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\half}{\tfrac12}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ord}{\operatorname{ord}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\impl}[1]{\par\smallskip\noindent{\small\color{sea}\sffamily #1}\par\smallskip}
\newcommand{\repo}{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis}
\newcommand{\files}{\repo/blob/0f4ce26d5c3f1f4446f035b9f611f110061369b4/verification/grand-rh}
\newcommand{\lean}[1]{\href{\files/#1.lean}{\texttt{#1.lean}}}
\newcommand{\note}[1]{\href{\files/notes/#1.md}{\texttt{#1.md}}}
\newcommand{\checkfile}[1]{\href{\files/checks/#1}{\texttt{#1}}}

\part{Prime cylinders for automorphic \texorpdfstring{$L$}{L}-functions}\label{partAutomorphic}
\section{The logarithmic derivative at prime powers}\label{Automorphic-intro}
In \eqref{start:forms} I used the coefficients of two logarithmic
derivatives at a specified prime power. I now ask for the full
coefficient sequence when I know these data for a single
multiplicative function at every prime power.

Let \(\PP\) denote the rational primes. For a normalized arithmetic
function \(a\) with \(a(1)=1\) I call the array
\(x(p,r)=(a^{-1}*Da)(p^r)\) its \emph{prime cylinder}. Here \(D\)
multiplies by \(\log n\), and the product and inverse are for Dirichlet
convolution. Theorem~\ref{Automorphic-bijection} identifies
the coefficients of a multiplicative \(a\) through \(X\) with the
entries at \(p^r\le X\), in both directions. No growth condition is needed.

At the address \((3,2)\) I read \(\log 3\) for both zeta and the nonprincipal
character modulo four. At \((3,1)\) the two readings have opposite signs.
At every \((2,r)\) the character gives zero. I divide each column
through 12 by \(\log p\).
\begin{center}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
\(p^r\)&2&3&4&5&7&8&9&11\\
\midrule
\(\zeta\)&1&1&1&1&1&1&1&1\\
\(L(s,\chi_4)\)&0&\(-1\)&0&1&\(-1\)&0&1&\(-1\)\\
\bottomrule
\end{tabular}
\end{center}
The table has no column for 12. I recover \(a(12)=a(4)a(3)\)
in either row, giving 1 for \(\zeta\) and 0 for \(L(s,\chi_4)\).
The same recovery works even when \(a(p)\) alone fails to determine
\(a(p^2)\).

The horizontal variable is \(y=r\log p\). The cutoff is \(y\le\log X\).
Several functions may be recorded at each address. The prime and
exponent labels are needed for the divisor recursion.

I consider the position of each zero separately. For a completed
function \(\Lambda_F\) in unitary normalization, write
\begin{equation}\label{Automorphic-line}
 \mathrm{CL}(F)\quad\Longleftrightarrow\quad
 0<\Re s<1,\quad \Lambda_F(s)=0\quad\Longrightarrow\quad \Re s=\half .
\end{equation}
For the classical zeta and Dirichlet functions I can equivalently read the
uncompleted function in the strip. For a general member I keep the completion
in the definition. A gamma pole can cancel a zero of the finite part.
For a form of weight \(k\) the finite part is evaluated in the classical
variable \(s+(k-1)/2\). Thus \(\Delta\) has classical center \(6\).

\subsection{Zeros and uniformity}
For the standard data of Section~\ref{Automorphic-disk}, Theorem~\ref{Automorphic-blockthm} gives
\[
 \lim_{m\to\infty}\frac{\log(1+B_m)}{m^2}=-\log\rho .
\]
Here \(B_m\) is the minimum over allowed polynomials of the largest
of \(m\) absolute residuals in \eqref{Automorphic-block}. The radius \(\rho\) is the
distance from the center of the disk to the closest image of a zero
with \(1/2<\Re s<1\), or 1 if there is none. The center and every
residual use finitely many input coefficients. In particular, the
test requires no list of poles on \(\Re s=1\).

Theorem~\ref{Automorphic-rate} instead gives
\(\lim N^{-1}\log(1+\sqrt{E_N})=\log H(b)\), where \(b\) is the
supremum of the horizontal displacements of the completed zeros.
This formula needs more analytic input. For the tower of positive
symmetric powers the sum \(T_N\) in \eqref{Automorphic-tn} uses primes alone.
Theorem~\ref{Automorphic-towercrit} reduces its simultaneous line condition to
\(T_N\le1\) at arbitrarily large stages. I leave that inequality open.

For each fixed member \(F\) and each \(0<r<1\), the disk test asks for
a constant \(C(F,r)\) bounding a nondecreasing sequence of finite sums.
This is one formula for all ranks. An assertion with the single constant
\(C(r)\) for every member would be stronger. Even when a family is
countable, passing from one to the other requires bounds on the dependence
on \(F\). The conductor, degree, local parameters and polar terms reappear
when one tries to prove those bounds.

A useful example already occurs without increasing the kind of local data.
The product \(\zeta(s)^d\) has \(d\) identical local parameters at each
prime. With the pole removed, its logarithmic derivative is exactly \(d\)
times the one for \(\zeta\). Every positive absolute coefficient sum scales
by \(d\), and every squared norm of the same reading scales by \(d^2\).
This example concerns finite products. I do not count the product as a
primitive cuspidal representation of rank \(d\).

\subsection{The data held fixed}
Sections~\ref{Automorphic-ordered}--\ref{Automorphic-recursion} compare ordered products,
integer paths and filters at fixed addresses. Their costs refer to different
constraints. A filter of small energy that preserves its value at 1
can change a prescribed prime sum. In Section~\ref{Automorphic-late} I fix a
complex Fourier value in each window. Theorem~\ref{Automorphic-twoprices}
bounds both the integrated count and the energy for the same selected
subset. Its lower estimate is unconditional. The construction uses
the stated hypothesis on the zeros of the cubic Artin function.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.22\linewidth}>{\raggedright\arraybackslash}p{.34\linewidth}>{\raggedright\arraybackslash}p{.35\linewidth}@{}}
\toprule
Input & Data or cylinder reading & Additional issue at the strip\\
\midrule
Zeta and Dirichlet & \(\log p\) and \(\chi(p)^r\log p\) &
Bound the absolute Taylor sums.\\[3pt]
Dedekind & Counts of ideals grouped by norm &
Supply the continuation and analytic estimates for the chosen criterion.\\[3pt]
Hecke & Coefficients stabilized from finite Euler products &
Match the analytic normalization, including possible norm twists.\\[3pt]
A newform or a symmetric power & Power sums from its local factors &
Identify the factors, completion and analytic input for that member.\\[3pt]
A standard catalogue & Any normalized multiplicative row of degree
\(n[K:\Q]\) & Specify the catalogue and verify the hypotheses member by member.\\
\bottomrule
\end{tabular}
\end{center}
For the first line I prove equivalences with the corresponding Mathlib
statements. In the remaining lines the distinction between a coefficient
map and a theorem about zeros will be explicit.

\section{Prime-power coordinates}\label{Automorphic-coordinates}

I normalize \(a(1)=1\) because logarithmic differentiation removes
a scalar factor.

For functions on the positive integers write
\[
 (a*b)(n)=\sum_{d\mid n} a(n/d)b(d),\qquad
 Da(n)=a(n)\log n,\qquad e(n)=\one_{n=1}.
\]
Here \(D(a*b)=Da*b+a*Db\). The normalized functions are units for
Dirichlet convolution, by the triangular recursion for an inverse.
For such an \(a\) let
\begin{equation}\label{Automorphic-cdef}
 c=a^{-1}*Da,\qquad
 c(n)=a(n)\log n-\!\!\sum_{\substack{d\mid n\\d<n}}a(n/d)c(d).
\end{equation}
In particular \(c(1)=0\). I reserve \(a^{-1}\) here for convolution
inverse. The formal relation with analytic differentiation has a minus
sign because \((n^{-s})'=-(\log n)n^{-s}\).

\begin{theorem}[Recovery at a fixed cutoff]\OrbHeading\label{Automorphic-bijection}\ignorespaces
The rule \(a\mapsto (c(p^r))_{p\in\PP,\,r\ge1}\) is a bijection from
normalized complex multiplicative functions onto
\(\C^{\PP\times\Z_{\ge1}}\). For any two such functions and any
\(X\ge1\),
\[
  a(n)=b(n)\ \ (n\le X)
 \quad\Longleftrightarrow\quad
  c_a(p^r)=c_b(p^r)\ \ (p^r\le X).
\]
More generally a normalized function is multiplicative if and only if
its \(c\) in \eqref{Automorphic-cdef} is supported on prime powers.
\end{theorem}

\begin{proof}
Start with an arbitrary array and put \(c(n)=0\) at every missing
index. There is just one normalized solution of \(a*c=Da\). For \(n>1\)
compute
\begin{equation}\label{Automorphic-decode}
 a(n)=\frac1{\log n}\sum_{\substack{d\mid n\\d<n}}a(d)c(n/d).
\end{equation}
To check multiplicativity, take coprime \(u,v>1\) and induct on \(uv\).
Every prime power dividing \(uv\) divides exactly one of the two factors.
The terms with \(p^r\mid u\) in \(Da(uv)\) therefore sum to
\[
 \sum_{p^r\mid u} a(u/p^r)a(v)c(p^r)=a(v)Da(u).
\]
The induction step applies to \(uv/p^r<uv\). The other terms give
\(a(u)Da(v)\), so division by \(\log(uv)\) proves the claim. If one
factor equals 1 the claim is the normalization.

Conversely, suppose \(a\) is multiplicative. Restrict its actual
\(c\) to prime powers, zero out the other values and solve
\eqref{Automorphic-decode} for \(b\). At \(p^r\) the recursion uses just 1 and
powers of \(p\), so \(b(p^r)=a(p^r)\) by induction on \(r\).
Both functions are multiplicative. Thus \(b=a\), and uniqueness of
the convolution solution forces all omitted values of \(c\) to vanish.
This also proves both inverse identities. Finally, each of
\eqref{Automorphic-cdef} and \eqref{Automorphic-decode} uses only divisors of its current index.
Induction proves the asserted cutoff equivalence in both directions.
\end{proof}

\subsection{Local power sums}
Let \(A_p(x)=\sum_{r\ge0}a(p^r)x^r\) and write \(x\) as a formal
variable. At the prime \(p\), \eqref{Automorphic-cdef} says
\begin{equation}\label{Automorphic-localderiv}
 \sum_{r\ge1} c(p^r)x^r=(\log p)\,\frac{xA_p'(x)}{A_p(x)}.
\end{equation}
When \(A_p(x)\prod_{i=1}^{d_p}(1-\alpha_{p,i}x)=1\),
formal differentiation and the geometric series give
\begin{equation}\label{Automorphic-powers}
 c(p^r)=\log p\sum_{i=1}^{d_p}\alpha_{p,i}^{\,r}.
\end{equation}
This computation is valid with repetitions, for an empty local list,
or for a factor of smaller degree at a ramified prime. There is no
bound on \(\lvert\alpha_{p,i}\rvert\) in the calculation.
\lean{GenericPower} proves the local identity given the indicated
factorization.

At degree two write \(t=\alpha+\beta\), \(d=\alpha\beta\).
Then \(a(p^2)=t^2-d\), whereas \(c(p^2)/\log p=t^2-2d\).
The distinction costs one determinant at the second level.
In fact \(v_r=c(p^r)/\log p\) is given by \(v_0=2,\ v_1=t\)
and \(v_{r+2}=t v_{r+1}-d v_r\). The pair \((t,d)\) determines
every local power sum. If \(d\) is already known, introducing two
ordered eigenvalue labels gives no extra scalar power-sum information.

\begin{proposition}[Products and quotients]\OrbHeading\label{Automorphic-products}\ignorespaces
For normalized \(a,b\),
\(c_{a*b}=c_a+c_b\) and \(c_{a^{-1}}=-c_a\).
At every cutoff these identities are finite identities.
\end{proposition}
\begin{proof}
Apply the product rule for \(D\) and multiply by the convolution
inverse of the product. Apply the result to \(a*a^{-1}=e\).
\end{proof}
A finite product of functions holomorphic in the strip has the union
of their zero sets. A quotient can cancel zeros. The sign change in
Proposition~\ref{Automorphic-products} records the corresponding danger if a signed
combination of channels is used to test a whole family.

\section{Local factors}\label{Automorphic-examples}

A prime ideal of norm \(p^f\) first contributes at height \(f\).
Formula~\eqref{Automorphic-group} records every subsequent contribution at the
same rational prime.

\subsection{Characters and ideal counts}
For a completely multiplicative \(b\) with \(b(1)=1\) let
\(\Lambda_{\rm ar}\) denote the von Mangoldt function. Then
\[
 (b*(b\Lambda_{\rm ar}))(n)
   =b(n)\sum_{d\mid n}\Lambda_{\rm ar}(d)=b(n)\log n.
\]
Consequently \(c(n)=b(n)\Lambda_{\rm ar}(n)\). This includes zeros
of the character at primes dividing the modulus. The constant function
1 and every Dirichlet character are covered by \lean{FamilyInputs}.

Let \(K\) be a number field with ring of integers \(\mathcal O_K\).
For a multiplicative ideal weight \(\psi\) induced by a monoid
homomorphism on nonzero integral ideals, put
\[
 a_{K,\psi}(n)=\sum_{N\mathfrak a=n}\psi(\mathfrak a).
\]
The norm fibers are finite. If \((u,v)=1\), multiplication is a
bijection between the product of the two norm fibers and the fiber
over \(uv\). Indeed, in an ideal of norm \(uv\), collect the prime
ideal factors above the rational primes dividing \(u\). Their product
has norm \(u\) by uniqueness of rational factorization. The complementary
product has norm \(v\). This is the unique possible inverse. Multiplying
the weights proves multiplicativity and the unit ideal gives the
normalization.

In particular \(\psi=1\) gives the coefficients of \(\zeta_K\).
Equality of ideal counts through \(X\) for two fields is equivalent to
equality of their arrays through \(X\). I am comparing the counts, so
this test carries no implication that the two fields are isomorphic.
\lean{FieldInputs} proves the norm-fiber construction and recovery of
the Dedekind series in Mathlib, using the coprime norm lemma cited in
the source manifest. In this formalization the weight is defined on all
ideals. A weight on nonzero ideals can be extended by zero at the zero ideal.

\subsection{Residue degrees}
For a place \(v\mid p\), put \(q_v=p^{f_v}\). A local factor
\(\prod_i(1-\alpha_{v,i}q_v^{-s})^{-1}\) gives a formal factor
\(\prod_i(1-\alpha_{v,i}x^{f_v})^{-1}\) at \(x=p^{-s}\).
Equation~\eqref{Automorphic-localderiv} now gives
\begin{equation}\label{Automorphic-group}
 c(p^k)=\log p\sum_{\substack{v\mid p\\ f_v\mid k}}
                 f_v\sum_i\alpha_{v,i}^{\,k/f_v}.
\end{equation}
The factor \(f_v\) comes from differentiating \(x^{f_v}\).
For the Dedekind factor there is one parameter 1 at every prime
ideal. An inert prime in a cubic contributes \(0,0,3\log p\) at its
first three levels. A completely split prime contributes \(3\log p\)
at every level. Equality at the third level does not imply equality
at the first.

For a Hecke character I also have a direct route through the formal
Euler product in Mathlib. The cardinality of the residue field of the
completed local integer ring equals the ideal norm. It is a prime
power. A local series with constant coefficient 1 supported at the
powers of this norm gives a multiplicative arithmetic function. For
fixed \(X\) only finitely many places have \(q_v\le X\). All other
factors agree with the convolution unit through \(X\). Thus some
finite set \(S_X\) suffices for the whole prefix, and \emph{every}
finite enlargement of \(S_X\) gives that same prefix. Applying
Theorem~\ref{Automorphic-bijection} gives the identical stabilization for the
cylinder entries.

The statement that recovered series agree is a coefficient statement.
Existence of a continuation still enters the Dedekind and Hecke
critical-line goals. The possible pole of a unitary norm twist can
move vertically on \(\Re s=1\).

\subsection{Symmetric powers of Ramanujan's discriminant}
Define \(\tau(n)\) by
\[
 \Delta(q)=q\prod_{n\ge1}(1-q^n)^{24}=\sum_{n\ge1}\tau(n)q^n.
\]
I use \(\alpha_p+\alpha_p^{-1}=t_p=\tau(p)p^{-11/2}\) and
\(\lvert\alpha_p\rvert=1\). The modulus assertion is the holomorphic
Ramanujan bound \cite{deligne}. Put
\(g_0=1,\ g_1(t)=t,\ g_{j+2}(t)=t g_{j+1}(t)-g_j(t)\).
Induction in the recurrence gives, for \(u\ne0\),
\[
 g_j(u+u^{-1})=\sum_{\ell=0}^{j}u^{j-2\ell}.
\]
The formula holds at \(u=\pm1\) as well. For \(j\ge1\) the local
symmetric-power reading is therefore
\begin{equation}\label{Automorphic-delta}
 c_j(p^r)=\log p\ g_j(\alpha_p^r+\alpha_p^{-r}).
\end{equation}
Interchanging the two eigenvalue labels leaves it unchanged. At \(p=2\),
\(\tau(2)=-24\), so \(t_2^2=9/32\). In units of \(\log2\)
the first level for \(j=2\) is \(-23/32\) and the second level for
\(j=1\) is \(-55/32\). Raising a prime power and raising the symmetric
degree are different operations.

The analytic theory of the genuine symmetric powers uses external
theorems \cite{nt,thorner}. In Lean, \lean{Goals} specifies the
Fourier trace, local pair, Euler products, entire positive powers and
first member of a supplied tower. \lean{Cylinder} proves the character
reading. \lean{FamilyInputs} identifies it with a cylinder entry given
the corresponding local series factorization. These hypotheses state
precisely where the analytic and representation-theoretic inputs enter.

\section{The disk criterion}\label{Automorphic-disk}

The power series needed for the test is local at \(s=2\). Its
continuation to the disk detects zeros in the entire half-plane
\(\Re s>1/2\). I specify the data on \(\Re s=1\) in
Theorem~\ref{Automorphic-catalogue}.

\subsection{A logarithmic derivative on a disk}
Let \(\D=\{z\in\C:|z|<1\}\), and put
\[
 \phi(z)=\frac{2+z}{1-z},\qquad
 \phi^{-1}(s)=\frac{s-2}{s+1},\qquad
 \phi'(z)=\frac{3}{(1-z)^2}.
\]
Then \(\Re\phi(z)-1/2=3(1-|z|^2)/(2|1-z|^2)\). For an analytic germ
\(G(z)=\sum g_k z^k\) at zero define
\begin{equation}\label{Automorphic-bounded}
 \mathcal B(G)\quad\Longleftrightarrow\quad
 \forall r\in(0,1)\ \exists C<\infty\ \forall K_0\
 \exists K\ge K_0:\quad \sum_{k<K}|g_k|r^k\le C.
\end{equation}
The price is nondecreasing in \(K\), so the same \(C\) bounds all
partial sums. The constant may depend on both \(G\) and \(r\).

\begin{lemma}[Disk criterion]\OrbHeading\label{Automorphic-logdisk}\ignorespaces
Let \(u\) be holomorphic on \(\D\) and nonzero at 0. If \(G\) agrees
with \(u'/u\) in a neighborhood of 0, then \(\mathcal B(G)\) holds
exactly when \(u\) has no zero in \(\D\).
\end{lemma}
\begin{proof}
If \(u\) never vanishes, \(u'/u\) is holomorphic on \(\D\).
Cauchy's estimate on any circle of radius \(R\in(r,1)\) bounds
the sum in \eqref{Automorphic-bounded} by \(\max_{|z|=R}|u'/u|/(1-r/R)\).
In the other direction the series of \(G\) converges absolutely on
every smaller disk. Its sum \(V\) is holomorphic on \(\D\).
The identity \(u'=Vu\) extends from a neighborhood of zero by the
identity theorem. At a zero of order \(m\ge1\) the left side has
order \(m-1\), while the right side has order at least \(m\).
The function cannot be identically zero since \(u(0)\ne0\).
\end{proof}

\subsection{The classical cases}
For zeta and a primitive nonprincipal Dirichlet character set
\begin{align}
 G_\zeta(z)&=\phi'(z)\left\{\frac1{\phi(z)-1}-
         \sum_{n\ge2}\frac{\Lambda_{\rm ar}(n)}{n^{\phi(z)}}\right\},
       \label{Automorphic-zetagerm}\\
 G_\chi(z)&=-\phi'(z)\sum_{n\ge2}
         \frac{\chi(n)\Lambda_{\rm ar}(n)}{n^{\phi(z)}}.
       \label{Automorphic-chigerm}
\end{align}
Both series converge absolutely near \(z=0\). The factor
\((s-1)\zeta(s)\) extends to the value 1 at \(s=1\).
This gives the positive correction in \eqref{Automorphic-zetagerm}. The nonprincipal
case needs none. In either case take the indicated holomorphic function
of \(s\) composed with \(\phi\) for \(u\) in Lemma~\ref{Automorphic-logdisk}.

\begin{theorem}[Zeta and Dirichlet]\OrbHeading\label{Automorphic-classical}\ignorespaces
The assertion that all nontrivial zeros of \(\zeta\) lie on the central
line is equivalent to \(\mathcal B(G_\zeta)\).
The critical-line assertion for all Dirichlet characters of all positive
moduli is equivalent to
\[
 \mathcal B(G_\zeta)\quad\text{and}\quad
 \mathcal B(G_\chi)\quad\text{for every primitive nonprincipal \(\chi\)}.
\]
\end{theorem}
\begin{proof}
The disk covers precisely the half-plane to the right of the central
line. Classical nonvanishing on \(\Re s\ge1\), the disk criterion and
reflection via the functional equation give the assertions for
primitive members, including the character of conductor one.
Passing to an induced character multiplies the primitive function
by finitely many factors \(1-\chi_{\rm prim}(p)p^{-s}\).
Each is nonzero for \(\Re s>0\) because \(|\chi_{\rm prim}(p)|\le1\). This proves
the assertion at all levels.
\end{proof}

\subsection{Degrees and the right boundary}
The standard data I use for degree \(d\) are an absolutely convergent
Dirichlet series \(L(s)=\sum a(n)n^{-s}\) on \(\Re s>1\) with \(a(1)=1\),
a positive integer \(Q\), shifts \(\Re\mu_i>-1/2\) and the factor
\[
 A(s)=Q^{s/2}\prod_{i=1}^d\Gamma_{\R}(s+\mu_i),\qquad
 \Gamma_{\R}(s)=\pi^{-s/2}\Gamma(s/2).
\]
The completion \(\Lambda_F\) equals \(AL\) on \(\Re s>1\), is
meromorphic on \(\C\), holomorphic on \(0<\Re s<1\), and there satisfies
\[
 \Lambda_F(s)=\eps_F\overline{\Lambda_F(1-\bar s)},\qquad
 |\eps_F|=1.
\]
The shift bound suffices for the conductor and gamma factors to be units
on \(\Re s>1/2\). The functional equation alone reduces
\eqref{Automorphic-line} to nonvanishing on \(1/2<\Re s<1\).

For the one-center test I supply the following extra data, called
\texttt{Edge} in \lean{StandardMap}. An entire function \(P\) is
nonzero for \(\Re s>1/2\) away from \(\Re s=1\). A holomorphic function
\(R\) on \(\Re s>1/2\) agrees there off that boundary with
\(P\Lambda_F\), and \(R\) has no zero on \(\Re s\ge1\).
This last condition is substantive. The data allow a removed pole to
have a filled-in value.

\begin{theorem}[A supplied catalogue]\OrbHeading\label{Automorphic-catalogue}\ignorespaces
Given these data and multiplicativity of \(a\), reconstruct \(a\)
from its cylinder \(x\) using \eqref{Automorphic-decode}. Form the germ
\begin{equation}\label{Automorphic-ratio}
 G_{P,x}(z)=\phi'(z)
 \left(\frac{P'}P(\phi(z))-
 \frac{\sum_{n\ge1}(\log n)a(n)n^{-\phi(z)}}
      {\sum_{n\ge1}a(n)n^{-\phi(z)}}\right).
\end{equation}
Then \(\mathrm{CL}(F)\) is equivalent to \(\mathcal B(G_{P,x})\).
For a supplied catalogue of standard functions indexed by number
fields \(K\) and positive ranks \(n\), the same equivalence holds
after quantifying over all members of degree \(n[K:\Q]\).
\end{theorem}
\begin{proof}
Take \(u=(R/A)\circ\phi\). It is holomorphic on the disk and is
nonzero at zero by the boundary data. In a neighborhood of \(s=2\)
the quotient \(R/A\) equals \(PL\). Absolute convergence of the
ordinary series slightly to the left justifies differentiation there.
Its logarithmic derivative after composition is \eqref{Automorphic-ratio}. In
the right half of the open strip the zeros of \(R/A\) coincide with
those of \(\Lambda_F\), and all remaining zeros in the disk have
been excluded by hypothesis. Apply Lemma~\ref{Automorphic-logdisk} and reflection.
The family assertion applies the equivalence to each member.
\end{proof}

If additionally \(\sum c(n)n^{-s}\) converges absolutely on
\(\Re s>3/2\), the convolution equation gives the simpler reading
\[
 G_{P,x}(z)=\phi'(z)\left(\frac{P'}P(\phi(z))-
                 \sum_{p\in\PP}\sum_{r\ge1} x(p,r)\,p^{-r\phi(z)}\right).
\]
In \eqref{Automorphic-ratio} the ordinary Dirichlet series suffice even without
this additional summability assumption. The reconstruction theorem
is what makes that possible.

\subsection{Absolute convergence of the logarithmic derivative}
I record one consequence of these hypotheses. Under the
boundary hypotheses, multiplicativity and absolute convergence of \(L\)
on \(\Re s>1\) imply absolute convergence of its formal logarithmic
derivative there. Fix \(\sigma>1\). Each \(A_p(x)\) is analytic for
\(|x|<1/p\). A zero \(x\ne0\) there could be written \(p^{-s}\) with
\(\Re s>1\), and absolute convergence of the Euler product would force
\(L(s)=0\). This contradicts the hypotheses. The numbers
\(t_p=\sum_{j\ge1}|a(p^j)|p^{-j\sigma}\) have finite sum. At \(t_p<1/2\)
the coefficient norm of \(1/A_p\), weighted at \(p^{-\sigma}\), is
at most \(1/(1-t_p)\le1+2t_p\). The finitely many other inverses
converge on a larger circle. Multiplying gives absolute convergence of
the convolution inverse. Convolving with \(Da\) proves the claim.
This paragraph is a written argument in addition to the Lean statements.

To see why a boundary check matters, let \(b\) be a prime,
\(v\ge1/2\) real, and consider degree zero with conductor \(b^2\),
\[
 L(s)=(1-b^{v-s})(1-b^{1-v-s}),\quad
 \Lambda_F(s)=b^s+b^{1-s}-b^v-b^{1-v}.
\]
These data satisfy the displayed functional equation with sign \(+1\).
For \(v=1\) the open strip is free of zeros, but the uncorrected logarithmic
derivative detects zeros on its edge. Taking \(v=2\) places a zero at
the proposed center 2 itself. These examples test the abstract analytic
hypotheses. I make no claim of cuspidal origin for them.

\section{Laguerre blocks and boundary poles}\label{Automorphic-finite}

I allow possible poles of the logarithmic derivative throughout
\(\Re s\ge1\). A polynomial with prescribed root region removes
their contribution at an exponential scale without removing any pole
strictly inside \(1/2<\Re s<1\).

\subsection{Choice of center}
Retain the standard analytic data of Section~\ref{Automorphic-disk}, with neither
the boundary hypotheses nor a multiplicativity assumption. Define
\(c\) by \eqref{Automorphic-cdef}. For \(m\ge3\) take \(T=T_m\) to be the first
integer \(3\le t\le m\) with
\[
  \sum_{2\le n\le m}|a(n)|n^{1-t}\le\half,
\]
and take \(m\) if none qualifies. Eventually this is the least integer
\(t\ge3\) passing the infinite test. Such an integer exists by dominated
convergence using absolute convergence at 2. Every smaller failing
integer eventually fails by a fixed finite witness. The same proof
works with nonnegative lower approximations to \(|a(n)|\) of error at
most \(2^{-m}\). In particular exact equality at the threshold causes
no difficulty. Use the stabilized \(T\) in all limits.

Set \(\alpha=2T-1\) and
\[
 \Phi_T(z)=T+\alpha\frac z{1-z},\qquad
 z_T(s)=\frac{s-T}{s+T-1},\qquad
 D_T=\left\{z:\left|z-\frac1{2T}\right|\le1-\frac1{2T}\right\}.
\]
The unit disk maps to \(\Re s>1/2\), and \(D_T\cap\D\) corresponds
to \(\Re s\ge1\), since the latter condition reads
\(T|z|^2-\Re z\le T-1\). Let
\begin{equation}\label{Automorphic-rho}
 \rho=\inf\left(\{1\}\cup
 \{|z_T(s)|:1/2<\Re s<1,\ \Lambda_F(s)=0\}\right).
\end{equation}
\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{DiskGeometry.pdf}
\caption{The \(z\)-plane for \(T=3\). The orange point illustrates a
possible location. It does not represent a known zero.}
\label{Automorphic-figdisk}
\end{figure}
The meromorphic germ \(L=\Lambda_F/A\) has \(L(T)\ne0\).
The logarithmic derivative \(G=(L\circ\Phi_T)'/(L\circ\Phi_T)\)
therefore has a Taylor series at zero. Its poles in \(\D\) are simple
with nonzero integral residues, positive at zeros and negative at poles
of \(L\circ\Phi_T\). Those outside \(D_T\) are exactly the images of the
zeros in \eqref{Automorphic-rho}. Thus \(\rho>0\), and if \(\rho<1\) the infimum
is attained by local finiteness.

\subsection{The finite block}
Take \(K=m^2,\ H=K+m,\ X=(8T)^{2H}\), and define, for
\(K-m\le k<H\),
\begin{equation}\label{Automorphic-laguerre}
 A_{m,k}=-\alpha\sum_{2^m\le n\le X}c(n)n^{-T}
   L_k^{(1)}(\alpha\log n),\qquad
 L_k^{(1)}(x)=\sum_{\ell=0}^k\binom{k+1}{\ell+1}
                       \frac{(-x)^\ell}{\ell!}.
\end{equation}
For multiplicative data the reading uses just prime powers in this
interval. The preliminary center test and the computation of \(c(n)\)
from ordinary coefficients can still use earlier indices.

Let \(\mathcal Q_m\) be the monic degree \(m\) polynomials with all
roots in \(D_T\), allowing repetitions. For \(Q=\sum q_jz^j\) put
\begin{equation}\label{Automorphic-block}
 B_m=\min_{Q\in\mathcal Q_m}
      \max_{K\le k<H}\left|\sum_{j=0}^m q_j A_{m,k-j}\right|.
\end{equation}
For a finite root set one may use 0 and the points
\[
 \frac1{2T}+\left(1-\frac1{2T}\right)\frac{u+\ii v}{J},
 \qquad u,v\in\Z,\quad u^2+v^2\le J^2,\qquad J=2^{m^3}.
\]
Rounding each scaled coordinate toward zero gives a \(\sqrt2/J\)-net.

\begin{theorem}[Exponential rate of the block]\OrbHeading\label{Automorphic-blockthm}\ignorespaces
For either root set,
\[
 \lim_{m\to\infty}\frac{\log(1+B_m)}{m^2}=-\log\rho .
\]
Consequently \(\mathrm{CL}(F)\) holds precisely when, for each
\(\eta>0\), arbitrarily large \(m\) admit a single allowed \(Q\) with
all \(m\) residuals in \eqref{Automorphic-block} bounded by \(e^{\eta m^2}\).
\end{theorem}

\begin{proof}
I first replace \(A_{m,k}\) by \(g_k=[z^k]G\) and write the resulting
residual as \([z^k](QG)\). There are two estimates to prove.

\emph{Upper estimate.} Fix \(0<R<\rho\) avoiding poles on its circle.
Each pole in \(|z|\le R\) lies in \(D_T\). Multiply together the
finitely many factors \(z-\xi\) for the distinct poles \(\xi\)
there, then pad with a power of \(z\) to degree \(m\). The product
\(QG\) is regular on the closed disk, with a bound independent of large
\(m\) on the circle. Cauchy's formula gives \(O_R(R^{-H})\) for the
block. For the mesh version, moving the roots by at most \(\sqrt2/J\)
changes the coefficient \(\ell^1\) norm of the difference by at most
\(m2^{m-1}\sqrt2/J\), by telescoping the factors. The coefficients of
\(G\) through \(H\) are \(O(R_0^{-H})\) on some fixed small circle
\(0<R_0<1\) of regularity. Thus the mesh costs \(o(1)\).

\emph{Lower estimate.} If \(\rho<1\) choose a pole \(\xi_*\notin D_T\)
of modulus \(\rho\) and let \(\delta=\dist(\xi_*,D_T)>0\).
Choose \(\rho<R<1\) with no pole on the circle. Include \emph{all}
distinct poles \(\xi_1,\ldots,\xi_h\) inside it, with residues
\(\nu_i\), including closer ones in \(D_T\). For every allowed \(Q\)
the residue theorem gives
\begin{equation}\label{Automorphic-residueblock}
 [z^k](QG)=-\sum_{i=1}^h\nu_i Q(\xi_i)\xi_i^{-k-1}
                  +O_R(2^m R^{-k}).
\end{equation}
The bound follows from \(|Q|\le2^m\) on the circle. Take
\(k=K,\ldots,K+h-1\), all in the block for large \(m\).
The main terms use the fixed Vandermonde matrix
\((\xi_i^{-j})_{0\le j<h,\,1\le i\le h}\). Its inverse has finite
norm. Hence at least one row has absolute value at least
\[
 c_R\delta^m\rho^{-K-1}-C_R2^m R^{-K-h},
\]
because \(|Q(\xi_*)|\ge\delta^m\). The first term dominates at the
\(m^2\) scale uniformly in \(Q\). The inequality survives minimizing.
When \(\rho=1\), nonnegativity of \(\log(1+B_m)\) suffices for
the lower estimate.

\emph{Arithmetic truncation.} Write \(\sigma=T-1\). In the weighted
convolution norm \(\|b\|_\sigma=\sum|b(n)|n^{-\sigma}\) we have
\(\|a-e\|_\sigma\le1/2\). The geometric series gives
\(\|a^{-1}\|_\sigma\le2\), while \(\|Da\|_\sigma<\infty\) by
convergence slightly farther left. Thus \(C_\sigma=\|c\|_\sigma\)
is finite. Near \(T\) we have \(L'/L=-\sum c(n)n^{-s}\). Expand
\[
 (1-z)^{-2}\exp\!\left(-x\frac{z}{1-z}\right)
       =\sum_{k\ge0}L_k^{(1)}(x)z^k
\]
by first expanding the exponential and then each binomial series.
This proves that the unrestricted form of \eqref{Automorphic-laguerre} equals
\(g_k\), including the derivative factor and the sign.

On \(|z|=1/(4T)\) the real part of \(\Phi_T\) exceeds \(T-1/2\).
The factor \(X^{-1/2}\) from the upper tail absorbs the Cauchy factor
\((4T)^k\), leaving an error \(O_T(C_\sigma2^{-H})\).
For the omitted initial segment use \(|z|=k/(k+1)\) for \(k\ge1\).
There \(\Re\Phi_T>1/2\), \(|\Phi_T'|\le\alpha(k+1)^2\) and the Cauchy
factor is at most \(e\). The coefficient error is bounded by
\[
 e\alpha(k+1)^2 C_\sigma\, 2^{m(\sigma-1/2)} .
\]
The sum of absolute coefficients of \(Q\) is at most \(2^m\). Both errors together
cost \(e^{o(K)}\) uniformly after multiplication. Such an error preserves
the zero upper rate and every strictly positive rate above. Letting
\(R\uparrow\rho\) in the upper estimate proves the limit. Reflection
proves the last assertion.
\end{proof}

\subsection{Linear programs}
I obtain the same exponential rate from linear programs. Keep the
center, \(K,H,X\) and \eqref{Automorphic-laguerre}. Take \(d=\lfloor\log_2 m\rfloor\),
\(\ell=1+\lfloor\log_2 d\rfloor\) and probe the rational points
\[
 W_m=\{w\in d^{-5}(\Z+\ii\Z): |w|<1,\ \dist(w,D_T)\ge1/\ell\}.
\]
For \(w\in W_m\) minimize \(h\ge0\) over \(Q(z)=\sum_{j=0}^d q_jz^j\)
with \(Q(w)=1\), \(|\Re q_j|,|\Im q_j|\le d\), requiring both real
and imaginary parts of each residual \(\sum_j q_j A_{m,k-j}\)
to have absolute value at most \(h\), for \(K\le k<K+d\).
Take \(S_m\) to be the \emph{largest} of these minima, zero for an
empty mesh. Each minimum exists since \(Q=1\) is allowed and the
coefficient box is compact. These are real linear programs. One may
round every complex \(A_{m,k}\) to a rational complex value within
\(2^{-K}\) when certified approximations of the inputs are available.

\begin{proposition}[Rational probes]\OrbHeading\label{Automorphic-lp}\ignorespaces
The limit in Theorem~\ref{Automorphic-blockthm} holds with \(S_m\) in place of
\(B_m\), including with the indicated rounding.
\end{proposition}
\begin{proof}
The truncation argument applies with coefficient sum at most
\(\sqrt2\,d(d+1)\), which also bounds the multiplier on rounding error.
For the upper estimate use
\(
 Q(z)=\prod_{|\xi|\le R}(z-\xi)/(w-\xi)
\)
over the \(h_R\) distinct poles in the smaller disk. Its coefficient
sum is at most \((2\ell)^{h_R}\le d\) eventually since \(h_R\) is fixed.
This is uniform over the probes. For the lower estimate a mesh point
within \(2d^{-5}\) of \(\xi_*\) exists eventually because both boundary
margins are positive. At that probe every feasible \(Q\) satisfies
\(|Q(\xi_*)-1|\le2d^{-5}\sup_{\D}|Q'|=O(d^{-2})\).
Use \eqref{Automorphic-residueblock} with the new coefficient sum bound and \(d\)
rows, eventually more than the fixed pole count. Taking the larger
component loses a factor of at most \(\sqrt2\). The maximum over probes
retains this lower bound.
\end{proof}
There are \(O(d^{10})\) programs with \(O(d)\) variables and constraints
each. The input cutoff is still exponential in \(m^2\). Neither proof
bounds the stage at which the Vandermonde estimate becomes effective
as the function varies. These are written equivalences with a finite
arithmetic problem at every stage.

\section{Prefix energy and zero multiplicities}\label{Automorphic-energy}

The energy of a corrected prime sum is twice the integral of its
squared prefix, with an exponential weight. Theorem~\ref{Automorphic-rate} gives
its exponential rate and the leading term when all zeros have real
part \(1/2\).

\subsection{Window, poles and terminal value}
Fix \(0<a<1\). Let \(w_N\) be the density of the sum of \(N\) independent
uniform variables on \([1-a,1+a]\). Its bilateral Laplace transform is
\(H(z)^N\), where
\[
 H(z)=\frac{1}{2a}\int_{1-a}^{1+a}e^{zu}\dd u
     =e^z\frac{\sinh(az)}{az},\qquad H(0)=1 .
\]
For the numerical work \(a=1/2\). Then \(w_N\) is supported on
\([N/2,3N/2]\) and, for \(N\ge2\), equals
\begin{equation}\label{Automorphic-spline}
 w_N(y)=\frac1{(N-1)!}\sum_{j=0}^N(-1)^j\binom Nj(y-N/2-j)_+^{N-1}.
\end{equation}
Indeed, subtract \(1/2\) from each coordinate, take the volume of
the simplex with given upper bound on the sum, exclude coordinates
above 1 by inclusion and exclusion, and differentiate.

Suppose \(-L'/L=\sum_{n\ge2}c(n)n^{-s}\) converges absolutely far to
the right. Write \(\beta\) for a pole of the completion of order
\(r_\beta\), and suppose there are only finitely many poles. Set
\begin{align}
 \dd\nu_N(y)&=w_N(y)\left(
     \sum_{n\ge2}\frac{c(n)}{\sqrt n}\,\delta_{\log n}(\dd y)
     -\sum_\beta r_\beta e^{(\beta-1/2)y}\dd y\right),\label{Automorphic-correct}\\
 D_N(t)&=\int e^{-\ii ty}\dd\nu_N(y),\qquad
 E_N=\|D_N\|_C^2
       =\int_\R\frac{|D_N(t)|^2}{\pi(1+t^2)}\dd t .\label{Automorphic-energydef}
\end{align}
For the meromorphic completion of zeta both 0 and 1 enter the exact
formula. A pole at zero alone contributes at most \(H(-1/2)^N\)
in norm. The measure is compactly supported at every \(N\).

\begin{lemma}[The prefix identity]\OrbHeading\label{Automorphic-prefix}\ignorespaces
For any compactly supported finite complex measure \(\nu\), define
\(P_\nu(s)=\int_{y\le s}e^{y-s}\dd\nu(y)\). Then
\begin{equation}\label{Automorphic-pidentity}
 \|\widehat\nu\|_C^2
  =\iint e^{-|y-z|}\dd\nu(y)\dd\bar\nu(z)
  =2\int_\R |P_\nu(s)|^2\dd s .
\end{equation}
For \eqref{Automorphic-correct} with no polar terms put
\(A_N(j)=\sum_{n\le j}\sqrt n\,c(n)w_N(\log n)\).
For every integer \(J\ge e^{(1+a)N}\) we have
\begin{equation}\label{Automorphic-terminal}
 E_N=\sum_{j=1}^{J-1}\big(j^{-2}-(j+1)^{-2}\big)|A_N(j)|^2
                                      +J^{-2}|A_N(J)|^2 .
\end{equation}
\end{lemma}
\begin{proof}
The Fourier transform of \(1/(\pi(1+t^2))\) is \(e^{-|h|}\), by
residues at \(\pm\ii\). For the second equality integrate
\(2e^{y+z-2s}\) from \(\max(y,z)\) to infinity. Total variation
bounds justify the exchanges. In the atomic case integrate separately
over \(\log j\le s<\log(j+1)\) and then from \(\log J\) to infinity.
\end{proof}
The last term in \eqref{Automorphic-terminal} remains even when the support ends
well before \(J\). Between successive atoms \(A_N\) is constant,
so the weights telescope across every empty gap. The finite real
identity is in \lean{Energy}. Summing it for real and imaginary
components gives the complex case.

\subsection{Analytic hypotheses and the rate}
I assume the stated gamma factors and shifts, a global functional
equation, absolute convergence of the logarithmic derivative series for
the finite part and its dual sufficiently far right, and order at most
one for the completion after clearing finitely many poles. I assume
the poles are paired by reflection and that the nonempty zero multiset
of the completion lies in \(0\le\Re s\le1\). I write
\(\rho=1/2+x+\ii\gamma\) and \(b=\sup_\rho |x|\). In this section
\(\rho\) denotes a zero, independently of the radius in \eqref{Automorphic-rho}.
When identifying \(b=0\) with the \emph{open}-strip goal I additionally
exclude zeros on the two boundary lines.

\begin{theorem}[Growth and multiplicity]\OrbHeading\label{Automorphic-rate}\ignorespaces
Under these hypotheses,
\[
 \lim_{N\to\infty}\frac{\log(1+\sqrt{E_N})}{N}=\log H(b).
\]
If \(b=0\), with \(m_\gamma\) the multiplicity at each distinct ordinate,
\begin{equation}\label{Automorphic-multlimit}
 \lim_{N\to\infty}\sqrt N\,E_N
       =\frac{\sqrt{3/\pi}}{a}\sum_\gamma\frac{m_\gamma^2}{1+\gamma^2}.
\end{equation}
In particular, for any fixed \(C>0\), one has \(b=0\) if and only
if \(E_N\le C\) for arbitrarily large integers \(N\).
\end{theorem}

\begin{proof}
I use the logarithmic derivative of the completion, counting poles
with negative residue.

\emph{Local counting.} Clear the poles by the polynomial with those
zeros and orders, and factor out any central zero of the resulting
entire function. Its Hadamard factorization centered at \(1/2\) has
purely imaginary linear logarithmic coefficient there by reflection.
The real parts of the convergence terms \(1/(\rho-1/2)\) cancel
in reflected pairs. They are absolutely summable in real part by order
one and bounded horizontal displacement. Thus on a fixed far right line
\[
 \Re\frac{\Lambda_F'}{\Lambda_F}(s)
    =\sum_\rho\Re\frac1{s-\rho}
       -\sum_\beta r_\beta\Re\frac1{s-\beta}.
\]
The central factor is included in the first sum. The gamma derivatives
and the absolutely convergent Euler terms bound the left side by
\(O(\log(3+|\Im s|))\). Each zero within unit height contributes at least
a positive constant on the right. Hence the number in each unit interval
at height \(v\), with multiplicity, is \(O(\log(3+|v|))\).

\emph{Contour.} Integrate
\(H(s-1/2-\ii t)^N\Lambda_F'(s)/\Lambda_F(s)\) on that line and
move to the reflected line, with the usual factor \(1/(2\pi\ii)\).
One can choose horizontal heights in successive unit intervals at
distance \(\gg1/\log(3+|v|)\) from zero ordinates. In the Hadamard
expansion subtract the value at the same height on the right line.
The nearby terms cost \(O(\log^2(3+|v|))\). The distant differences
are bounded by summing inverse squares over the unit intervals.
Since \(H\) decays inversely in height on a fixed strip, the
horizontal integrals vanish for sufficiently large \(N\).

Inversion gives the negative of the atomic sum on the right. After
reflection the dual Dirichlet terms evaluate at \(-\log n\), outside
the support. The conductor term vanishes at the origin for the same
reason. Move each gamma integral so the transform has real argument
\(-\eta\) in its own integration variable. For the direct factor this
uses \(\Re s=1/2-\eta\), and for the reflected factor it uses the
dual line \(1/2+\eta\). Choose \(\eta>0\) smaller than all the
relevant \(1/2+\Re\mu_i\). No gamma pole is crossed. Retain two
powers for height decay and bound the rest by \(H(-\eta)^{N-2}\).
Integration against the logarithmic derivative of gamma now gives
\begin{equation}\label{Automorphic-ef}
 D_N(t)=-\sum_\rho H\big(x+\ii(\gamma-t)\big)^N
              +O(e^{-cN}\log(3+|t|)),\quad c>0.
\end{equation}
The residues of the completion poles have produced precisely the
subtraction in \eqref{Automorphic-correct}.

\emph{Exponential scale.} For \(|x|\le1/2\),
\[
 |H(x+\ii v)|\le H(x),\qquad |H(x+\ii v)|\ll_a(1+|v|)^{-1}.
\]
The first inequality is strict away from \(v=0\) by interval support.
Also \(H\) is strictly increasing on the real axis. Leave two powers
for summation in \eqref{Automorphic-ef} and use the local count. This gives
\(O(H(b)^{N-2}\log(3+|t|))\) for the zero sum and proves the upper rate.

If \(b>0\), fix \(1<B<H(b)\). By reflection there is a zero for which
\(H(x)>B\). In a compact interval near its ordinate only finitely many
profiles \(|H(x+\ii(\gamma-t))|\) can exceed \(B\), and only finitely
many can even approach it. The squares are real analytic. Two distinct
zeros give distinct profiles, since the unique maximizing ordinate and
the value at it determine the zero. Avoiding the finitely many pairwise
tie sets on a smaller compact interval produces a subinterval of positive
length on which one profile exceeds \(B\) and dominates the others by
a fixed ratio. Repeated copies contribute its full multiplicity. Summing
the rest with two powers reserved again proves
\(|D_N(t)|\gg B^N\) there for every sufficiently large \(N\). The
interval has positive Cauchy measure. Let \(B\uparrow H(b)\). If
\(b=0\), nonnegativity gives the lower rate directly.

\emph{On the line.} For a single ordinate the squared modulus of the
profile is \(|\operatorname{sinc}(av)|^{2N}\), with \(v=\gamma-t\)
and \(\operatorname{sinc}(u)=\sin(u)/u\) extended at zero. Its logarithm
near zero is \(-Na^2v^2/3+O(Nv^4)\). Substitution \(v=u/\sqrt N\)
and Gaussian domination give the summand in \eqref{Automorphic-multlimit} for one
copy. Distinct fixed ordinates have product of profile moduli bounded
strictly below 1. Their cross terms vanish after scaling. Equal copies
add before squaring.

For the infinite tail use Cauchy--Schwarz over zeros with repetitions.
The factor \(\sum_\rho(1+|\gamma-t|)^{-2}\) is \(O(\log(3+|t|))\).
Since \((1+\gamma^2)/(1+t^2)\le2(1+|\gamma-t|)^2\), the scaled
squared norm of the tail above height \(Y\) in absolute value is at most
\[
 C_{a,F} \sum_{|\gamma|>Y}\frac{m_\gamma\log(3+|\gamma|)}{1+\gamma^2}.
\]
Indeed \(\int(1+|v|)^4\log(3+|v|)|\operatorname{sinc}(av)|^{2N}\dd v
\ll_a N^{-1/2}\), by the same Gaussian estimate near zero and
geometric decay after reserving integrable powers elsewhere. The
displayed sum tends to zero by local counting. Apply the triangle
inequality to the norm scaled by \(N^{1/4}\) and then send \(Y\)
to infinity. This proves \eqref{Automorphic-multlimit} without a spacing assumption.
\end{proof}
The same proof works for a fixed product when orders are counted after
cancellation. For the separate critical-line assertions a pole of one
member canceling a zero of another must be ruled out. The supporting
note \note{Energy} gives the paired prime calculation.

\section{Joined intervals and families}\label{Automorphic-nested}

Adjacent intervals share a prefix value. Formula~\eqref{Automorphic-seam}
gives the extra terms that result. For a family of functions the
analogous question is whether one linear combination can retain
the largest exponential rate. Theorem~\ref{Automorphic-family} gives a sufficient
uniform estimate.

\subsection{The incoming prefix}
Take an unsmoothed prefix
\[
 A(x)=\sum_{n\le x}\sqrt n\,c(n)
  -\delta\int_1^x u^{1/2+\ii\tau}\dd u,\qquad
 U(X)=2\int_1^X|A(x)|^2\frac{\dd x}{x^3},
\]
where \(\delta=1\) for a simple pole at \(1+\ii\tau\) and zero for an
entire member. Here I use only the right pole. This convention is for
the one-sided Laplace transform below. The left companion gives an
exponentially decreasing density in log coordinates.

For a segment \(a<x\le b\) set \(B_a(x)=A(x)-A(a)\),
\(d=A(b)-A(a)\), \(m=a^{-2}-b^{-2}\),
\(h=2\int_a^b B_a(x)x^{-3}\dd x\) and
\(e=2\int_a^b |B_a(x)|^2x^{-3}\dd x\).
For incoming value \(v\) the output is \(v+d\) and the charge is
\begin{equation}\label{Automorphic-seam}
 m|v|^2+2\Re(\bar v h)+e .
\end{equation}
The cross term is the exact reason that isolated pieces can be expensive.
For two segments in order, the combined data are
\[
 \begin{split}
 d&=d_1+d_2,\qquad m=m_1+m_2,\qquad h=h_1+h_2+m_2d_1,\\
 e&=e_1+e_2+2\Re(\bar d_1h_2)+m_2|d_1|^2.
 \end{split}
\]
These formulas follow by substituting \(v+d_1\) into the second
charge. The rule is associative since it is composition of the affine
updates and addition of their costs. Future cancellation can lower a
later charge. It cannot subtract from the integral already recorded.

\subsection{Stopped energies}
For \(P(y)=e^{-y}A(e^y)\), put
\[
 X_k=2^{2^k},\qquad
 \mathcal S=\sum_{k\ge0}4^{-k}U(X_k),\qquad
 U(X)=2\int_0^{\log X}|P(y)|^2\dd y .
\]
The first five cutoffs are \(2,4,16,256,65536\). In the pole-free
case the factor in the double sum for a stopped prefix is
\(\max(m,n)^{-2}-X^{-2}\) for \(m,n\le X\). The atom at \(X\)
itself has zero duration. Formula~\eqref{Automorphic-terminal} includes the additional
terminal contribution because it measures to infinity.

\begin{proposition}[Stopped prefixes]\OrbHeading\label{Automorphic-stack}\ignorespaces
Assume the analytic data of Section~\ref{Automorphic-energy}, with an entire completion
or the simple reflected pole pair \(1+\ii\tau,\ii\tau\).
In \(A\) subtract only the right pole. If \(\mathcal S<\infty\), then
\(\mathrm{CL}(F)\) holds. Conversely, suppose that \(\mathrm{CL}(F)\)
holds and that the local estimate
\(\int_m^{m+1}|P(y)|^2\dd y\ll_F1\) is available uniformly over
integers \(m\ge0\). Then \(\mathcal S<\infty\).
\end{proposition}
\begin{proof}
The local estimate gives \(U(X)\ll_F1+\log X\), which makes the
series converge. Conversely, if it converges, take the first \(k\)
with \(X_k\ge X\). Monotonicity yields
\(U(X)\le4^k\mathcal S\ll(1+\log X)^2\mathcal S\). Consequently
the following Laplace integral is holomorphic on \(\Re w>0\), by
Cauchy--Schwarz on successive unit intervals. Initially far to the right,
integration term by term gives
\begin{equation}\label{Automorphic-laplace}
 (1+w)\int_0^\infty e^{-wy}P(y)\dd y
    =-\frac{L'}L(1/2+w)-\frac{\delta}{w-1/2-\ii\tau}.
\end{equation}
Meromorphic uniqueness now excludes zeros to the right of the line
because their logarithmic derivatives have nonzero residues. Reflection
finishes the proof.
\end{proof}
\lean{Nesting} verifies the finite prefix rules and the nonnegative
series criterion. The argument using \eqref{Automorphic-laplace} is analytic.
The estimate in \note{Nested} gives the local bound for the specific
standard inputs listed there. I state the estimate as an explicit
hypothesis in the family argument to make its uniformity visible.

\subsection{A uniform local estimate}
For a nonempty finite or countable list indexed by \(j\ge1\), let
\(\nu_j\) denote the measure in \eqref{Automorphic-correct} before multiplication
by \(w_N\), restricted to \(y\ge0\). For this paragraph include both
poles, and put \(P_j=P_{\nu_j}\), defined locally. A useful size scale is
\[
 M_j=\log Q_j+\sum_{\ell=1}^{D_j}\log(10+|\mu_{j,\ell}|)+40D_j,
 \qquad D_j=\operatorname{rank}_j [K_j:\Q]\ge1 .
\]
Write \(b_j\) for the displacement and \(B=\sup_j b_j\). The
hypothesis I need, with one constant for the list, is
\begin{equation}\label{Automorphic-uniformlocal}
 \sup_{m\ge0,\ m\in\Z}\int_m^{m+1}|e^{-b_j y}P_j(y)|^2\dd y
      \le C M_j^2 .
\end{equation}
Adding the left companion of a simple pole to the preceding stopped
convention changes the normalized prefix by a function bounded by 2.
For this and the rest of this part I take \(a=1/2\) in \(w_N,H\).

\begin{lemma}[Uniform smoothing]\OrbHeading\label{Automorphic-smoothing}\ignorespaces
Assume \eqref{Automorphic-uniformlocal}. Then
\(Z_{j,N}=\widehat{w_N\nu_j}/M_j\) satisfies
\[
 \|Z_{j,N}\|_C\ll N^{-1/4}H(b_j)^N
\]
uniformly in \(j\) and all sufficiently large \(N\).
\end{lemma}
\begin{proof}
Fix \(b=b_j\). Put \(g=e^{by}w_N/H(b)^N\). This is the \(N\)-fold
convolution of the tilted probability density \(e^{by}w_1/H(b)\).
For \(0\le b\le1/2\) the one-step variance is bounded below. Its
Fourier transform is bounded in modulus by \(e^{-cu^2}\) near zero,
by a constant strictly below 1 on compact annuli, and by \(C/|u|\)
at infinity by bounded variation. Fourier inversion gives
\(\|g\|_\infty\ll N^{-1/2}\). Place one derivative on each of two
separate factors as finite signed measures to get
\(\|g'\|_1+\|g''\|_1\ll1\), \(\|g'\|_\infty\ll N^{-1/2}\).

For \(h=g,g'\) the sum over unit intervals of \(\sup|h|^2\) is at
most \(\|h\|_\infty(\|h\|_1+\|h'\|_1)\). With \(Y=e^{-by}P_j\)
equation~\eqref{Automorphic-uniformlocal} gives \(\|hY\|_2\ll M_jN^{-1/4}\).
Extend by zero to negative \(y\) and write \(K(y)=e^{-y}\one_{y\ge0}\).
Since \(\dd\nu_j=\dd P_j+P_j\dd y\), integration by parts gives
\[
 H(b)^{-N}P_{w_N\nu_j}=gY-K*((g'-bg)Y),
\]
where the star is ordinary integral convolution. Now \(\|K\|_1=1\).
Apply Lemma~\ref{Automorphic-prefix}.
\end{proof}

\begin{theorem}[A fixed linear combination]\OrbHeading\label{Automorphic-family}\ignorespaces
Fix finite sets \(F_N\) of distinct indices before choosing any mixing
Require each index to belong to \(F_N\) for all sufficiently large
\(N\), with a starting point that may depend on the index. Assume
\eqref{Automorphic-uniformlocal} and the individual
growth theorem. The two quantities
\[
 S_N=\max_{j\in F_N}\|Z_{j,N}\|_C,\qquad
 V_N=\left(\sum_{j\in F_N}4^{-j}\|Z_{j,N}\|_C^2\right)^{1/2}
\]
both have \(\lim N^{-1}\log(1+\text{quantity})=\log H(B)\).
There also exists a single sequence \(u_j\in[1,2]\) such that
\[
 R_N=\left\|\sum_{j\in F_N}2^{-j}u_jZ_{j,N}\right\|_C
\]
has that rate. Empty stages have value zero. If all members are on
the line, with no boundary zeros, all three quantities are \(O(N^{-1/4})\).
\end{theorem}
\begin{proof}
Lemma~\ref{Automorphic-smoothing} gives the uniform upper bounds. A fixed \(j\)
eventually enters the first two scores with a fixed positive multiplier.
Take its lower rate and then the supremum in \(j\). For the last
score choose independent uniform real \(u_j\) in \([1,2]\).
Fix \(N\ge2\) with \(F_N\ne\varnothing\) and a maximizing index in
\(A_N=\max_{j\in F_N}2^{-j}\|Z_{j,N}\|_C\). If \(A_N>0\),
condition on all other coefficients. Two values giving
\(R_N<\epsilon_N A_N\) differ by at most \(2\epsilon_N\), by the
triangle inequality. With \(\epsilon_N=1/(32N^2)\) the sum of these
failure probabilities is below 1. Thus a fixed choice works for all
\(N\ge2\). The loss is polynomial and preserves every positive lower
rate. This proves the claim.
\end{proof}
The coefficients depend on the catalogue and schedule. The argument
does not prescribe a universal seed. The construction by successive
conditional averages in \note{JointFamily} gives a deterministic version
and specifies the additional accuracy needed for computation. The
countable-list hypothesis also matters. With no chosen exhaustion, the
pointwise test in Theorem~\ref{Automorphic-catalogue} remains available.

\section{The symmetric powers of Delta}\label{Automorphic-tower}

The degree sum in Lemma~\ref{Automorphic-kernel} is a finite sum over pairs of
primes. I use it in Theorem~\ref{Automorphic-towercrit} to retain the largest
exponential rate over all positive symmetric powers.

\subsection{The rational character kernel}
Let \(b_p=\sqrt p\log p\,w_N(\log p)\). With ordered pairs including
the diagonal define
\begin{equation}\label{Automorphic-tn}
 T_N=\sum_{p,q}\frac{b_pb_q}{\max(p,q)^2}
 \left\{\frac{12}{9-10t_pt_q+4(t_p^2+t_q^2)}-1\right\}.
\end{equation}
Only primes between \(e^{N/2}\) and \(e^{3N/2}\) contribute. In this
level-one calculation the prime 23 is an ordinary prime.

\begin{lemma}[Character kernel]\OrbHeading\label{Automorphic-kernel}\ignorespaces
For \(t,u\in[-2,2]\) one has
\[
 \frac{12}{9-10tu+4(t^2+u^2)}-1
 =\sum_{j\ge1}2^{-j}g_j(t)g_j(u).
\]
Consequently
\[
 T_N=\sum_{j\ge1}2^{-j}E_{N,j}\ge0 ,
\]
where \(E_{N,j}\) is the energy of the measure supported on primes alone
with coefficients \(g_j(t_p)\log p\) in \eqref{Automorphic-correct}.
\end{lemma}
\begin{proof}
Put \(D=1+(4-t^2)+(4-u^2)+5(t-u)^2\), which is at least 1 and
expands to the denominator in \eqref{Automorphic-tn}. Let \(a,b\) and \(c,d\)
be consecutive character values at \(t,u\), starting at \(1,0\) in
each pair. For
\[
 F(a,b,c,d)=12ac+(4u-8t)ad+(4t-8u)bc+6bd
\]
direct expansion gives \(F=Dac+\tfrac12 F(ta-b,a,uc-d,c)\).
Iterate and use \(|g_j|\le j+1\) from the Laurent sum to discard the
remainder. Subtract degree zero. Apply the finite double-sum identity
in Lemma~\ref{Automorphic-prefix} to each \(j\), using absolute convergence to
interchange the finite prime sum and infinite degree sum.
\end{proof}
\lean{Tower} verifies the kernel and its action on quadratic forms.
The nonnegative terms are the degree energies. Entries of the kernel
may have either sign. Squaring a single linear combination of characters
would introduce additional cross terms between the degrees.

\subsection{The contribution of prime powers}
Write \(n=j+1\), \(L_j=L(s,\Sym^j\Delta)\) and \(b_j\) for the
displacement of its zeros. Here I use the level-one symmetric power
theorem of Newton and Thorne \cite[Theorem A]{nt} and the normalization
in \cite[Sections 3 and 6, in particular (6.2)--(6.4)]{thorner}.
In particular the positive powers
are cuspidal, with order-one entire completions, conductor one,
tempered finite parameters and real gamma shifts in
\([0,11j/2+1]\) after splitting complex factors. Nonvanishing on
the right boundary is used in identifying the open-strip assertion.

On \(2+\ii v\) the Euler logarithmic derivative is \(O(n)\), and
the gamma logarithmic derivatives together cost \(O(n\log(3+n+|v|))\).
The local zero count in the proof of Theorem~\ref{Automorphic-rate} therefore has
that bound with one absolute constant. The gamma shift \(\eta=1/4\)
works for all \(j\). Consequently the full squared norm is
\(\ll n^2\log^2(3+n)H(b_j)^{2N}\). When \(b_j=0\), the weighted
Cauchy--Schwarz calculation in the same proof bounds it by
\(O(n^2\log^2(3+n)/\sqrt N)\), with a common starting scale.
One factor \(n\log(3+n+|t|)\) comes from the count at \(t\), the
other from summing over unit intervals of ordinates after integration.

For powers \(p^r\) with \(r\ge3\), extract
\((p^r)^{-1/12}\le e^{-N/24}\) from the support. The remaining
sum \(\sum_{p\in\PP}\sum_{r\ge3}(\log p)p^{-5r/12}\) converges, with \(p\)
running over all primes. Their norm is \(O(ne^{-N/24})\).
For squares use the positive majorant
\[
 \mu=n\sum_p\frac{\log p}{p}w_N(2\log p)\delta_{2\log p}.
\]
Chebyshev's estimate \(\sum_{p\le x}\log p\ll x\) bounds its mass
on each unit interval by \(O(n\|w_N\|_\infty)=O(n/\sqrt N)\).
Its total mass is \(O(n)\) by summing the suprema of \(w_N\) over
unit intervals, since \(\|w_N\|_1=1\) and \(\|w_N'\|_1\le2\).
Summing the kernel \(e^{-|y-z|}\) first in \(z\) over unit intervals
and then in \(y\) bounds the square contribution in squared norm by
\(O(n^2/\sqrt N)\).

Thus the preceding full estimates hold also for \(E_{N,j}\).
For fixed \(j\) with \(b_j>0\), the omitted terms have subexponential
norm and the positive exponential rate persists. Let \(B=\sup_{j\ge1}b_j\).

\begin{theorem}[The tower criterion]\OrbHeading\label{Automorphic-towercrit}\ignorespaces
Under the stated analytic inputs,
\[
 \lim_{N\to\infty}N^{-1}\log(1+\sqrt{T_N})=\log H(B).
\]
The simultaneous critical-line assertion for all positive symmetric
powers of \(\Delta\) is equivalent both to \(T_N\to0\) and to
\(T_N\le1\) for arbitrarily large integers \(N\).
\end{theorem}
\begin{proof}
The upper bounds sum since \(\sum_{j\ge1}2^{-j}(j+1)^2\log^2(j+4)\)
converges. If \(B=0\) this even gives \(T_N\ll N^{-1/2}\).
Otherwise a fixed positive degree with \(b_j>0\) supplies the lower
rate \(\log H(b_j)\) by Lemma~\ref{Automorphic-kernel}. Take the supremum in
\(j\). Every positive rate forces the energy above any fixed threshold
at every sufficiently late stage.
\end{proof}

\subsection{The prime-square correction}
At fixed \(j\) one can identify the leading square term. With
\(\chi_j(z)=g_j(z+z^{-1})\), cancellation of Laurent coefficients gives
\(\chi_j(z^2)=\sum_{\ell=0}^j(-1)^\ell\chi_{2j-2\ell}(z)\).
The prime mean is \((-1)^j\). Indeed, only the trivial character
contributes a main term by \cite[Proposition 2.1]{thorner} for the
fixed positive degrees and the prime number theorem for degree zero.
More precisely, for every fixed \(L>0\),
\[
 \sum_{p\le x}\chi_j(\alpha_p^2)\log p
 =(-1)^jx+O_{j,L}(x(\log x)^{-L}).
\]
Integrate against \(x^{-1-2\ii t}w_N(2\log x)\).
Since \(2\log x\ge N/2\) on the support,
\(\|w_N\|_1=1\) and \(\|w_N'\|_1\le2\), partial summation makes the
error \(O_{j,L}((1+|t|)N^{-L})\). The main term is
\((-1)^jH(-\ii t)^N/2\) by \(y=2\log x\). On \(|t|\le N^2\) take
\(L=4\). Outside this interval the square transform is \(O_j(1)\)
by the mass estimate above, so its tail has Cauchy norm \(O_j(N^{-1})\).
This proves an error \(o_j(N^{-1/4})\) in that norm. Subtracting
the squares leaves the following central term in the prime-only
transform, where \(m_{j,0}\) is the order at \(s=1/2\),
\[
 -\big(m_{j,0}+(-1)^j/2\big)\,H(-\ii t)^N .
\]
For example, adding the degree 1 and degree 3 prime coefficients
\emph{before} taking energy gives \(g_1(t)+g_3(t)=t^3-t\).
Both square means are \(-1\). If all zeros of the two completions lie
on the line, the central summand of \eqref{Automorphic-multlimit} for this
prime-only reading uses \((m_0-1)^2\) in place of \(m_0^2\),
where \(m_0\) is the central order of the product. Higher powers
have exponentially small norm. Further details on shared
ordinates are in \note{Energy} and \note{Tower}.

\subsection{An upper bound for the tower energy}\label{Automorphic-upper}
\begin{proposition}[An estimate without a line hypothesis]\OrbHeading\label{Automorphic-maj}\ignorespaces
For the level-one tower, put \(A=H(1/2)=2(e^{3/4}-e^{1/4})\). Then
\begin{equation}\label{Automorphic-dottiebound}
 T_N\ll \frac{A^{2N}}{\sqrt N}\exp(-N^{1/3}/4).
\end{equation}
\end{proposition}
\begin{proof}
I follow the calculation in \note{DottieBound}. The important bound
is linear in \(n=j+1\) for the sum of the weighted dimensions.

Let \(B_k=4^{-k}\binom{2k}k\), \(x=\cos^2\theta\), \(M=n^2\)
and \(V=(3/2)\sum_{k<M}B_kx^k\). The first \(M\) coefficients
of the square of the unscaled sum are 1, by the binomial series.
Writing \(G=1+x+\cdots+x^{M-1}\), we have
\[
 |\chi_j(e^{\ii\theta})|^2
 \le Mx^M+G\le2G\le V^2.
\]
Here \((1-x)|\chi_j|^2\le1\), including the endpoints.
The recurrence \(2(k+1)B_{k+1}=(2k+1)B_k\) yields
\(\sum_{k<M}B_k=2M B_M\), \((3M+1)B_M^2\le1\), and \(V(1)\le2n\).

For \(j>8\) put \(W=x^4/B_4\). Expand \(WV=\sum a_\ell\chi_\ell\)
and \(W\chi_j=\sum c_\ell\chi_\ell\). The coefficients are
nonnegative by the character product formula
\(\chi_r\chi_s=\sum_{k=0}^{\min(r,s)}\chi_{r+s-2k}\).
Pointwise \(WV\ge |W\chi_j|\), so \(WV+W\chi_j\cos\varphi\ge0\).
This inequality compares values of the two functions.
The even indices of \(W\) range through 8 and its character coefficients
sum to one by the constant Laurent term. Hence \(c_0=0,\ c_j=1\).
The trivial-character coefficient of \(x^m\) is \(B_m/(m+1)\),
the difference of the Laurent coefficients at 0 and 2. The recurrence
above proves by subtraction at consecutive \(M\) that
\[
 (2k+1)\sum_{r<M}\frac{B_rB_{r+k}}{r+k+1}=4M B_MB_{M+k}.
\]
At \(k=4\) this gives \(a_0\le256/315<5/6\). The total weighted
dimension \(\sum(a_\ell+c_\ell)(\ell+1)\) is \((V(1)+n)/B_4<12n\).
For \(1\le j\le8\) use instead the constant and cosine parts of
\(\lvert1+\chi_h+e^{\ii\varphi}\chi_j\rvert^2/4\), with \(h=2\)
except \(h=4\) for \(j=2\). The same product formula gives
\(a_0=3/4,\ c_0=0,\ c_j=1\), and dimension at most \(12n\).

For a zero \(\beta+\ii\gamma\) of \(L_j\), apply the nonnegative
combination at \(\theta=r\theta_p,\ \varphi=r\gamma\log p\)
for every \(p^r\). Sum the Euler logarithmic derivatives on
\(1+\eta\), \(0<\eta\le1\), using the shifted line for the cosine
part. All other zero terms in the real-part formula have favorable
sign. For clarity, with \(D_\ell=-L_\ell'/L_\ell\) and \(L_0=\zeta\),
the nonnegative sum is
\[
 \sum_\ell\{a_\ell D_\ell(1+\eta)
       +c_\ell\Re D_\ell(1+\eta+\ii\gamma)\}.
\]
The term from the selected zero is \(-1/(\eta+1-\beta)\), since
\(c_j=1\). The maximum auxiliary degree index is \(2n^2+6\).
At either evaluation point put \(w=(s+\mu)/2\) for each real gamma
shift. Then \(\Re w\ge1/2\) and
\(|w|\le(11n^2+36+|\gamma|)/2\le10(n+|\gamma|)^2\).
The digamma integral \cite{digamma} gives
\(|\psi(w)-\log w|\le1/\Re w\) because
\(0\le(1-e^{-u})^{-1}-u^{-1}\le1\) for \(u>0\). Hence
\[
 \Re\frac{\Gamma_{\R}'}{\Gamma_{\R}}(s+\mu)
 \le\frac{\log |w|+2-\log\pi}{2}\le h_*,
 \qquad h_*=\log(32(n+|\gamma|)).
\]
The pole terms cost at most \(5/(6\eta)+1\).
Using the dimension bound with \(X=13nh_*\) gives
\[
 \frac1{\eta+1-\beta}\le\frac5{6\eta}+X,\qquad
 \eta=\frac1{12X}\quad\Longrightarrow\quad
 1-\beta\ge\frac1{1872nh_*}.
\]
Indeed the choice of \(\eta\) gives \(1-\beta\ge1/(132X)\), which
implies the displayed bound. No shifted pole occurs even at a real
zero because \(c_0=0\). Retain the height in the
Cauchy--Schwarz estimate of Theorem~\ref{Automorphic-rate}, using the normalized
profile \(H(x+\ii v)/H(x)\). The tilted density on \([1/2,3/2]\)
is bounded below by \(e^{-1/2}\) uniformly for \(|x|\le1/2\).
Thus the Fourier bounds in Lemma~\ref{Automorphic-smoothing} apply to the full
range of \(x\). Up to a common \(1/\sqrt N\), the zero terms
are bounded by
\[
 Cn\sum_{\rho_j}\frac{\log(3+n+|\gamma|)}{1+\gamma^2}
         H(\beta-1/2)^{2N}.
\]
The gamma and omitted powers together cost \(O(n^2\log^2(3+n)/\sqrt N)\)
in squared norm. Since \(H(\beta-1/2)/A\le e^{-(1-\beta)}\),
the three positive costs in the remaining exponential are
\[
 \frac{15n\log2}{16}+\frac{15h_*}{16}+\frac{N}{936nh_*}
 \ \ge\ 3\left(\frac{(15/16)^2\log2}{936}\right)^{1/3}N^{1/3}
 \ >\ \frac14N^{1/3}.
\]
The leftover weight \(2^{-n/16}e^{15h_*/16}/(1+\gamma^2)\)
is summable even with the indicated dimension and logarithmic factors,
by the unit-interval zero count. This proves \eqref{Automorphic-dottiebound}
under the specified analytic inputs.
\end{proof}
\lean{DottieMajorant} verifies
the elementary binomial estimates. \lean{Cylinder} takes its analytic
upper and detection estimates as explicit hypotheses.

The saving in \eqref{Automorphic-dottiebound} beats every power of \(N^{-1}\)
relative to \(A^{2N}/\sqrt N\). Since \(A>1\), its right side
still grows exponentially. The arithmetic bound needed in
Theorem~\ref{Automorphic-towercrit} remains open.

\section{Ordered quaternion products}\label{Automorphic-ordered}

For the cubic of discriminant \(-23\) a triple product distinguishes
the order of two letters in a moving frame. I first compute this
product. Theorem~\ref{Automorphic-basis} determines a basis for the scalar
polynomials of a fixed word length.

\subsection{A moving frame}
In real-first Hamilton coordinates take
\[
 R(t,x,y,z)=(t,z,x,y),\qquad C(t,x,y,z)=(t,-y,-x,-z).
\]
Both imaginary matrices are rotations, so they preserve dot and cross
products and hence quaternion multiplication. Direct substitution gives
\(R^3=C^2=1,\ CRC=R^2\). They preserve the entire sphere
\(\{q:q^2=-1\}\). The only imaginary vectors fixed by \(R\) lie on
the diagonal line, which \(C\) negates. No member of the sphere is
fixed by both.

The map \(C\) is an automorphism, whereas Hamilton conjugation reverses
products. Applying one automorphism to every input preserves the real
part of the ordered product. Actually reversing the factors can change
it, as \(\Re(\mathbf i\mathbf j\mathbf k)=-1\) and
\(\Re(\mathbf k\mathbf j\mathbf i)=1\) show. For two inputs alone
\(\Re(uv)=\Re(vu)\), so I need another factor for this reading.

Let \(z,\bar z\) be a chosen pair, \(t=z+\bar z,\ d=z\bar z\), and
\(c=e^{-\ii\pi/3}\). Pack two complex coordinates as \(a+b\mathbf j\)
using \(\mathbf j a=\bar a\mathbf j\). Define
\[
 A=cz+c\bar z\,\mathbf j,\qquad F=c\bar z+cz\,\mathbf j,\qquad
 N_0=AF-FA.
\]
Using
\((a+b\mathbf j)(u+v\mathbf j)=(au-b\bar v)+(av+b\bar u)\mathbf j\)
gives
\[
 \Re(AFN_0)=-\Re(FAN_0)=t^2(t^2-4d)=:\mathcal T .
\]
Equivalently the commutator is twice the cross product of the two
imaginary vectors, and its squared length is \(-2\mathcal T\).
Reversing the first two factors with \(N_0\) held fixed changes the
sign. Relabeling both inputs and rebuilding \(N_0\) changes the sign
twice. This construction uses no common eigenbasis for unrelated primes.
\lean{Frame} and \lean{Signs} check the indicated coordinate identities.

\subsection{The cubic of discriminant \(-23\)}
In this paragraph \(t=\tau(p)\) and \(d=p^{11}\) are the raw trace
and determinant. I take \(z,\bar z\) to be the two roots of
\(X^2-tX+d\). For \(p\ne23\), the congruences of Wilton in
\cite[(16)]{SerreRamanujan} and Serre's interpretation in
\cite[Section 3.4(b)]{SerreRamanujan} identify the reductions of \(t,d\)
with the trace and determinant of the standard representation of
the Frobenius class for \(X^3-X-1\).
The trace is the number of roots modulo \(p\) minus one.
I use the negative of that trace for the balance. Put
\[
 M=\Re(F^2A+A^2F)=-t(d+t^2)/2.
\]
Reduce the polynomial expressions for \(\mathcal T,M\) modulo 23,
and put \(U=-\mathcal T/3,\ V=(U-M)/5\) in \(\mathbf F_{23}\).
These divisions are defined since \(2,3,5\) are units there.
Substitution gives two indicators. I lift their values to \(0,1\)
in \(\Z\) before forming the balance \(U-2V\).

\begin{center}
\small
\begin{tabular}{@{}llcrrrr@{}}
\toprule
Class & Letter & \((t,d)\bmod23\)& \(U\)&\(V\)& Balance & Count to \(2^{20}\)\\
\midrule
Three-cycle & C & \((-1,1)\)&1&0& \(+1\)&27,316\\
Transposition & T & \((0,-1)\)&0&0&0&41,090\\
Split & S & \((2,1)\)&0&1&\(-2\)&13,618\\
\bottomrule
\end{tabular}
\end{center}
The counts total 82,024 unramified primes. The check in
\checkfile{delta/Transport.py} compares against the recurrence
\(B_0=B_1=0,\ B_2=1,\ B_{n+3}=B_{n+1}+B_n\).
At \(p\) its test compares \(-23B_p^2\bmod p\) first with \(9\bmod p\),
then with 0. At \(p=3\) those residues coincide, so the first decision
must take precedence. The three classes in the table are a finite
quotient of the \(\Delta\) data. Many distinct integral traces can have
the same reduction.

To see the cost of early reduction, put
\(Q_m=(cz)^m+(c\bar z)^m\mathbf j\). Let \(B'_m\) be the sum over the
two coherent labellings of \(\Re(Q_1Q_2Q_m-Q_mQ_2Q_1)\). Expanding
the scalar triple product, as checked in \lean{Words}, gives
\[
 B'_3=\tfrac32 d(t^2-4d)(t^2-d),\qquad B'_4=tB'_3 .
\]
For raw \(\Delta\), neither \(p^{11}\) nor \(4p^{11}\) is a square,
so \(B'_3\ne0\) and \(B'_4/B'_3=\tau(p)\). Reducing first would
give \(B'_4=0\) modulo 23 in all three rows, and \(B'_3=0\) in two
of them. The quotient is taken before reduction. See \note{Ordered}
for the dependence on left multiplication by the phase and for the
higher-power identities.

\subsection{Paired traces of sign words}
For this calculation \(|z|=1\), \(t=z+z^{-1}\). The matrix model of
the two first-level quaternion letters is
\[
 D=\begin{pmatrix}c&c\\-\bar c&\bar c\end{pmatrix},\qquad
 Q_s=D\,\operatorname{diag}(z^s,z^{-s}),\quad s\in\{-1,1\}.
\]
For a length \(n\) word \(w=(s_1,\ldots,s_n)\) take the ordered product
\(W_w=Q_{s_1}\cdots Q_{s_n}\) and the paired scalar
\(E_w=-\Tr W_w-\Tr W_{-w}\). Here \(Q_s\) denotes a choice of sign
at one level. I index rows and columns by \(+1,-1\) in that order.
The two coherent label choices are paired after multiplication.

The full matrix as a Laurent polynomial determines the word. Its
determinant is \(2^n\), and the highest Laurent coefficient is
\[
 [z^n]W_w=\left(\prod_{j=1}^{n-1}D_{s_j,s_{j+1}}\right)
                  D e_{s_1} e_{s_n}^{\,T}.
\]
Only one column is occupied, which identifies the last letter.
Right cancellation recovers the preceding matrix and induction
recovers the word. This statement as a polynomial identity should
be distinguished from evaluation at a special value of \(z\).

Cyclic shift, reversal and simultaneous sign flip preserve \(E_w\).
For reversal, reflect the imaginary components in a plane containing
the two generator vectors. The reflection fixes the generators and,
since it reverses the cross product, reverses multiplication.
For the explicit polynomial, let \(u\) range over sign strings, let
\(k(u)\) count cyclic transitions from minus to plus, and put
\(K(u)=\sum u_i\). Expanding a matrix trace by columns gives
\begin{equation}\label{Automorphic-hcoeff}
 h_r=[z^{n-2r}]E_w
 =\sum_{d_H(w,u)=r}(-1)^{k(u)}
       \{-2\cos(\pi K(u)/3)\}.
\end{equation}
Indeed the exponent is \(\sum s_i u_i=n-2d_H(w,u)\), the transition
sign comes from the lower left entry, and the flipped word contributes
the conjugate phase. Complementing \(u\) gives \(h_r=h_{n-r}\).
Thus with \(h_{-1}=0\),
\[
 E_w(t)=\sum_{r=0}^{\lfloor n/2\rfloor}(h_r-h_{r-1})g_{n-2r}(t).
\]
For example
\[
 E_{--+}=3g_1+g_3,\qquad E_{+++}=g_1+2g_3,\qquad
 E_{+-+-}=14-2g_2-2g_4.
\]
The first two recover the prime reading used in Section~\ref{Automorphic-tower},
since \((E_{--+}+2E_{+++})/5=g_1+g_3\).
The third contains a constant contribution, which must be removed
before assigning it to just the positive powers.

\begin{theorem}[One representative per minority count]\OrbHeading\label{Automorphic-basis}\ignorespaces
At every positive length \(n\), choose any one word for each value
\(j=\min(\# +,\# -)\) between 0 and \(\lfloor n/2\rfloor\).
The resulting paired polynomials form a rational basis for the
polynomials spanned by \(t^n,t^{n-2},\ldots\).
\end{theorem}
\begin{proof}
Work in \(\Z[c][z,z^{-1}]\) and reduce modulo 2, where
\(c^2-c+1=0\) gives the coefficient field \(\mathbf F_4\).
The matrix \(D\) becomes the
outer product \((c,\bar c)^T(1,1)\). The trace of a product of
these rank-one factors equals the product of the traces. If \(a,b\)
are the two traces, \(a+b=t,\ ab=t^2-3\). Therefore
\[
 E_w\bmod2=(1+t^2)^j(a^{n-2j}+b^{n-2j}).
\]
At \(t=1\) the two reduced roots are 0 and 1. For \(n>2j\) the
order at 1 is exactly \(2j\). Distinct orders give independence
by taking the least order in any putative dependence.

If \(n=2q\) the balanced row has even coefficients. Divide that row
by 2 before reduction. At \(t=0\) the two generators are negatives of
each other, so the divided value is
\((-1)^{q+1}\Tr((Q_+^2)^q)\). Here \(\Tr(Q_+^2)=-1\) and
\(\det(Q_+^2)=4\). The trace recurrence starts at \(2,-1\) and
continues by negating the preceding term and subtracting four times
the one before it. It remains odd at positive indices.
All unbalanced rows vanish at 0 modulo 2 because \(a=b\) there.
This separates the last row. The row count equals the dimension,
so independence modulo 2 after this division proves the assertion
over \(\Q\).
\end{proof}
In the exact enumeration through length 20 there are \(2{,}097{,}150\)
nonempty strings, \(29{,}399\) orbits under the three symmetries and
\(29{,}314\) paired polynomials. The first polynomial equality between
different orbits occurs at length 15. Minority count therefore gives
enough representatives for a basis without classifying all equalities.
The recurrence in \note{SignClasses} and the integer calculation in
\checkfile{SignAtlas.py} give the finite counts and the further
specialization test at a common prime and positive exponent for
lengths 1 through 20 when \(\tau(p)\ne0\).

\section{Integer paths and ordered alphabets}\label{Automorphic-alphabet}

Two possible positive interior heights require five distinct
increments if the endpoints are zero. Three symbols suffice when
each increment is specified by an ordered pair. I compare this
encoding with a library of actual words over the cubic alphabet.

\subsection{The minimum alphabet}
Fix \(m\ge1\) distinct positive integer heights and include 0 for
the two ends. Let \(L\) be the number of successive cylinders. Require
the freedom to prescribe every one of the \(L-1\) interior heights
independently. A flat instruction adds a fixed integer to the current
height.

\begin{proposition}[Alphabet size]\OrbHeading\label{Automorphic-alphabetthm}\ignorespaces
For \(L\ge3\) the number of paths is \(m^{L-1}\) and the minimum
possible number of distinct flat instructions, optimizing the height
set, is \(2m+1\). If one instruction is read from two ordered digits
of a common alphabet with an unrestricted decoder, the minimum number
of digits is \(\lceil\sqrt{2m+1}\rceil\).
\end{proposition}
\begin{proof}
Starting at 0, the sequence of differences determines each successive
height by addition. This proves the path count. The entry and exit
moves require the \(m\) positive heights and their negatives. A repeated
interior height requires zero. The consecutive heights \(1,\ldots,m\)
use only these \(2m+1\) differences. Finally \(q\) digits yield at most
\(q^2\) ordered pairs, and the rule \(qa+b-m\) for \(0\le a,b<q\)
covers all differences when \(q^2\ge2m+1\).
\end{proof}
For \(L=2\) there is no internal transition forcing the zero
instruction. For a prescribed, nonconsecutive set of heights extra
differences may be necessary. The sharp count in \lean{Alphabet} has
the two-interior-site hypothesis.

A direct Hamilton realization uses \(Q_a=1+a\mathbf i+\mathbf j\).
In real-first coordinates,
\[
 Q_aQ_b=(-ab,a+b,2,a-b).
\]
The sum and difference recover both digits. The scalar
\(-\Re(Q_aQ_b(0,q+1,-m,q-1))/2\) reads \(qa+b-m\).
Thus for \(m=12\) five digits in two ordered slots suffice where a
flat decoder needs 25. This reduces the size of the stored alphabet.
The ordered pair still carries the information of the instruction.

\subsection{Recovery of unrestricted words}
The two-slot formula does not prove unique decoding for arbitrary
products. In fact \(Q_0Q_1\) and \(Q_1Q_0\) are pure with squared
norm 6, so both \(0101\) and \(1010\) evaluate to \(-6\).

Choose a positive even \(r\) with \(M=1+r^2\ge q\), put
\(D=1+r\mathbf j\) and \(X_a=D(1+a\mathbf i)\).
Now \(D^2=2D-M\) and \(D\mathbf iD=M\mathbf i\). It follows that
\(X_aD\equiv2D\pmod M\) coordinatewise. Inductively every nonempty
word satisfies
\[
 X_{a_1}\cdots X_{a_s}\equiv2^{s-1}X_{a_s}\pmod M .
\]
Since \(M\) is odd and the first two coordinates of \(X_a\) are
\(1,a\), the ratio of the imaginary \(\mathbf i\)-coordinate to the
real coordinate modulo \(M\) recovers the last digit. Cancel the
factor on the right by its conjugate divided by \(M(1+a_s^2)\).
A nonempty product has squared norm greater than one. The procedure
thus recovers any finite word, including its stopping point. It
uses integral coordinates in a specified frame and growing precision.
The corresponding unrestricted word result is in \lean{LongWords}
and \note{OrderedLong}.

\subsection{Two cubic words}
I now require each library entry to be a fixed nonempty
string in \(C=1,T=0,S=-2\). The width is the maximum word length
of a library entry. Use exactly two entries, allowing repetition,
with strictly positive height after each letter except possibly the
last. The peak includes both endpoints. Require every \(x\to y\)
for integers \(0\le x,y\le m\) except \(0\to0\).
Order affects legality, but the weight of the concatenation is the sum.
A library of \(s\) pieces must satisfy \(\binom{s+1}2\ge2m+1\).

\begin{proposition}[A library at minimum width]
For \(m\ge5\) put \(H=\lceil m/2\rceil\), \(a=\lceil\sqrt H\rceil\),
\(b=\lceil H/a\rceil\). There is a library of at most
\(2a+2b-1\) entries with width \(H\) and peak \(m\). Both the width
and the peak are minimal.
\end{proposition}
\begin{proof}
Take
the weights
\[
 \{0,\pm a,\ldots,\pm(b-1)a,\pm H\}\ \cup\
 \{\pm(H-i):0\le i<a\}.
\]
The first grid has gaps at most \(a\). Adding the top interval of
length \(a\) covers the integers from 0 to \(2H\), and symmetry
covers the negatives. Spell a positive weight \(u\) as \(C^u\),
zero as \(T\), a negative even weight \(-2k\) as \(S^k\) and
\(-(2k+1)\) as \(S^kCS\). The chosen weights exclude \(-1\).
All pieces fit width \(H\), which the move \(0\to m\) forces.

For mixed signs \(+u,-v\) do the negative move first if \(x>v\).
Otherwise do the positive move first, with peak at most \(u+v\le2H\).
Exceeding \(m\) would require \(u=v=H\), and zero difference is
handled by \(T,T\) at positive height. Each negative spelling used here stays between its endpoints
because \(k\ge1\) whenever \(CS\) occurs. For two pieces of the
same sign this suffices, with a zero piece placed on the positive
side. The grid has \(2b+1\) entries and the two intervals add at
most \(2(a-1)\) more. The required endpoint \(m\) forces the peak.
\end{proof}

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{Alphabet.pdf}
\caption{Number of different entries in three models as the allowed
positive heights increase. The orange line minimizes the tested piece
library at width \(\lceil m/2\rceil\) and peak \(\max(m,3)\), except
peak 2 at \(m=1\). The teal line counts ordered-code digits.}
\label{Automorphic-figalphabet}
\end{figure}

At \(m=12\) the eight entries
\(T,C,C^3,C^5,C^6,SS,SSCS,SSSCS\) cover all \(13^2-1=168\)
moves. The reduction to shortest feasible spellings and the separate
peak checks are given in \note{FixedPieces}. The actual 168 scripts
are in \checkfile{BudgetTest.json}. These are possible words over the
alphabet. Arithmetic determines which words occur in a fixed interval
of primes.

\subsection{First returns at cubic primes}
Remove the zero steps between 481207 and 481379. The six remaining
primes, in order, are
\[
 481207,\quad481231,\quad481301,\quad481307,\quad481373,\quad481379 .
\]
They spell \(S,C,S,C,C,C\). The balances are
\(-2,-1,-3,-2,-1,0\). Reading \(S\mid C\mid SC\mid C\mid C\)
gives five individually unbalanced pieces. The joined count first
returns at the final prime. The weighted prefix
\(\sum\sigma_p\sqrt p\log p\), however, ends near \(+2.97876953\).

Here I allow either sign of the interior balance. Let \(\sigma_p\)
be the cubic balance at each selected prime, zero elsewhere,
separately for each comparison. On \([100,10^6]\) let \(V(x)\)
be the signed count through \(x\) of just the chosen letters and put
\[
 W=\int_{100}^{10^6}|V(x)|x^{-3/2}\dd x,\qquad
 E=2\int_0^\infty\left|\sum_{p\le x}\sigma_p\sqrt p\log p\right|^2
                                      x^{-3}\dd x .
\]
Here the zero count before the first prime has over half the matching
measure, so zero is a weighted median. I cut after every interior active
rank not divisible by 3. Every isolated piece is charged on the whole
interval for \(W\) and with the frozen terminal term for \(E\).
I report \(100(1-\text{joined}/\text{sum of isolated})\) percent.

\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Active prime range & Letters & Pieces & Peak \(|V|\)& \(W\) saved & \(E\) saved\\
\midrule
481207--481379&6&5&3&99.9845&99.9746\\
995573--996631&48&33&14&96.0013&99.8451\\
972533--994337&768&513&42&95.8423&98.0286\\
633497--777137&5,280&3,521&102&99.4044&88.0960\\
168269--484361&12,471&8,315&137&99.2759&59.6344\\
\bottomrule
\end{tabular}
\end{center}
All five interval enclosures in \checkfile{Seams.json} exclude zero
for the weighted residual. The program \checkfile{Seams.py} uses
polynomial gcds modulo each prime, integer square roots and outward
rounding. The rows are selected examples. They do not estimate the
frequency of such returns or prove a saving uniform in the starting prime.

\section{Energy under self-convolution}\label{Automorphic-reversal}

Among sign words of fixed length, the alternating word minimizes
the initial energy. Theorem~\ref{Automorphic-reverse} gives a single competitor
of the same length with strictly smaller energy at every subsequent
integer power.

Let \(P(z)=\sum a_jz^j\), let \(\dd\mu\) denote probability arc length on
the unit circle and fix \(q=1/2\). Define
\begin{equation}\label{Automorphic-dyadic}
 \EE(P)=\sum_{i,j}a_i\bar a_jq^{|i-j|}
   =\int |P(z)|^2\frac{1-q^2}{|1-qz|^2}\dd\mu(z).
\end{equation}
This is the kernel in \eqref{Automorphic-pidentity} at \(y_j=j\log2\).
The integral follows by summing two geometric series. Its weight is
between \(1/3\) and 3. Address multiplication makes \(P^s\) the word
containing all ordered \(s\)-fold products collected at each exponent.

\begin{theorem}[Persistent reversal]\OrbHeading\label{Automorphic-reverse}\ignorespaces
Let \(N=2^n\ge8\), \(B=\sum_{j=0}^{N-1}(-z)^j\) and
\[
 P_0=Q_0=1,\qquad
 P_k=P_{k-1}+z^{2^{k-1}}Q_{k-1},\qquad
 Q_k=P_{k-1}-z^{2^{k-1}}Q_{k-1}.
\]
Choose \(A\) to be the member of \(P_n,Q_n\) of larger initial
energy. Then \(\EE(A)>\EE(B)\) but
\(\EE(A^s)<\EE(B^s)\) for every integer \(s\ge2\). For odd \(n\ge3\)
one may take \(A=Q_n\), with exactly as many signs of each kind as
in \(B\).
\end{theorem}
\begin{proof}
First, \(B\) minimizes the initial energy of a sign word of length \(N\),
uniquely up to global sign. Indeed
\[
 q^{|i-j|}=(1-q)^2\sum_{L>|i-j|}(L-|i-j|)q^{L-1}.
\]
The multiplicity counts integer intervals of length \(L\) containing
both positions. Extend the word by zeros. The energy is a positive
weighted sum of squared interval totals. Alternation minimizes the
absolute value of each total by parity, and equality at every interior
interval of length two forces alternation.

The Rudin--Shapiro recursion above gives
\(|P_n|^2+|Q_n|^2=2N\) on the circle. Put
\(F_n=z^{N/2}P_{n-1}(1/z)Q_{n-1}(z)\).
Its exponents start at 1 and the coefficient at \(j\) has absolute
value at most \(j\) by counting the available pairs. Thus
\(|F_n(q)|\le q/(1-q)^2=2\). The cross terms of the two energies
are \(\pm2F_n(q)\), by the geometric expansion of the kernel. Hence
\[
 N\le\EE(A)\le N+4,\qquad
 \EE(B)=N/3+\tfrac49\big(1-(-1/2)^N\big).
\]
The latter equality sums the \(N-k\) pairs at each lag \(k>0\) in
both orders. At odd \(n\ge3\), the leading coefficient of \(P_{n-1}\)
is negative, so \(P_{n-1}(2)<0\), while \(Q_{n-1}(1/2)>0\).
Then \(F_n(q)<0\), and \(Q_n(1)=0\) follows from the recursion.

The coefficients of \(B^2\) have triangular magnitudes. Parseval
and the lower kernel bound give
\(\EE(B^2)\ge(2N^3+N)/9\). Also \(\|A\|_\infty^2\le2N\).
For \(R_s=\EE(A^s)/\EE(B^s)\), Cauchy--Schwarz gives log convexity
of the moments of \(|B|^2\). Consequently
\[
 R_2\le\frac{18(N+4)}{2N^2+1},\qquad
 \frac{R_{s+1}}{R_s}\le
 \|A\|_\infty^2\frac{\EE(B)}{\EE(B^2)}
 \le\frac{2(3N+4)}{2N^2+1}<1,\qquad s\ge1 .
\]
The first bound suffices for \(N\ge16\). At \(N=8\) the word
\(A=(1,1,1,-1,-1,-1,1,-1)\) has energy \(523/64\) against
\(199/64\) for \(B\). After squaring, the energies are
\(755321/8192\) and \(951473/8192\) respectively. This proves the
remaining case.
\end{proof}

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{WordCost.pdf}
\caption{The open words \(1+zQ_n\) and \(1+zB\) for odd \(n\).
Each plotted value divides the first energy by the second at the
same power. Horizontal positions list the tested lengths in order.
The length-nine comparison remains above one after squaring.}
\label{Automorphic-figcost}
\end{figure}

For odd \(n\), prepending a \(+1\) to both \(Q_n\) and \(B\) gives
an unfinished balance of one.
This changes the cross terms. At length \(2{,}049\) the ratio changes
from \(2.9969409766\) to \(0.0029460384\), whereas at length 9 the
second ratio is \(1.65442756\). These comparisons use exact rational
arithmetic in \checkfile{BudgetTest.py}. The ratio compares two
different words at the same power. It gives no estimate for the
absolute change in either energy or for signs prescribed by actual
primes in \eqref{Automorphic-tn}. See \note{SquareLong} for higher powers and
ternary words.

\section{Recursive filters}\label{Automorphic-recursion}

For a normalized filter \(U(1)=1\), the two-letter word \(SC\)
has polynomial \(G=z-2\). The dyadic kernel cancels its squared
modulus exactly,
\begin{equation}\label{Automorphic-white}
 \EE(GU)=3\int|U|^2\dd\mu=3\sum_\ell|u_\ell|^2,\qquad
 U(z)=\sum_\ell u_\ell z^\ell.
\end{equation}
The initial price is 3. Every normalized filter preserves
\((GU)(1)=-1\). I compute separately the sum of the retained
energies and the sum of the energies of successive differences.

\subsection{Optimal branching weights}
Start at \(U_0=1,L_0=1\). At level \(j\) choose a positive integer
\(b_j\) and real weights \(w_{ja}\) with \(\sum_{a=0}^{b_j-1}w_{ja}=1\).
Write
\begin{equation}\label{Automorphic-rec}
 U_{j+1}=U_j\sum_{a=0}^{b_j-1} w_{ja}z^{aL_j},\qquad
 L_{j+1}=b_jL_j,\qquad \rho_j=\sum_a w_{ja}^2 .
\end{equation}
The coefficients before step \(j\) are supported in \([0,L_j-1]\).
Thus the blocks in \eqref{Automorphic-rec} occupy disjoint addresses.

\begin{proposition}[Optimal full-level budget]\OrbHeading\label{Automorphic-levels}\ignorespaces
For nonnegative tariffs \(\omega_j\) and fixed branching numbers, the
least total price for all retained levels is
\[
 \inf_{w}\sum_{j\ge0}\omega_j\EE(GU_j)
    =3\sum_{j\ge0}\frac{\omega_j}{L_j},
 \qquad \EE(GU_j)=3\prod_{i<j}\rho_i.
\]
The equality allows either side to be infinite.
\end{proposition}
\begin{proof}
Disjointness multiplies the squared coefficient sum by \(\rho_j\).
Cauchy--Schwarz gives \(\rho_j\ge1/b_j\), with equality at uniform
weights. The same choice attains every finite minimum and hence the
infinite minimum by monotonicity.
\end{proof}
For example constant branching \(b>1\) at unit tariff gives
\(3b/(b-1)\) including the initial level. A fixed cap on \emph{total}
available addresses instead forces a positive floor by
\eqref{Automorphic-white}. There is no finite full-level bill under that cap
at unit tariff.

\subsection{The cost of successive differences}
I now take unit tariffs. Suppose \(w_{j0}=\rho_j\). Then the scalar product of the old
coefficient vector (padded with zeros) with the new one equals
the new squared norm, since only the first block overlaps. Consequently
\[
 \EE(G(U_j-U_{j+1}))=\EE(GU_j)-\EE(GU_{j+1}).
\]
For any \(b\ge3\) and \(1/b\le r\le1\) one can realize
\(w_0=\sum w_a^2=r\). Put
\[
 a=\frac{1-r}{b-1},\qquad h^2=\frac{(1-r)(br-1)}{2(b-1)},\qquad
 w=(r,a+h,a-h,a,\ldots,a).
\]
The sum is 1 and the sum of squares is
\(r^2+(b-1)a^2+2h^2=r\). These are real weights, which can
include a negative entry.

For \(0\le\theta\le1\), take
\(\alpha=\theta+\ii\sqrt{\theta(1-\theta)}\). The two complex
numbers \(\alpha,1-\alpha\) are orthogonal as real vectors, with
squared lengths \(\theta,1-\theta\). Since the coefficients of
\(U_j\) are real, \(V_j=\alpha+(1-\alpha)U_j\) satisfies
\begin{equation}\label{Automorphic-retained}
 \EE(GV_j)=3\left(\theta+(1-\theta)\prod_{i<j}\rho_i\right).
\end{equation}
If the product tends to zero, the limiting price is \(3\theta\).
When each \(w_{j0}=\rho_j\) and the product has limit \(\ell\),
the sum of the prices of all successive changes is
\(3(1-\theta)(1-\ell)\) by telescoping. In particular the bill is
\(3(1-\theta)\) if \(\ell=0\). The sum of the retained
prices at every level diverges for \(\theta>0\).
\lean{RecursiveBudget} proves the coefficient identities, capacity
bound, real-weight realization and the telescoping and geometric sums.

\subsection{Two stages of eight branches}
Two separate scales of eight addresses give \(64\) positions.
For \(0\le a,b<8\) take
\[
 v=(2,2,2,9,9,9,9,8)/50,\qquad
 w_{a+8(7-b)}=v_b/8 .
\]
Direct summation gives \(\sum w=1,\ \sum w^2=w_0=1/50\).
With \(\theta=1/50\), the retained price at level \(j\) is
\(3(1/50+(49/50)50^{-j})\). The first three values are
\(3,\,297/2500,\,7647/125000\) and the limit is \(3/50\).
The removed fraction of the initial energy tends to \(98\%\).

Conjugating the same polynomial gives a different minimum.
For a polynomial \(F\) with \(F(1)=1\) and at most \(n\ge2\)
distinct exponents, put \(F^*(z)=\overline{F(1/\bar z)}\).
The constant coefficient of \(FF^*\) is \(s=\sum|f_i|^2\ge1/n\).
At most \(n(n-1)\) remaining positions have total coefficient \(1-s\).
Hence
\[
 \int|FF^*|^2\dd\mu
    \ge s^2+\frac{(1-s)^2}{n(n-1)}
    \ge\frac{2n-1}{n^3}.
\]
The middle expression is increasing on \(s\ge1/n\), since its
unconstrained minimum occurs at \(s=1/(1+n(n-1))\).
Uniform coefficients at exponents \(2^i-1\), \(0\le i<n\), attain
the bound. Indeed the 2-adic valuation of a positive difference
identifies the smaller index and hence both indices.
At \(n=8\) the minimum is \(15/512>1/50\). The two-percent construction
uses the dilated, reversed second address. The distinction is also
visible in the cost of the intermediate half-step, analyzed in
\note{EightLimits}.

\subsection{Two nonpolynomial filters}
I give two filters with finite total cost and infinite mean exponent. Let
\(w=\sqrt{1-z}\) be the analytic branch with value 1 at zero. Set
\[
 K=1-w,\qquad H_\lambda=e^{-\lambda w},\qquad \lambda>0 .
\]
The binomial expansion gives positive coefficients for \(K\) in
positive degrees. Their sum is 1 by the radial limit. Since
\(H_\lambda=e^{-\lambda}\sum_{m\ge0}\lambda^m K^m/m!\), it also
has nonnegative coefficients of sum one. Both have infinite mean
exponent by the radial derivative at 1.

Write \(z=e^{\ii t}\), \(v=\sin(|t|/2)\) and
\(u=\Re w=\sqrt{v+v^2}\) on \(-\pi\le t\le\pi\).
Then \(1-|K|^2=2(u-v)\). Using \eqref{Automorphic-white} and monotone convergence,
\[
 \sum_{s\ge0}\EE(GK^s)
 =\frac32\int\left(1+\sqrt{1+1/v}\right)\dd\mu=\frac92 .
\]
Indeed the second average is
\((2/\pi)\int_0^1[v(1-v)]^{-1/2}\dd v=2\).
For the exponential the post-initial charge is
\[
 \sum_{s\ge1}\EE(GH_\lambda^s)=
 \frac3\pi\int_0^\pi\frac{\dd t}{e^{2\lambda u}-1}
 \le\frac{\pi}{2\lambda^2}.
\]
To see the bound, \(\sin x+\sin^2x\ge x\) on \([0,\pi/2]\) since
the difference has nonnegative endpoint values and its derivative
changes sign once from positive to negative in the interior.
Thus \(u\ge\sqrt{t/2}\). Extend the majorant to infinity, substitute
\(v=\lambda\sqrt{2t}\) and integrate the geometric series using
\(\sum_{n\ge1}n^{-2}=\pi^2/6\). At \(\lambda=8\) the total is less
than \(3.025\). The growing support and the single preserved value
at \(z=1\) are essential qualifications. \note{InfiniteFilter} treats
finite approximations and the cost of counting the intermediate factors.

\section{One complex reading in a prime window}\label{Automorphic-late}

I prescribe a single complex Fourier value in each window.
I allow the replacement to depend on this value. I charge neither the
computation of the target nor storage of the chosen indices.
Proposition~\ref{Automorphic-freeblock} allows arbitrary complex weights.
Theorem~\ref{Automorphic-twoprices} keeps a subset of the original primes with
their original weights.

\subsection{Free complex weights}
Fix \(n\ge1\) positions \(y_1<\cdots<y_n\), with gaps \(h_i=y_{i+1}-y_i\),
and allow complex weights \(v_i\). Impose
\(\sum_i v_i e^{-\ii t y_i}=d\). For \(K_{ij}=e^{-|y_i-y_j|}\)
the minimum of \(v^*Kv\) is
\begin{equation}\label{Automorphic-capacity}
 \frac{|d|^2}{1+\displaystyle\sum_{i=1}^{n-1}
           \frac{\cosh h_i-\cos(th_i)}{\sinh h_i}} .
\end{equation}
Indeed, set \(u_i=e^{\ii t y_i}\), \(r_i=e^{-h_i}\).
Apply the triangular change of coordinates with first output \(x_1\)
and successive outputs \((x_{i+1}-r_i x_i)/\sqrt{1-r_i^2}\).
Its matrix \(B\) satisfies \(BKB^*=I\) by direct substitution, since
\(K_{i+1,j}=r_iK_{ij}\) for \(j\le i\). Hence
\(u^*K^{-1}u=\|Bu\|^2\), the denominator above. Cauchy--Schwarz
gives the minimum, attained by \(dK^{-1}u/(u^*K^{-1}u)\).
Every summand in the denominator is at most \((1+t^2)h_i/2\)
by \(\tanh(h/2)\le h/2\), \(1-\cos(th)\le t^2h^2/2\) and
\(\sinh h\ge h\). In a fixed interval, adding positions alone
therefore has a finite benefit.

For \(M=2^k,\ k\ge1,\ M\le N<2M\), write
\(u_N=(N-M+1/2)/M\) and \(t_N=\log(u_N/(1-u_N))\).
Take the full corrected readings \(d_N=D_N(t_N)\) of
Section~\ref{Automorphic-energy}. In window \(N\) allow \(b_N\ge1\) distinct
real positions in \([N/2,3N/2]\) and arbitrary complex weights
satisfying the constraint above with \(d=d_N,\ t=t_N\).
Let \(Q_M(K)\) be the infimum of the sum of the \(M\) energies
subject to \(\sum_N(b_N-1)\le K\).

\begin{proposition}[A common budget for the block]\OrbHeading\label{Automorphic-freeblock}\ignorespaces
Assume the hypotheses of Theorem~\ref{Automorphic-rate} for one fixed function
and \(b=0\). Uniformly for integers \(K\ge0\), as \(M\to\infty\),
\[
 Q_M(K)\asymp\frac{M}{K+\sqrt M}+\frac1{\sqrt M}.
\]
\end{proposition}
\begin{proof}
Write \(c_N=|d_N|\). I first show
\(\sum c_N+\sum c_N^2\ll\sqrt M\).
In each bin \(j\le t_N<j+1\), the logistic density is
\(O(e^{-|j|})\), so consecutive frequencies are separated by
\(\gg e^{|j|}/M\). In \eqref{Automorphic-ef}, a zero within distance 2 of
the bin contributes at most \(\exp(-cM(t_N-\gamma)^2)\) for
some \(c>0\), by the sinc estimate. Its sum over the bin is
\(O(1+\sqrt M e^{-|j|})\) by comparison with a Gaussian integral.
Distant zeros contribute exponentially little after two powers
are reserved for summation. Use the local count and
\(c_N\ll\log(3+|j|)\) to obtain the two asserted bounds by summing
over \(|j|\le1+\log(2M)\).

Within \(M^{-1/2}\) of a fixed zero ordinate there are
\(\asymp\sqrt M\) samples with \(c_N\gg1\). The finitely many
other nearby ordinates are separated from this one and their
contribution tends uniformly to zero there. For these samples the
denominator of \eqref{Automorphic-capacity} is \(O(\min(b_N,M))\), since
each summand is bounded at bounded frequency and the total length
is at most \(N\). Cauchy--Schwarz and \(\sum(b_N-1)\le K\)
give the first lower bound. The cap \(O(M)\) gives the second.

For the upper bound let \(S=\sum_N c_N\), which is positive for
large \(M\), and take \(b_N=1+\lfloor Kc_N/S\rfloor\).
Equal gaps give a denominator \(\gg\min(b_N,M)\), since each
summand is at least \(\tanh(h_i/2)\). Thus the total energy is
\[
 \ll\sum_N c_N^2/b_N + M^{-1}\sum_N c_N^2.
\]
The first term is \(O(\sqrt M)\) and also at most \(S^2/K\)
when \(K>0\). These bounds prove the result.
\end{proof}
For \(K=\lceil M k^p\rceil\) the dyadic sum is finite precisely for
\(p>1\) under the same hypotheses. The allocation above uses the
whole block. An allocation using only the readings already seen
is given in \note{Capacity}.

\subsection{Two costs on one subset}
Return to \(\sigma_p=1-\#\{\text{roots of }X^3-X-1\bmod p\}\),
\(p\ne23\), and set \(y_p=\log p\), \(g(y)=y w_N(y)\),
\(I=[N/2,3N/2]\), \(b=|1/2+\ii t|\).
For a subset \(J\) of distinct eligible primes with \(y_p\in I\) set
\[
 V(y)=\sum_{\substack{p\in J\\y_p\le y}}\sigma_p,\qquad
 \mu_J=\sum_{p\in J}\sigma_p g(y_p)e^{-y_p/2}\delta_{y_p},\qquad
 d=\widehat\mu_{\rm all}(t),\quad c=|d|.
\]
The allowed error is \(\epsilon=N^{-3}\) or \(e^{-N/3}\).
Charge the two prices
\[
 W(J)=\min_{s\in\R}\int_I|V(y)-s|e^{-y/2}\dd y,\qquad
 E(J)=\|\widehat\mu_J\|_C^2.
\]
Primes may be reused in different windows. The matching price uses one
centering constant on the original window and the energy includes the
terminal tail.

I use the fixed splitting field of \(X^3-X-1\). Denote its standard
two-dimensional Artin function by \(L_{\rm cub}\). It corresponds to
the weight-one form \(\eta(z)\eta(23z)\)
\cite[Example 3.5.6]{ng}. I use the analytic hypotheses of
Theorem~\ref{Automorphic-rate} for its entire completion and nonvanishing on
the boundary lines. The unconditional input on primes is
\cite[Corollary 1.3]{TZ} for its fixed splitting field. A possible
exceptional real zero in that estimate is fixed below 1.

\begin{lemma}[Cubic prime profile]\OrbHeading\label{Automorphic-cubicprofile}\ignorespaces
Assume \(\mathrm{CL}(L_{\rm cub})\). For \(|t|\le\sqrt N\)
and each fixed \(L>0\), the full prime reading satisfies
\[
 d=\tfrac12 H(-\ii t)^N+\sum_{\gamma}m_\gamma
 H(\ii(\gamma-t))^N+O_L(N^{-L}),
\]
where the \(\gamma\)'s are distinct zero ordinates and \(\gamma\ne0\).
In particular \(c\ll\log(3+|t|)\), and \(c\gg_R1\) if
\(|t|\le R/\sqrt N\) for any fixed \(R>0\).
\end{lemma}
\begin{proof}
The central value is positive by the Mellin integral, since
\(\eta(\ii y)\eta(23\ii y)>0\) for \(y>0\). The standard
character at squared elements has mean \((2+3\cdot2-2)/6=1\).
Apply \eqref{Automorphic-ef} with the sign reversed, since \(\sigma_p\) is
the negative standard trace. Removing the squares therefore adds
\(\tfrac12H(-\ii t)^N\) by the partial summation used in
Section~\ref{Automorphic-tower}, now with the fixed-field prime count.
The choice of an arbitrarily large power of \(\log x\) in
\cite[Corollary 1.3]{TZ} absorbs the derivative factor \(1+|t|\).
Powers of exponent at least three and the fixed ramified prime
give exponentially small errors. The local zero count bounds the
sum, and the gap at zero leaves only the central profile when
\(|t|\le R/\sqrt N\), up to a rapidly decreasing error.
\end{proof}

\begin{theorem}[Two costs for one reading]\OrbHeading\label{Automorphic-twoprices}\ignorespaces
Fix \(\kappa>0\). Suppose \(\kappa/N\le|t|\le\sqrt N\),
\(c\ge2\epsilon\) and \(A\ge A_0\) for a sufficiently large fixed
constant \(A_0\). For all sufficiently large \(N\), put
\[
 \mathcal E_N(A)=
 \min_{\substack{|\widehat\mu_J(t)-d|\le\epsilon\\
               W(J)\le Ac/(\sqrt N b)}} E(J)
\]
with value \(+\infty\) for an empty feasible set. Then
\[
 \mathcal E_N(A)\gg
 \frac{c^2}{b^2\sqrt N\sqrt{1+\min(N,\log A)}} .
\]
Assuming \(\mathrm{CL}(L_{\rm cub})\), the reverse inequality holds
up to a constant. The constants are uniform in \(A,t,c,N\) in this range.
\end{theorem}
\begin{proof}
\emph{Lower bound.}
For any compactly supported smooth complex test \(\psi\),
Lemma~\ref{Automorphic-prefix} and integration by parts give
\[
 \left|\int\psi\dd\mu_J\right|^2
 \le\frac{E(J)}2\int (|\psi|^2+|\psi'|^2)\dd y.
\]
Indeed the pairing equals \(\int(\psi-\psi')P_{\mu_J}\dd y\).
Cut the probe \(e^{-\ii ty}\) off smoothly outside twice the radius
\(R=\min(N,C\sqrt{N(1+\log A)})\) about \(N\), leaving it intact
inside \(R\). Exponential tilting of the uniform density gives
\(|g|+|g'|\ll\sqrt N e^{-c_1(y-N)^2/N}\) on \(I\).
Indeed, for a small real tilt \(u\), put
\(\Lambda(u)=\log H(u)\). The tilted density and its derivative
have uniform bounds \(O(N^{-1/2})\) and \(O(N^{-1})\) by Fourier
inversion as in Lemma~\ref{Automorphic-smoothing}, inserting one frequency
factor for the derivative. Undo the tilt at
\(u=\delta(y-N)/N\) using \(\Lambda(u)=u+O(u^2)\) and small
fixed \(\delta>0\). Summation by parts
against \(V-s\) makes the discarded reading
\(O(Wb\sqrt N e^{-c_1R^2/N})\), or zero when \(R=N\).
Taking \(C\) large leaves a reading of modulus at least \(c/4\).
The test integral is \(O(b^2R)\), proving the lower estimate.

\emph{Construction.}
Assume the hypothesis on the cubic zeros. Set
\[
 R_1=\delta_0\sqrt{N(1+\min(N,\log A))},\qquad z=1/2+\ii t.
\]
Choose \(\delta_0>0\) small, then \(A_0\) large. I take
\(\sqrt N\le R_1\le N/12\). On \(|y-N|\le R_1\) one has
\[
 g(y)\gg\sqrt N e^{-C_2R_1^2/N},\qquad
 |g'(y)/g(y)|\ll R_1/N+N^{-1/2}.
\]
To see this, solve \(\Lambda'(u)=y/N\). The tilted variance
\(\Lambda''(u)\) is bounded below near zero, so
\(|u|\ll R_1/N\) and \(uy-N\Lambda(u)\ll R_1^2/N\).
At its mean the tilted density is
\((2\pi N\Lambda''(u))^{-1/2}(1+o(1))\) uniformly.
This follows in Fourier inversion by scaling frequency by
\(N^{-1/2}\), Taylor expanding the centered characteristic
function to second order and using the uniform Gaussian and tail
bounds in Lemma~\ref{Automorphic-smoothing}. Undoing the tilt and using the
derivative estimate proves both bounds. Choose \(\delta_0\)
so \(C_2R_1^2/N\le\min((1+\log A)/2,N/100)\).

Tile this interval by equal cells of length \(h\asymp N^{-3}\).
Near \(y-h/4\) and \(y+h/4\) in a cell centered at \(y\), take
two C primes at one end and one S prime at the other, each
within log distance \(N^{-6}\) of its designated point.
Take disjoint triples in both orientations, with
\[
 K_y=\left\lfloor\frac{D c\,e^{y/2}}{R_1 b g(y)}\right\rfloor
\]
triples of each orientation for a large fixed \(D\).
By \cite[Corollary 1.3]{TZ}, differencing the two endpoint
counts with an inverse logarithmic saving of order greater than 7
gives \(\gg e^y/N^7\) primes of each required class per
neighborhood. The quantity being rounded grows exponentially even
for \(c>\epsilon\), since \(y\ge11N/12\). It is at most a
polynomial in \(N\) times \(e^{y/2+N/100}\) by
Lemma~\ref{Automorphic-cubicprofile}. Thus the supply suffices.

Every subcollection of whole triples returns to count zero in
each cell. With \(B(y)=e^{-y/2}V(y)\) this gives
\[
 |B(y)|\ll\frac{Dc}{R_1 b g(y)}
\]
in the tiled interval and \(B=0\) elsewhere. Taking zero as the
centering constant gives
\(W\ll Dc\,e^{C_2R_1^2/N}/(\sqrt N b)\le Ac/(\sqrt N b)\)
once \(A_0\) is sufficiently large. In the sense of distributions
\(\mu_J=(gB)'+(g/2-g')B\). Hence, with
\(K(y)=e^{-y}\one_{y\ge0}\),
\[
 P_{\mu_J}=gB-K*((g/2+g')B),\qquad
 E(J)\ll\|gB\|_2^2\ll D^2c^2/(R_1b^2).
\]
This includes the terminal contribution by Lemma~\ref{Automorphic-prefix}.

\emph{Selection of triples.}
It remains to attain the reading. Put \(s=tR_1\),
\(m=\min(1,|s|)\). Rotate by \(e^{\ii tN}\bar z/b\) and divide
the imaginary coordinate by \(m\). The transformed target is
\(O(c)\). For \(|s|<1\), Lemma~\ref{Automorphic-cubicprofile} makes
\(e^{\ii tN}d\) real up to \(O_L(N^{-L})\) with \(c\gg1\).
The additional rotation gives imaginary part
\(O(|t|+N^{-L})\), which suffices since \(|t|\ge\kappa/N\).

After division by \(h b g(y)e^{-y/2}\), the transformed reading of
a triple is within an arbitrarily small fixed error of
\[
 \pm u_s(v),\qquad
 u_s(v)=(\cos(sv),-\sin(sv)/m),\qquad v=(y-N)/R_1.
\]
Indeed, a triple in the first orientation sums two differences of
\(g(x)e^{-zx}\). Each difference is the integral of
\(e^{-zx}g(x)(z-g'(x)/g(x))\) over half a cell up to endpoint
errors \(O(N^{-6})\). The relative length and amplitude errors
are \(O(N^{-6}/h+h)\), and the phase error is
\(O(|t|h/m)=o(1)\). When \(m<1\) one has \(|\sin(sv)|\le m\)
and \(|t|/m=1/R_1\), so the correction from \(g'/g\) remains
\(O(\sup|g'/g|)\) after stretching. Decrease \(\delta_0\) if needed.

The two coordinates of \(u_s\) have zero mixed integral on
\([-1,1]\). Their squared integrals are
\(1+\sin(2s)/(2s)\) and \((1-\sin(2s)/(2s))/m^2\), both uniformly
positive. Since both coordinates are bounded by one, every real
unit vector \(n\) satisfies \(\int_{-1}^1|n\cdot u_s(v)|\dd v\gg1\).
The midpoint sum has error \(O(|t|h/m)\).
Allowing each triple a coefficient in \([0,1]\) gives a compact
convex set. In every direction choose the more favorable orientation
in each cell or neither. As
\(K_y h b g(y)e^{-y/2}=(1+o(1))Dch/R_1\), the support function
is \(\gg Dc\) in every direction. Separation puts a disk of that
radius inside the set. Fix \(D\) large enough to contain the target.

Any three strictly fractional variables admit a nonzero real
dependence among their complex readings. Perturb along it until
one variable reaches an endpoint. Repeating leaves at most two
fractional triples. Discard both. Their original readings are
bounded by a polynomial in \(N\) times \(e^{-11N/24}\), hence
the error is below either tolerance. The cost estimates apply to
the remaining whole triples. The same upper construction works
for \(\epsilon<c<2\epsilon\). For \(c\le\epsilon\) take the empty set.
\end{proof}
See \note{JointPrice}, Sections 1--4, for the detailed estimates,
and \lean{BoxRounding} and \lean{JointPrice} for the finite rounding
and dual steps.

\subsection{Mixed frequencies}
Use the same midpoint \(u_N\), now with \(t_N\) the quantile at \(u_N\)
of the distribution
\[
 F_k(t)=\frac{q_k}{1+e^{-t}}+
 (1-q_k)\min\left(1,\max\left(0,\frac12+\frac{t}{2\sqrt M}\right)\right),
 \qquad 0\le q_k\le1 .
\]
Use the same tolerance in every window, choosing either rule above.

\begin{corollary}[Simultaneous summability]\OrbHeading\label{Automorphic-jointseries}\ignorespaces
Under the stated analytic inputs for \(L_{\rm cub}\), there are
subsets \(J_N\) preserving the specified readings to tolerance with
both \(\sum_N W(J_N)\) and \(\sum_N E(J_N)\) finite if and only if
\(\mathrm{CL}(L_{\rm cub})\) holds and \(\sum_k q_k<\infty\).
\end{corollary}
\begin{proof}
For large blocks all midpoint quantiles lie inside
\((-\sqrt M,\sqrt M)\) because the logistic tails have mass
less than \(1/(2M)\). By symmetry, even \(M\) and a bounded density,
\(|t_N|\gg1/M\). In each unit bin \([j,j+1)\) the sample spacing
is \(\gg [M(q_ke^{-|j|}+M^{-1/2})]^{-1}\).

Suppose first that all cubic zeros are on the line. Apply the
Gaussian sum argument of Proposition~\ref{Automorphic-freeblock} to
Lemma~\ref{Automorphic-cubicprofile}, now including the central term. With
\(c_N=|d|\) and \(b_N=|1/2+\ii t_N|\) in this paragraph, the
sum of \(c_N/(\sqrt N b_N)\) over a bin is
\[
 \ll\frac{\log(3+|j|)}{1+|j|}
       (q_ke^{-|j|}+M^{-1/2}).
\]
For \(c_N^2/(\sqrt N b_N^2)\) square the first factor on the right
by the pointwise bound. Sum and apply the construction of
Theorem~\ref{Automorphic-twoprices} with fixed \(A\). Both costs in the block
are \(O(q_k+k^2/\sqrt M)\).

Conversely, summation by parts on the entire interval, as in the
lower bound, gives
\(c_N-\epsilon\ll b_N\sqrt N\, W(J_N)\).
On the line, a sufficiently large fixed \(R\) gives
\(\gg q_k\sqrt M+1\) midpoint samples with
\(|t_N|\le R/\sqrt M\), by integrating the density and allowing
one sample of rounding error. Each has \(c_N\gg_R1\), so the
matching cost is \(\gg q_k+M^{-1/2}\) per block. If an off-line
zero exists, the strict maximum argument in Theorem~\ref{Automorphic-rate}
gives exponential growth on a fixed bounded interval. Removing
squares and higher powers changes the reading by at most \(O(1)\)
there. The mixture density on that interval is \(\gg M^{-1/2}\),
so every sufficiently late block contains a sample there.
The same inequality forces exponential cost. This proves necessity.
\end{proof}
See also \note{MixedScan} and \note{JointPrice}, Sections 5--6.

Choosing \(q_k=\prod_{i<k}\rho_i\) links this schedule to
Section~\ref{Automorphic-recursion}. For \(\rho_i=((i+1)/(i+2))^p\), \(p>0\),
the product is \((k+1)^{-p}\), summable exactly for \(p>1\).
This choice changes the frequencies observed. It supplies no proof
that the prime bills converge for the resulting schedule.

\section{Finite calculations and verification}\label{Automorphic-verification}

The finite tower enclosure at \(N=9\) uses 58,718 primes, ending at
729413. At scale \(10^{18}\), \checkfile{delta/TowerTest.py} gives
\[
 428108160241006191\ \le\ 10^{18}T_9\
                  \le\ 428108322539757712 .
\]
For the paired degree 1 and 3 prime coefficients taken before squaring,
\checkfile{delta/Dip.py} gives
\[
 987523793566086873\le10^{18}(3E_9)\le987523793740620516 .
\]
These are different energies. The tower calculation retains degrees
through \(J=80\) and bounds the rest using
\(\sum_{j>J}2^{-j}(j+1)^2=2^{-J}(J^2+6J+11)\).
The logs, spline evaluations, prefix arithmetic and terminal contribution
are enclosed by integer bounds. The floating-point comparisons in the
same directory serve as numerical checks only.

The formal sources are fixed at
\href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/commit/b46c4ccfc988830fe1e0b81f54c12b18d4f33611}{revision \texttt{b46c4ccf}}.
The recorded Lean 4.37 run covered 48 modules and 1,553 declarations
with 44 roots imported together. See the
\href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/actions/runs/52006279322}{archived run}
and the \href{\repo/tree/0f4ce26d5c3f1f4446f035b9f611f110061369b4/verification/grand-rh}{verification directory}.
The command for the calculations in that archive, run from its verification directory, is
\texttt{python -B checks/Verify.py --full}. For the examples of
this part I also give a shorter calculation in
\texttt{checks/Automorphic/VerifyEdition.py} with the present paper.
The formal results cited above have the hypotheses in their source
statements. In particular the contour shifts, asymptotic estimates
and prime selection arguments are written proofs. The numerical
checks apply only to the indicated finite ranges.

For the symmetric powers of Delta the question is the quantifier
in Theorem~\ref{Automorphic-towercrit},
\[
 \boxed{\quad\forall N_0\quad\exists N\ge N_0\quad T_N\le1.\quad}
\]
The enclosure at 9 supplies one witness for \(N_0\le9\). The
upper bound in Proposition~\ref{Automorphic-maj} grows with \(N\), so
this calculation leaves the arbitrarily late inequality open.
\subsection*{The finite identities}
The calculations at prime powers are formalized in \lean{PrimeSupport}, \lean{EulerWords} and
\lean{CatalogueMap}. The Lean address \((p,k)\) means \(p^{k+1}\).
Arithmetic functions in Lean have an extra value zero at index zero.

\lean{HeckeInputs} proves multiplicativity, finite stabilization
and recovery of the Hecke series. I use here the formal Hecke product.

I give the two equivalences in \lean{Disk} and \lean{Characters}.
In \lean{FamilyInputs} I express both tests directly on the cylinder.

\lean{StandardMap} proves the ratio and summable-channel tests.
\lean{CatalogueMap}, theorem \texttt{Standard.all\_ranks}, proves
the quantified statement. Supplying the members of the catalogue,
their multiplicativity and their boundary data is part of its input.
\clearpage
\endgroup

\clearpage
\part{Power grids and intervals at fourth powers}\label{partIntervals}
\begingroup
\newcommand{\I}{\mathbf i}
\newcommand{\J}{\mathbf j}
\newcommand{\K}{\mathbf k}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Res}{\operatorname{Res}}
\setlist[enumerate]{label={\rmfamily(\roman*)},nosep,leftmargin=2.3em,topsep=4pt}

\section{A prime sum for two orders at a common zero}\label{ordgrid}
In \sref{bandtest} the coefficient of a pole is a signed combination
of orders. If the orders occur in the ratio prescribed by the two
fields, the pole disappears. I now change the two coefficients.

On page 3 of his revised paper on Masullo's trace comparison \cite{L6}, Liu writes the discrepancy as a sum over zeros outside a strip. In his Dedekind paper \cite[\S1.7]{LiuD} he compares my use of relative orders with the information in a single field. Those two passages suggested a way to improve my prime cylinder. I wanted a finite sum that could detect a zero even when the rational and field zeta functions vanish at exactly the same point.

Let $L/\Q$ be a fixed finite Galois extension of degree $d$. Write $\delta\in(0,1)$ for the Dottie number, the root of $x=\cos x$. I give each unramified prime weight $1-\delta$ if it splits completely in $L$, and weight one otherwise. Ramified primes receive weight zero. Write $a(p)$ for this weight. At a common zero the two orders enter as
\[
                \delta\,m_L/d-m_{\Q}.
\]
Since the orders are integers and $\delta$ is irrational, the result cannot vanish. A real zero in $(1/2,1)$ can belong only to $\zeta_L$, so the coefficient there is positive. This lets me take a positive part after accumulating many signed readings.

Theorem~\ref{thm:class} shows that one scalar estimate per starting square suffices for Liu's class estimates. For the sextic field, Theorem~\ref{thm:half} identifies the coefficient of prime squares that removes the logarithmic drift. Section~\ref{sec:final} reduces the problem to the upper bound for one finite sum. The proofs of these reductions use classical analytic continuation and explicit formulas. Corollary~\ref{cor:import} gives the bounds under the corresponding zero-location hypothesis.

I give the editions and pages used in Appendix~\ref{liueditions}.
I use the withdrawn record \cite{L9} only for its date and status.
I gave the cumulative test and the half weight in
\cite[\S9]{Signed}. Here I also treat an arbitrary fixed Galois
extension and every fixed positive power in the sampling grid.

\section{A finite prime test on every power grid}\label{sec:test}

Liu's smooth weight \cite[pp.~16--17, 1223, (1195)]{LiuD} is
\[
 F(y)=\begin{cases}
 3y-\frac43 y^2+\frac14 y^3,&0<y\le1,\\[2pt]
 4-(\log y+25/12)/y,&y\ge1.
 \end{cases}
\]
For $X\ge1$ define the \emph{finite} increment
\begin{equation}\label{eq:Y}
 Y(X)=\sum_{p\le(4X)^2} a(p)\frac{\log p}{p}
             \bigl(F(4X/p)-F(X/p)\bigr).
\end{equation}
The dilation is fixed at four, independently of the splitting types. All logarithms are natural unless a base is shown.

\subsection{The signed difference in degree four}

Let $t$ commute with Hamilton's units $\I,\J,\K$, with $\I\J=\K$. For a real number $u$ put
\[
 A=\I,\qquad C_u=(\J+u\K)/2,\qquad
 R_u(t)=(1+tA)(1+t C_u)(1-t A)(1-t C_u).
\]
This is a choice of two transverse coordinates for the closed walks of \sref{rectcalc}. Each rectangle closes before the next one starts. Direct multiplication gives
\[
 [t]R_u=0,\qquad [t^2]R_u=1+(1+u^2)/4+\K-u\J.
\]
In an exchange all individual fourth coefficients cancel. Only the commutator of the two quadratic coefficients remains. Since $[\K,\J]=-2\I$,
\[
 [t^4](R_vR_u-R_uR_v)=2(u-v)\I.
\]
Thus the following reading requires no main term or density constant.
\begin{equation}\label{eq:swap}
 D(X)=\frac{\sqrt X}{2}\,[t^4]_{\I}
  (R_{Y(4X)}R_{Y(X)}-R_{Y(X)}R_{Y(4X)})
     =\sqrt X\{Y(X)-Y(4X)\}.
\end{equation}
Here $[t^4]_{\I}$ denotes the real coefficient of $\I t^4$. Degrees one through three are unchanged. Interchanging the two orders reverses the sign. The first coefficient that depends on the order therefore gives the signed difference directly. The arithmetic challenge is to bound its accumulation.

\subsection{Accumulation before taking a positive part}

Fix $s>0$ and put $t_m=s\log m$, $\Delta_m=t_{m+1}-t_m$. Write $x_+=\max(x,0)$ and set
\[
 S_m=\sum_{k=1}^m\Delta_k D(k^s),\qquad
 U_M=\frac1M\sum_{M\le m<2M}(S_m)_+.
\]
In $S_m$ I sum from the first sample through $m$, keeping both signs. I take the positive part of each prefix before averaging over $M\le m<2M$.

\begin{theorem}\OrbHeading\label{thm:main}\ignorespaces
Let $\alpha$ be the supremum of $0$ and the numbers $\Re\rho-1/2$ for nontrivial zeros of $\zeta_L$ or $\zeta_{\Q}$. For every fixed $s>0$,
\begin{equation}\label{eq:exponent}
 {\displaystyle\limsup_{j\to\infty}
       \frac{\log(1+U_{2^j})}{j\log 2}=s\alpha .}
\end{equation}
Consequently, $U_M\ll_\epsilon M^\epsilon$ for every $\epsilon>0$ on all sufficiently late dyadic rows is equivalent to the critical-line assertion for both zeta functions. For a given $0\le a<1/2$, the corresponding bounds $U_M\ll_\epsilon M^{sa+\epsilon}$ are equivalent to the absence of zeros with $\Re\rho>1/2+a$ in the open strip for these functions.
\end{theorem}

The last statement follows from the exponent. The limsup allows gaps between large readings. It gives no lower bound on every individual dyadic row. Theorem~\ref{thm:drift} gives the exact behavior at $\alpha=0$. I return to a direct arithmetic approach in Section~\ref{sec:composite}.

\section{The coefficient at a common zero}\label{sec:proof}

\subsection{The multiplier for two equal dilations}

Let $Y_\infty$ denote \eqref{eq:Y} with the cutoff removed. Chebyshev's estimate $\sum_{p\le x}\log p\ll x$ and the first branch of $F$ give
\[
 |Y_\infty(X)-Y(X)|\ll X\sum_{p>16X^2}(\log p)/p^2\ll X^{-1}.
\]
Thus replacing $D(e^t)$ by $f(t)=e^{t/2}(Y_\infty(e^t)-Y_\infty(4e^t))$ changes the cumulative sums by $O_s(1)$. Indeed $\sum_m\Delta_m m^{-s/2}<\infty$.

Set $g(y)=y(2F(4y)-F(y)-F(16y))$. With $w=1+z$, its Mellin transform in my convention is
\begin{align}
 \widehat g(w)&=\int_0^\infty g(y)y^{-w}\frac{dy}{y}
       =-(4^z-1)^2\,\frac{M(z)}{z},\label{eq:mult}\\
 M(z)&=\int_0^\infty yF'(y)y^{-z}\frac{dy}{y}
       =\frac{24}{(1+z)^2(1-z)(2-z)(3-z)}.\nonumber
\end{align}
To verify the second equality integrate the two branches, or use Liu's Lemma 115.A. For $0<\Re z<1$, integration by parts gives $M(z)/z$ for the transform of $F$. Each dilation multiplies it by a power of four. The bound $g(y)=O(y^2)$ at zero and $g(y)=O(1+\log y)$ at infinity extends the first equality to $0<\Re w<2$ with the removable value at $w=1$. In particular $\widehat g(1)=0$. For $1/2<\Re w<1$ it has no zero, and for real $1/2<w<1$ it is strictly positive.

\subsection{The prime series and the Dottie coefficient}

Let $\delta$ denote the unique solution of $x=\cos x$ in $(0,1)$. If $\delta$ were algebraic, $e^{i\delta}$ would solve $u^2-2\delta u+1=0$ and be algebraic. This contradicts Lindemann's theorem \cite{Lin}. In particular $\delta$ is irrational.

For $\Re w>1$ set $P(w)=\sum_p a(p)(\log p)p^{-w}$. First powers in the logarithmic derivative of a Galois field have coefficient $d\log p$ at completely split unramified primes and zero at all other unramified primes. Therefore
\begin{equation}\label{eq:series}
 P(w)=-\frac{\zeta'}{\zeta}(w)+\frac{\delta}{d}
             \frac{\zeta_L'}{\zeta_L}(w)+E_L(w),
\end{equation}
where $E_L$ is holomorphic on $\Re w>1/2$. The removed prime powers converge absolutely there and ramified first powers form a finite sum.

Use $\mathcal Lf(z)=\int_0^\infty f(t)e^{-zt}\,dt$. Since
$f(\log X)=X^{-1/2}\sum_p a(p)\log p\, g(X/p)$, substitution gives
\begin{equation}\label{eq:poles}
 \mathcal L f(z)=\widehat g(w)P(w)+H(z),\qquad w=\tfrac12+z ,
\end{equation}
initially $1/2<\Re z<3/2$. The omitted negative half-line gives a holomorphic $H$ on $\Re z<3/2$ because $f(t)=O(e^{3t/2})$ there as $t\to-\infty$. The original one-sided transform serves farther right. The pole at $w=1$ cancels. At any nontrivial zero $\rho$ in the open right half of the strip the residue is exactly
\begin{equation}\label{eq:res}
 \widehat g(\rho)
 \left(\frac{\delta}{d}\ord_\rho\zeta_L-\ord_\rho\zeta\right).
\end{equation}
An order is zero for a function nonvanishing there. Irrationality prevents cancellation. At a real $\rho$ the alternating zeta series implies $\zeta(\rho)\ne0$. Every real pole in $\Re z>0$ therefore has positive residue.

\subsection{An upper envelope without a line hypothesis}

I use standard completed-zeta estimates \cite[\S2]{GM} to justify the following contour bound for the actual primes.
\begin{equation}\label{eq:envelope}
                    |f(t)|+|f'(t)|\ll_L e^{\alpha t}\qquad(t\ge0).
\end{equation}
For $K=L,\Q$ write $\Lambda_K(n)$ for the coefficients of $-\zeta_K'/\zeta_K$. Mellin inversion for $\sum_n\Lambda_K(n)g(X/n)$ on $\Re w=3/2$ has integrand
$(-\zeta_K'/\zeta_K)(w)\widehat g(w) X^w$. Shift to $\Re w=-1/4$ using the meromorphic continuation in \eqref{eq:mult}. Its decay on fixed strips at large height is $O((1+|\Im w|)^{-6})$. The completed product gives $O_K(\log(2+T))$ zeros per unit interval of ordinates at height $T$. Choosing horizontal sides at distance $\gg_K1/\log(2+T)$ from those ordinates gives logarithmic derivative $O_K(\log^2(2+T))$ on the sides, by summing nearby reciprocal distances and bounding the regular tail by the completed product. The functional equation gives $O_K(\log(2+|\Im w|))$ on the new vertical line.

There is no residue at one. The pole of the transform at zero has order at most two, giving $O_K((1+\log X)^2)$ after multiplication by the logarithmic derivative. The sum over nontrivial zeros converges absolutely and is $O_K(X^{1/2+\alpha})$. The same estimates apply to $yg'(y)-g(y)/2$, whose transform is $(w-1/2)\widehat g(w)$ by integration by parts. This proves the derivative estimate before the prime powers are removed.

For either weight, the omitted terms with $n=p^k$, $k\ge2$, cost $O_K(\sqrt X)$. In fact their total unweighted logarithmic mass through $V$ is $O_K(\sqrt V)$ by Chebyshev. On the dyadic intervals below $X$ the extra factor costs $O(1+j)$ on the $j$th interval. Above $X$ it costs $O(2^{-2j})$. Both series converge after allowing for the square root of the interval scale. Finitely many ramified first powers cost $O_L(1+\log X)$. Taking the linear combination from \eqref{eq:series} and dividing by $\sqrt X$ proves \eqref{eq:envelope}.

\subsection{A one-sided argument for the cumulative reading}

\begin{lemma}\OrbHeading\label{lem:sign}\ignorespaces
Suppose a real locally integrable function $V$ of at most exponential growth has a Laplace transform meromorphic on $\Re z>b$. Suppose its real poles there are simple with positive residues. If $\int_0^\infty V(t)_+e^{-\sigma t}dt<\infty$ for every real $\sigma>b$, its transform is holomorphic on that half-plane.
\end{lemma}
\begin{proof}
Write $V_-=(-V)_+$. The transform of $V_-$ is the transform of $V_+$ minus that of $V$. If the abscissa of convergence for $V_-$ exceeds $b$, the abscissa is a real singularity. Indeed analyticity across that point would permit a Taylor expansion from a nearby real point to its right to a point to its left. Monotone convergence of the exponential series then gives convergence there. A pole with negative residue would send the integral to $-\infty$ on approach from the right. Both alternatives are impossible. Thus both parts converge throughout the asserted region.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use $b_m=\Delta_m f(t_m)$ and put $V(t)=\sum_{t_m\le t} b_m$. Replacing the original $S_m$ by $V(t_m)$ costs $O_s(1)$ as shown above. The envelope gives $b_m=O_s(m^{s\alpha-1})$, proving the upper exponent, with at most logarithmic growth if $\alpha=0$.

For $\Re z>\alpha$ integrate the step function. Then
\[
 z\mathcal LV(z)=\sum_m b_m e^{-zt_m}=\mathcal L f(z)+E_s(z).
\]
On compact sets of $z$ the error on cell $m$ is
$O(\Delta_m^2 e^{(\alpha-\Re z)t_m})$ by \eqref{eq:envelope}. Thus $E_s$ is holomorphic on $\Re z>\alpha-1/s$. Division by $z$ preserves the signs of positive real residues.

If the limsup in \eqref{eq:exponent} were smaller than $s\alpha$, choose $b<\alpha$ greater than zero, $\alpha-1/s$ and that limsup divided by $s$. A dyadic row contributes $O_{s,\sigma}(M^{-s\sigma}(1+U_M))$ to the integral of $V_+e^{-\sigma t}$ since $\Delta_m\asymp_s1/M$. The series converges for every $\sigma>b$. Lemma~\ref{lem:sign} rules out every pole in $\Re z>b$. By the definition of the supremum a zero with $\Re\rho-1/2>b$ exists. Equations \eqref{eq:res} and \eqref{eq:envelope} give a contradiction. No rightmost zero has to exist.
\end{proof}

\subsection{An upper bound by the Chebotarev density theorem}

One can quantify the gap between ordinary prime density and the endpoint. For some $c=c(L,s)>0$, without a line input,
\begin{equation}\label{eq:classical}
           U_M\ll_{L,s}M^{s/2}\exp(-c\sqrt{\log M})\qquad(M\ge2).
\end{equation}
In fact the fixed-field Chebotarev estimate \cite[Thm.~3.4]{Serre} and partial summation give
\[
 E(x)=\sum_{p\le x}a(p)\log p-(1-\delta/d)x
             \ll_L x\exp(-c_L\sqrt{\log x})\qquad(x\ge2)
\]
after decreasing the constant in the exponential. In $\sum a(p)\log p\,g(X/p)$ the continuous main term is zero since $\int_0^\infty g(X/x)\,dx=X\widehat g(1)=0$. For $x\le\sqrt X$ the sum and integral are each $O(\sqrt X(1+\log X))$. Above $\sqrt X$ integrate against $dE(x)$ by parts and use
\[
 \int_{\sqrt X}^{\infty}x\left|\frac{d}{dx}g(X/x)\right|\,dx
     =X\int_0^{\sqrt X}\frac{|g'(y)|}{y}\,dy\ll X.
\]
The boundary at $\sqrt X$ costs $O(\sqrt X(1+\log X))$. Dividing by $\sqrt X$, restoring the finite cutoff and summing with weights $\Delta_k$ proves \eqref{eq:classical}, splitting the sum at $k=\sqrt m$. This saves more than any fixed power of $\log M$ over $M^{s/2}$. The exponent of the majorant is still $s/2$.

\section{The contribution of prime squares}\label{sec:drift}

Bounding the prime powers absolutely in Theorem~\ref{thm:main} costs a constant per sample, hence a logarithm after accumulation. I compute the coefficient of that logarithm with a bounded remainder.

Write $G=\operatorname{Gal}(L/\Q)$, $q_2=|\{x\in G:x^2=1\}|/d$ and $m_0=\ord_{1/2}\zeta_L$. Include the identity in $q_2$. Set
\[
 c_\rho=\widehat g(\rho)\left(\delta\,\ord_\rho\zeta_L/d-\ord_\rho\zeta\right),\qquad
 \kappa_L=\frac{128}{35}\left(\frac{\delta m_0}{d}-\frac{1-\delta q_2}{2}\right).
\]
The sum below runs over the union of their nontrivial zeros, each point taken once. Put $z_\rho=\rho-1/2$.

\begin{theorem}[The endpoint and its sign]\OrbHeading\label{thm:drift}\ignorespaces
With no restriction on the zeros,
\begin{equation}\label{eq:sum}
 S_m=\sum_\rho c_\rho\sum_{k\le m}\Delta_k e^{z_\rho t_k}
      -\frac{64}{35}(1-\delta q_2)t_{m+1}+O_{L,s}(1).
\end{equation}
If $\alpha=0$, then
\begin{equation}\label{eq:drift}
 S_m=\kappa_L s\log(m+1)+O_{L,s}(1).
\end{equation}
For fixed $s$ the following three statements are equivalent.
\begin{enumerate}
\item $U_{2^j}\ll_{L,s,\epsilon}2^{j\epsilon}$ for every $\epsilon>0$.
\item $\alpha=0$.
\item $U_M\ll_{L,s}1+\log M$ for every integer $M\ge1$.
\end{enumerate}
When these hold, $\kappa_L<0$ gives $U_M=0$ for every sufficiently large $M$. If $\kappa_L>0$, then $U_M=\kappa_L s\log M+O_{L,s}(1)$. The coefficient cannot vanish.
\end{theorem}

\begin{proof}
Keep all powers in the contour argument. For $X=e^t$ let
\[
 f_*(t)=X^{-1/2}\sum_{n\ge1}(\Lambda_{\Q}(n)-\delta\Lambda_L(n)/d)g(X/n).
\]
The shift used for \eqref{eq:envelope} gives
\begin{equation}\label{eq:full}
 f_*(t)=\sum_\rho c_\rho e^{z_\rho t}+O_L((1+t)^2e^{-t/2}),\qquad
 \sum_\rho |c_\rho|(1+|\Im\rho|)<\infty .
\end{equation}
The error has bounded accumulated cost since $\Delta_k\ll_s1/k$. The logarithmic mass of powers of exponent at least three through $V$ is $O_L(V^{1/3})$ by summing Chebyshev's estimate over the exponents. The same dyadic argument as before bounds their normalized contribution by $O_L(e^{-t/6})$. The first two powers at ramified primes have bounded cumulative cost too.

At unramified $p^2$ the coefficient left to remove is $b(p)\log p$ with $b(p)=1-\delta\ind_{g_p^2=1}$, where $g_p$ represents Frobenius. Write $h(v)=e^{-v/2}g(e^v)$. The normalized square sum is
\[
 Q(t)=\sum_{p\ {\rm unramified}} b(p)\frac{\log p}{p}\,h(t-2\log p).
\]
Both $h$ and $h'$ decay exponentially at the two ends. Each unit interval in $2\log p$ has bounded $\sum(\log p)/p$ by Chebyshev. Thus $Q'$ is bounded and the total error in replacing the sampled sum by $\int_0^{T}Q(t)\,dt$, $T=t_{m+1}$, is $O_s(\sum_k\Delta_k^2)=O_s(1)$. Since $\int h=\widehat g(1/2)=128/35$,
\[
 \int_0^T Q(t)\,dt=\frac{128}{35}\sum_{\substack{p\le e^{T/2}\\p\ {\rm unramified}}} b(p)\frac{\log p}{p}+O(1).
\]
Indeed the error for each translated integral decays exponentially in its distance from each endpoint, and the same unit-interval bound sums the tails.

Here is an elementary reduction of the class average to Mertens' theorem. For $H\le G$ let $\pi_H(x)$ count fixed cosets of $x$ on $G/H$. Let $r$ count elements of order exactly two, written $\ord(a)=2$. Then
\[
 \ind_{x^2=1}=\frac2d\sum_{\ord(a)=2}\pi_{\langle a\rangle}(x)
                       +\frac{1-r}{d}\pi_{\{1\}}(x).
\]
At the identity the first summand gives $r$. For a nonidentity involution each conjugating element accounts for exactly one $a$, with two representatives of each coset. All other elements give zero. At an unramified prime $\pi_H(g_p)$ counts degree-one primes of $L^H$. The first Mertens theorem for that field \cite[Thm.~1, (A1)--(A2)]{GL}, or the ordinary Mertens theorem for $\Q$, gives a weighted sum $\log x+O_L(1)$ through $p\le x$ for each $\pi_H$. Higher residue degrees contribute a bounded amount. Hence the coefficient for the indicator is $(r+1)/d=q_2$. This proves \eqref{eq:sum}, including the negative sign from removing squares.

If $\alpha=0$, all the exponentials in \eqref{eq:full} have modulus one. Replacing their combined sampled sum by the integral costs $O_{L,s}(1)$ by absolute summability of the differentiated series. Every nonconstant mode has integral bounded by $2/|\Im\rho|$ and these bounds are summable with weights $|c_\rho|$. The central coefficient is $(128/35)\delta m_0/d$ since $\zeta(1/2)\ne0$. This gives \eqref{eq:drift}. Theorem~\ref{thm:main} now gives the equivalences. Irrationality excludes $\delta(2m_0/d+q_2)=1$. The sign alternatives follow by taking positive parts on $M\le m<2M$.
\end{proof}

\subsection{Large rows when the supremum is attained}

Assume $\alpha>0$. Then
\[
 m^{-s\alpha} S_m=A(t_m)+o(1),\qquad
 A(t)=\sum_{\Re z_\rho=\alpha}\frac{c_\rho}{z_\rho}\,e^{i(\Im\rho)t}.
\]
In fact replacing the sum of modes by its integral costs
$O_{L,s}(\sum_{k\le m} k^{s\alpha-2})=o(m^{s\alpha})$. Integration divides each noncentral mode by $z_\rho$. Their distances from zero are bounded below by discreteness. Dominated convergence removes all modes strictly to the left after normalization.

If the supremum is unattained, $U_M=o(M^{s\alpha})$. If attained, there exist $c>0$ and an integer $J_0\ge1$ such that for every large $M$,
\[
       \max_{0\le j<J_0}\frac{U_{2^jM}}{(2^jM)^{s\alpha}}\ge c .
\]
Indeed $A$ is a real uniform limit of trigonometric polynomials with a nonzero Fourier coefficient and nonnegative mean by \eqref{eq:res}. Its approximate periods have bounded gaps. For a finite sum this follows by covering the compact closure of the phase orbit by finitely many translates of a neighborhood of the identity, then uniform approximation handles the tail. If $A$ were everywhere nonpositive, a strictly negative interval recurring with bounded gaps would force negative mean. Hence some fixed positive level holds on intervals of a fixed length with bounded gaps. Choose $J_0s\log2$ large enough to contain such an interval from any start. It contains $\gg M$ samples, so one of the $J_0$ rows gives the bound.

\section{One dilation at each square and the uniform class estimates}\label{sec:classes}

In Liu's Arithmetic Input 1.1 \cite[p.~17, (2)]{LiuD} a single dilation must work for every group element. I can reduce the information required at each scale to one upper estimate with one positive prime weight. In the reverse direction the conclusion is uniform in \emph{every} dilation.

Write $\lambda=1-\delta/d$. For $c\in G$ let $a_c(p)=\ind_{c\in[g_p]}/|[g_p]|$ at an unramified prime, zero otherwise, where $[g_p]$ is the conjugacy class. Thus $a=\sum_c a_c-\delta a_1$. For a weight $b$ write
\[
 Y_{b,v}(X)=\sum_p b(p)\frac{\log p}{p}\{F(vX/p)-F(X/p)\},\qquad v\ge1 .
\]

\begin{theorem}[Uniform dilation]\OrbHeading\label{thm:class}\ignorespaces
For a fixed $L$, the three conditions of Theorem~\ref{thm:drift} are also equivalent to each of the following.
\begin{enumerate}
\item[(i)] For some $\eta>0$, $N\ge0$ and all large integers $m$ there is one real $v_m\ge1+\eta$ for which
\begin{equation}\label{eq:single}
 Y_{a,v_m}(m^2)\le4\lambda\log v_m+O((1+\log m)^N/m).
\end{equation}
The sum may be stopped at $(v_m m^2)^2$.
\item[(ii)] For $X\ge1$, uniformly in $v\ge1$ and $c\in G$,
\begin{equation}\label{eq:allv}
 \left|Y_{a_c,v}(X)-\frac4d\log v\right|\ll_L X^{-1/2}.
\end{equation}
\item[(iii)] Arithmetic Input 1.1 of \cite{LiuD} holds for $L$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{The analytic estimate.}
I use the cyclic decomposition of \cite[\S32, p.~185, (103)]{L6}. With $H=\langle c\rangle$ and $E=L^H$, set
\[
 D_c(w)=-\frac1d\sum_{\chi\in\widehat H}\overline{\chi(c)}
                   \frac{L'_E}{L_E}(w,\chi).
\]
The coefficient at an unramified rational prime $p$ is $a_c(p)\log p$. Indeed the coefficient at $p^j$, divided by $\log p$, is $|H|/d$ times the number of cosets $xH$ with $x^{-1}g_p^jx=c$. An orbit of length $f$ contributes only for $f\mid j$, and character orthogonality gives this count with all $f$ cosets. Each coefficient is bounded by $\log p$ in modulus, up to a field constant at the ramified primes. The trivial character gives residue $1/d$ at one. In the open strip the factors are holomorphic, and their product is $\zeta_L$. Hence the residues at their zeros are bounded by $\ord_\rho\zeta_L/d$ in absolute value.

For $g_v(y)=y(F(vy)-F(y))$ the multiplier is
\[
 \widehat g_v(w)=(v^{w-1}-1)\frac{M(w-1)}{w-1},\qquad
 \widehat g_v(1)=4\log v .
\]
Use Mellin inversion with $D_c$ and divide by $X$. The shift in the proof of \eqref{eq:envelope} applies to these finitely many completed Hecke functions by their functional equations and the same order-one product estimate. Carry it out for each fixed $v$. On the new line and at each zero $|v^{w-1}-1|\le2$, and at $w=0$ each needed derivative of $v^{w-1}$ is bounded uniformly in $v$. The residue there costs $O_L(X^{-1}(1+\log X)^2)$. The prime powers cost $O_L(X^{-1/2})$ uniformly, since
\[
 0\le g_v(y)\le
 \begin{cases}4y,&y\le1,\\\log y+25/12,&y\ge1.\end{cases}
\]
In particular, before any line assumption,
\begin{equation}\label{eq:unif}
 \sup_{v\ge1,c\in G}\left|Y_{a_c,v}(X)-\frac4d\log v\right|
 \ll_L X^{-1/2}+\sum_{\rho:\zeta_L(\rho)=0}
  \frac{X^{\Re\rho-1}}{(1+|\Im\rho|)^6},
\end{equation}
where this last sum counts nontrivial zeros with multiplicity. The constant can absorb bounded ordinates because $L$ is fixed. Dominated convergence gives $o_L(1)$, and $\alpha=0$ gives (ii).

\emph{Liu's finite interval.}
For $B\ge A$ and each split prime $m^{2A-1}\le q\le m^{2B}$, Liu takes $q(1-6/m)\le v\le q(1-4/m)$ and stops at $(qm^2)^2$. His $K_X(p)=(4-F(X/p))/p$. Thus (ii) gives his upper bound with error $O_L(1/m)$ at every allowed $v$ simultaneously, since $\log v\le\log q$ and truncation decreases the sum. This proves (iii).

Conversely take $B=A$ in (iii). There is a split prime in that range for all large $m$, since the weighted split mass in it is $(\log m)/d+O_L(1)$ by the degree-one Mertens argument. Sum Liu's simultaneous inequalities with coefficient $1-\delta$ at $c=1$ and coefficient one elsewhere. Replacing $\log q$ by $\log v$ costs $O(1/m)$. The omitted tail is $O(v m^2/(qm^2)^2)$ by Chebyshev, and likewise $O(1/(v m^2))$ for the cutoff in (i). This proves (i).

\emph{One successful dilation at each integer.}
Put
\[
 Z(X)=\sum_p a(p)\frac{\log p}{p}F(X/p),\qquad
 R(X)=Z(X)-4\lambda\log X .
\]
By \eqref{eq:unif}, $\sup_{v\ge1}|R(vX)-R(X)|=o(1)$, so $R(X)$ has a finite limit $C$. Its derivative in $\log X$ is bounded by Chebyshev on dyadic shells because $yF'(y)\ll\min(y,(1+\log^+y)/y)$. Given $m$, round $m\sqrt{v_m}$ to the nearest integer $m'$. For a fixed $\eta'>0$ and all large $m$ one has $m'\ge(1+\eta')m$. The rounding costs $O(1/m)$. Thus
\[
 R(m'^2)-R(m^2)\ll (1+\log m)^N/m .
\]
Iterating to infinity costs $O((1+\log m)^N/m)$ in total, by geometric growth and eventual decrease of the majorant. Filling the gaps between adjacent squares by the derivative bound gives
\[
 (C-R(X))_+\ll X^{-1/2}(1+\log X)^N.
\]
The sign here matters. Set $V(t)=e^{t/2}(C-R(e^t))$. With $w=1/2+z$, the transform of $V$ has the term
\[
             -\frac{M(w-1)}{w-1}P(w).
\]
Indeed start at $1<\Re w<2$ and subtract the negative half-line of $Z$ as in \eqref{eq:poles}. The elementary centering terms have poles only at $w=1$. At that point the double pole cancels since $M(0)=4$ and $\Res_1P=\lambda$. Any simple pole is removable since $R\to C$, so $h\mathcal LV(1/2+h)\to0$ as $h\downarrow0$. On $1/2<\Re w<1$ the multiplier has no zero and is positive for real $w$. The positive part of $V$ has polynomial growth. Lemma~\ref{lem:sign} and \eqref{eq:series} give $\alpha=0$.
\end{proof}

Liu describes the remaining compatibility issues in \cite[p.~17 and Cor.~114.40, p.~1222]{LiuD}. His reduction uses subgroup weights and their complements. Here I only need one real inequality at the starting scale, with no splitting condition on $v_m$. Taking $v_m=4$ yields the fixed-dilation case. The converse passes through zero location, so it gives no independent verification of the arithmetic construction in that paper.

\section{The irrational coefficient and the relative orders}\label{irratio}

In my reciprocal exponential lift \cite[Ch.~2]{Cylinder} the two stages are $P=\exp(L_*Q)$ and $Q=\exp(-L_*P)$. At the Dottie angle put
\[
 L_*=i e^{-\sin\delta},\quad P=e^{\sin\delta+i\delta},\quad Q=\overline P .
\]
Then $L_*Q=\sin\delta+i\delta$ and $-L_*P=\sin\delta-i\delta$. Their product is one. The height on the positive fixed branch is
\[
 h(v)=v\sec v\,\exp(-v\tan v),\qquad
 (\log h)'(v)=1/v-v\sec^2 v .
\]
It has a unique maximum on $(0,\pi/2)$ at $\delta$. Projecting the corresponding unit quaternion $\sin\delta+\delta\I$ onto $\I$ gives exactly the discount in \eqref{eq:Y}.

The arithmetic proof needs only an irrational coefficient in $(0,1)$. For quantitative separation there is a useful alternative. If $c=1/\sqrt2$ and $m,n$ are nonnegative integers with $m+n>0$, then
\[
 \left|c m/d-n\right|=
 \frac{|m^2-2d^2n^2|}{2d^2(cm/d+n)}
 \ge \frac1{2d^2(cm/d+n)}.
\]
Thus for this choice the coefficient before the multiplier in \eqref{eq:res} is $\gg_L1/\log(2+|\Im\rho|)$ in magnitude by the local zero count. Irrationality of $\delta$ alone supplies no such rate. Neither choice bounds the whole signed sum.

\subsection{The relative order in Liu's comparison with Scott}

The Super Zeta reference spectrum \cite[Ch.~3]{Cylinder} consists of the half-integers scaled by $\pi$, squared and counted twice. Write
\[
 A(s)=2\pi^{-2s}(2^{2s}-1),\qquad
 2\sum_{n\ge0}(\pi(n+1/2))^{-2s}=A(s)\zeta(2s)
 \quad(\Re s>1/2).
\]
In my unit-spectrum notation $\mathcal S(s)-E(s)=A(s)\zeta(2s)$. Here $\mathcal S$ sums inverse powers over the squared Dottie root spectrum and $E$ corrects the reference determinant. In $1/2<\Re s<1$ the correction is
\[
 \frac{s\sin\pi s}{\pi}\int_0^\infty
  t^{-s-1}\log(1+t\operatorname{sech}^2\!\sqrt t)\,dt .
\]
For the arithmetic comparison I need only the reference identity. For a field $K$ of degree $n$ put $\mathcal D_K(s)=A(s)^n\zeta_K(2s)$ with the pole restored. If $K\subset L$ and $t=[L:K]>1$, then $d=tn$. Thus
\begin{equation}\label{eq:rel}
 \frac{\mathcal D_L(s)}{\mathcal D_K(s)^t}
       =\frac{\zeta_L(2s)}{\zeta_K(2s)^t},\qquad
 \frac{\ord_{s=\rho/2}(\mathcal D_L/\mathcal D_K^t)}{d(t-1)}
       =\frac{m_L/d-m_K/n}{t-1},
\end{equation}
where $m_K=\ord_\rho\zeta_K$. The reference factor cancels identically. The substitution $s\mapsto2s$ preserves orders. This is exactly the residue in Liu's comparison with Scott \cite[\S1.7, pp.~33--34]{LiuD}.

For $K=\Q$ and $d>1$ let $r$ be the last expression in \eqref{eq:rel}. The coefficient in my test becomes $\delta(d-1)r-(1-\delta)m_{\Q}$. If the relative order vanishes, a shared rational zero still gives a nonzero reading. Given $m_{\Q}$ from the reference and the normalized residue in \eqref{eq:res}, I recover $m_L$ by one linear equation. The irrational coefficient enters the logarithmic derivative, so I need no fractional power of a meromorphic function.

\section{Orientation and the residue at the central point}\label{centralgrid}

\subsection{One corner and one orientation detect splitting}

I write $W$ for the splitting field of $x^3-x-1$, denoted by $K$
in \sref{turn}, since $K$ also occurs as an intermediate field in
the comparisons below. Its group is $S_3$ by irreducibility and discriminant $-23$. The three corners I use are $\I-\J,\J+\K,-\K-\I$. They sum to zero and have normal $\I+\J-\K$. An even permutation preserves the orientation. Among even permutations only the identity fixes the first corner. Thus one orientation and the image of one named corner detect complete splitting.

In the historical cylinder a prime is present for $p<x\le2p$, with coefficient $(1-\#\{\text{roots modulo }p\})\log p$ \cite[Ch.~5]{Cylinder}. Write $B_0$ for the log mass of unramified primes of even type in a shell and $T_0$ for the part moving that corner. The signed cylinder score is $3T_0-2B_0$. The split mass is $B_0-T_0$. If $P_0$ is the total unramified log mass, the new reading is $P_0-\delta(B_0-T_0)$. The same identities hold after any common scalar reweighting of the primes, including the increment \eqref{eq:Y}. A zero score on a transposition still gives weight one in the new sum.

\subsection{A correction at squares changes the central residue}

In this subsection $g$ represents Frobenius at an unramified $p$. Write $\epsilon,\tau$ for the sign and standard characters. Let $r_i(n)$ count integer pairs of norm $n$ under $Q_0=x^2+xy+6y^2$ and $Q_1=2x^2+xy+3y^2$ for $i=0,1$, respectively. Put $M=r_0+2r_1$ and $D_0=r_0-r_1$.
\begin{center}\small
\begin{tabular}{@{}lcccc@{}}\toprule
Type & $(1,\epsilon,\tau)(g)$ & $(1,\epsilon,\tau)(g^2)$
 & $(M,D_0)(p)$ & $(M,D_0)(p^2)$\\\midrule
Identity & $(1,1,2)$ & $(1,1,2)$ & $(4,4)$ & $(6,6)$\\
Transposition & $(1,-1,0)$ & $(1,1,2)$ & $(0,0)$ & $(2,2)$\\
Three-cycle & $(1,1,-1)$ & $(1,1,-1)$ & $(4,-2)$ & $(6,0)$\\\bottomrule
\end{tabular}
\end{center}
The reduced forms of discriminant $-23$ are $(1,1,6)$ and $(2,\pm1,3)$. The quadratic field has class number three and units $\pm1$. Its cyclic cubic extension $W$ is unramified. Away from 23 this follows from the discriminant. At 23 inertia fixes the simple root and acts nontrivially on the other two, so intersects $A_3$ trivially. Thus $W$ is the Hilbert class field. The principal ideals of norm $n$ number $r_0(n)/2$. Dividing the norm of $2x+(1+\sqrt{-23})y/2$ by two gives the second form, counting either nonprincipal class after division by the two units and conjugation. Hence $M/2$ counts ideals, and $D_0/2$ weights them by a nontrivial class character.

The local denominators for these two series are $1-hu+\epsilon(g)u^2$ with $h=1+\epsilon(g)$ and $h=\tau(g)$ respectively. The second coefficient of the reciprocal is $h^2-\epsilon(g)$. The trace of the square is $h^2-2\epsilon(g)$. Thus
\[
 \ind_{g=e}=(M(p)+2D_0(p))/12=r_0(p)/4,\quad
 \tau(g^2)=D_0(p^2)/2-\epsilon(g).
\]
This correction matters in comparing Liu's two Artin papers \cite[(4.3), pp.~19--20 and \S6.2]{L1} and \cite[(13)--(14), p.~28]{LiuA}. At $w_\gamma=1/2+i\gamma$ the residue of the prime-only series $\sum_p\chi(g_p)(\log p)p^{-w}$ is
\begin{equation}\label{eq:square}
 -\ord_{w_\gamma}L(w,\chi)
 -\frac{\ind_{\gamma=0}}{2|G|}\sum_{g\in G}\chi(g^2).
\end{equation}
Indeed the full series is the negative logarithmic derivative. Cubes and higher powers are regular near this line. For squares use $\chi(g^2)=\chi_{\mathrm{Sym}^2}(g)-\chi_{\wedge^2}(g)$ and evaluate the corresponding logarithmic derivative at $2w$. Its trivial component has a pole only at $2w=1$, with the displayed factor $1/2$ after changing variables. In $S_3$ the nontrivial factors are a quadratic Hecke function and an induced class character, both regular and nonvanishing on $\Re w=1$. The general calculation uses Brauer induction and the Hecke theorem on that boundary.

All three irreducibles of $S_3$ have square average one. Four of the six elements square to the identity. At zero ordinate the prime-only corrections are therefore $-1/2$ for each irreducible and $-1/3$ for the split indicator. They vanish at nonzero ordinate. A bound on the regular character gives a weighted sum of orders. Liu's short-block hypothesis \cite[(6.1), pp.~23--25 and Prop.~8.4]{L1} enters the separate step establishing positivity on each isotypic subspace. In this $S_3$ example classical induction already gives holomorphy of the nontrivial constituents. The class estimates of Theorem~\ref{thm:class} still allow signed residues at the line. In a general group they do not establish holomorphy there.

\section{The sign and the row length in the sextic field}\label{sec:field}

For $W$ I can determine the sign in Theorem~\ref{thm:drift} and replace the requirement on every late dyadic row by a requirement along an arbitrary sequence of longer rows. I adapt the positive kernels of Sections~\ref{twopair} and~\ref{signedslice} to the accumulated sum, using the two ellipse counts to prove positivity directly. This requires no line hypothesis.

\subsection{Three positive kernels exclude real zeros}

Write $\chi(n)=(n/23)$ and $C(n)=(r_0(n)-r_1(n))/2$. The factorization is
\[
 \zeta_W(w)=\zeta(w)L(w,\chi)L(w,C)^2,\qquad
 L(w,C)=\sum_{n\ge1} C(n)n^{-w}\quad(\Re w>1).
\]
Indeed factor over the quadratic base using its two conjugate nontrivial class characters. Their series agree by conjugating ideals. This includes the ramified factor at 23.

For $u_n=\pi n^2e^{2v}$ put
\begin{align*}
 k_0(v)&=e^{v/2}\sum_{n\ge1}(4u_n^2-6u_n)e^{-u_n},\\
 k_1(v)&=2e^{3v/2}\sum_{n\ge1}n\chi(n)e^{-u_n/23},\\
 k_2(v)&=e^{v/2}\sum_{n\ge1} C(n)\exp(-2\pi n e^v/\sqrt{23}).
\end{align*}
All three are even. For $k_0$ apply $\partial_v^2-1/4$ to Jacobi inversion for $e^{v/2}\sum_{n\ge1} e^{-u_n}$, whose defect is a combination of $e^{\pm v/2}$. For $k_1$ the odd theta transformation follows by Poisson summation on the classes modulo 23. In the Fourier convention $e^{-2\pi i x\xi}$, the transform of $x e^{-\pi a x^2}$ is $-i\xi a^{-3/2}e^{-\pi\xi^2/a}$, and the quadratic Gauss sum is $i\sqrt{23}$. Thus the unscaled sum at $v$ equals $e^{-3v}$ times that at $-v$. For $k_2$ use the two ellipse theta sums. If $Q_i$ denotes either form, the matrix of $2Q_i/\sqrt{23}$ has determinant one and is carried to its inverse by a quarter turn of the integer lattice. Poisson summation gives the factor $e^{-v}$ for each full theta sum. Their origins cancel in the difference.

Each kernel is strictly positive. For $v\ge0$ this holds termwise for $k_0$. In $k_1$ the first four signs are positive. At $u=\pi e^{2v}/23$ the remaining absolute tail relative to the first term is bounded by
\[
          \int_4^\infty x e^{-u(x^2-1)}\,dx=\frac{e^{-15u}}{2u}<\tfrac12,
\]
using monotone decrease there. In $k_2$, $C(1)=1$ and $|C(n)|$ is at most the number of ideals of norm $n$, hence at most the divisor count and at most $n$. With $x=e^{-2\pi e^v/\sqrt{23}}<0.28$, the relative tail is bounded by $(1-x)^{-2}-1<1$.

Use the bilateral transform $\mathcal B k(z)=\int_{\R}e^{-zv}k(v)\,dv$. By evenness one can integrate with the positive sign. For $w=1/2+z$ the transforms are
\[
 \frac{w(w-1)}2\pi^{-w/2}\Gamma(w/2)\zeta(w),\qquad
 (23/\pi)^{(w+1)/2}\Gamma((w+1)/2)L(w,\chi),\qquad
 \left(\frac{\sqrt{23}}{2\pi}\right)^w\Gamma(w)L(w,C).
\]
This follows by substitution for $\Re w>1$ and continuation by double exponential decay. Their positivity on the real axis proves $\zeta_W(w)\ne0$ for $0<w<1$. Thus $m_0=0$ for $W$ and $q_2=2/3$ by the table. In particular, if $\alpha=0$ then
\begin{equation}\label{eq:w}
 {\displaystyle
 S_m=-\frac{64}{35}\left(1-\frac{2\delta}{3}\right)s\log(m+1)+O_{W,s}(1) .}
\end{equation}
For $\Q$ the corresponding factor in parentheses is $1-\delta$.

\subsection{One sequence of long rows suffices}\label{sec:rows}

For integers $M\ge3$ let $N_M=\lfloor M(\log M)^{4/s}\rfloor$ and write
\[
       V_M^\pm=\frac1{N_M-M+1}\sum_{m=M}^{N_M}(\pm S_m)_+.
\]
\begin{theorem}\OrbHeading\label{thm:rows}\ignorespaces
For $W$ and either sign,
\[
  \lim_{M\to\infty}\frac{\log(1+V_M^\pm)}{\log M}=s\alpha .
\]
In particular, $\alpha=0$ if and only if there are arbitrarily large starts $M$ with $V_M^+=0$. It even suffices to have $V_M^+\le M^{o(1)}$ along a single unbounded sequence.
\end{theorem}

\begin{proof}
The upper bound follows from \eqref{eq:envelope} and settles the case $\alpha=0$. For $\alpha>0$ put
\[
 A_+(t)=\sum_{\Re z_\rho>0}\frac{c_\rho}{z_\rho}e^{z_\rho t}.
\]
Here the subscript selects the exponents with positive real part. On $t_m\le t<t_{m+1}$, \eqref{eq:sum} and integration give
\begin{equation}\label{eq:cells}
 S_m=A_+(t)+O_{W,s}\left((1+t)e^{\max(0,\alpha-1/s)t}\right).
\end{equation}
Indeed the quadrature error is $O_{W,s}(\sum_{k\le m} k^{s\alpha-2})$, the last partial cell costs $O_s(m^{s\alpha-1})$, and integrating the modes of nonpositive real part costs $O_W(1+t)$. The series for $A_+$ is real and absolutely convergent.

Let $K=k_0*k_1*k_2$. Its bilateral transform vanishes at every growing exponent. For each such exponent $z_*$ I construct an integrable $H_*$ such that
\[
 |H_*|\le C_*K,\qquad
 \mathcal B H_*(z)=\mathcal B K(z)/(z-z_*)^{\ell_*},
 \qquad \ell_*=\ord_{z_*}\mathcal B K .
\]
For a factor $k$ with $\mathcal B k(z_*)=0$ replace it by
\[
 e^{z_*v}\int_{-\infty}^v e^{-z_*u}k(u)\,du
       =-e^{z_*v}\int_v^\infty e^{-z_*u}k(u)\,du .
\]
Differentiation and integration by parts divide its transform by $z-z_*$. Repeat through the multiplicity in each factor. To check domination, each original $k_i$ is comparable at both ends to
$\exp(a_i|v|-b_i e^{p_i|v|})$, with $b_i>0$ and $(p_0,p_1,p_2)=(2,2,1)$, by its leading term. On the right use the right tail and $e^{p(v+y)}\ge e^{pv}(1+py)$ for $y\ge0$. This bounds the integral after multiplication by $e^{z_*v}$ by a constant times $k_i(v)$ whenever the integrand before weighting is bounded by a constant times $k_i$. Use the left tail on the left and strict positivity on compact sets. This also proves the repeated assertion. Convolution gives the required domination.

Thus $K*A_+=0$, while $H_* * A_+$ contains exactly the $z_*$ term with nonzero coefficient. Consequently for either sign,
\begin{equation}\label{eq:isol}
 [K*(\pm A_+)_+](T)=\tfrac12[K*|A_+|](T)\gg_* e^{\Re z_* T}.
\end{equation}
There is a constant $c>0$ with $K(v)\ll\exp(-c e^{|v|/2})$. In the convolution at least one argument $v_i$ satisfies $p_i|v_i|\ge |v|/2$ because $\sum_i1/p_i=2$. Reserve half its decay and integrate the remaining factors.

Take $T=s\log M+2\log\log M$ and $R=2\log\log M$. The interval $[T-R,T+R]$ is covered by the cells in the row. Since $|A_+(t)|\ll_W e^{\alpha t}$ for $t\ge0$ and is bounded to the left, the part of \eqref{eq:isol} with $|v|>R$ is $O_{W,s}(e^{(\alpha-c_s)T})$ for some $c_s>0$ independent of $z_*$. This uses $e^{R/2}=\log M\asymp_s T$. Choose $\Re z_*$ arbitrarily close to $\alpha$, above both $\alpha-c_s$ and $\max(0,\alpha-1/s)$. Then \eqref{eq:cells} costs $o(e^{\Re z_* T})$ inside the interval. Since $K$ is bounded and each cell has length at most $s/M$,
\[
         e^{\Re z_* T}\ll_{*,s}\frac1M\sum_{m=M}^{N_M}(\pm S_m)_+ .
\]
Dividing by the extra power of $\log M$ in the row length does not change the exponent. Let $\Re z_*$ tend to $\alpha$. This proves the limit without requiring a rightmost zero. Equation~\eqref{eq:w} gives the assertion about zero rows.
\end{proof}

\endgroup

\begingroup
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,d}
\newcommand{\G}{\mathcal G}
\newcommand{\V}{\mathcal V}
\newcommand{\Lx}{\mathcal L(X)}
\newcommand{\Dy}{\mathcal D}
\newcommand{\Err}{\mathcal E}

\section{Prime powers in the three Frobenius classes}\label{Intervals-start}

For ordinary primes Bazzanella \cite[Theorem~1]{B} considered
intervals beginning at a fixed power of an integer. I ask for
the logarithmic weight in each Frobenius class of one sextic
field on such intervals. The corresponding estimate at every
starting point is available at greater lengths.

I return to the splitting field \(K\) of Section~\ref{turn}.
For \(p\ne23\) write \(g_p\) for a Frobenius permutation of the three roots of \(X^3-X-1\).
In \eqref{start:two} the weight obtained from \(g_p^2\) was
placed at \(p\). Here I give the integer
\(p^l\), \(l\ge1\), weight \(\log p\) and use the permutation
\(g_p^l\). Write \(E(I),T(I),Z(I)\) for the sums of these weights
in \(I\) for the identity, a transposition and a three-cycle,
respectively. I also use the convention of counting primes alone,
which amounts to retaining \(l=1\). I keep \(F=\Q(\sqrt{-23})\) for the quadratic subfield of \(K\).

Put $\theta_*=(167-\sqrt{1489})/240=0.5350518\ldots$.
For \(X>e\) put
\[
 \Lx=\left(\frac{\log X}{\log\log X}\right)^{1/3},\qquad
 J_X=\lfloor\Lx\rfloor .
\]
For \(I=(x,x+y]\) write \(I_j=(x/2^j,(x+y)/2^j]\). All statements
about \(X\) tending to infinity use natural logarithms.

\begin{theorem}\OrbHeading\label{Intervals-main}\ignorespaces
Let \(s=4,\ X=M^s\), and let \(\Dy\) be a fixed finite set of
positive real numbers. Fix \(\eps,B>0\). There are constants
\(c,\delta>0\) such that, outside \(O(M^{1-\delta})\) integers
\(M\le m<2M\), one has
\begin{equation}\label{Intervals-result}
 \max\{|6E(I_j)-y_j|,\ |2T(I_j)-y_j|,\ |3Z(I_j)-y_j|\}
 \ll 2^{-j}H e^{-c\Lx},\qquad y_j=2^{-j}y ,
\end{equation}
simultaneously for
\[
 x=\lambda m^s,\quad \lambda\in\Dy,\quad
 X^{\theta_*+\eps}\le H\le BX,\quad
 0\le y\le H,\quad 0\le j\le J_X,\quad j\in\mathbb Z .
\]
The conclusion holds with either counting convention and after
omitting any fixed finite set of base primes. For \(s=3\) the
same result holds with \(\theta_*\) replaced by \(1/2\).
\end{theorem}

\begin{corollary}\OrbHeading\label{Intervals-explicit}\ignorespaces
At fourth powers I can take the full range \(X^{7/13}\le H\le BX\)
and at most \(O(M^{59/60})\) exceptional indices.
\end{corollary}

The constants may depend on the fixed parameters. The case
\(y=H,\ j=0\) gives the three asymptotics. In particular every
such full interval on a retained index contains a split prime
for all sufficiently large \(M\). For a shorter prefix the error
in \eqref{Intervals-result} is measured against \(2^{-j}H\). The uniformity
in \(j\) will be used in \S\ref{Intervals-stopping}.

\subsection{The earlier estimates}

For the identity class the largest abelian subgroup of \(S_3\)
meeting the class is \(A_3\). The fixed field has degree two.
Thus at modulus one Thorner's Theorem~1.1 \cite[p.~3]{Th}
allows lengths \(x^{4/5+\eps}\) and greater. Cossaboom's
Corollary~10.1 \cite[p.~34]{Coss} gives the class asymptotics at
every start from \(x^{3/5+\eps}\) and the combined even weight
from \(x^{17/30+\eps}\). The latter estimate applies to the
quadratic field. The estimates here concern modulus one.

In \cite[\S10.5, Proposition~10.6]{Signed} I used the quadratic
subfield to retain Thorner's sum over moduli and his maxima over
residues and starting points. There I also summed differences of
a signed mark at the successive half scales. In \S\ref{Intervals-stopping}
I give the interval of possible split weights after any specified
number of such differences. Theorem~\ref{Intervals-main} controls all these
differences together on the retained indices. In \S\ref{Intervals-all}
I specify what a proof at every start would still require.

\section{The three prime-ideal sums}\label{Intervals-inputs}

For \(L=\Q,F,K\) write \(\Psi_L(I)\) for the sum over prime
ideal powers of norm in \(I\), with weight the logarithm of
the underlying prime ideal norm. Initially omit all primes
above 23. For the prime-power convention,
\begin{equation}\label{Intervals-fields}
 \Psi_K(I)=6E(I),\qquad
 \Psi_F(I)=2(E(I)+Z(I)),\qquad
 \Psi_\Q(I)=E(I)+T(I)+Z(I).
\end{equation}
Indeed a cycle of length \(f\) in the action on embeddings gives
\(f\log p\) at \(p^l\) when \(f\mid l\), and zero otherwise.
The regular action on six elements has six fixed points precisely
at the identity. The action on the quadratic field records the sign.

For \(I=(x,x+y]\) abbreviate \(E(I),T(I),Z(I)\) to \(E,T,Z\) and put
\[
 C=E+Z,\qquad D=2E-Z,\qquad P=2C-y .
\]
Then \(D=\Psi_K(I)/2-\Psi_F(I)/2\), and
\begin{equation}\label{Intervals-classes}
 6E-y=P+2D,\qquad 3Z-y=P-D,\qquad
 2T-y=2(\Psi_\Q(I)-y)-P .
\end{equation}
This reduces the theorem to an estimate in each of the three fields.

At size \(Y\) and length at most \(h\ll Y\) the higher powers have
total weight
\begin{equation}\label{Intervals-higher}
 \ll (1+h/\sqrt Y)(\log Y)^2 .
\end{equation}
For each exponent \(l\ge2\) the mean value theorem bounds the
number of possible integer bases by \(O(1+h/\sqrt Y)\).
There are \(O(\log Y)\) exponents. Removing any fixed finite
set of base primes costs \(O(\log Y)\). I shall restore the full
prime-ideal sums while using the explicit formula and make these
changes at the end.

\subsection{Density estimates}

Let \(N_L(\sigma,U)\) count the nontrivial zeros
\(\rho=\beta+\ii\gamma\) of \(\zeta_L\) with \(\beta\ge\sigma\)
and \(|\gamma|\le U\), including multiplicities. I use
\begin{align}
 N_L(\sigma,U)&\ll U^{(5/2)(1-\sigma)+o(1)}
                  &&(1/2\le\sigma\le1),\label{Intervals-density}\\
 N_L(\sigma,U)&\ll_\xi U^{2(1+\xi)(1-\sigma)}
                       \log^{C_\xi}(2U)
                  &&(9/10\le\sigma\le1,\ \xi>0).\label{Intervals-near}
\end{align}
I give the specialization since near one a loss \(U^{o(1)}\)
in \eqref{Intervals-density} would be too large.

Let \(K_3\) be the cubic field generated by one root and let \(D_3\)
denote the Artin function of the standard representation. The
permutation and regular representations give
\[
 \zeta_F=\zeta L(\,\cdot\,,\chi_{-23}),\qquad
 \zeta_{K_3}=\zeta D_3,\qquad \zeta_K=\zeta_F D_3^2 .
\]
The standard representation is induced from a nontrivial character
of \(A_3\), so \(D_3\) is an entire Hecke function over \(F\).
See also the generalized dihedral case of \cite[Corollary~10.1]{Coss}.
Both \(\zeta_F\) and \(D_3\) satisfy the four conditions of
\cite[\S4.1]{Coss}. Their conductor is 23 and the two real gamma
parameters are \(0,1\). For \(D_3\) these follow also from
\(\zeta_{K_3}/\zeta\), since \(K_3\) has signature \((1,1)\) and
discriminant \(-23\), the polynomial discriminant being squarefree.
The completed functions satisfy the functional equation and have
finite order after removal of poles. The simple pole of \(\zeta_F\)
is allowed. The Euler parameters have modulus at most one and
both are nonzero away from 23. The coefficients are bounded by
the divisor function, which gives (14) of \cite{Coss} with \(q=4\).

The exponent function in \cite[Theorem~4.2, (15)]{Coss} is at most
\(5/2\) throughout the strip. This gives \eqref{Intervals-density} by the
factorizations, including the Riemann zeta function whose zeros
in the strip occur in \(\zeta_F\). For any prescribed positive
power loss a fixed sufficiently fine mesh in \(\sigma\) and
monotonicity make the bound uniform.
For \eqref{Intervals-near} one can apply \cite[Lemma~9.1, (53)]{Coss}
to the same two functions.

There is a second way to obtain \eqref{Intervals-near} in these particular
fields. Heath-Brown \cite[Theorem~3 and \S5]{HB} gives the estimate
with exponent \(2+\eta\), for any \(\eta>0\), in the quadratic
and cubic cases for \(\sigma\ge111/124\). Indeed his choice
\(\mu=6/37\) gives \(3/(4(1-\mu))=111/124<9/10\).
His final paragraph on cubic fields permits the use of the
degree-two factor here. Since
\(N_K\le N_F+2N_{K_3}\), this proves \eqref{Intervals-near} with \(\eta=2\xi\).

I also use that each interval of ordinates of length one up to
height \(U\) contains \(O_L(\log(2U))\) zeros. Apply Jensen's
formula to \((w-1)\zeta_L(w)\) on disks of radii 3 and 4 centered
at \(2+\ii t\). The Euler product bounds the central modulus
from below, and the functional equation and the usual strip
bound give polynomial growth on the larger disk.

\subsection{Truncation at a common height}

Fix \(2/5<t<1/2\) and take
\[
 U=X^t e^{\Lx},\qquad Y=2^{-j}X,\qquad h=2^{-j}H,
 \quad 0\le j\le J_X .
\]
Thus \(\log Y=\log X+O(\Lx)\), \(Y=X^{1-o(1)}\), and \(h/Y=H/X\).
I shall use \(H\ge X^{1-t}\). For \(z\asymp Y\) put
\(f(z)=\sum_{|\gamma|\le U} z^{\rho-1}\).
Subtract the two endpoint formulas of Balog and Ono
\cite[Lemma~3.1, pp.~8--9]{BO} for the trivial extension \(L/L\).
For \(a\asymp Y,\ 0\le u\le h\le BY\) this gives
\begin{equation}\label{Intervals-trunc}
 \Psi_L((a,a+u])-u
 =-\int_a^{a+u} f(z)\dd z+O(Y(\log X)^2/U).
\end{equation}
The constant terms cancel and \(U\le a\) eventually. Subtraction
at the endpoints requires no lower bound on \(u\). The error divided
by \(h\) is \(O((\log X)^2e^{-\Lx})\), uniformly in \(j\).

Choose \(\xi>0\) with \(2t(1+\xi)<1\). The part of \(f(z)\) with
\(\beta\ge9/10\) is \(O(e^{-c\Lx})\) uniformly for \(z\asymp Y\).
In fact, for a strip of width at most \(1/\log X\) and lower
edge \(\sigma\), \eqref{Intervals-near} bounds this part up to logarithmic
factors by
\[
 \exp\big(-(1-\sigma)(\log Y-2(1+\xi)\log U)\big).
\]
The difference of logarithms is at least a fixed positive multiple
of \(\log X\), uniformly over these \(j\). The zero-free region
of \cite[Lemma~3.3, p.~10]{BO} gives
\(1-\sigma\gg(\log X)^{-2/3}(\log\log X)^{-1/3}\) on nonempty
strips. Finitely many low zeros stay a fixed distance from one.
The asserted bound follows on summing the strips and decreasing \(c\).

Divide \(1/2\le\beta<9/10\) into strips of the same width and
put \(v=1-\sigma\) for each lower edge. Take \(\beta<1/2\)
as one additional group with \(v=1/2\).
For any of the resulting multisets \(\G\), uniformly in \(j\),
\begin{equation}\label{Intervals-strip}
 1/10\le v\le1/2,\qquad
 N=\#\G\ll X^{(5/2)tv+o(1)},\qquad
 |z^{\rho-1}|\ll Y^{-v}\quad(\rho\in\G).
\end{equation}
For the extra group use \(N\ll U\log(2U)\). The replacement of
\(Y^{-v}\) by \(X^{-v+o(1)}\) is harmless from here on. I have
already treated the zeros near one.

\section{A fourth moment on the grid}\label{Intervals-moment}

In the next two lemmas a multiset \(\V\) has at most
\(O(\log(2X))\) members in any interval of length one.
All the implied constants in this condition are fixed.

\begin{lemma}\OrbHeading\label{Intervals-dir}\ignorespaces
Let \(1\le V,L\le X^{O(1)}\) and \(\V\subset[-2V,2V]\).
For fixed \(s>0\), integer \(k\ge1\) and \(0<c_1<c_2\),
\[
 \sum_{\nu\in\V}\max_J\left|\sum_{n\in J}n^{\ii s\nu}\right|^{2k}
       \ll X^{o(1)}(V+L^k)L^k ,
\]
where \(J\) runs over integer subintervals of \([c_1L,c_2L]\).
\end{lemma}
\begin{proof}
On one block of \(l\) terms raise the sum to its \(k\)-th power.
In the resulting polynomial \(P(u)=\sum b_n n^{\ii s u}\), the
coefficients count products of \(k\) integers. They sum to \(l^k\),
their maximum is \(X^{o(1)}\) by the fixed divisor bound and
\(n\ll L^k\). Hence \(\sum |b_n|^2\ll X^{o(1)}l^k\).
Integration on \([-2V-1,2V+1]\) gives
\[
 \int |P(u)|^2\dd u
 \ll(V+L^k\log(2L))\sum |b_n|^2 .
\]
Off the diagonal use \(1/|\log(n/m)|\ll L^k/|m-n|\) and
\(2|b_m b_n|\le|b_m|^2+|b_n|^2\). The same argument applies to
\(P'\) with a further squared logarithm. On a unit interval the
supremum of \(|P|^2\) is bounded by a constant times the integral
of \(|P|^2+|P'|^2\) there. Summing using the multiplicity bound
proves the estimate for one block with \(l^k\) as last factor.

Decompose any \(J\) into \(O(\log(2L))\) blocks of a fixed dyadic
subdivision. H\"older's inequality costs at most a fixed logarithmic
power. After taking the maximum, sum over all blocks. At each
level \(\sum l^k\le(\sum l)^k\ll L^k\). This proves the lemma.
\end{proof}

Choose a nonnegative smooth real function \(w\) supported in
\((1/2,3)\) with \(w\ge1\) on \([1,2]\). For \(-2s\le b\le0\) put
\[
 K_b(\nu)=\frac1M\sum_{m\ge1}
       w(m/M)(m/M)^{b+\ii s\nu}.
\]
The exponent \(b\) will depend on the two zeros in a pair.

\begin{lemma}\OrbHeading\label{Intervals-dual}\ignorespaces
For \(\V\subset[-2U,2U]\) as above and fixed integer \(k\ge1\),
\begin{align}
 \sum_{\nu\in\V}\sup_b |K_b(\nu)|^{2k}
     &\ll X^{o(1)}(1+U/M^k),\label{Intervals-plain}\\
 \sum_{\substack{\nu\in\V\\|\nu|\ge c_0 M}}\sup_b |K_b(\nu)|^4
     &\ll X^{o(1)}U/M^2\qquad(U\le M^2),\label{Intervals-fourth}
\end{align}
where \(c_0>0\) is sufficiently small in terms of \(s\).
For \(|\nu|<c_0M\) one has
\(\sup_b|K_b(\nu)|\ll(1+|\nu|)^{-2}\).
\end{lemma}
\begin{proof}
Partial summation removes \(w(z)z^b\) with uniformly bounded
variation. Apply Lemma~\ref{Intervals-dir} with \(L=M\) and divide by
\(M^{2k}\) to prove \eqref{Intervals-plain}.

For \eqref{Intervals-fourth} I apply Poisson summation first,
\begin{equation}\label{Intervals-poisson}
 K_b(\nu)=\sum_{n\in\mathbb Z}\int_0^\infty
 w(z)z^b\exp(\ii s\nu\log z-2\pi\ii nMz)\dd z .
\end{equation}
If \(|\nu|<c_0M\), the phase derivative for \(n\ne0\) has
magnitude \(\gg M|n|\). Two integrations by parts give
\(O((M|n|)^{-2})\). The term \(n=0\) is
\(O((1+|\nu|)^{-2})\), by putting \(z=e^u\). This proves the
small-frequency estimate.

By conjugation it remains to consider \(V\le\nu\le2V\) with
\(V\gg M\). Outside \(c_1 V/M\le n\le c_2 V/M\), with \(c_1>0\)
small and \(c_2\) large, the phase derivative has magnitude
\(\gg V+M|n|\). Two integrations by parts give a total
\(O(1/(MV))\). In the retained terms let
\(z_0=s\nu/(2\pi n M)\), in a fixed compact subinterval of
\((0,\infty)\). Put \(z=z_0 y\). The phase becomes
\[
 s\nu(\log z_0-1)+s\nu(\log y-y+1).
\]
Uniformly in the retained \(n,b\), the corresponding integral is
\[
 e^{\ii s\nu(\log z_0-1)}
 \{c(\nu)w(z_0)z_0^{b+1}+O(V^{-1})\},\qquad
 |c(\nu)|\ll V^{-1/2}.
\]
Indeed \(u=\sgn(y-1)\sqrt{2(y-1-\log y)}\) is a smooth coordinate
with derivative one at \(y=1\). The amplitude in \(u\) is smooth
with uniformly bounded derivatives and fixed compact support.
Write it as \(a(0)\chi(u)+u b_1(u)\) with a fixed smooth cutoff
equal to one near zero. One integration by parts in the second
term gives \(O(V^{-1})\). In the first term the common integral
of \(\chi(u)e^{-\ii s\nu u^2/2}\) is \(O(V^{-1/2})\) by splitting
at \(|u|=V^{-1/2}\) and integrating by parts outside.

The errors sum to \(O(M^{-1})\). In the leading phase the entire
dependence on \(n\) is \(n^{-\ii s\nu}\). The amplitude
\(w(z_0)z_0^{b+1}\) has uniformly bounded variation as a function
of \(n\). Hence
\[
 \sup_b |K_b(\nu)|\ll
 V^{-1/2}\max_J\left|\sum_{n\in J} n^{-\ii s\nu}\right|+M^{-1}.
\]
Apply Lemma~\ref{Intervals-dir} with \(k=2\) and \(L=\max(1,V/M)\asymp V/M\),
enlarging the fixed range by constant factors if necessary.
Since \(V\ll U\le M^2\), one has \(L^2\ll V\). The fourth powers
on this block sum to
\[
 \ll X^{o(1)}\{V^{-2}(V+L^2)L^2+V/M^4\}
 \ll X^{o(1)}V/M^2.
\]
Sum over dyadic \(V\) to obtain \eqref{Intervals-fourth}.
\end{proof}

\section{Two mean square estimates}\label{Intervals-combine}

Fix one of the groups \(\G\) in \eqref{Intervals-strip} and write
\(f_\G(z)=\sum_{\rho\in\G} z^{\rho-1}\). Put
\[
 a_m=\lambda Y(m/M)^s,\qquad
 \Err_\G(h)=\frac1M\sum_{M\le m<2M}
  \sup_{0\le u\le h}
  \left|\frac1h\int_{a_m}^{a_m+u}f_\G(z)\dd z\right|^2.
\]
Here \(Y=2^{-j}X\), so \(a_m=\lambda m^s/2^j\).
Cauchy--Schwarz bounds each squared supremum by
\(h^{-1}\int_{a_m}^{a_m+h}|f_\G(z)|^2\dd z\).

\subsection{Overlap of the intervals}

Consecutive \(a_m\)'s differ by \(\asymp Y/M\). Thus the integrals
overlap at most \(O(1+Mh/Y)\) times. On a fixed enlargement of
the range of \(z/Y\) inside \((0,\infty)\),
\[
 \int_{z\asymp Y}|f_\G(z)|^2\dd z
 \ll Y^{1-2v}\sum_{\rho,\rho'\in\G}
           \frac1{1+|\gamma-\gamma'|}
 \ll Y^{1-2v} X^{o(1)}N .
\]
For the first estimate integrate each pair in \(z/Y\). For the
second use the unit interval count with one ordinate fixed.
It follows that
\begin{equation}\label{Intervals-overlap}
 \Err_\G(h)\ll X^{-2v+o(1)}(1+X/(MH))N
\end{equation}
since \(Y/h=X/H\).

\subsection{Summation over the starting indices}

In the same integral put \(z=(\lambda+u)Y(m/M)^s\). For
\(M\le m<2M\) the upper limit for \(u\) is at most \(h/Y\).
Enlarge the interval before expanding the square. By positivity,
\[
 \Err_\G(h)\ll
 \frac Yh\int_0^{h/Y}\frac1M\sum_{m\ge1}w(m/M)
 \left|\sum_{\rho\in\G}
    ((\lambda+u)Y)^{\rho-1}(m/M)^{s(\rho-1)}\right|^2\dd u .
\]
The variable \(u\) is now common to every starting index.
Expanding, I first sum over \(m\). Each pair contributes in absolute
value at most a constant times
\(Y^{-2v}|K_b(\gamma-\gamma')|\), with
\(b=s(\beta+\beta'-2)\in[-2s,0]\).
For each fixed \(\rho\) the differences \(\gamma-\gamma'\)
satisfy the unit interval bound. By H\"older and \eqref{Intervals-plain},
\begin{equation}\label{Intervals-simple}
 \Err_\G(h)\ll X^{-2v+o(1)}
          N^{2-1/(2k)}(1+U/M^k)^{1/(2k)}.
\end{equation}
For \(U\le M^2\) the small differences contribute \(O(\log X)\)
per fixed zero by Lemma~\ref{Intervals-dual}. Apply \eqref{Intervals-fourth} to the
rest, again with H\"older, to obtain
\begin{equation}\label{Intervals-transform}
 \Err_\G(h)\ll X^{-2v+o(1)}
       \{N+N^{7/4}(U/M^2)^{1/4}\}.
\end{equation}
Only one ordinate varies in each application of the fourth moment.

\subsection{The exponent}

Write \(d=1/s\) and \(a=5t/2\), so \(N\ll X^{av+o(1)}\).
At fourth powers the direct estimate \eqref{Intervals-simple} with \(k=2\)
already saves a power when \(2/5<t<16/35\), since
\((7a/4-2)v<0\) and \(U<M^2\). This gives the preliminary length
exponent \(19/35\) with positive slack.

I now take \(16/35<t<1/2\) with \(s=3\) or \(4\).
Here \(d<t<2d\) and \(U<M^2\) for large \(X\).
The exponent \((a-2)v\) in the first term of \eqref{Intervals-transform}
is strictly negative. For the other term and \eqref{Intervals-overlap}
the two available exponents, up to \(o(1)\), are
\begin{equation}\label{Intervals-lines}
 L(v)=t-d-(2-a)v,\qquad
 R(v)=\frac{t-2d}{4}+\left(\frac{7a}{4}-2\right)v .
\end{equation}
Here I used \(X/(MH)\le X^{t-d}\). The first line decreases
and the second increases. At \(v_0=(t-d)/(2-a)\) one has
\(L(v_0)=0\). The condition \(R(v_0)<0\) is
\begin{equation}\label{Intervals-cut}
 (t-2d)(2-a)+(7a-8)(t-d)<0 .
\end{equation}
It makes \(\min(L(v),R(v))\) strictly negative throughout the
compact interval \([1/10,1/2]\). The left side of \eqref{Intervals-cut} is
\[
 \begin{cases}
 (120t^2-73t+8)/8,&s=4,\\
 (90t^2-61t+8)/6,&s=3.
 \end{cases}
\]
The respective larger roots are
\(t_*=(73+\sqrt{1489})/240\) and \(1/2\). Both quadratics
are negative just to the left of the indicated root.
This gives \(\theta_*=1-t_*\).

\begin{proof}[Proof of Theorem~\ref{Intervals-main}]
Choose \(t\) strictly below the corresponding larger root and
sufficiently close to it that the full range of lengths satisfies
\(H\ge X^{1-t}\). By \eqref{Intervals-overlap} and \eqref{Intervals-transform} the
mean square for each group is \(O(X^{-c_1})\) for some \(c_1>0\).
Indeed one may add the first term of \eqref{Intervals-transform} to the
minimum of the two other bounds. The margin in \eqref{Intervals-cut}
is fixed. All the powers \(X^{o(1)}\) are uniform for
\(0\le j\le J_X\), since \(|\log(Y/X)|\le(\log2)\Lx\).

There are \(O(\log X)\) groups. Squaring the sum costs at most
a further squared logarithm in the mean square. The zeros near one
and the truncation in \eqref{Intervals-trunc} have the asserted pointwise
saving after division by \(h\). Markov's inequality at threshold
\(e^{-c\Lx}\) for the other normalized terms excludes
\(O(MX^{-c_2})\) indices for some \(c_2>0\).

Take a geometric progression of lengths with ratio two from the
required lower endpoint up to the first length at least \(BX\),
using \(2B\) in the proof. For any intermediate length the next
larger one bounds every prefix at cost at most a factor two.
The union over these lengths, the three fields, the fixed dilations
and \(0\le j\le J_X\) costs \(X^{o(1)}\).
Finally \eqref{Intervals-higher} and the fixed omissions cost \(o(h e^{-c\Lx})\)
since \(h\ge 2^{-J_X}X^{1-t}\). Apply \eqref{Intervals-classes} to finish
the proof.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{Intervals-explicit}]
Use \(t=6/13\). The factor \(e^{\Lx}\) in \(U\) absorbs the
truncation even at \(H=X^{7/13}\). For \eqref{Intervals-near} take
\(\xi=1/20\), since \((21/10)(6/13)<1\). The lines in
\eqref{Intervals-lines} meet at \(v=23/90\), with common value
\(-11/2340\). Their minimum nowhere exceeds that value. The
diagonal exponent is at most \(-(2-15/13)/10\), which is smaller.
The total number of exceptions is therefore
\[
 \ll M X^{-11/2340+o(1)}
       =M^{1-11/585+o(1)}\ll M^{59/60}.
\]
This includes the threshold in Markov's inequality and the union
over the scales, lengths, fields and dilations.
\end{proof}

\begin{corollary}\OrbHeading\label{Intervals-powers}\ignorespaces
For any fixed real \(s\ge2\) choose an integer \(k\ge2\) with
\(4k-1\ge8s/5\). Then \eqref{Intervals-result} holds with the lower length
\(X^{1-8k/(5(4k-1))+\eps}\) and \(O(M^{1-\delta})\) exceptions for
some \(\delta>0\).
\end{corollary}
\begin{proof}
Take \(t<8k/(5(4k-1))\le k/s\) sufficiently close to the first
bound. Then \(U<M^k\) and \((2-1/(2k))a<2\).
Use \eqref{Intervals-simple} in the preceding argument.
\end{proof}

\section{Recovering the split weight}\label{Intervals-stopping}

I now compare two measurements of the same interval \(I=(x,x+y]\).
In the first I count both even classes together. In the second I
use the mark of \cite[\S5.1]{Cylinder}, extended to a prime power by
\[
 a(p^l)=1-\#\operatorname{Fix}(g_p^l).
\]
The values are \(-2,0,1\) for the identity, a transposition and a
three-cycle respectively. In all formulas in this section the same
choice of primes or prime powers and the same base exclusions are
used at every scale.

Let \(R(t)\) be the sum of \(a(p^l)\log p\) for \(p^l\le t\).
For a moving interval write
\[
 S(t)=\sum_{t/2\le p^l<t}a(p^l)\log p,\qquad
 S^+(t)=\lim_{u\downarrow t} S(u)=R(t)-R(t/2).
\]
The superscript denotes the right limit. It includes the upper
endpoint and excludes the lower endpoint. Put
\[
 U_j=Z(I_j)-2E(I_j),\quad C_j=E(I_j)+Z(I_j),\quad
 \Delta_j=S^+((x+y)/2^j)-S^+(x/2^j),\quad
 T_N=\sum_{0\le j<N}\Delta_j .
\]
The index on \(T_N\) distinguishes this sum of differences from
the transposition weight \(T(I)\).

\begin{proposition}\OrbHeading\label{Intervals-bracket}\ignorespaces
For every nonnegative integer \(N\),
\begin{equation}\label{Intervals-finite}
 \frac{C_0-T_N-C_N}{3}\ \le\ E(I)\
                    \le\ \frac{C_0-T_N+2C_N}{3}.
\end{equation}
The width before intersection with earlier bounds is exactly \(C_N\).
\end{proposition}
\begin{proof}
Subtract the two prefixes at each scale, as in
\cite[Proposition~10.6]{Signed}. Then \(\Delta_j=U_j-U_{j+1}\) and
\(T_N=U_0-U_N\). Since \(U_j=C_j-3E(I_j)\),
\[
 E(I)-E(I_N)=(C_0-C_N-T_N)/3.
\]
Use \(0\le E(I_N)\le C_N\).
\end{proof}

Intersecting \eqref{Intervals-finite} over successive \(N\) and with
\([0,C_0]\) makes the range decrease, even when \(C_N\) itself
increases. If \((x+y)/2^N<2\) the last interval has no prime
power and the formula is exact. It is also exact as soon as
\(C_N=0\).

\begin{theorem}\OrbHeading\label{Intervals-total}\ignorespaces
On the same indices as in Theorem~\ref{Intervals-main} and
Corollaries~\ref{Intervals-explicit} and \ref{Intervals-powers}, for every allowed
\(\lambda,H\),
\begin{equation}\label{Intervals-variation}
 \sum_{j=0}^{\infty}\ \sup_{0\le y\le H}|\Delta_j|
       \ll H e^{-c'\Lx}
\end{equation}
for some \(c'>0\). In particular the bound holds for \(|T_N|\)
uniformly in the stopping depth \(N\). For \(0\le N\le J_X\) the
width in \eqref{Intervals-finite} is
\[
 C_N=2^{-N-1}y+O(2^{-N}H e^{-c\Lx}).
\]
\end{theorem}
\begin{proof}
For \(j\le J_X\) both estimates
\[
 U_j=O(2^{-j}H e^{-c\Lx}),\qquad
 C_j=2^{-j-1}y+O(2^{-j}H e^{-c\Lx})
\]
follow by adding or subtracting the two even-class formulas in
\eqref{Intervals-result}. Take the supremum in the first and sum geometrically.
For \(j>J_X\) there are at most \(1+2^{-j}H\) integers in any
prefix interval. Each has absolute weight \(O(\log X)\). Only
\(O(\log X)\) scales can contain an integer at least two. Hence
\[
 \sum_{j>J_X}\sup_{0\le y\le H}|U_j|
 \ll H 2^{-J_X}\log X+(\log X)^2\ll H e^{-c'\Lx}
\]
after decreasing \(c'\). Finally
\(|\Delta_j|\le|U_j|+|U_{j+1}|\). The same exceptional set
suffices throughout.
\end{proof}

This proof explains why I kept the contraction parameter \(j\)
in the mean square estimates. An estimate with an unspecified
constant for each fixed list of dilations would not by itself
justify the sum in \eqref{Intervals-variation}.

\section{The estimate at every starting point}\label{Intervals-all}

Here I drop the assumption that \(x\) lies on a grid and use the
full length \(y\) as the error scale. For fixed \(\eps>0\) take
\begin{equation}\label{Intervals-range}
 x^{17/30+\eps}\le y\le x .
\end{equation}
The sign of Frobenius is its restriction to \(F\). Thus
\cite[Corollary~10.1]{Coss}, with only degree-one factors for
\(\zeta_F\), yields \(C_0=y/2+o(y)\) uniformly on \eqref{Intervals-range}.
Indeed \(\log p=\log x+O(1)\) on the interval, and \eqref{Intervals-higher}
allows the passage to powers. In particular \(P=2C_0-y=o(y)\).

\begin{proposition}\OrbHeading\label{Intervals-minimum}\ignorespaces
Uniformly on \eqref{Intervals-range},
\[
 \min(6E(I),3Z(I))\le y+o(y).
\]
For every fixed nonnegative integer \(N\), the width in
\eqref{Intervals-finite} is at most \((2^{-N-1}+o(1))y\).
\end{proposition}
\begin{proof}
Set \(A=6E-y\) and \(B_0=3Z-y\).
Then \eqref{Intervals-classes} gives
\begin{equation}\label{Intervals-weighted}
 A+2B_0=3P,\qquad
 \min(6E,3Z)=y+P-\max(D,-2D).
\end{equation}
This proves the first assertion. For fixed \(N\),
\(y/2^N\ge(x/2^N)^{17/30+\eps/2}\) for large \(x\).
Apply the quadratic result to \(I_N\) to obtain the second.
\end{proof}

The smaller class may depend on \(I\). More precisely, if \(P\le L\)
and \(A\ge L+v\), then \(B_0\le L-v/2\). For a finite family of
intervals with real coefficients \(w_i\), a bound
\(\sum_i w_iP_i\le L\) implies
\[
 \min\left(\sum_i w_i A_i,\ \sum_i w_i B_{0,i}\right)\le L .
\]
This follows by summing \eqref{Intervals-weighted} before choosing a class.
The bound on the combined sum is required even for signed
coefficients.

\subsection{The missing signed estimate}

An upper estimate \(f(x,y)\le o(y)\) uniformly in \eqref{Intervals-range}
means that the upper limit of \(\sup_y f(x,y)/y\) is at most zero.

\begin{proposition}\OrbHeading\label{Intervals-conditional}\ignorespaces
Suppose that for each fixed \(\eps>0\), uniformly in \eqref{Intervals-range}
as \(x\) tends to infinity,
\begin{equation}\label{Intervals-sign}
 S^+(x)-S^+(x+y)\le o(y).
\end{equation}
Then \(6E(I)-y\le o(y)\) in the same sense. An absolute estimate
\(|S^+(x)-S^+(x+y)|=o(y)\) for every such \(\eps\) is equivalent
to \(6E(I)=y+o(y)\) in these ranges.
\end{proposition}
\begin{proof}
Fix \(N\) first. Apply \eqref{Intervals-sign} with \(\eps/2\) at the first
\(N\) scales, so \(-T_N\le o(y)\). Write \(D_j=-U_j\).
Then \(D_0=-T_N+D_N\) and \(|D_N|\le2C_N\). Thus
\[
 D_0/y\le 2^{-N}+o(1).
\]
Take the uniform upper limit and then let \(N\) tend to infinity.
Use \(6E-y=P+2D_0\). The absolute estimate gives the same
argument with \(|D_0|\). Conversely the split asymptotic and
\(P=o(y)\) give \(D_0=o(y)\). Apply this also to \(I_1\) with
half the slack and use \(S^+(x)-S^+(x+y)=D_0-D_1\).
\end{proof}

For example, six differences and the two even weights in
\eqref{Intervals-finite} give width at most \((1/128+o(1))y\) at every start
in \eqref{Intervals-range}. This counts pairs of measured values of \(S^+\).
Theorem~\ref{Intervals-total} estimates the signed differences at shorter lengths
on a restricted set of starts. I have no estimate of the form
\eqref{Intervals-sign} at every start in \eqref{Intervals-range}.

\section{Two applications on the retained indices}

\subsection{The chord of the split-prime sum}

I use the same hinge as in \cite[\S10.3]{Signed}, now at the shorter
lengths of Theorem~\ref{Intervals-main}. Write
\[
 G(Y)=\sum_{\substack{p^l\le Y\\g_p^l=1}}
  (\log p)(Y/p^l-1),\quad
 k_z(v)=\min(z,v)-zv\quad(0\le v,z\le1),
\]
with the same base exclusions as before.

\begin{corollary}
On the indices of Theorem~\ref{Intervals-main} and for all the indicated
\(x,H\), uniformly in \(0\le z\le1\),
\begin{align*}
 &(1-z)G(x)+zG(x+H)-G(x+zH)\\
 &\hspace{12mm}=\frac{H^2}{6}\int_0^1\frac{k_z(v)}{x+Hv}\dd v
             + O\left(\frac{H^2}{X}e^{-c\Lx}\right).
\end{align*}
For \(H=o(X)\) the main term is
\(H^2 z(1-z)/(12x)+O(H^3/X^2)\).
\end{corollary}
\begin{proof}
The hinge at \(n=p^l\) contributes only for \(x<n<x+H\).
Its contribution is \(Hk_z((n-x)/H)(\log p)/n\).
The kernel vanishes at both ends and has variation \(2z(1-z)\).
Partial summation with the bound for all prefixes gives the error
since \(1/(x+Hv)\) has size and variation \(O(1/X)\). Finally
\(\int_0^1 k_z(v)\dd v=z(1-z)/2\).
\end{proof}

For example, take \(u=41/39,\ r=200/221\) and the at most
69 dilations \(r^a u^{2k}\) with \(a=-1,0,1\) and
\(-11\le k\le11\). A single exceptional set works for this list.
For scaled lengths \(\lambda H\) in the theorem with positive slack,
halve the slack and enlarge the upper constant. Consecutive fourth
powers are separated by \(\asymp X^{3/4}\), already in the range
of the every-start result. The shorter lengths allow a finer
measurement at selected fourth powers.

\subsection{Removing exceptional indices from a run}

Suppose a real sequence takes values above \(b(M)\) on one run
and below \(-b(M)\) on another, each of length at least \(M^{1-\nu}\)
in \([M,M\log M]\), for every fixed \(0<\nu<1\) and all sufficiently
large \(M\). Choose \(0<\delta<1\) as in Theorem~\ref{Intervals-main},
decreasing it if necessary. Applying the theorem on the successive
dyadic blocks up to \(M\log M\) removes
\(O((M\log M)^{1-\delta})\) indices. For fixed \(\nu<\delta/2\)
the proportion removed in either run tends to zero.

One can select representatives without knowing the signs. At fourth
powers and length \(X^{7/13}\), using the scale \(X\) of each
dyadic block, Corollary~\ref{Intervals-explicit} removes
\(O((M\log M)^{59/60})=o(M^{99/100})\) indices. Partition the
whole range into consecutive groups of \(\lfloor M^{99/100}\rfloor\)
indices, omitting the last incomplete group. Each full group
contains a retained index. Every run of length at least
\(M^{199/200}\) contains a full group for large \(M\). Thus
\(O(M^{1/100}\log M)\) selected indices suffice under the stated
run hypothesis. Finding them can require more tests. This argument
assumes the runs.

\section{Finite examples}

I use primes alone here, excluding 23. The roots at 829 are
\(82,218,529\). The prime enters \(S(t)\) when \(829<t\le1658\).
No prime leaves at the other endpoint between 829 and 830. I obtain
\[
 S(829)\in[11.601762,11.601763],\qquad
 S(830)\in[-1.838678,-1.838677].
\]
The jump is \(-2\log829\). In \((821,848]\) one has
\(E=\log829,\ Z=\log823\). The two primes in \((410.5,424]\)
are 419 and 421, both transpositions. Thus \(\Delta_0=U_0\)
in this example.

The first difference can even have the wrong sign. For \(I=(50,75]\)
the turns at 29 and 31 contribute to \(U_1\). Restoring this
correction changes a negative first difference into the positive
\(U_0\). The entries below are rounded to four decimal places.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
\(N\)&\(T_N\)&\(C_N\)& Lower endpoint of \eqref{Intervals-finite}& Upper endpoint\\
\midrule
0&0&12.6307&0&12.6307\\
1&\(-6.4032\)&6.8013&4.0775&10.8788\\
2&\(-2.1669\)&2.5649&4.0775&6.6425\\
3&0.3981&0&4.0775&4.0775\\
\bottomrule
\end{tabular}
\end{center}
At the third step both endpoints equal \(\log59\). On
\((193,225]\) the two errors \(A,B_0\) of \eqref{Intervals-weighted}
are approximately \(32.5542,-16.1504\), while \(P\) is only
\(0.08447\).

The signed errors can also be read as areas. With
\(v=P\mathbf j+D\mathbf k,\ u=b\mathbf j+c\mathbf k\), the
coefficient of \(w^2\) in the ordered product of \(1+wq\) over
\(q=u,v,-u,-v\), with \(w\) central, is
\[
 -u^2-v^2+uv-vu=b^2+c^2+P^2+D^2+2(bD-cP)\mathbf i .
\]
Half its \(\mathbf i\)-coordinate for \((b,c)=(2,-1)\)
and \((-1,-1)\) gives \(A\) and \(B_0\) respectively.
The corresponding squared errors satisfy
\[
 6(E-y/6)^2+3(Z-y/3)^2=P^2/2+D^2.
\]
Thus the simultaneous bounds control these two areas and the
quadratic expression at once.

I include two programs in \texttt{checks/Intervals}.
I use \texttt{AuditPowers.py} for the rational exponents and
\texttt{CheckIntervals.py} to test the finite identities in 184 cases and at 1,572 stopping depths
using integer coefficients of the logarithms of primes. The latter program encloses
the printed values by range reduction and the positive series for
\(2\operatorname{arctanh}\) with a geometric tail. Both programs
run with Python~3.10 or later. The density estimates and the
asymptotic arguments use no numerical zero tables.
\endgroup

\begingroup
\newcommand{\I}{\mathbf i}
\newcommand{\J}{\mathbf j}
\newcommand{\K}{\mathbf k}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Res}{\operatorname{Res}}
\setlist[enumerate]{label={\rmfamily(\roman*)},nosep,leftmargin=2.3em,topsep=4pt}

\section{Liu's trace comparison and the choice of a dilation}\label{tracechoice}
I return to the weights of \sref{sec:test}. I compare the
information supplied by a dilation at each square, a common dilation
for several weights, and a bound valid at every dilation.

\subsection{An exterior-zero interpretation}

Liu's withdrawn record \cite{L9} gives only the reason \emph{revise needed}. In the following day's paper \cite[pp.~3, 6--7]{L6} he explains the scope of the revision. Equality of limiting integrated traces still leaves open the identification of Masullo's global $S$-part with the proposed Paley--Wiener kernel. The withdrawn record supplies no proof text. I cannot attribute a specific erroneous equation to it.

In the notation of the replacement \cite[p.~3 and (98)]{L6} the discrepancy for a primitive Dirichlet character $\chi$ and an admissible test is
\[
 G_{a,\chi}(f)-W_\chi(f)+\delta_\chi R(f)
   =\sum_{|\Re(\rho-1/2)|>a}m_{\chi,\rho}\,m_f(\rho-1/2).
\]
The arithmetic problem is to remove the right side. Liu's Theorem 34.6, pp.~208--209, measures an exponent by translating a fixed smooth test. For Galois $L/\Q$, Aramata--Brauer gives $\zeta_L/\zeta$ entire when $L\ne\Q$. Thus his $\eta_L$ in (109) is exactly $\alpha$ in Theorem~\ref{thm:main}. The dyadic logarithmic exponent divided by $s$ equals his continuous one, using only finite prime sums and the positive part of a cumulative reading. If $L$ is the cyclotomic field of the character conductor, the product for $\zeta_L$ includes the primitive inducing functions. They are holomorphic in the open strip. A bound $U_M\ll_\epsilon M^{sa+\epsilon}$ excludes all the displayed terms by reflection for the field. This gives a sufficient hypothesis for their disappearance. It leaves the operator identification open.

\subsection{Two positive weights can also prevent cancellation}

The Dottie discount uses different amplitudes on two sets of primes. I can instead keep equal mass and change the shape. Take $b>2$ and
\[
 h_0=b^{-2}\ind_{[0,b]}*\ind_{[0,b]}*\ind_{[0,b]},\qquad h=h_0*\mu .
\]
Here $\mu$ is the probability density obtained by convolving uniforms of widths $2^{-j}$, $j\ge1$. Its support is in $[0,1]$. Differentiating different boxes gives bounded derivatives of every order after reserving two further densities, hence smoothness. Its transform is the locally uniformly convergent product of $(e^{2^{-j}z}-1)/(2^{-j}z)$, nonzero for $\Re z\ne0$. Compare the fixed test of \cite[pp.~208--209]{L6}.

Both $h$ and $h+h''$ are nonnegative and their periodizations with step $b$ equal one. Before smoothing, $h_0''$ has successive values $b^{-2}(1,-2,1)$ on the three intervals of length $b$. On the middle interval $h_0\ge1/2$. The translates of $h_0$ sum to one because one box tiles the line and the other two have combined mass $b^2$ before normalization. Differentiation and convolution give the assertions.

Use $h$ on split primes and $h+h''$ on the remaining unramified primes, with weight $(\log p)/p$ and argument $\log p-t$. Write $\widehat h(z)=\int e^{zu}h(u)\,du$. Subtract the common main term $b$. In the Laplace transform on the time variable at $z=\rho-1$, the residue for $\Re\rho>1/2$ in the open strip is
\[
 \widehat h(z)\bigl[z^2(m_L/d-m_{\Q})-m_{\Q}\bigr].
\]
Indeed the two derivatives give $z^2$ on the nonsplit difference, and the pole at $z=0$ is removed by centering. All box factors are nonzero for $\Re z<0$. A real zero gives a positive residue. At a nonreal zero $\Im z^2\ne0$, so cancellation would force $m_L/d=m_{\Q}$ and then $m_{\Q}=0$. This is impossible. Thus a one-sided upper bound $O_\epsilon(e^{(-1/2+\epsilon)t})$ on this centered reading implies the line assertion by Lemma~\ref{lem:sign}, applied for every $b'$ between $-1/2$ and zero. This second test needs a prime estimate for two kinds of weights at the same location.

\subsection{A common dilation for monotone increments}

At fixed $(m,q)$ in Arithmetic Input 1.1 of \cite[p.~17]{LiuD}, $K_X(p)=(4-F(X/p))/p$ decreases in $X$ since $F'\ge0$. The truncation $(qm^2)^2$ is independent of $v$. Every per-element weight is nonnegative. Thus if each direction has its own successful $v$ in the allowed interval, the lower endpoint $q(1-6/m)$ succeeds for all directions with the same uniform upper bound. Theorem~\ref{thm:class} strengthens the conclusion once \eqref{eq:single} holds. The uniform estimate then also controls both ends of the interval from below.

For moving cells the monotonicity disappears. In the alternative Dedekind argument \cite[\S21.1, p.~166]{Liu}, $r=-\log s$. Two exceptional sets in a common log interval with measures adding to less than its length leave a common successful dilation. Two individual successful points give no such conclusion.

Zhuang \cite[Thms.~2 and 75, pp.~7, 223]{Z} uses a common midpoint list for unlabelled primes. The chosen point can depend on the weight. Put $h_*=\lceil\lfloor\log_2 m\rfloor/A\rceil$ in his notation. If every admissible union of $h_*$ listed intervals in $[1,b]$ contains a success for each weight separately, then at most $k(h_*-1)$ listed intervals fail to contain separate successes for $k$ fixed weights. Otherwise some weight fails throughout $h_*$ intervals, contradicting the hypothesis for their union. This gives useful locations for comparison. It supplies neither a shared point nor a split-prime bound.

\section{A tent function for three prime estimates}\label{tentthree}

\subsection{The subtraction constants in two progressions}

Liu uses the same remainder in \cite[\S2.1, p.~13]{L12} and \cite[\S2.1, p.~13]{L13}. The modulus $q_0$ is $18480q$ in the Dirichlet paper and $18480$ in the rational paper. Let $D$ be Liu's auxiliary prime, $D\equiv q_0/2-1\bmod q_0$. Put $\chi_D(n)=(n/D)$ and
\[
 b_n=\ind_{n\equiv1\bmod q_0}\Lambda(n)(1-\chi_D(n)),\qquad
 \lambda=1/\varphi(q_0).
\]
The fixed progression theorem gives $\sum_{n\le x}b_n=\lambda x+o(x)$ since $D$ is coprime to $q_0$. Taking $D=23$ would violate the stated congruence. The discriminant $-23$ example in this paper has its own prime weights.

For $r=e^{-\beta}$ with $\beta>0$ set
\[
 P(y)=\max(0,\min(y-r,1-ry)),\quad
 U(x)=\sum_n b_nP(x/n),\quad S(x)=\sum_n b_n(1/n-1/x)_+ .
\]
The two slopes of the tent and its zero regions give exactly
\begin{equation}\label{eq:tent}
            U(x)/x=S(x/r)-(1+r)S(x)+rS(rx).
\end{equation}
A bound $U(x)=\lambda\beta(1-r)x+O(\sqrt x)$ implies
\begin{equation}\label{eq:remainder}
            S(x)=\lambda\log x+C+O(x^{-1/2}).
\end{equation}
Indeed put $R(t)=S(e^t)-\lambda t$ and $B(t)=R(t)-R(t-\beta)$. Then
$B(t+\beta)=rB(t)+O(e^{-t/2})$. Iteration gives $B(t)=O(e^{-t/2})$ since $r e^{\beta/2}<1$. Summing forward gives a limit along each residue of $t$ modulo $\beta$, with the same error. They coincide because $R'(t)=e^{-t}\sum_{n\le e^t} b_n-\lambda=o(1)$ almost everywhere, uniformly on late intervals. Conversely \eqref{eq:remainder} gives the stated tent estimate by substitution.

The prime-only version is enough. Prime squares vanish except possibly at $D$. Higher powers in the support cost $O(x^{1/3})$ by Chebyshev. To identify $C$, write $D_{q_0}$ for Liu's sum of pole-removed logarithmic derivative differences. Orthogonality and integration of the kernel give, for $z>0$,
\[
 \int_0^\infty e^{-zt} S(e^t)\,dt
   =\frac{\sum_n b_n n^{-1-z}}{z(1+z)}
   =\frac{1/z+D_{q_0}(1+z)}{\varphi(q_0)z(1+z)}.
\]
The coefficient of $1/z$ gives precisely $C=(D_{q_0}(1)-1)/\varphi(q_0)$. Thus a sharp tent estimate supplies the printed subtraction and a two-sided remainder. The choice of a twist avoiding a prescribed zero rectangle remains a separate input.

\subsection{A single averaged separation in the Frobenius paper}

Liu's two-interval argument \cite[\S\S2--4, pp.~2--7]{L7} has a useful one-sided form. Use $b_p=\ind_{p\ {\rm split}}\log p$ away from ramification and $b_n=0$ elsewhere. Set
\[
 A(t)=e^{-t/2}U(e^t)-d^{-1}\beta(1-r)e^{t/2}.
\]
For any one fixed $h>0$ it suffices for zero exclusion in $\Re w>1/2+a$ in the open strip, $0\le a<1/2$, to prove
\begin{equation}\label{eq:one}
 \int_0^\infty e^{-\sigma t}
       \left(-\int_0^h A(t+v)\,dv\right)_+dt<\infty
                 \qquad(\sigma>a).
\end{equation}
To see this, integrate the two pieces of $e^{-u/2}P(e^u)$. The multiplier of the split-prime series is
\[
 W(z)=\prod_{\pm}\frac{1-e^{-\beta(1/2\pm z)}}{1/2\pm z}.
\]
The average contributes $(e^{hz}-1)/z$, up to entire initial-interval terms. Both factors are nonzero on $0<\Re z<1/2$ and positive on its real segment. The centering removes the pole at $1/2$. The split-prime series differs from $-\zeta_L'/ (d\zeta_L)$ by a holomorphic function on $\Re w>1/2$. Hence the poles of the \emph{negative} average there have positive real residues at real poles. Lemma~\ref{lem:sign} proves the assertion. The direction reverses relative to \eqref{eq:swap} because the split weight here is positive. This proves a zero-exclusion step with one average. The full prescribed-list inequalities in Liu's paper have a broader purpose.

\subsection{One shrinking interval in the revised Masullo estimate}

Return to $a_c$ from Theorem~\ref{thm:class} and $b_p=a_c(p)\log p$, zero at other integers. For a fixed $L$, assume the subpower bound of Theorem~\ref{thm:main}. I claim the sharp tent estimate with $\lambda=1/d$ and error $O_{L,\beta}(\sqrt x)$ for every class. Indeed apply the contour calculation for $D_c$ to $P$ with multiplier $W(w-1/2)$ as above. It is entire, has value $\beta(1-r)$ at $w=1$ and decays quadratically on fixed vertical strips. Thus the unit-interval zero count suffices for absolute convergence on shifting, and all nontrivial zeros are on the line by Theorem~\ref{thm:drift}. The term at zero is bounded, and removing powers costs $O_L(\sqrt x)$. By the fixed-field Chebotarev theorem \cite[Thm.~3.4]{Serre} the derivative condition used in \eqref{eq:remainder} holds.

In \cite[Lemma 31.2, (101), p.~181]{L6} Liu uses a prime $q\ge1000$ split in the normal closure of the Hilbert class field and requires a specified number of disjoint log intervals in $H$. For the following conditional comparison any fixed $q>1$ works. Set
$b=\log q$, $a=1/2-\epsilon$, $\xi=\epsilon/1000$ and $m=q^{\lfloor a\log X/b\rfloor}$, $0<\epsilon<10^{-3}$. Let $H,L^\circ\subset[m^{-\xi},m^\xi]$ be measurable, with $|\log L^\circ|\le b$. Suppose $\log H$ contains one interval of length $\ell$ with $0<\ell\le1$. Then
\begin{equation}\label{eq:short}
 \max_{c\in G}\inf_{s\in H}
 m\sum_{sp/X\in L^\circ} a_c(p)\frac{(p-1)\log p}{p^2}
 \le mb/d+O_{L,q}(m^{1+\xi}X^{-1/2}\ell^{-2}).
\end{equation}
In particular $\ell=m^{-\xi}$ gives $o(1)$ error since $a(1+3\xi)<1/2$.

For the proof put $T_c(u)=S(e^u)$ using the tent primitive. In distributions
$T_c''+T_c'=\sum_p b_p p^{-1}\delta_{\log p}$.
Translate and rescale a fixed smooth probability density into the interval of $\log H$, calling the result $\phi$. For
$f(u)=\int\phi(v)\ind_{\log L^\circ}(u+v-\log X)\,dv$
one has $\int f\le b$ and $\|f''-f'\|_1\le b(\|\phi''\|_1+\|\phi'\|_1)\ll b\ell^{-2}$. Transfer the derivatives to $f$. The linear main term of \eqref{eq:remainder} gives $(\int f)/d$. On the support $u\ge\log X-2\xi\log m$, so the remainder costs $O_{L,q}(m^\xi X^{-1/2}\ell^{-2})$, taking a fixed tent, say $\beta=1$. The infimum is no larger than the average with the larger weight $1/p$. Multiply by $m$ to get \eqref{eq:short}. The number of components of $L^\circ$ never enters. The successful $s$ may depend on $c$. This sharpens the shape of the set needed for this comparison under an explicit arithmetic hypothesis.

\section{Finite-order characters and Hecke moments}\label{heckemoments}

\subsection{The normal closures}

For a finite-order Hecke character of $K$ let $E/K$ be the finite cyclic extension it defines and let $L$ be its normal closure over $\Q$. A subpower bound in Theorem~\ref{thm:main} for that $L$ suffices for the character's line assertion. Here are the steps. For $H=\operatorname{Gal}(L/E)$ the zeta function of $E$ divides that of $L$ in the open strip by the Aramata--Brauer theorem for the Galois extension $L/E$. Abelian factorization of $\zeta_E$ over $K$ then supplies the character. All factors are regular in the open strip. Compare Liu's descent in \cite[Cor.~21.9, p.~182]{Liu}. This argument is conditional on the indicated prime bound for that field.

The field restriction in \cite[Thm.~1.2, p.~4]{L11} matters here. The quadratic base $\Q(\sqrt{-23})$ is CM. In the full sextic field complex conjugation is a noncentral transposition. That field is neither totally real nor CM. Passing to the full field changes the hypothesis one must justify.

In \cite[Thms.~A--C, p.~2]{L5}, the finite-order assumptions refer to extensions of $K(\zeta_{12})$ or $E(\zeta_{12})$. The cubic and sextic paper \cite[pp.~5--7]{L4} uses Kummer characters after adjoining roots of unity. For each finite-order factor the preceding prescription tells me which normal closure to use. If $\omega=\chi|\cdot|^{it}$, a vertical shift preserves real parts of zeros. General unitary characters require more than these norm twists. The comparisons for them, including the claimed $13/15$ and approximately $0.862820$ boundaries, retain their own analytic inputs.

\subsection{A quaternion identity for common character coefficients}

In the joint marked paper \cite[pp.~2--4, Thm.~8.21]{L15} the inverse and ordinary moments share character parameters. I can state a precise test for information lost when separating two such families. For a finite index set let $u_\chi,v_\chi$ be the complex readings, incorporating square roots of any common nonnegative weights. Put
\[
 A=\sum|u_\chi|^2,\quad B=\sum|v_\chi|^2,\quad
 C=\sum u_\chi\overline{v_\chi}.
\]
Paint $q_\chi=u_\chi+v_\chi\J$ with the complex plane generated by $\I$. The two projections $(q_\chi-\I q_\chi\I)/2$ and $(q_\chi+\I q_\chi\I)/2$ recover $u_\chi$ and $v_\chi\J$. For $B>0$ expansion of the squares gives
\[
 \min_{z\in\mathbb C}\sum_\chi|u_\chi-zv_\chi|^2
   =A-\frac{|C|^2}{B}
   =\frac1B\sum_{\chi<\psi}|u_\chi v_\psi-u_\psi v_\chi|^2 .
\]
The minimizing $z$ is $C/B$. This formula quantifies exactly the improvement over ignoring the second coordinate. A bound on the two norms alone allows $C=0$. To establish a gain for Liu's actual family one needs a lower bound on the observed covariance or an upper bound on the minors. This identity is also complex least squares. Quaternion painting preserves the paired input without furnishing a character-sum estimate.

Four papers put different constraints on this comparison.
\begin{itemize}
\item In the mixed moment paper \cite[Thm.~4.1, p.~4]{L14}, equal products of lengths cancel the double residue. In the case requiring zero exclusion for an auxiliary cube, if that cube is finite order and the corresponding cylinder estimate holds, $B=1/2$ in Liu's notation gives $\delta_{\rm save}<1-B/3=5/6$. This substitution affects the centered reference estimate. The unequal-length moment in Theorem 7.33 still needs its own bound.
\item The joint paper \cite{L15} groups a second correlation by a Kummer parameter. The class group of order three in my example gives an exact version of such grouping. For ideal norms $b,k$ put $A_0=M/2$, $C_0=D_0/2$. Character orthogonality gives
\[
 A_0(b)A_0(k)+2C_0(b)C_0(k)
 =\tfrac34(r_0(b)r_0(k)+2r_1(b)r_1(k)).
\]
It counts three times the pairs of ideals with principal product. Both mixed terms cancel. The identity retains the product condition even after angular averaging of each ellipse.
\item The selected moments paper \cite[Thm.~4.9, (4.77), pp.~35--36]{L16} requires $n_1+n_2+2z\le M$ in a family estimate. A sixth power in a moment counts factors. In $X=m^6$ it sets a sampling grid. Theorem~\ref{thm:main} allows every fixed grid exponent because it uses the explicit formula for actual field data. It supplies no extra length for that family.
\item The earlier Hecke comparison \cite[Thm.~26.1, p.~124]{L18} optimizes a specified system of inequalities. A fieldwise estimate can bypass a finite-order input. Improving the reported boundary near $0.87405850$ within that system would require a better inequality inside its length or moment argument.
\end{itemize}

\subsection{The varying-field real-zero estimate}

Liu \cite[Lemma 5.3, (31)--(32), p.~17]{L17} takes $E=K(\sqrt a)$ with $\sqrt a\notin K$. In its normal closure let $G$ be the full group, $H$ the subgroup fixing $K$, and $\eta_a$ the quadratic sign on $\sqrt a$. For unramified primes the omitted embedding has weight
\[
 1-\delta_p=\sum_{\substack{g\in H\\\eta_a(g)=-1}}a_g(p).
\]
Indeed the condition fixes the indicated embedding of $K$ and reverses $\sqrt a$. The nontrivial sign on $H$ selects exactly $|H|/2$ elements. Thus a simultaneous per-element estimate can be added with density $|H|/(2|G|)$. The paper's bound for real zeros tracks $\log D_K+n\log(2n)+6n+1$ explicitly. The constants in my fixed-field criterion depend on $L$, so it cannot replace this uniform result.

\section{The optimal loss in Liu's coprime factorization}\label{sec:abc}

In the \emph{abc} paper \cite[Lemmas 4.2--4.3, pp.~16--17]{L3}, Liu groups repeated factors at a prime $p$ of valuation $v$ using $s=\lceil v/r\rceil$. Allowing a choice between two adjacent values already sharpens his $2/r$. I give the exact optimum as a finite maximum as well.

\begin{proposition}\OrbHeading\label{prop:abc}\ignorespaces
For every positive integer $x$ and integer $r\ge1$ there exist positive integers $w,u_1,\ldots,u_r$ with the $u_e$ pairwise coprime and
\[
 x=w\prod_{e=1}^r u_e^e,\qquad
 \sum_{e=1}^r(e-1)\log u_e\ge(1-\ell_r)\log x-\log\rad(x).
\]
The least possible uniform loss satisfies
\[
 \ell_1=1,\quad\ell_2=1/2,\quad\ell_3=2/5,\qquad
 \frac{2}{r+3}\le\ell_r\le\frac{2(r-2)}{r^2-r-1}<\frac{2}{r+1}
 \quad(r\ge4).
\]
For $r\ge4$ its exact value is
\begin{equation}\label{eq:best}
 \ell_r=\max_{1\le v\le \lceil r(r+3)(r-2)/(r-3)\rceil}
      \left(1-\frac{1+\max_{1\le e\le r}(e-1)\lfloor v/e\rfloor}{v}\right).
\end{equation}
\end{proposition}
\begin{proof}
At $p^v$ write $v=es+h$, placing $p^s$ in $u_e$ and $p^h$ in $w$. The loss needed is $(h+s-1)/v$. For fixed $e$ its minimum occurs at $s=\lfloor v/e\rfloor$. Disjoint supports require this single choice of $e$ at each prime, and any such choices work together. Thus the supremum of the expression in parentheses in \eqref{eq:best} over all $v$ suffices by addition with weights $\log p$. Necessity follows by taking $x=p^v$. This also gives $\ell_1=1$ and $\ell_2=1/2$ by division by one and two and passage to the limit.

For $r\ge3$ write $v=rm+t$, $0\le t<r$. If $t\le m$, choose $s=m$, $e=r$, $h=t$. If $t>m$, take $s=m+1$, $e=\lfloor v/s\rfloor$ and $h=v-es\le m$. Thus in the two ranges the loss is at most
\[
             \frac{m+t-1}{rm+t},\qquad \frac{2m}{rm+t},
\]
respectively. For $m\le r-2$ their combined maximum is at most $2m/((r+1)m+1)$. The first ratio increases with $t$, and for $m\ge1$ its value at $t=m$ is at most the second at $t=m+1$ by cross multiplication. The second decreases with $t$. When $m=0$ the loss is zero. The combined bound increases with $m$ up to $r-2$. For $m\ge r-1$ only the first range occurs. Its maximum is $(m+r-2)/(rm+r-1)$, decreasing in $m$ for $r\ge3$. Even at $m=r-2$ this last expression equals $2(r-2)/(r^2-r-1)$. This proves the upper bound. At $r=3$, $v=5$ gives equality.

For $r\ge4$ choose the least odd $v\ge r+2$. If $s=1$ then $h\ge2$, if $s=2$ then $h\ge1$ by parity, and if $s\ge3$ then $s-1\ge2$. Taking $s=0$ cannot help. Hence $\ell_r\ge2/v\ge2/(r+3)$. Ordinary division by $r$ always gives loss at most $1/r+(r-2)/v$. This is at most $2/(r+3)$ beyond the cutoff of \eqref{eq:best}, proving the finite formula.
\end{proof}

For instance the single prime power $p^5$ forces the loss $2/5$ at $r=3$. Taking $u_2=p^2$ and $w=p$ attains it. Liu's Lemma 4.2 allows $w$ to share primes with a $u_e$. In his Lemma 4.3 the first family uses pairwise coprimality of the $u_e$, the factorization, and $\sum e\log u_e\le\log x$, all preserved here. For $S=\log a+\log b+\log c\le3\log c$ and $R=\rad(abc)$ the lower estimate becomes
\[
                    D((1-\ell_r)S-\log R)-4d^2S .
\]
Thus the loss $6D/r$ in the coefficient of $\log c$ drops to $3D\ell_r$. The second family is unchanged. Optimality refers only to Lemma 4.2 with its stated coprimality and radical term. I draw no conclusion about optimality of the later height threshold.

\endgroup

\clearpage
\part{Ordered products and sums over split primes}\label{partRows}
\begingroup
\newcommand{\HH}{\mathbb H}
\newcommand{\RR}{\mathbb R}
\newcommand{\ii}{\mathbf i}
\newcommand{\jj}{\mathbf j}
\newcommand{\kk}{\mathbf k}
\newcommand{\sq}{\sqrt{3}}
\newcommand{\coeff}[1]{[t^{#1}]}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}
\renewcommand{\norm}[1]{\left\lVert #1\right\rVert}

\section{The quadratic coefficient of a closed walk}\label{rectcalc}
In \eqref{eq:swap} I used two rectangles to subtract the readings
at $X$ and $4X$. I now construct the rectangles so that their
quadratic coefficient gives a least-squares fit. I then compare
two orders of the same samples.

At $6^4=1296$ the split-prime sum is below its main term. At
$7^4=2401$ it is above. I interchange the two centered samples
in a row of seven. This preserves the loss at every slope and
changes the $\ii$ component in degree four by more than
$0.04181649$.

Centering the sums makes this possible. The raw sums are nonnegative,
so every adjacent exchange has zero effect at degree four. Subtracting
the main term gives the two samples opposite signs.
Section~\ref{sec:prime} gives the exact formula and certified bounds.

I multiply the factors in the order of the edges.
For a closed polygon,
the scalar part of the quadratic coefficient equals half the sum of the
squared edge lengths. Its vector part equals twice the oriented vector area.

Write $\ii\jj=\kk$, $\jj\kk=\ii$, $\kk\ii=\jj$ in Hamilton's algebra,
with the reversed products negated and each unit squaring to $-1$.
Let $t$ commute with $\HH$. For an ordered list of imaginary increments
$q_1,\ldots,q_n$ define
\[
 P(t)=\prod_{\nu=1}^{n}(1+tq_\nu),\qquad
 \mathcal I(q_1,\ldots,q_n)=\coeff{2}P(t)=\sum_{\mu<\nu}q_\mu q_\nu.
\]
The factors are written from left to right in walking order.
For a closed walk $\sum q_\nu=0$ we have
\begin{equation}\label{eq:path}
 \mathcal I=\tfrac12\sum_\nu |q_\nu|^2+
       \sum_{\nu}p_{\nu-1}\times q_\nu,\qquad p_j=\sum_{\mu\le j}q_\mu.
\end{equation}
Indeed $uv=-u\cdot v+u\times v$ for imaginary quaternions.
Expanding $|\sum q_\nu|^2$ gives the scalar term, and collecting earlier
steps gives the vector term. The latter is twice the oriented vector area,
by summing triangle areas from the origin. For a planar path I include
the closing chord in both sums, as in \file{PaintPath.lean}, theorem
\file{planimeter}. The energy depends on the choice of steps. Splitting
every edge into $N$ equal steps divides its energy by $N$ and preserves
the vector area.

In the second-order implementation $t=\epsilon_1+\epsilon_2$ for two
commuting central square-zero marks. Then $t^3=0$ and
$t^2=2\epsilon_1\epsilon_2$. I divide the stored mixed entry by two
to read $\mathcal I$ (\file{PaintSecond.lean}, \file{jet_mul} and
\file{QuaternionFit.lean}, \file{recover_ink}). With a real parameter
and a fixed finite closed walk the very same coefficient is
$\lim_{t\to0}(P(t)-1)/t^2$, by polynomial expansion.

\section{The three weighted sums}\label{rectweights}
Set $s=\sq$. For one sample $(x,y)$ take the walk
\[
 A=x\ii,\qquad C=(sy\jj+|y|\kk)/2,\qquad A,C,-A,-C.
\]
Denote its full polynomial by $R_{x,y}(t)$. For $x>0$ and $y\ne0$, the oriented unit normal is
$(-\jj+\operatorname{sgn}(y)s\kk)/2$.
The first coefficient vanishes and the second is
\begin{equation}\label{eq:tile}
 Q(x,y)=-A^2-C^2+AC-CA
       = x^2+y^2-x|y|\jj+sxy\kk .
\end{equation}
Here $C^2=-y^2$ and $AC=-CA$. This is \file{PaintBlock.lean},
\file{tile_eq}. For weights $w_i\ge0$ I scale \emph{both} sides
by $\sqrt{w_i}$. Closing each rectangle before the next removes every
cross term of degree two between rectangles. Thus
\begin{align}
 Z&=\coeff{2}\prod_i R_{\sqrt{w_i}x_i,\sqrt{w_i}y_i}(t)
   =H+J-L\jj+sF\kk ,\label{eq:scan}\\
 H&=\sum_i w_ix_i^2,\quad J=\sum_i w_i y_i^2,\quad
 L=\sum_i w_ix_i|y_i|,\quad F=\sum_i w_ix_iy_i.\nonumber
\end{align}
This is the weighted scan of \file{PaintBlockFit.lean}.
For $x_i\ge0$ the positive and negative mixed areas are
$(L+F)/2$ and $(L-F)/2$. For $x_i=1$ these are precisely the two
weighted areas of $y$. I retain $H$ separately. The scalar $H+J$ alone
does not identify the horizontal energy.

\subsection{A continuous ordered product}
\begin{theorem}[Convergence of the ordered products]\OrbHeading\label{thm:limit}\ignorespaces
Let $x,y$ be continuous on $[0,T]$, $Q(u)=Q(x(u),y(u))$.
In increasing time order take tagged intervals of lengths $h_i$
and tags $u_i$. As the mesh tends to zero,
\[
 \prod_i R_{\sqrt{h_i}x(u_i),\sqrt{h_i}y(u_i)}(t)
   \longrightarrow U(T,t),\qquad
 \partial_u U=U\,t^2Q(u),\quad U(0,t)=1 ,
\]
uniformly for bounded real $t$. In particular
\[
 \coeff{2}U(T,t)=\int_0^T Q(u)\,du,\qquad
 \coeff{4}U(T,t)=\int_{0<u<v<T}Q(u)Q(v)\,du\,dv .
\]
\end{theorem}
\begin{proof}
Successive substitution in the integral equation gives the ordered
simplex series with term of degree $2k$ bounded in norm by
$(|t|^2T\sup|Q|)^k/k!$. It converges uniformly on bounded parameter
sets, solves the equation and is unique by iteration of the difference
equation with the same factorial bound. Over a single interval its
propagator equals $1+t^2h_iQ(u_i)$ up to
$O(h_i\omega_Q(h_i)+h_i^2)$, where $\omega_Q$ is the modulus of continuity.
By \eqref{eq:tile} the rectangle differs from this linear approximation
by $O(h_i^{3/2})$, since the remaining terms have degrees three and four
in the side lengths. Both factors have norm at most $1+C h_i$ for small
mesh. Telescoping the product difference therefore bounds it by
$C'e^{CT}T(\omega_Q(\delta)+\sqrt\delta)$ for mesh $\delta\le1$.
The two coefficients follow directly from the simplex series.
\end{proof}
The square-root scaling builds a new closed rectangle on every interval.
This is why the energy survives here even though subdivision of a fixed
polygon in \eqref{eq:path} loses it.

\section{The commutator in degree four}\label{rectswap}
\begin{proposition}[The first order-sensitive coefficient]\OrbHeading\label{prop:order}\ignorespaces
For two adjacent closed rectangles write their second coefficients as
$Q_a=E_a-L_a\jj+sF_a\kk$ and $Q_b=E_b-L_b\jj+sF_b\kk$.
Interchanging these rectangles leaves degrees zero through three unchanged.
The change, in the order $ab$ minus $ba$, is
\[
 \coeff{4}(R_a R_b-R_b R_a)=[Q_a,Q_b]
      =2s(F_aL_b-L_aF_b)\ii .
\]
\end{proposition}
\begin{proof}
Each polynomial begins $1+t^2 Q$. All terms contributed by a single
factor cancel under subtraction. At degree four the only mixed term is
the ordered product of the two quadratic coefficients. Multiplication
using $\jj\kk=-\kk\jj=\ii$ gives the stated sign.
\end{proof}
For a swap inside a longer product the same formula holds.
The products to the left and right have constant term one, and the
difference starts at degree four. Every permutation is a sequence of
adjacent swaps, so degrees zero through three are invariant under
every permutation of complete rectangles.

For sample $i$, write $L_i=w_i x_i|y_i|$ and $F_i=w_i x_i y_i$.
If $L_aL_b\ne0$, then $F_i/L_i=\operatorname{sgn}(y_i)$ for both
samples. Thus the degree-four difference is nonzero exactly when
$L_aL_b\ne0$ and the ordinates have opposite signs.
In particular, for nonnegative $x_i$ and nonnegative raw prime sums,
every pair commutes at this degree. Subtracting the predicted main
term produces both signs in the actual prime data.
Swapping individual edges
within a rectangle can already change degree two.

\subsection{Reversal of the list}
Let $\mathcal P$ denote the product of the rectangles in the given
order and $\mathcal P_{\rm rev}$ their product in reverse order.
Keep the four edges inside each rectangle in their original order.
For $x_i\ge0$, put $P=\sum_{y_i>0}L_i$ and $N=\sum_{y_i<0}L_i$.
Then
\[
 \coeff{4}(\mathcal P-\mathcal P_{\rm rev})
 = 2s\sum_{a<b}(F_aL_b-L_aF_b)\ii,\qquad
 \big|\coeff{4}(\mathcal P-\mathcal P_{\rm rev})\big|\le 4sPN .
\]
Indeed each pair reverses once. Pairs with the same sign contribute
zero, and each opposite-sign pair contributes $\pm4sL_aL_b\ii$.
For $PN>0$ equality holds precisely when all nonzero contributions
have the same sign. After deleting samples with $L_i=0$, this means
all positive ordinates precede all negative ordinates or vice versa.
Opposite contributions can cancel in the sum, so the reversal
formula measures a signed difference.

\section{The least-squares fit}\label{rectfit}
For $H>0$ set $e_i(b)=y_i-bx_i$. Write $Z(b)$ for the scan using
$e_i(b)$ as the ordinate, so $Z(0)=Z$. Directly from \eqref{eq:scan},
\begin{align}
 \ell(b)&=\operatorname{Re}Z(b)-H=\sum_i w_i e_i(b)^2
       =V+H(b-\hat b)^2,\\
 \hat b&=F/H,\qquad V=J-F^2/H,\qquad Z(b)_{\kk}/s=F-bH .
\end{align}
At the minimizing slope the $\kk$ component vanishes.
The negative $\jj$ component equals $\sum_i w_i x_i|e_i(\hat b)|$. For $x_i\ge0$
their two mixed areas coincide. In fact Cauchy--Schwarz gives
$|Z(\hat b)_{\jj}|^2\le HV$.

For a budget $B>0$ put $\Delta=F^2-H(J-B)=H(B-V)$.
The admissible slopes form the empty set if $\Delta<0$, and otherwise
the closed interval with endpoints
\[
 b_\pm=\hat b\pm\sqrt\Delta/H,\qquad Z(b_\pm)_{\kk}/s=\mp\sqrt\Delta.
\]
These formulas are the content of \file{QuaternionFit.lean},
\file{can_fit}, \file{boundary_loss} and \file{boundary_k}.
In particular the sign of the remaining mixed reading identifies the
endpoint when there are two.

\subsection{A common radius for all rows and budgets}
For any height $Y>0$ and any prescribed lower bound choose $r$ above
that bound such that
\[
 a=r\cot r,\qquad Y=(r/\sin r)e^{-a},\qquad D=r^2-a^2>0.
\]
Such an $r$ exists in each sufficiently late interval
$(2n\pi+\pi/4,2n\pi+\pi/2)$. The height function has endpoint values
$\sqrt2\,r_{\rm left}e^{-r_{\rm left}}$ and $r_{\rm right}$,
and $0<\cot r<1$ in the interior. This proves the claimed quantifier
order by continuity.

For $z=(u,v,h)\in\RR^2\times\RR^{S}$ write
$\rho=(u^2+\norm{h}^2)^{1/2}$ and, for $\rho>0$, put
\[
 T_Y(z)=Ye^v\left(\cos\rho,\ u\frac{\sin\rho}{\rho},\
                       h\frac{\sin\rho}{\rho}\right).
\]
If $\norm{h}^2=D$ then $T_Y(a,a,h)=(a,a,h)$ by substitution.
Hence the repeated pair $(z,z)$ is fixed by
$(z_1,z_2)\mapsto(T_Y(z_2),T_Y(z_1))$. In two transverse dimensions
this is the Hamilton pair in the two frames of \file{DottieDimensions.lean},
theorem \file{hamilton}. For general $S$ I use the radial extension.

\begin{theorem}[The residual chord]\OrbHeading\label{thm:chord}\ignorespaces
The line $h(b)_i=\sqrt{Dw_i/B}\,e_i(b)$ meets the transverse sphere
of squared radius $D$ precisely when $V\le B$. At the intersection
the two endpoint vectors have
\[
 \frac{h(b_+)+h(b_-)}2=h(\hat b),\quad
 \frac{\norm{h(b_+)-h(b_-)}^2}{4D}=1-\frac VB,\quad
 \frac{\langle h(b_+),h(b_-)\rangle}{D}=2\frac VB-1 .
\]
\end{theorem}
\begin{proof}
The squared norm is $D\ell(b)/B$. The direction
$(\sqrt{w_i}x_i)_i$ has squared length $H$ and is perpendicular to
$h(\hat b)$ because $F-\hat bH=0$. The two offsets from the midpoint
are opposite, each with squared length $D(B-V)/B$. Taking their
difference and expanding the inner product proves the identities.
\end{proof}
These three chord identities hold for every $D>0$. At $V=0$ the
endpoints are antipodal. At $V=B$ they coincide. The choice of
$D$ above makes both endpoints fixed points of the radial map.
The original coordinates suffice by
\file{QuaternionSphere.lean}, \file{quaternion_sphere}. The chord
formulas give a scale-free reading of the unused fraction of the budget.
At $V=0$ the ends are antipodal. At $V=B$ they coincide. No extra
coordinate holds slack. The fixed pair certifies a point constructed
from the row. No claim of convergence from an arbitrary seed is needed.

\section{Overlapping blocks and their union}\label{Rows-app:union}
For subsets $S,T$ of the same weighted row put $I=S\cap T$,
$U=S\cup T$ and assume $H_I>0$. Use $b_A$ for the fitted slope
on $A$. Two scans and their overlap recover the union fit exactly.
\begin{proposition}[Pooling]\OrbHeading\label{prop:pool}\ignorespaces
With $H_U=H_S+H_T-H_I$,
\begin{align}
 b_U&=(H_S b_S+H_T b_T-H_I b_I)/H_U,\\
 V_U&=\ell_S(b_I)+\ell_T(b_I)-V_I-H_U(b_I-b_U)^2,\label{eq:pool}\\
 V_U&\le V_I+\frac{H_S}{H_I}(V_S-V_I)
                   +\frac{H_T}{H_I}(V_T-V_I).\label{eq:bound}
\end{align}
\end{proposition}
\begin{proof}
Inclusion and exclusion for $F$ gives the first equality.
Apply it next to the loss at $b_I$ and complete the square on $U$.
This proves \eqref{eq:pool} using $\ell_A(b_I)=V_A+H_A(b_I-b_A)^2$.

To see the bound, take $A=S$ or $T$. On $A\setminus I$ the mixed
sum against residuals at $b_A$ is $-H_I(b_I-b_A)$, since the full
mixed residual vanishes. Cauchy--Schwarz gives
\[
 H_I^2(b_I-b_A)^2\le
 (H_A-H_I)\bigl(V_A-V_I-H_I(b_I-b_A)^2\bigr).
\]
Hence $H_A(b_I-b_A)^2\le (H_A-H_I)(V_A-V_I)/H_I$.
Substitute on both sides of the overlap and discard the final
nonpositive term in \eqref{eq:pool}.
\end{proof}
See \file{merge_slope} and \file{scan_pool}
in \file{QuaternionPool.lean}. The inequality is
\file{shared} in \file{Auxiliary.lean}. The identity retains the
directions of both slope changes. The bound only needs the masses
and the three minima.

\subsection{The limiting slope under geometric growth of mass}
A different fit on each row can hide an error in the prescribed slope.
I give a way to control that error when successive rows overlap.
\begin{theorem}\OrbHeading\label{thm:chain}\ignorespaces
Suppose rows $S_j$ use the same data, $H_j=H_{S_j}>0$,
$H_{S_j\cap S_{j+1}}\ge\eta H_j$ and $H_{j+1}\ge\lambda H_j$
with $\eta>0$, $\lambda>1$. Suppose $V_j\le B_j$ and
$0<B_{j+1}\le\gamma B_j$ with $0<\gamma<\lambda$.
Then $b_j$ converges to a slope $c_*$ and
\[
 \ell_{S_j}(c_*)\le
 \left(1+\frac{(1+\sqrt\gamma)^2}
 {\eta(1-\sqrt{\gamma/\lambda})^2}\right)B_j .
\]
\end{theorem}
\begin{proof}
On the overlap the difference of the two weighted residual vectors
has length $\sqrt{H_{S_j\cap S_{j+1}}}|b_j-b_{j+1}|$. The triangle
inequality bounds it by $\sqrt{V_j}+\sqrt{V_{j+1}}$.
From row $j$ onward the slope increments are therefore bounded by
$(1+\sqrt\gamma)\sqrt{B_j/(\eta H_j)}$ times successive powers
of $\sqrt{\gamma/\lambda}$. Sum the series and use the completed square.
\end{proof}

For example, take integers $2^j\le m<2^{j+2}$ with mass $m^{k-1}$,
$k\ge1$. Pair $m$ with the two indices $2m,2m+1$ in the next row.
This gives $\lambda=2^k$. The upper half by dyadic scale has at least
$2^k$ times the mass of the lower half, so $\eta=2^k/(1+2^k)$ works.
If $y_m/x_m\to c$ with $x_m>0$, then $b_j\to c$ by weighted averaging.
Under this additional assumption the theorem controls the prescribed
slope. Without it the transformation $y_m\mapsto y_m+d x_m$ shifts
every slope by $d$ while preserving every $V_j$. Even perfect local fits
cannot identify an absolute center by themselves.

\endgroup

\begingroup
\newcommand{\HH}{\mathbb H}
\newcommand{\RR}{\mathbb R}
\newcommand{\ii}{\mathbf i}
\newcommand{\jj}{\mathbf j}
\newcommand{\kk}{\mathbf k}
\newcommand{\sq}{\sqrt{3}}
\newcommand{\coeff}[1]{[t^{#1}]}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}
\renewcommand{\norm}[1]{\left\lVert #1\right\rVert}

\section{Two rows of split primes}\label{sec:prime}
I use $f(X)=X^3-X-1$ and $g(t)=(t^3-3t)^2+23$.
For a prime $p>23$, a root of $g$ specifies an ordered triple of
distinct roots of $f$ in $\mathbb F_p$ by
\[
 c_0=\frac3{1-t^2},\qquad a_0=\frac{t-c_0}{2},\qquad
 b_0=\frac{-t-c_0}{2}.
\]
Indeed $g(t)=0$ gives $(4-t^2)(1-t^2)^2=27$, hence
$3c_0^2=4-t^2$ and $c_0^3-c_0=1$. The sum of the three numbers
is zero and $a_0b_0=c_0^2-1$, so their monic cubic is $f$.
Its discriminant is $-23$, giving distinct roots. Conversely,
$t=a_0-b_0$ has $t^2=4-3c_0^2$ by the cubic coefficients, whence
$c_0(1-t^2)=3$ and the sextic equation follows.
Thus each split prime contributes six orders but only one logarithmic
weight. At $p=59$, $t=9$ gives $(13,4,42)$.

In particular
$t^3-3t=(a_0-b_0)(b_0-c_0)(c_0-a_0)$.
See the \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/CubicSextic.lean}{decoder}, \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/SexticOrder.lean}{order} and \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/SexticFit.lean}{finite costs}.

See \file{CubicSextic.lean}, \file{SexticOrder.lean} and
\file{SexticFit.lean} (\file{same_mask}, \file{sextic_fit}, \file{nine}).

Set $\beta=\log(16/15)$, $c=\beta/96$ and use the finite tent
\[
 A(X)=\sum_{\substack{p>23\ \mathrm{prime}\\g\ \mathrm{has\ a\ root}\bmod p}}
 (\log p)\frac{\max(0,\min(16X-15p,16p-15X))}{16p}.
\]

Equivalently, with $r=15/16$ and $\mathcal P$ the split primes
above $23$, this is the tent
\begin{equation}\label{Rows-tent}
 P(v)=\max(0,\min(v-r,1-rv)),\quad U(X)=A(X)=
       \sum_{p\in\mathcal P}(\log p)P(X/p).
\end{equation}
The contributing primes satisfy $rX<p<X/r$. I use $U$ when the
indices run in a progression.

For $m\ge1$ take $w_m=1/m$, $x_m=m^{k/2}$,
$y_m=A(m^k)/m^{k/2}$. The scan uses
\[
 H=\sum m^{k-1},\qquad F=\sum A(m^k)/m,\qquad
 J=\sum A(m^k)^2/m^{k+1}.
\]
The choice $k=6$ gives $x_m=m^3$ and $H=\sum m^5$.
The power $k$ is a sampling choice, separate from the degree of $g$.

\subsection{Exchanging the samples at 1296 and 2401}
I use the seven observations $4\le m\le10$ at $k=4$ and subtract
$c x_m$ from $y_m$ before forming each rectangle. The signed mixed
term of one rectangle is then $F_m=A(m^4)/m-cm^3$.
Direct evaluation with rational bounds on the logarithms gives
\[
 -0.07583786<F_6<-0.07583785,\qquad
  0.07958679<F_7<0.07958680.
\]
Write $\mathcal P_{67}$ for the full product in increasing order and
$\mathcal P_{76}$ for the product with just these two rectangles exchanged.
Since $L_m=|F_m|$, the swap formula gives
\[
 \coeff{4}(\mathcal P_{76}-\mathcal P_{67})=
 4\sq\,|F_6|F_7\,\ii,\qquad
 0.04181649<4\sq\,|F_6|F_7<0.04181650.
\]
The same two prime sums give exactly the same minimum loss in either
order. The fourth coefficient detects an exchange that the entire
least-squares calculation misses.

\subsection{The two admissible intervals}
\begin{center}
\small
\begin{tabular}{c r r c c}
\hline
$(k,m)$ & $H$ & $10^6B$ & $10^6V$ & $10^6\ell(c)$\\
\hline
$(4,4\ldots10)$ & 2989 & 65 & $[62.394529513,62.394529514]$ &
 $[70.880420641,70.880420642]$\\
$(6,2\ldots6)$ & 12200 & 90 & $[88.997802628,88.997802629]$ &
 $[92.065801254,92.065801255]$\\
\hline
\end{tabular}
\end{center}
The budgets were chosen to expose $V<B<\ell(c)$ in both cases.
On the first row $10^6 b_+$ lies between $648.51795$ and $648.51796$.
On the second $10^6 b_-$ lies between $679.07071$ and $679.07072$.
The prescribed value $10^6c$ is between $672.27626$ and $672.27627$.
It misses the two admissible intervals on opposite sides.
For $S=[4,9]$, $T=[5,10]$ in the first row, the overlap $[5,9]$
gives a right side in \eqref{eq:bound} between $62.77575$ and
$62.77576$ in the same millionths. The union minimum is between $62.39452$ and
$62.39453$ in the same units. Thus $65$ millionths suffice, even
though $10^6\ell_U(c)>70.88$. The bound on the union uses no
knowledge of its slope.

\section{The limiting slope for split primes}\label{sec:center}

\begin{lemma}\OrbHeading\label{Rows-mean}\ignorespaces
The tent of \eqref{Rows-tent} satisfies
$\lim_{X\to\infty}U(X)/X=c=\log(16/15)/96$.
\end{lemma}
\begin{proof}

I can identify the limiting slope for this particular tent before
asking how fast its fitted errors grow. I use the unconditional prime
ideal theorem for a fixed number field \cite[Ch.~3, Theorem~3.1, p.~24]{SerreLectures}. The cubic is irreducible by the
rational root test and has nonsquare discriminant $-23$, so its
splitting field is Galois of degree six. Away from ramification the
degree-one prime ideals occur six at a time over completely split
primes. The remaining prime ideals of norm at most $X$ lie above
rational primes at most $\sqrt X$, apart from finitely many exceptions.
Thus the prime ideal theorem and partial summation give
\[
 \theta_{\rm split}(X)=\sum_{\substack{23<p\le X\\p\ {\rm split}}}
 \log p=X/6+o(X).
\]
Here splitting is detected by the three distinct roots modulo $p$,
by the Frobenius action on the roots at good primes.
Put $r=15/16$. As a function of $u=p/X$ the tent is $1-r/u$ on
$[r,1]$, $1/u-r$ on $[1,1/r]$ and zero elsewhere. On this fixed
compact interval $\theta_{\rm split}(Xu)/X$ tends uniformly to $u/6$.
Integrating by parts against the continuous piecewise smooth tent gives
\[
 \lim_{X\to\infty}\frac{A(X)}X
 =\frac16\left(\int_r^1(1-r/u)\,du+
               \int_1^{1/r}(1/u-r)\,du\right)
 =\frac{(1-r)\log(1/r)}6=\frac{\beta}{96}.
\]

\end{proof}

This identifies $c_*$ in Theorem~\ref{thm:chain} for the dyadic rows
above. The prime ideal theorem alone gives no fitted budget of the
size required in that theorem.

\begin{corollary}
For these dyadic rows and fixed $k\ge1$, the bounds
$V_j=O_\epsilon((j+2)^\epsilon)$ for every $\epsilon>0$ are
equivalent to the same bounds for $\ell_{S_j}(\beta/96)$.
\end{corollary}
\begin{proof}
Fix $\epsilon>0$ and take $B_j=C_\epsilon(j+2)^\epsilon$.
The successive ratios tend to one, hence are eventually bounded by
some $\gamma$ strictly between one and $2^k$. Apply the theorem to
that tail and use the center just calculated. The converse follows
by minimizing.
\end{proof}
The hypothesis controls every sufficiently late row. A subsequence
with arbitrarily long gaps does not give the geometric sum in this proof.

\subsection{The fitted and prescribed losses on growing intervals}
I now sample on a progression. Fix real $a,q>0$,
a residue class modulo a positive integer $d$, and an integer $M\ge3$.
Use $X_m=a m^q$, $w_m=1/m$, $x_m=\sqrt{X_m}$ and
$y_m=A(X_m)/x_m$ on the integers in that class in
\[
 S_M=[M,M(\log M)^{4/q}].
\]
The principal example is $a=1,q=3,d=1$. For this family I obtain
\[
 \bigl(\forall\epsilon>0,\ V_M=O_\epsilon(M^\epsilon)\bigr)
 \quad\Longleftrightarrow\quad
 \bigl(\forall\epsilon>0,\ \ell_{S_M}(\beta/96)=O_\epsilon(M^\epsilon)\bigr).
\]
Indeed, summing the monotone function $a m^{q-1}$ on the progression
up to $z$ gives $az^q/(qd)+O_{a,q,d}(1+z^{\max(q-1,0)})$ by integral
comparison. Subtracting the lower end gives
\[
 H_M\sim\frac{a}{qd}M^q(\log M)^4,\qquad
 \frac{H_{2M}}{H_M}\to 2^q,\qquad
 \frac{H_{S_M\cap S_{2M}}}{H_M}\to1 .
\]
The overlap loses only the part below $2M$, of mass $O(M^q)$.
For a requested exponent $\epsilon$ choose $0<\delta<\min(q,\epsilon)$.
Starting at any sufficiently large $M$, apply Theorem~\ref{thm:chain}
along $M,2M,4M,\ldots$ with budgets $C_\delta(2^jM)^\delta$,
$\eta=1/2$ and $2^\delta<\lambda<2^q$. All constants are independent
of the starting $M$. The tent limit identifies the same center on
every chain, proving the forward implication. Minimizing proves the
reverse. This argument uses a bound on all late rows. Arbitrarily
late good rows alone need not include a chain of doublings.

\subsection{A single sequence of starting points}\label{startseq}
The preceding argument compares $M$ with $2M$, then $2M$ with
$4M$, and so on. The assertion
\[
 \forall\eta>0\quad\forall M_0\quad
 \exists M\ge\max(3,M_0),\qquad V_M\le M^\eta
\]
gives no estimate at $2M$ for a chosen $M$.

For this progression I can nevertheless pass from such a sequence
to every sufficiently large start. In \Th{pairgrowth} take
$\beta=\log(16/15)$ and cutoff $23$ with the same $a,q,d$ and
residue class. The tent is \eqref{Rows-tent} and the minimum
includes the same factor $1/m$. The limit of
$\log(1+V_M)/\log M$ is $2q\alpha$, so the displayed condition
forces $\alpha=0$. Consequently $V_M=O_\epsilon(M^\epsilon)$
for every $\epsilon>0$ at all sufficiently large starts. This
argument uses both signs of the prime sum. The overlap proof
uses the intervening rows.

\paragraph{Finite identities and calculations.}
In \file{QuaternionOrder.lean}, \file{early} and \file{fourth}
check the two-factor coefficient identities for series with constant
term one and zero linear term, given the specified quadratic coefficients.
The prime-specific calculation in Section~\ref{sec:prime} uses the general swap formula.
The pooling results use \file{QuaternionPool.lean} and
\file{Auxiliary.lean}. The continuous limit, reversal bound, chord
identities and asymptotic results are proved here on paper.
The independent verifier \file{QuaternionCheck.py} checks the
two signed mixed terms, the swap magnitude, both finite rows and
the first overlap using rational interval arithmetic.
It bounds logarithms by a positive series with a geometric tail
after range reduction.

\endgroup

\begingroup
\newcommand{\ii}{\mathbf i}
\newcommand{\jj}{\mathbf j}
\newcommand{\kk}{\mathbf k}
\newcommand{\avg}[2]{\frac{1}{#1}\sum_{#2}}

\section{Weighted rows and the fitted slope}\label{Rows-start}

I now interchange two whole lists. The coefficient at their common
slope measures the difference between their fitted slopes. I apply
the comparison to the tent $U$ of \eqref{Rows-tent}, keeping
$r=15/16$ and the cutoff $23$. In \sref{partCells} I compare
integrals of the same sum by subtracting adjacent averages.

Fix \(a,s>0\) and a residue class modulo a fixed positive integer \(d\).
I use the positive integers \(m\) in this class and put
\[
 X_m=a m^s,\qquad z_m=U(X_m)/X_m,\qquad h_m=X_m/m.
\]
In particular the cubic grid means \(a=1,\ s=3\). For any nonempty
finite list \(A\) with positive weights \(h_i\) and real ordinates \(z_i\)
write
\begin{align}
 H_A&=\sum_{i\in A}h_i,& b_A&=H_A^{-1}\sum_{i\in A}h_i z_i,\nonumber\\
 L_A(t)&=\sum_{i\in A}h_i(z_i-t)^2,&
 V_A&=\min_{t\in\R} L_A(t)=L_A(b_A).\label{Rows-fit}
\end{align}
Thus \(L_A(t)=V_A+H_A(t-b_A)^2\). On the prime grid the summand
equals \((U(X_m)-tX_m)^2/(mX_m)\).

In \cite[\S\S4.2, 5.4]{Cylinder} I used ordered quaternion products
and a polygon area calculation. In \cite[\S7.2]{Signed} I recovered
the fitted slope and loss from the second coefficient of a product
of closed rectangles and the known horizontal mass. That coefficient
does not depend on the order of the rectangles. Here I keep terms
through degree four. I compare the two orders of whole lists at a
common slope. The choice of slope is essential. Two ordinates above
the prescribed center can give zero on interchange at that center
and a nonzero reading at the midpoint of their fits.

\subsection{A comparison of two lists}

For \(A,B\) write
\[
 \rho_A(t)=H_A^{-1}\sum_{i\in A} h_i|z_i-t|,\qquad
 t_{AB}=(b_A+b_B)/2 .
\]
The normalized coefficient for the order \(AB\) minus \(BA\) is
\begin{equation}\label{Rows-key}
 K(A,B)=(b_A-b_B)\{\rho_A(t_{AB})+\rho_B(t_{AB})\}.
\end{equation}
I prove this formula in Proposition~\ref{Rows-commutator}. Repeated
observations are retained in each list. In particular if \(A\) is part
of \(B\), its observations occur twice in each concatenation.

For a list \(C\), a comparison list \(B\) and a threshold \(\tau>0\),
separate the members of \(C\) by the sign of \(z_i-b_B\) and the ranges
\[
 2^\ell\tau\le |z_i-b_B|<2^{\ell+1}\tau,\qquad \ell=0,1,\ldots .
\]
Use the nonempty groups \(A\) to form
\begin{equation}\label{Rows-groupdef}
 T(C,B;\tau)=\sum_A H_A|K(A,B)|.
\end{equation}
Members below threshold are omitted from the groups only. In the
local comparison \(B=C\) the reference slope still uses all of \(C\).

\subsection{The sampling theorem}

Write \(D_R=[R,4R)\) with the progression understood. Retain the first
and last indices, and insert indices at a regular spacing
\[
 l_R=d\left\lceil R^{1-s/4}(1+j)^{n/2}/d\right\rceil,\qquad R=2^j ,
\]
shortening the last interval if necessary. At each retained \(i\) use
the piecewise linear function \(\phi_i\) with value one at \(i\) and
zero at every other retained index. My sampled list \(C_R\) has
ordinates \(z_i\) and weights
\begin{equation}\label{Rows-mass}
 \omega_i=\sum_{m\in D_R}h_m\phi_i(m).
\end{equation}
These weights require no omitted prime reading. Put \(\tau_R=R^{-s/2}\).

\begin{theorem}\OrbHeading\label{Rows-mesh}\ignorespaces
Fix \(0<s\le4\) and \(n\ge0\). The following estimates are equivalent
as \(j\to\infty\).
\begin{enumerate}
\item \(V_{D_R}\ll(1+j)^{2n}\).
\item \(V_{C_R}\ll(1+j)^{2n}\).
\item \(T(C_R,C_R;\tau_R)\ll(1+j)^{2n}\).
\end{enumerate}
The sampled list has \(O(R^{s/4}(1+j)^{-n/2})\) members and uses
\(O(1+j)\) groups. For \(s=3\), any mesh containing both ends works
for the equivalence if its spacings \(g_i\), measured in the original
integer variable, satisfy
\begin{equation}\label{Rows-fifth}
 \sum_i g_i^5\ll R^2(1+j)^{2n}.
\end{equation}
\end{theorem}

All constants may depend on the fixed parameters, including the
progression. The count of sampled ordinates refers to evaluations of
\(U\). It says nothing about the number of primes examined in an
evaluation. Group membership and midpoint slopes are chosen from
the observed values. A bound for the sum in \eqref{Rows-groupdef} must
control all its groups together. At \(s=4,\ n=0\) one should expect
no reduction in the order of the sample count.

In \S\ref{Rows-centering} I show that one whole later row may be used in
place of the local comparison list. In \S\ref{Rows-starts} I give a second
criterion for rows \([M,M(\log M)^{4/s}]\) on the cubic grid. For
the latter criterion I use only the spacing of the successful starts
and the actual shape of \eqref{Rows-tent}. The growth theorem for the full
progression in \cite[Theorem~7.1]{Signed} is not an input.

\section{The fourth coefficient}\label{Rows-fourth}

In \eqref{eq:scan} take $w_i=h_i$, $x_i=1$ and $y_i=z_i-t$.
Here $t$ denotes a slope, $u$ the central polynomial variable.
The rectangle $R_{\sqrt{h_i},\sqrt{h_i}(z_i-t)}(u)$ of
\eqref{eq:tile} has ordered steps $P_1,P_2,-P_1,-P_2$ with
\[
 P_1=\sqrt{h_i}\ii,\qquad
 P_2=\frac{\sqrt{h_i}}2\big(\sqrt3(z_i-t)\jj+|z_i-t|\kk\big).
\]
For the ordered product \(\mathcal R_A\) of these rectangles, put
\(F_A=H_A(b_A-t)\) and \(D_A=H_A\rho_A(t)\). Closure gives
\begin{equation}\label{Rows-quadratic}
 [u^2]\mathcal R_A=H_A+L_A(t)-D_A\jj+\sqrt3 F_A\kk .
\end{equation}

\begin{proposition}\OrbHeading\label{Rows-commutator}\ignorespaces
Permuting complete rectangles preserves all coefficients through
degree three. For a common slope \(t\),
\[
 [u^4](\mathcal R_A\mathcal R_B-\mathcal R_B\mathcal R_A)
 =2\sqrt3(F_A D_B-D_A F_B)\ii .
\]
The \(\ii\)-coordinate at \(t=t_{AB}\), divided by
\(\sqrt3 H_AH_B\), is \eqref{Rows-key}. In particular
\(\sgn K(A,B)=\sgn(b_A-b_B)\) and
\[
 (b_A-b_B)^2\le |K(A,B)|.
\]
For singletons equality holds.
\end{proposition}
\begin{proof}
Apply the calculation of Proposition~\ref{prop:order} to the two
products. The linear terms vanish, so the first possible mixed
difference is the commutator of \eqref{Rows-quadratic} for $A,B$.
At the midpoint the two normalized signed
sums are \(\pm(b_A-b_B)/2\). Each mean absolute residual is at least
\(|b_A-b_B|/2\) by the triangle inequality, with equality for a
singleton.
\end{proof}

The reversal inequality of \sref{rectswap} becomes
$4\sqrt3 P_+P_-$, where $P_+,P_-$ are the sums of
$h_i|z_i-t|$ above and below the slope.

\subsection{Combining fits}

For two disjoint children \(A,B\) with union \(S\) put
\[
 h=\frac{H_AH_B}{H_A+H_B},\qquad
 E=h(b_A-b_B)^2,\qquad J=h|K(A,B)|.
\]
Completing the square gives \(V_S=V_A+V_B+E\). Cauchy--Schwarz gives
\(\rho_A(t_{AB})^2\le V_A/H_A+(b_A-b_B)^2/4\), and similarly for
\(B\). Thus
\begin{equation}\label{Rows-link}
 E\le J,\qquad
 J^2\le E\{E+2h(V_A/H_A+V_B/H_B)\}\le E(2V_S-E).
\end{equation}
When the two lists overlap the same formula uses their concatenation,
counting each occurrence. Ordinary unions are treated in
Section~\ref{Rows-app:union}.

\begin{corollary}\OrbHeading\label{Rows-tree}\ignorespaces
Take a binary tree of adjacent splits of \(S\) with singleton leaves
and depth \(D\ge1\). Recompute the common midpoint at each internal
node. For the sum \(\mathcal T_S\) of the corresponding \(J\)'s,
\[
 V_S\le\mathcal T_S\le\sqrt{2D-1}\,V_S .
\]
\end{corollary}
\begin{proof}
The \(E\)'s telescope to \(V_S\). At a given depth the internal
nodes are disjoint. Their minima sum to at most the loss at the root
slope, \(V_S\). Sum \eqref{Rows-link} using Cauchy--Schwarz to obtain
\(\mathcal T_S^2\le V_S(2DV_S-V_S)\).
\end{proof}
For a singleton both costs are zero. Halving by count gives
\(D=\lceil\log_2 |S|\rceil\) for a nonsingleton. Thus the tree
preserves subpower estimates. To keep the same power of the logarithm
I use the following grouping instead.

\begin{lemma}\OrbHeading\label{Rows-groups}\ignorespaces
For the lists in \eqref{Rows-groupdef} let \(T=T(C,B;\tau)\). Then
\begin{equation}\label{Rows-groupest}
 L_C(b_B)\le\tfrac98 T+H_C\tau^2,\qquad
 T\le L_C(b_B)+\sqrt{L_C(b_B)H_C V_B/H_B}.
\end{equation}
In particular \(T(C,C;\tau)\le2V_C\).
\end{lemma}
\begin{proof}
On a group \(A\) the deviations have a common sign and magnitudes
in \([u,2u)\). Put \(\Delta=|b_A-b_B|\). Each magnitude is at least
\(\Delta/2\), whence \(\rho_A(t_{AB})=\Delta/2\). Also
\[
 \Delta/2\le \rho_B(t_{AB})\le\Delta/2+\sqrt{V_B/H_B}.
\]
Consequently \(\Delta^2\le|K(A,B)|\le
\Delta^2+\Delta\sqrt{V_B/H_B}\).
For \(u\le x\le2u\) we have \(x^2\le3ux-2u^2\). On averaging,
\[
 \Delta^2\le L_A(b_B)/H_A\le3u\Delta-2u^2
     =\tfrac98\Delta^2-2(u-3\Delta/4)^2 .
\]
Sum over \(A\), charge the discarded members at most \(H_C\tau^2\)
and apply Cauchy--Schwarz to \(\sum_A H_A\Delta\).
\end{proof}

\section{Interpolation of the prime sum}

In \cite[\S10.3]{Signed} the interpolation points are consecutive
fourth powers. Here the length of each interval can vary. I need an
upper bound for the total squared error on the omitted progression
indices. Only the primes crossing a corner of the tent require a
short interval estimate.

\begin{lemma}\OrbHeading\label{Rows-sieve}\ignorespaces
Fix \(0<\nu<1\). In an interval of length \(H\gg X^\nu\), the primes
of size comparable to \(X\) have total logarithmic weight \(O(H)\).
\end{lemma}
\begin{proof}
Let \(\mu\) and \(\varphi\) be the M\"obius and Euler functions. Put
\(Z=\lfloor X^{\nu/8}\rfloor\) and
\[
 G=\sum_{k\le Z}\frac{\mu(k)^2}{\varphi(k)},\qquad
 y_k=\frac{\mu(k)}{\varphi(k)G},\qquad
 \lambda_e=e\sum_{\substack{k\le Z\\e\mid k}}\mu(k/e)y_k .
\]
Then \(\lambda_1=1,\ |\lambda_e|\le e\) and
\(\sum_{e\le Z,\,k\mid e}\lambda_e/e=y_k\) by inversion. Expanding
\(\gcd(e,f)\) as the sum of \(\varphi(k)\) over common divisors gives
\[
 \sum_{e,f\le Z}\frac{\lambda_e\lambda_f}{\operatorname{lcm}(e,f)}
   =\sum_{k\le Z}\varphi(k)y_k^2=1/G.
\]
Sum the nonnegative square \((\sum_{e\mid m,\,e\le Z}\lambda_e)^2\)
over the positive integers of the interval. We may first truncate to
the range of interest. Each prime greater than \(Z\) contributes one,
and counting multiples bounds the sum by \(H/G+O(Z^4)\).
For squarefree \(k\) the sum of \(1/m\) over all \(m\) whose distinct
prime divisors have product \(k\) is \(1/\varphi(k)\). Grouping the
harmonic sum through \(Z\) in this way gives \(G\gg\log X\).
Now \(Z^4\le X^{\nu/2}\), so multiplication by \(O(\log X)\) gives
the result.
\end{proof}

\begin{lemma}\OrbHeading\label{Rows-bend}\ignorespaces
Let \(x\asymp R\) and extend \(z_x=U(ax^s)/(ax^s)\) to real \(x>0\).
On an interval of length \(g\ge1\) in this range the linear interpolant
through its ends has error
\begin{equation}\label{Rows-bendbound}
 O\big(g^2/R^2+g R^{-1-s/4}\big).
\end{equation}
For \(s>1\) the error is \(O(g^2/R^2)\) at every such spacing. The
same bounds hold for extrapolation if the two known points are
separated by at least a fixed positive fraction of the total span
\(g\) of the three points.
\end{lemma}
\begin{proof}
Write \(X=ax^s\). The term of a prime \(p\) in \(z_x\) is
\[
 (\log p)\max(0,\min(1/p-r/X,1/X-r/p)).
\]
A corner in the interval requires \(p\) to lie in one of the ranges
of \(rX,X,X/r\). Each range has length \(O(gR^{s-1})\). Enlarge
these ranges if necessary to lengths \(\gg R^{s\nu}\) and apply
Lemma~\ref{Rows-sieve} with size \(R^s\). The resulting total logarithmic
weight is \(O(gR^{s-1}+R^{s\nu})\). Each term is Lipschitz in \(x\)
with constant \(O(R^{-s-1}\log p)\). The other terms that contribute
have total logarithmic weight \(O(R^s)\) by the same lemma and
individual second derivatives \(O(R^{-s-2}\log p)\) in absolute value.
Thus the error is
\[
 \ll g R^{-s-1}(gR^{s-1}+R^{s\nu})+g^2R^{-2}.
\]
For interpolation the coefficients lie in \([0,1]\). For extrapolation
they are bounded under the stated separation, so the same Lipschitz
and second derivative estimates apply. Take \(\nu=3/4\) for
\eqref{Rows-bendbound} and \(\nu=1-1/s\) for \(s>1\), using \(g\ge1\).
\end{proof}

\subsection{The weights at the sampled points}

Write \(p_m=\sum_i\phi_i(m)z_i\) and put
\[
 I(t)=\sum_{m\in D_R}h_m(p_m-t)^2,\qquad
 \mathcal E=\sum_{m\in D_R}h_m(z_m-p_m)^2.
\]
The partition of unity gives \(H_{C_R}=H_{D_R}\asymp R^s\).
For the cubic grid the weights \eqref{Rows-mass} use only sums of
powers of \(m\) through degree three.

\begin{lemma}\OrbHeading\label{Rows-quadrature}\ignorespaces
For every \(t\in\R\),
\begin{equation}\label{Rows-massineq}
 I(t)\le L_{C_R}(t)\le3\cdot4^{|s-1|} I(t),\qquad
 \left|\sqrt{L_{D_R}(t)}-\sqrt{I(t)}\right|\le\sqrt{\mathcal E}.
\end{equation}
\end{lemma}
\begin{proof}
Convexity gives the first inequality. For the reverse estimate take
one interval of \(l\) progression steps with endpoint residuals
\(v,w\). Give each end half weight and all other points unit weight.
The sum of squared interpolants is
\[
 \frac l3(v^2+vw+w^2)+\frac{(v-w)^2}{6l}
 \ \ge\ \frac l6(v^2+w^2),
\]
by summing the quadratic in the step number. The sum of the
interpolants of the squares is \(l(v^2+w^2)/2\). Restoring \(h_m\)
costs a factor at most \(4^{|s-1|}\). Sum and restore the two
outside half weights, where both quantities agree. The last
inequality is the reverse triangle inequality in the weighted
Euclidean norm.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Rows-mesh}]
For the regular spacing \(l_R\gg R^{1-s/4}\) the error in
Lemma~\ref{Rows-bend} is \(O(l_R^2/R^2)\), including on the shorter
last interval. Since \(0<s\le4\),
\[
 \mathcal E\ll R^{s-4}l_R^4\ll(1+j)^{2n},
 \qquad |C_R|\ll 1+R/l_R\ll R^{s/4}(1+j)^{-n/2}.
\]
For \(s=3\) an interval of length \(g_i\) has mass \(O(R^2g_i)\)
and error \(O(g_i^2/R^2)\). Thus \(\mathcal E\ll R^{-2}\sum_i g_i^5\)
on an arbitrary mesh. This proves the required error estimate under
\eqref{Rows-fifth} as well.

Apply \eqref{Rows-massineq} first at \(b_{D_R}\), then at \(b_{C_R}\).
The two minima have equivalent upper bounds of the asserted order.
Lemma~\ref{Rows-groups} gives the remaining equivalence since
\(H_{C_R}\tau_R^2\ll1\). Finally \(z_m=O(1)\) by Lemma~\ref{Rows-sieve}
on the full support of the tent. There are at most \(O(1+j)\)
dyadic ranges on each side of the fitted slope.
\end{proof}

The bound on the number of observations is for the regular choice.
A cubic mesh satisfying \eqref{Rows-fifth} may contain one interval of
length comparable to \(R^{2/5}(1+j)^{2n/5}\). Many intervals that
long would exceed the allowance.

\section{The center and a later row}\label{Rows-centering}

The local calculation of \Th{Rows-mesh} uses no density estimate.
For a distant comparison I use \Lem{Rows-mean} to identify the
common center $c$.

\begin{theorem}\OrbHeading\label{Rows-far}\ignorespaces
Under the hypotheses of Theorem~\ref{Rows-mesh}, each of its three
conditions is equivalent to each of the following.
\begin{enumerate}
\item \(L_{D_R}(c)\ll(1+j)^{2n}\).
\item For each sufficiently large dyadic \(R\) there is a dyadic
\(A\ge4R\) for which \(T(C_R,D_A;\tau_R)\ll(1+j)^{2n}\), with a
constant independent of \(R\).
\item The latter bound holds uniformly for every dyadic \(A\ge4R\).
\end{enumerate}
\end{theorem}
\begin{proof}
Suppose \(V_{D_R}\ll(1+j)^{2n}\) for all sufficiently large \(j\).
The common indices of \(D_R,D_{2R}\) have mass \(\asymp R^s\).
Subtract the residual vectors there to obtain
\[
 |b_{D_R}-b_{D_{2R}}|
 \le\frac{\sqrt{V_{D_R}}+\sqrt{V_{D_{2R}}}}
          {\sqrt{H_{D_R\cap D_{2R}}}}
 \ll R^{-s/2}(1+j)^n.
\]
Sum on doubling \(R\). Lemma~\ref{Rows-mean} gives the limiting slope,
and the geometric tail gives
\(|b_{D_R}-c|\ll R^{-s/2}(1+j)^n\).
Completing the square proves the first assertion, which itself
bounds the minimum. Equation~\eqref{Rows-massineq} now gives the same
bound for \(L_{C_R}(c)\).

Write \(B=D_A\). The estimate just proved gives
\[
 H_{C_R}\big((b_B-c)^2+V_B/H_B\big)
 \ll(R/A)^s(1+\log A)^{2n}\ll(1+j)^{2n},
\]
uniformly, since \(x^{-s}(1+\log x)^{2n}\) is bounded for \(x\ge1\).
Thus \(L_{C_R}(b_B)\le 2L_{C_R}(c)+2H_{C_R}(b_B-c)^2\)
has the required bound. Apply \eqref{Rows-groupest} for the third assertion.
The third implies the second. For any one such choice the first
inequality in \eqref{Rows-groupest} bounds \(V_{C_R}\), completing the
proof.
\end{proof}

One must use the same later list for every group on a given row.
The local version avoids all observations on the later row. In the
other direction, for a \emph{fixed} list \(S\) one can send the
comparison row to infinity. Put
\[
 \delta=|b_S-c|,\qquad P_S=H_S\delta^2,\qquad
 W_S=\lim_{A\to\infty} H_S|K(S,D_A)|.
\]
By Lemma~\ref{Rows-mean} all the ordinates on \(D_A\) tend uniformly
to \(c\). Hence
\[
 W_S=H_S\delta\{\rho_S((b_S+c)/2)+\delta/2\}.
\]
Bounding \(\rho_S\) as in Lemma~\ref{Rows-groups} gives
\begin{equation}\label{Rows-limitcost}
 P_S\le W_S\le P_S+\sqrt{P_S V_S},\qquad
 L_S(c)\le V_S+W_S\le\tfrac32 L_S(c).
\end{equation}
The limit is exact. A rate for it as \(S\) varies requires further
information.

\addtocontents{toc}{\protect\continuingrows}

\section{Rows of increasing length}\label{Rows-starts}

For each integer start \(M\ge3\), including those outside the
progression, put
\[
 u(x)=x(\log x)^{4/s},\qquad Y_M=\lfloor u(M)\rfloor,\qquad
 S_M=[M,Y_M].
\]
Here and below a closed integer interval is restricted to the fixed
progression. Omit empty initial rows. Abbreviate the mass, fit and
minimum of \(S_M\) by \(H_M,b_M,V_M\). Comparison of the progression
sum with the integral of \(a x^{s-1}/d\) gives
\begin{equation}\label{Rows-longmass}
 H_M\sim \frac{a}{sd}M^s(\log M)^4.
\end{equation}
Indeed the endpoint error is \(O(1+M^{s-1}+Y_M^{s-1})\) by
monotonicity and the lower endpoint contributes \(O(M^s)\).

I call a nonnegative quantity \(A_M\) subpower on a set of starts if
for every \(\epsilon>0\) there is a constant \(C_\epsilon\) such
that \(A_M\le C_\epsilon M^\epsilon\) for every sufficiently large
start in the set. Write \(v\) for the inverse of \(u\) on its
increasing tail. Substitution gives \(v(X)\sim X/(\log X)^{4/s}\).

\subsection{Counting the starts}

\begin{theorem}\OrbHeading\label{Rows-count}\ignorespaces
For \(s>0\) let \(G_\eta(X)\) count the starts \(3\le M\le X\)
with \(V_M\le M^\eta\). The following are equivalent.
\begin{enumerate}
\item \(V_M\) is subpower on all starts.
\item For every sufficiently small fixed \(\eta>0\) and all
sufficiently large \(X\),
\begin{equation}\label{Rows-counttest}
 G_\eta(X)\ge v(X)+X^{1-\eta}.
\end{equation}
\end{enumerate}
It suffices to require \eqref{Rows-counttest} along a sequence
\(\eta\downarrow0\).
\end{theorem}
\begin{proof}
In the first direction use \(\epsilon=\eta/2\). Then all sufficiently
large starts pass and \(G_\eta(X)=X+O_\eta(1)\). Both terms on the
right of \eqref{Rows-counttest} are \(o(X)\).

Conversely fix \(0<\eta<1\) with \eqref{Rows-counttest}. Take consecutive
successful starts \(M<N\). As \(v(N)-v(N-1)=O(1)\),
\[
 M\ge G_\eta(N-1)\ge v(N)+\tfrac12 N^{1-\eta}
\]
eventually. Thus \(u(M)-N\gg N^{1-\eta}\) and
\(N\ll M(\log M)^{4/s}\). Write \(I=S_M\cap S_N\).
If \(u(M)\ge 2N\), the upper half of the earlier row by index
already gives \(H_I\gg H_M\). Otherwise
\(H_I\gg N^{s-\eta}\) and \(H_M\ll N^s\). In either case
\[
 H_I(b_M-b_N)^2\le2(V_M+V_N),\qquad H_M/H_I\ll N^\eta .
\]
Every \(S_Q\) with \(M\le Q\le N\) lies in the union. Evaluate at
\(b_N\), so that the slope correction is charged to the earlier row.
This gives
\[
 V_Q\le V_M+V_N+H_M(b_M-b_N)^2\ll N^{2\eta}.
\]
The successful starts are unbounded by hypothesis. For a prescribed
\(\epsilon>0\) choose \(\eta<\epsilon/3\) in the sequence and absorb
the logarithmic factor in \(N\ll Q(\log Q)^{4/s}\).
\end{proof}

In particular a lower limit greater than one for
\(G_\eta(X)(\log X)^{4/s}/X\) suffices for arbitrarily small such
\(\eta\). No sharpness of this constant is asserted. For
\(\eta=1/(k+1)\), \(k\) a nonnegative integer, the same count
criterion holds if success means
\begin{equation}\label{Rows-exact}
 (1+V_M)^{k+1}\le M+2.
\end{equation}
The forward argument again uses a stricter exponent. In the reverse
argument \eqref{Rows-exact} implies \(V_M\ll M^\eta\).

\subsection{One successful row}

\begin{proposition}\OrbHeading\label{Rows-next}\ignorespaces
For fixed \(s>1\) and \(1\le k=|N-M|=o(M)\),
\begin{equation}\label{Rows-neighborhood}
 L_{S_N}(b_M)\ll V_M+k^5 M^{s-5}(\log M)^4 .
\end{equation}
For every \(s>0\) the following estimate also holds.
\begin{equation}\label{Rows-general}
 L_{S_N}(b_M)\ll V_M+(\log M)^6
                 \big(k^5 M^{s-5}+k^3 M^{-s-3}\big).
\end{equation}
\end{proposition}
\begin{proof}
Only one edge can add observations. Denote its old location by \(Y\)
and put \(L\) equal to the larger of \(d\) and the outward movement.
At the lower edge \(Y=M,\ L\ll k\). At the upper edge
\(Y=Y_M\asymp M(\log M)^{4/s}\), and
\[
 u'(x)=(\log x)^{4/s}\left(1+\frac4{s\log x}\right)
 \quad\Longrightarrow\quad L\ll k(\log M)^{4/s}.
\]
Both give \(L=o(Y)\). If no observation is added, restriction suffices.
Otherwise take two groups in the old row at inward distances
\([0,L)\) and \([2L,3L)\) from \(Y\). Both fit for large \(M\)
and each contains \(\asymp L/d\) samples. Minimize the absolute
residual at \(b_M\) in each group. The selected points \(i,j\) have
\[
 |z_i-b_M|+|z_j-b_M|\ll \sqrt{V_M/(L Y^{s-1})}.
\]
They are at least \(L\) apart. The span including any one new point
is at most \(4L\). For \(s>1\), Lemma~\ref{Rows-bend} bounds the
extrapolation error by \(O(L^2/Y^2)\). Square and sum over the new
mass \(O(LY^{s-1})\). The extra loss is \(O(V_M+L^5Y^{s-5})\).
At the upper edge \(L^5Y^{s-5}\ll k^5 M^{s-5}(\log M)^4\),
which proves \eqref{Rows-neighborhood}.

For \eqref{Rows-general}, extrapolate in \(w=1/(a x^s)\). The coefficients
are bounded as \(|dw/dx|\asymp Y^{-s-1}\). Every prime term is
affine in \(w\) except at the three possible corners. The corresponding
ranges contain \(O(1+LY^{s-1})\) integers and each term is Lipschitz
in \(w\) with constant \(\log p\). The total error per point is
\[
 \ll(\log Y)(L^2/Y^2+L/Y^{s+1}).
\]
The additional term after squaring and summing is
\(O((\log Y)^2 L^3Y^{-s-3})\), where
\(L^3Y^{-s-3}\ll k^3M^{-s-3}(\log M)^{-4}\) at the upper edge.
This proves the second estimate.
\end{proof}

On the cubic grid fix \(0<\eta\le1\). If \(V_M\le M^{\eta/2}\),
then every integer \(N\) with
\begin{equation}\label{Rows-run}
 |N-M|\le c_0 M^{(2+\eta)/5}(\log M)^{-4/5}
\end{equation}
satisfies \(V_N\le N^\eta\) and \(1+V_N\le(N+2)^\eta\) for a
sufficiently small \(c_0>0\) and all sufficiently large such \(M\).
Indeed the second term in \eqref{Rows-neighborhood} is at most
\(c_0^5 M^\eta\) before multiplication by the implied constant.
Arbitrarily late successes at the stricter exponent therefore give
\(\limsup_{X\to\infty}\log G_\eta(X)/\log X\ge(2+\eta)/5\).
This conclusion alone falls short of \eqref{Rows-counttest}.

\subsection{Two successful rows}

For \(M<N\) put \(I=S_M\cap S_N\), and let \(F\) consist of the
progression indices strictly between \(Y_M\) and \(N\), empty when
\(Y_M\ge N\). Empty lists here contribute zero loss. Let \(J_{MN}\)
denote the comparison \(J\) in \eqref{Rows-link} with \(S_M,S_N\) as
the two lists and put \(t=(H_M b_M+H_N b_N)/(H_M+H_N)\).
For \(M\le Q\le N\),
\begin{equation}\label{Rows-union}
 V_Q\le V_M+V_N+J_{MN}-L_I(t)+L_F(t).
\end{equation}
Indeed, at \(t\) the sum of the two outside losses equals
\(V_M+V_N+E\). Subtract the loss counted twice, add the uncovered
part and apply \(E\le J_{MN}\). Evaluating instead at \(b_N\)
gives the useful alternative
\begin{equation}\label{Rows-right}
 V_Q\le V_M+V_N+H_M |K(S_M,S_N)|+L_F(b_N).
\end{equation}

\begin{theorem}\OrbHeading\label{Rows-gaps}\ignorespaces
Take \(s=3\). Let \(\mathcal G\) be an unbounded set of starts whose
successive sufficiently large members \(M<N\) satisfy
\(N\le Y_M+Y_M^{2/5}\). The following are equivalent.
\begin{enumerate}
\item \(V_M\) is subpower on all starts.
\item On \(\mathcal G\) the minima are subpower, and \(J_{MN}\)
is subpower in \(M\) for successive pairs.
\end{enumerate}
If \(N\le\theta u(M)\) for a fixed \(0<\theta<1\) eventually, the
condition on \(J_{MN}\) may be dropped.
\end{theorem}
\begin{proof}
Suppose first the second assertion holds. If \(F\) is nonempty use
the upper edge argument of Proposition~\ref{Rows-next} with
\(Y=Y_M,\ L=\max(d,N-Y)\). This gives
\(L_F(b_M)\ll V_M+1\) since \(L^5Y^{-2}\ll1\).
Also \(H_F\ll Y^{2+2/5}\) and
\(h=H_MH_N/(H_M+H_N)\asymp H_M\asymp Y^3\).
Thus
\[
 L_F(t)\le2L_F(b_M)+2H_F(b_M-b_N)^2\ll V_M+1+J_{MN}.
\]
Use \eqref{Rows-union} and \(N\ll M(\log M)^{4/3}\). This proves the
all-start estimate. In the stated overlap case \(H_I\gg H_M\), so
the argument of Theorem~\ref{Rows-count} suffices directly.

Conversely the overlap of \(S_M,S_{2M}\) omits only \(O(M^3)\)
mass from \(S_M\). For any \(0<\epsilon<3\) the residual comparison
of Theorem~\ref{Rows-far} and \eqref{Rows-longmass} give
\[
 |b_M-b_{2M}|\ll_\epsilon M^{(\epsilon-3)/2}(\log M)^{-2}.
\]
The same bound holds for \(|b_M-c|\) by summation. Hence
\(L_{S_M}(c)\ll_\epsilon M^\epsilon\). Write
\(e_M=\sqrt{L_{S_M}(c)/H_M}\) and define \(e_N\) similarly.
Then \(|b_M-b_N|\le e_M+e_N\), and at the midpoint the sum of
the mean absolute residuals is at most \(2(e_M+e_N)\), by the
triangle inequality through \(c\). It follows that
\[
 J_{MN}\le4h(e_M^2+e_N^2)\le4(L_{S_M}(c)+L_{S_N}(c)).
\]
The spacing assumption again allows the bound in terms of \(M\).
\end{proof}

These arguments use the spacing or count hypotheses as written.
The fact that a set of starts is unbounded supplies neither one.

\section{Numerical examples}

Here $a=d=1$. In \sref{sec:prime} the fourth powers $m=6,7$ give
opposite signs at $c$. On the cubic grid at $m=24,25$ both
residuals at $c$ are positive. The fourth difference at $c$
vanishes, whereas
\[
 -17163.4646767\le10^{12}K(\{24\},\{25\})\le-17163.4646766 .
\]
This gives the example mentioned in the introduction.

For the cubic calculation on \(D_R\) I use spacing
\(\lfloor R^{1/4}\rfloor\) and the smaller threshold \(R^{-6}\).
These choices give the same asymptotic error allowance in the proof of
Theorem~\ref{Rows-mesh} for \(n=0\). The table gives enclosing intervals
for the full minimum and the local sum in \eqref{Rows-groupdef}.
\begin{center}
\small
\begin{tabular}{rrrrr}
\toprule
\(R\)& Samples & Groups & \(10^6 V_{D_R}\)& \(10^6 T\)\\
\midrule
16 &25&8& \([130.60280,130.60281]\)& \([167.69662,167.69663]\)\\
32 &49&16& \([143.30198,143.30199]\)& \([218.87981,218.87982]\)\\
64 &97&16& \([161.70592,161.70593]\)& \([205.61933,205.61934]\)\\
128&129&20& \([164.34874,164.34875]\)& \([194.62727,194.62728]\)\\
\bottomrule
\end{tabular}
\end{center}
At \(R=128\) I use 129 of the 384 ordinates and obtain
\(10^6V_{C_R}\in[165.27081,165.27082]\).

On the increasing cubic rows \(M=4,\ldots,100\) every \(V_M\)
is strictly between zero and one. Thus every row passes
\(V_M\le M^\eta\) for all \(\eta>0\). To use \eqref{Rows-exact}
I compare \((k+1)\log(1+V_M)\) with \(\log(M+2)\).
All 97 pass for \(k=14928\). The first failure is at \(M=12\) for
\(k=14929\). At \(k=20000\) there are 50 successes. Two pairs of
consecutive successes illustrate different uses of the comparison.
\begin{enumerate}
\item \(S_{33}=[33,175]\) and \(S_{59}=[59,384]\) share 117 indices.
The 25 starts between them all fail. Subtracting the shared loss in
\eqref{Rows-union} gives \(10^6V_Q<285.06\) for \(33\le Q\le59\).
The actual maximum in these units lies in
\([211.59371,211.59372]\) at \(Q=51\).
\item \(S_5=[5,9]\) and \(S_{16}=[16,62]\) leave \(m=10,\ldots,15\)
uncovered. Here \(10^6J_{5,16}\in[9.78075,9.78076]\), whereas
\(10^6L_F(b_{16})\in[105.04085,105.04086]\). The comparison of the
two outside rows alone fails to bound this term. With \(C=F\),
\(B=S_{16}\) and \(\tau=10^{-6}\), five group comparisons in
\eqref{Rows-groupest} give \(10^6 L_F(b_{16})<117.602\).
Equation~\eqref{Rows-right} gives \(10^6V_Q<343.174\) for \(5\le Q\le16\).
\end{enumerate}

I give the numerical checks in the directory
\texttt{checks/Rows}. The first two scripts are \texttt{QuaternionCheck.py}
and \texttt{check\_fourth\_gaps.py}. The third script,
\texttt{check\_frequency.py}, also uses PowerShell~7. The largest list has 4,220,261 primes
\(23<p\le479418769\) for which \(T^p-T\) vanishes modulo
\(T^3-T-1\) over \(\mathbb F_p\). I enclose logarithms by
range reduction and a positive series for \(2\operatorname{arctanh}\)
with a geometric tail. The frequency calculation uses outward integer
rounding at scale \(10^{36}\), sums both orders of the mixed terms
and checks the enclosed per-start values against \texttt{frequency.csv}.
These computations concern only the displayed finite ranges.

The calculation on ordinary unions is Proposition~\ref{prop:pool}.
The same weights give the chord of \Th{thm:chord}. For continuous
data in place of the sampled lists, \Th{thm:limit} identifies the
degree-four term with an integral over ordered pairs.
\endgroup

\section{Two intervals labelled by the identity}\label{twopair}
In \sref{Rows-starts} I used assumptions on the number and spacing
of the available rows. I now fix the split-prime tent and determine
the exponent of its minimum loss. This also proves the assertion
about a single sequence in \sref{startseq}.

Let $W$ be the splitting field of $x^3-x-1$. Write $\mathcal P$ for the primes where this cubic has three distinct roots, $0<\beta\le 1/10$, $r=e^{-\beta}$ and $c=\beta(1-r)/6$. Here $K$ is a fixed admissible cutoff, $K\ge 23$, and $W$
is the field. Taking $r=15/16$ and $K=23$ recovers \eqref{Rows-tent}. Define

\[
T_r(z)=\max(0,\min(z-r,1-rz)),\quad U(X)=\sum_{p>K,\ p\in\mathcal P}(\log p)T_r(X/p), 
\]\[
A(t)=e^{-t/2}(U(e^t)-ce^t).
\]

I determine the exponential growth rate of Liu's optimal Frobenius correlation constant \(C(T)\) in \cite[Theorem~12.2]{LiuA} from the completely split primes on one progression of sampling indices. My statistic is a minimum over a single real slope. I first calculate its growth, then give the comparison with \(C(T)\).

\subsection{Growth of the fitted loss and of the two signs}

Fix real $a,q>0$ and a residue class $m\equiv h\bmod d$ with integer $d\ge 1$. Put $X_m=am^q$ and use indices $S_M$ in that progression with $M\le m\le Y=M(\log M)^{4/q}$. Let

\[
V_M=\min_{b\in\mathbb R}\sum_{m\in S_M}\frac{(U(X_m)-bX_m)^2}{mX_m},\qquad
\alpha=\sup_{\zeta_W(\rho)=0,\ 0<\Re\rho<1}(\Re\rho-1/2).
\]

For either $f=A$ or $f(t)=8A(t)-\sqrt{8} A(t+\log8)$ put

\[
P_M=\sum_{m\in S_M}\frac{f(\log X_m)_+}{m},\quad
N_M=\sum_{m\in S_M}\frac{(-f(\log X_m))_+}{m},\quad J_M=\min(P_M,N_M).
\]

\begin{theorem}\OrbHeading\label{pairgrowth}\ignorespaces
Each of $P_M,N_M,J_M$ has logarithmic growth rate $q\alpha$. For $B_M$ equal to any of these quantities,

\[
\lim_{M\to\infty}\frac{\log(1+B_M)}{\log M}=q\alpha,\qquad
\lim_{M\to\infty}\frac{\log(1+V_M)}{\log M}=2q\alpha.
\]

Consequently, with the hypotheses and definition of $C(T)$ in \cite{LiuA}, $C(T)=o(T)$ for this field is equivalent to

\[
\forall\varepsilon>0\ \forall M_0\ \exists M\ge\max(3,M_0),\quad V_M\le M^\varepsilon .
\]

The same equivalence holds for each $B_M$. For the cubic progression $a=1,q=3,d=1$ the minimized sum has denominator $m^4$, and the logarithmic rate is $6\alpha$. The exponent of $C(T)$ is $\alpha$ with denominator $T$ in place of $\log M$. The zero-rate case uses Artin holomorphy for this particular extension and Liu's theorem. No assertion about a general sublinear bound follows from a zero exponential rate alone.

\end{theorem}
\subsection{The two-interval correlation}\label{intervalcorrelation}

I take two intervals of length $\beta$, starting at $0,t$ with $t>\beta$, both labeled by the identity. The heights $u,v e^{t/2}$ give energy $u^2+v^2$. I use Liu's admissible lists. The identity below does not require his conditional Corollary 9.1. Write $Q$ for his centered correlation and $E(t)$ for its value at $u=v=1$.

Only a forward overlap contributes. At $n=p^j$ it requires $\mathrm{Frob}_p^j=e$. With $X=e^t$ its integral at unit normalized heights equals

\[
e^{t/2}\int_{[t,t+\beta)\cap[\log n,\log n+\beta)}e^{-w}dw
=\frac{T_r(X/n)}{\sqrt X}
=\frac{H_\beta(t-\log n)}{\sqrt n},
\quad H_\beta(w)=e^{-|w|/2}(1-e^{-(\beta-|w|)_+}).
\]

Multiply the uncentered sum by $uv$ and subtract $c(u+ve^{-t/2})(u+ve^{t/2})$. Thus $Q=uvE(t)-c(u-v)^2$. For nonnegative heights the optimal positive quotient at this separation is $E(t)_+/2$, since $2uv\le u^2+v^2$ with equality for equal normalized heights. In particular

\[
E(t)=A(t)+R(t)-c(2+X^{-1/2}),\qquad
R(t)=\frac1{\sqrt X}\sum_{\substack{p>K,\ j\ge2\\ \mathrm{Frob}_p^j=e}}\log p\,T_r(X/p^j).
\]

Chebyshev's bound makes the squares cost $O(\sqrt X)$ before normalization and the higher powers together $O(X^{1/3}\log(2X))$. Hence $0\le R(t)\ll1$. At $r=15/16,\ K=23,\ X=6^4$ the split primes are $1231,1319$ and the transposition at $37$ contributes through $37^2$. The sum over completely split primes therefore omits the term at $37^2$. See \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/CylinderPair.lean}{energy and tent}.

\subsection{The sextic, the two quadratic forms and the tent}\label{pairsextic}

For $p>23$ the mapping of \sref{sec:prime} identifies roots
of $(t^3-3t)^2+23$ with the six orderings of the cubic roots
in the split case.

Let $A_0,A_1$ count integral representations by $x^2+xy+6y^2$ and $2x^2+xy+3y^2$ respectively. The \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/FullTurn.md}{splitting law} gives pairs $(4,0),(0,0),(0,2)$ for identity, transposition and three-cycle. Hence the split indicator is each of $A_0(p)/4$, $(A_0(p)-A_1(p))_+/4$ and the number of sextic roots divided by six. The first form also gives $4p=(2x+y)^2+23y^2$.

Writing $D(Y)=\sum_{p>K,\ p\in\mathcal P}\log p\,(Y/p-1)_+$, the three depths are

\[
U(X)=D(rX)-(1+r)D(X)+rD(X/r).
\]

The difference of representation counts returns after three doublings. The difference $(8U(X)-U(8X))/\sqrt X$ removes every linear centering term. This is $8A(t)-\sqrt{8} A(t+\log8)$. See \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/CylinderPairPaint.lean}{ellipse readings} and \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/CylinderPairTurn.lean}{one turn}.

\subsection{Measuring both signs and fitting a slope}

For central $\epsilon^3=0$ use a factor $1+\epsilon u$ per stroke. Multiply in order for $u,v,-u,-v$ with $u=x\mathbf i$ and $v=(\sqrt{3}y\mathbf j+|y|\mathbf k)/2$. Direct expansion gives the second coefficient

\[
-u^2-v^2+uv-vu=x^2+y^2-x|y|\mathbf j+\sqrt{3}xy\mathbf k .
\]

Since each rectangle closes, coefficients add. Rectangles $(\sqrt{w_m},\sqrt{w_m} f_m)$ give $-Q_j=P+N$ and $Q_k/\sqrt{3}=P-N$ at weights $w_m=1/m$. For the slope scan take instead $(\sqrt{w_m}x_m,\sqrt{w_m}y_m)$, $x_m=\sqrt{X_m}, y_m=U(X_m)/x_m$. With $D=\sum w_mx_m^2>0$ and $H=Q_k/\sqrt{3}$ I obtain

\[
b_*=H/D,\quad V=Q_{\rm re}-D-H^2/D,\qquad
L(b)=\sum w_m(y_m-bx_m)^2=V+D(b-b_*)^2.
\]

For $f_m=y_m-cx_m$ and $W_0=\sum w_m$,

\[
J^2/W_0\le V\le \sum w_m f_m^2 .
\]

In fact $b\le c$ leaves the positive part of the original residual bounded by $|y_m-bx_m|$. For $b\ge c$ use the negative part. Apply Cauchy–Schwarz at the minimum. The upper bound takes $b=c$.

At budget $B>0$ the surplus $\Delta=D(B-V)$ gives two boundary slopes $(H\pm\sqrt\Delta)/D$ for $\Delta>0$, one for $\Delta=0$ and none for $\Delta<0$. The residual vector of squared length $B$ rescales to the transverse radius in the Dottie construction. This is an exact test for one row. A uniform area bound over a whole region is a separate question. When pooling overlapping rows, add the two coefficients and subtract the intersection coefficient before computing the slope.

See \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/PaintBlock.lean}{the ordered product}, \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/QuaternionFit.lean}{slope and surplus}, \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/QuaternionPool.lean}{pooling}, \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/DottieBlock.lean}{the Dottie row} and \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/QuaternionSphere.lean}{the fixed pairs}.

\subsection{Proof of Theorem~\ref{pairgrowth}}\label{pairproof}

I specialize \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-lists/ShortWindows.md}{short windows} and the \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-lists/IntegerRuns.md}{earlier passage to a grid}. The ingredients about zeros are used to identify what the test measures. The \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/CylinderCell.md}{direct smoothing argument} has a different hypothesis and does not use a zero expansion.

\subsubsection*{The modes}\label{pairmodes}

Write $\chi(n)=(n/23)$ for the quadratic character and $\sigma$ for the standard representation of $S_3$. The identity
$\zeta_W(s)=\zeta(s)L(s,\chi)L(s,\sigma)^2$ uses the regular character. The standard representation is induced from a nontrivial character of the cyclic group of order three. Thus its Artin function is entire by abelian class field theory and induction \cite[\S2.1.2]{SerreLectures}. This also gives the holomorphy needed for the last appeal to \cite{LiuA}.

With $z=\rho-1/2$, Liu's equation (22) \cite[p.~45]{LiuA} applied at the identity, and the bounded correction above, give for $t\ge1$

\[
A(t)=-\frac16\sum_\rho W_\beta(z)e^{zt}+O(1),\qquad
W_\beta(z)=\prod_{\pm}\frac{1-e^{-\beta(1/2\pm z)}}{1/2\pm z}.
\]

Count nontrivial zeros with multiplicity. The multiplier has no zero in $|\Re z|<1/2$ and is $O_\beta((1+|\Im z|)^{-2})$ in the closed strip. The turn adds a factor $8-\sqrt{8}\,8^z$, also nonzero in the open strip. Group repeated exponents and put all terms with $\Re z\le0$ into the bounded remainder. The unit-height count $O_W(\log(2+|n|))$ of zeros \cite[p.~42]{LiuA} yields

\[
f(t)=\sum_{z\in\mathcal Z} a_z e^{zt}+O(1),\qquad
0<\Re z\le\alpha,\quad a_z\ne0,\qquad
\sum_{z\in\mathcal Z}|a_z|(1+|z|)^{1/2}<\infty.
\]

This holds on the whole real line since both sides without the remainder are bounded for $t\le1$. The set consists of distinct exponents. If $\alpha>0$, the supremum of their real parts is $\alpha$. If $\alpha=0$, the sum is empty.

\subsubsection*{A positive kernel and an isolating kernel}\label{pairkernel}

For $u_n=\pi n^2 e^{2v}$ take

\[
\begin{aligned}
k_0(v)&=e^{v/2}\sum_{n\ge1}(4u_n^2-6u_n)e^{-u_n},\\
k_1(v)&=2e^{3v/2}\sum_{n\ge1}n\chi(n)e^{-u_n/23},\\
k_2(v)&=e^{v/2}\eta(i e^v/\sqrt{23})\eta(i\sqrt{23}e^v).
\end{aligned}
\]

Here $\eta$ is Dedekind's eta function. For evenness use Jacobi inversion after applying $\partial_v^2-1/4$ to $e^{v/2}\sum_{n\ge1}e^{-u_n}$, the odd theta transformation with Gauss sum $i\sqrt{23}$, and $\eta(i/y)=\sqrt y\,\eta(iy)$ respectively. For $v\ge0$ every summand of $k_0$ is positive. For $k_1$ the first four character values are one. At $u=\pi e^{2v}/23$ the absolute tail from five relative to the first term is at most

\[
\int_4^\infty t e^{-u(t^2-1)}\,dt=e^{-15u}/(2u)<0.48,
\]

since the integrand decreases there. The eta product is positive. Use $\widehat k(z)=\int e^{-zv}k(v)\,dv$. Evenness permits the positive exponent as well. Mellin integration, first at $\Re s>1$ for $s=1/2+z$, gives respectively

\[
\frac{s(s-1)}2\pi^{-s/2}\Gamma(s/2)\zeta(s),\quad
(23/\pi)^{(s+1)/2}\Gamma((s+1)/2)L(s,\chi),\quad
(\sqrt{23}/(2\pi))^s\Gamma(s)L(s,\sigma).
\]

The last formula uses the weight-one form $\eta(\tau)\eta(23\tau)$ of this cubic \cite[Example~3.5.6]{ng}. The rapidly decreasing tails give continuation to all $z$. In particular the positive kernels rule out a growing real mode.

Let $g$ be the convolution of the three kernels normalized to mass one. Its transform vanishes on $\mathcal Z$. As $v\to+\infty$ the kernels are comparable to $\exp(a_iv-b_i e^{p_i v})$ with triples

\[
(9/2,\pi,2),\quad(3/2,\pi/23,2),\quad(1/2,2\pi/\sqrt{23},1).
\]

These follow from the leading terms. When $v=v_0+v_1+v_2$ at least one of $2|v_0|,2|v_1|,|v_2|$ is at least $|v|/2$. Keep half its decay and use boundedness and integrability for the rest. Thus $g(v)\ll\exp(-c_0 e^{|v|/2})$ with $c_0>0$.

At any fixed $z_*\in\mathcal Z$ divide out every zero there in each transform. A single division, for $\widehat k(z_*)=0$, replaces $k$ by

\[
h(v)=e^{z_*v}\int_{-\infty}^v e^{-z_*u}k(u)\,du
=-e^{z_*v}\int_v^\infty e^{-z_*u}k(u)\,du .
\]

Indeed $h'-z_*h=k$. If $|k|\ll k_i$ then $|h|\ll k_i$. For large positive $v$ use the right tail and

\[
k_i(v+w)/k_i(v)\ll\exp((a_i-b_i p_i e^{p_i v})w)\quad(w\ge0).
\]

Even after multiplication by $e^{|\Re z_*|w}$ its integral stays bounded. Reflect for the other tail and use strict positivity on compact sets. This justifies integration by parts and repeated division. Convolve the resulting three factors with the same normalization to get $h_*$. It satisfies $|h_*|\le C_*g$ and $\widehat h_*=\widehat g/(z-z_*)^\nu$ with the removable singularity filled, where $\nu$ is the order at $z_*$. It detects exactly that exponent among the selected modes, including when factors have a common zero.

\subsubsection*{Both signs on every progression}\label{pairboth}

The upper bound follows from $|f(t)|\ll1+e^{\alpha t}$ and $W_0\le1+\log(Y/M)$, using the upper bound on $V$ above. This also settles $\alpha=0$. Assume $\alpha>0$. By absolute convergence

\[
(g*f)(T)=O(1),\qquad
(h_* * f)(T)=a_{z_*}\widehat h_*(z_*)e^{z_*T}+O_{z_*}(1).
\]

By domination and $2(\pm f)_+=|f|\pm f$,

\[
2(g*(\pm f)_+)(T)\ge C_*^{-1}|(h_* * f)(T)|-O(1)\gg_{z_*}e^{(\Re z_*)T}
\]

for each sign and all sufficiently large $T$. Let $T,L$ be midpoint and half-length of the interval from $\log(a(2M)^q)$ to $\log(a(Y/2)^q)$. Then $T=q\log M+2\log\log M+\log a$ and $L=2\log\log M-q\log2$. Since $e^{L/2}\asymp_q T$, the discarded tails $|v|>L$ in either positive convolution are

\[
\ll e^{\alpha T}\int_{|v|>L}g(v)(1+e^{\alpha|v|})dv\ll e^{(\alpha-c_1)T}
\]

for some $c_1>0$ independent of the chosen mode. Fix arbitrarily small $0<\eta<\min(q\alpha/2,1/6)$, then choose $\Re z_*>\max(\alpha-c_1/2,\alpha-\eta/(2q))$. For each sign there is a point $u$ in the inner interval with signed reading at least $M^{q\alpha-\eta}$. This does not require a rightmost zero.

The half-moment summability gives $|f(u+w)-f(u)|\ll1+e^{\alpha u}|w|^{1/2}$ for $|w|\le1$, by bounding $|e^{zw}-1|\ll\min(1,|zw|)$. Since $e^{\alpha u}\ll M^{q\alpha}(\log M)^{4\alpha}$, each signed reading stays above half its threshold on $|w|\le M^{-6\eta}$ for large $M$. Writing $m_0=(e^u/a)^{1/q}$, the interval

\[
[m_0e^{-M^{-6\eta}/q},\,m_0 e^{M^{-6\eta}/q}]
\]

lies in $[M,Y]$ and contains $\gg_{q,d}M^{1-6\eta}$ members of the progression. Each has weight at least $1/Y$. Thus $J_M\gg M^{q\alpha-7\eta}(\log M)^{-4/q}$. Let $\eta$ tend to zero and apply $J_M^2/W_0\le V_M$ for $f=A$. This proves both limits. In particular a sequence of starting points on which $V_M\le M^{o(1)}$ forces the limit for $V_M$ to be zero. The same bound then holds at every sufficiently large start, with an arbitrary fixed positive exponent. The equivalence in \Th{pairgrowth} follows from \cite[Theorem~12.2 and Corollary~12.4]{LiuA} with the holomorphy established above.

\section{One finite prime sum and uniform dilation}\label{signedslice}
I use a difference of two translates of a positive function in
place of the tent. The difference has compact support. I first
show that one fixed progression suffices to control all the smooth
increments. I then use the preceding proof for the two signs.

Fix $\rho=e^\beta$ with $0<\beta\le1/10$. I take seven successive intervals of ratio $\rho$. At $\rho=16/15$ the entire prime range lies between $X$ and $(16/15)^7X=1.5710900031\ldots X$. Only first powers of primes enter the sum.

I first prove a sampling equivalence for bounded nonnegative prime weights satisfying a density hypothesis. For the completely split primes of $W$, the splitting field of $x^3-x-1$, I then determine the growth of the positive and negative parts on each sufficiently long row.

\subsection{A finite sum}

I use the function in \href{https://hexagonmath.org/pdf/2612.04369v1\#page=1223}{Liu's Lemma 115.A}, with the normalization of \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/CylinderCell.md\#one-fixed-width}{the smooth increment calculation}. Write

\[
F(y)=\begin{cases}
3y-\frac43y^2+\frac14y^3,&0<y\le1,\\
4-(\log y+25/12)/y,&y\ge1,
\end{cases}
\qquad Z(X)=\sum_p a(p)\frac{\log p}p F(X/p).
\]

Assume $0\le a(p)\le1$ and $\sum_{p\le z}a(p)\log p=\lambda z+o(z)$. The series converges absolutely since $F(y)=O(y)$ at zero. Let $E=(-1,-1,0,1,2,3)$, with multiplicities, and use

\[
P(z)=\prod_{a\in E}(z-\rho^a),\quad
W_7(z)=-(z-1)P(z)=\sum_{j=0}^7 c_jz^j,\qquad (Tg)(y)=g(\rho y).
\]

Apply the differences to the positive argument of $F$ before changing to the log coordinate. Set

\[
B(u)=-[P(T)F](e^{-u}),\quad
H(u)=B(u-\beta)-B(u)=\sum_{j=0}^7 c_j F(\rho^j e^{-u}).
\]

The finite sum is

\begin{equation}\label{slice:eq1}
D(X)=\sqrt X\sum_{X<p<\rho^7 X}a(p)\frac{\log p}p H(\log(p/X))
=\sqrt X[W_7(T)Z](X).
\end{equation}

For $p\ge\rho^7 X$ all eight terms use the polynomial branch. Its powers $1,2,3$ occur in $E$. For $p\le X$ all eight terms use the other branch. The roots $1,\rho^{-1},\rho^{-1}$ remove the constant and both terms of the form $y^{-1}(A+B\log y)$. The two branches agree at the boundary. This proves \eqref{slice:eq1} including strict endpoints. Lean checks the \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/LiuSlice.lean}{support} and \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/LiuSliceSeries.lean}{finite reduction}. Since $P(1)=0$, the difference annihilates any centering constant in $Z(\rho X)-Z(X)$.

\subsection{Samples on one progression and uniform dilation}

\begin{theorem}\OrbHeading\label{sliceinterpolation}\ignorespaces
Fix $a_0>0$, $0<s\le12$ and an integer $N\ge0$. The following estimates are equivalent, with the same $N$.

\begin{enumerate}
\item For every sufficiently large integer $m$, $|D(a_0 m^s)|\ll (1+\log m)^N$.
\item Uniformly for $X\ge1$ and $d\ge1$,

\begin{equation}\label{slice:eq2}
|Z(dX)-Z(X)-4\lambda\log d|\ll X^{-1/2}(1+\log X)^N.
\end{equation}
\end{enumerate}

\end{theorem}

The first estimate in \Th{sliceinterpolation} can be restricted to any one fixed infinite arithmetic progression, with constants allowed to depend on that progression. The continuous equivalence between \eqref{slice:eq1} and \eqref{slice:eq2} uses only the ordinary limiting behavior of fixed increments. The interpolation below gives the range $0<s\le12$. \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/LiuSliceBudget.lean}{Lean checks the continuous comparison} with explicit series and tail hypotheses. 

\subsubsection*{Reversing the differences}

Write $E_d(X)=Z(dX)-Z(X)-4\lambda\log d$. For each fixed $d\ge1$ this is bounded on $X>0$ and tends to zero at infinity. For the limit, rescale the prime measures in the density hypothesis, using

\[
\int_0^\infty (F(dy)-F(y))\,dy/y=4\log d.
\]

The integral follows by logarithmic translation and the limits $F(0+)=0$, $F(+\infty)=4$. On compact ratio intervals the rescaled measures converge against continuous functions by approximation with step functions. The tails on successive dyadic shells are bounded by $O_d((1+n)2^{-n})$ by Chebyshev and the two formulas for $F$. At zero $Z(X)=O(X)$, and on bounded intervals the series has a summable majorant. These facts do not prescribe a rate for the density limit.

Use
$V(X)=X^{-1/2}(4N+1+\max(0,\log X))^N$.
Then $V(dX)\le d^{-1/4}V(X)$ for $d\ge1$ by $1+t\le e^t$, and $V(X/\rho)\le\sqrt\rho V(X)$. On bounded functions $g$ tending to zero at infinity, each factor of $P(T)$ preserves and reflects the bound $O(V)$. Indeed if $(T-b)g=h$ then

\[
g(X)=-\sum_{k\ge0}b^{-k-1}h(\rho^k X)\quad(b\ge1),\qquad
g(X)=\sum_{k\ge1}b^{k-1}h(X/\rho^k)\quad(b=\rho^{-1}).
\]

The indicated tails vanish by the limit at infinity and by boundedness respectively. The majorants are geometric. All intermediate differences are bounded and vanish at infinity. The \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/LiuSliceBound.lean}{factor reversal} and \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/LiuSliceTransfer.lean}{uniform transfer} formalize these steps. The finite sum in \eqref{slice:eq1} vanishes for sufficiently small $X$, and is bounded on compact intervals. Thus a continuous estimate $|D(X)|\ll(1+\log X)^N$ for large $X$ implies $P(T)E_\rho=O(V)$ on all positive $X$ and then $E_\rho=O(V)$.

Finally $(T-1)E_d(X)=E_\rho(dX)-E_\rho(X)$ is $O(V(X))$ with a constant independent of $d$. Iterate the forward formula with $b=1$. Only the terminal limit is taken separately for each $d$. The resulting bound is uniform. Conversely apply the finite differences to \eqref{slice:eq2} at $d=\rho$ and use \eqref{slice:eq1}.

\subsubsection*{The primes in the interpolation error}

Let $X_0=a_0m^s$. For a progression of step $b$ put $v_i=(1+ib/m)^s$ for $0\le i\le5$. Thus $1=v_0<\cdots<v_5$, $h=v_5-1\asymp 1/m$ and the spacings are comparable to $h$. Interpolate

\[
J(v)=\sqrt v\,D(X_0 v)
\]

at these six nodes in the space spanned by $1,v,v^2,v^3,v^4,\log v$. This choice reproduces both branches of $vF(v/y)$ for every fixed $y>0$ as long as one branch applies on the whole interval. In particular the interpolation error vanishes for every prime for which the branch does not change.

For $1\le x\le v_1$ let $L_xg=g(x)-\sum_i l_i(x)g(v_i)$ denote the error. Cramer's rule gives $l_i(x)$ equal to the ordinary degree-five Lagrange weight times the ratio of two fifth divided differences of $\log$. In the numerator replace $v_i$ by $x$. The denominator uses the original nodes. This follows by factoring the Vandermonde determinant out of the determinant with last column $\log v$. For distinct nodes the divided difference equals $1/(5\xi^5)$ for some $\xi$ between them, by five applications of Rolle's theorem. Use continuity at the endpoints. Consequently $|l_i(x)|\ll1$ uniformly.

There is also an exact formula for the change of branch. If $F_-,F_+$ denote the displayed low and high expressions extended to positive arguments, then

\begin{equation}\label{slice:eq3}
G(y)=y(F_-(y)-F_+(y)),\qquad
G'(y)=\frac{(y-1)^4}{y},\qquad
5\theta G(y)=(y-1)^5,
\end{equation}

where $\theta$ lies between $1$ and $y$. Differentiate and use Cauchy's mean value theorem with $(y-1)^5$, taking $\theta=1$ at equality. This \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/LiuSliceEdge.lean}{identity is formalized}. Subtract the low expression across the entire interval and apply \eqref{slice:eq3} to the changed part. Thus for $R_x(y)=L_x[v\mapsto v F(v/y)]$,

\[
R_x(y)=0\quad(y\notin(1,v_5)),\qquad |R_x(y)|\ll h^5.
\]

In fact $R_x(y)>0$ for $1<x<v_1$ and $1<y<v_5$. Here is a proof of the sign. Denote by $I$ the six-node interpolant. The function $U(v)=v^5-I[v^5](v)$ has at most six zeros with multiplicity because $v^5 U^{(5)}(v)=120v^5-C$ has at most one. Its six prescribed zeros are simple, and it is positive at large $v$, so $U(x)<0$. Write $g(v)=vF(v/y)$ and suppose $R_x(y)\le0$. With $c=R_x(y)/U(x)\ge0$ the function $A=g-Ig-cU$ has seven distinct zeros. It is $C^4$ by \eqref{slice:eq3} and the smoothness on either side. Four applications of Rolle give at least three zeros of $A^{(4)}$. But off $y$,

\[
v^5 A^{(5)}(v)=C'-24y\,\mathbf1_{v>y}-120c v^5.
\]

If $c>0$ the right side is strictly decreasing, so $A^{(4)}$ increases then decreases, allowing also monotonicity throughout. It can have at most two zeros. The same holds at $c=0$ if neither constant branch vanishes. Otherwise $A^{(4)}$ is constant on one side and strictly monotone on the other. Three zeros force this constant to be zero. Repeating the argument for the lower derivatives using the zeros supplied by Rolle forces $A$ itself to vanish on that entire side and to be strictly monotone on the other. This contradicts the zeros at both endpoints.

Putting $y=p/(\rho^j X_0)$ gives the exact signed error

\begin{equation}\label{slice:eq4}
L_x J=\sqrt{X_0}\sum_{j=0}^7 c_j
\sum_{\rho^j X_0<p<\rho^j X_0 v_5}a(p)\frac{\log p}p
R_x\left(\frac{p}{\rho^j X_0}\right).
\end{equation}

Every inner sum has one sign. The coefficients alternate. The formula still counts correctly when the eight intervals overlap, since each occurrence has its own $j$.

For $s\ge2$ each of the eight intervals has logarithmic prime mass $\sum\log p\ll X_0/m$ by \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/CylinderMoments.md\#a-short-elementary-sieve-estimate}{the short elementary sieve estimate}. Constant dilations and fixed $a_0,b$ only change the implicit constant. Hence

\begin{equation}\label{slice:eq5}
|L_x J|\ll\sqrt{X_0}\,m^{-6}\ll m^{s/2-6}.
\end{equation}

For $0<s<2$ counting integers gives $O(m^{-5}(X_0/m+1)\log(2X_0)/\sqrt{X_0})$, which is bounded. Since the six interpolation coefficients stay bounded, the sample estimate passes to all sufficiently large $X$ through $s=12$, including $N=0$. This proves \Th{sliceinterpolation}.

\subsection{A positive window and its signed difference}\label{sliceplus}

Let $f(t)=F(e^t)$ and $\partial=d/dt$. I give a convolution formula for $B$. Put $k_a(v)=e^{a(\beta-v)}\mathbf1_{[0,\beta]}(v)$. Then

\begin{equation}\label{slice:eq6}
B(u)=24\bigl(k_{-1}*k_{-1}*k_0*k_1*k_2*k_3\bigr)(u).
\end{equation}

Indeed $f$ is $C^4$ by \eqref{slice:eq3}, its fourth derivative is locally absolutely continuous, and

\[
(\partial+1)^2(\partial-1)(\partial-2)(\partial-3)f(t)
=-24\mathbf1_{t>0}
\]

almost everywhere. The three positive roots kill the low branch, the repeated negative root kills $(A+Bt)e^{-t}$, and the constant term gives $4(-1)(-2)(-3)=-24$. Replace each of these five factors by

\[
g(t+\beta)-e^{a\beta}g(t)=\int_0^\beta k_a(v)(\partial-a)g(t+v)\,dv.
\]

After applying the remaining difference with $a=0$ and setting $t=-u$, the two indicators select precisely the slab $u-\beta<\sum_{i=1}^5 v_i\le u$ inside the five-dimensional box. The choice of endpoints has zero volume. This proves \eqref{slice:eq6} for every $u$. In particular $B$ is positive exactly on $(0,6\beta)$ and has mass $\beta A$, where

\[
A=4(1-\rho^{-1})^2(\rho-1)(\rho^2-1)(\rho^3-1)>0.
\]

The signed weight $H$ is negative first, positive last and has exactly one interior zero. To see this, for increasing pairs $x_1<x_2$ and $y_1<y_2$ the two-by-two determinant of $k_a(x_i-y_j)$ is nonnegative. If both off-diagonal entries are positive then so are the diagonal entries and the products are equal. The property is preserved by convolution, since expanding the determinant for a convolution gives the integral over $v_1<v_2$ of the product of the two determinants at the intermediate pair. Thus $B(u-\beta)/B(u)$ is nondecreasing on the overlap. It cannot equal one throughout an interval. On $\ell\beta<u<(\ell+1)\beta$ the coefficient of $e^{-u}$ in $H$ is

\[
3\sum_{j=0}^{\ell}c_j\rho^j
=-3\rho^{\ell+1}[z^\ell]\frac{W_7(z)}{z-\rho}\ne0
\qquad (0\le\ell\le6).
\]

The quotient has only positive roots, so every coefficient is nonzero. The other functions $1,e^{-2u},e^{-3u},e^u,ue^u$ are linearly independent together with $e^{-u}$. Continuity and the strict signs off the overlap finish the proof.

\subsubsection*{Folding the seven strips}

For $0\le v\le\beta$ put $B_j=B(v+j\beta)$ and $H_j=H(v+j\beta)$. At every fixed phase,

\begin{equation}\label{slice:eq7}
\sum_{j=0}^5 B_j=A,\qquad
\sum_{j=0}^6 H_j f_j=\sum_{j=0}^5 B_j(f_{j+1}-f_j).
\end{equation}

For the first identity, in \eqref{slice:eq6} integrate over the other five variables. The six translates of the $k_0$ factor tile the required range once almost everywhere. Equivalently, telescope the $T-1$ factor between the vanishing low expression and the constant high expression. For the second identity use $H_j=B_{j-1}-B_j$, with $B_{-1}=B_6=0$.

The Lean proof \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/LiuSlicePhase.lean}{telescopes the two identities} and proves nonnegativity using ordinary derivatives. Set $D_a g(x)=xg'(x)-ag(x)$ and $\Delta_a=T-\rho^a$. The \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/LiuSliceRamp.lean}{four derivatives} $D_3,D_2,D_1,D_{-1}$ applied in order to $-F$ give $g_4(x)=24\max(1-1/x,0)$ for $x>0$. Then $\Delta_{-1}g_4$ increases from zero to $24(1-\rho^{-1})$ on $[1/\rho,1]$ and is constant on each side. Thus $\Delta_0\Delta_{-1}g_4\ge0$. Since $D_a$ commutes with each $\Delta_b$ and $D_ag\ge0$ implies $\Delta_ag\ge0$ by \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/LiuSliceFlux.lean}{monotonicity of $x^{-a}g(x)$}, working backwards gives \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/LiuSliceConvex.lean}{nonnegative weights and bounds between the smallest and largest changes}.

Thus after dividing by $A$ the signed reading at that phase is a convex average of adjacent changes. Constant profiles disappear. The ramp $f_j=a+bj$ gives $b$ exactly. The normalization is independent of the phase and of $a$. At $\rho=16/15$ we have $A=22351/729000000$. For actual primes let $\mu_j$ put mass $a(p)\log p/p$ at $v=\log(p/X)-j\beta$ on the half-open strip $0\le v<\beta$. By linearity,

\begin{equation}\label{slice:eq8}
\frac{D(X)}{A\sqrt X}=\sum_{j=0}^5\int_{[0,\beta)} \frac{B(v+j\beta)}A\,d(\mu_{j+1}-\mu_j)(v).
\end{equation}

Any measure common to all seven strips cancels exactly, even if it is highly nonuniform in $v$. Different strips need not put mass at the same phases. That is where the arithmetic enters.

\subsubsection*{Finite checks}

I used \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/check_slice.py}{check\_slice.py} and \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/check_moment_rows.py}{check\_moment\_rows.py} to compare the principal form of discriminant $-23$ with the test $t^3-t-1\mid t^p-t$ over $\mathbb F_p$ for every prime $23<p\le24549$. Both give 444 primes. I also compared the differences with \eqref{slice:eq6} at 73 arguments. At $\rho=16/15$ the signed sums in \eqref{slice:eq1} have the following values. The columns count negative and positive prime contributions.

\begin{center}\begin{tabular}{@{}rrrr@{}}\toprule $X$ & Negative & Positive & $D(X)$ rounded\\\midrule
64 & 0 & 0 & 0 exactly\\
729 & 6 & 4 & $-6.91657937\cdot10^{-6}$\\
4096 & 19 & 22 & $-7.95367553\cdot10^{-7}$\\
15625 & 63 & 86 & $-2.53649992\cdot10^{-7}$\\\bottomrule\end{tabular}\end{center}

The finite sums use rational enclosures of logarithms by range reduction and a geometric bound for the discarded series. The comparison to eight separately evaluated sums is a decimal diagnostic. In a separate test of \eqref{slice:eq4}, take $X_0=4096$, $s=6$, $m=3000$, $b=1$ and $x=(1+1/(2m))^6$. Of 41 split primes in the union of the windows, four change branch. They are $4993,4999$ at $j=3$ and $5659,5683$ at $j=5$. The entire correction to $J$ is approximately $-9.18271006\cdot10^{-14}$. This example uses $a_0=4096/3000^6$.

\subsection{Growth on split primes}\label{splitgrowth}

\begin{theorem}\OrbHeading\label{slicegrowth}\ignorespaces
For the identity of $W$ take the split indicator above a fixed admissible cutoff $K\ge23$. Write $\alpha$ for the supremum of $\Re\nu-1/2$ over the nontrivial zeros of $\zeta_W$. Fix any $a_0,s>0$ and any one fixed infinite progression. Use its indices $M\le m\le M(\log M)^{4/s}$, denoted by $S_M$. For either sign,

\begin{equation}\label{slice:eq9}
\lim_{M\to\infty}\frac{\log(1+\max_{m\in S_M}(\pm D(a_0m^s))_+)}{\log M}
=\lim_{M\to\infty}\frac{\log(1+\sum_{m\in S_M}(\pm D(a_0m^s))_+/m)}{\log M}
=s\alpha .
\end{equation}

The minimum over the two signs has the same limit for each statistic. There is no restriction $s\le12$ here. This second argument uses the split field's explicit formula. It requires no assumption about the location of the zeros.

\end{theorem}

Here $\lambda=1/6$. Put $r=\rho^{-1}$ and $c=\lambda\beta(1-r)$. I use the centered tent $A_0(t)$ denoted by $A(t)$ in \hyperref[intervalcorrelation]{the two-interval proof}. Set
\[
 \kappa(u)=\begin{cases}6-8u+3u^2,&0<u\le1,\\ u^{-2},&u>1,\end{cases}
 \qquad \Phi(v)=e^{3v/2}\kappa(e^v),\qquad h=\Phi*A_0.
\]
Integration on the two pieces gives \(F(y)=\int_0^\infty\kappa(u)(1-u/y)_+\,du\). Combining the integrands at \(y/r,y,ry\) with coefficients \(1,-(1+r),r\) gives \(T_r(u/y)\). Since \(T_r(y)=yT_r(1/y)\), I obtain \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/hankel/CylinderCell.md\#two-identities-for-the-proof}{the convolution identity}

\[
h(t)=e^{t/2}\left([(T-1)(T-r)Z](e^t/\rho)-4c\right).
\]

For $S_\beta h(t)=h(t+\beta)$, the exact identity is

\[
D(e^t)=-\rho^{-1/2}\prod_{a\in\{-1,0,1,2,3\}}
(\rho^{-1/2}S_\beta-\rho^a)\,h(t+\beta).
\]

The extra factor at $a=0$ kills the constant inside the parentheses defining $h$. On a growing mode $e^{zt}$ of $A_0$ this multiplies the coefficient by

\[
-e^{(z-1/2)\beta}
\prod_{a\in\{-1,0,1,2,3\}}\left(e^{(z-1/2)\beta}-\rho^a\right)
\frac{24}{(1-w)(1+w)(2+w)(3+w)},\qquad w=\tfrac12-z .
\]

The rational factor is $\int\Phi(v)e^{-zv}dv$, obtained by integrating the two pieces. For $0<\Re z<1/2$ the modulus of $e^{(z-1/2)\beta}$ is strictly between $r$ and $1$. Every factor is nonzero. The multipliers stay bounded on the closed half-strip, and termwise convolution is justified by $\int|\Phi(v)|\max(1,e^{-v/2})\,dv<\infty$ and the absolute convergence in \hyperref[pairmodes]{the mode expansion}. The bounded remainder remains bounded, the half-moment sum stays finite, and the distinct growing exponents are unchanged.

The \hyperref[pairkernel]{positive and isolating kernels} depend on those exponents. Their proof for \hyperref[pairboth]{both signs on every progression} therefore applies with these new coefficients and gives \eqref{slice:eq9}, including the bounded case $\alpha=0$. For each fixed sign separately, on dyadic half-open rows $[M,2M)$ the corresponding statement is a limsup. A smaller limsup for that sign would contradict \eqref{slice:eq9} by covering a long row by $O(1+\log\log M)$ dyadic rows. The covering argument allows different short rows for the two signs. The claim about the smaller sign in \eqref{slice:eq9} concerns the long rows.

In this field the \hyperref[pairproof]{holomorphy argument and Liu's Theorem 12.2} identify $\alpha=0$ with $C(T)=o(T)$. Hence it suffices to bound the smaller signed statistic in \eqref{slice:eq9} by $M^\varepsilon$ at arbitrarily large starts for each $\varepsilon>0$. The preferred sign may change between starts.

The common part of the measures in \eqref{slice:eq8} cancels. To deduce the required estimate directly from the primes, one must still bound the remaining weighted differences on a sequence of rows, or bound the sum in \Th{sliceinterpolation} at every sufficiently large sample.

\begingroup
\newcommand{\ii}{\mathbf i}
\newcommand{\jj}{\mathbf j}
\newcommand{\kk}{\mathbf k}
\newcommand{\avg}[2]{\frac{1}{#1}\sum_{#2}}
\newcommand{\Mell}{\widehat P}

\section{The tent sum between consecutive powers}\label{partCells}

I again write $K=W$ for the splitting field and take the split
primes $p>23$. I use the tent $P$ and sum $U$ of \eqref{Rows-tent}.
The restriction $s\le4$ in \Th{Rows-mesh} concerns the mesh,
and $s\le12$ in \Th{sliceinterpolation} concerns interpolation of
the seven-interval sum. Here, as in \Th{slicegrowth}, I take any
fixed $s>0$. Put
\begin{equation}\label{Cells-tent}
 r=15/16,\qquad \beta=\log(1/r),\qquad
 c=\frac{\beta(1-r)}6,\qquad g(t)=e^{-t/2}U(e^t).
\end{equation}

In \cite[\S\S3.1, 3.4, 7.1]{Signed} I studied the same split
primes using values at individual powers and rows of increasing
logarithmic length. Here I use the integrals between consecutive
powers. The rows have fixed logarithmic length. I recover an exponent
from a limsup by taking a bilateral Laplace transform of a signed
difference. This proof uses no lower estimate on a long row.

\subsection{The cell means}

Fix \(s>0\) and let
\[
 t_m=s\log m,\quad I_m=[t_m,t_{m+1}],\quad
 \delta_m=s\log(1+1/m),\quad h=s\log 2,\quad A=2^{s/2}.
\]
For \(m\ge1\) use the two means
\begin{equation}\label{Cells-means}
 \bar x_m=\frac{2((m+1)^{s/2}-m^{s/2})}{\delta_m},\qquad
 \bar y_m=\frac{1}{\delta_m}\int_{I_m}g(t)\,dt .
\end{equation}
The first is the mean of \(e^{t/2}\). The second can also be
calculated by endpoint differences. Put
\[
 G_{a,b}(t)=2e^{-t/2}(ae^{t/2}-b)_+^2,\qquad x_+=\max(x,0).
\]
A primitive of \(e^{-t/2}P(e^t/p)\) is
\begin{equation}\label{Cells-primitive}
 G_{\sqrt{r/p},1}(t)-(1+r)G_{1/\sqrt p,1}(t)
                         +G_{1/\sqrt p,\sqrt r}(t).
\end{equation}
Indeed \(G'_{a,b}=e^{-t/2}(a^2 e^t-b^2)_+\) for \(a,b>0\).
The three terms give the successive changes of slope of \(P\).

For \(M=2^j\) put \(D_M=[M,4M)\cap\mathbb N\) and
\begin{equation}\label{Cells-definition}
 \begin{split}
 B_m&=\sum_{k=2m}^{4m-1}\delta_k\bar y_k
               -A\sum_{k=m}^{2m-1}\delta_k\bar y_k,\qquad
 Q_M=\frac1M\sum_{m=M}^{2M-1}|B_m|,\\
 L_M(b)&=\sum_{m\in D_M}\frac{(\bar y_m-b\bar x_m)^2}{m},
 \qquad V_M=\min_{b\in\R}L_M(b).
 \end{split}
\end{equation}
The width \(\delta_m\) multiplies the mean in the integral. The
squared loss uses \(1/m\). At \(s=6\) the multiplier \(A\) is eight.

For nonnegative numbers \(C_M\) on the dyadic starts write
\[
 \lambda(C)=\limsup_{j\to\infty}
     \frac{\log(1+C_{2^j})}{j\log2},\qquad
 \alpha=\sup_{\substack{\zeta_K(\rho)=0\\0<\Re\rho<1}}
             (\Re\rho-1/2).
\]
The functional equation gives \(0\le\alpha\le1/2\).
All constants below may depend on \(s\) and the fixed field.

\begin{theorem}\OrbHeading\label{Cells-main}\ignorespaces
For every fixed \(s>0\),
\[
 \lambda(Q)=s\alpha,\qquad \lambda(V)=2s\alpha .
\]
More precisely,
\(Q_M\ll M^{s\alpha}\) and \(V_M\le L_M(c)\ll M^{2s\alpha}\).
\end{theorem}

The first formula holds with the maximum in place of the mean in
\eqref{Cells-definition}. In \S\ref{Cells-few} I reduce the number of translates
in the mean. In \S\ref{Cells-prefix} I apply the same argument to signed
prefixes of the cell integrals. The estimates in Theorem~\ref{Cells-main}
are in terms of the unknown \(\alpha\). The lower bounds implicit
in the two equalities apply to a limsup over dyadic starts.

\section{The Mellin transform of the tent}

I record the analytic facts needed in both directions. Write \(w\)
for a complex variable and put
\[
 D(w)=\sum_{p\in\mathcal P}(\log p)p^{-w},\qquad \Re w>1.
\]
Two integrations on the linear pieces of the tent give
\begin{equation}\label{Cells-Mellin}
 \Mell(w)=\int_0^\infty P(v)v^{-w-1}\,dv
       =\frac{(1-r^w)(1-r^{1-w})}{w(1-w)}.
\end{equation}
The singularities at \(0,1\) are removable and \(\Mell(1)=6c\).

\begin{lemma}\OrbHeading\label{Cells-upper}\ignorespaces
There is a function \(E\) holomorphic for \(\Re w>1/2\) such that
\begin{equation}\label{Cells-Euler}
 -\frac{\zeta_K'}{\zeta_K}(w)=6D(w)+E(w),\qquad \Re w>1 .
\end{equation}
For \(X\ge1\),
\begin{equation}\label{Cells-point}
 |U(X)-cX|\ll X^{1/2+\alpha}.
\end{equation}
\end{lemma}
\begin{proof}
The polynomial is irreducible by the rational root test and has
discriminant \(-23\). Its Galois group is \(S_3\). At \(p>23\)
the identity Frobenius is characterized by the three distinct roots
modulo \(p\). In the Euler expansion the coefficient of a first
power \(p>23\) is \(6\log p\) for \(p\in\mathcal P\) and zero otherwise.
The coefficient of each higher power \(p^k\) is bounded by
\(6\log p\) in absolute value. Those terms converge absolutely for
\(\Re w>1/2\), as do the terms of the finitely many omitted primes.
This proves \eqref{Cells-Euler}.

For clarity I give the contour argument for the upper estimate.
Denote the coefficients on the left of \eqref{Cells-Euler} by \(\Lambda_K(n)\).
Since \(\Mell(w)\ll(1+|\Im w|)^{-2}\) in any fixed vertical strip,
Mellin inversion gives
\[
 \sum_n\Lambda_K(n)P(X/n)=
 \frac1{2\pi i}\int_{2-i\infty}^{2+i\infty}
 -\frac{\zeta_K'}{\zeta_K}(w)\Mell(w)X^w\,dw
\]
with absolute convergence. I move the line to \(\Re w=-1/4\).

I use the Euler expansion, functional equation and order-one
Hadamard product in \cite[\S2, (2.1)--(2.6)]{GM}. Their logarithmic
derivative formula at \(2+it\), Stirling's formula and absolute
convergence of the Euler expansion give
\[
 \sum_{\rho=\sigma_\rho+i\gamma}
        \frac1{1+(t-\gamma)^2}\ll\log(2+|t|),
\]
since \(1<2-\sigma_\rho<2\). In the difference of the two completed
logarithmic derivatives at \(w=\sigma+it\) and \(2+it\), the constant
and the \(1/\rho\) terms cancel. For \(-1/4\le\sigma\le2\) and
distance at least \(d\le1\) from the zeros, the difference contributed
by one zero is \(O(d^{-1}/(1+(t-\gamma)^2))\). For large \(|t|\)
the gamma and rational terms contribute \(O(\log(2+|t|))\).
The new vertical line permits \(d=1/4\). For each large integer
\(n\), only \(O(\log n)\) ordinates occur in \([n-1,n+2]\).
Deleting intervals of radius a sufficiently small constant times
\(1/\log n\) about them leaves a height in \([n,n+1]\). At this
height and its negative the horizontal integrals tend to zero.
The integral on the new line is \(O(X^{-1/4})\).

The residue at one is \(X\Mell(1)\) and the contribution at zero
is \(O(1)\). Counting nontrivial zeros with multiplicity gives
\[
 \sum_n\Lambda_K(n)P(X/n)=X\Mell(1)
                         -\sum_\rho\Mell(\rho)X^\rho+O(1).
\]
The weights in the zero sum are absolutely summable by the preceding
bound. The higher prime powers contribute
\[
 \ll\sum_{2\le k\le\log_2(X/r)}
            \vartheta((X/r)^{1/k})\ll\sqrt X,
 \qquad \vartheta(y)=\sum_{p\le y}\log p,
\]
by Chebyshev's estimate, separating \(k=2\). The omitted first powers
cost \(O(1)\). Divide by six to get \eqref{Cells-point}.
\end{proof}

\section{The signed difference}

Let
\[
 \mathcal I_h g(t)=\int_0^h g(t+u)\,du,\qquad
 B(t)=\mathcal I_h g(t+h)-A\mathcal I_h g(t).
\]
Thus \(B(t_m)=B_m\). Since \(e^{h/2}=A\), the function \(b e^{t/2}\)
contributes zero for every \(b\). In particular in \eqref{Cells-definition}
one can replace \(\bar y_k\) by \(\bar y_k-b\bar x_k\) at one common
slope.

\begin{lemma}\OrbHeading\label{Cells-overlap}\ignorespaces
For every dyadic start,
\begin{equation}\label{Cells-maximum}
 Q_M\le\max_{M\le m<2M}|B_m|\ll\sqrt{V_M+V_{2M}}.
\end{equation}
\end{lemma}
\begin{proof}
Let \(b_M\) minimize \(L_M\). The mass \(\sum \bar x_k^2/k\)
is comparable to \(M^s\) on either of the two rows \(D_M,D_{2M}\)
and on their intersection \([2M,4M)\), since \(\bar x_k\asymp k^{s/2}\).
Subtract the two residuals on the intersection to obtain
\(M^s(b_M-b_{2M})^2\ll V_M+V_{2M}\). Completing the square gives
\(L_{2M}(b_M)\ll V_M+V_{2M}\). All cells in every \(B_m\) in the
maximum belong to \([M,8M)\). Use the common slope \(b_M\) and
Cauchy--Schwarz with \(\sum_{M\le k<8M} k\delta_k^2\ll1\).
\end{proof}

\subsection{The integral between samples}

Write
\[
 F(t)=g(t)-c e^{t/2},\qquad
 J_M=\int_{t_M}^{t_{2M}}|B(t)|\,dt .
\]
Lemma~\ref{Cells-upper} gives \(|F(t)|\ll e^{\alpha t}\) for \(t\ge0\).
The same cancellation applies after differentiating the moving
integrals. Thus
\begin{equation}\label{Cells-derivative}
 B'(t)=F(t+2h)-(1+A)F(t+h)+AF(t).
\end{equation}
For \(t_M\le t\le t_{2M}\) this gives
\(|B(t)|+|B'(t)|\ll M^{s\alpha}\). Integrating from the left
endpoint of each cell of length \(\asymp1/M\), I obtain
\begin{equation}\label{Cells-sample}
 J_M\ll Q_M+M^{s\alpha-1}.
\end{equation}
The exponent of the last term is strictly less than the exponent I
seek. This strict inequality lets me use every fixed \(s>0\).

\begin{lemma}\OrbHeading\label{Cells-poles}\ignorespaces
One has \(\lambda(J)=s\alpha\).
\end{lemma}
\begin{proof}
The upper bound has just been proved. The function \(B\) vanishes
on a left half-line because \(g\) does. Hence
\[
 \mathcal B(z)=\int_{\R} e^{-zt} B(t)\,dt
\]
is holomorphic for \(\Re z>\lambda(J)/s\). Indeed on the positive
dyadic intervals the absolute integral is at most
\(M^{-s\Re z}J_M\), with a locally uniform geometric majorant in
that half-plane.

For \(\Re z>1/2\), put \(w=z+1/2\). Absolute convergence permits a
change of variable in each prime integral and in each translation.
It gives
\begin{equation}\label{Cells-bilateral}
 \mathcal B(z)=(e^{hz}-A)\frac{e^{hz}-1}{z}\Mell(w)D(w).
\end{equation}
In \(0<\Re z<1/2\), one has \(1<|e^{hz}|<A\) and
\(1/2<\Re w<1\), so all factors preceding \(D(w)\) are nonzero.
By \eqref{Cells-Euler} the right side continues meromorphically to
\(\Re z>0\). Every nontrivial zero \(\rho\) with
\(\Re\rho>1/2+\lambda(J)/s\) would give a pole at
\(z=\rho-1/2\) in the region of holomorphy. This proves
\(s\alpha\le\lambda(J)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Cells-main}]
The centered cell mean \(\bar y_m-c\bar x_m\) is the mean of \(F\)
on \(I_m\), so \(V_M\le L_M(c)\ll M^{2s\alpha}\).
Equations \eqref{Cells-maximum} and \eqref{Cells-sample} now give
\[
 s\alpha=\lambda(J)\le\max(\lambda(Q),s\alpha-1)
 \quad\text{and}\quad \lambda(Q)\le\tfrac12\lambda(V)\le s\alpha.
\]
The term \(s\alpha-1\) drops out. This also proves the formula for
the maximum in \eqref{Cells-maximum}.
\end{proof}

For comparison, the fixed-field prime ideal theorem
\cite[Theorem~3.1]{SerreLectures} yields, for some \(a>0\),
\[
 Q_M\ll M^{s/2}e^{-a\sqrt{\log M}},\qquad
 V_M\ll M^s e^{-a\sqrt{\log M}} .
\]
Indeed, degree at least two contributes \(O(\sqrt X)\) prime ideals
of norm at most \(X\), and the split primes give six of degree one
each apart from finitely many exceptions. Partial summation first
with \(\log p\) and then with the bounded variation weight \(P(X/p)\)
gives \(U(X)=cX+O(Xe^{-a'\sqrt{\log X}})\) for some \(a'>0\).
Average at the center as above.

\section{Fewer translates}\label{Cells-few}

A translate of \(B\) at an arbitrary \(t\) can cut a cell at \(t\),
\(t+h\) or \(t+2h\). To use only the means I put
\[
 g_*(u)=\frac{\bar y_k}{\bar x_k}e^{u/2}\quad(t_k\le u<t_{k+1}),
 \qquad B_*(t)=\mathcal I_hg_*(t+h)-A\mathcal I_hg_*(t).
\]
The integral of \(g_*\) over a whole cell agrees with that of \(g\).
This choice reproduces \(b e^{u/2}\) on every part of a cell.

\begin{theorem}\OrbHeading\label{Cells-sparse}\ignorespaces
Fix \(\epsilon>0\). Divide \([t_M,t_{2M}]\) into
\(n_M=\lceil M^\epsilon\rceil\) equal subintervals and choose one
point \(u_l\) from each. For
\[
 Q_M^*=\frac1{n_M}\sum_{l=1}^{n_M}|B_*(u_l)|
\]
one has \(\lambda(Q^*)=s\alpha\), uniformly in the sense that
every such sequence of choices gives the same exponent.
\end{theorem}
\begin{proof}
On a cell in \([t_M,t_{8M}]\) the difference
\(g_*(u)-c e^{u/2}\) equals
\((\bar y_k-c\bar x_k)e^{u/2}/\bar x_k\), of size \(O(M^{s\alpha})\)
by \eqref{Cells-point}. Thus \(|g-g_*|\ll M^{s\alpha}\) there.
Only the parts of the at most three cut cells contribute to
\(B-B_*\). Their widths are \(O(M^{-1})\). It follows that
\[
 \sup_{t_M\le t\le t_{2M}}|B(t)-B_*(t)|\ll M^{s\alpha-1}.
\]
Using \eqref{Cells-derivative} on the subintervals gives
\[
 \left|J_M-hQ_M^*\right|
 \ll M^{s\alpha-1}+M^{s\alpha}/n_M.
\]
Both exponents on the right are strictly below \(s\alpha\).
Lemma~\ref{Cells-poles} proves the result.
\end{proof}

This theorem counts evaluations of translated differences. Their
calculation can use all the means on \(M\le k<8M\). I make no
corresponding reduction in the number of cell means.

\subsection{An absolute remainder at the sixth powers}

The use of \(\alpha\) in \eqref{Cells-sample} can be avoided at the sixth
powers. Here the integrated interpolation error is bounded even
before estimating \(Q_M\).

\begin{proposition}\OrbHeading\label{Cells-six}\ignorespaces
For \(0<s\le6\),
\[
 J_M\ll Q_M+Q_{2M}+M^{s/2-3}.
\]
\end{proposition}
\begin{proof}
On any fixed enlargement of \([t_M,t_{2M}]\) the variation of the
right derivative of \(g\) is \(O(M^{s/2})\). Each contributing
prime has size comparable to \(M^s\). Its three possible corners
give jumps of size \(O(M^{-s/2}\log p)\) and the integral of the
absolute second derivative off the corners has the same bound.
Sum by Chebyshev's estimate. The derivative formula
\eqref{Cells-derivative}, equally valid with \(g\) in place of \(F\),
therefore gives \(\operatorname{Var} B''_+\ll M^{s/2}\) on the
enlarged interval, where \(B''_+\) denotes the right derivative of
\(B'\).

On \(I_m\) interpolate \(B\) at \(t_m,t_{m+1},t_{m+2}\) by a
quadratic. Subtract first its Taylor polynomial using
\(B(t_m), B'(t_m), B''_+(t_m)\). Two integrations bound the
remainder on both cells by
\[
 O\left(M^{-2}\operatorname{Var}_{[t_m,t_{m+2}]}B''_+\right).
\]
The interpolation operator reproduces the polynomial and has
bounded norm since adjacent spacings are comparable. This gives
the same bound for the interpolation error. Integration costs a
further \(O(M^{-1})\), and each point belongs to at most three
of the interpolation intervals. Thus the total error is
\(O(M^{s/2-3})\). The integrals of the absolute interpolants are
bounded by \(O(1/M)\) times the sum of their absolute node values.
The two possible extra nodes \(2M,2M+1\) belong to the next
dyadic block. The stated estimate follows.
\end{proof}

\subsection{Repeated integration}

For the sixth powers there is also a way to keep a bounded remainder
while reducing the number of translates. Fix an integer \(l\ge2\) and
put
\[
 B_l(t)=\mathcal I_h^l g(t+h)-8\mathcal I_h^l g(t),\qquad
 n=\max(l+1,\lceil M^{3/(l+2)}\rceil).
\]
Take the \(n+1\) equally spaced points \(u_i\) of
\([t_M,t_{2M}]\), including the two ends. In each cell replace \(g\)
by the line through the two means \(\bar y_k,\bar y_{k+1}\)
at the midpoints of \(I_k,I_{k+1}\). Use that line only on \(I_k\).
Let \(\widetilde B_l\) be calculated with this replacement, and put
\(\widetilde Q_M=(n+1)^{-1}\sum_{i=0}^n|\widetilde B_l(u_i)|\).

\begin{proposition}
For \(s=6\) and fixed \(l\ge2\),
\[
 \int_{t_M}^{t_{2M}}|B_l(t)|\,dt\ll_l1+\widetilde Q_M,\qquad
 \lambda(\widetilde Q)=6\alpha .
\]
\end{proposition}
\begin{proof}
Differentiating \(l\) times gives finite differences of
\(g(t+h)-8g(t)\). One further right derivative has variation
\(O_l(M^3)\) by the argument of Proposition~\ref{Cells-six}. On each
subinterval interpolate through \(l+2\) consecutive nodes including
its ends, shifting the group of nodes inside the interval at either
boundary. Subtract the Taylor polynomial of degree \(l+1\) at the
first node, using the right derivative for its last coefficient.
Integrating the variation bound \(l+1\) times on the corresponding
span bounds the error by \(O_l(n^{-l-1})\) times that local variation.
The interpolation operator has bounded norm for these equally spaced
nodes. After integration and summation the total error is
\(O_l(n^{-l-2}M^3)=O_l(1)\) by bounded overlap. The absolute
integrals of the interpolants are bounded by a constant times the
mean of the absolute node values.

The replacement line has exactly the integral of \(g\) on \(I_k\).
Because this construction reproduces affine functions, subtracting
the tangent at the left endpoint shows that its uniform error on
\(I_k\) is
\(O(\delta_k\operatorname{Var}_{I_k\cup I_{k+1}}g'_+)\).
The kernel of the \(l\)-fold integral is the \(l\)-fold convolution
of an interval indicator. For \(l\ge2\) it is Lipschitz, as is
seen first for the triangular kernel and then by integration.
Subtract its value at the left endpoint of each cell. The error
on that cell is now
\(O_l(\delta_k^3\operatorname{Var}_{I_k\cup I_{k+1}}g'_+)\).
Summing on the fixed enlargement of \([t_M,t_{2M}]\) costs
\(O_l(M^{-3}M^3)=O_l(1)\) at each node. This proves the integral
estimate.

The exact translated difference still cancels \(c e^{t/2}\).
Thus \(\widetilde Q_M\ll_l1+M^{6\alpha}\). The transform of \(B_l\)
in \eqref{Cells-bilateral} replaces \((e^{hz}-1)/z\) by its \(l\)-th
power, with no new zero in \(0<\Re z<1/2\). Lemma~\ref{Cells-poles}
applied to this difference gives the reverse inequality for
the exponent by the integral estimate just proved.
\end{proof}

\section{Signed prefixes}\label{Cells-prefix}

The signed difference also gives a short proof for a different
normalization of the integrals. It suffices to keep one coordinate.
I include the others because they allow a calculation inside a
single cell in Section~\ref{Cells-cross}.

Put \(x_m=m^s,\ Y=e^u,\ v=x_m/Y\) on \(I_m\). For a real slope
\(b\) write
\[
 G_{m,b}(u)=\frac{U(Y)-bY}{\sqrt{x_m}},\qquad
 C_{m,k}(b)=\int_{I_m} v^k G_{m,b}(u)\,du .
\]
Choose any subset \(\mathcal J\subseteq\{0,2,3,4\}\) containing \(0\), and set
\begin{equation}\label{Cells-budget}
 P_M(\mathcal J)=\min_{b\in\R}\,
    \max_{M\le n\le4M}
    \left\|\left(\sum_{m=M}^{n-1} C_{m,k}(b)\right)_{k\in\mathcal J}\right\|_2 .
\end{equation}
There is one slope for the entire row. The minimum exists by
continuity and growth of the full zeroth coordinate as \(|b|\to\infty\).

\begin{corollary}\OrbHeading\label{Cells-prefixexp}\ignorespaces
For every fixed \(s>0\), \(\lambda(P(\mathcal J))=s\alpha\).
\end{corollary}
\begin{proof}
Write \(P_M=P_M(\mathcal J)\). At the center \(c\),
\(G_{m,c}(u)=e^{(u-t_m)/2}F(u)\). Thus \(P_M\ll M^{s\alpha}\)
by absolute summation at that slope. Let \(b\) and \(b'\) minimize
\eqref{Cells-budget} on \(D_M,D_{2M}\). The mass of the zeroth coordinate
is
\[
 \mu_m=\frac{x_{m+1}-x_m}{\sqrt{x_m}}\asymp m^{s/2-1}.
\]
Comparing the full zeroth coordinate at \(b,c\) gives
\(|b-c|M^{s/2}\ll M^{s\alpha}\). On \([2M,4M)\) comparison at the
two minimizers yields
\[
 |b-b'|M^{s/2}\ll P_M+P_{2M},
\]
since a consecutive sum is a difference of two prefixes. Changing
the slope on the second row to \(b\) therefore bounds every
consecutive zeroth sum on \([M,8M)\) by \(O(P_M+P_{2M})\),
splitting at \(4M\) if necessary.

Finally,
\[
 \delta_k(\bar y_k-b\bar x_k)
      =\int_{I_k} e^{-(u-t_k)/2}G_{k,b}(u)\,du .
\]
On \([M,8M)\) the integrand factor \(e^{-(u-t_k)/2}\) differs from
one by \(O(M^{-1})\), and \(G_{k,b}=O(M^{s\alpha})\) by the bound
on \(|b-c|\). The total width is bounded. Use the common slope in
\(B_m\) to obtain
\[
 Q_M\ll P_M+P_{2M}+M^{s\alpha-1}.
\]
Theorem~\ref{Cells-main} gives \(s\alpha\le\lambda(P(\mathcal J))\) as required.
\end{proof}

The exponent is unchanged for the maximum norm on the retained
coordinates, by equivalence of the two norms in dimension at most four.
This proof concerns dyadic rows of ratio four. It uses neither
a choice of good starts on longer rows nor a sign change theorem
for a prime sum.

\section{Fourth-degree comparisons}

For completeness I give the finite comparison that converts
Theorem~\ref{Cells-main} to a fourth-degree statement. In this section
write \(z_m=\bar y_m/\bar x_m,\ h_m=\bar x_m^2/m\).
For a nonempty list \(S\) put
\[
 H_S=\sum_{m\in S}h_m,\qquad
 b_S=\frac{\sum_{m\in S}h_m z_m}{H_S},\qquad
 \rho_S(t)=\frac{\sum_{m\in S}h_m|z_m-t|}{H_S}.
\]
For one observation let \(x=\sqrt{h_m}\), \(y=x(z_m-t)\).
Take the four pure quaternion steps
\[
 p=x\ii,\qquad q=(\sqrt3\,y\jj+|y|\kk)/2,\qquad -p,\qquad -q .
\]
In the product of \(1+\xi w\) over the steps \(w\), the coefficient
of \(\xi\) vanishes. The vector part of the quadratic coefficient is
\(-x|y|\jj+\sqrt3\,xy\kk\) as in \cite[\S7.2]{Signed}.

For two lists \(S,D\) form the two orders \(SD,DS\) of the complete
rectangles and subtract in that order. The fourth difference is
the commutator of the quadratic coefficients since the linear terms
vanish. The two vector parts on \(S,D\) are
\(-H_S\rho_S(t)\jj+\sqrt3 H_S(b_S-t)\kk\) and its counterpart on
\(D\). Thus the \(\ii\)-coordinate at \(t=(b_S+b_D)/2\), divided
by \(\sqrt3 H_SH_D\), equals
\[
 K(S,D)=(b_S-b_D)(\rho_S(t)+\rho_D(t)).
\]
Keep each observation once in each list containing it, including
when \(S\subseteq D\).

Take \(D=D_M\). For \(\tau_M>0\) group the indices with
\(|z_m-b_D|\ge\tau_M\) by sign of \(z_m-b_D\) and by magnitude in
\([2^k\tau_M,2^{k+1}\tau_M)\), \(k\ge0\). Define
\(T_M=\sum_S H_S|K(S,D)|\) over nonempty groups. The reference
list still contains the entire row.

\begin{corollary}
If \(0<\tau_M\ll M^{-s/2}\), then \(\lambda(T)=2s\alpha\).
\end{corollary}
\begin{proof}
Put \(d=|b_S-b_D|\). On a group with magnitudes in \([a,2a)\)
every magnitude is at least \(d/2\), so \(\rho_S(t)=d/2\).
Also \(d/2\le\rho_D(t)\le d/2+\sqrt{V_M/H_D}\).
The mean square magnitude on \(S\) lies between \(d^2\) and
\(3ad-2a^2\le9d^2/8\), by averaging \(x^2\le3ax-2a^2\)
on \([a,2a]\). Consequently
\begin{equation}\label{Cells-fourth}
 T_M\le2V_M,\qquad V_M\le\tfrac98 T_M+H_D\tau_M^2 .
\end{equation}
For the first inequality use Cauchy--Schwarz on \(\sum_S H_S d\).
For the second, the omitted magnitudes contribute at most the last
term, which is \(O(1)\) by \(H_D\asymp M^s\). Apply Theorem~\ref{Cells-main}.
\end{proof}

\section{The first 31 cells at the sixth powers}

I computed the two means on \(I_1,\ldots,I_{31}\) at \(s=6\).
The prime list contains 9,638,382 primes \(23<p\le1\,145\,324\,612\),
enough for \(32^6/r\). For each prime the test is divisibility of
\(T^p-T\) by the cubic in \(\mathbb F_p[T]\).

For the following table I used \(\tau_M=2^{-12}M^{-6}\).
The last column replaces the means by values at the left endpoints,
so \(z_m=U(m^6)/m^6\) and \(h_m=m^5\). All three numerical columns
give enclosing intervals in millionths.
\begin{center}
\small
\begin{tabular}{rrrrr}
\toprule
\(M\)& Cells & \(10^6 V_M\)& \(10^6 T_M\)& \(10^6 T_M\) at left ends\\
\midrule
1&3&\([4.389,4.390]\)&\([2.691,2.692]\)&\([8.489,8.490]\)\\
2&6&\([3.615,3.616]\)&\([4.083,4.084]\)&\([99.977,99.978]\)\\
4&12&\([3.244,3.245]\)&\([3.444,3.445]\)&\([140.266,140.267]\)\\
8&24&\([17.722,17.723]\)&\([21.812,21.813]\)&\([174.457,174.458]\)\\
\bottomrule
\end{tabular}
\end{center}
The cell calculation gives a smaller fourth-degree sum on each
of these rows. The comparison persists at \(\tau_M=2^{-24}M^{-6}\).
The first row is sensitive to the threshold. Its \(10^6T_M\)
increases to a value between \(5.211\) and \(5.212\).

For the signed differences I obtain, in the original units,
\[
 \begin{aligned}
 Q_1&\in[0.052507631155,0.052507631156],\\
 Q_2&\in[0.039251903863,0.039251903864],\\
 Q_4&\in[0.042097981946,0.042097981947].
 \end{aligned}
\]
The calculation of \(Q_8\) would require further cells.

The accompanying program \texttt{checks/Cells/check\_sixth.py} uses
Python~3.10 or later and PowerShell~7. For \(x=\sqrt X\) the
integral of \(e^{-t/2}P(e^t/p)\) through \(t=\log X\) contains the
full contribution \(4(1-\sqrt r)^2/\sqrt p\) for \(p\le X\) after
the following corrections. Subtract
\(2(1/x+rx/p-2\sqrt{r/p})\) for \(rX<p\le X\), and add
\(2(x/p+r/x-2\sqrt{r/p})\) for \(X<p<X/r\). These expressions
follow by expanding \eqref{Cells-primitive}. Multiplication by \(\log p\)
allows prefix summation of three weights. I check the first five
cell integrals again with \eqref{Cells-primitive}. The program uses
integer square roots, outward rounding at scale \(10^{36}\) and
a positive series with geometric tail for the range-reduced logarithm.
It evaluates the two concatenation orders separately.

I also compared the projections in Section~\ref{Cells-cross} at 18
endpoints and 9 interior points with direct piecewise integration.
The program \texttt{checks/Cells/check\_moments.py} uses 55-digit decimal
arithmetic for this comparison. In its prefix tests I set the full
zeroth sum to zero, so the printed norms are values at a chosen
slope. This calculation is a numerical check. The enclosures above
come from the integer interval calculation.

\section{A projection inside one cell}\label{Cells-cross}

I give a use of the coordinates in \eqref{Cells-budget} where the
calculation has to distinguish a query inside a cell from one
at an endpoint. The weight in the proof of Liu's Lemma~115.A
\cite[p.~1223]{LiuD} can be written as
\[
 \int_0^\infty\kappa(v)(1-v/y)_+\,dv=
 \begin{cases}
 3y-4y^2/3+y^3/4,&0<y\le1,\\
 4-(\log y+25/12)/y,&y\ge1,
 \end{cases}
 \]
 \[
 \kappa(v)=\begin{cases}
 6-8v+3v^2,&0<v\le1,\\ v^{-2},&v>1 .
 \end{cases}
\]
This identity follows by integration on the two pieces. Replacing
\(y\) by \(y/r,y,ry\) in the three ramps and taking coefficients
\(1,-(1+r),r\) gives \(P(v/y)\) under the integral.

Set \(\Phi(t)=e^{3t/2}\kappa(e^t)\), \(w(z)=z^2\kappa(z)\).
For \(X>0,\ x=x_m,\ d=X/x\), suppress \(b=c\) in \(G_{m,b}\)
and \(C_{m,k}\). The contribution of \(I_m\) to the convolution
of \(\Phi\) with \(F\) at \(\log X\) is
\begin{equation}\label{Cells-projection}
 \int_{I_m}\Phi(\log X-u)F(u)\,du
       =d^{-1/2}\int_{I_m} w(dv) G_m(u)\,du,\qquad v=x/e^u .
\end{equation}
Here \(dv\) in the argument of \(w\) means the product \(d\cdot v\).
For \(X\ge x_{m+1}\) the answer is \(d^{-1/2}C_{m,0}\). For
\(X\le x_m\) it is
\(6d^{3/2}C_{m,2}-8d^{5/2}C_{m,3}+3d^{7/2}C_{m,4}\).
Only a strict crossing \(x_m<X<x_{m+1}\) requires a remainder.

\begin{proposition}
For a strict crossing and \(\delta=\delta_m\le1\), the error of using
\(d^{-1/2}C_{m,0}\) in \eqref{Cells-projection} is
\begin{equation}\label{Cells-crossbound}
 \ll_s \delta^3|C_{m,0}|+\delta^2|C_{m,0}-C_{m,2}|
                 +\delta^4 E_m,
 \qquad
 E_m=\begin{cases}
  m^{s/2-2},&s\ge2,\\
  1,&0<s<2.
 \end{cases}
\end{equation}
In particular the last term is bounded through \(s=12\).
Both coordinates used in this bound come from the same cell.
\end{proposition}
\begin{proof}
For \(0<z\le1\), \(1-w(z)=(1-z)^3(1+3z)\). For \(z\ge1\)
the defect vanishes. At a crossing \(1-z\le\delta\) wherever
the defect is nonzero and \(d^{-1/2}\le1\). Thus the error is at most
\(4\delta^4\sup_{I_m}|G_m|\).

I first show, uniformly for \(0\le y\le1\), that
\begin{equation}\label{Cells-local}
 G_m(t_m+\delta y)=a_0+a_1 y+O_s(E_m)
\end{equation}
for suitable real \(a_0,a_1\). Continue the first affine piece in
\(Y=e^u\) of each contributing term across the cell. Only primes
in the three ranges swept by \(rY,Y,Y/r\) can give a discrepancy.
They lie in intervals of length \(O_s(x/m)\) at size comparable
to \(x\). The discrepancy after division by \(\sqrt x\) is at most
a constant times \(\delta/\sqrt x\) times their logarithmic weight.

For \(s\ge2\) this weight is \(O_s(x/m)\). Here is a short proof.
Set \(Z=\lfloor x^{1/16}\rfloor\),
\(G=\sum_{k\le Z}\mu(k)^2/\varphi(k)\), with the M\"obius and Euler
functions, and put
\[
 y_k=\frac{\mu(k)}{\varphi(k)G},\qquad
 \lambda_e=e\sum_{\substack{k\le Z\\e\mid k}}\mu(k/e)y_k .
\]
Then \(\lambda_1=1,\ |\lambda_e|\le e\).
On an interval of length \(H\asymp_s x/m\) the sum of
\((\sum_{e\mid n,\,e\le Z}\lambda_e)^2\) counts each prime there
with weight one for large \(m\), and dominates the prime count.
Counting multiples gives \(H/G+O(Z^4)\), since inversion gives
\[
 \sum_{e,f\le Z}\frac{\lambda_e\lambda_f}{\operatorname{lcm}(e,f)}
  =\sum_{k\le Z}\varphi(k)
       \left(\sum_{\substack{e\le Z\\k\mid e}}\lambda_e/e\right)^2
  =\sum_{k\le Z}\varphi(k)y_k^2=1/G .
\]
Grouping \(\sum_{n\le Z}1/n\) by the product of the distinct primes
dividing \(n\) bounds it by \(G\), since the unrestricted reciprocal
sum at squarefree product \(k\) is \(1/\varphi(k)\). Thus
\(G\gg\log x\), and \(H\gg\sqrt x\) absorbs \(Z^4\log x\).
For \(s<2\) the integer count gives \(O_s((1+x/m)\log(2x))\)
instead. After multiplication by \(\delta/\sqrt x\) these estimates
give the stated \(O_s(E_m)\). The continued affine expression has
slope \(O(1)\) in \(Y\) before division by \(\sqrt x\), by
\(\sum_{p\asymp x}(\log p)/p\ll1\). Expanding
\(Y=xe^{\delta y}\) therefore adds \(O(\sqrt x\,\delta^2)\),
also \(O_s(E_m)\). This proves \eqref{Cells-local}.

Now take expectation on \(0\le y\le1\) with uniform measure.
Put \(G_0(y)=G_m(t_m+\delta y)\) and
\(w_0(y)=(1-e^{-2\delta y})/\delta\). Directly,
\[
 \mathbb E G_0=C_{m,0}/\delta,\qquad
 \mathbb E(w_0G_0)=(C_{m,0}-C_{m,2})/\delta^2 .
\]
Since \(0\le w_0\le2\) and \(w'_0\ge2e^{-2}\),
\[
 \operatorname{Cov}(y,w_0)=
 \frac12\int_0^1\int_0^1(y-v)(w_0(y)-w_0(v))\,dy\,dv
 \ge 2e^{-2}\operatorname{Var}(y)=e^{-2}/6 .
\]
Taking covariance with \(w_0\) in \eqref{Cells-local} bounds \(|a_1|\)
by a constant times
\(|C_{m,0}|/\delta+|C_{m,0}-C_{m,2}|/\delta^2+E_m\).
Taking expectations then gives the same bound for \(|a_0|\).
Multiply by \(4\delta^4\) to obtain \eqref{Cells-crossbound}.
\end{proof}
\clearpage
\endgroup

\clearpage
\part{The half-weighted composite sum}\label{partComposite}
\begingroup
\newcommand{\I}{\mathbf i}
\newcommand{\J}{\mathbf j}
\newcommand{\K}{\mathbf k}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Res}{\operatorname{Res}}
\setlist[enumerate]{label={\rmfamily(\roman*)},nosep,leftmargin=2.3em,topsep=4pt}

\section{A sum over composites and the cost of dropping squares}\label{sec:composite}

I apply a second difference to a compactly supported function. I take $W=K$ as in \sref{sec:field}, and keep
$\delta=\cos\delta\in(0,1)$. At primes $p>23$ the
discounted prime weight is $1-\delta r_0(p)/4$. This gives a sum over composites involving only the principal form. I calculate the logarithmic term as a function of the weight on prime squares.

Fix $\rho_0=16/15$, $\beta=\log\rho_0$, $E=(-1,-1,0,1,2,3)$. With ordinary convolution define
\[
 b_a(u)=e^{a(\beta-u)}\ind_{[0,\beta]}(u),\quad
 B=24\mathop{*}_{a\in E} b_a,\qquad
 J(u)=B(u-2\beta)-2B(u-\beta)+B(u).
\]
The repeated $-1$ contributes twice. The support of $J$ is contained in $[0,8\beta]$, its endpoints vanish, $\rho_0^8<2$, and $\int J=\int uJ(u)\,du=0$. The box construction of \sref{signedslice} comes directly from Liu's $F$. Indeed, with $\partial=d/dt$, $T h(t)=h(t+\beta)$ and $f_0(t)=F(e^t)$, the two branches agree through four derivatives and
\[
 (\partial+1)^2(\partial-1)(\partial-2)(\partial-3)f_0=-24\ind_{t>0}.
\]
Apply $(T-e^{a\beta})f(t)=\int_0^\beta b_a(v)(\partial-a)f(t+v)\,dv$ to those five factors. The remaining $T-1$ differences the step, giving $B(u)=-[\prod_{a\in E}(T-e^{a\beta})f_0](-u)$.

Set $b(n)=1-\delta r_0(n)/4$, and put $\omega(n)=\#\{p:p\mid n\}$. In this section $\sum'$ restricts to $X<n<\rho_0^8 X$. For $0\le\tau\le1$ put
\begin{align}
 D_J(X)&=\sqrt X\sum_p' a(p)\frac{\log p}{p}J(\log(p/X)),\nonumber\\
 C_\tau(X)&=-\sqrt X\sum_{n\ {\rm composite}}'
          w_\tau(n)b(n)\frac{\log n}{n}J(\log(n/X)),\label{eq:composite}\\
 w_\tau(n)&=\begin{cases}\tau,& n=p^2\ \text{for a prime }p,\\1,&\text{otherwise}.\end{cases}\nonumber
\end{align}
Thus $\tau=1$ keeps every composite. Each composite $n$ in \eqref{eq:composite} has all prime factors $\le n/2<X$. Define
\[
 S_m^{(\tau)}=\sum_{k\le m}\Delta_k C_\tau(k^s),\qquad
 \Gamma_J=\int_{\R}e^{-u/2}J(u)\,du>0,\qquad \nu=1-2\delta/3 .
\]

\begin{theorem}[The half weight]\OrbHeading\label{thm:half}\ignorespaces
For $X>23$,
\begin{equation}\label{eq:close}
                 D_J(X)=C_1(X)+O(X^{-1/2}(1+\log X)).
\end{equation}
For every fixed $\tau$ the dyadic exponent in Theorem~\ref{thm:main} and both long-row exponents in Theorem~\ref{thm:rows} are unchanged on replacing $S_m$ by $S_m^{(\tau)}$. When $\alpha=0$,
\begin{equation}\label{eq:tau}
       S_m^{(\tau)}=(1/2-\tau)\Gamma_J\nu\,s\log(m+1)+O_{W,s}(1).
\end{equation}
Consequently the subpower bound of Theorem~\ref{thm:main} for $W$ is equivalent to each of
\[
              \sup_{m\ge1}S_m^{(1/2)}<\infty,\qquad
              \sup_{m\ge1}|S_m^{(1/2)}|<\infty .
\]
\end{theorem}
\begin{proof}
\emph{The area terms.}
Extend $\phi_X(y)=y^{-1}\log y\,J(\log(y/X))$ by zero outside its support. Both $\int_{\R}\phi_X$ and $\int_{\R^2}\phi_X(Q_0(x,y))\,dx\,dy$ vanish. The first integral is $\int(\log X+u)J(u)\,du$. The second is a constant multiple of the first by linear change of variables and polar coordinates. The convolution of six boxes with smooth exponential weights is $C^4$, as follows by differentiating distinct factors in distributions and retaining two undifferentiated factors. For $j\le2$,
$\|\phi_X^{(j)}\|_\infty\ll X^{-1-j}(1+\log X)$.
On the ellipse the Hessian of $\phi_X\circ Q_0$ is $O(X^{-2}(1+\log X))$ by the chain rule, since $|\nabla Q_0|\ll\sqrt X$ on its support. Only $O(X)$ unit squares meet the support. Integrate the Taylor expansion on each square centered at a lattice point. The linear term integrates to zero, leaving total error $O(X^{-1}(1+\log X))$. Unit intervals on the line give $O(X^{-2}(1+\log X))$. Therefore $\sqrt X\sum_n b(n)\phi_X(n)\ll X^{-1/2}(1+\log X)$. Since $b(p)=a(p)$ for $p>23$, splitting this sum proves \eqref{eq:close}. The errors have bounded accumulated cost on every power grid.

\emph{The compact multiplier.}
For $g_J(y)=yJ(-\log y)$, writing $z=w-1$ gives
\[
 \widehat g_J(w)=24(e^{\beta z}-1)^2
     \prod_{a\in E}\frac{e^{\beta z}-e^{\beta a}}{z-a}.
\]
Each quotient is the integral of $e^{zu}b_a(u)$, with its removable value at $a$. The product has decay of order six on fixed vertical strips, is nonzero for $1/2\le\Re w<1$, and is positive on the real part of that interval. In particular $\widehat g_J(1/2)=\Gamma_J$. Its double zero at $w=1$ kills the main term. The proofs of \eqref{eq:sum} and Theorem~\ref{thm:main} apply with this multiplier, omitting the truncation. For $\tau=1$ this proves the exponent and \eqref{eq:tau} because $m_0=0$. The bounded error from \eqref{eq:close} changes each positive-part mean by at most a constant.

\emph{The squares.}
The table gives $r_0(p^2)=2+4\ind_{g_p=1}$ for $p\ne23$. Hence the mean coefficient at squares in $b$ is
\[
                 1-\delta/2-\delta/6=\nu .
\]
This time the weight is $\log(p^2)=2\log p$. The square calculation in Theorem~\ref{thm:drift}, using $\pi_{\{1\}}/6$ for the split indicator, gives
\[
 S_m^{(\tau)}-S_m^{(1)}
             =(1-\tau)\Gamma_J\nu\, t_{m+1}+O_{W,s}(1)
\]
without any line assumption. This proves \eqref{eq:tau}. An added $O(1+\log m)$ changes neither a positive exponent nor an upper exponent of zero. The long-row argument applies because the compact multiplier has the same nonvanishing and summability properties in \eqref{eq:cells}. A bounded upper reading forces $\alpha=0$ by the dyadic exponent, and \eqref{eq:tau} then bounds both sides at $\tau=1/2$.
\end{proof}

Keeping only $\omega(n)\ge2$ has the same accumulated reading as $\tau=0$ up to $O_{W,s}(1)$. Indeed $|r_0(p^j)|\le2(j+1)$ by the ideal count, so powers $j\ge3$ have normalized cost $O(X^{-1/6})$ by Chebyshev with the polynomial factors in $j$ absorbed for $j\ge4$. Thus dropping all powers actually reverses the sign in \eqref{eq:tau}. The two arithmetic coefficients have the same mean at squares, even though $b(p^2)$ and $1-\delta\ind_{g_p^2=1}$ differ at individual primes. That equality of means is why the half weight works here.

\subsection{The upper bound under the zero-location hypothesis}\label{sec:external}

\begin{corollary}\OrbHeading\label{cor:import}\ignorespaces
Fix $L$. Assume the zero-location hypothesis of Theorem~\ref{thm:main} for $L$ and $\Q$. For each fixed $s>0$ one has $U_M\ll_{L,s}1+\log M$ for all $M$, and \eqref{eq:allv} holds simultaneously for all classes and dilations. When $L=W$ or $L=\Q$, $U_M=0$ eventually. When $L=W$ the half-weight composite sums are uniformly bounded.
\end{corollary}
\begin{proof}
The hypothesis gives $\alpha=0$. Apply Theorems~\ref{thm:drift} and~\ref{thm:class}. For the last two assertions use \eqref{eq:w}, the formula for $\Q$ following it, and Theorem~\ref{thm:half}.
\end{proof}

Theorem~1.1 of \cite{OAIpre} was the external input I used for
Corollary~\ref{cor:import} in the December calculation. The preceding
equivalences use no such input. For a direct proof in $W$ the area
calculation estimates the sum over all integers. One still needs
cancellation after restricting to composites at $\tau=1/2$.

\section{The cumulative sum over composites}\label{sec:final}

The outer sum over samples can be removed as well. For the sextic field $W$ define
\[
  \Phi(v)=\frac1{\Gamma_J}\int_v^\infty e^{-u/2}J(u)\,du .
\]
Thus $\Phi(v)=1$ for $v\le0$ and $\Phi(v)=0$ for $v\ge8\beta$. Give prime squares weight $1/2$ and all other composites weight one as in \eqref{eq:composite}. For $X\ge1$ form just one finite sum
\begin{equation}\label{eq:last}
 {\displaystyle
 \mathcal C(X)=-
  \sum_{\substack{n<\rho_0^8 X\\n\ {\rm composite}}}
 \frac{w_{1/2}(n)(1-\delta r_0(n)/4)\log n}{\sqrt n}
                     \,\Phi\bigl(\log(n/X)\bigr).}
\end{equation}

\begin{corollary}\OrbHeading\label{cor:last}\ignorespaces
For $W$, the dyadic subpower bound of Theorem~\ref{thm:main} on any one fixed power grid is equivalent to
\[
                    \sup_{N\in\mathbb Z_{\ge1}}\mathcal C(N)<\infty .
\]
It is also equivalent to $\sup_{X\ge1}|\mathcal C(X)|<\infty$ with $X$ real.
\end{corollary}
\begin{proof}
Since $\rho_0^8<2$ and $n\ge4$, $\Phi(\log n)=0$. Substitute $u=\log n-t$ and sum the finite contributions to get the exact identity
\[
        \Gamma_J\mathcal C(e^T)=\int_0^T C_{1/2}(e^t)\,dt .
\]
On $t\ge0$ the integrand and its derivative are $O((1+t)e^{t/2})$. Indeed the number of lattice points with $Q_0\le Y$ is $O(Y)$ for $Y\ge1$, so $\sum_{n\le Y}|b(n)|\ll Y$, and $J,J'$ are bounded. On the grid $s=1$ the error up to any endpoint in the left rectangle rule is bounded by a constant times $\sum_{k\ge1}(1+\log k)k^{-3/2}<\infty$. Hence
\[
       \Gamma_J\mathcal C(m+1)=S_m^{(1/2)}+O(1)\qquad(s=1).
\]
A partial last cell costs $O((1+\log m)/\sqrt m)$. Apply Theorem~\ref{thm:half} at $s=1$ and use Theorem~\ref{thm:main} to pass between fixed grids via $\alpha=0$.
\end{proof}

Every composite through $X$ enters \eqref{eq:last} with $\Phi=1$. Only $X<n<\rho_0^8X$ needs a varying factor. This last interval must supply cancellation. Indeed integration by parts gives $\int_{\R}e^{v/2}\Phi(v)\,dv=2\int J/\Gamma_J=0$, so $\Phi$ takes negative values there. In fact every prime divisor of a composite in this sum is at most $n/2<\rho_0^8X/2<X$.

For $W$, a uniform upper estimate for \eqref{eq:last} gives
\eqref{eq:allv} for all six elements and every dilation. I next
give a sufficient estimate at two positions and an equivalent
criterion in terms of small cofactors.

\endgroup

\begingroup
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathcal P}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\ii}{\mathrm i}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Cs}{\mathcal C}
\newcommand{\M}{\mathcal M}
\newcommand{\LL}{\mathcal L}
\newcommand{\bF}{\mathcal F}
\newcommand{\GG}{\Gamma_J}
\newcommand{\SN}[2]{\href{https://github.com/lsernau/abc-lean/blob/6b1a33c1a32933e35fb9584b09ac00f74f4eea16/src/#1}{#2}}

\section{Two estimates for the cumulative sum}\label{Composite-start}
I give two ways to approach \eqref{eq:last}, the sum of
\cite[(47), p.~30]{Signed}. The first uses an inequality on prime
powers. The second keeps the composite argument of the quadratic form.

I return to the notation $K$ for the sextic field. Write
$Q_0=x^2+xy+6y^2$ and $Q_1=2x^2+xy+3y^2$, with $r_0,r_1$
counting representations with both signs. Put
\[
 \rho=\rho_0=16/15,\quad R=\rho^8<2,\quad w=w_{1/2},\quad
 b(n)=1-\delta r_0(n)/4 .
\]
I keep $B,J,\Phi$ of Sections~\ref{sec:composite} and~\ref{sec:final}.
I write $D$ for the multiset $(-1,-1,0,1,2,3)$ and put
\[
          H(s)=\int_{\R} e^{(s-1)v}J(v)\,dv,\qquad \GG=H(1/2).
\]
Every composite through $X$ enters \eqref{eq:last} with its full
cutoff value. Even where $r_0(n)=0$ it enters, with $b(n)=1$.
The extra factor $1/2$ at a prime square cancels the factor two
in $\log(p^2)$. I derive the corresponding correction in
\sref{Composite-sec:all}. Each prime divisor of a contributing
composite is at most $n/2<X$.

\begin{theorem}[Bound from two positions]\OrbHeading\label{Composite-th:main}\ignorespaces
Assume the two-position inequality \eqref{Composite-eq:external} of
Section~\ref{Composite-sec:source} for $L=K(i)$, with the same $q,Q,C_0$
for all its automorphisms. Then
\begin{equation*}\tag{U}\label{Composite-eq:uniform}
                         \sup_{X\ge1}|\Cs(X)|<\infty .
\end{equation*}
\end{theorem}

I take \eqref{Composite-eq:external} from the height argument in \cite{S}.
I use only its positive average in \eqref{Composite-eq:av}.
Proposition~\ref{Composite-prop:transfer} explains how one upper estimate
gives both signs of the conclusion.

\begin{theorem}[Products near $X$]\OrbHeading\label{Composite-th:second}\ignorespaces
Fix $\eta,h>0$ with $R''=Re^{\eta+h}<2$. For $T$ large let
$r=\lceil T\rceil$, $I_T=[T,T+4\log T]$ and $X=e^t$.
For the sum $B_{r,h}(t)$ in \eqref{Composite-eq:band}, over
\[
 X<pk<R''X,\qquad X/(D_0r)^2<p<X,\qquad 2\le k<p,
\]
the bound \eqref{Composite-eq:uniform} is equivalent to
\[
  \int_{I_T}\max\{-B_{r,h}(t),0\}\,dt\le \exp(o(T))
       \quad\text{along some sequence }T\to\infty .
\]
Here $p$ is prime and $D_0$ is any sufficiently large fixed constant
depending on $\eta$. The same equivalence holds with the positive part.
\end{theorem}

I prove Theorem~\ref{Composite-th:second} in Section~\ref{Composite-sec:band} without
\eqref{Composite-eq:external}. The signed mean there tends to $-\kappa_*h>h/4$.
To obtain the uniform bound directly, one must still control cancellation
between the two signs.

\subsection{The cutoff}
I record the transforms in \cite[(48)]{Signed}.
\begin{align}
 H(s)&=24(e^{\beta z}-1)^2\prod_{a\in D}
                   \frac{e^{\beta z}-e^{\beta a}}{z-a},\quad z=s-1,\label{Composite-eq:H}\\
 \M(s)&=\int_{\R}e^{(s-1/2)v}\Phi(v)\,dv
             =\frac{H(s)}{\GG(s-1/2)}\quad(\Re s>1/2).\label{Composite-eq:M}
\end{align}
The first follows by integrating each box, the second by integration by parts. The quotients in \eqref{Composite-eq:H} have removable values at $z=a$. In particular $\GG>0$, $H$ has a double zero at one and no zeros in $1/2\le\Re s<1$. The meromorphic continuation of $\M$ has residue one at $1/2$ and decays as $O((1+|\Im s|)^{-7})$ at large height on fixed vertical strips.
Since $\M(1)=0$, the transition of $\Phi$ must take negative values.
Differentiating \eqref{eq:last} gives the compact sum
of \eqref{eq:composite},
\[
 \GG\,\frac{d}{dt}\Cs(e^t)
 =-\sqrt X\!\!\sum_{\substack{X<n<RX\\ n\ {\rm composite}}}
     w(n)b(n)\frac{\log n}{n}J(\log(n/X)),\qquad X=e^t.
\]
The endpoints vanish. Integration from $0$ to $\log X$ recovers
$\GG\Cs(X)$ since $\Cs(1)=0$.

In \cite[Theorem~9.1]{Signed} I proved the equivalence of an upper
bound at the integers and the absolute bound for real $X$. If the
weight at prime squares changes from $1/2$ to $\tau$, the change
in \eqref{eq:last} is
\[
 -(\tau-1/2)(1-2\delta/3)\log X+O(1)
\]
by \cite[Corollary~9.2]{Signed}. Below a different logarithm occurs even
at half weight. It comes from the squares of proper divisors.

\section{Prime powers and the two forms}\label{Composite-sec:all}

For a number field $L$ I again write $\Lambda_L$ for the coefficients of $-\zeta_L'/\zeta_L$. Write $\Lambda=\Lambda_{\Q}$. The coefficient to keep is
\[
 \lambda(n)=\Lambda(n)-\frac{\delta}{6}\Lambda_K(n),\qquad
 (1-\delta)\Lambda(n)\le\lambda(n)\le\Lambda(n).
\]
The inequalities follow from the local degrees. Write $\chi(n)=(n/23)$ for the quadratic Kronecker character of discriminant $-23$. Set
\[
 A=(r_0+2r_1)/2,\qquad C=(r_0-r_1)/2,\qquad
 \bF=\{\ind,A,C\},\qquad
 (c_{\ind},c_A,c_C)=(1,-\delta/6,-\delta/3),
\]
where $\ind(n)=1$ for every positive $n$. Let $D_F(s)=\sum F(n)n^{-s}$ for $\Re s>1$, continued meromorphically, and let $\Lambda_F$ have series $-D_F'/D_F$. Then
\begin{equation}\label{Composite-eq:Fc}
 D_A=\zeta L(\cdot,\chi),\quad \zeta_K=D_A D_C^2,\quad
 b=\sum_{F\in\bF}c_F F,\qquad
 \lambda=\sum_{F\in\bF}c_F\Lambda_F .
\end{equation}

Here $D_A=\zeta_F$ and $D_C=D_3$ in the notation of
Section~\ref{tworows}. I use the normalization in \cite[\S3.3]{Signed}.
The polynomial is irreducible and has discriminant $-23$, so $\operatorname{Gal}(K/\Q)=S_3$. The quadratic subfield $\Q(\sqrt{-23})$ has three reduced form classes $(1,1,6),(2,\pm1,3)$ and two units. Inertia at $23$ is a transposition, since it fixes the simple root and acts nontrivially on the other two. The cubic extension over the quadratic subfield is everywhere unramified and hence is its Hilbert class field. The principal class has $r_0(n)/2$ ideals of norm $n$. Each other class has $r_1(n)/2$ by conjugation and the norm form of an ideal of norm two. Thus $A$ counts all ideals, $C$ is the sum of a nontrivial class character, and abelian factorization over the quadratic subfield gives \eqref{Composite-eq:Fc}. At $23$ the unique prime of the quadratic subfield is principal since its class has order dividing two. Thus $A(23^j)=C(23^j)=1$.

For $p\ne23$ let $g_p$ represent Frobenius. The sign and standard characters are denoted by $\epsilon$ and $\tau$. The local inverse polynomials of $D_A,D_C$ are $1-hT+\epsilon(g_p)T^2$ with $h=1+\epsilon(g_p)$ and $\tau(g_p)$ respectively. Thus $\Lambda_F(p^j)/\log p$ is obtained by evaluating the corresponding character at $g_p^j$. In particular
\[
 \lambda(p^j)=(1-\delta\ind_{g_p^j=1})\log p,\quad
 b(p)\log p=\lambda(p),\quad
 b(p^2)\log p=\lambda(p^2)-\tfrac{\delta}2\chi(p)\log p .
\]
At $23$ both local series are $(1-T)^{-1}$, so
$\lambda(23^j)=(1-\delta/2)\log23=b(23^j)\log23$.
This proves the last two identities there as well. To see the square correction directly, the coefficient of $T^2$ in the reciprocal polynomial is $h^2-\epsilon$, whereas the trace at $g_p^2$ is $h^2-2\epsilon$. This distinction is essential for the half weight.

\begin{lemma}[{\cite[(50)]{Signed}}]\OrbHeading\label{Composite-lem:exact}\ignorespaces
Put $\Phi_n=\Phi(\log(n/X))$ and
\[
 P(X)=\sum_{n\ge1}\frac{\lambda(n)}{\sqrt n}\Phi_n,\qquad
 A_*(X)=\sum_{n\ge1}b(n)\frac{\log n}{\sqrt n}\Phi_n .
\]
Then the exact identity is
\begin{equation}\label{Composite-eq:correction}
 \Cs(X)=P(X)-A_*(X)-\frac{\delta}{2}\sum_p
         \frac{\chi(p)\log p}{p}\Phi_{p^2}
         -\sum_{p,\ j\ge3}\frac{\lambda(p^j)}{p^{j/2}}\Phi_{p^j}.
\end{equation}
Each of the three terms following $P(X)$ is uniformly bounded for $X\ge1$.
\end{lemma}
\begin{proof}
Subtract the all-integer sum from the prime-power sum. The primes cancel. Half of $\log(p^2)$ is $\log p$, so the preceding square identity gives exactly the indicated correction. At higher powers the last sum removes the entire prime-power coefficient. It converges absolutely even with $|\Phi_n|$ replaced by $\|\Phi\|_\infty$.

For the character term I give a proof that does not need a prime number theorem in progressions. The partial sums of $\chi$ over any interval are bounded by 23. Consequently $\sum_{m\le y}\chi(m)/m=L(1,\chi)+O(1/y)$ and $\sum_{n\le x}\chi(n)(\log n)/n=O(1)$ by summation by parts. Since $\log n=\sum_{d\mid n}\Lambda(d)$, the latter sum equals
\[
 L(1,\chi)\sum_{d\le x}\frac{\chi(d)\Lambda(d)}{d}
       +O\left(x^{-1}\sum_{d\le x}\Lambda(d)\right).
\]
Chebyshev bounds the error and $L(1,\chi)>0$ by the quadratic class number formula. Removing powers $j\ge2$ costs a bounded amount. Summation by parts against $\Phi(2\log p-\log X)$ now costs at most a constant times the fixed total variation of $\Phi$.

Finally let $D_b=\sum_F c_F D_F$. Mellin inversion gives
\[
 A_*(X)=\frac{1}{2\pi i}\int_{(3/2)}
                 -D_b'(s)\M(s)X^{s-1/2}\,ds
        =-D_b'(1/2)+O(X^{-3/4}).
\]
On shifting to $-1/4$ the double zero of $H$ removes the possible double pole at one. The remaining residue comes from $\M$ at $1/2$. The functional equations of the fixed degree-one and degree-two series and the convexity bound in this strip give $D_F'(s)\ll(1+|\Im s|)^2$ at large height. This suffices for absolute convergence. The bound also follows by applying the maximum principle in a slightly larger strip after removing the poles and then Cauchy's derivative estimate.
\end{proof}

\section{One prime and a small cofactor}\label{Composite-sec:small}

I expand $F(n)\log n$ over the prime powers dividing $n$. I keep every term whose divisor is strictly smaller than $n$. Put
\[
 T_F(Y)=\sum_{k\ge2}\frac{F(k)}{\sqrt k}\Phi(\log(k/Y)),
 \qquad \ell_F=D_F(1/2)-1 .
\]
The $-1$ removes $k=1$. The coefficient of the logarithm below is
\begin{equation}\label{Composite-eq:kappa}
 \kappa_*=\tfrac12\left(\ell_{\ind}
           -\tfrac{\delta}{3}\ell_A-\tfrac{\delta}{3}\ell_C\right).
\end{equation}

\begin{theorem}[Cofactor bound]\OrbHeading\label{Composite-th:cofactor}\ignorespaces
Fix $\varepsilon>0$, set $U(p)=p^{2/13}(1+\log p)^{(4+\varepsilon)/13}$ and $Y_p=\min(X/p,U(p))$. Uniformly for $X\ge2$,
\begin{equation}\label{Composite-eq:cofactor}
 \boxed{\displaystyle
 \Cs(X)=-\sum_{p}\sum_{2\le k<R Y_p} b(pk)
         \frac{\log p}{\sqrt{pk}}\Phi(\log(k/Y_p))
                   -\kappa_*\log X+O_\varepsilon(1).}
\end{equation}
Only $p<RX/2<X$ occur and
$k\ll_\varepsilon X^{2/15}(1+\log X)^{(4+\varepsilon)/15}$.
For every sufficiently large product in this sum, $k<p$.
\end{theorem}

\subsection{A lattice estimate}
\begin{lemma}\OrbHeading\label{Composite-lem:lattice}\ignorespaces
For $Y\ge1$ and $F\in\bF$,
\[
                         T_F(Y)=\ell_F+O(Y^{-13/4}).
\]
\end{lemma}
\begin{proof}
First, Mellin inversion with $D_F(s)\M(s)$ as in Lemma~\ref{Composite-lem:exact} gives the limit $\ell_F$ after subtracting the term at one. To sharpen the rate, for $1\le a\le2$ set
\[
 g_a(y)=y^{-1/2}\{\Phi(\log(y/a))-\Phi(\log y)\}.
\]
It is supported on $[1,2R]$. Its integral is $(\sqrt a-1)\M(1)=0$. The function $B$ is a convolution of six exponential boxes. On each interval between knots it is an exponential polynomial, with four continuous derivatives globally. This follows also by differentiating four distinct factors, each with measure derivative, leaving two integrable bounded factors in convolution. Thus $g_a$ has five continuous derivatives, and its piecewise sixth derivative has uniformly bounded variation, even when knots coincide.

The difference $T_F(aY)-T_F(Y)$ equals $Y^{-1/2}\sum_{k\ge1} F(k)g_a(k/Y)$. The $k=1$ term is zero. For $F=\ind$, extend by zero on the negative axis and use one-dimensional Poisson summation. Seven integrations by parts, the last against a finite measure, give $O(Y^{-13/2})$ after normalization.

For either form use Poisson summation on the plane with profile $g_a(Q_i(x,y))$. Its integral vanishes by polar coordinates after a fixed linear change. I record the extra half power in the Fourier estimate. In radial coordinates put $h(r)=g_a(r^2)$, $D_r=r^{-1}d/dr$. Up to fixed factors the transform is
\[
                   \int_0^\infty h(r)J_0(tr)\,r\,dr ,
\]
where $J_j$ here denotes a Bessel function and $t$ is comparable to the frequency length. Use $(r^{j+1}J_{j+1}(tr))'=t r^{j+1}J_j(tr)$. Six integrations by parts give
$t^{-6}\int D_r^6h(r)r^7 J_6(tr)\,dr$.
A last integration gives $-t^{-7}\int r^7 J_7(tr)\,d(D_r^6h)$.
The annulus stays away from zero. The fixed-order bound $J_7(tr)=O(t^{-1/2})$ there for $t\ge1$ from \cite{DLMF} yields $O(t^{-15/2})$. The nonzero dual frequencies therefore contribute
$O(\sqrt Y\,Y^{-15/4})=O(Y^{-13/4})$ after normalization, since the inverse powers of their lengths are summable. Summing the successive differences at $Y,2Y,4Y,\ldots$ up to the known limit proves the claim.
\end{proof}

\subsection{The square of a divisor}
\begin{proof}[Proof of Theorem~\ref{Composite-th:cofactor}]
The Dirichlet series identity
$F(n)\log n=\sum_{dk=n}\Lambda_F(d)F(k)$
follows by logarithmic differentiation and multiplication. Removing the $k=1$ term gives
\begin{equation}\label{Composite-eq:proper}
       P(X)-A_*(X)=-\sum_{F\in\bF}c_F
          \sum_{p,\ j\ge1}\frac{\Lambda_F(p^j)}{p^{j/2}}T_F(X/p^j).
\end{equation}
Each $T_F$ is bounded for all positive arguments by Lemma~\ref{Composite-lem:lattice} and the finite sum for $Y\le1$. The terms $j\ge3$ cost $O(1)$ since $|\Lambda_F(p^j)|\le2\log p$.

For $j=2$ the counts $\Lambda_F(p^2)/\log p$ for $F=\ind,A,C$ have respective means $1,2,1$. Here is the required bounded-error version. For $C$ the three values on the identity, transpositions and three-cycles are $2,2,-1$. They equal $\tau(g)+1-\epsilon(g)$. The sum of $\tau(g_p)(\log p)/p$ is bounded by the same convolution argument as for $\chi$. Indeed $\sum_{k\le y} C(k)=O(\sqrt y)$, by subtracting the two ellipse areas and counting the $O(\sqrt y)$ unit squares along the boundaries. Hence $\sum_{k\le y}C(k)/k=D_C(1)+O(y^{-1/2})$, where $D_C(1)\ne0$ by \eqref{Composite-eq:Fc} and the simple zeta poles. Also $\sum_{k\le y}C(k)\log k/k=O(1)$. Using $\Lambda_C*C=C\log$ leaves an error
$O(y^{-1/2}\sum_{d\le y}|\Lambda_C(d)|/\sqrt d)=O(1)$.
The nonprime terms are absolutely summable after division by $d$. Thus the ordinary first Mertens theorem and Lemma~\ref{Composite-lem:exact} give
\[
 \sum_{p\le y}\frac{\Lambda_F(p^2)}{p}=r_F\log y+O(1),
              \qquad (r_{\ind},r_A,r_C)=(1,2,1).
\]
The prime $23$ changes the bounded term only. For $p\le\sqrt X$ insert $\ell_F$ for $T_F(X/p^2)$. The total error is bounded by Chebyshev on dyadic intervals using $(p^2/X)^{13/4}$. For $p>\sqrt X$ the sum vanishes since $k\ge2>R$. The square contribution to \eqref{Composite-eq:proper} is exactly $-\kappa_*\log X+O(1)$.

For $j=1$ truncating the argument at $U(p)$ has bounded total cost, since it is
\[
 \ll \sum_p\frac{\log p}{\sqrt p}U(p)^{-13/4}
       =\sum_p\frac{\log p}{p(1+\log p)^{1+\varepsilon/4}}<\infty .
\]
For every sufficiently large prime $p$ we have $k<RU(p)<p$.
Hence $\sum_F c_F\Lambda_F(p)F(k)=b(pk)\log p$ by multiplicativity.
For the finitely many remaining primes $Y_p\le U(p)$ makes the cost
of this replacement $O_\varepsilon(1)$. Now apply \eqref{Composite-eq:correction}.
Raising $k<RU(p)$ to the power $13$ and multiplying by
$k^2<(RX/p)^2$ gives the asserted bound on $k$.
\end{proof}

The inequality needed after \eqref{Composite-eq:cofactor} has a definite sign. To bound \eqref{eq:last} above it suffices to bound the double sum in \eqref{Composite-eq:cofactor} \emph{below} by $-\kappa_*\log X-O(1)$. The logarithm comes from the prime squares of the divisor variable $d$. These are distinct from the original half weights at $n=p^2$.

\section{From an upper estimate to an absolute bound}\label{Composite-sec:analytic}

Put $\mu=1-\delta/6$. I use one estimate for the positive prime-power
coefficients $\lambda$.

\begin{proposition}\OrbHeading\label{Composite-prop:transfer}\ignorespaces
Suppose $w_0$ is real, continuous, supported in a compact subinterval of $(0,\infty)$, and
\[
          W_0(s)=\int_0^\infty w_0(y)y^{s-1}\,dy
\]
has no zeros for $1/2<\Re s<1$. Suppose that for each $\varepsilon>0$
there are constants $C_\varepsilon,X_\varepsilon>0$ such that
\begin{equation}\label{Composite-eq:input}
  X^{-1/2}\left(\sum_n\lambda(n)w_0(n/X)-\mu W_0(1)X\right)
          \le C_\varepsilon X^\varepsilon
                  \qquad (X\ge X_\varepsilon).
\end{equation}
Then $\sup_{X\ge1}|\Cs(X)|<\infty$.
\end{proposition}

\subsection{Nonvanishing on the real segment}\label{Composite-sec:real}

I recall the calculation in \cite[\S4.1]{Signed}. A central zero would
give a logarithm in \eqref{eq:last}.
The alternating series gives $\zeta(s)\ne0$ for $0<s<1$. For the other two factors in \eqref{Composite-eq:Fc} consider
\begin{align*}
 k_1(v)&=2e^{3v/2}\sum_{n\ge1} n\chi(n)
                      \exp(-\pi n^2 e^{2v}/23),\\
 k_2(v)&=e^{v/2}\sum_{n\ge1} C(n)
                      \exp(-2\pi n e^v/\sqrt{23}).
\end{align*}
Both are even. For $k_1$, split the odd theta sum weighted by $n$ into residue classes and apply Poisson summation. In the $e^{-2\pi i x\xi}$ convention the transform of $xe^{-\pi a x^2}$ is $-i\xi a^{-3/2}e^{-\pi\xi^2/a}$. The Gauss sum $i\sqrt{23}$ gives the factor $e^{-3v}$ on the unscaled series under $v\mapsto-v$. For $k_2$ the matrices of $2Q_i/\sqrt{23}$ have determinant one. A quarter turn carries each to its inverse. Poisson summation on both lattices gives the factor $e^{-v}$ and the two origins cancel.

For $v\ge0$ the first four signs in $k_1$ are positive. With $u=\pi e^{2v}/23$ the remaining tail relative to the first term is bounded by
$\int_4^\infty x e^{-u(x^2-1)}\,dx=e^{-15u}/(2u)<1/2$.
In $k_2$ the first coefficient is one, and $|C(n)|\le A(n)\le\sum_{d\mid n}1\le n$. With $x=e^{-2\pi e^v/\sqrt{23}}<0.28$ the relative tail is at most $(1-x)^{-2}-1<1$. The transforms with weight $e^{(s-1/2)v}$ are therefore positive for real $s$. Integration, first for $\Re s>1$, gives
\[
 (23/\pi)^{(s+1)/2}\Gamma((s+1)/2)L(s,\chi),\qquad
 (\sqrt{23}/(2\pi))^s\Gamma(s)D_C(s)
\]
respectively. Double exponential decay at both ends gives continuation. This proves the required real nonvanishing.

\subsection{The one-sided argument}

Put
\[
 \LL(s)=-\frac{\zeta'}{\zeta}(s)+\frac{\delta}{6}
                     \frac{\zeta_K'}{\zeta_K}(s).
\]
This is the series of $\lambda$ on $\Re s>1$. At any nontrivial zero $\nu$ of either zeta function let
\[
                 d_\nu=\tfrac{\delta}{6}\ord_\nu\zeta_K-\ord_\nu\zeta .
\]
I sum over distinct points and use the signed residue $d_\nu$ in
\cite[(45)]{Signed}. The argument applies directly to the residues, including
any that vanish.

\begin{proof}[Proof of Proposition~\ref{Composite-prop:transfer}]
Let $E(t)$ denote the left side of \eqref{Composite-eq:input} at $X=e^t$. For $s=1/2+z$, the Laplace transform on $t\ge0$ is
\[
          W_0(s)\LL(s)-\frac{\mu W_0(1)}{s-1}
                   +\text{an entire function of }s .
\]
Indeed the uncentered negative half-line has compact support. The pole at one cancels. The transform is meromorphic for $\Re z>0$ and has no pole on the positive real axis by Section~\ref{Composite-sec:real}.

I use the positivity argument of Liu \cite[Lemma~7.1]{LiuA}
as in \cite[\S8.2]{Signed}. Since $\lambda\le\Lambda$ and the support of $w_0$
is compact, $E(t)=O(e^{t/2})$ on $t\ge0$ by Chebyshev.
The positive part of $E$ has a holomorphic Laplace transform on $\Re z>0$ by \eqref{Composite-eq:input}. If the negative part had positive abscissa of convergence, that abscissa would be a real singularity. To see this, analytic continuation across the abscissa would allow a Taylor expansion about a nearby point on its right reaching a point on its left. Monotone convergence for the exponential series of the nonnegative integrand would then give convergence on the left. Since the negative-part transform is the positive-part transform minus the displayed transform, this is impossible. Both parts converge on the whole right half-plane. The fixed-field prime ideal theorem excludes poles from zeros on
$\Re s=1$. Thus nonvanishing of $W_0$ in the open strip forces $d_\nu=0$ whenever $\Re\nu>1/2$. Reflection in the two functional equations does the same for $\Re\nu<1/2$.

Now use \eqref{Composite-eq:M} for the \emph{original} cutoff. The integrand for $P(X)$ is $\LL(s)\M(s)X^{s-1/2}$. Shift from $3/2$ to $-1/4$. There is no residue at one. There is a simple pole at $1/2$ with residue $\LL(1/2)$, since Section~\ref{Composite-sec:real} excluded a central zero. At zero, $\zeta_K$ has order two and $\zeta(0)\ne0$. We obtain
\begin{equation}\label{Composite-eq:P}
 P(X)=\LL(1/2)+
   \sum_{\Re\nu=1/2} d_\nu\M(\nu)X^{i\Im\nu}
   +\tfrac{\delta}{3}\M(0)X^{-1/2}+O(X^{-3/4}).
\end{equation}
For completeness, the standard completed zeta product gives $O_K(\log(2+T))$ zeros per unit interval and $O_K(\log^2(2+T))$ for both logarithmic derivatives on horizontal sides chosen at distance $\gg_K1/\log(2+T)$ from their ordinates. On the new vertical line the functional equations give $O_K(\log(2+|\Im s|))$. See \cite[\S2, (2.1)--(2.6)]{GM} for the completed product identities. Thus the residues are absolutely summable by \eqref{Composite-eq:M}. Their oscillations have modulus one. Lemma~\ref{Composite-lem:exact} finishes the proof.
\end{proof}

The upper estimate excludes a growing residue. Real nonvanishing at
the center leaves only a simple pole of the primitive. Integrating an
$O(\log X)$ estimate in $\log X$ directly would lose a logarithm.

\subsection{The positive primitive}

The compact difference also has a useful positive inverse. Let $\Gamma_B=\int e^{-u/2}B(u)\,du$ and define $\Phi_B$ by using $B,\Gamma_B$ in place of $J,\GG$. Put
\[
 F_B(X)=\sum_n\lambda(n)n^{-1/2}\Phi_B(\log(n/X)),\quad
 G_B(X)= F_B(X)-\frac{2\mu\int B}{\Gamma_B}\sqrt X .
\]
Both $\lambda$ and $\Phi_B$ are nonnegative. If $Tf(X)=f(\rho X)$ and $q_0=\rho^{-1/2}$, then
\begin{equation}\label{Composite-eq:pos}
           P=\frac{(1-q_0T)^2}{(1-q_0)^2}G_B .
\end{equation}
Indeed $\GG=(1-q_0)^2\Gamma_B$, translating $B$ by $\beta$ multiplies the weighted primitive by $q_0$ and shifts $X$ to $\rho X$, and the square-root main term is killed. The fixed-field prime ideal theorem gives $G_B=o(\sqrt X)$ by partial summation, since $\int e^{v/2}\Phi_B(v)\,dv=2\int B/\Gamma_B$.

In particular $P\le C$ implies $G_B\le C$ on the same late half-line.
In fact set $H_B=(1-q_0T)G_B$. Then
$q_0^jG_B(\rho^jX)$ and $q_0^jH_B(\rho^jX)$ both tend to zero.
Telescoping once gives
\[
 H_B(X)=(1-q_0)^2\lim_{m\to\infty}\sum_{j=0}^m q_0^j P(\rho^jX)
       \le (1-q_0)C .
\]
Telescoping a second time gives $G_B(X)\le C$.

Conversely $G_B\le C$ rules out growing poles by the Laplace argument above.
Its multiplier in place of $W_0(s)$ is
$\int e^{(s-1)u}B(u)\,du/(\Gamma_B(s-1/2))$, which is nonzero for $1/2<\Re s<1$ by the box formula. The uncentered sum again vanishes for all sufficiently negative $\log X$. Thus a constant upper bound for this positive sum above its volume suffices for both sides of \eqref{eq:last}.

\begin{corollary}\OrbHeading\label{Composite-cor:sign}\ignorespaces
The coefficient in \eqref{Composite-eq:kappa} satisfies $\kappa_*<-1/4$. Thus uniform boundedness of \eqref{eq:last} requires the double sum in \eqref{Composite-eq:cofactor} to grow with a \emph{positive} logarithmic main term.
\end{corollary}
\begin{proof}
The quadratic residues $1,2,3,4,6,8,9,12,13,16,18$ modulo $23$ give
$\sum_{n\le y}\chi(n)\le\min(5,\lfloor y\rfloor)$. By partial summation
$L(1/2,\chi)\le\sum_{n=1}^5 n^{-1/2}<4$. Also $\delta<3/4$ since
$\cos(3/4)\le1-(3/4)^2/2+(3/4)^4/24<3/4$. By Section~\ref{Composite-sec:real}, $D_C(1/2)>0$ and $\zeta(1/2)<0$. Hence
\[
 2\kappa_*=\zeta(1/2)(1-\delta L(1/2,\chi)/3)
            -\delta D_C(1/2)/3-1+2\delta/3<-1/2 .
\]
The assertion follows from \eqref{Composite-eq:cofactor}.\qedhere
\end{proof}

\section{Two positions in the arithmetic inequality}\label{Composite-sec:source}

\subsection{The field and the weight}

Let $L=K(i)$, $i^2=-1$, and $G=\operatorname{Gal}(L/\Q)$. The only quadratic subfield of $K$ is $\Q(\sqrt{-23})$, so $L$ is Galois of degree twelve and contains a square root of $-1$. For $\sigma\in G$ let
\[
 \Lambda_\sigma(p^j)=
 \sum_{\substack{\mathfrak p\mid p\ \text{in }L\\
       \sigma x\equiv x^{p^j}\bmod\mathfrak p\ \text{for all }x\in\mathcal O_L}}
                  \log N\mathfrak p .
\]
For $q>1$ and positive arguments set
\[
 \varphi(v)=2\big(\min(1,q/v)-\max(1/2,1/v)\big)_+,\qquad
 w_0(y)=\int_0^\infty\varphi(yv)\varphi(v)\,dv .
\]
This is ordinary Lebesgue measure $dv$. The bump $w_0$ is continuous and supported in $[1/(2q),2q]$. Its Mellin transform is
\begin{align*}
 \widehat\varphi(s)&=2\left(\int_1^q v^{s-1}\,dv\right)
                        \left(\int_{1/2}^1 v^{-s}\,dv\right),\\
 W_0(s)&=\widehat\varphi(s)\widehat\varphi(1-s),\qquad
 W_0(1)=2(q-1)\log 2\log q .
\end{align*}
Indeed write $\varphi(v)=2\int_{1/2}^1\ind_{1<uv\le q}\,du$ and change variables twice. A zero of a nonconstant interval factor requires $\Re s=0$ or $\Re s=1$. Thus the open strip in Proposition~\ref{Composite-prop:transfer} is free of zeros of $W_0$.

\subsection{The cited inequality}
For $\sigma\in G$ define
\begin{equation}\label{Composite-eq:e}
 E_\sigma(u)=
 \frac{\displaystyle\sum_{p>Q,\ j\ge1}\Lambda_\sigma(p^j)w_0(p^j/e^u)
                   -W_0(1)(e^u+1)}{e^{u/2}} .
\end{equation}
The restriction is on the base $p$. It discards every power of
$p\le Q$, including those above $Q$. I use the following estimate
of Alp\"oge, Anonymous and Claude in the edition of Sernau and Claude
\cite{S}. For this field there exist $q>1$, $Q\in\Z_{\ge1}$ with
$Q\ge(2q)^2$ and $C_0\ge0$ such that
\begin{equation}\label{Composite-eq:external}
 E_\sigma(u)\le C_0(3u+2\log 2)
 \qquad(\sigma\in G,\ u\ge\log(2q)).
\end{equation}

To see the order of the quantifiers, consider
\SN{New/Zeta/RiemannHypothesis/ErrorTerms.lean\#L47-L64}{\texttt{ExplicitFormula.exists\_hasLadderBound}}.
For a Galois number field over $\Q$ containing a square root of $-1$,
it supplies the same $q,Q,C_0$ before any choice of
$u\ge\log(2q)$, length $N\ge1$, labels $\tau_j\in G$ or real
amplitudes $y_j>0$. Its inequality is
\[
 \sum_{0\le j<i<N} y_i y_j E_{\tau_j\tau_i^{-1}}((i-j)u)
 \le C_0\sum_{i=0}^{N-1} y_i^2\big((i+1)u+\log N\big).
\]
Take $N=2$, $(\tau_0,\tau_1)=(\sigma,1)$ and $y_0=y_1=1$.
Only $(j,i)=(0,1)$ remains. The right side is
$C_0((u+\log2)+(2u+\log2))$. This is the
\SN{New/Zeta/RiemannHypothesis/ErrorTerms.lean\#L129-L142}{two-position estimate}
before the last simplification in the source.
The definitions of
\SN{Lib/LFunction/Artin/Frobenius.lean\#L120-L126}{the Frobenius coefficient},
\SN{Lib/LFunction/PrimeError.lean\#L24-L35}{the restriction on primes},
\SN{Lib/LFunction/Artin/OneSidedBound.lean\#L39-L52}{the error}
and the
\SN{Lib/Analysis/Mellin/Window.lean\#L55-L64}{autocorrelation}
fix all normalizations in \eqref{Composite-eq:e}. The arithmetic argument uses
\SN{New/Zeta/CastelnuovoSeveri.lean\#L1-L12}{upper and lower height estimates}.

\subsection{The positive average}

\begin{proof}[Proof of Theorem~\ref{Composite-th:main}]
Put $h(\sigma)=1-\delta\ind_{\sigma|_K=1}$. Two of the twelve elements restrict to the identity on $K$. Thus $h\ge1-\delta>0$ and $|G|^{-1}\sum_\sigma h(\sigma)=\mu$.

Fix an unramified $p$ and $j\ge1$. At each $\mathfrak p$ above $p$, precisely the $j$th power of its Frobenius satisfies the congruence in $\Lambda_\sigma$. These elements have conjugate restrictions to $K$. If the residue degree is $f$, the $12/f$ primes above $p$ each supply $f\log p$. Therefore
\begin{equation}\label{Composite-eq:av}
 \frac1{12}\sum_{\sigma\in G}h(\sigma)\Lambda_\sigma(p^j)
    =(1-\delta\ind_{g_p^j=1})\log p=\lambda(p^j).
\end{equation}
Multiply \eqref{Composite-eq:external} by $h(\sigma)/12$ and sum. This preserves the inequality. For a fixed omitted or ramified base the window requires
\[
 \log X-\log(2q)\le j\log p\le\log X+\log(2q).
\]
This gives at most $1+2\log(2q)/\log p$ exponents, each with coefficient $O_L(\log p)$. There are only finitely many such primes. With $X=e^u$ we obtain
\[
 X^{-1/2}\left(\sum_n\lambda(n)w_0(n/X)-\mu W_0(1)X\right)
 \le \mu C_0(3\log X+2\log2)+O_{L,q,Q}(X^{-1/2}).
\]
Here the extra $+1$ in the external main term has also been absorbed into the error. This proves \eqref{Composite-eq:input}. Apply Proposition~\ref{Composite-prop:transfer}.
\end{proof}

\section{The signed mean}\label{Composite-sec:free}

I now work without \eqref{Composite-eq:external}. I use the three positive
functions from \cite[\S4.1]{Signed} to compute a mean of \eqref{eq:last}.

For $u_n=\pi n^2 e^{2v}$ put
\[
 k_0(v)=e^{v/2}\sum_{n\ge1}(4u_n^2-6u_n)e^{-u_n},\qquad
 \mathcal K=k_0*k_1*k_2,
\]
where $k_1,k_2$ are from Section~\ref{Composite-sec:real}. All three factors are strictly positive and even. For $k_0$ apply $\partial_v^2-1/4$ to the Jacobi transformation for $e^{v/2}\sum_{n\ge1}e^{-u_n}$. This kills the defect, which is a linear combination of $e^{v/2}$ and $e^{-v/2}$. For $v\ge0$ each summand of $k_0$ is positive. With the convention
$\mathcal B f(z)=\int_{\R}e^{-zv}f(v)\,dv$,
evenness and integration give
\[
 \mathcal B k_0(s-1/2)
   =\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s).
\]
Together with the other two transforms this gives
$\mathcal B\mathcal K(\nu-1/2)=0$ for every nontrivial zero $\nu$ of $\zeta$ or $\zeta_K$.

\begin{theorem}\OrbHeading\label{Composite-th:mean}\ignorespaces
Extend $\Cs$ by the same finite sum for $0<X<1$, where it vanishes. Then
\[
 \lim_{t\to\infty}
 \frac{\int_\R\mathcal K(v)\Cs(e^{t-v})\,dv}{\int_\R\mathcal K(v)\,dv}
   =\LL(1/2)+D_b'(1/2)
    -\frac{\delta}{2}\sum_p\frac{\chi(p)\log p}{p}
    -\sum_{p,\ j\ge3}\frac{\lambda(p^j)}{p^{j/2}} .
\]
The right side is the constant $c_W$ of \cite[(51)]{Signed}.
\end{theorem}
\begin{proof}
I shift the contour for $P$ exactly as in \eqref{Composite-eq:P}, retaining
all nontrivial zeros. For $t\ge0$ this gives
\begin{equation}\label{Composite-eq:full}
 P(e^t)=\LL(1/2)+\sum_\nu d_\nu\M(\nu)e^{(\nu-1/2)t}
               +O(e^{-t/2}).
\end{equation}
The sum now ranges over all distinct nontrivial zeros. Its coefficients are absolutely summable. For negative $t$ the difference between $P(e^t)$ and the constant plus the series is still $O(e^{-t/2})$ by the finite support on the left and $0<\Re\nu<1$.

Each $k_i$ is comparable in its two tails to $\exp(a_i|v|-b_i e^{p_i|v|})$ for some $a_i,b_i>0$ with $(p_0,p_1,p_2)=(2,2,1)$, by its first term. Thus $\mathcal K$ has the effective bound
\begin{equation}\label{Composite-eq:tail}
        \mathcal K(v)\ll\exp\!\left(-\frac{2\pi}{\sqrt{23}} e^{|v|/2}\right).
\end{equation}
Indeed $(b_0,b_1,b_2)=(\pi,\pi/23,2\pi/\sqrt{23})$. When $\sum_i v_i=v$, apply the arithmetic-geometric mean inequality to $b_0 e^{2|v_0|}, b_1 e^{2|v_1|}$ and two copies of $b_2e^{|v_2|}/2$. Their sum is at least $(4\pi/\sqrt{23}) e^{|v|/2}$. Reserve half this decay and convolve the remaining bounded integrable factors. Termwise convolution in \eqref{Composite-eq:full} is justified. It eliminates every zero term and gives $\LL(1/2)\int\mathcal K+O(e^{-t/2})$.

Subtract the prime ideal estimates for $\Q(\sqrt{-23})$ and $\Q$,
then remove the higher powers. This gives
$\sum_{p\le x}\chi(p)\log p=O(x/\log^2 x)$. Thus the series at squares converges
by partial summation. The transition of $\Phi$ costs $o(1)$ by bounded
variation. All three corrections in \eqref{Composite-eq:correction} are bounded on
the full real axis and have the indicated limits. Dominated convergence
proves the formula.
\end{proof}

It follows, for example, that the double sum in \eqref{Composite-eq:cofactor} has normalized $\mathcal K$-mean $-\kappa_* t+O(1)$ at $X=e^t$, even without \eqref{Composite-eq:external}. Here one can set the sum to zero below $X=2$. Evenness preserves the linear term. The same signed mean discards every growing zero term. A bound on that mean cannot on its own exclude any of them.

\section{Averaging the cofactor sum}\label{Composite-sec:rows}

Fix $0<\eta<\log2-8\beta$, and put $R'=Re^\eta<2$. For a large real $T$ use $r=\lceil T\rceil$ throughout the interval
\[
                         I_T=[T,T+4\log T].
\]
Let $\sigma_r$ be the convolution of $r$ uniform probability measures on $[0,\eta/r]$. Define
\begin{align*}
 \Phi_r(v)&=\int\Phi(v-y)\,d\sigma_r(y),&
 \Cs_r(e^t)&=\int\Cs(e^{t+y})\,d\sigma_r(y),\\
 Y_0&=(D_0r)^2,&
 Y_{p,t}&=\min(e^t/p,Y_0),
\end{align*}
where $D_0$ is a sufficiently large fixed constant. Write
\begin{equation}\label{Composite-eq:thin}
 S_r(t)=\sum_p\sum_{2\le k<R'Y_{p,t}}
       \Big(\sum_{F\in\bF}c_F F(p)F(k)\Big)
       \frac{\log p}{\sqrt{pk}}\Phi_r(\log(k/Y_{p,t})).
\end{equation}
At $p\mid k$ I keep $F(p)F(k)$ as written. Since $2\le k<R'e^t/p$
and $R'<2$, all these primes satisfy $p<e^t$.
For $X=e^t$ summing $\pi(R'X/k)$ over $2\le k\ll(\log X)^2$ gives
$O(X\log\log X/\log X)$ pairs.

\begin{lemma}\OrbHeading\label{Composite-lem:short}\ignorespaces
Uniformly for $t\in I_T$,
\[
                    \Cs_r(e^t)=-S_r(t)-\kappa_*t+O(1).
\]
\end{lemma}
\begin{proof}
Average \eqref{Composite-eq:proper} and \eqref{Composite-eq:correction} before changing the cutoff. The bounds for the terms $j\ge3$ and the square calculation of Theorem~\ref{Composite-th:cofactor} are uniform under translations $0\le y\le\eta$, and the logarithmic main term changes by $O(1)$. It remains to truncate the $j=1$ argument in
\[
              T_{F,r}(Y)=\int T_F(Ye^y)\,d\sigma_r(y)
\]
at $Y_0$. For $Y\ge1$ the bound we need is
\begin{equation}\label{Composite-eq:fast}
 |T_{F,r}(Y)-\ell_F|\ll\sqrt Y\,(C_1r/\sqrt Y)^r
                          \qquad(r\ge4).
\end{equation}

Use the annular difference of Lemma~\ref{Composite-lem:lattice} with $\Phi_r$ in place of $\Phi$. Its support lies in $[1,2R']$ and its integral still vanishes, by averaging over the dilations. Differentiating separate interval measures gives
$\|\Phi_r^{(j)}\|_\infty\le\|\Phi\|_\infty(2r/\eta)^j$ for $j\le r$.
On the annulus the functions $Q_i^{-1/2}$ and $\log Q_i$ in each unit direction are analytic on disks of a fixed radius and bounded there. The same holds for $y^{-1/2},\log y$ in the one-dimensional case. Consequently each directional derivative of order $r$ of the profile has $L^1$ norm at most
\[
            C_2^r r!\sum_{j=0}^r (2r/\eta)^j/j!\le(C_3r)^r .
\]
Indeed take the Taylor polynomial of $\Phi_r$ at the real argument through order $r$. Cauchy's coefficient estimate applies to the prefactor times the $j$th power of the analytic increment of the argument. These bounds cost $C_2^r$ uniformly for $j\le r$ and $1\le a\le2$. No analytic continuation of $\Phi_r$ is required.

Integrate by parts $r$ times in the frequency direction. The zero frequency is zero and the sum of inverse $r$th powers of nonzero lattice lengths is uniformly bounded for $r\ge4$. The frequency scale is $\sqrt Y$ on the plane and $Y$ on the line. This gives the right side of \eqref{Composite-eq:fast} for the dyadic difference. Summing the geometric tail to the limit $\ell_F$ proves \eqref{Composite-eq:fast}.

Choose $D_0>e^4 C_1$. For large $T$ the right side of
\eqref{Composite-eq:fast} at $Y_0$ is $O(r e^{-4r})=O(e^{-3T})$ and decreases
for $Y\ge Y_0$. Thus wherever the truncation acts, both inner sums
equal $\ell_F+O(e^{-3T})$. Since $I_T\subset[T,2T]$ for large $T$
and $\sum_{p\le e^{2T}}\log p/\sqrt p\ll e^T$, the total cost is
$O(e^{-2T})$.
\end{proof}

\subsection{The rate for each sign}

Put $V_r(t)=S_r(t)+\kappa_*t$. For $x\in\R$ write $x_+=\max(x,0)$. Define
\[
 \alpha=\sup\big(\{0\}\cup
          \{\Re\nu-1/2:\Re\nu>1/2,\ d_\nu\ne0\}\big).
\]
In particular $0\le\alpha\le1/2$. I use the convention
$A(T)\le\exp(o(T))$ for a nonnegative quantity when
$\log(1+A(T))=o(T)$, with the limit taken on the indicated sequence.

\begin{theorem}\OrbHeading\label{Composite-th:rows}\ignorespaces
For either choice of sign,
\begin{equation}\label{Composite-eq:exponent}
 \lim_{T\to\infty}\frac1T
 \log\left(1+\int_{I_T}(\pm V_{\lceil T\rceil}(t))_+\,dt\right)=\alpha .
\end{equation}
In particular $\sup_{X\ge1}|\Cs(X)|<\infty$ is equivalent to the existence of a single sequence $T_j\to\infty$ along which
\begin{equation}\label{Composite-eq:goal}
 \int_{I_{T_j}}\big(-\kappa_* t-S_{\lceil T_j\rceil}(t)\big)_+\,dt
                       \le \exp(o(T_j)).
\end{equation}
One may replace $-\kappa_*t$ in this last condition by zero.
\end{theorem}
\begin{proof}
Put $z_\nu=\nu-1/2$. The growing part of \eqref{Composite-eq:full}, after the interval averages, is
\[
 A_r(t)=\sum_{\Re z_\nu>0}d_\nu\M(\nu)m_r(z_\nu)e^{z_\nu t},
 \qquad
 m_r(z)=\left(\frac{e^{\eta z/r}-1}{\eta z/r}\right)^r.
\]
This is real by conjugate pairing. On $0\le\Re z\le1/2$ we have $|m_r(z)|\le e^{\eta/2}$ by the probability integral. At each fixed $z$, $m_r(z)\to e^{\eta z/2}\ne0$, with the removable value $m_r(0)=1$. Lemmas~\ref{Composite-lem:exact} and \ref{Composite-lem:short} give
\[
                V_r(t)=-A_r(t)+O(1)\qquad(t\in I_T).
\]
The bound $|A_r(t)|\ll \exp(\alpha\max(t,0))$ holds on the full real axis with a constant independent of $r$. This proves the upper bound in \eqref{Composite-eq:exponent} and settles the case $\alpha=0$.

For the lower bound I adapt the proof of \cite[Lemma~4.1]{Signed} to
multipliers that vary with $T$. Suppose $\alpha>0$.
The convolution in Theorem~\ref{Composite-th:mean} gives $\mathcal K*A_r=0$. Fix a growing $z_*=z_\nu$ with nonzero coefficient. I construct a function $H_*$ with
\[
 |H_*|\le C_*\mathcal K,\qquad
 \mathcal B H_*(z)=\frac{\mathcal B\mathcal K(z)}{(z-z_*)^{m_*}},
            \qquad m_*=\ord_{z_*}\mathcal B\mathcal K .
\]
For each factor $k$ whose transform vanishes at $z_*$, replace it by
\[
 e^{z_*v}\int_{-\infty}^{v} e^{-z_*u}k(u)\,du
          =-e^{z_*v}\int_v^\infty e^{-z_*u}k(u)\,du .
\]
The derivative minus $z_*$ times this function equals $k$, so the transform is divided by $z-z_*$. Repeat through the multiplicity in that factor. At every step the result is bounded in modulus by a constant times the original $k_i$. Indeed on the right the right-hand integral has this bound by the tail comparison above and $e^{p_i y}\ge1+p_i y$ for $y\ge0$. On the left use the left-hand integral. On compact intervals use strict positivity. Convolving the three resulting factors gives $H_*$.

Only the selected exponential remains in $H_* * A_r$. The multiplier $\M(\nu)$ is nonzero by \eqref{Composite-eq:H}, and $m_r(z_*)$ stays bounded away from zero for all large $r$. Thus for $t_0=T+2\log T$ and either sign,
\begin{equation}\label{Composite-eq:isolate}
 [\mathcal K*(\pm A_r)_+](t_0)
       =\tfrac12[\mathcal K*|A_r|](t_0)
       \gg_* e^{(\Re z_*) t_0}.
\end{equation}
The contribution from $|v|>2\log T$ is $O(e^{\alpha t_0-c' T})$ for some $c'>0$ independent of $z_*$ and $r$. This follows from \eqref{Composite-eq:tail} after allowing a factor $e^{|v|/2}$. Choose $\Re z_*$ arbitrarily close to $\alpha$ with $\alpha-\Re z_*<c'/2$. The omitted contribution is then negligible. The remaining values $t_0-v$ belong to $I_T$. Since $\mathcal K$ is bounded and the error in replacing $-A_r$ by $V_r$ is bounded, \eqref{Composite-eq:isolate} gives the lower exponential rate $\Re z_*$ for both integrals. Taking the supremum proves the limit. There is no need for a zero attaining $\alpha$.

If \eqref{Composite-eq:goal} holds, the limit forces $\alpha=0$. All terms of \eqref{Composite-eq:full} are then bounded for $t\ge0$, with summable majorants, and Lemma~\ref{Composite-lem:exact} proves the uniform bound. Conversely a bounded $\Cs$ gives a bounded $\Cs_r$ and hence $V_r=O(1)$ on every late interval. Finally changing the linear term in \eqref{Composite-eq:goal} costs at most $O(T\log T)$ by the Lipschitz property of the positive part. This preserves the subexponential condition.
\end{proof}

\section{Products just above the cutoff}\label{Composite-sec:band}

A further difference removes every small prime from the test. Fix $h>0$ so that $R''=R'e^h<2$. Keep the same $r$ at both endpoints, including when $t+h$ lies beyond $I_T$. For $X=e^t$ put
\[
 W_{r,h}(v)=\Phi_r(v-h)-\Phi_r(v).
\]
This weight is zero outside $0<v<\log R''$. Define
\begin{equation}\label{Composite-eq:band}
 \boxed{\displaystyle
 B_{r,h}(t)=\sum_{\substack{p>X/Y_0,\ k\ge2\\ X<pk<R''X}}
  b(pk)\frac{\log p}{\sqrt{pk}}\,W_{r,h}(\log(pk/X)).}
\end{equation}
Since $k\ge2$ and $R''<2$, we have $p<X$. Also $k<R''Y_0=O((\log X)^2)$. For large $T$, $p>k$, so $p$ is the unique largest prime factor of $pk$. No product is repeated. The coefficient is the original $1-\delta r_0(pk)/4$.

\begin{proof}[Proof of Theorem~\ref{Composite-th:second}]
I difference \eqref{Composite-eq:proper} after averaging and \emph{before}
replacing either argument by $Y_0$. The terms of order $j\ge3$
cost $O(1)$ and the squares contribute $-\kappa_*h+O(1)=O(1)$.
The first powers give
\[
 -\sum_p\frac{\log p}{\sqrt p}\sum_F c_F F(p)
       \{T_{F,r}(Xe^h/p)-T_{F,r}(X/p)\}.
\]
If $p\le X/Y_0$, both arguments are at least $Y_0$. By
\eqref{Composite-eq:fast} the difference is $O(e^{-3T})$, and the total cost is
$O(e^{-2T})$. For every $p>X/Y_0$ I keep both arguments, including
when $X/Y_0<p\le Xe^h/Y_0$. The inner difference now has exactly the
weight $W_{r,h}$, supported on $X<pk<R''X$ up to its zero endpoints.
Since $p>k$, multiplicativity gives the coefficient $b(pk)$.
By \eqref{Composite-eq:correction},
\begin{equation}\label{Composite-eq:difference}
 \Cs_r(e^{t+h})-\Cs_r(e^t)=-B_{r,h}(t)+O(1)\qquad(t\in I_T).
\end{equation}

A bounded $\Cs$ therefore gives $B_{r,h}=O(1)$.
For the converse repeat the argument of Theorem~\ref{Composite-th:rows} with
$m_r(z)$ replaced by $(e^{hz}-1)m_r(z)$. This multiplier is bounded
uniformly on $0\le\Re z\le1/2$ and has a nonzero limit at every fixed
$z$ with $\Re z>0$. The isolation in \eqref{Composite-eq:isolate} gives
\begin{equation}\label{Composite-eq:bandrate}
 \lim_{T\to\infty}\frac1T
 \log\left(1+\int_{I_T}(\pm B_{r,h}(t))_+\,dt\right)=\alpha .
\end{equation}
Either subexponential bound along one sequence forces $\alpha=0$.
Equations \eqref{Composite-eq:full} and \eqref{Composite-eq:correction} then give the
uniform bound.
\end{proof}

\subsection{The mean on the same interval}
\begin{theorem}\OrbHeading\label{Composite-th:band}\ignorespaces
Put $t_0=T+2\log T$ and $r=\lceil T\rceil$. Then
\begin{equation}\label{Composite-eq:bandmean}
 \lim_{T\to\infty}
 \frac{\int_{I_T}\mathcal K(t_0-t) B_{r,h}(t)\,dt}
      {\int_{I_T}\mathcal K(t_0-t)\,dt}
                            =-\kappa_*h>h/4 .
\end{equation}
The bound \eqref{Composite-eq:uniform} is equivalent to boundedness of the same averages with $B_{r,h}$ replaced by $|B_{r,h}|$ along one unbounded sequence of $T$. A subexponential bound along that sequence also suffices.
\end{theorem}
\begin{proof}
I sharpen the square calculation for a difference of fixed length $h$. For $F\in\bF$ write
\[
 f_F(v)=T_F(e^{v+h})-T_F(e^v).
\]
This is continuous, vanishes for $v\le-h$ and is $O_h(e^{-13v/4})$ for $v\ge0$. Since $T_F$ has limits zero and $\ell_F$ at the two ends,
$\int_\R f_F(v)\,dv=h\ell_F$.
The ordinary prime ideal theorem gives
\[
 \sum_{p\le x}\Lambda_F(p^2)=r_F x+o(x).
\]
For $A$ this follows from $\Lambda_A(p^2)=2\log p$ away from $23$. For $C$ use $\tau(g_p^2)=\tau(g_p)+1-\epsilon(g_p)$ and the prime ideal theorem for $\Q$, the quadratic subfield and $K$, via \eqref{Composite-eq:Fc}. Powers of order at least two in their prime ideal counts cost $O(\sqrt x\log x)$.

For each fixed interval $[a,b]$, partial summation over
$e^{(t-b)/2}\le p\le e^{(t-a)/2}$ gives
$\sum\Lambda_F(p^2)/p\to r_F(b-a)/2$. Total variations on unit intervals are uniformly bounded by Chebyshev. Approximate $f_F$ on compact intervals by step functions and use its tails to get
\[
 \sum_p \frac{\Lambda_F(p^2)}{p} f_F(t-2\log p)
                     \longrightarrow \tfrac12r_F h\ell_F .
\]
Averaging over $t+y$, $0\le y\le\eta$, preserves the limit uniformly in the choice of probability measure. For $j\ge3$ the corresponding differences tend to zero by absolute domination. The difference of $A_*$ tends to zero by Lemma~\ref{Composite-lem:exact}. With $P_r(e^t)=\int P(e^{t+y})\,d\sigma_r(y)$ the first-power estimate in the proof of Theorem~\ref{Composite-th:second} now gives, uniformly on $I_T$,
\[
       P_r(e^{t+h})-P_r(e^t)=-B_{r,h}(t)-\kappa_* h+o(1).
\]
By \eqref{Composite-eq:full} the convolution of the left side with $\mathcal K$ on the entire real axis tends to zero uniformly in $r$. Every zero term vanishes and the constant subtracts out. Restricting to $I_T$ changes this by $o(1)$. Indeed $|P_r(e^s)|\ll 1+e^{s/2}$ for all real $s$ by $\lambda\le\Lambda$ and Chebyshev. The discarded integral is therefore
\[
 \ll (1+e^{t_0/2})
   \int_{|v|>2\log T}\mathcal K(v)e^{|v|/2}\,dv
 \ll (1+e^{t_0/2})\exp\!\left(-\frac{2\pi}{\sqrt{23}}T\right)=o(1).
\]
Since the denominator tends to $\int\mathcal K>0$, this proves \eqref{Composite-eq:bandmean}.

If $\Cs$ is uniformly bounded then $B_{r,h}$ is uniformly bounded on the intervals by \eqref{Composite-eq:difference}. Conversely, a growing mode forces exponential growth of the weighted absolute integral by \eqref{Composite-eq:isolate} with the difference multiplier. The same tail estimate applies. This proves the last assertion.
\end{proof}

\subsection{Consecutive values of the original sum}

The signed mean gives long runs near $c_W$ even without \eqref{Composite-eq:external}.
I recall the proof because the quantifier here differs from
\eqref{Composite-eq:uniform}.

\begin{theorem}[{\cite[Theorem~9.3]{Signed}}]\OrbHeading\label{Composite-th:runs}\ignorespaces
There is a constant $a>0$ such that for every sufficiently large $X$
the interval
\[
                       [X,X(\log X)^4]
\]
contains at least $\lfloor\sqrt X\exp(a\sqrt{\log X})\rfloor$ consecutive integers $N$ on which
\[
                         |\Cs(N)-c_W|\ll\exp(-a\sqrt{\log X}) .
\]
\end{theorem}
\begin{proof}
For a fixed field $F=\Q,\Q(\sqrt{-23})$ or $K$, the classical prime ideal theorem gives, for some $b>0$ common to these three fields,
\[
             \sum_{n\le x}\Lambda_F(n)=x+O(xe^{-b\sqrt{\log x}}).
\]
For $\Q$ use the classical prime number theorem with its zero-free region. For the other two fields use \cite[Theorem~1.1, (1.6)]{HM}, partial summation and the elementary bound on higher powers. A fixed exceptional term would also be absorbed after decreasing $b$.

Subtract the estimates for the quadratic and rational fields. After removing powers this bounds $\sum_{p\le x}\chi(p)\log p$ by the same error. Hence the square correction in \eqref{Composite-eq:correction} has its limiting value up to $O(e^{-b_1\sqrt{\log x}})$ by partial summation, with $b_1>0$. The higher powers have error $O(x^{-1/12})$ since for $p^j>x$ one can extract $x^{-1/12}$ and sum $\log p/p^{5j/12}$ for $j\ge3$. Thus
\[
 \Cs(x)=P(x)+c_W-\LL(1/2)+O(e^{-b_1\sqrt{\log x}}).
\]
Differentiate $P(e^t)$ and use the estimate for $\lambda$ by partial summation on $e^t<n<Re^t$. The volume term vanishes since $\int e^{v/2}\Phi'(v)\,dv=-\int J/\GG=0$. It follows, decreasing $b_1$ if necessary, that
\[
                       |P'(x)|\ll x^{-1/2}e^{-b_1\sqrt{\log x}}.
\]

Set $T=\log X$. The $\mathcal K$-average of $P(e^t)$ centered at $t_0=T+2\log T$ equals $\LL(1/2)+O(e^{-T/2})$ by the proof of Theorem~\ref{Composite-th:mean}. Restrict and renormalize it on $I_T$. The tail bound in Theorem~\ref{Composite-th:band} changes it by $O(e^{-cT})$ for some $c>0$. Positivity and continuity give a point $\xi\in[X,X(\log X)^4]$ where $P$ equals that restricted average. On at least one side of $\xi$ the interval contains a segment of length $2\sqrt X\exp(a\sqrt T)$ for $0<a<b_1/2$. The derivative estimate gives the desired bound throughout this segment, and the segment contains the stated number of consecutive integers.
\end{proof}

\section{Two signs at the large prime}

The reduction to \eqref{Composite-eq:band} gives an exact connection with the elliptic curve
\[
                    E:\quad y^2=x^3-x-1.
\]
\begin{proposition}
For $p\ne2,23$ let $a_p=p+1-\#E(\mathbb F_p)$ and $\omega_p=(-1)^{a_p}$. For every integer $1\le k<p$,
\begin{equation}\label{Composite-eq:trace}
 r_0(pk)=r_1(k)+r_0(k)\chi(p)+\big(r_0(k)-r_1(k)\big)\omega_p .
\end{equation}
\end{proposition}
\begin{proof}
The discriminant of the curve is $-16\cdot23$. Modulo an odd good prime the points with $y\ne0$ occur in pairs. The point at infinity and the roots of the cubic determine the parity of $\#E(\mathbb F_p)$, which is also the parity of $a_p$. The sign of the permutation on the three roots is $\chi(p)$ by the discriminant of the cubic. This gives the table
\[
\begin{array}{@{}lccccr@{}}
\toprule
g_p&\text{roots}&\chi(p)&\omega_p&(A(p),C(p))& r_0(pk)\\
\midrule
\text{identity}       &3& 1& 1&(2,2)&2r_0(k)\\
\text{transposition}  &1&-1& 1&(0,0)&0\\
\text{three-cycle}    &0& 1&-1&(2,-1)&2r_1(k)\\
\bottomrule
\end{array}
\]
For the last column use $3r_0(pk)=2A(p)A(k)+4C(p)C(k)$ by multiplicativity. Substitution proves \eqref{Composite-eq:trace}. At $k=1$ this says
$r_0(p)/4=(\chi(p)+\omega_p)/2$, the splitting indicator.
\end{proof}

\paragraph{Trace parity.}
A real polynomial in $a/\sqrt p$ approximating $(-1)^a$ with error strictly below one at every integer $|a|\le2\sqrt p$ must change sign at every consecutive pair. Its degree is at least $2\lfloor 2\sqrt p\rfloor$. The normalized symmetric-power traces are polynomials in $x=a_p/\sqrt p$ by $U_0=1$, $U_1=x$, $U_{m+1}=xU_m-U_{m-1}$. A fixed finite list spans polynomials of bounded degree. Thus uniform polynomial approximation on the whole integer range cannot by itself recover the parity with that accuracy. The argument imposes no such restriction on other methods for the actual prime sequence.

The large-prime coefficient in \eqref{Composite-eq:band} can now be written as
\[
 \left(1-\frac{\delta r_1(k)}4\right)
   -\frac{\delta r_0(k)}4\,\chi(p)
   -\frac{\delta(r_0(k)-r_1(k))}4\,\omega_p .
\]
The parity term disappears at precisely those cofactors with equal form counts. When both counts vanish the entire coefficient equals one. The absolute value in Theorem~\ref{Composite-th:band} is taken after the three terms have been combined over the entire interval of products.

\paragraph{The remaining estimate.}
I have evaluated the signed mean of $B_{r,h}$. Theorem~\ref{Composite-th:second}
requires control of a single sign after summing over the products at
each $t$. A direct proof of that estimate from the form counts would
remove \eqref{Composite-eq:external} from the proof of Theorem~\ref{Composite-th:main}.

\clearpage
\endgroup

\clearpage
\begingroup
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathcal P}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\ii}{\mathrm i}

\part{Reciprocal complex power towers}\label{partHidden}
\section{The two logarithms of \texorpdfstring{$-i$}{-i}}
The number $\delta=\cos\delta$ in the composite weight occurs
as the argument of a fixed point in Section~\ref{Quantization-fixed}.
I first consider the choice of logarithm in the iteration itself.
At the second step from $1$ the two choices give
$\exp(\pi/2)$ and $\exp(-3\pi/2)$ for $(-i)^i$.

Put \(L=i\pi/2\), \(\theta_n=(2n-1)\pi/2\) and \(P_0=T_0=z\in\C\).
I add each new base on the outside. For \(n\ge1\) set
\begin{equation}\label{Hidden-orbits}
 P_n=\exp\bigl((-1)^{n+1}LP_{n-1}\bigr),\qquad
 T_n=\exp(i\theta_n T_{n-1}).
\end{equation}
I call \(P\) the principal tower and \(T\) the tower with the angle retained.

\begin{theorem}\OrbHeading\label{Hidden-main}\ignorespaces
Both logarithms at level \(n\) give the base \(i^{2n-1}\).
On a common exponent \(x\), the ratio of the retained power to the
principal power equals \(\exp(2\pi i\lfloor n/2\rfloor x)\).
For \(z=1\) this gives \(P_1=T_1=i\) and \(T_2/P_2=e^{-2\pi}\).
For every \(z\in\C\), the sequence \(P_n\) has no finite limit.
\end{theorem}
\begin{proof}
At levels \(2m\) and \(2m+1\) the angles retained are respectively
\(-\pi/2+2\pi m\) and \(\pi/2+2\pi m\). This gives the ratio and
the two evaluations. If \(P_n\to p\), the odd and even steps give
\(p=e^{Lp}=e^{-Lp}\). Multiplication gives \(p^2=1\), but neither
\(1\) nor \(-1\) satisfies \(p=e^{Lp}\).
\end{proof}

The ratio formula compares the two maps at the same input. After the
second step the inputs themselves can differ. In Section~\ref{Hidden-finite}
I compute the retained orbit from 1. Section~\ref{Hidden-near} follows a
near return of the principal orbit from the same seed.

\section{The reciprocal pair}\label{Hidden-pair}

For \(a=e^L\) I use \(e^{Lx}\) for \(a^x\) and \(e^{-Lx}\) for
\((1/a)^x\). Here \(L\) can be any complex number. If I keep the
outer base fixed and alternate the inner bases, the two choices of
outer base give the recursion
\[
 (A_0,B_0)=(1,1),\qquad
 (A_{n+1},B_{n+1})=F_L(A_n,B_n)=(e^{LB_n},e^{-LA_n}).
\]
Thus \(A_1=a,\ A_2=a^{1/a}\) and \(A_3=a^{(1/a)^a}\). Write
\(g_L(x)=\exp(Le^{-Lx})\). Then
\[
 F_L^{\circ 2}(A,B)=(g_L(A),g_{-L}(B)).
\]
For imaginary \(L\), induction gives \(B_n=\overline{A_n}\).
For \(L=i\pi/2\) and \(z=1\), equation~\eqref{Hidden-orbits} gives
\[
 P_{2k}=B_{2k},\qquad P_{2k+1}=A_{2k+1}.
\]
In particular, \(P_n\) changes the outer base with the parity of \(n\).

Baker and Rippon \cite[Theorem 8.1, p.~195]{br} take
\(f_j(x)=e^{a_jx}\) and compose in the order
\(f_1\circ\cdots\circ f_n\). For \(a_{2k+1}=L,\ a_{2k}=\bar L\)
their criterion for non-terminating convergence is
\[
 L\in\{t e^{-\bar t}: |t|\le1\}.
\]
On the imaginary axis their two-step map is \(g_L\). The positive
imaginary boundary value has a short expression. Let \(d=\cos d\)
in \((0,1)\) and \(s=\sin d\). Since \(t=s+id\) has modulus one,
\[
 t e^{-\bar t}=(s+id)e^{-s}(d+is)=ie^{-s}.
\]
In fact on \(|t|=1\), writing \(t=e^{iu}\) gives argument \(u+\sin u\),
which increases strictly from 0 to \(2\pi\) as \(u\) runs from 0 to
\(2\pi\). The positive imaginary ray meets this curve at
\(u=\pi/2-d\). For \(0<r<1\), the corresponding argument equation is
\(u+r\sin u=\pi/2\), with \(0<u<\pi/2\). Along this ray
\[
 \frac{d}{dr}\log(r e^{-r\cos u})
 =\frac{1-r^2}{r(1+r\cos u)}>0.
\]
Thus the point at \(r=1\) is the endpoint. Baker and Rippon's criterion fixes the outer
coefficient. Theorem~\ref{Hidden-main} deals with the order in~\eqref{Hidden-orbits}.

\subsection*{Where the angle came from}
The cosine in Willans' formula \cite{willans} first drew my attention to
a phase and its reciprocal. For a positive integer \(j\) write
\[
 W(j)=\frac{(j-1)!+1}{j},\qquad r=e^{i\pi W(j)},\qquad
 \chi(j)=\left\lfloor\left|\frac{r+r^{-1}}2\right|^2\right\rfloor.
\]
The expression inside the floor is \(\cos^2(\pi W(j))\).
Thus \(\chi(j)=1\) precisely when \(r/r^{-1}=1\).
By Wilson's theorem this picks out the primes and \(j=1\).
Consequently \(\sum_{j=1}^m\chi(j)=1+\pi(m)\), where \(\pi(m)\)
counts primes up to \(m\). Willans' outer sum is
\[
 p_n=1+\sum_{m=1}^{2^n}
 \left\lfloor\left(\frac{n}{1+\pi(m)}\right)^{1/n}\right\rfloor.
\]
Indeed \(n^{1/n}<2\), so the summand is one for \(m<p_n\) and zero
afterwards. Bertrand's postulate gives \(p_n\le 2^n\).

With \(\log i=i\pi/2\), Euler's identity gives
\[
 \sin(\pi x/2)+i\cos(\pi x/2)=i^{1-x}.
\]
I used this identity twice. Taking \(x=1-4W(j)\) gives the phase
ratio \(r/r^{-1}\). Taking \(x=2-2n\) gives the base \(i^{2n-1}\).
Only the second substitution enters~\eqref{Hidden-orbits}.

\section{Size and direction}\label{Hidden-direction}
Write \(T_{n-1}=u+iv\) and set
\[
 d_n=\log_{10}|T_n|,\qquad
 \Phi_n=\theta_n u,\qquad \phi_n=\Phi_n-2\pi q_n\in(-\pi,\pi],
 \quad q_n\in\Z.
\]
I keep the full angle in the exponent and reduce only the argument
of the resulting complex number.

\begin{proposition}\OrbHeading\label{Hidden-step}\ignorespaces
The imaginary part of \(T_{n-1}\) gives the size of \(T_n\), and
the real part modulo \(4/(2n-1)\) gives its direction. More precisely,
\begin{align}
 d_n&=-\frac{\theta_n v}{\log 10},&
 T_n&=10^{d_n}(\cos\phi_n+i\sin\phi_n),\label{Hidden-polar}\\
 T_n'(z)&=i\theta_n T_n(z)T_{n-1}'(z),&
 |T_n'(z)|&=\prod_{j=1}^n\theta_j|T_j(z)|.\label{Hidden-distortion}
\end{align}
\end{proposition}
\begin{proof}
Split \(i\theta_n(u+iv)\) into \(-\theta_nv+i\theta_nu\).
An increase \(2\pi/\theta_n=4/(2n-1)\) in \(u\) gives one turn.
The chain rule and \(T_0'(z)=1\) give~\eqref{Hidden-distortion}.
\end{proof}
In particular, \(|T_n|>1\) exactly when \(v<0\). The derivative in
\eqref{Hidden-distortion} measures first-order sensitivity to the seed.
For the finite bounds below I propagate intervals through the maps.

\subsection*{Changing the parameter}
For either tower \(X_n=e^{\ell_n X_{n-1}}\), multiplication by the
\emph{next} logarithm gives
\[
 w_n=\ell_{n+1}X_n=\lambda_n e^{w_{n-1}},\qquad
 w_0=Lz,\qquad
 \lambda_n=\begin{cases}
 (-1)^n L& (X=P),\\
 (2n+1)L& (X=T).
 \end{cases}
\]
Here \(L=i\pi/2\) again. The two schedules have respectively bounded
and unbounded modulus. For background on nonautonomous exponential
iteration see Bara\'nski and Karpi\'nska \cite{bk}.

The retained parameters lie halfway between \(in\pi\) and \(i(n+1)\pi\).
If I hold \(\lambda=ik\pi\) fixed with \(k\in\Z\setminus\{0\}\), then
under \(w\mapsto\lambda e^w\)
\[
 0\longmapsto\lambda\longmapsto(-1)^k\lambda
 \longmapsto(-1)^k\lambda.
\]
The last point has multiplier of modulus \(|k|\pi\).
In the pair coordinates \(F_\lambda(1,1)=(\sigma,\sigma)\) with
\(\sigma=(-1)^k\). This pair is fixed and
\(g_\lambda'(\sigma)=k^2\pi^2\). These are fixed-parameter calculations.

\section{The seventh angle}\label{Hidden-finite}
I now take \(T_0=1\). The first two values are \(T_1=i\) and
\(T_2=e^{-3\pi/2}\). The third has modulus one and angle
\(5\pi T_2/2\). The next four rows follow from~\eqref{Hidden-polar}.
The entries are rounded after the calculation.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
\(n\)&\(d_n\)&\(\Re T_n\)&\(\Im T_n\)\\
\midrule
3&\(0\)&\(0.997512\)&\(0.0704961\)\\
4&\(-0.336641\)&\(-0.0125998\)&\(-0.460465\)\\
5&\(2.82711\)&\(660.976\)&\(-118.998\)\\
6&\(892.967\)&\(-3.77381\cdot10^{892}\)&\(-8.46506\cdot10^{892}\)\\
\bottomrule
\end{tabular}
\end{center}
In particular, \(|T_6|\simeq9.26817\cdot10^{892}\). Equation~\eqref{Hidden-polar}
determines \(d_7\) and \(\Phi_7\) separately.

\begin{proposition}[Finite computation]\OrbHeading\label{Hidden-digits}\ignorespaces
For the retained tower from 1, \(q_7<0\) has 894 digits in absolute
value. With \(J=\lfloor d_7\rfloor\), the absolute value of \(q_8\)
has exactly \(J+1\) digits. The seventh angle and the two subsequent
logarithmic sizes satisfy
\begin{align*}
 |\phi_7+2.84955031505|&<5\cdot10^{-12},\\
 |10^{-893}d_7-7.50719|&<5\cdot10^{-6},\\
 |10^{-d_7}d_8-2.94612|&<5\cdot10^{-6}.
\end{align*}
\end{proposition}
\begin{proof}
I used the ball arithmetic in \texttt{checks/Hidden/Check.py} with 4096 bits of
working precision. The initial values 1 and \(i\) are exact.
Complex exponentiation through level six encloses \(T_6\).
I compute turns before multiplying by \(2\pi\). The ball for
\(13\Re T_6/4\) lies strictly between two consecutive half integers.
Its nearest integer \(q_7\) satisfies
\(-10^{894}<q_7<-10^{893}\). Multiplying the remainder by \(2\pi\)
gives the displayed bound for \(\phi_7\). For comparison,
\[
 |\Phi_7|\simeq7.70625\cdot10^{893},\qquad
 \cos\phi_7\simeq-0.957658,\qquad
 \sin\phi_7\simeq-0.287909 .
\]
For the two sizes I use
\[
 d_7=-\frac{13\pi}{2\log 10}\Im T_6,\qquad
 \frac{d_8}{10^{d_7}}=-\frac{15\pi}{2\log 10}\sin\phi_7.
\]
I obtain a unique \(J\) by taking the floor of the whole ball for
\(d_7\). This leaves \(0.24051<d_7-J<0.24052\). Hence
\[
 6.248<-\frac{15}{4}\cos\phi_7\,10^{d_7-J}<6.249.
\]
The middle expression equals \(10^{-J}|\Phi_8|/(2\pi)\).
Rounding to the nearest integer changes the absolute turn count
by at most \(1/2\). Since \(J>4\), this puts \(|q_8|\) strictly
between \(10^J\) and \(10^{J+1}\).
\end{proof}

For direct reduction of \(\Phi_8\) the size of the input matters.
In fact
\[
 \log_{10}|\Phi_8|=d_7+\log_{10}\!\left(\frac{15\pi}2|\cos\phi_7|\right)
 \simeq d_7+1.35342 .
\]
A relative error \(\delta\) in \(\Re T_7\) changes the unreduced angle
by \(\delta\Phi_8\). To bound that change by one radian from a relative
error bound alone requires a bound of order \(10^{-d_7}\). This explains
the cost of direct reduction. A formula for \(\Re T_7\) modulo \(4/15\)
would also give \(\phi_8\). I have computed the length of the turn
count while leaving \(\phi_8\) undetermined. Its sine is needed in
\[
 d_9=-\frac{17\pi}{2\log 10}\,10^{d_8}\sin\phi_8 .
\]

\section{A near return}\label{Hidden-near}
For \(P_0=1\) I obtain
\begin{align*}
 P_7&\simeq0.00536824-0.000671834i,& |P_7|&\simeq0.00541012,\\
 P_8&\simeq0.998910-0.00842342i,& |P_8-1|&\simeq0.00849369 .
\end{align*}
To see why \(P_8\) comes close to 1, put \(r=(\pi/2)|P_7|\).
The exponential series gives
\[
 |P_8-1+LP_7|\le \tfrac12 r^2 e^r,\qquad r\simeq0.00849819.
\]
Eight is even, so \(P_n\) and \(P_{n+8}\) take the same next
logarithm. I followed these two values for seven more steps.
\begin{center}
\begin{tabular}{@{}rr@{\qquad\qquad}rr@{}}
\toprule
\(n\)&\(|P_{n+8}-P_n|\)&\(n\)&\(|P_{n+8}-P_n|\)\\
\midrule
0&\(0.00849369\)&4&\(1.19543\)\\
1&\(0.0134305\)&5&\(21.5912\)\\
2&\(0.102554\)&6&\(2870.02\)\\
3&\(0.162624\)&7&\(4.23289\cdot10^{525}\)\\
\bottomrule
\end{tabular}
\end{center}
The gap increases at every displayed step. Theorem~\ref{Hidden-main} rules
out a common finite limit independently of these computations.
Neither the eight comparisons nor the large value of \(d_8\) decides
the limiting behavior of \(T_n\).

I checked the rounding intervals and integer parts in
Sections~\ref{Hidden-finite} and~\ref{Hidden-near} by ball arithmetic.
Direct complex exponentiation and~\eqref{Hidden-polar} give the same
seventh angle to the precision shown at 1200 and 1500 decimal digits.
\endgroup

\begingroup
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathcal P}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\ii}{\mathrm i}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\val}{v_2}
\newcommand{\ds}{s_2}
\newcommand{\Ga}{\Gamma}
\newcommand{\vp}{\varpi}
\newcommand{\TT}{\mathrm{T}}
\newcommand{\eff}{\mathrm{eff}}
\newcommand{\res}{\operatorname{Res}}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\kH}{\kappa_{H}}

\section{Parabolic quantization at the Dottie point}\label{Quantization-intro}
I return to the reciprocal pair of Section~\ref{Hidden-pair} and
now vary $L$ near the point where two fixed points coalesce.
I keep the logarithms \(L\) and \(-L\) fixed. One step of the two
alternating towers is
\[
 F_L(P,M)=(e^{LM},e^{-LP}),\qquad
 F_L^{\circ2}(P,M)=(g_L(P),g_{-L}(M)),\qquad
 g_L(P)=\exp(Le^{-LP}).
\]
I start both coordinates at $1$. For $L\ne0$ the derivative
$g_L'(z)=-L^2e^{-Lz}g_L(z)$ never vanishes. The two exponentials
give the finite singular values $0,1$
\cite{EremenkoLyubich1992,FagellaKeen2021}. For alternating towers
with two positive bases see Baker and Rippon
\cite{BakerRippon1985,BakerRippon1989} and Bulanov \cite{Bulanov2001}.

Let $d=0.739085133215160641\ldots$ be the solution of $d=\cos d$
in $(0,1)$ \cite{Kaplan2007,Pain2023}. I use the notation
\begin{equation}\label{Quantization-dottie}
 s=\sin d,\quad a=1+s,\quad y_*=e^{-s},\quad
 L_*=iy_*,\quad \kappa=a/y_* .
\end{equation}
The parameter \(L_*\) lies on the boundary of Baker and Rippon's
region for alternating conjugate logarithms \cite[Theorem 8.1]{br}.
I study the two fixed points of \(g_{i(y_*+\Delta)}\) which coalesce
there.

For the two multipliers \(\mu_\pm\) put \(\lambda_\pm=\Log\mu_\pm\),
using the logarithm near 1 which vanishes at 1. I use the invariants
of Godin and Rousseau \cite[Theorem 3.3.2, (11)--(12)]{gr}, with
\(E\) the negative of their canonical parameter,
\begin{equation}\label{Quantization-canon}
 E=-\bigl(\lambda_+^{-1}-\lambda_-^{-1}\bigr)^{-2},
 \qquad b=\lambda_+^{-1}+\lambda_-^{-1}.
\end{equation}
I show below that \(E=\kappa\Delta+O(\Delta^2)\). Write
\(t_0^2=\kappa\Delta\) and choose \(\sqrt E/t_0\to1\).
I call the Laurent series
\begin{equation}\label{Quantization-clock}
 \frac{2\pi}{\sqrt E}=\frac{2\pi}{t_0}
   +\sum_{m\ge1} B_{2m-1} t_0^{2m-1},\qquad
 \beta_m=B_{2m-1}/\pi
\end{equation}
the local clock. For the ordinary tower \(p\mapsto e^{Lp}\)
I use the same definitions at \(L=1/e+\Delta_{\TT}\), with
\(t_{\TT}^2=e\Delta_{\TT}/2\). I denote its coefficients by
\(\beta_m^{\TT}\).

\begin{theorem}\OrbHeading\label{Quantization-main}\ignorespaces
The fixed-pair expansion defines polynomials
\(\gamma_m(s)=a^{2m}\beta_m\in\Q[s]\). For every \(m\ge1\),
\[
 \gamma_m(1)=\beta_m^{\TT}.
\]
Let \(D_m\) be the least positive integer for which
\(N_m=D_m\gamma_m\in\Z[s]\), and let \(D_m^{\TT}\) be the reduced
denominator of \(\beta_m^{\TT}\). Then
\begin{align}
 D_m^{\TT}\mid D_m,\qquad
 \frac{D_m}{D_m^{\TT}}&=\gcd(D_m,N_m(1)),\label{Quantization-div}\\
 v_2(D_m)=v_2(D_m^{\TT})&=2m-1-s_2(m),\qquad
 N_m(s)\equiv s^m\pmod2.\label{Quantization-valuation}
\end{align}
\end{theorem}

In this statement \(s\) is an indeterminate in the coefficient
recursion. The actual Dottie clock uses its value in~\eqref{Quantization-dottie}.
In particular, \(D_m\) clears the coefficients of a polynomial before
any numerical substitution. The first four quotients in~\eqref{Quantization-div}
are \(3,1,1,63\). Equality at the second and third orders does not
persist.

I prove~\eqref{Quantization-div} in Section~\ref{Quantization-special} and~\eqref{Quantization-valuation} in
Section~\ref{Quantization-binaryclock}. The divisibility settles the comparison of
these two towers in my August conjecture T2, recalled in \sref{denquestion}. I make no
denominator assertion for a general unfolding of the Touchard germ.
Sections~\ref{Quantization-centers} and~\ref{Quantization-data} discuss the separate dynamical
question which led me to the clock.

\section{The fixed pair}\label{Quantization-fixed}
Put \(\alpha=s+id\). Then \(|\alpha|=1\),
\(e^{id}=d+is\) and
\[
 \alpha e^{-\bar\alpha}=ie^{-s}.
\]
This is the point \(t=\alpha\) on Baker and Rippon's boundary
\(L=t e^{-\bar t}\), \(|t|=1\). With \(P_*=e^\alpha\) and
\(M_*=e^{\bar\alpha}\), the relations
\(L_*M_*=\alpha\) and \(-L_*P_*=\bar\alpha\) give the fixed pair.
The derivative of \(F_{L_*}\) at this pair has trace zero and determinant
\(-1\), so its eigenvalues are \(1\) and \(-1\).

Here $|P_*|=|M_*|=1/y_*$ and the matrix is
$\left(\begin{smallmatrix}0&L_*P_*\\-L_*M_*&0\end{smallmatrix}\right)$.
The two scalar germs of $F_{L_*}^{\circ 2}$ are conjugate. It
therefore suffices to compute the first.

\begin{proposition}\OrbHeading\label{Quantization-germ}\ignorespaces
The scalar germ at \(P_*\) is simple parabolic. For
\(f(u)=g_{L_*}(P_*+u)-P_*\) one has
\begin{equation}\label{Quantization-touchard}
 f(u)=P_*\{\exp(\alpha(e^{-iy_*u}-1))-1\},\qquad
 [u^n]f=\frac{\mathcal T_n(\alpha)(-iy_*)^{n-1}}{n!\,\alpha}
 \quad(n\ge1),
\end{equation}
where \(\exp(\alpha(e^v-1))=\sum_{n\ge0}\mathcal T_n(\alpha)v^n/n!\)
defines the Touchard polynomials \cite{Comtet1974}. If
\[
 g_{i(y_*+\Delta)}(P_*+u)-(P_*+u)
   =A\Delta+B u^2+O(|u|^3+|\Delta u|+|\Delta|^2),
\]
then \(AB=\kappa\). In the coordinate \(x=Bu\), the coefficient
of \(x^3\) is \(1-\rho\) with \(\rho=s/(3a)\).
\end{proposition}
\begin{proof}
Substitute the fixed-pair identities and use \(P_*\alpha(-iy_*)=1\).
The first three polynomials are \(\alpha,\alpha+\alpha^2\) and
\(\alpha+3\alpha^2+\alpha^3\). Thus \(f'(0)=1\) and
\[
 B=-iy_*(1+\alpha)/2\ne0,\qquad
 A=iP_*M_*(1+\bar\alpha).
\]
The formula for \(A\) follows by differentiation in \(y\).
Since \(|1+\alpha|^2=2(1+s)\), their product is \(a/y_*\).
Finally \(1-[u^3]f/B^2=(1+\alpha^2)/(3(1+\alpha)^2)=s/(3a)\).
\end{proof}

For later comparison, the normalized germ is
\[
 B f(x/B)=\frac{1+\alpha}{2\alpha}
 \left[\exp\!\left(\alpha(e^{2x/(1+\alpha)}-1)\right)-1\right].
\]
Its limit as \(\alpha\to0\) is \((e^{2x}-1)/2\), the ordinary tower
germ in the coordinate \(x=(p-e)/(2e)\). The operation on coefficients
in Theorem~\ref{Quantization-main} uses a different parameter, the formal variable
\(s\) of the fold equation.

In this coordinate the coefficient of $x^n$ is
\[
  h_n=\frac{2^{n-1}\mathcal T_n(\alpha)}
               {n!\,\alpha(1+\alpha)^{n-1}} .
\]
For $|\alpha|=1$, $\bar\alpha=1/\alpha$ gives
$\rho=1-h_3=s/(3a)=0.134163318108232178\ldots$. This substitution
also enters the expressions for $b_1,b_2,B_1,B_3$ in $s$. For
$\alpha\to0$ I use the rational expression in $\alpha$ instead.
It gives $\rho=1/3$ in the ordinary coordinate $x=(z-e)/(2e)$.
The formal generator and Fatou coefficients of the normalized
germ belong to $\Q(\alpha)$, by successive coefficient comparison.

\subsection*{The antiholomorphic square root}
For real \(y\) the initial pair \((1,1)\) stays on \(M=\bar P\).
One step on this set is \(H_y(P)=e^{iy\bar P}\), with
\(H_y^{\circ2}=g_{iy}\). Take \(k=y_*\sqrt{\alpha}\) and
\(P=P_*+kP_*x\). Since \(\alpha\bar k=k\), the expression for
\(H_{y_*}\) in this coordinate is exactly
\[
 x\longmapsto\frac{e^{k\bar x}-1}{k}.
\]

Either square root gives this form. In the notation
$\kH=k$, $\eta_H=iy_*P_*=-\bar\alpha$, I have
$\alpha=\kH/\overline{\kH}$. In a Fatou chart where the map
is $w\mapsto\bar w+c$, the second iterate adds one, so
$\Re c=1/2$ \cite{GodinRousseau2022,gr}.

\begin{proposition}\OrbHeading\label{Quantization-parity}\ignorespaces
Let \(y\ne0\) and take an \(H_y\)-cycle of exact period \(p\).
For odd \(p\) it is a single \(g_{iy}\)-cycle of period \(p\)
with positive real multiplier. For even \(p\) it splits into two
\(g_{iy}\)-cycles of period \(p/2\) with conjugate multipliers.
\end{proposition}
\begin{proof}
On the indices modulo \(p\), the square adds two. If \(p\) is odd,
\(H_y^p\) fixes a point and has antilinear derivative \(v\mapsto c\bar v\)
there with \(c\ne0\). Its square has derivative \(|c|^2\).
For even \(p\), differentiate \(H_y\circ g_{iy}^{p/2}
=g_{iy}^{p/2}\circ H_y\) at one of the points. The nonzero antilinear
factor conjugates the two multipliers.
\end{proof}
This is the cycle version of the multiplier rule in \cite[Theorem 3.3.3]{gr}.

See also \cite[Lemma~2.9]{Rousseau2023} and the odd-period
theory for antipolynomials \cite{NakaneSchleicher2003,MukherjeeNakaneSchleicher2017}.

Positivity alone gives no uniform lower bound as \(p\) varies.

\subsection*{A fixed-pair parametrization}
Set \(U=LM,\ V=-LP\) at a fixed pair. These are selected logarithms,
so \(P=e^U,\ M=e^V\). The scalar multiplier is
\(\mu=-L^2 PM=UV\). For \(L\ne0\) write \(v=Ue^U\).
Then \(Ve^V=-v\) and \(L=-UV/v\). Conversely any two inverse
values \(U=W_k(v)\), \(V=W_j(-v)\) of \(w\mapsto we^w\),
with \(v\ne0\), give a fixed pair by these formulas, since
\(Le^V=U\) and \(-Le^U=V\). The indices specify choices of inverse
values and may change at a branch point.

Near \(L_*\), write \(q=U-V\). From \(Ue^q=-V\) it follows that
\[
 U=\frac{q}{1+e^q},\qquad V=U-q,\qquad L=\frac{q}{e^U+e^V}.
\]
Putting \(q=2ix\) gives
\begin{equation}\label{Quantization-param}
 U=x\tan x+ix,\quad V=x\tan x-ix,\quad
 \mu=\left(\frac{x}{\cos x}\right)^2,\quad
 L=i\,\frac{x}{\cos x}\,e^{-x\tan x}.
\end{equation}
The denominators above are nonzero at \(x=d\). Conversely these
expressions satisfy both fixed-pair equations. Every nearby scalar
fixed point determines the other coordinate by \(M=e^{-LP}\), so
the parametrization includes both branches.

\section{The two fixed-point branches and the first coefficients}\label{sec:unfolding}
I use \eqref{Quantization-canon} in the sign convention
$E=-\varepsilon_{\mathrm{GR}}$. For the corresponding
holomorphic invariant
$a(\varepsilon)=1/\ln\lambda^0+1/\ln\lambda^\infty$ see
Christopher and Rousseau \cite[Theorem~2.1, (2.11)]{ChristopherRousseau2014}
and Marde\v{s}i\'c, Roussarie and Rousseau \cite[(2.4)--(2.5)]{MRR2004}.
Choose $\lambda_\pm=\Log\mu(\xi_\pm)$ near one and label the branches
so that $\lambda_+^{-1}-\lambda_-^{-1}=-i/\sqrt E$.

For small $\Delta>0$, the relation $AB=\kappa>0$ gives $\mu_\pm=1\pm2i\sqrt{\kappa\Delta}+O(\Delta)$. As $H$ commutes with its square and the multipliers are nonreal, it interchanges the two nearby points. Thus the multipliers are conjugate, $E>0$ and $b$ is real. From the fixed-pair parametrization I obtain
\begin{align}
E(\Delta)&=\kappa\Delta-\frac{s+2}{3y_*^{2}}\Delta^{2}
-\frac{2s^{4}+8s^{3}-38s^{2}-177s-153}{270\,y_*^{3}(1+s)}\Delta^{3}
+q_4\Delta^4+O(\Delta^{5}),\\[2pt]
b(E)&=\rho+\frac{s^{3}+6s^{2}+12s-18}{135(1+s)^{3}}\,E
-\frac{2s^{5}+4s^{4}+4s^{3}-10s^{2}-145s+147}{1890(1+s)^{5}}\,E^{2}+b_3E^3+O(E^{4}),
\end{align}
Here
\begin{equation}
q_4=\frac{1}{170100\,y_*^4(1+s)^2}\Bigl(8s^6+636s^5+5160s^4-6966s^3
-93771s^2-165726s-75753\Bigr).
\end{equation}
Numerically,
\begin{align*}
q_2&=-3.428223331387119177,& q_3&=4.785399816339967193,\\
q_4&=-7.171693413115325453439639047\ldots,\\
b_1&=-0.010884925485095154,& b_2&=-0.001898446905844245,\\
b_3&=\phantom{-}5.515393689812886\times10^{-5}.
\end{align*}

I give the higher coefficients in \sref{app:denominators}.

\subsection{The clock coefficients}\label{sec:quant}

\begin{theorem}[Clock reparametrization]\OrbHeading\label{thm:reparam}\ignorespaces
Let $E(\Delta)=\kappa\Delta+q_2\Delta^2+q_3\Delta^3+\cdots$ be analytic with $\kappa=E'(0)\neq0$, put $t_0^2=\kappa\Delta$, and define $a_m=q_{m+1}/\kappa^{m+1}$.  Then the exact formal identity
\begin{equation}\label{eq:clock-series}
\frac{2\pi}{\sqrt{E(\Delta)}}-\frac{2\pi}{t_0}
=\pi\sum_{m\ge1}\beta_m t_0^{2m-1}
\end{equation}
is generated by
\begin{equation}\label{eq:beta-recursion}
\beta_0=2,\qquad
\beta_m=-\frac{1}{2m}\sum_{j=1}^{m}(2m-j)a_j\beta_{m-j},\qquad
\sum_{m\ge1}\beta_mx^m=2\left[\left(1+\sum_{j\ge1}a_jx^j\right)^{-1/2}-1\right].
\end{equation}
In particular $B_{2m-1}=\pi\beta_m$, so
\begin{equation}
B_1=-\frac{\pi q_2}{\kappa^{2}},\qquad
B_3=\frac{\pi}{\kappa^{3}}\left(\frac{3q_2^{2}}{4\kappa}-q_3\right),\qquad
B_5=\frac{\pi(-8\kappa^2q_4+12\kappa q_2q_3-5q_2^3)}{8\kappa^6}.
\end{equation}

\end{theorem}
\begin{proof}
Put $x=t_0^2$ and $A(x)=1+\sum_{j\ge1}a_jx^j$. Then
$E=t_0^2 A(x)$. For $G=2A^{-1/2}$ the identity
$2AG'=-A'G$ gives \eqref{eq:beta-recursion} by comparison of
coefficients. The first three instances give the displayed formulas.
\end{proof}

\noindent For the Dottie family this gives
\begin{align}
B_{1}&=\frac{\pi(2+s)}{3(1+s)^{2}}=0.99957969868296459\ldots,\\
B_{3}&=\frac{\pi\bigl(4s^{4}+16s^{3}-31s^{2}-174s-126\bigr)}{540\,(1+s)^{4}}
=-0.18654342781829840\ldots.
\end{align}
For fifth order, put
\begin{align*}
P_5(s)={}&-16s^6-12s^5-2760s^4+7947s^3\\
&\quad+75402s^2+106542s+21726.
\end{align*}
Then
\begin{equation}
B_5=\frac{\pi P_5(s)}{340200(1+s)^6}
=0.054447272675542608305170367\ldots.
\end{equation}
Exact continuation of the same recursion gives
\begin{align}
B_7&=-0.020521016460704923566069319\ldots,\\
B_9&=\phantom{-}0.008772863261412588990173000\ldots,\\
B_{11}&=-0.004022848528101490597683074\ldots.
\end{align}
The same recurrence gives $B_{13}$ and $B_{15}$. I tabulate their denominators below. Section~\ref{sec:gate} compares the local expansion with numerical branch periods.

\subsection{The ordinary tower at the parabolic parameter}
In this calculation only I write $\Delta$ for
$\Delta_{\TT}=L-1/e$.

\emph{A second instance, exactly.} The $\alpha\to0$ member of the normalized Touchard family is the classical single-base tower germ at $a=e^{1/e}$. Applying the identical invariant construction to that family ($z\mapsto e^{Lz}$, parabolic at $L=1/e$, $z=e$, physical parameter $\Delta=L-1/e$) gives, by exact symbolic computation,
\begin{align}
E(\Delta)={}&\frac{e}{2}\Delta-\frac{e^{2}}{4}\Delta^{2}+\frac{179e^{3}}{1080}\Delta^{3}
-\frac{84103e^{4}}{680400}\Delta^{4}+\frac{133879e^5}{1360800}\Delta^5\notag\\
&-\frac{6926575387e^6}{84873096000}\Delta^6
+\frac{432364160407e^7}{6206345145000}\Delta^7+O(\Delta^8),\label{eq:towerE}\\[-2pt]
&\rho=\tfrac13,\qquad b_1=\tfrac{1}{135},\qquad b_2=-\tfrac{1}{945},\qquad b_3=-\tfrac{16}{127575}.\notag
\end{align}

I list the resulting ordinary coefficients alongside the reciprocal
coefficients in \sref{Quantization-finite}.

Here $q_2=-e^2/4=-\kappa^{2}$ exactly, which is why $B_1^{\mathrm{tower}}=\pi$.  All powers of $e$ cancel from $B_{2m-1}/\pi$ under the recursion.
These values were first obtained by the rational Puiseux/reversion engine.  A separate exact implementation starts from $L=\mu e^{-\mu}$, sets $\lambda=\log\mu$ and $eL-1=-t^2/2$, solves the two inverse branches coefficient by coefficient over $\mathbb Q$, and reproduces $q_1,\ldots,q_7$ and $B_1,\ldots,B_{11}$ exactly.

\subsection{The denominator question}\label{denquestion}
In August I proposed the following two assertions for the chosen
normalization. I write $D_m$ for the least positive integer clearing
the coefficients of $\gamma_m(s)=(1+s)^{2m}B_{2m-1}/\pi$ as a
polynomial in $s$.
\begin{enumerate}[label={\rmfamily(\roman*)}]
\item The reduced denominator for the ordinary tower divides $D_m$
for every $m\ge1$.
\item The normalized Touchard family has an integral denominator
bound depending on the order, obtained by Puiseux inversion followed
by \eqref{eq:beta-recursion}.
\end{enumerate}

In Theorem~\ref{Quantization-main} I prove the first assertion by specializing the normalized polynomial $\gamma_m(s)=(1+s)^{2m}B_{2m-1}/\pi$ at $s=1$. This is formal evaluation. It gives the ordinary coefficient and preserves the nonzero residue $s^m$ modulo two after clearing denominators. The broader Touchard assertion and a general formula for odd-prime cancellations remain open.

For example, the quotient of the two denominators
at $B_7$ is $63$, as the table in \sref{Quantization-finite} shows.

\section{One differential equation for the fold}\label{Quantization-ode}
I take half the logarithm of the multiplier as my local coordinate.
Let \(w=\frac12\Log\mu\), \(h=x\tan x\) and \(Z=h-s-w\).
Since \(x=e^w\cos x\) and \(1+h=a\ne0\) at \(x=d\), the implicit
function theorem gives \(x=x(w)\) analytic near zero. Differentiation
gives
\[
 \frac{dx}{dw}=\frac{x}{1+h},\qquad
 \frac{dh}{dw}=\frac{h+e^{2w}}{1+h},\qquad
 (a+w+Z)\frac{dZ}{dw}=e^{2w}-1.
\]
Also \(-iL=y_* e^{-Z}\). Put \(w=az,\ Z=aT(z)\) and
\(X=\kappa\Delta/a^2\). Then
\begin{align}
 (1+z+T)T'&=\frac{e^{2az}-1}{a},\qquad T(0)=0,\label{Quantization-T}\\
 -X=F_a(z)&=\frac{1-e^{-aT(z)}}{a}=z^2\Phi(z),\qquad \Phi(0)=1 .
 \label{Quantization-F}
\end{align}
I use \(F_a\) for this scalar fold in the rest of the proof.
The original map on pairs has parameter \(L\).

\begin{lemma}\OrbHeading\label{Quantization-poly}\ignorespaces
Equations~\eqref{Quantization-T} and~\eqref{Quantization-F} define \(T,F_a\in\Q[a][[z]]\)
with leading term \(z^2\). There is a unique series
\(G(t)=t+O(t^2)\) over \(\Q[a]\) inverse to \(z\sqrt{\Phi(z)}\).
If \(t^2=-X\), put \(z_\pm=G(\pm t)\). Then
\begin{equation}\label{Quantization-unit}
 H(X)=\frac{t}{2}\left(\frac1{z_+}-\frac1{z_-}\right)
 \in1+X\Q[a][[X]],\qquad
 \frac{E}{a^2}=\frac{X}{H(X)^2}.
\end{equation}
For actual \(s=\sin d\), the series converge near the origin.
In particular \(E=\kappa\Delta+O(\Delta^2)\) and \(b\) is analytic in \(E\).
\end{lemma}
\begin{proof}
Expand the right side of~\eqref{Quantization-T} in \(z\). It starts with \(2z\)
and has polynomial coefficients. Comparing coefficients determines
\(T\) successively with division only by positive integers.
In~\eqref{Quantization-F} each term of \(1-e^{-aT}\) contains \(a\).
Square root with constant term one and reversion with linear coefficient
one preserve \(\Q[a]\). The constant term of \(H\) is one, and
interchanging \(t\) and \(-t\) leaves it unchanged.

For the actual parameter, the preceding analytic parametrization and
the inverse function theorem give these same two branches.
Here \(\lambda_\pm=2az_\pm\), so~\eqref{Quantization-canon} gives
\[
 \frac{E}{a^2}=-4\left(\frac1{z_+}-\frac1{z_-}\right)^{-2},
 \qquad
 ab=\frac12\left(\frac1{z_+}+\frac1{z_-}\right).
\]
In the second formula the poles at \(t=0\) cancel, leaving an even
analytic series. The first formula gives~\eqref{Quantization-unit} and \(E'(0)=\kappa\)
in the variable \(\Delta\), which permits the change from \(\Delta\)
to \(E\). For small real \(\Delta>0\) the two values of \(t\) are
conjugate. The series for \(G\) has real coefficients, so the multiplier
logarithms are conjugate, \(E>0\) and \(b\) is real.
\end{proof}

\begin{proposition}[Coefficient formula]
Write\OrbHeading\label{Quantization-formula} \(E=\kappa\Delta+\sum_{j\ge1}q_{j+1}\Delta^{j+1}\) and set
\(c_j=a^{2j}q_{j+1}/\kappa^{j+1}\). Then
\begin{align}
 1+\sum_{j\ge1}c_jX^j&=H(X)^{-2},&
 2H(X)&=2+\sum_{m\ge1}\gamma_m(s)X^m,\label{Quantization-scaled}\\
 \gamma_m(s)&=\frac{2(-1)^m}{1-2m}
 [z^{2m}]\Phi(z)^{1/2-m}\quad(m\ge1).\label{Quantization-lag}
\end{align}
Both \(c_j\) and \(\gamma_m\) are polynomials over \(\Q\) in \(s=a-1\).
With \(\gamma_0=2\) one has
\begin{equation}\label{Quantization-rec}
 \gamma_m=-\frac1{2m}\sum_{j=1}^m(2m-j)c_j\gamma_{m-j}.
\end{equation}
\end{proposition}
\begin{proof}
Since \(t_0^2=a^2 X\), equation~\eqref{Quantization-clock} multiplied by
\(t_0/\pi\) gives the second identity in~\eqref{Quantization-scaled}.
The first follows from~\eqref{Quantization-unit}. For an integer \(r\) and \(n>0\),
formal change of variable \(t=z\sqrt{\Phi(z)}\) gives
\begin{equation}\label{Quantization-inv}
 [t^n]G(t)^r
 =\frac1n\res_{t=0}t^{-n}\,d(G(t)^r)
 =\frac rn[z^{n-r}]\Phi(z)^{-n/2}.
\end{equation}
This residue change preserves the coefficient of \(dt/t\), since
all other monomial differentials are exact. Put \(r=-1\) and
\(n=2m-1\) and extract the odd part to obtain~\eqref{Quantization-lag}.
Finally, for \(C=H^{-2}\), compare coefficients in
\(2CH'+C'H=0\).
\end{proof}

For example, with \(a=1+s\),
\begin{align*}
 c_1&=-\frac{s+2}{3},\\
 c_2&=-\frac{2s^4+8s^3-38s^2-177s-153}{270},\\
 c_3&=\frac{8s^6+636s^5+5160s^4-6966s^3-93771s^2-165726s-75753}{170100}.
\end{align*}
To reproduce these values one can use~\eqref{Quantization-T} to degree eight
and \(F_a'=T'(1-aF_a)\), then~\eqref{Quantization-lag} and~\eqref{Quantization-scaled}.
The first three clock coefficients follow from
\[
 \gamma_1=-c_1,\qquad \gamma_2=\tfrac34 c_1^2-c_2,\qquad
 \gamma_3=-c_3+\tfrac32 c_1c_2-\tfrac58 c_1^3.
\]
The even part of \(1/G(t)\) gives \(ab\). Its constant term is
\([z]\Phi(z)/2=s/3\). Applying~\eqref{Quantization-inv} with \(n=2,4,6\) and
changing from \(X\) to \(E\) gives, for \(b(E)=\sum b_k E^k\),
\begin{align*}
 b_0&=\rho,&
 a^3 b_1&=\frac{s^3+6s^2+12s-18}{135},\\
 &&a^5 b_2&=-\frac{2s^5+4s^4+4s^3-10s^2-145s+147}{1890}.
\end{align*}
More explicitly put
$\mathcal B_n=(-1)^{n+1}[z^{2n+1}]\Phi(z)^{-n}/(2n)$ for $1\le n\le3$.
These are the coefficients of $ab$ in $X$. Substituting the
inverse of $E/a^2=X+c_1X^2+c_2X^3+\cdots$ gives
\begin{align*}
 a^7b_3&=\mathcal B_3-2c_1\mathcal B_2+(2c_1^2-c_2)\mathcal B_1,\\
 255150\,a^7 b_3
 &=-32s^7-320s^6-844s^5-630s^4\\
 &\hspace{1.8em}{}-1185s^3-6777s^2+16920s-7164 .
\end{align*}
At the Dottie point this gives
$b_3\simeq5.515393689812886\cdot10^{-5}$.

\section{The ordinary tower by specialization}\label{Quantization-special}
\begin{proof}[Proof of Theorem~\ref{Quantization-main}, equation~\eqref{Quantization-div}]
At the fixed point \(p=e^{Lp}\) of the ordinary tower,
\(\mu=Lp\) and \(L=\mu e^{-\mu}\). Write \(\Log\mu=2z\).
Thus
\begin{equation}\label{Quantization-tower}
 X_{\TT}=\frac{e\Delta_{\TT}}2
 =\frac{\exp(2z-e^{2z}+1)-1}{2}.
\end{equation}
Now set \(a=2\) in the polynomial recursion of Lemma~\ref{Quantization-poly}.
The solution of~\eqref{Quantization-T} is exactly
\[
 T(z)=\frac{e^{2z}-1-2z}{2}.
\]
Indeed \(1+z+T=(1+e^{2z})/2\) and \(T'=e^{2z}-1\), so their product
is \((e^{4z}-1)/2\). Consequently~\eqref{Quantization-tower} is \(X_{\TT}=-F_2(z)\).

This identifies the two inverse branches \(z_\pm\) after specialization.
For the ordinary tower the multiplier logarithms are \(2z_\pm\).
Therefore its invariant is
\[
 E_{\TT}=-4\left(\frac1{z_+}-\frac1{z_-}\right)^{-2}
 =\left.\frac E{a^2}\right|_{a=2,\,X=X_{\TT}}.
\]
All divisions on the right are legitimate by the unit in~\eqref{Quantization-unit}.
Since \(t_{\TT}^2=X_{\TT}\), multiplication of the ordinary clock
by \(t_{\TT}/\pi\) gives \(2H(X_{\TT})\) evaluated at \(a=2\).
Comparing with~\eqref{Quantization-scaled} proves
\(\beta_m^{\TT}=\gamma_m(1)=N_m(1)/D_m\).
Reduction of this fraction gives~\eqref{Quantization-div}.
\end{proof}

The substitution is in the normalized fold. It does not assign
\(\sin d=1\) to a real solution of \(d=\cos d\).
For instance \(B_1/\pi=(2+s)/(3a^2)\) and
\(\beta_1^{\TT}=1\). The factor \(a^{2m}\) must be applied before
evaluation.

\section{Binary residues of the fold}\label{Quantization-binary}
Write \(R=\Z_{(2)}[a]=\Z_{(2)}[s]\), where \(\Z_{(2)}\) consists of
rational numbers of odd denominator. For a polynomial I take the
minimum valuation of its coefficients, with \(v_2(0)=+\infty\).
The translation \(a=1+s\) and its inverse preserve this valuation.
For a positive integer \(m\) let \(s_2(m)\) be its binary digit sum.
I use \(v_2(m!)=m-s_2(m)\), obtained by summing the integer parts
of \(m/2^j\) for \(j\ge1\).

\begin{lemma}\OrbHeading\label{Quantization-floor}\ignorespaces
Write \(T(z)=\sum_{n\ge2}\tau_n z^n/n!\). Then \(\tau_n\in\Z[a]\)
and \(v_2(\tau_n)\ge\ell_n\), where
\[
 \ell_{2m}=m,\qquad \ell_{2m+1}=m+1+v_2(m)\qquad(m\ge1).
\]
\end{lemma}
\begin{proof}
Take \(\tau_0=\tau_1=0\). Coefficients in~\eqref{Quantization-T} give, for \(n\ge1\),
\begin{equation}\label{Quantization-tau}
 \tau_{n+1}=2^n a^{n-1}-n\tau_n-
       \sum_{k=2}^{n-1}\binom nk\tau_k\tau_{n-k+1}.
\end{equation}
This proves integrality and gives
\(\tau_2=2,\ \tau_3=4(a-1),\ \tau_4=8a^2-12a\).
For the induction, the source and linear terms satisfy the required
bound by \(n\ge\ell_{n+1}\) and \(v_2(n)+\ell_n\ge\ell_{n+1}\)
for \(n\ge2\). Here \(v_2(m)\le m-1\).

Put \(j=n-k+1\). If \(n=2m-1\), the indices \(k,j\) have the same
parity. For two even indices the sum of the lower bounds is \(m\).
For two odd indices it is at least \(m+1\).

Suppose \(n=2m\). If \(k=2r\) and \(j=2q+1\), then \(r+q=m\)
and \(\ell_k+\ell_j=m+1+v_2(q)\). The factorial formula and
\(q\binom mr=m\binom{m-1}r\) give
\begin{equation}\label{Quantization-equal}
 v_2\binom{2m}{2r}+v_2(q)
 =v_2\binom mr+v_2(q)=v_2(m)+v_2\binom{m-1}r.
\end{equation}
For \(k=2r+1\) and \(j=2q\), the identity
\((2r+1)\binom{2m}{2r+1}=2m\binom{2m-1}{2r}\)
gives at least \(1+v_2(m)\) from the binomial coefficient alone.
This case has one factor of two to spare.
\end{proof}

\begin{lemma}\OrbHeading\label{Quantization-residues}\ignorespaces
In \(\mathbb F_2[a]\) put
\[
 e_m=2^{-\ell_{2m}}\tau_{2m}\bmod2,\qquad
 o_m=2^{-\ell_{2m+1}}\tau_{2m+1}\bmod2.
\]
Then \(e_m=0\) for \(m\ge4\) and \(o_m=0\) for \(m\ge5\).
\end{lemma}
\begin{proof}
Only equality in the bounds of Lemma~\ref{Quantization-floor} contributes.
For \(n=2m-1\), the source survives only at \(m=1\).
The linear term contributes \(o_{m-1}\) exactly for even \(m\).
The parity of \(\binom{2m-1}{2r}\) equals that of
\(\binom{m-1}r\) by expanding \((1+x)(1+x^2)^{m-1}\) modulo two.
For \(n=2m\), the source survives when
\(2m=m+1+v_2(m)\), that is, for \(m=1,2\).
The linear term contributes \(e_m\), and~\eqref{Quantization-equal} selects the
remaining products. With \(o_0=0\), this gives
\begin{align}
 e_m&=\mathbf1_{m=1}+\mathbf1_{2\mid m}o_{m-1}
  +\sum_{r=1}^{m-1}\binom{m-1}r e_r e_{m-r},\label{Quantization-er}\\
 o_m&=e_m+\mathbf1_{m=1}a+\mathbf1_{m=2}a^3
  +\sum_{r=1}^{m-1}\binom{m-1}r e_r o_{m-r}.\label{Quantization-or}
\end{align}
Successive substitution gives
\[
\begin{array}{c|ccccccc}
 m&1&2&3&4&5&6&7\\ \hline
 e_m&1&a&a&0&0&0&0\\
 o_m&1+a&1+a^3&a^2&a^4&0&0&0
\end{array}
\]
For \(m\ge8\), induction bounds the sum of two indices with nonzero
even residues by \(3+3\), and the sum for a mixed product by \(3+4\).
Also \(o_{m-1}=0\). Thus both recurrences vanish from then on.
\end{proof}

\begin{proposition}\OrbHeading\label{Quantization-weighted}\ignorespaces
For \(\phi(y)=\Phi(2y)=\sum_{k\ge0}\phi_k y^k\) one has
\[
 \phi_0=1,\qquad v_2(\phi_{2r})\ge r+1\quad(r\ge1),\qquad
 v_2(\phi_{2r+1})\ge r+2\quad(r\ge0).
\]
\end{proposition}
\begin{proof}
Adjoin \(\vp\) with \(\vp^2=2\). Put
\(\mathcal H(t)=T(\vp t)/2\) and \(\eta_m=m+2-s_2(m)\).
By Lemma~\ref{Quantization-floor},
\(\ell_{2m+1}-\eta_m=v_2(m)+s_2(m)-1\ge0\).
Also \(\ell_{2m}\ge\eta_m\) if \(s_2(m)\ge2\).
For powers of two \(m\ge4\) Lemma~\ref{Quantization-residues} supplies the one
additional factor of two. Thus
\[
 v_2(\tau_{2m+1})\ge\eta_m\quad(m\ge1),\qquad
 v_2(\tau_{2m})\ge\eta_m\quad(m\ge3).
\]
Using \(v_2((2m)!)=v_2((2m+1)!)=2m-s_2(m)\) in
\([t^n]\mathcal H=\vp^{n-2}\tau_n/n!\), I obtain divisibility by
\(2\) in even degrees from six on and by \(\vp^3\) in odd degrees.
Since \([t^2]\mathcal H=1\) and
\([t^4]\mathcal H=-a+2a^2/3\), this says
\begin{equation}\label{Quantization-ram}
 \mathcal H(t)\equiv t^2+a t^4\pmod{2R[\vp][[t]]}.
\end{equation}

The series \(\mathcal H_0=-\log(1-2at^2)/(2a)\) has the same reduction,
since its coefficient at \(t^{2m}\) is \(2^{m-1}a^{m-1}/m\).
Set \(K=\mathcal H-\mathcal H_0\). By~\eqref{Quantization-F},
\[
 \frac{F_a(\vp t)}{2}-t^2
 =(1-2at^2)\frac{1-e^{-2aK}}{2a}\in 2R[\vp][[t]].
\]
Indeed the coefficient of \(K^j\) in the quotient has valuation
\(j-1-v_2(j!)=s_2(j)-1\ge0\), and \(K\) is divisible by two.
There is no division by the indeterminate \(a\) left in these series.

The left side is \(t^2(\Phi(\vp t)-1)\). Its even coefficients
belong to \(2R\) and its odd coefficients to \(2\vp R\) by the
decomposition \(R[\vp]=R\oplus\vp R\).
Substitute \(t=\vp y\) into \(\Phi(\vp t)-1\).
The coefficient of \(y^{2r}\) acquires \(2^r\), that of \(y^{2r+1}\)
acquires \(2^r\vp\). This proves the bounds.
\end{proof}

\section{The two inverse branches}\label{Quantization-binaryclock}
I now transfer the bounds through reversion and then through the
inverse square root in~\eqref{Quantization-scaled}. I use \(R[[2u]]\) for series
in \(u\) whose coefficient at \(u^j\) belongs to \(2^jR\).

\begin{lemma}\OrbHeading\label{Quantization-weighinverse}\ignorespaces
Let \(\phi\) satisfy Proposition~\ref{Quantization-weighted}. Let \(g\) invert
\(y\sqrt{\phi(y)}\) with \(g'(0)=1\). For \(u=t^2\) put
\[
 y_\pm=g(\pm t),\qquad S=y_++y_-,\qquad P=y_+y_- .
\]
Then
\[
 S\in4uR[[2u]],\qquad P+u\in4u^2R[[2u]] .
\]
\end{lemma}
\begin{proof}
Put \(R_2=y_+^2+y_-^2\).
Formula~\eqref{Quantization-inv}, now for \(g\), gives
\[
 [u^m]S=\frac1m[y^{2m-1}]\phi^{-m},\qquad
 [u^m]R_2=\frac2m[y^{2m-2}]\phi^{-m}.
\]
In the expansion of \((1+(\phi-1))^{-m}\) take a product of \(k\ge1\)
nonconstant terms, of which \(o\) have odd degrees. At total degree
\(h\) the product has valuation at least \(h/2+k+o/2\).
The binomial factor divided by \(m\) is, up to sign,
\[
 \frac1m\binom{m+k-1}k=\frac1k\binom{m+k-1}{k-1}.
\]
Use \(k-v_2(k)\ge1\). For \(S\), \(h=2m-1\) forces \(o\ge1\).
For \(R_2\), \(h=2m-2\) and the prefactor supplies another two.
It follows that \([u^m]S\in 2^{m+1}R\) for \(m\ge1\), and
\([u^m]R_2\in 2^{m+1}R\) for \(m\ge2\). Since \([u]R_2=2\)
and \(P=(S^2-R_2)/2\), both assertions follow.
\end{proof}

For the Dottie fold, \(z_\pm=2y_\pm\) and \(X=-4u\), since
\(F_a(2y)=4y^2\phi(y)\). Hence~\eqref{Quantization-unit} gives
\begin{equation}\label{Quantization-ratio}
 H(-4u)^{-2}=\frac{4P^2}{u(S^2-4P)}
 =\frac{(P/u)^2}{-P/u+S^2/(4u)}\in1+4uR[[2u]].
\end{equation}
Indeed \(-P/u\in1+4uR[[2u]]\) and \(S^2/(4u)\in4uR[[2u]]\).
The denominator is a unit with inverse in the same class.
Reading the coefficient of \(u^j\) now gives
\begin{equation}\label{Quantization-cbound}
 2^{j-1}c_j\in R\qquad(j\ge1).
\end{equation}

\begin{proposition}\OrbHeading\label{prop:twoadic-channel}\ignorespaces
Let $R$ be a $2$-torsion-free $\Z_{(2)}$-algebra such that $R/2R$
is an integral domain. Suppose $c_j\in R[1/2]$,
$2^{j-1}c_j\in R$ for $j\ge1$ and $c_1\not\equiv0\bmod 2R$.
For $m\ge1$ put $d_m=2m-1-s_2(m)$ and
\[
  \gamma_m=[X^m]\,2\left(\left(1+\sum_{j\ge1}c_jX^j\right)^{-1/2}-1\right).
\]
Then $2^{d_m}\gamma_m\in R$ and
$2^{d_m}\gamma_m\equiv c_1^m\not\equiv0\pmod{2R}$.
In particular $v_2(\gamma_m)=-d_m$, where the valuation here
measures divisibility by powers of $2$.
\end{proposition}
\begin{proof}
Write \(d_m=2m-1-s_2(m)\). Expand
\(2(1+\sum_{j\ge1}c_j X^j)^{-1/2}\) in powers of the nonconstant
part. The term with \(k\) factors has prefactor
\[
 2\binom{-1/2}{k}=2(-1)^k4^{-k}\binom{2k}{k},
 \qquad v_2\!\left(2\binom{-1/2}{k}\right)=-d_k .
\]
For multiplicities \(n_j\) with \(\sum n_j=k\) and \(\sum jn_j=m\)
put \(r=m-k\). After multiplication by \(2^{d_m}\), the contribution
has valuation at least
\[
 r+s_2(k)-s_2(m)+v_2\left(\frac{k!}{\prod n_j!}\right)
\]
by the assumed divisibilities. If \(r\ge2\), binary subadditivity bounds this below
by \(r-s_2(r)\ge1\). If \(r=1\), then \(n_2=1,\ n_1=k-1\), and
the bound becomes \(v_2(k+1)+v_2(k)\ge1\). Here
\(s_2(k+1)=s_2(k)+1-v_2(k+1)\).

Only \(k=m\) remains. Its scaled prefactor is an odd unit and its
product is $c_1^m$. The odd unit reduces to one, as required.
\end{proof}

\begin{proof}[Proof of \eqref{Quantization-valuation}]
Apply Proposition~\ref{prop:twoadic-channel} to \eqref{Quantization-cbound}
in $R=\Z_{(2)}[a]$, $a=1+s$, with $c_j=a^{2j}a_j$.
Since $c_1=-(s+2)/3\equiv s\pmod{2R}$, I get
\[
 2^{d_m}\gamma_m(s)\equiv c_1^m\equiv s^m\pmod{2R}.
\]
This polynomial is nonzero in \(\mathbb F_2[s]\), so the power of
two in \(D_m\) is exactly \(2^{d_m}\). Multiplication by the remaining
odd part does not change the residue. At \(s=1\) it equals one,
so~\eqref{Quantization-div} gives the same valuation for \(D_m^{\TT}\).
\end{proof}

\section{Exact coefficients and finite checks}\label{Quantization-finite}
The first values of~\eqref{Quantization-div} are as follows.
\begin{center}
\small
\begin{tabular}{@{}crrrr@{}}
\toprule
\(m\)&\(D_m\)&\(D_m^{\TT}\)&quotient&\(v_2(D_m)\)\\
\midrule
1&3&1&3&0\\
2&540&540&1&2\\
3&340200&340200&1&3\\
4&8164800&129600&63&6\\
5&169746192000&169746192000&1&7\\
6&79441217856000&79441217856000&1&9\\
7&476647307136000&158882435712000&3&10\\
8&204195706377062400000&18563246034278400000&11&14\\
\bottomrule
\end{tabular}
\end{center}
For \(9\le m\le20\), I get the successive quotients
\[
 17,\ 15,\ 1,\ 11,\ 243,\ 17,\ 1,\ 3,\ 1,\ 19,\ 3,\ 1 .
\]
The cancellation of \(3^5\) at order 13 is one reason to keep the
odd part of the denominator separate from~\eqref{Quantization-valuation}. A prime
by prime formula for that cancellation remains to be found.

For comparison I give the first values in the original clock coordinate.
\begin{center}
\begin{tabular}{@{}crr@{}}
\toprule
\(m\)&\(B_{2m-1}\) at the Dottie point&\(\beta_m^{\TT}\)\\
\midrule
1&\(0.999579698682965\)&\(1\)\\
2&\(-0.186543427818298\)&\(-311/540\)\\
3&\(0.054447272675543\)&\(208829/340200\)\\
4&\(-0.020521016460705\)&\(-103981/129600\)\\
5&\(0.008772863261413\)&\(197520181307/169746192000\)\\
6&\(-0.004022848528101\)&\(-142822870130581/79441217856000\)\\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Two exact calculations}
The calculation in \sref{sec:unfolding} used the fixed-pair curve in \(q\)
and reverted the two branches directly. It gives Dottie coefficients
through \(q_9,B_{15}\) and ordinary tower coefficients through \(B_{23}\).
The accompanying \texttt{Reference.json} contains those polynomials
and fractions, with \(r=e^s\). In \texttt{checks/Quantization/Check.py} I use ordinary
coefficients in~\eqref{Quantization-T}, \(F_a'=T'(1-aF_a)\), and the Laurent
coefficient in~\eqref{Quantization-lag}. To compute \(h=\Phi^\nu\) I use
\[
 h_0=1,\qquad
 n h_n=\sum_{j=1}^n((\nu+1)j-n)\Phi_j h_{n-j}.
\]
This follows from \(\Phi h'=\nu\Phi' h\).
I compare the results with the earlier coefficients, expand~\eqref{Quantization-tower}
separately and check~\eqref{Quantization-rec} through \(m=20\). I use rational
polynomials for this part. For the decimals the program brackets the
zero of \(\cos x-x\) by rational endpoints and evaluates the formulas
with 512-bit ball arithmetic.

In \texttt{checks/Quantization/Residues.py} I instead use the integer recurrence~\eqref{Quantization-tau}.
I checked it through degree 64, the induction inequalities through
4096 and the binary recurrences through 1024. The induction in
Lemma~\ref{Quantization-residues} proves the assertion beyond these checks.

\subsection{Exact higher-order unfolding data}\label{app:denominators}

Write
\[
a_j=\frac{q_{j+1}}{\kappa^{j+1}}=\frac{A_j(s)}{d_j(1+s)^{2j}},\]
\[
(d_1,\ldots,d_6)=(3,270,170100,510300,10609137000,6206345145000).
\]
The primitive numerator polynomials produced by exact fixed-pair/Puiseux arithmetic are
\begin{align*}
A_1={}&-s-2,\\
A_2={}&-2s^4-8s^3+38s^2+177s+153,\\
A_3={}&8s^6+636s^5+5160s^4-6966s^3-93771s^2-165726s-75753,\\
A_4={}&144s^8+976s^7+1640s^6-9690s^5-3984s^4+217764s^3\\
&\quad+623691s^2+587574s+188433,\\
A_5={}&-18176s^{10}-1655936s^9-20129344s^8-78047724s^7+26754966s^6\\
&\quad+192620520s^5-3405994596s^4-14306557239s^3\\
&\quad-20905076889s^2-13588121169s-3326377509,\\
A_6={}&-98625664s^{12}-961783296s^{11}-3569984256s^{10}+177548976s^9\\
&\quad+43431871788s^8+68050542528s^7-26994381876s^6\\
&\quad+1579966210674s^5+8717978037177s^4+17472149559612s^3\\
&\quad+17278077708378s^2+8529081367554s+1685324460501.
\end{align*}
The exact engine continues this list through $A_8/d_8$, equivalently through $q_9/B_{15}$; those longer primitive polynomials are retained in machine-readable output rather than typeset here.  Substitution into \eqref{eq:beta-recursion} gives the Dottie content denominators in Section~\ref{sec:quant}.  The calculation takes place over $\mathbb{Q}(i)(s,r)$ with $r=e^s$, extended by $d^2=1-s^2$ and by the one square root required for the uniformizer.  Both the uniformizer square root and $d$ cancel from $E(\Delta)$ coefficientwise; division by $\kappa^{j+1}=r^{j+1}(1+s)^{j+1}$ then cancels every power of $r$.  No decimal reconstruction or integer-relation guess enters the exact assertions.

The accompanying scripts \texttt{derive\_q4\_B5\_exact.py} and \texttt{derive\_denominator\_sequence.py} implement this calculation and an independent rational Puiseux route for the tower endpoint.  The latter derives Dottie through $B_{15}$ and the tower through $B_{23}$, checks every displayed denominator, quotient, two-adic exponent, and primitive mod-$2$ residue, and prints staged progress during the longer Dottie calculation.  The separate script \texttt{verify\_dottie\_higher\_order\_cauchy.py} does not use the fixed-pair parametrization: it directly continues the two scalar fixed points around two Cauchy circles and independently verifies the exact $q_1,\ldots,q_7$ and printed $B_1,\ldots,B_{11}$ values.  The script \texttt{verify\_tower\_fixed\_curve\_exact.py} supplies the second exact tower route, and \texttt{verify\_weighted\_fold\_negative\_controls.py} stress-tests the sufficient-condition lemma on deterministic exact examples.  The dependency-free script \texttt{verify\_dottie\_all\_order\_egf.py} implements \eqref{Quantization-tau} over $\mathbb Z[a]$, checks its normalized residues against the ordinary-series fold engine, and stress-tests the casewise valuation inequalities.

\subsection{Two numerical comparisons}
I also solved for the scalar fixed points around two circles in
\(\Delta\), of radii \(10^{-3}\) and \(5\cdot10^{-4}\). A discrete
Cauchy extraction using 64 points on each circle gave a largest
absolute difference below \(2.2\cdot10^{-99}\) from \(q_1,\ldots,q_7\).
This comparison stops at \(q_7\). The later coefficients have the
exact comparisons above.

For the formal Fatou coordinate
\cite{DudkoSauzin2013,DudkoSauzin2014,Voronin1981} I used
\[
 \Psi(u)=-\frac1{Bu}+\rho\log u+\sum_{n\ge1}A_n u^n,\qquad
 \Psi(f(u))-\Psi(u)=1 .
\]
The coefficient at \(u^{n+1}\) contains \(nBA_n\) from the term
\(A_n(f(u)^n-u^n)\). The reciprocal \(1/f(u)\) at this order uses
\([u^{n+3}]f\), so the calculation of \(A_{20}\) needs the germ
through degree 23. My first check omitted this boundary term.
Including it reduces the discrepancy at $A_{20}$ from
$1.5368865\cdot10^{-15}$ to $6.83\cdot10^{-77}$. The largest
discrepancies against the archived tables are $4.75\cdot10^{-71}$
through germ degree $22$ and $5.14\cdot10^{-73}$ through Fatou
degree $20$. These are numerical comparisons. I have no proof
of divergence or of an exact Borel radius for this germ.

\section{The return to the initial pair}\label{Quantization-centers}
For a cycle of \(H_y\) of exact period \(p\), let \(\mu_p\) denote
the multiplier of the underlying scalar cycle of period
\(p/\gcd(p,2)\). In the even case I follow one of the two conjugate
cycles. By a chamber I mean a parameter interval along a continued
attracting branch. I call the interior minimum of \(|\mu_p|\) on
that branch its center when it is unique. The selection in question
uses the orbit of \(P_0=M_0=1\).

Write \(\Delta_p=y_p-y_*>0\) at such a center, and evaluate
\(E,t_0\) there. Define
\begin{equation}\label{Quantization-shifts}
 \delta^{\eff}=p-\frac{2\pi}{t_0},\qquad
 \theta=p-\frac{2\pi}{\sqrt E}.
\end{equation}
For any \(\Delta>0\) sufficiently small, the difference of these two
expressions is exactly the correction in~\eqref{Quantization-clock}. To use this
calculation at the selected centers I also need information about
\(\theta\).

The local transit scale is $\pi/\sqrt{\kappa\Delta}$
\cite{Kuehn2009,Klebanoff2001,Brockmoeller2025}.
The reciprocal pair uses two such passages in the clock
\eqref{Quantization-clock}. A bounded shift from
$2\pi/\sqrt{\kappa\Delta}$ is sufficient for the first asymptotic
below. For the higher terms I use the following hypothesis.

\begin{hypothesis}[Center return, H1]\OrbHeading\label{Quantization-H1}\ignorespaces
For each parity \(j\) and the periods under consideration tending
to infinity, the selected centers have \(\Delta_p\to0^+\) and are interior minima.
After the gate and integer translations are removed, the return
has a fixed outer itinerary and a formal expansion in integer powers
of \(E\) near the limiting point and phase \(\theta_j\), with smooth
coefficients in the point and in the independent variable \(\theta\).
The same expansion applies along the chamber for each fixed \(p\)
upon setting \(\theta=p-2\pi/\sqrt E\).
The limiting periodic-point equation has invertible derivative
in the point variable. On this branch let
\(J_j(E,\theta)=|\mu_p|^2\) in the return coordinates. The selected
centers have phases tending to \(\theta_j\), with
\[
 \partial_\theta J_j(0,\theta_j)=0,\qquad
 \partial_\theta^2 J_j(0,\theta_j)>0 .
\]
For an asymptotic assertion about actual centers, assume the expansions
of the return and all its derivatives hold to each order with
locally uniform remainders along the selected branch.
\end{hypothesis}

\begin{proposition}\OrbHeading\label{Quantization-return}\ignorespaces
Under H1 let \(\theta_f(E)\) be the stationary phase at fixed \(E\).
The corresponding shift \(\delta_f=\theta_f(E)+2\pi/\sqrt E-2\pi/t_0\)
has the form
\[
 \delta_{f,j}
 =\theta_j+B_1t_0+C_{2,j}t_0^2+B_3t_0^3+C_{4,j}t_0^4
  +B_5t_0^5+\cdots .
\]
The coefficients of odd powers are common to both parities.
For actual centers with bounded shift, the leading displacement is
\[
 \Delta_p\sim C_*p^{-2},\qquad
 C_*=\frac{4\pi^2}{\kappa}
 =\frac{4\pi^2 e^{-s}}{1+s}\simeq12.027045688674 .
\]
\end{proposition}
\begin{proof}
First solve the periodic-point equation order by order using its
invertible linearization. This yields a series for \(J_j\).
Write \(J_j=J_0(\theta)+EJ_1(\theta)+\cdots\) with parity fixed.
Solving \(\partial_\theta J_j=0\) gives
\[
 \theta_f(E)=\theta_j-\frac{J_1'(\theta_j)}{J_0''(\theta_j)}E+O(E^2).
\]
At each later order the coefficient is determined by the same
nonzero divisor \(J_0''(\theta_j)\). With the remainder assumption
the local inverse bounds for the two equations give the corresponding
asymptotic expansions. Since \(E\) is analytic in \(t_0^2\),
\(\theta_f(E)\) gives only even powers. Adding the difference in
\eqref{Quantization-shifts} proves the expansion. The bounded shift gives
\(t_0\sim2\pi/p\), whence the stated displacement.
\end{proof}

\begin{proposition}[A minimum at fixed period]\OrbHeading\label{Quantization-moving}\ignorespaces
Under H1 consider an interior minimum as \(y\) varies with \(p\)
fixed. Its shift satisfies
\begin{equation}\label{Quantization-movingformula}
 \delta^{\eff}_j=\theta_j+B_1t_0+C_{2,j}t_0^2+
 \left(B_3-\frac{J_1(\theta_j)}{\pi J_0''(\theta_j)}\right)t_0^3
 +O(t_0^4).
\end{equation}
All its odd coefficients equal those of the local clock if and only
if \(J_j(E,\theta_f(E))\) is formally constant in \(E\).
\end{proposition}
\begin{proof}
At fixed \(p\), equation~\eqref{Quantization-shifts} gives \(dE/d\theta=E^{3/2}/\pi\).
The change from \(y\) to \(\theta\) is locally invertible since
\(E'(0)=\kappa>0\) in \(\Delta\). Differentiating along the chamber gives
\begin{equation}\label{Quantization-stationary}
 \partial_\theta J_j(E,\theta)+
 \frac{E^{3/2}}{\pi}\partial_E J_j(E,\theta)=0.
\end{equation}
Set \(v=\sqrt E\). The derivative of the left side with respect to
\(\theta\) at \((v,\theta)=(0,\theta_j)\) is \(J_0''(\theta_j)>0\).
The unique formal solution in \(v\) agrees with
\(\theta_f(v^2)\) through degree two. At degree three the new term is
\(-J_1(\theta_j)v^3/(\pi J_0''(\theta_j))\). Since \(v=t_0+O(t_0^3)\),
adding the clock correction gives~\eqref{Quantization-movingformula}.

The change between \(v\) and \(t_0\) is odd with odd inverse.
Thus all odd clock coefficients persist exactly when the phase
solution is even in \(v\). For an even solution the two terms
in~\eqref{Quantization-stationary} have opposite parity and must vanish separately.
The first forces \(\theta=\theta_f(E)\). Along this solution the
partial derivative with respect to \(E\) in~\eqref{Quantization-stationary} equals
\(dJ_j(E,\theta_f(E))/dE\), by stationarity. Its vanishing is equivalent
to formal constancy of the minimum value. Conversely this constancy
makes \(\theta_f(E)\) solve~\eqref{Quantization-stationary}, so uniqueness proves
the assertion.
\end{proof}

For example, \(J(E,\theta)=1/4+\theta^2+E\) has its minimum at
\(\theta_f=0\) for fixed \(E\). Along a fixed period the stationary
condition instead gives \(\theta=-E^{3/2}/(2\pi)\). This example
shows why the distinction matters even for analytic functions.
For the actual return I have no proof of H1 or of the additional
constancy condition.

\begin{remark}\OrbHeading\label{oddcorrection}\ignorespaces
I originally asked whether simple parabolic families with analytic
entry and exit sections have the same odd coefficients for the two
parities. For stationarity in phase at fixed $E$, the assertion follows under H1. For a minimum at fixed period, Proposition~\ref{Quantization-moving}
gives the additional condition for equality with the local clock.
\end{remark}

There is a distinction between the time spent near the parabolic
point and the remainder of the return. For the normal field
\(\dot z=(z^2-\varepsilon)/(1+bz)\), with \(\varepsilon=-E\) and
\(t^2=\varepsilon\), a primitive of the time differential is
\[
 Z_t(z)=\frac1{2t}\log\frac{z-t}{z+t}
       +\frac b2\log(z^2-t^2).
\]
At a fixed \(r\ne0\), choose the first logarithm to vanish at zero
in the parameter \(t\). Its term expands as
\(-\sum_{k\ge0} t^{2k}/((2k+1)r^{2k+1})\).
For the second term I get
\[
 \tfrac b2\log(r^2-t^2)=b\log r-
           \tfrac b2\sum_{n\ge1}\frac{t^{2n}}{nr^{2n}}
\]
on a consistent local branch. This remains
true at \(r=r(E)\) analytic with \(r(0)\ne0\).
The gate translation in \cite[Lemma 5.4.1]{gr} is proportional to
\(1/t\). Neither fact determines the outer return. Furthermore the
stationary equation \(\theta^2-E=0\) illustrates why a formal equation
in \(E\) alone does not guarantee an unramified choice of center.

\subsection{Branch periods}\label{periodbranch}
Label the logarithms in~\eqref{Quantization-canon} so that
\(\lambda_+^{-1}-\lambda_-^{-1}=-i/\sqrt E\). The branch periods
\cite[(18)]{gr} are
\begin{equation}\label{Quantization-periods}
 \Pi_\pm=\frac{2\pi i}{\lambda_\pm}
 =\pm\frac{\pi}{\sqrt E}+i\pi b .
\end{equation}
For odd \(p\), put \(\delta_\Pi=1-2\{\Re\Pi_+\}\), where braces
denote fractional part. Exactly when \(-1<\theta\le1\), one has
\(\lfloor\Re\Pi_+\rfloor=(p-1)/2\) and \(\delta_\Pi=\theta\).
Thus the comparison
\[
 \delta^{\eff}-\delta_\Pi
 =B_1t_0+B_3t_0^3+B_5t_0^5+\cdots
\]
on this branch checks the local calculation at a common input.
It holds without H1. It cannot establish that \(\theta\) has the
postulated expansion at the chosen centers.

The slope also depends on the coordinate. At fixed \(p\),
\(\Re\Pi_+=(p-\theta)/2\) has slope \(-1/2\) in \(\theta\).
Since \(dt_0/d\delta^{\eff}=t_0^2/(2\pi)\), differentiation of
\eqref{Quantization-clock} gives
\[
 \frac{d\,\Re\Pi_+}{d\delta^{\eff}}
 =-\frac12+\frac{B_1}{4\pi}t_0^2+O(t_0^4).
\]
The second term matters at finite period.

\section{The exit coordinates and the multiplier locus}\label{sec:gate}
I use the branch periods of \eqref{Quantization-periods}. See also
\cite[(3.6)]{MRR2004} and \cite[(4.4)--(4.5)]{ChristopherRousseau2014}.
I write $\Pi_1=\Pi_+$ and $\Pi_2=\Pi_-$.

In the August chart data the residual in \eqref{Quantization-periods}
was $1.1\cdot10^{-13}$ in absolute value. This tests the conversion
between logarithms and periods. For the comparison with the fixed
pair I used the invariants \eqref{Quantization-canon}. The recorded
relative discrepancies for $b$ and $E$ were $2\cdot10^{-15}$ and
$3\cdot10^{-13}$ respectively. The archive gives these as chart
comparisons. It does not specify the truncation used for an
independent series evaluation. The imaginary parts satisfied
$|\Im b|\le1.9\cdot10^{-19}$ and $|\Im E|\le5.3\cdot10^{-25}$,
with $\Pi_2=-\overline{\Pi_1}$.

\subsection{The half-step in a common chart}
Suppose both exits are expressed in a common Fatou chart in which $W_B=\overline{W_A}+c$ modulo integers and the half-step squares to translation by one. Then $\Re c=1/2$, so $\Re\Delta W=1/2$ modulo one for $\Delta W=W_B-W_A$. The archived representatives agree with $\pm1/2$ to $1.1\times10^{-16}$, with a change of sign between the samples at $683$ and $997$. I use this chart assumption in the deck calculation below.

For odd $p$ and $0<\theta<1$, the fractional parts on this branch satisfy
\begin{equation}\label{eq:lattice}
\{\Re\,\Pi_1\}\;=\;\tfrac12-\tfrac12\,\theta,
\qquad\text{whence}\qquad
\{\Re\,\sigma_{1/2}\}\;=\;1-\tfrac12\,\theta
\end{equation}
for $\sigma_{1/2}=\Delta W+\Pi_1-m_1$ with $m_1$ integral. Extrapolating the shift from the chart at the measured centers gave $0.0929258(1)$. This calculation uses the original center estimates.

\subsection{The difference modulo integral translations}
Translating both exit coordinates by the same constant leaves their difference unchanged. Independent integer translations preserve its class modulo one.

\begin{proposition}[Exit class in a common chart]
Assume both exits are in the same normalized chart as above.\OrbHeading\label{prop:deck}
The intrinsic deck observable is $\Delta_{\mathrm{cyl}}=[W_B-W_A]\in\mathbb{C}/\mathbb{Z}$, equivalently the multiplicative ratio $\mathfrak{d}=q_B/q_A=e^{-2\pi i(W_B-W_A)}$ in the cylinder coordinate $q=e^{-2\pi iW}$. Orienting $A$ as the higher exit so that $\Im(W_B-W_A)<0$, the canonical representative is $\widehat{\Delta W}=\tfrac12-ih_p$ with $h_p=-\Im\Delta W>0$, and
\begin{equation}
\mathfrak{d}_p=-e^{-2\pi h_p}\in\mathbb{R}_{<0}.
\end{equation}
The half-loop class $\Sigma_p=[\Delta W+\Pi_1]$ satisfies $\mathfrak h_p=\mathfrak d_p e^{-2\pi i\Pi_1}$ and
\begin{equation}\label{eq:sigmaimag}
\Im\Sigma_p=-h_p+\pi\,b(E_p)
\end{equation}
and $\Re\Sigma_p\equiv-\theta/2\pmod 1$ for odd $p$.
\end{proposition}

\noindent In eleven measured chambers I found agreement to $5.2\times10^{-18}$ in the exponential identity and $6.8\times10^{-15}$ in \eqref{eq:sigmaimag}. The latter uses $b(E_p)$, with leading correction $\pi b_1E_p$ to the contribution from $\rho$. My extrapolations are
\begin{equation}
h_\infty=0.502289021(2),\qquad
\mathfrak{d}_\infty=-0.04259685,\qquad
\Im\Sigma_\infty=-h_\infty+\pi\rho=-0.08080253 ,
\end{equation}
giving the estimated closure class $C_{\mathrm{horn}}\simeq-\tfrac12\delta_{\mathrm{odd}}-0.08080253\,i\pmod{\mathbb Z}$.

The modulus $|\mathfrak d_p|=e^{-2\pi h_p}$ is the first harmonic scale by definition. Its measurement alone therefore gives no independent information about the harmonic coefficients.

In the chosen chart my fit gave $\Im c=0.2208052(20)-0.65050(346)/p+1.975(212)/p^2$. The two closure heights had fitted $1/p$ coefficients $-0.32526(485)$ and $-0.32525(154)$. Fitting $h_p$ with a constant and a quadratic term gave $0.502289021(2)+3.878(13)/p^2$. When I allowed a linear term in $1/p$, its coefficient was $5.9\times10^{-6}$ with a sensitivity of $3.9\times10^{-6}$. This comparison leaves the asymptotic coefficient undetermined.

\subsection{A branch-period check of the local clock}

For odd $p$ I take the branch $-1<\theta\le1$ of
\sref{periodbranch}. Then $\delta_\Pi=\theta$. I compared the
three leading terms of the resulting local series on the same
input.

\begin{remark}[Numerical comparison]\OrbHeading\label{prop:B5}\ignorespaces
Across the eleven odd chambers $341\le p\le2001$,
\[
\bigl(\delta^{\mathrm{eff}}-\delta_\Pi\bigr)-\bigl(B_1t_0+B_3t_0^{3}\bigr)
\]
vanishes to between $1.2\times10^{-10}$ ($p=341$) and $8.7\times10^{-15}$ ($p=2001$), and the residual has the sign and scale of the exact $B_5t_0^5$ term in the chambers where it exceeds the double-precision floor.  A descriptive five-chamber extrapolation gives $0.05444(2)$, consistent with the exact local value $B_5=0.0544472726755426083\ldots$; this parenthetical figure is not used as a rigorous uncertainty or acceptance gate. A fitted $t_0^{4}$ coefficient returns $-1.5\times10^{-6}$, consistent with zero.
\end{remark}

\noindent This comparison checks the local calculation at the same input. It holds independently of Hypothesis~\ref{Quantization-H1} and cannot test the phase selected by a physical center.

\subsection{The phase coordinate and the fold boundary layer}

The slope in $\theta$ is $-1/2$.
For the effective shift I use the correction in \sref{periodbranch}.

I measured slopes $-0.499972982$ at $p=341$ and $-0.499993267$ at $p=683$. At the right fold edge for $683$ and $1001$ I observed an exit-height change near $0.06$ and a phase change of order $0.3$. A comparison there requires a continuous choice of sections.

\subsection{The Lambert atlas}
Take the logarithms $U=LM$, $V=-LP$ of a fixed pair.
Then $P=e^U$ and $M=e^V$. In passing to principal logarithms one
may subtract $2\pi i k$ and $2\pi i m$ from $U$ and $V$.
This changes $Ue^U+Ve^V$ by $-2\pi i(kP+mM)$. For this reason I
keep the two chosen logarithms throughout.

\begin{proposition}[Parametrization by two Lambert branches]\OrbHeading\label{prop:atlas}\ignorespaces
For every fixed pair of $F_L$ with $L\neq0$ one has $Ue^{U}+Ve^{V}=0$, and with $x:=Ue^{U}$ there is a branch pair $(k,m)\in\mathbb{Z}^2$ with $U=W_k(x)$, $V=W_m(-x)$, $\mu=UV$, $L=-\mu/x$ \cite{CorlessEtAl1996}. Conversely, for every $x\ne0$ and every $(k,m)\in\mathbb{Z}^2$, setting $U=W_k(x)$, $V=W_m(-x)$, $L=-UV/x$ produces an exact fixed pair of $F_L$: indeed $LM=-U(Ve^{V})/x=U$ and $-LP=V(Ue^{U})/x=V$. Thus $\mathbb{C}^*\times\mathbb{Z}^2\to\{\text{fixed pairs}\}$ is a constructive global parametrization.
\end{proposition}
\begin{proposition}[Multiplier locus]\OrbHeading\label{prop:locus}\ignorespaces
For $\mu L\neq0$, the parameter $L$ carries a fixed pair of multiplier $\mu$ on branch pair $(k,m)$ \emph{if and only if}
\begin{equation}\label{eq:locus}
W_k(-\mu/L)\,W_m(\mu/L)=\mu .
\end{equation}
\end{proposition}
\noindent The labels $(k,m)$ index charts. They can change along a smooth curve. Numerically solving \eqref{eq:locus} at $\mu=1$ on the pair $(1,0)$ gave the candidate
\begin{equation}
L\simeq-4.7669690634+4.7745401785\,i,
\end{equation}
with a reported residual below $3\times10^{-62}$ at the full working precision. The rounded value displayed here does not carry that precision. Other numerical candidates on this pair are $L\simeq-0.8330212151+1.9081615214i$ for $\mu=-1$ and $L\simeq-0.1584364675+0.9517768295i$ for $\mu=e^{2\pi i/3}$. These calculations certify neither a root nor a second antiholomorphic family.

At the Dottie point the atlas closes on the unit circle: from $\alpha e^{\alpha}=(s+id)\,e^{s}(d+is)=ie^{s}(s^2+d^2)=ie^{s}$, and $x_*=-1/L_*=i/y_*$, one gets
\begin{equation}
W_0(i/y_*)=\alpha,\qquad \bigl|W_0(i/y_*)\bigr|=1 ,
\end{equation}
on the principal branch. Since $x_*$ is purely imaginary, $-x_*=\overline{x_*}$ and Schwarz reflection gives $W_0(-x_*)=\overline{W_0(x_*)}=\bar\alpha$, so $W_0(x_*)W_0(-x_*)=\mu=1$; the coincidence with $|\alpha|^2$ is special to this argument and the general identity is \eqref{eq:locus}. On the unit circle $t=e^{i\theta}$ the master parabolic closure $t^{2}e^{\,t-1/t}=-1$ has its modulus equation satisfied \emph{identically} --- $t-1/t=2i\im t$ is purely imaginary, so $|t^2e^{t-1/t}|\equiv1$ --- and reduces to the single phase condition $\theta+\sin\theta\in\pi/2+\pi\mathbb{Z}$. As $\theta\mapsto\theta+\sin\theta$ is a monotone bijection with $f(\theta+2\pi)=f(\theta)+2\pi$, the solution set on $|t|=1$ is \emph{exactly} $\{\alpha,\bar\alpha\}$, i.e.\ exactly $d=\cos d$, with $\bar\alpha$ the conjugate parabolic point $L=-iy_*$.

The real fixed-pair curve meets the Lambert branch point at argument $-1/e$: at $q_c=1+W_0(1/e)$ one has $x=1/e$ and $V=-1$ exactly, the $m$ index flips $0\to-1$, and $P$ attains its maximum $P_{\max}=e^{W_0(1/e)}=1.32109976\ldots$, with $L(q_c)=e\,W_0(1/e)=0.75694511\ldots$. Nothing ends there --- the curve continues smoothly to $q=\infty$ with $L\to\infty$; what ends is the $(0,0)$ chart, and $L(q_c)$ is not a maximum of $L$. Nor is this the classical tower threshold: $e\,W_0(1/e)$ and $1/e$ differ by a factor $2.06$, and at the reciprocal fold the multiplier is $\mu=-W_0(1/e)=-0.2785$, strictly inside the unit disc, so no bifurcation occurs. Both are instances of the $W_0/W_{-1}$ collision at argument $-1/e$, the universal square-root fold of $W$; that is the whole of the shared content.

Cohen's branch determinant \cite[Thm.~2.2]{Cohen2020} $D_x(t)=e^{-t/2}-(t/x)e^{t/2}$ has zero set $\{W_k(x)\}_{k\in\mathbb{Z}}$ and factors, for every $(t,L)$ with $x=-1/L$, against the pure lattice determinant $D_{\mathrm{lat}}(t)=\sinh(t/2)/(t/2)$ as
\begin{equation}
\frac{D_L(t)}{D_{\mathrm{lat}}(t)}\;=\;\frac{t}{e^{t}-1}\,\bigl(1+Lte^{t}\bigr)
\end{equation}
as an identity of meromorphic functions. The factor $t/(e^t-1)$ equals $e^{-t/2}/D_{\mathrm{lat}}(t)$. The inverse even moments of the nonzero lattice points are $-B_{2m}/(2m)!$, where here $B_{2m}$ denotes a Bernoulli number. For $Z_n=\sum_k W_k(-1/L)^{-n}$ I take symmetric principal values at $n=1$ \cite[Lemma~2.1]{Cohen2020}. Expanding the logarithm at zero gives $\sum_{n\ge1} Z_n t^n/n=t/2-\log(1+Lte^t)$. Thus $Z_1=1/2-L$, $Z_2=L^2-2L$ and $Z_3=-L^3+3L^2-3L/2$ \cite[Cor.~2.4]{Cohen2020}. My numerical ratio $Z_{60}/Z_{59}$ at $L_*$ agreed with $\bar\alpha$ to $5.2\times10^{-29}$. Both calculations use the same parameter.

\section{Measurements through period 2001}\label{Quantization-data}
I use my August measurements. The first scan covered periods
$15\le p\le348$. The local value is
$C_*=12.02704568867396903\ldots$.
The exact checks in Section~\ref{Quantization-finite} concern local coefficients.
The plots below reuse the earlier scans. I did not regenerate the
full collection of chamber orbits for this revision.

\begin{figure}[htbp]
\centering
\includegraphics[width=0.7\textwidth]{fig_spire_detail.png}
\caption{Detail of the measured parameter plane near the Dottie point $L_*$.}
\label{fig:spire}
\end{figure}

\begin{figure}[htbp]
\centering
\includegraphics[width=.49\textwidth]{fig_centerline_C.pdf}\hfill
\includegraphics[width=.49\textwidth]{fig_parity_delta.pdf}
\caption{The original scans. On the left I compare \(p^2\Delta_p\)
with \(C_*\). On the right I separate the two parities at finite
periods. The medians belong to this window. The fitted model used a common linear and cubic term. The annotated separation
\(0.0618813\) is the later extrapolation.}
\label{Quantization-fig:centers}
\end{figure}

\subsection*{The selected centers}
I started the iteration at 1 and used the last iterates as initial
values for damped Newton iteration on \(g^q(z)-z\), where
\(q=p/\gcd(p,2)\). The equation admits cycles of proper divisor period.
I tested for these and followed the branch continuously across each
interval. In the later scans I used \(65\,536\) to \(131\,072\) samples
per chamber. The two panels of Figure~\ref{Quantization-fig:centers} show the earlier
normalization and parity scans.

In my August comparison the free fit gave $B_1=0.99957(4)$. Fixing the derived linear coefficient gave rms $2.5\times10^{-9}$, and fixing it at one increased the residual by factors of $3$ to $300$ across fits. I obtained the extrapolations 
\begin{equation}
\delta_{\mathrm{even}}=0.1548071(4),\qquad \delta_{\mathrm{odd}}=0.0929258(4),\qquad
\delta_{\mathrm{even}}-\delta_{\mathrm{odd}}=0.0618813(1),
\end{equation}
with $C_{2,e}=-0.0374(15)$, $C_{2,o}=-0.0430(14)$ --- two-significant-figure quantities, whose envelopes are dominated by the disagreement between the two center-finding pipelines, and which earlier drafts printed to six digits. Parenthetical uncertainties throughout are \emph{combined reference envelopes} in the sense of Section~\ref{sec:status}, not one-standard-deviation confidence intervals.

In this comparison I write $\delta_j$ for the estimated limiting
phase corresponding to $\theta_j$ in H1. For 69 centers with $41\le p\le1001$ I fixed $B_1$ and $B_3$ at their local values and fitted terms of degrees $0,2,4,5$ in $t_0$ separately for each parity. This eight-parameter fit gave rms $2\times10^{-8}$. Fixing the cubic term was a modeling choice. I compared the fit with fifteen measured centers,
\[
p\in\{479,480,481,\ 680,681,683,\ 997,1000,1001,\ 1399,1400,1401,\ 1999,2000,2001\},
\]
with absolute residuals from $1.6\times10^{-8}$ to $2.0\times10^{-7}$. Nine periods lie inside the fitted range. Only $1399,1400,1401,1999,2000,2001$ extend beyond it. Thirteen residuals were negative, with overall mean $-3.6\times10^{-8}$. Two procedures for locating the same center differed by up to $4.2\times10^{-7}$ on even chambers and $1.5\times10^{-7}$ on odd chambers. The shorter fit using only a constant and a quadratic term per parity with the same fixed odd terms gave rms $3.7\times10^{-7}$.

At $p=2001$ the terms of the fitted model have the following sizes.
\[
\begin{array}{lrl}
\delta_{\mathrm{odd}} & 9.3\times10^{-2} & \text{fitted}\\
B_1t_0 & 3.138\times10^{-3} & \text{derived}\\
C_2t_0^{2} & -4.26\times10^{-7} & \text{fitted}\\
B_3t_0^{3} & -5.8\times10^{-9} & \text{derived; below the $10^{-7}$ noise floor}
\end{array}
\]
The cubic term lies below the numerical resolution here. The branch-period comparison in Section~\ref{sec:gate} evaluates a different quantity at a common parameter.

I found real odd-branch multipliers to working precision at the accepted centers. I excluded samples near the folds with poor Newton closure. I obtained the following extrapolations.
\begin{align*}
\log_{10}|\mu|_{\mathrm{even}}&\to-16.198404(45),&
\log_{10}|\mu|_{\mathrm{odd}}&\to-11.220371(21),\\
\arg\mu_{\mathrm{even}}&\to1.896153(27),&
\frac{d\arg\mu}{d\delta^{\mathrm{eff}}}\Big|_{\mathrm{center}}
&=312.2335(30)-\frac{1.475\times10^{4}}{p^{2}} .
\end{align*}
These are $p\to\infty$ extrapolations and should not be confused with the germ values of Section~\ref{sec:profiles}, which are evaluated at the largest available chamber; the two differ by $1.3\times10^{-4}$ in $M_{\min}$, some hundred times the germ-fit envelope.
The phase slope is nearly constant over the measured range. I use its fitted value as a numerical estimate.

\subsection*{The multiplier profiles}
I took the two \(|\mu_p|=1\) crossings as edges of the measured interval.
In the coordinate \(\delta=\delta^{\eff}\) let
\[
 x=\frac{\delta-\delta_L}{\delta_R-\delta_L},\qquad
 M_p(x)=\log_{10}|\mu_p(x)|.
\]
To compare the profiles I varied the edge interpolation, grid spacing,
fit window and polynomial degree. The uncertainties below describe
sensitivity to analysis choices, including discrepancies between
procedures. They carry no probability interpretation.

\begin{figure}[htbp]
\centering
\includegraphics[width=.83\textwidth]{fig_M1_deformation.pdf}
\caption{Earlier estimates of the limiting profile and its first
variation for even and odd periods. The shaded intervals exclude the
edges. The odd variation is particularly sensitive to their location.}
\label{Quantization-fig:variation}
\end{figure}

\section{Fold-normalized limiting profiles}\label{sec:profiles}
I normalize each chamber by its edges, $x=(\delta^{\mathrm{eff}}-\delta_L)/(\delta_R-\delta_L)$. I use the crossing $|\mu|=1$ and compare grid interpolation, monotone splines and local polynomial fits under grid decimation. At the left edge the linear model gave residuals smaller by factors of $30$ to $60$ than the square-root model. Neither model fitted the right edge well. The Newton solutions persisted up to $1.8\times10^{-2}$ outside the measured stability edge.

I compared the profiles for neighboring odd periods. The rms differences were $9.5\times10^{-6}$ for $681,683$, $2.0\times10^{-5}$ for $997,1001$ and $1.18\times10^{-3}$ for $479,481$. The first two differences lie below the estimated $4\times10^{-4}$ uncertainty for independent edges. Resolving them requires assuming shared errors from the grid and edge procedure. Agreement at neighboring periods gives little information about the limiting profile.

For periods $683,1001$ I obtained a separation of $4.9\times10^{-4}$ on the full chamber against an edge sensitivity of $5.0\times10^{-4}$. On $0.10\le x\le0.90$ the separation was $1.8$ times the corresponding sensitivity. The ratios for $480,680$, $480,1000$ and $479,1001$ were $4.5$, $6.6$ and $4.9$. My estimates of the limiting widths $W=\delta_R-\delta_L$ and positions of the minima are
\[
W_{\mathrm{even}}=0.5275270(33),\quad W_{\mathrm{odd}}=0.369993(54),\]
\[
x^{\min}_{\mathrm{even}}=0.7319472(36),\quad x^{\min}_{\mathrm{odd}}=0.661941(57),
\]
where $x_{\min}$ minimizes $M_p(x)=\log_{10}|\mu_p(x)|$.
For $u=x-x_{\min}$ write the local expansion as
\[
 M_p(x)=M_{\min}+A_2u^2+A_3u^3+A_4u^4+\cdots .
\]
I fit a polynomial of degree eight and extrapolate the half-width
of the fit window to zero. At the largest available even and odd
periods, $2000$ and $2001$, I obtain
\[
\begin{array}{lcccc}
 & M_{\min} & A_2 & A_3 & A_4\\
\midrule
\text{even} & -16.1982740(13) & 158.2202(201) & +315.28(93) & +70(21)\\
\text{odd}  & -11.2202600(2) & \phantom{0}67.125(28) & +85.38(15) & +4.4(34)\\
\end{array}
\]
For the even periods I write the continuous local phase as
\[
 \arg\mu_p(x)=\arg\mu_p(x_{\min})+S_1u+\tfrac12 S_2u^2+\cdots .
\]
For the first and second derivatives I obtain
$S_1=164.7097(153)$ and $S_2=392.07(281)$. The quartic coefficients $A_4$ are quantitatively undetermined --- relative envelopes of $31\%$ and $75\%$, one significant figure at best --- and are recorded only for completeness.

To first order a relative error $\epsilon_W$ in the width contributes $n\epsilon_W$ to the relative error in $A_n$. The contribution to $A_3/A_2$ or $S_2/S_1$ is $\epsilon_W$. I found $\epsilon_W=6.3\times10^{-6}$ on the even side and $1.5\times10^{-4}$ on the odd side. The latter includes the disagreement between the two procedures. The envelopes also include variation of fit window and degree. At a stationary magnitude the complex expansion takes the form
\[
\log\mu(u)=\log\mu_0+iS_1u+\bigl(\ln\!10\,A_2+\tfrac{i}{2}S_2\bigr)u^{2}+\cdots.
\]
Across 27 fits I obtained $1.9823\le A_3/A_2\le1.9927$, with central value $1.99267$. I also found $A_{2,e}/A_{2,o}=2.3576(7)$ and $S_2/S_1=2.38036(2)$. The best affine remapping of the two profiles gave rms $0.019$. These comparisons describe sensitivity within the sampled chambers. They do not decide identities in the limit.

\section{Numerical evidence for an analytic deformation}\label{sec:deformation}
I tested a term proportional to $E_p=4\pi^2/(p-\theta)^2$ at each center. For $p=480,680,1000,1400,2000$ the fit $S_1(p)=S_{1,\infty}+aE_p$ gave $S_{1,\infty}=164.711112(349)$ with rms $6.7\times10^{-6}$. This fit has three residual degrees of freedom. The apparent constancy of $p^2(S_1(p)-S_{1,\infty})$ uses the same fitted intercept. Adding an $E^{3/2}$ or $E^2$ term reduced the rms in one choice of window, but the improvement nearly disappeared on changing the window. These data do not establish analyticity.

My estimates of the first variations, including the motion of the branch and the fold, are
\[
\frac{dS_1}{dE}=-144.91(31),\qquad \frac{dA_2}{dE}=-137.5(61),\qquad \frac{dS_2}{dE}=-440(97).
\]
The last two estimates have relative sensitivities of about $4\%$ and $22\%$. The uncertainty in $dA_3/dE$ exceeds its estimated magnitude. The first variation of the full profile
\begin{equation}
M_1(x)=\lim_{p\to\infty}\frac{p^{2}}{4\pi^{2}}\bigl[M_p(x)-M_0(x)\bigr]
\end{equation}
is estimated from the even profiles, with relative interior differences of order $10^{-3}$ (Figure~\ref{Quantization-fig:variation}). Under Hypothesis~\ref{hyp:analytic}, for a smoothly varying interior minimum the derivative of the minimum value at zero is $M_1(x^{\min}(0))$, since $M_x$ vanishes there. I obtained $12.757(24)$ and $12.7220(15)$ by two calculations of this same derivative. The odd profiles are more sensitive to the edges. The factor $p^2/(4\pi^2)$ amplifies the effect of a change in the normalized coordinate.

\begin{hypothesis}\OrbHeading\label{hyp:analytic}\ignorespaces
On compact subintervals of $0<x<1$, the fold-normalized multiplier profiles form an analytic family in the canonical parameter, $M_p(x)=M(x,E_p)$ with $M(x,E)=M_0(x)+EM_1(x)+O(E^{2})$ and $E_p\sim4\pi^{2}/p^{2}$.
\end{hypothesis}
\begin{conjecture}[Smooth convergence]\OrbHeading\label{conj:smooth}\ignorespaces
$M_{p,\mathrm{even}}\to M_{\mathrm{even}}$ and $M_{p,\mathrm{odd}}\to M_{\mathrm{odd}}$ in $C^{k}$ on compact subintervals away from the folds, for every $k$.
\end{conjecture}

If the profiles describe the same return as in H1, the derivative
of the minimum value enters the moving phase calculation in
\eqref{Quantization-movingformula}.

\subsection{Two estimates of the displacement}\label{exitsdisplacement}
I write the estimated fractional position of the odd center between adjacent real-multiplier positions on the even branch as $f_\infty=3/4-\varepsilon$. I used the symmetrized neighboring odd centers at the seven even periods
\[
p\in\{340,440,480,520,600,1400,2000\}.
\]
Sweeping the odd-center source (campaign, law-predicted, and germ-zoom) against three extrapolation models with jackknife and propagated center and rung noise gives 
\begin{equation}\label{eq:eps}
f_\infty=0.7486137,\qquad \varepsilon=0.0013863,\qquad
\text{combined reference envelope }7.8\times10^{-6}.
\end{equation}
For even $p$ let $y_p$ denote the symmetrized position of the
two neighboring odd centers in the measured phase coordinate.
With $r_p^-<r_p^+$ the consecutive real-multiplier positions
bracketing it on the even branch, the finite fraction is
\[
                       f(p)=\frac{y_p-r_p^-}{r_p^+-r_p^-}.
\]
The sensitivity to the rung positions was $3.2\times10^{-7}$, to the odd centers $6.8\times10^{-6}$, to the extrapolation model $3.2\times10^{-6}$ and to deletion of individual measurements $9.2\times10^{-7}$. I considered two possible explanations.
\begin{itemize}
\item \emph{Lattice moment.} The difference between $\varepsilon$ and $-B_4/4!=1/720$ is about $-2.6\times10^{-6}$, within the reported envelope. For periods $1400$ and $2000$ the differences of $f(p)$ from $3/4-1/720$ were $+2.6\times10^{-7}$ and $-3.4\times10^{-7}$. The extrapolation cannot decide either exact value $3/4$ or $3/4-1/720$.
\item \emph{Horn harmonic.} Write the upper and lower maps as
\[
 \Psi_+(w)=w+C_++\sum_{n\ge1}a_ne^{2\pi inw},\qquad
 \Psi_-(w)=w+C_-+\sum_{n\ge1}b_ne^{-2\pi inw}.
\]
Under the symmetry $A\circ\Psi_+=\Psi_-\circ A$, $A(w)=\bar w+\tfrac12$, the constant terms satisfy $C_-=\overline{C_+}$ and the Fourier coefficients satisfy $b_n=(-1)^n\overline{a_n}$. This permits a first harmonic. At the measured height $h=0.5023$ the factors $e^{-2\pi h}$ and $e^{-4\pi h}$ are approximately $0.0426$ and $0.00181$. A single harmonic accounting for the full offset would require amplitude about $0.033$ or $0.76$, respectively.
\end{itemize}
One possible test is to track the scaled phase residual $\Delta\tau\,e^{2\pi k h}$ along the boundary layer for $k=1,2$, using two charts. Here $\Delta\tau$ denotes the deviation from the interior phase fit. In one chart write the complementary translations as
$\tau_1=\Pi_1+\Delta W-m_1$ and
$\tau_2=\Pi_1-\Delta W-m_2$, with integral changes of
representatives $m_1,m_2$. Then
$\tau_1+\tau_2=2\Pi_1-(m_1+m_2)$, independently of the exit
displacement.

\section{Global observables and open problems}\label{sec:global}
I would like to relate the three levels of description
\[
\text{horn modulus},\qquad\text{limiting profiles},\qquad\text{local complex germ},
\]
by deriving the profiles from normalized transition maps. A local clock calculation alone does not determine the displacement of the observed centers.

The main dynamical problem is to establish Hypothesis~\ref{Quantization-H1} and evaluate the contribution of the moving phase. Further questions concern the dependence of the exit displacement on the horn modulus, the two estimates in \eqref{eq:eps}, and the existence of an antiholomorphic square root at other neutral parameters. For the denominators I leave open the broader family in \sref{denquestion} and the pattern of cancellation at odd primes.

In particular the remaining question for the orbit from $1$ is to
construct the normalized return and control its derivatives as
the fixed points merge. The denominator theorem uses neither this
return nor a limit of measured centers.

\section{Numerical uncertainties and scope of the calculations}\label{sec:status}
I use \textsc{theorem} for proved or cited results, \textsc{conditional} for consequences of stated assumptions, and \textsc{measured} for numerical results. The working hypotheses remain open. The parity calculation uses the standard antiholomorphic multiplier relation. I use Godin and Rousseau's invariants \eqref{Quantization-canon} and periods \eqref{Quantization-periods} with the sign convention in Section~\ref{sec:unfolding}.

Parentheses on numerical estimates indicate combined sensitivity envelopes. Depending on the calculation I used the central fit error, half the spread across analysis choices, jackknife variation over chambers and disagreement between the two procedures. I varied the fit window and degree, the extrapolation range and model, the fold-edge criterion, grid decimation and the method of locating each rung and center. These ranges carry no confidence level.

The exact coefficient checks and the numerical measurements have different scopes. The archived scripts for the local calculation do not reproduce the complete chamber survey.

{\footnotesize
\renewcommand{\arraystretch}{1.12}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.26\textwidth}>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}>{\raggedright\arraybackslash}p{0.12\textwidth}@{}}
\toprule
Result & Status & Basis & Where\\
\midrule
\endfirsthead
\toprule
Result & Status & Basis & Where\\
\midrule
\endhead
$L_*=ie^{-\sin d}$, eigenvalues $\pm1$, local $C_*$ & theorem & exact & \S\ref{Quantization-fixed}\\
Selection of $C_*/p^2$ & conditional & H1 and the centerline comparison & Prop.~\ref{Quantization-return}\\
Touchard germ and $\rho$ & theorem & exact formula and normalized coefficients & \S\ref{Quantization-fixed}\\
Fatou coefficients $A_1,\ldots,A_{20}$ & finite check & corrected recurrence, $5.14\times10^{-73}$ & \S\ref{Quantization-finite}\\
Antiholomorphic square root $H_y$ & theorem & exact in the normalized coordinate & \S\ref{Quantization-fixed}\\
Parity dichotomy & theorem (known; cited) & \cite{Rousseau2023,gr} & \S\ref{Quantization-fixed}\\
$(E,b)$ invariants & definitions (cited) & \cite{gr} & \S\ref{sec:unfolding}\\
$E(\Delta)$ through $\Delta^9$; $b(E)$ through $E^3$ & theorem & exact; Cauchy check through $q_7$ only & \S\ref{sec:unfolding}\\
Reality of $(E,b)$ & theorem & $H(\xi_+)=\xi_-$ & \S\ref{sec:unfolding}\\
Center return H1 & \textbf{working hypothesis} & not established & Hyp.~\ref{Quantization-H1}\\
$B_1,\ldots,B_{15}$ clock recursion & theorem, local & exact formal arithmetic & Thm.~\ref{thm:reparam}\\
Odd terms at fixed $E$ & conditional & H1. At fixed period use Proposition~\ref{Quantization-moving}. & \S\ref{Quantization-centers}\\
Tower instance through $B_{11}$ & theorem & two exact rational routes & \S\ref{sec:quant}\\
Two-adic Dottie exponent, all orders & theorem & EGF valuation and finite binary residue proof & Thm.~\ref{Quantization-main}\\
Two-tower divisibility & theorem & Theorem~\ref{Quantization-main} & \S\ref{Quantization-special}\\
Branch periods $\Pi_\pm$ & known (cited) & \cite[(18)]{gr} & \S\ref{sec:gate}\\
Branch-period comparison & measured & Local check at a common parameter & Remark~\ref{prop:B5}\\
$\Re\Delta W\equiv\tfrac12\bmod 1$ & conditional & Common normalized chart & \S\ref{sec:gate}\\
$\{\Re\Pi_1\}=(1-\theta)/2$ & identity & Odd $p$, $-1<\theta\le1$ & \S\ref{sec:gate}\\
Lambert atlas (converse); locus \eqref{eq:locus} & theorem & exact & \S\ref{sec:gate}\\
Master closure $\Leftrightarrow d=\cos d$ on $|t|=1$ & theorem & exact & \S\ref{sec:gate}\\
Chamber centers, $\delta_j$, $C_{2,j}$ & measured (8-parameter fit) & 69 centers, $p\le1001$ & \S\ref{Quantization-data}\\
Germ table, profiles, collapse & measured & window-swept envelopes & \S\ref{sec:profiles}\\
Analytic $E$-deformation & working hypothesis & compact-subinterval & Hyp.~\ref{hyp:analytic}\\
$\varepsilon=0.0013863$; $1/720$ & measured; \textbf{undecided} & envelope $7.8\times10^{-6}$ & \S\ref{sec:gate}\\
$3/4$ and $A_3=2A_2$ & numerical & Outside the observed ranges & \S\S\ref{sec:profiles},\ref{sec:gate}\\
\bottomrule
\end{longtable}}

\subsection{Relation to adjacent work}
The local transit scale occurs in saddle-node bifurcations and parabolic implosion \cite{Kuehn2009,Klebanoff2001,Brockmoeller2025,Shishikura2000}. For the broader setting of exponential maps and finite-type families see \cite{Schleicher2004,FagellaKeen2021}. I use the classification of Godin and Rousseau \cite{GodinRousseau2022,gr} to express the coordinate change for this family.

Here $B_1$ and $B_3$ describe the deterministic change of the local time coordinate. For comparisons with type-I intermittency and the effect of noise and reinjection on measured laminar lengths see \cite{PomeauManneville1980,HHS1982}.

\subsection{Local coefficient checks}

In the August table I recorded $10^{-102}$ for the numerical
check of the Touchard germ. I did not specify the truncation
order or norm in that entry. I use the exact identity
\eqref{Quantization-touchard} for the germ and give separate errors
for the coefficient tables in \sref{Quantization-finite}.

The computational supplement contains the local symbolic calculations, numerical checks and archived tables described in Section~\ref{app:denominators}. For the ordinary tower a second exact solver uses $L=\mu e^{-\mu}$. For the Dottie family I compare the formal calculation with numerical extraction through $q_7$. The coefficients $q_8,q_9$ use the formal calculation alone.

\endgroup

\clearpage
\part{The growing cylinder and ordered quaternion sums}\label{newpart}
% Keep the equation numbers in the first eight parts and in Appendix B.
\newcounter{equationbeforeIX}
\setcounter{equationbeforeIX}{\value{equation}}
\setcounter{equation}{0}
\let\oldorbtheequation\theequation
\let\oldorbtheHequation\theHequation
\renewcommand{\theequation}{IX.\arabic{equation}}
\renewcommand{\theHequation}{IX.\arabic{equation}}
\section{Recovery from consecutive Mellin readings}\label{quartetroots}

I now study the cosine determinant of the Super Zeta calculation
\cite{Cylinder}. For the second upper root four consecutive complex
readings suffice in the limit as the initial height tends to infinity.
I first prove this assertion for every fixed index. I then start at
height zero, retain the previous readings, and use the means of one
function on successively larger circles.

\subsection{The order of the roots}

Use the principal logarithm throughout this part. For $y>0$ put
\[
 \alpha(y)=\arccos(-y/\sinh y),\qquad x(y)=\cosh y\sin\alpha(y).
\]
For $n=0,1,\ldots$ let $y_n$ be the solution of
\begin{equation}\label{qlevel}
 x(y)+\alpha(y)=\pi(n+3/2),\qquad u_n=x(y_n)+iy_n .
\end{equation}
The other three roots in the quartet are
$\overline{u_n},-u_n,-\overline{u_n}$.

\begin{lemma}\OrbHeading\label{qgeometry}\ignorespaces
The $u_n$ are precisely the first quadrant roots of $\cos^2 z=z^2$.
They satisfy
\[
 \cos u_n=(-1)^{n+1}u_n,\quad
 \pi(n+1/2)<\Re u_n<\pi(n+1),\quad |u_n|<\pi(n+1)+1.
\]
Their moduli increase strictly and their arguments decrease strictly to zero.
\end{lemma}
\begin{proof}
For $\cos(x+iy)=\sigma(x+iy)$ with $\sigma=\pm1$, the imaginary
part gives $\sin x=-\sigma y/\sinh y$. The real part gives
$\cos x=\sigma x/\cosh y$. Squaring and adding gives $x=x(y)$.
The two signs then give precisely \eqref{qlevel}, since
$\pi/2<\alpha<\pi$. Conversely each such solution gives the
stated sign. The function $y/\sinh y$ decreases strictly and
$\alpha'<0$. Hence
\[
 (x+\alpha)'=\sinh y\sin\alpha+(1-y\coth y)\alpha'>0 .
\]
Its limiting values are $\pi$ and infinity. Also $x$ increases.
At $y=9/5$ one has $2.229<\alpha<2.230$ and
$4.687<x+\alpha<4.688$, by the exponential and cosine series.
Thus $y_n>9/5$. On this range both factors in
\begin{equation}\label{qinverse}
 \frac{x(y)}y=\frac{\cosh y}{y}
       \sqrt{1-\left(\frac{y}{\sinh y}\right)^2}
\end{equation}
increase strictly and the product tends to infinity. This proves
the assertion on arguments. Finally $\sin\alpha>3/4$ there, and
$\frac34(1+y^2/2+y^4/24)>y^2/2$. Hence $y^2<2x$, giving
$|x+iy|<x+1$.
\end{proof}

\subsection{The Mellin integral}

Write $s=1/4+iT$ and take the unit-coupling correction
\begin{equation}\label{qMellin}
 F(T)=\frac{\sin\pi s}{\pi}\int_{\R} h(y)e^{-2iTy}\,dy,\qquad
 h(y)=e^{-y/2}\frac{d}{dy}\log\left(1+\frac{e^{2y}}{\cosh^2(e^y)}\right).
\end{equation}
This is the \growthlink{Cylinder.md}{real integral} after integration
by parts. The logarithm is $O(e^{2y})$ on the left and decays faster
than any exponential on the right. Write
\[
 \lambda_n=-2i\operatorname{Log}u_n,\quad
 z_n=e^{\lambda_n},\quad q_n=z_n^{-1},\quad
 \rho_n=|q_n|=e^{-2\arg u_n},\quad c_n=u_n^{-1/2}.
\]
In particular $e^{-\pi}<\rho_0<\rho_1<\cdots\uparrow1$.

\begin{lemma}\OrbHeading\label{qtail}\ignorespaces
For every fixed $r\ge0$ the remainder
$F_r(T)=F(T)-\sum_{j<r}c_j e^{\lambda_jT}$ satisfies
\[
 F_r(T)/(c_r e^{\lambda_rT})\longrightarrow1\qquad(T\to+\infty).
\]
\end{lemma}
\begin{proof}
One can apply the \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/37339006c5313a5409f67c9778902947df572698/lean/SuperZeta/MellinRootPeeling.lean}{relative error bound}
for the Mellin remainder. I give the contour argument since the
direction of the shift also fixes the radii below.

Put $v_j=\pi/2-\arg u_j$ and take $v_r<v<v_{r+1}$.
Move the line of integration to $\Im y=-v$.
In this strip $t=e^y$ has positive real part. The poles crossed
are the logarithmic derivative poles at
$w_j=\operatorname{Log}u_j-i\pi/2$, $0\le j\le r$, since
$\cosh^2 t+t^2=0$ is the cosine equation at $u=it$.
The roots are simple, for a multiple root of $\cos u=\sigma u$
would have $\sin u=-\sigma$ and thus $u=0$. The residue of
$h$ at $w_j$ is $e^{i\pi/4}c_j$.
For $R=e^{\Re y}$ the bounds at the left and right ends of
the strip are $O(R^{3/2})$ and $O_v(R^{5/2}e^{-2R\cos v})$
respectively, using $|\cosh t|\ge\sinh(\Re t)$ on the right.
The vertical sides therefore tend to zero for each $T$.

The top edge directed to the right gives a clockwise rectangle.
Multiplying the residue contribution by $\sin\pi s/\pi$ gives
\[
 F(T)=(1-i e^{-2\pi T})\sum_{j\le r}c_j e^{\lambda_j T}
             +O_v(e^{(\pi-2v)T}).
\]
Since $\pi-2v<2\arg u_r$ and $2\arg u_j<\pi$, the assertion follows.
\end{proof}

\subsection{An integer grid}

Take $H_0(T)=1$ and
$H_r(T)=\det(F(T+i+j))_{0\le i,j<r}$, with integer row and column
indices. For a real displacement $a$ put
\[
 Z_n(T,a)=\frac{H_{n+1}(T+a)H_n(T)}
                    {H_{n+1}(T)H_n(T+a)} .
\]

\begin{theorem}\OrbHeading\label{qgrid}\ignorespaces
For each fixed $n$ and $a$, the quotient is eventually defined
and tends to $e^{a\lambda_n}$. In particular, for $r_n=\pi(n+1)$,
\[
 \exp\left(\frac{\operatorname{Log}
   (Z_n(N,1)e^{2i\log r_n})-2i\log r_n}{-2i}\right)
 \longrightarrow u_n\qquad(N\in\N,\ N\to\infty).
\]
This expression uses only the $2n+2$ readings from $N$ to $N+2n+1$.
\end{theorem}
\begin{proof}
Let $E$ translate by one and put $P_i(X)=\prod_{j<i}(X-z_j)$.
Replace row $i$ by the row obtained by applying $P_i(E)$ to the
original first row. This is a unit lower triangular transformation.
The polynomial annihilates all earlier modes. After division by
$c_i e^{\lambda_iT}$ the row tends by \Lem{qtail} to
$P_i(z_i)(1,z_i,\ldots,z_i^{r-1})$. The limiting determinant is
nonzero since the moduli of the $z_i$ are distinct. Taking ratios
at $T+a$ and $T$ and dividing the answers at successive sizes gives
the asserted limit. The two ratios $|u_n|/r_n$ and $r_n/|u_n|$ are
at most two by \Lem{qgeometry}. Thus the imaginary part of the
rotated limiting exponent is $2\log(r_n/|u_n|)$ in $(-\pi,\pi)$.
This justifies the principal logarithm. The largest sample index
comes from the last entry of $H_{n+1}(N+1)$.
\end{proof}

For comparison, the annihilating polynomial in \cite[Theorem~1]{TaoGrid}
acts on a difference of two finite exponential expansions. Here the
tail in \Lem{qtail} permits a limit for each fixed index. The nodes
enter the proof of the row transformation. The
\recordlink{hex-final31/grid/UnitGrid31.lean}{determinant quotient}
uses the measured values alone.

\section{The growing cylinder}\label{qgrow}

I now use all the integer readings starting at height zero. Put
\[
 H(q)=\sum_{k\ge0}F(k)q^k,\qquad
 M_R(K)=\frac1{2\pi}\int_0^{2\pi} K(Re^{it})\,dt .
\]
Initially the first expression defines a germ at zero. In this
part $q$ is the complex coordinate of the disk. The substitution
\[
 q=\exp(-\pi+2v+2ix),\qquad x\bmod\pi,\quad
 0\le v\le(\pi+\log R)/2
\]
gives the part of the cylinder between the circles of radii
$e^{-\pi}$ and $R$. Each increase of $R$ retains the preceding
region. The readings in \eqref{start:two} concern primes in a
moving interval. Here I change the radius of a circle in the
variable of the generating function.

\begin{theorem}\OrbHeading\label{allcircles}\ignorespaces
The function $H$ continues meromorphically to $|q|<1$. Its poles
are the simple poles $q_j$, with residues $-q_jc_j$. There is
one strictly increasing sequence $0<R_0<R_1<\cdots$ tending to
one such that, for every meromorphic function $K$ on the open disk
with the indicated germ at zero and every $j\ge0$,
\begin{equation}\label{qrootjump}
 u_j=\big(M_{R_j}(K)-M_{R_{j+1}}(K)\big)^{-2}.
\end{equation}
Changing any finite number of the readings by arbitrary complex
amounts leaves the formula valid with the same radii.
\end{theorem}
\begin{proof}
For each $r$ write
\[
 H_r^*(q)=\sum_{j<r}\frac{c_j}{1-q/q_j}+
              \sum_{k\ge0} F_r(k)q^k .
\]
By \Lem{qtail} the last series is absolutely convergent on
$|q|<\rho_r$ and locally uniformly convergent there. Successive
expressions agree on the smaller disk by summing a geometric
series. They give the required continuation and each pole has the
stated nonzero residue. The identity theorem gives the same
continuation for every $K$ in the assertion.

On a circle of radius $R\ne\rho_j$ the mean of $(1-q/q_j)^{-1}$
is one for $R<\rho_j$ and zero for $R>\rho_j$, by expanding in
$q/q_j$ or $q_j/q$. Subtracting the finitely many singular terms
in a larger disk therefore gives
\begin{equation}\label{cumread}
 F(0)-M_R(H)=\sum_{\rho_j<R} c_j .
\end{equation}
Choose $e^{-\pi}<R_0<\rho_0$ and
$\rho_j<R_{j+1}<\rho_{j+1}$ for every $j\ge0$.
The difference of the two means in \eqref{qrootjump} is exactly
$c_j=u_j^{-1/2}$. A finite change of readings adds a polynomial
whose mean on both circles is its constant coefficient.
\end{proof}

\begin{example}\OrbHeading\label{secondroot}\ignorespaces
The \growthlink{Verified.json}{computed brackets} give the first three
radii as $0.28423049$, $0.44121632$ and $0.53453224$ to eight decimal
places. Thus the circles of radii $2/5$ and $1/2$ isolate $u_1$.
I obtain
\[
 \begin{aligned}
 M_{2/5}(H)-M_{1/2}(H)&\simeq 0.38711880404557-0.08031035939938i,\\
 u_1&\simeq5.86956037734761+2.54488576688571i .
 \end{aligned}
\]
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.4cm,y=4.4cm,font=\small]
 \fill[sea!10,even odd rule] (0,0) circle[radius=.5] (0,0) circle[radius=.4];
 \draw[black!35,->] (-.63,0)--(.65,0) node[right] {$\Re q$};
 \draw[black!35,->] (0,-.62)--(0,.60) node[above] {$\Im q$};
 \draw[deep,thick] (0,0) circle[radius=.4];
 \draw[sea,thick] (0,0) circle[radius=.5];
 \fill[deep] (-.17786,.22170) circle[radius=.012] node[below left] {$q_0$};
 \fill[rust] (-.37141,-.23818) circle[radius=.014];
 \draw[rust] (-.37141,-.23818)--(-.55,-.32) node[left] {$q_1$};
 \fill[deep] (-.10301,-.52451) circle[radius=.012] node[below left] {$q_2$};
 \draw[deep] (.365,.163)--(.62,.225) node[right] {$R=2/5$};
 \draw[sea] (.322,.383)--(.62,.454) node[right] {$R=1/2$};
 \node[anchor=west,align=left] at (.71,-.23)
  {$F(0)-M_{2/5}=c_0$\\[5pt]$F(0)-M_{1/2}=c_0+c_1$\\[5pt]
   \textcolor{rust}{$M_{2/5}-M_{1/2}=c_1$}};
\end{tikzpicture}
\caption{The first three poles in the $q$-plane. Increasing the
radius from $2/5$ to $1/2$ adds $q_1$ alone. The contribution of
$q_0$ occurs in both cumulative sums.}\label{qcirclesfig}
\end{figure}

\begin{corollary}\OrbHeading\label{qnatural}\ignorespaces
Every point of the unit circle is a limit of poles. There is no
meromorphic continuation across any arc of the circle.
\end{corollary}
\begin{proof}
By \Lem{qgeometry}, $|u_j|=\pi(j+1)+O(1)$. Given $\phi\in\R$,
take $j+1$ nearest to $e^{\pi m+\phi/2}/\pi$ as the integer $m$
tends to infinity. Then $2\log|u_j|=2\pi m+\phi+o(1)$, and
$\rho_j\to1$. Hence $q_j\to e^{i\phi}$. A meromorphic function
cannot have an interior accumulation point of poles.
\end{proof}
The radii in \Th{allcircles} are chosen by interlacing. The
\growthlink{Selection.md}{finite radius search} uses a prefix
of coefficients and requires a separate accuracy check.

\section{Recovery of a root erased by an affine filter}\label{qcalibration}

Suppose I receive the coefficients of a meromorphic function $Y$
whose germ at zero agrees with $AH+B$, where $A$ and $B$ are
analytic in the open unit disk. The function $B$ may alter every
coefficient. For $A(q)=\alpha+\beta q$ the readings have the form
\[
 Y_k=\alpha F(k)+\beta F(k-1)+b_k,\qquad F(-1)=0 ,
\]
where $B(q)=\sum_{k\ge0}b_kq^k$. At a zero of $A$ the corresponding
pole of $H$ disappears. I first determine what can be read at each
surviving pole.

\begin{lemma}\OrbHeading\label{twocircles}\ignorespaces
For $0<s<t<1$ off the pole radii and $\ell\ge0$ integral, put
$J_\ell=M_s(q^\ell Y)-M_t(q^\ell Y)$. Then
\begin{equation}\label{qjump}
 J_\ell=\sum_{s<\rho_j<t}q_j^\ell c_j A(q_j).
\end{equation}
If there is exactly one index $j$ in this band with $A(q_j)\ne0$,
then $q_j=J_1/J_0$.
\end{lemma}
\begin{proof}
At $q_j$ the difference
\[
 \frac{q^\ell A(q)-q_j^\ell A(q_j)}{1-q/q_j}
\]
is regular. Subtract the corresponding singular terms for all poles
inside the larger circle. The remaining analytic part, including
$q^\ell B$, has the same mean on both circles. The calculation
in \eqref{cumread} gives \eqref{qjump}. In a band with one survivor
$J_0=c_jA(q_j)\ne0$, giving the ratio.
\end{proof}

For $J_1$ I multiply the function by the circle coordinate, including
its modulus. This shifts the original list one place with a zero at
the front. No new observation is needed. The band may contain many
erased sites. A nonzero value of $J_0$ alone does not establish
that just one site survived.

\subsection{The original index from the radius}

Let $v$ be a surviving site and put $\phi=-\frac12\log|v|$.
Then $\phi=\arg u_j$. Solve
\[
 \frac{\cosh y}{y}\sqrt{1-(y/\sinh y)^2}=\cot\phi,\qquad
 U(|v|)=y\cot\phi+iy,\qquad y\ge9/5 .
\]
By \eqref{qinverse} the solution exists and is unique for a genuine
site. The original label is
$j=\floor{\Re U(|v|)/\pi}$, irrespective of any earlier deletions.
The value of $A$ at the site is
\begin{equation}\label{qgain}
                  a_v=J_0\sqrt{U(|v|)} .
\end{equation}
If a proposed radius lies outside the range of this inverse, I
reject the candidate.

\begin{theorem}\OrbHeading\label{lostroot}\ignorespaces
Suppose $A(q)=\alpha+\beta q$ with $\beta\ne0$. Suppose two bands
as in \Lem{twocircles} each contain one surviving site, and that
the two surviving sites are distinct. The two pairs of differences
$(J_0,J_1)$ determine the filter, decide whether it erased a pole
and, in case of erasure, recover the original root.
\end{theorem}
\begin{proof}
Denote the sites by $v,w$. Recover the two values in \eqref{qgain}
and interpolate to get
\[
 A(q)=\frac{(w-q)a_v+(q-v)a_w}{w-v},\qquad
 q_*=\frac{v a_w-w a_v}{a_w-a_v}.
\]
The denominator of the second expression is $\beta(w-v)\ne0$.
Hence $q_*$ is the unique zero of $A$. If the radial inverse
exists at $|q_*|$, set $z=U(|q_*|)$. Require
\begin{equation}\label{qgenuine}
 \Re z\ge0,\quad \Im z>0,\quad \cos^2z=z^2,\quad
 q_*=\exp(2i\operatorname{Log} z).
\end{equation}
There are no purely imaginary roots, since $\cosh^2y>0$ and
$-y^2\le0$. Thus the first three conditions and \Lem{qgeometry}
give $z=u_j$ for some $j$. The last condition gives $q_*=q_j$,
so $A(q_j)=0$. Conversely every erased site is the unique zero
of the line, and its radial inverse gives the erased root.
\end{proof}

The phase condition cannot be omitted. Taking $q_*=-q_j$ gives
the same radius and the same solution of the cosine equation.
The last equality in \eqref{qgenuine} fails. Two survivors also
have a precise role. Through one prescribed nonzero value at $v$
I can draw an affine function vanishing at any specified $q_*\ne v$.

\subsection{A blind test with two controls}

I used the \growthlink{data/Report.md}{real-axis Mellin readings}
from height zero and the filter $(2+i)(1-q/q_*)$. I added
$10^6((k+1)+i(1-k))$ at $k=0,1,5,11$. In three trials the zero
was one of $q_0,q_1,q_2$. In two further trials it was $-q_0$ or
$-q_2$. I supplied only the altered coefficient list to the
\growthlink{reverse-test/Blind.py}{estimator}. I fitted a rational
function with denominator of degree ten, used the two poles of
least modulus and computed the singular coefficients from the
residues. For a fitted fraction $P/Q$ the coefficient at a simple
pole $v$ in the normalization of \eqref{qjump} is
$-P(v)/(vQ'(v))$.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}ccrr@{}}
\toprule
Erased index & Surviving indices & Error through 203 & Error through 320\\
\midrule
0 & 1, 2 & $2.22\cdot10^{-33}$ & $2.44\cdot10^{-53}$\\
1 & 0, 2 & $6.41\cdot10^{-34}$ & $3.96\cdot10^{-54}$\\
2 & 0, 1 & $3.43\cdot10^{-51}$ & $1.57\cdot10^{-80}$\\
\bottomrule
\end{tabular}
\caption{Absolute error in the erased root. The estimator receives
all heights from zero through the indicated endpoint. Indices start
at zero. The four altered entries occur in each run.}\label{qblind}
\end{table}

For the control $-q_2$ at height 320 the cosine residual was below
$2.45\cdot10^{-77}$, but the inferred zero was more than $1.069$
from $q_2$. At both heights the distance between the two unit
directions in the last test of \eqref{qgenuine} was less than
$1.768\cdot10^{-33}$ in the three erasure cases and greater than
$1.9999$ in both controls. I used $10^{-15}$ as the decision
threshold in this experiment. The \growthlink{reverse-test/Report.md}
{ten comparisons} at 640 and 760 digits gave overlapping enclosures
for the recovered quantities and the same labels.

Theorem~\ref{lostroot} uses the continued infinite germ. With the
analytic background unrestricted, a polynomial can alter any finite
prefix to any other prescribed prefix. Thus the finite test measures
the accuracy for these particular observations.

\section{Two displacements and an ordered quaternion product}\label{qordered}

The factor $z_n=e^{\lambda_n}$ determines $\lambda_n$ up to
$2\pi i k$ with $k\in\Z$. In \Th{qgrid} I used the radius strip
to choose the logarithm. I can instead use a second displacement.
The two limits for displacements 1 and $a$ change under a different
lift by the factors
\[
        1,\qquad e^{2\pi iak}.
\]
For $a=1/\pi$ the second factor is $e^{2ik}$ and for $a=1/e$ it
is $e^{2\pi ik/e}$. In either case the factor is injective in
$k$, by irrationality. This argument uses an observation at the
fractional displacement. A principal fractional power of the
integer observation makes a branch choice in advance.

\subsection{Order of the factors}

If coefficients and nodes are quaternionic, a left difference can
change the node it is meant to eliminate. For instance
$F(k)=JI^k$ gives $F(1)-IF(0)=-2K$, where $IJ=K=-JI$.
For a finite sum $\sum_j a_j q_j^k b_j$ with nonzero amplitudes,
put $x_j=a_jq_ja_j^{-1}$ and $y_j=b_j^{-1}q_j b_j$. Its Hankel
matrix of size equal to the number of terms has entries
\[
 \sum_j x_j^i(a_jq_j^N b_j)y_j^l,\qquad 0\le i,l<r .
\]
Thus, with $V_{ij}=x_j^i$, $W_{jl}=y_j^l$ and
$D_N=\operatorname{diag}(a_jq_j^N b_j)$, one has $H_N=VD_NW$.
When all three factors are invertible,
\[
 H_{N+1}H_N^{-1}=V\operatorname{diag}(x_j)V^{-1},\qquad
 H_N^{-1}H_{N+1}=W^{-1}\operatorname{diag}(y_j)W.
\]
These are ordered identities. The change
$(a,q,b)\mapsto(ag,g^{-1}qg,g^{-1}b)$, $g\ne0$, preserves
every reading. Thus I specify the axes when using the recovered
complex phases. See the \recordlink{hex-quat31/hankel/QuaternionGrid.md}
{finite matrix calculation} for the rank conditions.

\subsection{The signed coordinates}

Write $t_n=-2\log|u_n|$. For real $a,b$ take the ordered product
\begin{equation}\label{qproduct}
 Q_n(a,b)=e^{Iat_n}e^{Jbt_n}=w_n+Ix_n+Jy_n'+Kz_n' .
\end{equation}
Here $y_n',z_n'$ denote coordinates of the quaternion. I normalize
each observed complex factor by its modulus before multiplication.
Indeed $e^{a\lambda_n}=e^{2a\arg u_n}e^{iat_n}$. Without this
normalization the product acquires the factor $e^{2(a+b)\arg u_n}$,
which depends on the root. The two signed coordinates are
\[
 x_n=\sin(at_n)\cos(bt_n),\qquad y_n'=\cos(at_n)\sin(bt_n).
\]
For weights $p_n$ on a finite set put $A=\sum p_nx_n$,
$B=\sum p_ny_n'$. For $b>a$ write
$\theta_n=2(b-a)\log|u_n|$ and $\kappa=(a+b)/(b-a)$. Then
\begin{equation}\label{qplanes}
 (w_n+z_n',x_n-y_n',w_n-z_n',-x_n-y_n')
 =(\cos\theta_n,\sin\theta_n,\cos\kappa\theta_n,\sin\kappa\theta_n).
\end{equation}
This real linear change of coordinates multiplies squared lengths
by two. The difference $A-B$ sees the smaller frequency. The sum
$A+B$ sees the other frequency with the opposite sign.

\begin{proposition}\OrbHeading\label{qpositive}\ignorespaces
Suppose $p_n\ge0$ and $0\le\theta_n\le\pi/2$ on the support. Then
\[
 A^2+B^2\ge\frac{8(b-a)^2}{\pi^2}
               \left(\sum_n p_n\log|u_n|\right)^2.
\]
For $a=1/\pi$, $b=1/e$ this holds on the first $2\,387\,323$ roots.
\end{proposition}
\begin{proof}
Use $2(A^2+B^2)\ge(A-B)^2$ and
$\sin\theta\ge2\theta/\pi$ on the indicated interval.
In the numerical range \Lem{qgeometry} gives
$1<|u_n|\le7\,500\,000<e^{15.84}$. Also
$0.04956<1/e-1/\pi<0.04958$ and $2(0.04958)(15.84)<\pi/2$.
\end{proof}

For any fixed finite support and bounds
$0\le d_n<\sin\theta_n$, convergence in \Th{qgrid} gives
$A^2+B^2\ge(\sum p_nd_n)^2/2$ for the normalized measured
products at all sufficiently large heights, simultaneously for
all nonnegative weights. The height is chosen before the weights.

\subsection{One common change of reference}\label{qreference}

Suppose the first $m+1$ phases have span $\theta_m-\theta_0<\pi$.
Multiply every product on the left by $e^{I\phi}$, where
$\phi=(\pi-\theta_0-\theta_m)/2$. The new signed difference at $n$
is $\sin(\theta_n+\phi)$. Thus for nonnegative weights
\begin{equation}\label{qleft}
 (A')^2+(B')^2\ge
 \tfrac12\cos^2\big((\theta_m-\theta_0)/2\big)\left(\sum p_n\right)^2 .
\end{equation}
The multiplier is independent of the weights. By distributivity
I can apply it to the full sum after the addition. Keeping only
$A,B$ before the change would discard $w_n+z_n'$ in \eqref{qplanes}.

\section{The first cancellation of the ordered sums}\label{qcancel}

By a prefix of length $n$ I mean indices $0,\ldots,n-1$.
I allow arbitrary nonnegative real weights of sum one. In particular
an index may have weight zero. I work with the limiting products
\eqref{qproduct}.

\subsection{The two individual displacements}

I first pair each fractional displacement with 1. For each pair
I retain the coordinates $(x_n,y_n')$. In the joint calculation
I concatenate the two pairs in the order $1/\pi,1/e$ and use the
same weights for both. The first cancellation lengths are as follows.
\begin{center}
\small
\begin{tabular}{@{}lrrl@{}}
\toprule
Displacements & Length & Separating vector & Support at equality\\
\midrule
$1,1/\pi$ & 4 & $(1,4)$ & $0,2,3$\\
$1,1/e$ & 7 & $(-85,17)$ & $1,2,6$\\
Both, normalized & 19 & $(147,-539,-77,591)$ & $0,3,4,5,18$\\
Both, original moduli & 20 & $(321,-823,-164,891)$ & $0,4,5,18,19$\\
\bottomrule
\end{tabular}
\end{center}
For the preceding prefixes the scalar products with the indicated
vectors exceed $0.89,4.65,4.92,9.51$, respectively. For each last
column adjoin a 1 to each vector on that support and solve the square
system with right hand side the last coordinate vector. The
\mixlink{Threshold.py}{determinant enclosures} give nonzero
determinants and strictly positive solutions. Thus the systems
specify exact cancelling weights. For a single pair, rescaling
each vector by a positive number preserves the first cancellation
length, by reciprocal rescaling of the weights and normalization.
For the joint problem the two rescalings at a given index differ.

\subsection{Pairing the two fractional displacements}

For the remainder of this section take $a=1/\pi$ and $b=1/e$ in
\eqref{qproduct}. Now $13.84<\kappa<13.85$. Put
\[
 n_*=22\,882\,223\,698\,191,\qquad
 N_*=382\,168\,939\,937\,893,\qquad J_*=23\,432\,169\,134\,926 .
\]

\begin{theorem}\OrbHeading\label{qfirsttwo}\ignorespaces
The first prefix on which $A=B=0$ is possible has length $n_*+1$.
On the prefix of length $n_*$ the minimum of $A^2+B^2$ lies between
$2.54625909\cdot10^{-29}$ and $2.54625910\cdot10^{-29}$.
\end{theorem}
\begin{proof}
Write $P(x)=(\sin x,\sin\kappa x)$,
$u=\theta_0$, $v=\theta_{n_*-1}$, $w=\theta_3$ and $t=\theta_{n_*}$.
Define
\[
 r=\frac{\sin(\kappa u)-\sin(\kappa v)}{\sin u-\sin v},\qquad
 f(x)=r\sin x-\sin(\kappa x),\qquad H=f(u)=f(v).
\]
The \mixlink{FirstFailure.py}{endpoint calculation} gives
$8.99<r<9$, $6.45\cdot10^{-14}<H<6.46\cdot10^{-14}$,
$u<0.18<\theta_1$ and $\pi<v<t<14\pi/\kappa$.
On $[0.18,\pi-0.18]$ the sine chord gives
$f(x)\ge 8.99(0.36)/\pi-1>0.02$. On $[\pi-0.18,\pi]$ one has
$13\pi+0.1<\kappa x<14\pi-0.1$, so $f(x)\ge\sin(0.1)$.
On $[\pi,v]$ the function decreases, since $\cos x<0$ and
$13.5\pi<\kappa x<14\pi$. Thus $f(\theta_i)\ge H$ for all $i<n_*$.

The projection $H(r,-1)/(1+r^2)$ lies on the segment joining
$P(u)$ and $P(v)$. Indeed its first coordinate lies strictly
between theirs and all three points lie on the same line.
By \eqref{qplanes} the exact minimum is $H^2/(2(1+r^2))$.
The mass at zero is
$(Hr/(1+r^2)-\sin v)/(\sin u-\sin v)=0.16239377238634\ldots$.
Adjoin the next index. All three determinants
\[
 \det(P(w),P(t)),\qquad \det(P(t),P(u)),\qquad \det(P(u),P(w))
\]
are strictly negative by the same enclosures. Dividing them by
their sum gives positive weights at $0,3,n_*$, respectively, and
the alternating determinant identity gives zero.
\end{proof}

At this cancellation the weight of index 3 is only
$6.70456\cdot10^{-15}$ to six significant figures.
The two remaining coordinate sums in \eqref{qplanes} are approximately
$-0.676024164752$ and $0.826434737804$. Consequently the full
squared norm is $0.570001523589\ldots$. In \eqref{qleft} the
common angle is $-0.0664643821\ldots$ radians. For the same prefix
the rotated signed energy is greater than $0.001$ for every choice
of the weights.

\subsection{All four coordinates}

\begin{theorem}\OrbHeading\label{qfirstfour}\ignorespaces
The first prefix on which the full quaternion sum can vanish has
length $N_*+1$. On the prefix of length $N_*$ the minimum squared
norm lies between $3.25305566\cdot10^{-33}$ and
$3.25305568\cdot10^{-33}$. One unit quaternion, multiplying on the
left and fixed before the weights, gives this same minimum for
the sum of the squares of the two signed coordinates.
\end{theorem}

\begin{proof}
Put $X_i=\theta_i-\theta_0$ and
\[
 V(x)=(\cos x,\sin x,\cos(\kappa x),\sin(\kappa x)).
\]
Rotating the two planes of \eqref{qplanes} through $-\theta_0$
and $-\kappa\theta_0$ gives $V(X_i)$. Write $\mathcal L$ for
the resulting linear map from quaternion coordinates. Thus
$\mathcal L^t\mathcal L=2I$.

Solve for $D=(d_1,1,d_3,d_4)$ and $h$ from the four equations
\begin{equation}\label{qfourface}
 D\cdot V(X_i)=h,\qquad i\in\mathcal I=\{0,15,J_*,N_*-1\}.
\end{equation}
The \mixlink{Full.py}{interval calculation} gives a nonsingular
system and
\begin{align*}
 d_1&\simeq-0.09493455004357942,&
 d_3&\simeq 0.09493455004357951,\\
 d_4&\simeq 0.17082064906789942,&
 8.25\cdot10^{-17}&< h <8.26\cdot10^{-17}.
\end{align*}
The small difference $d_1+d_3=h$ is essential. I use the solutions
of \eqref{qfourface} throughout.

\pfstep{The supporting plane}
Put $F(x)=D\cdot V(x)$. The following enclosures cover the
whole interval. For each integer $m$ from 0 to 3330 I evaluate
the indicated function on the closed interval
$[m/1000,(m+1)/1000]$ by interval arithmetic.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Range & Strict inequality\\
\midrule
$[0,0.05]$ & $F'>0$\\
$[0.05,0.24]$, $[0.30,3.01]$, $[3.09,3.28]$ & $F>h$\\
$[0.24,0.30]$, $[3.01,3.09]$ & $F''>0$\\
$[3.28,3.331]$ & $F'<0$\\
\bottomrule
\end{tabular}
\end{center}
The two convex intervals contain $X_{15}$ and $X_{J_*}$,
respectively, each with its two adjacent nodes. At all four
neighbors $F-h>2.9\cdot10^{-28}$. Increasing secant slopes
then exclude every other sampled node in either interval.
In particular, I need no assertion that the continuous minimum
occurs at a sampled point. Finally $3.28<X_{N_*-1}<X_{N_*}<3.331$.
The strict order of the phases now proves
$F(X_i)\ge h$ for every $i<N_*$.

\pfstep{The distance and the next point}
Cauchy's inequality gives a lower bound $h^2/(2\|D\|^2)$ for
the squared quaternion norm. Solve
\[
 \sum_{i\in\mathcal I}p_iV(X_i)=hD/\|D\|^2 .
\]
The four coefficients are positive. Taking the scalar product
with $D$ gives $\sum p_i=1$, so the bound is attained.
Adjoin $N_*$ and solve with right hand side zero and an extra
row imposing unit total mass. The two solutions are given below
to eight decimal places.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Index & Nearest point & Zero\\
\midrule
$0$ & 0.32829808 & 0.32829808\\
$15$ & 0.17171382 & 0.17171382\\
$J_*$ & 0.17089996 & 0.17089996\\
$N_*-1$ & 0.32908814 & 0.23452043\\
$N_*$ & 0 & 0.09456770\\
\bottomrule
\end{tabular}
\end{center}
Both matrices have determinants excluding zero in the
\mixlink{Full.json}{enclosures}, and all five coefficients of the
second system are strictly positive. The equations give exact
cancellation. The rounded entries in the table are for comparison.

\pfstep{The common multiplier}
Set $d=\mathcal L^tD/(\sqrt2\|D\|)$, a unit vector in the order
$(1,I,J,K)$. The $I$ coordinate of
\[
             (d_1'+I d_0'+J d_3'-K d_2')Q,
 \qquad d=(d_0',d_1',d_2',d_3'),
\]
is $d\cdot Q$. It is at least $h/(\sqrt2\|D\|)$ on every
admissible sum. The multiplier has unit norm. At the nearest
point the square of this one coordinate already equals the
whole squared norm. Hence the $J$ coordinate there is zero.
\end{proof}

For reproducibility, the endpoints in both proofs are obtained
by bisection of \eqref{qlevel} in $1\le y\le64$, using strict
inequalities at each comparison. The \mixlink{FirstFailure.json}
{two-coordinate computation} uses 172 and 345 bisections at
84 and 155 decimal digits. The four-coordinate computation uses
210 and 345 at 95 and 155 digits. The equations, sign tests and
subintervals above suffice without enumerating the full prefix.
For the single pair the unnormalized products have the same first
cancellation lengths by positive rescaling. The stated minima
use the normalized products.

\section{A common harmonic for signed weights}\label{qframe}

For arbitrary real weights three unknowns already give a nonzero
kernel for two real coordinates. I now allow the frequency to be
chosen after receiving the weights. I keep that frequency the same
for all the labelled sums.

\begin{theorem}\OrbHeading\label{qfejer}\ignorespaces
In each of finitely many lists let
$0\le\theta_0<\cdots<\theta_{n-1}\le\pi/2$ and assume that for
some $\Delta>0$ belonging to that list,
\[
 \theta_j-\theta_i\ge(j-i)\Delta\quad(j\ge i),\qquad
 \theta_j+\theta_i\ge(i+j+1)\Delta .
\]
For the list $e$ write $S_e(l)=\sum_i b_{ei}\sin(l\theta_{ei})$
with $b_{ei}\in\R$. If the integer $L\ge2$ satisfies
$L\Delta\ge4\pi$ on every list, then for some $1\le l<L$,
\begin{equation}\label{qfejervalue}
 \sum_e S_e(l)^2\ \ge\ \frac{3L}{8(L-1)}\sum_e\sum_i b_{ei}^2 .
\end{equation}
\end{theorem}

\begin{proof}
For one list put
\[
 D_L(t)=\sum_{0\le p,q<L}\cos((p-q)t)
       =\left|\sum_{p=0}^{L-1}e^{ipt}\right|^2 .
\]
Here $D_L(0)=L^2$ and $D_L(t)\le\pi^2/t^2$ for $0<|t|\le\pi$,
by the sine chord. Twice the sum of $S(p-q)^2$ is
\[
 \sum_{i,j}b_i b_j\{D_L(\theta_i-\theta_j)-D_L(\theta_i+\theta_j)\}.
\]
Remove the diagonal of the first term. The sum of the absolute
bounds in each remaining row, after taking out $\pi^2/\Delta^2$,
is at most
\[
 \sum_{j\ne i}\frac1{(i-j)^2}+\sum_{j\ge0}\frac1{(i+j+1)^2}
 \le 2\sum_{k\ge1}k^{-2}\le4 .
\]
Indeed the second sum fills the missing negative indices in the
first. Symmetry and $2|b_i b_j|\le b_i^2+b_j^2$ give
\[
 \left|2\sum_{0\le p,q<L}S(p-q)^2-L^2\sum_i b_i^2\right|
      \le \frac{4\pi^2}{\Delta^2}\sum_i b_i^2 .
\]
Consequently the sum of squares is at least
$3L^2\sum_i b_i^2/8$. Add over the lists first. The $L$ diagonal
pairs are zero and the squared sums are even in $p-q$. Taking
the largest value among the remaining $L(L-1)$ pairs proves
\eqref{qfejervalue}.
\end{proof}

\subsection{Application to the measured products}

Take the first $n\ge1$ roots, $\delta=b-a>0$, $R_n=\pi n+1$,
$2\delta\log R_n\le\pi/2$ and
$\Delta=\delta(\pi-2)/R_n$. The estimates in \Lem{qgeometry}
give
\[
 |u_j|-|u_i|\ge(j-i)(\pi/2-1)\quad(j>i),\qquad
 |u_i|-1\ge(i+1/2)(\pi/2-1).
\]
Use $\log y-\log x\ge(y-x)/R_n$ for $0<x\le y\le R_n$.
Thus the two spacing conditions hold for
$\theta_i=2\delta\log|u_i|$. In each normalized observation raise
the two complex factors separately to the $l$th power before
putting them on their respective axes. The limiting signed difference
is $\sin(l\theta_i)$.

For fixed $n,L$ the sum of the squared errors in these differences
over $i<n$ is eventually at most $1/100$ simultaneously for $l<L$,
by \Th{qgrid}. For any real weights $p_i$ choose $l$ by
\Th{qfejer}. Cauchy's inequality gives
\[
 |A_l-B_l|\ge(\sqrt{3/8}-1/10)
                \left(\sum_{i<n}p_i^2\right)^{1/2}.
\]
Thus at every sufficiently large height, for every real weight
list, some $1\le l<L$ satisfies
$A_l^2+B_l^2\ge\sum_{i<n}p_i^2/8$. The
\mixlink{Quartets31.lean}{measured version} has exactly this
order of quantifiers. Powers of the individual factors must be
available before addition.

\subsection{Recovery at known sites without the zeroth moment}

There is a different economy if the sites are known and both
real coordinates are measured at every frequency.

\begin{theorem}\OrbHeading\label{qhalf}\ignorespaces
Let $z_i=e^{it_i}$ be distinct known points with $|t_i|\le\pi/3$.
If there are at most $2d$ points, the first $d$ complex moments
$m_l=\sum_i p_i z_i^l$, $1\le l\le d$, determine all real
weights $p_i$, including their sum.
\end{theorem}
\begin{proof}
The empty case is immediate. Pad the list to length $2d$ by
repetition of a point and write $P(X)=\prod_{i=1}^{2d}(X-z_i)$,
with coefficients $P_j$. For the middle coefficient one has
\[
 (-1)^d e^{-i\sum t_i/2}P_d=
 \frac{2^d}{d!}\sum_{\mathcal M}
     \prod_{\{i,j\}\in\mathcal M}\cos((t_i-t_j)/2),
\]
where $\mathcal M$ runs over perfect matchings of the labelled
indices. Indeed, in expanding $\prod_{\{i,j\}}(z_i+z_j)$ each
choice of $d$ indices occurs $d!$ times over the matchings, by
pairing the chosen indices bijectively to their complement.
Each cosine is at least $1/2$. Hence
$|P_d|\ge\binom{2d}d/2^d>0$. Now $m_{-l}=\overline{m_l}$ and
\[
                \sum_{j=0}^{2d}P_jm_{j-d}=0 .
\]
This determines $m_0$. For the original distinct points take as
many consecutive known moments as there are points. The matrix is
Vandermonde times an invertible diagonal. This proves uniqueness
and supplies the weights.
\end{proof}
The multiplier for a common absolute error in the positive moments
when recovering $m_0$ is at most
$2\sum_{l=1}^d|P_{d+l}|/|P_d|$, by the symmetry of the coefficients
in modulus. Close points can still make the final inversion sensitive.

\section{Six labelled sums on 31 primes}\label{primechannels}

I return to $Q_1$ in \sref{qr23}. I now use $\log(p/X)$ in the
phase and the two Gaussian factors of the quartic in \sref{rings529}
for the signs. The following finite example asks how much of a
weighted sum can be recovered when the prime locations are known.

\subsection{Conjugate signs at one prime}

The two branch discriminants of $A\pm iB$ in \sref{rings529} are
$-5045155\pm1027708i$, with norm $26509772707289$. For
$p\equiv1\bmod4$, order the two roots of $i^2=-1$ by their
least nonnegative residues and take the two quadratic characters
of $-5045155+1027708i$ in this order. For $p\equiv3\bmod4$ use the
two conjugate values in $\F_{p^2}$. Both signs then equal the
quadratic character of the norm in $\F_p$, since
$(p^2-1)/2=(p+1)(p-1)/2$. Call the signs $u_p,v_p$ and put
\[
 G_p=(u_p+v_p)/2,\qquad D_p=(u_p-v_p)/2 .
\]
Then $G_p^2+D_p^2=(u_p^2+v_p^2)/2$. At 73 the two residues
are 27 and 46 and the signs are $-1,1$. The first sum alone
would give zero at this prime. The second retains the full
coefficient. At 41 the signs are $1,0$ and the squared norm is
$1/2$. At 31 the leading quadratic coefficients vanish. I use
the discriminant character there, giving $1,1$.

For a list with signs of modulus one use the two weights
$p_iG_i,p_iD_i$ in \Th{qfejer}, where $p_i$ here denotes a real
weight. The right side retains the full sum of squared weights.
The two entries at a given prime always have the same logarithm.
They must be kept in separate lists before choosing the frequency.

\subsection{The measurements}

There are 31 primes $23<p\le500$ represented by
$2x^2+xy+3y^2$. For each choose $y>0$. The six labels
$a,b,c,o,z,k$ refer in order to the residues $8,2,5,6,3,0$
of $y/x\bmod9$. The \mixlink{PrimeExample.py}{enumeration}
uses $8p=(4x+y)^2+23y^2$ and checks uniqueness on this range as
well as the absence of a cubic root. Take
\[
 X=\sqrt{24\cdot500},\quad
 \omega=\frac{2\pi}{3\log(500/24)},\quad t_p=\omega\log(p/X).
\]
For $E=G,D$ and each label $s$ I observe
$m_l(s,E)=\sum_{p\text{ labelled }s} c_p E_p e^{ilt_p}$.
The nonzero coefficients in each list occur at the following
primes.
\begin{center}
\small
\begin{tabular}{@{}cll@{}}
\toprule
Label & $G$ & $D$\\
\midrule
$a$ & $127,139,193,397,487$ & $349$\\
$b$ & $31,277,331,409$ & $73$\\
$c$ & $151,163,439,499$ & \\
$o$ & $41,47,179,197,491$ & $41,461$\\
$z$ & $29,71,131,257$ & \\
$k$ & $233,239,269,311,443$ & $353$\\
\bottomrule
\end{tabular}
\end{center}

\begin{proposition}\OrbHeading\label{qthree}\ignorespaces
On these known labelled sites the first three complex frequencies
determine all real coefficients $c_p$. The first two do not
determine even their sum, including when all $c_p$ are strictly
positive.
\end{proposition}
\begin{proof}
Every list has at most five entries and $|t_p|\le\pi/3$.
Apply \Th{qhalf} to each nonempty list. From the two recovered
values $c_pG_p,c_pD_p$ multiply by $G_p,D_p$ respectively,
add and divide by $G_p^2+D_p^2>0$.

On the five primes of the first row in the $G$ column put the
four real rows $G_p\cos(lt_p),G_p\sin(lt_p)$, $l=1,2$, followed
by a row of ones. The determinant exceeds $0.00733$.
Let $b=(b_p)$ solve this system with right hand side $(0,0,0,0,1)^t$,
and extend by zero elsewhere. Put
\[
 c_p^\pm=\frac{\log p}{2(p-1)}\pm\frac{b_p}{100}.
\]
The \mixlink{TwoReadings.py}{two interval computations} give a
minimum coefficient greater than $0.00192$. The four equations
preserve both complex readings, and the $D$ entries vanish at
these five sites. The two totals differ by exactly $1/50$.
They are $0.529796520347\ldots$ and $0.549796520347\ldots$.
\end{proof}

\newpage
\pfstep{Number and choice of readings}
There is a shorter measurement list if the first sign $G_p+D_p$
is directly observable with the stated ordering. It has modulus
one at all 31 primes. Take frequencies $53,92,97$, numbering
the three cosine rows $0,1,2$ and the three sine rows $3,4,5$.
Keep all rows at $a,o,k$, omit row 0 at $b$, and keep $1,2,4,5$
at $c,z$. This uses 31 real components of 16 complex observations.
For each resulting square matrix $V$ all leading principal minors
of $V^tV-3(0.1054)I$ are positive by the
\recordlink{hex-quat31/incidence/links/Single31.py}{interval test}.
Thus the Euclidean inverse norm is less than $1.779$. Reversing
the choice at 41 would give a zero column. These measurement
counts assume that the six labels are retained.

\pfstep{A mass estimate without the labels}
For $c_p=\log p/(2(p-1))$ on this list, subtract the measure
$dy/6$ on $[\log(24/X),\log(500/X)]$. Its mass is
$D=\log(500/24)/6$. The first eight centered cosine moments are
\[
 \sum_p c_p\cos(lt_p)-\frac{\sin(l\pi/3)}{3l\omega},
                   \qquad 1\le l\le8 .
\]
Using $H_8$ of \Th{chebnew} gives $S_*=0.033704143257\ldots$.
Inserting it in \eqref{massbrackets} gives the outward bounds
\[
 0.033704134873 <\sum_p c_p-D<0.033704151118 .
\]
The direct sum gives $0.033704142334\ldots$.
The \mixlink{PrimeExample.json}{calculation} uses the same prime
support in the moments and the direct sum. It estimates one mass
without solving for the 31 coefficients. A bound uniform over
the regular scales would require control of the corresponding
centered moments at those scales.

\setcounter{equation}{\value{equationbeforeIX}}
\let\theequation\oldorbtheequation
\let\theHequation\oldorbtheHequation

\appendix
\makeatletter
\def\toclevel@section{-1}
\def\toclevel@appendix{-1}
\makeatother
\clearpage
\setlist[enumerate]{label={\rmfamily(\roman*)},nosep,leftmargin=2.3em,topsep=4pt}
\section{Dependence on the original separation argument}\label{audit}

Three statements enter the comparison in different ways. The direct
constructions of Sections~\ref{onecut} and~\ref{strips} give tests
in their stated ranges. Theorems~\ref{cofinal} and~\ref{square}
identify equivalent conditions for \eqref{sep}. The existence of
tests in the unrestricted exponential range in this work still comes
from the historical construction in \cite{OAI,OrbSources,Archive}.

\subsection{The comparison of the December proofs}\label{historicalproofs}
I replaced eight of the original proofs. Seven concern centering,
sums on views and layouts, sampling, scaling, residues and geometric
generation. The eighth supplies the numerical separation estimate.
In the \gitref{docs/preprints/2026-12-28/Replay.md}{joint replay} I
kept the same eight replacement proofs and the same 29 stopping
declarations for the project comparison. I counted each declaration
once, including definitions and generated helpers. The counts below
are restricted to the Tensor modules. The last two columns refer to
the first row.
\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Proof of the pair & Obstruction & Tensor & Omitted & Added\\
\midrule
Original & $4\,460$ & $5\,250$ & 0 & 0\\
Scheduled compression & $4\,410$ & $5\,200$ & 54 & 4\\
Integer separation & $4\,389$ & $5\,179$ & 72 & 1\\
Direct test over $\Q$ & $4\,348$ & $5\,138$ & 112 & 0\\
Opening the width constraint & -- & $5\,129$ & 123 & 2\\
Energy descent & -- & $5\,115$ & 137 & 2\\
\bottomrule
\end{tabular}
\end{center}
The original matrix obstruction uses $4\,460$ Tensor declarations,
and the local product formula uses $822$. The two lists have $32$
in common. Thus $4\,460+822-32=5\,250$. The direct rational test
retains $4\,348$ of the obstruction list and the entire local
product list, with the same intersection. All $112$ omissions at
this step occur on the obstruction side.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[sea!15] (0,0) rectangle (11.34,.56);
\fill[rust!65] (11.34,0) rectangle (11.422,.56);
\fill[deep!82] (11.422,0) rectangle (13.45,.56);
\node[anchor=west, text=deep] at (0,1.08) {\small\bfseries Matrix input alone\quad 4,428};
\node[anchor=east,text=deep] at (13.45,1.08) {\small\bfseries Local product alone\quad 790};
\draw[rust,thick] (11.381,0)--(11.381,-.36)--(9.75,-.36);
\node[anchor=east,text=rust] at (9.75,-.36) {\small\bfseries 32 used by both};
\end{tikzpicture}
\end{center}

The original pair uses $94$ Tensor modules. The larger receiver
adds four Tensor declarations. In each of the first four rows the
intersection with the original local product list has the same
$32$ names on the obstruction side. The direct proof bypasses the
old local product theorem. Counting its actual two branches,
failure of the four-site order and passage from a non-tree price
to the pair, gives
\[
 4\,348+822-32=5\,138=4\,436+805-103.
\]
The two scheduled runs remove $54$ original names. Descent and the
tighter recut remove $18$ more, and the change of widths and row bound
remove a further $40$. Four temporary names enter and leave. Only
\texttt{Diagonal.Final} disappears as a whole module. The project
count at this step is $8\,549$, compared with $8\,455$ originally.

The second and third replacements of the obstruction leave
$5\,179$ and $5\,138$ names in the pair. The difference of $41$
is already present in the construction of the tests.
Interchanging the middle coordinates saves \texttt{Term.width}
in their application. Six paths still reach it in their construction.
Opening the term gives the field $u+v\le w$ directly. As shown in
\sref{widthrestriction}, one extra bit quadruples the maximum entry.
This change removes eleven names, including the one name shared
with the local product list, leaving $821$ of $822$. It introduces
\texttt{Term.casesOn} and \texttt{Term.rec}. Thus
$5\,138-11+2=5\,129$.

The first four rows are compared in the 488-target replay. The
\gitref{docs/preprints/2026-12-28/Width.md}{width} and
\gitref{docs/preprints/2026-12-28/Energy.md}{energy} comparisons
extend it to 495 and 530 targets, respectively. In the last row
$5\,113$ names from the first row remain among $5\,115$ in $93$ modules. The count for the whole
project increases from $8\,455$ to $8\,575$.
In the \gitref{docs/preprints/2026-12-28/Retained.md}{last proof}
$3\,849$ Tensor declarations enter through finding the interval of
failures and a further $476$ through descent. Thus $4\,325$ enter
before the application of the test. The application by itself
reaches $106$. The \orb{orb-reinforce28/ReplayFinal.log}{joint record}
identifies the eight replacements. These counts measure the
dependence of specified proofs. They do not imply that each retained
declaration is necessary.

In an earlier \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/8f36f5432b5940cbfaade9fd043bd9042a1f6e7d/docs/preprints/2026-12-28/Obstruction.md}{calculation}
with different imports I counted $5\,153$ Tensor declarations for
the direct pair. Of the $5\,250$ declarations in the original list,
$3\,555$ are \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/8f36f5432b5940cbfaade9fd043bd9042a1f6e7d/verification/liu-cylinder/research/prime-orb/Ranking.md}{theorems}.

\subsection{The later dependency graphs}\label{latergraphs}
The following counts use the import groups of \cite{Archive} and
the present manuscript. In particular the row with $5\,130$ uses a
different comparison from the preceding count of $5\,115$.

The table gives counts for the proofs used here, including the root of
each dependency graph. The third column counts declarations owned by
the tensor library. The last two count intersections with the fixed
reference set of $3{,}849$ names in \cite{Archive} and its distinguished
subset of $55$. I take these intersections by declaration name.

The Phase II graph of types and values in Lean 4.37.0 contains
$94\,380$ declarations and $2\,653\,442$ edges. The figure shows
where the polygon obstruction enters the construction. The counts
in the figure refer to the set of $3\,849$.
\begin{center}
\includegraphics[width=.94\linewidth]{PricePaths.pdf}
\end{center}

\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Proof & All & Tensor & Reference & Subset\\
\midrule
\multicolumn{5}{@{}l}{\emph{Phase II}}\\
Energy construction of the pair & $93{,}629$ & $5{,}130$ & $3{,}849$ & $55$\\
Separation given the polygon obstruction & $28{,}803$ & $209$ & $0$ & $0$\\
Pair given the polygon obstruction & $88{,}504$ & $1{,}021$ & $0$ & $0$\\
Pair given cofinal failure of patch expansions & $88{,}986$ & $1{,}354$ & $101$ & $1$\\
Pair using the historical obstruction & $93{,}530$ & $5{,}100$ & $3{,}833$ & $55$\\
Cofinal failure by the historical construction & $93{,}515$ & $5{,}104$ & $3{,}833$ & $55$\\
\midrule
\multicolumn{5}{@{}l}{\emph{Present manuscript}}\\
Bounded generators in Lemma~\ref{bounded} & $9{,}262$ & $0$ & $0$ & $0$\\
Pair given the real-span hypothesis & $88{,}862$ & $1{,}039$ & $0$ & $0$\\
Band identity \eqref{turnsum} & $73{,}660$ & $0$ & $0$ & $0$\\
First proof using the six directions & $121{,}958$ & $5{,}278$ & $3{,}849$ & $55$\\
Six directions using the supplied prices & $117{,}154$ & $1{,}043$ & $0$ & $0$\\
Single direction in Theorem~\ref{cap} & $117{,}286$ & $1{,}043$ & $0$ & $0$\\
Gain from the volumes given prices & $155{,}140$ & $360$ & $0$ & $0$\\
Earlier moving example & $137{,}192$ & $5{,}269$ & $3{,}849$ & $55$\\
Moving example by fixed intervals & $91{,}119$ & $0$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\end{center}

\begingroup
\newcommand{\src}[2]{\href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/33109f93cfcc88a13c5d8e797a1ceb4c0ddc4609/verification/prime-orb-phase2/work/#1}{#2}}
\newcommand{\entry}[2]{\src{orb-librarian-web-audit29/#1}{#2}}
\newcommand{\arch}[2]{\href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/33109f93cfcc88a13c5d8e797a1ceb4c0ddc4609/verification/prime-orb-phase2/#1}{#2}}

The two unconditional comparisons at the end of the first group
are \texttt{HardWeb.control} and \texttt{Fast.closed}. In the
\entry{WebTensor.tsv}{first comparison} the old names agree exactly
with those of \texttt{Barrier.fixed\_price}. The
\entry{OldOnly16.tsv}{sixteen omitted names} include the catalogue,
its alternatives argument and several budget estimates.
Stopping each path at its first entry into the reference set gives
\entry{FirstExits29.tsv}{$2\,045$ edges from $235$ callers to $544$
suppliers}. The fixed-phase proof gives $2\,059$ edges with $2\,027$
in common. Both proofs eventually reach the same $3\,833$ names.

Three replacement proofs already match the types for a unique valid
bit assignment, configuration equality and injectivity of the records. For the
first and third alone the recorded downstream list has 55 further
declarations, including seven definitions. A change of proof can require
rechecking definitions and their callers. I count a replacement only
after checking the resulting price theorem and tracing it again.

See the \phase{schedules/Records.lean}{record identities},
\phase{install/RecordPaths.tsv}{callers}, \arch{Sources.tsv}{source table}
and \arch{Check.py}{verifier}.
\endgroup

In the \phase{area/PrimeOrbQuaternionPrice29.lean}{quaternion proof}
I used the closure calculation of \sref{pivot} in routing and grafting.
The two substitutions were checked through $29$ consumers.
The resulting \texttt{QuaternionPrice.pair} has the same price type.
Its separate graph reaches $93\,844$ declarations including the root.
The other historical inputs to that argument remain in use.

The last two rows of the second group have the same statement. I replaced the call to
the price estimate by a lower estimate for the primes of a fixed
band. The checked statement gives the strict inequality of
\Prop{moving} and maximality for nonnegative weights when $q$ is
prime and $\log q\ge1$. I prove the extension to integer $q\ge2$
with $b=q^n$, the exact interval, the asymptotic formula and the
longer intervals of Remark~\ref{lastband} in the text.
The count in the last row refers to the first check of this proof,
before extracting the smaller import list in \cite{TurnProofs}.

The first proof of the exceptional-set estimate called the price
existence theorem a second time inside the recovery of the lower
estimate. I replaced that call by the construction in \Inp{point}
using the supplied witnesses. The revised estimates at one direction
and at the union of directions were checked against the original types.
This change preserves the arithmetic inputs. Vanishing of a reference
count under a hypothesis does not give a construction of that hypothesis.

The local checks of the new files use Lean 4.37.0 with the shared libraries.
They include the two cell volumes, \eqref{recover}, \eqref{volsum},
the gain inequality of \Th{pricefromvolume} and the strict cap in
\Th{cap}. The polynomial proof, the deductions in
Proposition~\ref{transfer} and Corollary~\ref{volumeprice}, and the
sharpness by mixtures are written arguments. The graph counts in the second table come from
complete traversals,
including two checks of the volume estimate. The private extraction
and the subsequent library traversal give the same count. I use the
parity argument in \Lem{parityend} to include $C=0$ with $A=C+4$
in the written proof of \Th{square}. The archived formulation uses
$A=\max(C,1)+4$. The
recorded axioms are propositional extensionality, classical choice
and quotient soundness. I give a separate source list for the commutator calculation, the
band identity, the cell volumes, the bounded generators and the
moving example in \cite{TurnProofs}. That list contains 77 modules
from \cite{OAI}. None belongs to the tensor or price module families.
The price comparison of \Th{cap} uses the dependencies shown in the
table.

\subsection{Volumes on the prime cylinder}
The integral formulas \eqref{kernel} and \eqref{pulse}, nonnegativity
of $W$ for $e^u\ge2$, and the separation of the three residue sets
given the endpoint congruence for $p>20$ have been checked in Lean.
The cell integration and the prime jump in \eqref{recover} have also
been checked. The proof of \Th{identify} for the two volumes, the
comparison of the sums on partial intervals and the asymptotic
estimates are written proofs. In the nine-prime example I tested
all $19{,}683$ assignments by exact integer and rational arithmetic
on the coefficients. Separate interval calculations give the two
numerical inequalities in \sref{accuracy}. I used rational interval
arithmetic for the bounds in \sref{optimal}.

The proofs of the volume kernel, the cell formulas and the
turn weight are included in \cite{TurnProofs}.

\subsection{Sums on regular bands}

I give the algebraic representation test, the identity with the
sextic average and the signed integral comparison in \cite{TurnProofs}.
The files also include the fixed-error mean estimate, the shifted
integrals, \Prop{flatbound} and the packing comparison for arbitrary
bands and for their listed intervals. The mesh comparison in
\Th{packing}, the prime-power estimates, the analytic arguments in
\sref{mesh}, \Lem{rational}, Theorems~\ref{main}, \ref{runbound}
and \ref{uniformsquare}, and Corollary~\ref{allJ} are written proofs.
The file \texttt{TurnSlack.lean} gives the implication from a
positive unit-interval square estimate to the all-length comparison
with \eqref{explicitu} at $r=R$, $h=a\le1/2$, on intervals in
$\log H$. It also gives the transfer to the sextic comparison
under the fixed-length square estimates. The estimates supplying
these hypotheses, the sharp rates, the maximal bounds, the lower
constructions and the finite optimization are written arguments.
I give the closed interval argument in \sref{coefficienttest} by
partial summation and integration over the first interval.
The earlier formal theorem in \cite{Single} has a different
fixed-$J$ threshold and different hypotheses.

\subsection{Additional calculations and proof records}\label{qrecords}

The \recordlink{README.md}{31 December archive} contains the
\recordlink{ellipse-research31/index/README.md}{statement index},
\recordlink{ellipse-research31/matrix/Status31.json}{dependency records}
and numerical inputs. For \Th{lostroot} the
\growthlink{lost/Lost31.lean}{formal proof} uses two bands with distinct
unique survivors, analytic background and nonzero affine slope. The
\recordlink{ellipse-research31/matrix/missing-signal-audit.json}{dependency check}
reached 59,470 declarations with no missing entry.
The \growthlink{reverse-test/Checked.json}{ten comparisons} use finite data.

For \Th{sharpellipse} see the
\recordlink{ellipse-research31/rows/diagonal/Diagonal31.lean}{diagonal calculation}.
The \mixlink{Cheb31.lean}{polynomial proof} concerns $3-4\cos x$.
I give the symmetrization argument in \sref{cosprice}.
For the \mixlink{Quartets31.lean}{ordered products} and
\mixlink{Half31.lean}{known sites} see \sref{qordered} and \sref{qframe}.
The extremal indices in \sref{qcancel} use written proofs and interval certificates.

\clearpage
\section{A pole on the line \texorpdfstring{$\Re s=1/2$}{Re s = 1/2}}\label{thetacheck}

The logarithmic derivatives in \eqref{primary} can have a common
pole. I give an example in which the pole survives in their
linear combination. I also calculate the two factors at twice
and three times its ordinate.

\begin{proposition}\OrbHeading\label{thetapole}\ignorespaces
Put $I=[a,b]=[2.87133975,2.87133995]$. There is a $\gamma\in(a,b)$
such that $\mathcal P$ has a pole at $1/2+i\gamma$ with negative
odd integral residue. For $t\in 2I\cup3I$ both
$\zeta_F(1/2+it)$ and $D_3(1/2+it)$ are nonzero.
\end{proposition}

\begin{proof}
Let $\alpha=2\pi/\sqrt{23}$. With the notation of \sref{tworows} put
\[
 \begin{array}{c|cc}
 L & c_n & A\\ \hline
 \zeta_F &r_0(n)+2r_1(n)&3\\
 D_3     &r_0(n)-r_1(n)&0 .
 \end{array}
\]
Thus $L(s)=\sum_{n\ge1}(c_n/2)n^{-s}$ for $\Re s>1$.
The number of ideals of norm $n$ in $F$ is at most the number
of divisors of $n$, by the three local splitting cases. In
particular $|c_n|\le2n$ in both rows.

\pfstep{The two integrals}
Write $C(y)=\sum_{n\ge1}c_n e^{-\alpha n y}$. For either quadratic
form the matrix of $2Q_j/\sqrt{23}$ has determinant one and its
inverse is obtained by interchanging the coordinates and changing
one sign. Poisson summation on $\Z^2$ therefore gives
$C(y)+A=y^{-1}(C(1/y)+A)$. Splitting the Mellin integral at one
gives
\[
 \alpha^{-s}\Gamma(s)L(s)
 =\frac12\int_1^\infty C(y)(y^s+y^{1-s})\,\frac{dy}y
     +\frac A2\left(\frac1{s-1}-\frac1s\right).
\]
At $s=1/2+it$ this is the real number
\begin{equation}\label{thetaread}
 R_L(t)=\int_0^\infty e^{x/2}\cos(tx) C(e^x)\,dx
                -\frac{A}{2(t^2+1/4)}.
\end{equation}
I use the \gitref{validation/dottie-score/dedekind-mixed-theta/discriminant23-dottie.md}{normalization of the two folded integrals},
with the origin omitted in both theta sums.

\pfstep{Truncation}
In each integral I keep $n\le24$ and $0\le x\le4$.
Writing $y=e^x$ and using $y^{-1/2}\le1$, I bound the two omitted
parts respectively by
\[
 \frac2\alpha\frac{e^{-25\alpha}}{1-e^{-\alpha}}<3\cdot10^{-14},
 \qquad
 \frac2\alpha\frac{e^{-\alpha e^4}}{1-e^{-\alpha e^4}}<10^{-29}.
\]
Here $\alpha>13/10$. For $t\ge2$ the inequality
$(\log y)/\sqrt y\le2/e$ for $y\ge1$ gives
\begin{equation}\label{thetamotion}
  |R_L'(t)|\le \frac2\alpha\frac{e^{-\alpha}}{1-e^{-\alpha}}
                     +\frac3{t^3}<1 .
\end{equation}

\pfstep{Integration}
I divide $[0,4]$ into 256 equal intervals and interpolate the
truncated integrand at the sixteen equally spaced nodes of
each interval, including both endpoints. For $0\le x\le4$,
$|z-x|\le1/2$ and $|t|\le9$,
\[
 \Re(\alpha e^z)\ge (13/10)e^{-1/2}\cos(1/2)>2/3.
\]
On this disk the modulus of the truncated integrand is at most
\[
       e^{9/4}e^{9/2}\sum_{n\ge1}2n e^{-2n/3}<5000 .
\]
By Cauchy's estimate its sixteenth derivative at $x$ divided
by $16!$ has modulus at most $5000\cdot 2^{16}$. The product of
the sixteen distances in the interpolation remainder is at most
$64^{-16}$. The error of integration over all 256 intervals is
therefore at most $4\cdot5000\cdot32^{-16}$. Together with both
tails it is less than $10^{-12}$.

For $0\le j\le15$ the weight at node $j$ of one interval is
\[
     \frac1{960}\int_0^{15}
       \prod_{\substack{0\le k\le15\\ k\ne j}}\frac{u-k}{j-k}\,du .
\]
I calculate these weights as rational numbers and check their
moments on $1,u,\ldots,u^{15}$. Both forms satisfy
$2Q_j(m,n)\ge m^2+n^2$. Hence all the representation counts
through $24$ are obtained by taking $-6\le m,n\le6$ and omitting
the origin.

\pfstep{Evaluation at four heights}
Put $t_0=(a+b)/2$. I evaluate \eqref{thetaread} at $a,b,2t_0,3t_0$.
I use the program \texttt{checks/ThetaCertificate.py} with
outward rounding to multiples of $10^{-64}$. It encloses
$\sqrt{23}$ by the integer square root and $\pi$ by the alternating
series in Machin's formula. For $\exp,\cos,\sin$ it uses the Taylor
polynomial of degree 51 on $[-1,1]$ with error at most $3/52!$.
For $\exp(-\alpha e^x)$ it divides the argument by $128$ and
squares seven times. The successive angles have increment $t/960$.
I compute each product interval from the least and greatest
of the four endpoint products. Multiplication by a negative
integration weight reverses the endpoints.

I enlarge each result by $10^{-12}$ on either side. For every
$t\in kI$ one has $|t-kt_0|\le k\,10^{-7}$. In the last two
rows I therefore enlarge the result at $kt_0$ by a further
$2k\,10^{-7}$, using the weaker bound two in \eqref{thetamotion}.
The entries enclose all values on the indicated sets.

\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
$t$ & $10^9 R_{\zeta_F}(t)$ & $10^9 R_{D_3}(t)$\\
\midrule
$a$ & $(-1.92,-1.91)$ & $(60\,263\,549,60\,263\,550)$\\
$b$ & $(1.95,1.96)$   & $(60\,263\,536,60\,263\,537)$\\
$2I$ & $(-510\,026,-509\,225)$ & $(-449\,674,-448\,873)$\\
$3I$ & $(-5\,444,-4\,243)$ & $(1\,650,2\,851)$\\
\bottomrule
\end{tabular}
\end{center}

The length of $I$ is $2\cdot10^{-7}$. Thus \eqref{thetamotion}
and the value at $a$ give $R_{D_3}>0$ throughout $I$.
The real analytic function $R_{\zeta_F}$ changes sign, so at least
one of its zeros $\gamma$ in $(a,b)$ has odd order. The factor
$\alpha^{-s}\Gamma(s)$ is finite and nonzero there. Hence
$\zeta_F$ has a zero of the same order at $1/2+i\gamma$.
By \eqref{orderrow}, $\mathcal P=D_3'/D_3-\zeta_F'/\zeta_F$.
Its residue is the negative of this order. The last two rows
give the remaining assertions.
\end{proof}

\clearpage
\section{Editions of Liu used in the comparisons}\label{liueditions}
\begingroup
\newcommand{\Liu}[2]{\href{https://hexagonmath.org/pdf/#1\#page=#2}{#1, p.~#2}}

\noindent I give the edition and the page used in each comparison. The withdrawn record appears separately in the bibliography.

\begingroup\footnotesize\renewcommand{\arraystretch}{1.20}
\noindent\begin{tabular}{@{}p{.285\linewidth}p{.27\linewidth}p{.383\linewidth}@{}}
\toprule
Edition and page & Liu's step & Application here\\\midrule
\Liu{2612.04370v1}{24} & Artin short blocks & Separate zero location from the sign of each order.\\
\Liu{2612.04369v1}{17} & Finite prime input & One scalar bound recovers every class and dilation.\\
\Liu{2612.03616v1}{16} & Coprime factors & A finite maximum gives the optimal valuation loss.\\
\Liu{2612.04021v1}{7} & Metaplectic covers & Identify the normal closures needed for finite-order factors.\\
\Liu{2612.03527v1}{2} & Unitary characters & Norm shifts preserve real parts. General unitary families require more.\\
\Liu{2612.03173v1}{3} & Masullo correction & Match (109) and allow one shrinking interval in (101).\\
\Liu{2612.02752v1}{4} & Two intervals & One signed average in separation suffices for zero exclusion.\\
\Liu{2612.02665v2}{28} & Signed orders & At the central ordinate correct for the prime squares.\\
\Liu{2612.01899v3}{166} & Moving dilations & Compare exceptional sets in the same log interval.\\
\Liu{2611.01371v3}{4} & Totally real and CM & The quadratic base qualifies. The sextic field falls outside the scope.\\
\Liu{2611.01218v1}{13} & Dirichlet remainder & Recover the exact subtraction constant on the specified progression.\\
\Liu{2611.01134v1}{13} & Rational remainder & The same recurrence works at the fixed modulus.\\
\Liu{2611.00741v1}{4} & Mixed moments & In the covered case the auxiliary cube gives the range below $5/6$.\\
\Liu{2611.00421v2}{4} & Joint moments & Measure the covariance retained by two quaternion projections.\\
\Liu{2611.00082v1}{35} & Selected moments & Keep the family length condition separate from the grid exponent.\\
\Liu{2611.00080v2}{17} & Real zeros & Recover the omitted embedding as a sum of element weights.\\
\Liu{2610.00655v3}{124} & Earlier Hecke bound & Its optimum belongs to a specified comparison system.\\
\bottomrule
\end{tabular}
\endgroup

\endgroup

\clearpage
\phantomsection
\section*{Acknowledgement}\label{acknowledgement}
\addcontentsline{toc}{section}{Acknowledgement}
I used OpenAI Codex for literature searches, comparison of sources,
mathematical development, computation, Lean formalization, drafting
and revision. In the work on reciprocal towers I used OpenAI ChatGPT
for derivations and the unfolding algebra, and Anthropic Claude for
independent checks, measurement campaigns, error estimates, literature
review and preparation of the manuscript. I directed the research
and ran the hardware computations for the chamber measurements.
I take responsibility for the claims.

The formal checks concern the declarations specified in the accompanying
files. In \sref{Composite-sec:source} I use the external Lean statements
as written sources. I do not claim formal verification of the entire
paper.

\begingroup
\fontsize{10}{12}\selectfont\raggedright

\endgroup


\begin{thebibliography}{99}
\setlength{\itemsep}{2.9pt plus .2pt}\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}
\phantomsection\addcontentsline{toc}{section}{References}
\bibitem{S}
L.~Alp\"oge, Anonymous and Claude.
\href{https://math.mit.edu/~drew/alpoge-anon-claude/}{Verification materials} compiled by Andrew V. Sutherland.
L.~Sernau and Claude, \href{https://github.com/lsernau/abc-lean/tree/6b1a33c1a32933e35fb9584b09ac00f74f4eea16}{\emph{abc, Riemann, Vojta and related theorems, in Lean 4}}, revision \texttt{6b1a33c}. Section~\ref{Composite-sec:source} links the precise inequality and its definitions.

\bibitem{Baker}
A.~Baker,
\href{https://doi.org/10.1112/S0025579300003971}{\emph{Linear forms
in the logarithms of algebraic numbers}},
Mathematika \textbf{13} (1966), 204--216.

\bibitem{BakerII}
A.~Baker,
\href{https://doi.org/10.1112/S0025579300008068}{\emph{Linear forms
in the logarithms of algebraic numbers (II)}},
Mathematika \textbf{14} (1967), 102--107, opening paragraph.

\bibitem{BakerRippon1985}
I.~N. Baker and P.~J. Rippon, ``A Note on Infinite Exponentials,'' \emph{Fibonacci Quarterly} \textbf{23}(2) (1985), 106--112.

\bibitem{br}
I.~N. Baker and P.~J. Rippon,
\href{https://doi.org/10.1080/17476938908814364}{Towers of exponents and other composite maps},
\emph{Complex Variables Theory Appl.} \textbf{12} (1989), 181--200.

\bibitem{BakerRippon1989}
I.~N. Baker and P.~J. Rippon, ``Iterating Exponential Functions with Cyclic Exponents,'' \emph{Math. Proc. Cambridge Philos. Soc.} \textbf{105}(2) (1989), 357--375.

\bibitem{B}
D.~Bazzanella,
\href{https://doi.org/10.1017/S1446788709000020}
{\emph{Prime numbers in intervals starting at a fixed power of the integers}},
J. Aust. Math. Soc. \textbf{87} (2009), 83--99.

\bibitem{BO}
A.~Balog and K.~Ono,
\href{https://uva.theopenscholar.com/files/ken-ono/files/062.pdf\#page=10}{\emph{The Chebotarev density theorem in short intervals and some questions of Serre}},
Lemmas~3.1 and 3.3, pp.~8--10.

\bibitem{bk}
K. Bara\'nski and B. Karpi\'nska,
On the dimension of points which escape to infinity at given rate under
exponential iteration, \emph{Ergodic Theory Dynam. Systems}
\textbf{42} (2022), 1591--1623.

\bibitem{Brockmoeller2025}
T.~Brockmoeller, O.~Scherz, and N.~Srkalovic, ``Pi in the Mandelbrot Set Everywhere,'' arXiv:2505.07138 (2025).

\bibitem{Bulanov2001}
A.~P. Bulanov, ``Infinite Iterated Power with Alternating Coefficients,'' \emph{Sbornik: Mathematics} \textbf{192}(11) (2001), 1589--1620.

\bibitem{Bulgaru}
C.~Bulgaru,
\href{https://hexagonmath.org/pdf/2612.00814v3\#page=46}{\emph{Rank Costs of the Tensor Swap and Its Secant Loci}},
HexagonMath 2612.00814v3, \S11.1.

\bibitem{Carr}
R.~Carr and C.~O'Sullivan,
\href{https://arxiv.org/pdf/math/0703522\#page=2}{\emph{On the linear
independence of roots}}, arXiv:math/0703522v2, Theorem 1.1.

\bibitem{ChristopherRousseau2014}
C.~Christopher and C.~Rousseau, ``The Moduli Space of Germs of Generic Families of Analytic Diffeomorphisms Unfolding a Parabolic Fixed Point,'' \emph{Int. Math. Res. Not.} \textbf{2014}(9), 2494--2558; arXiv:0809.2167.

\bibitem{Cohen2020}
H.~Cohen, ``Lambert $W$-Function Branch Identities,'' arXiv:2012.11698 (2020).

\bibitem{Comtet1974}
L.~Comtet, \emph{Advanced Combinatorics}, Reidel, Dordrecht, 1974, Ch.~III.

\bibitem{CorlessEtAl1996}
R.~M. Corless, G.~H. Gonnet, D.~E.~G. Hare, D.~J. Jeffrey, and D.~E. Knuth, ``On the Lambert $W$ Function,'' \emph{Adv. Comput. Math.} \textbf{5} (1996), 329--359.

\bibitem{Coss}
C.~H.~Cossaboom,
\href{https://arxiv.org/pdf/2609.27715v1\#page=11}{\emph{Zero density estimates for $\mathrm{GL}_2$ automorphic $L$-functions}},
arXiv:2609.27715v1, \S4.1, Theorem~4.2, Lemma~9.1 and Corollary~10.1.

\bibitem{CD}
M.~Cully-Hugill and A.~W.~Dudek,
\href{https://arxiv.org/pdf/2206.00433\#page=2}{\emph{An explicit mean-value estimate for the PNT in intervals}},
arXiv:2206.00433v2, Theorem~1.

\bibitem{deligne}
P. Deligne, \href{https://www.numdam.org/item/PMIHES_1974__43__273_0/}{La conjecture de Weil I},
\emph{Publ. Math. IHÉS} \textbf{43} (1974), 273--307.

\bibitem{DudkoSauzin2013}
A.~Dudko and D.~Sauzin, ``The Resurgent Character of the Fatou Coordinates of a Simple Parabolic Germ,'' \emph{C. R. Math.} \textbf{352}(3) (2014), 255--261.

\bibitem{DudkoSauzin2014}
A.~Dudko and D.~Sauzin, ``On the Resurgent Approach to \'Ecalle--Voronin's Invariants,'' \emph{C. R. Math.} \textbf{353}(3) (2015), 265--271.

\bibitem{EremenkoLyubich1992}
A.~Eremenko and M.~Yu. Lyubich, ``Dynamical Properties of Some Classes of Entire Functions,'' \emph{Ann. Inst. Fourier} \textbf{42}(4) (1992), 989--1020.

\bibitem{FagellaKeen2021}
N.~Fagella and L.~Keen, ``Stable Components in the Parameter Plane of Transcendental Functions of Finite Type,'' \emph{J. Geom. Anal.} \textbf{31} (2021), 4816--4855.

\bibitem{GL}
S.~R.~Garcia and E.~S.~Lee, \href{https://arxiv.org/abs/2007.10313v4}{\emph{Unconditional explicit Mertens' theorems for number fields and Dedekind zeta residue bounds}}, Theorem~1.

\bibitem{GodinRousseau2022}
J.~Godin and C.~Rousseau, ``Analytic Classification of Germs of Parabolic Antiholomorphic Diffeomorphisms of Codimension $k$,'' \emph{Ergodic Theory Dynam. Systems} \textbf{42}(12) (2022), 3619--3655; arXiv:2001.06428.

\bibitem{gr}
J. Godin and C. Rousseau,
\href{https://arxiv.org/abs/2105.10348}{Analytic classification of generic
unfoldings of antiholomorphic parabolic fixed points of codimension 1},
\emph{Moscow Math. J.} \textbf{23} (2023), 169--203.

\bibitem{GM}
L.~Greni\'e and G.~Molteni, \emph{Explicit versions of the prime
ideal theorem for Dedekind zeta functions under GRH},
\href{https://doi.org/10.1090/mcom3031}{Math. Comp. \textbf{85}
(2016), 889--906}, \S2, (2.1)--(2.6). I use the completed function identities of \S2. I use the completed function identities in \S2 independently of the conditional prime ideal theorem.

\bibitem{GMP}
L.~Greni\'e, G.~Molteni and A.~Perelli,
\href{https://arxiv.org/pdf/1602.02906\#page=3}{\emph{Primes and prime ideals in short intervals}},
arXiv:1602.02906v2, Proposition~1.

\bibitem{HHS1982}
J.~E. Hirsch, B.~A. Huberman, and D.~J. Scalapino, ``Theory of Intermittency,'' \emph{Phys. Rev. A} \textbf{25} (1982), 519--532.

\bibitem{HB}
D.~R.~Heath-Brown,
\href{https://matwbn.icm.edu.pl/ksiazki/aa/aa33/aa3324.pdf\#page=2}{\emph{On the density of the zeros of the Dedekind Zeta-function}},
Acta Arith. \textbf{33} (1977), 169--181.

\bibitem{Helminen}
J.~Helminen,
\href{https://hexagonmath.org/pdf/2612.10132v2\#page=12}{\emph{Cycle Traces and Hyperbolicity on Products of Curves, and Determination of Simple-Cycle Defects in Synthetic Arithmetic Riemann--Roch}},
HexagonMath 2612.10132v2, Proposition 6.3.

\bibitem{HM}
T.~A.~Hulse and M.~Ram Murty,
\href{https://www.impan.pl/shop/publication/transaction/download/product/91945\#page=3}{\emph{Bertrand's postulate for number fields}}, Colloquium Mathematicum 147 (2017), p.~167. I use the unconditional part of the Lagarias--Odlyzko estimate.

\bibitem{Pain2023}
J.-C. Pain, ``An Exact Series Expansion for the Dottie Number,'' arXiv:2303.17962 (2023).

\bibitem{Kaplan2007}
S.~R. Kaplan, ``The Dottie Number,'' \emph{Mathematics Magazine} \textbf{80}(1) (2007), 73--74.

\bibitem{Klebanoff2001}
A.~Klebanoff, ``$\pi$ in the Mandelbrot Set,'' \emph{Fractals} \textbf{9}(4) (2001), 393--402.

\bibitem{Kuehn2009}
C.~Kuehn, ``Scaling of Saddle-Node Bifurcations: Degeneracies and Rapid Quantitative Changes,'' \emph{J. Phys. A} \textbf{42}(4) (2009), 045101.

\bibitem{LO}
J.~C.~Lagarias and A.~M.~Odlyzko,
\href{https://aareyanmanzoor.github.io/assets/articles/lagarias-odlyzko.pdf\#page=30}{\emph{Effective versions of the Chebotarev density theorem}},
in \emph{Algebraic Number Fields}, Academic Press, 1977, 409--464,
Lemmas~5.4 and 5.6 and Theorem~7.1.

\bibitem{Landau}
E.~Landau,
\href{https://www.digizeitschriften.de/download/pdf/235181684_0061/log53.pdf}{\emph{\"Uber einen Satz von Tschebyschef}},
Math. Ann. \textbf{61} (1905), 527--550.

\bibitem{Lin}
\emph{Encyclopedia of Mathematics}. \href{https://encyclopediaofmath.org/wiki/Lindemann_theorem}{Lindemann theorem}.

\bibitem{Liu}
B.~Liu, \href{https://hexagonmath.org/pdf/2612.01899v3\#page=75}{\emph{An alternative proof of the extended Riemann hypothesis for Dedekind zeta functions}},
HexagonMath 2612.01899v3, \S10.5, Lemma 10.5.

\bibitem{LiuA}
B.~Liu,
\emph{Two alternative proofs of Artin holomorphy and the extended
Riemann hypothesis, with applications}.
\href{https://hexagonmath.org/pdf/2612.02665v2\#page=26}{Hexagon
2612.02665v2}, proof of Lemma~7.1, pp.~26--27. See also pp.~30 and 41--45.

\bibitem{LiuD}
B.~Liu, \emph{On a complete written proof of the Extended Riemann
Hypothesis for Dedekind zeta functions},
\href{https://hexagonmath.org/pdf/2612.04369v1}{Hexagon 2612.04369v1}
(2026), proof of Lemma~115.A, p.~1223.

\bibitem{L1}
B.~Liu, \emph{On a complete written proof of Artin's holomorphy conjecture and the extended Riemann hypothesis}. \href{https://hexagonmath.org/2612.04370v1}{Hexagon 2612.04370v1}.

\bibitem{L3}
B.~Liu, \emph{On a complete written proof of the abc conjecture over Q}. \href{https://hexagonmath.org/2612.03616v1}{Hexagon 2612.03616v1}.

\bibitem{L4}
B.~Liu, \emph{A zero-free half-plane for unitary Hecke and Weil L-functions via cubic and sextic metaplectic covers}. \href{https://hexagonmath.org/2612.04021v1}{Hexagon 2612.04021v1}.

\bibitem{L5}
B.~Liu, \emph{A zero-free half-plane for unitary Hecke and Weil L-functions and the quasi-Riemann hypothesis}. \href{https://hexagonmath.org/2612.03527v1}{Hexagon 2612.03527v1}.

\bibitem{L6}
B.~Liu, \emph{Masullo's trace comparison and the extended Riemann hypothesis for finite-order Hecke characters}. \href{https://hexagonmath.org/2612.03173v1}{Hexagon 2612.03173v1}.

\bibitem{L7}
B.~Liu, \emph{An alternative proof of the extended Riemann hypothesis via Frobenius correlations}. \href{https://hexagonmath.org/2612.02752v1}{Hexagon 2612.02752v1}.

\bibitem{L9}
B.~Liu, \emph{Masullo's trace comparison and the extended Riemann hypothesis for finite-order Hecke characters}. \href{https://hexagonmath.org/2612.02587v1}{Hexagon 2612.02587v1} (withdrawn, metadata only).

\bibitem{L11}
B.~Liu, \emph{The Riemann Hypothesis for Dedekind Zeta Functions of Totally Real and CM Fields}. \href{https://hexagonmath.org/2611.01371v3}{Hexagon 2611.01371v3}.

\bibitem{L12}
B.~Liu, \emph{On a complete written proof of the Generalized Riemann Hypothesis for Dirichlet L-Functions}. \href{https://hexagonmath.org/2611.01218v1}{Hexagon 2611.01218v1}.

\bibitem{L13}
B.~Liu, \emph{On a complete written proof of the Riemann Hypothesis}. \href{https://hexagonmath.org/2611.01134v1}{Hexagon 2611.01134v1}.

\bibitem{L14}
B.~Liu, \emph{Mixed character moments and a zero-free half-plane for unitary Hecke L-functions}. \href{https://hexagonmath.org/2611.00741v1}{Hexagon 2611.00741v1}.

\bibitem{L15}
B.~Liu, \emph{Joint marked moments and optimized zero-free half-planes for unitary Hecke L-functions}. \href{https://hexagonmath.org/2611.00421v2}{Hexagon 2611.00421v2}.

\bibitem{L16}
B.~Liu, \emph{Selected character moments, zero-free half-planes for Hecke L-functions over number fields, and Quasi-Riemann Hypothesis}. \href{https://hexagonmath.org/2611.00082v1}{Hexagon 2611.00082v1}.

\bibitem{L17}
B.~Liu, \emph{Landau--Siegel zeros over varying number fields}. \href{https://hexagonmath.org/2611.00080v2}{Hexagon 2611.00080v2}.

\bibitem{L18}
B.~Liu, \emph{An improved zero-free half-plane for Hecke L-functions over number fields and Quasi-Riemann Hypothesis}. \href{https://hexagonmath.org/2610.00655v3}{Hexagon 2610.00655v3}.

\bibitem{MRR2004}
P.~Marde\v{s}i\'c, R.~Roussarie, and C.~Rousseau, ``Modulus of Analytic Classification for Unfoldings of Generic Parabolic Diffeomorphisms,'' \emph{Moscow Math. J.} \textbf{4}(2) (2004), 455--498 (+ addendum 499--502).

\bibitem{MukherjeeNakaneSchleicher2017}
S.~Mukherjee, S.~Nakane, and D.~Schleicher, ``On Multicorns and Unicorns II: Bifurcations in Spaces of Antiholomorphic Polynomials,'' \emph{Ergodic Theory Dynam. Systems} \textbf{37} (2017), 859--899; arXiv:1404.5031.

\bibitem{NakaneSchleicher2003}
S.~Nakane and D.~Schleicher, ``On Multicorns and Unicorns I: Antiholomorphic Dynamics, Hyperbolic Components and Real Cubic Polynomials,'' \emph{Internat. J. Bifur. Chaos} \textbf{13} (2003), 2825--2844.

\bibitem{nt}
J. Newton and J. A. Thorne,
\href{https://arxiv.org/abs/1912.11261}{Symmetric power functoriality for holomorphic modular forms},
Theorem A, arXiv:1912.11261.

\bibitem{ng}
N. C. Ng, \href{https://www.cs.uleth.ca/~nathanng/RESEARCH/phd.thesis.pdf}{Limiting distributions and zeros of Artin \(L\)-functions},
Ph.D. thesis, University of British Columbia, Example 3.5.6.

\bibitem{digamma}
NIST Digital Library of Mathematical Functions,
\href{https://dlmf.nist.gov/5.9.E13}{Equation 5.9.13}, integral for the digamma function.

\bibitem{DLMF}
NIST Digital Library of Mathematical Functions,
Bessel functions, \href{https://dlmf.nist.gov/10.6}{\S10.6} and
\href{https://dlmf.nist.gov/10.17}{\S10.17}.

\bibitem{OAIpre}
OpenAI, \emph{The extended Riemann hypothesis for Dedekind zeta functions}. Preprint dated 11 December 2026, Theorem~1.1, p.~1. \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/The-extended-Riemann-hypothesis-for-Dedekind-zeta-functions-December-11-2026/paper.pdf}{Author repository}, \href{https://4unitmaths.com/erh-openai.pdf}{PDF copy}.

\bibitem{OAI}
OpenAI, \href{https://github.com/openai/math/tree/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory}{\emph{Math, NumberTheory library}},
revision \texttt{0a7d702ba75d}. I use the tensor, polygon and finite
comparison definitions, the
\oai{ExtendedRiemannHypothesis/Primes/Scale.lean}{regular scales},
the \pp{Select/Dominance}{selection of a dominant exponential}
and the \pp{Round/Mesh}{partition} for
\pp{Round/Sampling}{simultaneous rounding}.

\bibitem{PomeauManneville1980}
Y.~Pomeau and P.~Manneville, ``Intermittent Transition to Turbulence in Dissipative Dynamical Systems,'' \emph{Comm. Math. Phys.} \textbf{74} (1980), 189--197.

\bibitem{Rousseau2023}
C.~Rousseau, ``Generic Unfolding of an Antiholomorphic Parabolic Point of Codimension $k$,'' arXiv:2301.11684 (2023).

\bibitem{Schleicher2004}
D.~Schleicher, ``Hyperbolic Components in Exponential Parameter Space,'' \emph{C. R. Math.} \textbf{339}(3) (2004), 223--228.

\bibitem{Cylinder}
N.~Scott, \href{https://hexagonmath.org/pdf/2612.02047v1\#page=39}{\emph{Super Zeta, Prime-Cylinder Comparison, and the Extended Riemann Hypothesis}},
HexagonMath 2612.02047v1, 13 December 2026, \href{https://hexagonmath.org/pdf/2612.02047v1\#page=9}{\S\S2.3--2.4}, 4.2, 5.1 and 5.4, and the subsequent
\gitref{validation/prime-cylinder/PRIME-CYLINDER-AUDIT.md}{prime cylinder calculations}.

\bibitem{Signed}
N.~Scott, \href{https://hexagonmath.org/pdf/2612.05305v1\#page=9}{\emph{Signed Frobenius correlations on the prime cylinder}},
HexagonMath 2612.05305v1, \S\S3--4, 7--9, 10.3 and 10.5--10.7, in particular \S3.3, equation (17).

\bibitem{OrbSources}
N.~Scott, \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/tree/bf12ff6c01296195b888524af7e7e28a5e844ad5/verification/liu-cylinder/research/prime-orb}{\emph{Prime Orb comparison library}},
including the \orb{comparison/OrbFour.lean}{four-site comparison},
\orb{orb-arithmetic27/OrbInput.lean}{compatible prices} and
\orb{width/PrimeOrbEnergy29.lean}{energy descent},
revision \texttt{bf12ff6c0129}.

\bibitem{Archive}
N.~Scott, \gitref{verification/prime-orb-phase2/README.md}{\emph{Prime Orb Phase II. Integer tests and polygon expansions}},
research archive with \gitref{verification/prime-orb-phase2/Sources.tsv}{source ledger},
\gitref{verification/prime-orb-phase2/Topics.md}{notebooks} and
\gitref{verification/prime-orb-phase2/Check.py}{evidence checker},
revision \texttt{bf12ff6c0129}.

\bibitem{Single}
N.~Scott, \orb{orb-reinforce28/OrbSingle.lean}{\emph{One nonnegative prime weight}},
with the \orb{orb-reinforce28/AggregateReceiver.lean}{aggregate comparison},
\gitref{verification/cylinder-channels/comparison/axis/source/AxisMean.lean}{selection for the mean} and
\gitref{verification/cylinder-channels/comparison/source/OrbitDenseSample.lean}{simultaneous choice of lifts},
research archive, revision \texttt{bf12ff6c0129}.

\bibitem{TurnProofs}
N.~Scott,
\href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/tree/e9302fe59cc429c719a5aa699a7a772f7a049647/verification/orb-turn-free}{\emph{Turn weights on the prime cylinder}},
Lean sources and ledger, revision \texttt{e9302fe59cc4}, with the \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/actions/runs/52627740878}{kernel replay}.

\bibitem{SerreJordan}
J.-P.~Serre,
\href{https://www.math.mcgill.ca/goren/SeminarOnCohomology/Serre.pdf\#page=6}{\emph{On a theorem of Jordan}},
Bull. Amer. Math. Soc. \textbf{40} (2003), 429--440.

\bibitem{SerreRamanujan}
J.-P. Serre,
\href{https://www.college-de-france.fr/sites/default/files/media/document/2023-11/Jean-Pierre\%20Serre_Une\%20interpr\%C3\%A9tation\%20des\%20congruences.pdf}{Une interprétation des congruences relatives à la fonction \(\tau\) de Ramanujan},
Section 3.4(b).

\bibitem{Serre}
J.-P.~Serre, \href{https://www.college-de-france.fr/media/professeurs-honoraires/UPL47720_cours_Taiwan_avril__10juin_2011_.pdf}{\emph{Lectures on $N_X(p)$}}, 6 September 2011, Ch.~3, Theorem~3.4.

\bibitem{SerreLectures}
J.-P.~Serre, \emph{Lectures on \(N_X(p)\)},
\href{https://www.college-de-france.fr/media/jean-pierre-serre/UPL9140953003901187132_14___Lectures_on_N_X.pdf}
{lecture notes of 28 April 2014}, Chapter~3, Theorem~3.1, p.~24. See also \S2.1.2.

\bibitem{Shishikura2000}
M.~Shishikura, ``Bifurcation of Parabolic Fixed Points,'' in \emph{The Mandelbrot Set, Theme and Variations}, LMS Lecture Note Ser. \textbf{274} (2000), 325--364.

\bibitem{TaoGrid}
L.~Tao, \href{https://hexagonmath.org/pdf/2612.13378v1\#page=3}
{\emph{Sharp finite-observation discrimination of a DC signal
against unknown damped oscillatory modes}},
HexagonMath 2612.13378v1, 27 December 2026, Theorem~1.

\bibitem{Th}
J.~Thorner, \emph{A variant of the Bombieri--Vinogradov theorem
in short intervals with applications},
\href{https://arxiv.org/pdf/1405.5486v6}{arXiv:1405.5486v6},
Theorem~1.1.

\bibitem{thorner}
J. Thorner, \href{https://arxiv.org/abs/2002.10450}{Effective forms of the Sato--Tate conjecture},
Proposition 2.1 and Sections 3 and 6, arXiv:2002.10450.

\bibitem{TZ}
J.~Thorner and A.~Zaman,
\href{https://arxiv.org/pdf/1803.02823\#page=2}{\emph{A unified and improved Chebotarev density theorem}},
arXiv:1803.02823v3, equation (1.1), Theorem~1.1 and Corollary~1.3.

\bibitem{Voronin1981}
S.~M. Voronin, ``Analytic Classification of Germs of Conformal Mappings $(\mathbb{C},0)\to(\mathbb{C},0)$,'' \emph{Funct. Anal. Appl.} \textbf{15} (1981), 1--13.

\bibitem{willans}
C.~P. Willans,
\href{https://doi.org/10.2307/3611701}{On formulae for the \(n\)th prime number},
\emph{Math. Gaz.} \textbf{48} (1964), 413--415.

\bibitem{Zagier}
D.~Zagier,
\href{https://www.its.caltech.edu/~matilde/Zagier123ModularForms.pdf\#page=42}{\emph{Elliptic modular forms and their applications}},
pp.~42--43, equations (47)--(48) and Proposition~14.

\bibitem{Z}
S.~Zhuang, \emph{An elementary bound for weighted prime sums in the tensor proof of the Riemann hypothesis}. \href{https://rh-polymath.zulipchat.com/user_uploads/99625/u7nA8-TOyGD09eE34vuVrAj_/Zhuang-Weighted-Prime-Sums-and-the-Riemann-Hypothesis.pdf}{Supplied manuscript}, 240 pp.
\end{thebibliography}
\end{document}